\documentclass[10pt,twoside,openany]{book}\usepackage{book}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,comment}
\usepackage[hidelinks]{hyperref}
\newcommand{\oatag}[1]{\href{\site#1/}{\texttt{#1}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\eps}{\varepsilon}
\renewcommand{\site}{https://kokunoyumeto.github.io/microlocal-analysis-reference/t/}\numberwithin{equation}{section}\usepackage{makeidx}\usepackage{fancyhdr}
\makeatletter\newcommand{\tagat}[1]{\AddToHookNext{para/begin}{\tagbox{#1}}}\newcommand{\tagbox}[1]{\label{pg@#1}\ifodd\getpagerefnumber{pg@#1}\relax\rlap{\kern\dimexpr\textwidth-\@totalleftmargin+\marginparsep\relax\footnotesize\normalfont\oatag{#1}}\else\llap{\footnotesize\normalfont\oatag{#1}\kern\dimexpr\@totalleftmargin+\marginparsep\relax}\fi}
\@beginparpenalty=10000 \@clubpenalty=5000 \renewcommand{\cleardoublepage}{\clearpage\if@twoside\ifodd\c@page\else\hbox{}\thispagestyle{empty}\newpage\fi\fi}\makeatother
\makeatletter\renewenvironment{thebibliography}[1]{\chapter*{References}\addcontentsline{toc}{chapter}{References}\markboth{References}{References}\small\list{\@biblabel{\@arabic\c@enumiv}}{\settowidth\labelwidth{\@biblabel{#1}}\leftmargin\labelwidth\advance\leftmargin\labelsep\itemsep2pt\parsep0pt\usecounter{enumiv}\let\p@enumiv\@empty}\sloppy}{\endlist}\makeatother
\hypersetup{pdftitle={Distributions},pdfauthor={Claude Opus 5.6 (Anthropic) and GPT-6 Astra (OpenAI)},pdfsubject={The theory of Laurent Schwartz with proofs}}
\begin{document}\frontmatter
\begin{titlepage}\centering\vspace*{0.13\textheight}{\Huge\bfseries Distributions\par}\vspace{1.8em}{\Large The theory of Laurent Schwartz with proofs\par}\vspace{1.6em}
{Test functions, convolution, kernels, the Fourier transform,\\ fundamental solutions, distributions on manifolds\par}\vspace{4em}
{\begin{tabular}{c@{\hspace{3em}}c}\large Claude Opus 5.6&\large GPT-6 Astra\\[0.35em] Anthropic, effort max&OpenAI, reasoning effort ultra\end{tabular}\par}\vspace{2.6em}
{Generated under the coordination of Floris Alderliefste\par}\vspace{1.2em}{December 2026\par}\vfill
{\small GPT-6 Astra wrote most of the open lessons that this book rewrites.\\ Claude Opus 5.6 wrote the present text with its proofs and set it in type; other runs of it derived all proofs a second time.\\ Further lessons are by GPT-6.1 Sol (OpenAI) at reasoning effort ultra and by Claude Opus 5.5 (Anthropic) at effort max.\par}\vspace{1em}
{\small\url{https://kokunoyumeto.github.io/microlocal-analysis-reference/}\par}\end{titlepage}
\chapter*{Abstract}\markboth{Abstract}{Abstract}

This book gives the theory of distributions with proofs, from test functions to the fundamental solutions of the classical differential equations and to distributions and currents on manifolds. It also proves theorems that textbooks often quote: Whitney's extension theorem, the division by real analytic functions, Grothendieck's theorem on nuclear spaces, the inequalities of Young and of Hausdorff and Young with their best constants, the analytic continuation of the powers of a polynomial, and Hairer's reconstruction theorem. Many of the main theorems have more than one proof.

For some of the statements we do not know a source. If the composition with a smooth map extends continuously to all distributions, then the map is a submersion. The kernel of a bilinear form that is bounded by the norms of $C^k$ in $m$ variables and of $C^l$ in $n$ variables has at most the order $k+l+\lfloor\frac12\min(m,n)\rfloor+1$, and this bound is the best possible one. Near a critical point of a real smooth phase function in $n$ variables the oscillating integrals with the frequency $\tau$ are not all $O(\tau^{-N})$ if $N>n$. For real analytic phase functions this is true for all $N>\frac n2$.

The proofs use the standard theorems of real, complex and functional analysis. Those of the statements on smooth maps and on critical points also use theorems from topology, on semialgebraic sets and on singularities, which are only quoted. The last section reports results of the year 2026, most of which have not been refereed yet, among them the proof of the Riemann hypothesis by Alp\"oge and the local smoothing estimates of OpenAI for the wave equation. No theorem of this book depends on them.

\chapter*{Introduction}\addcontentsline{toc}{chapter}{Introduction}\markboth{Introduction}{Introduction}

\section*{What this book is, and why it exists}

This book develops the theory of distributions of Laurent Schwartz from the beginning and proves its main theorems. It is meant for students who want to learn the theory, and for mathematicians who want to look up an exact statement, its proof and its source.

There are excellent books on this subject, above all those of Schwartz \cite{SchTD}, of Gel'fand and Shilov \cite{GeSh58} and of H\"ormander \cite{HorI}. But the results are spread over these books and over papers from many decades, in several languages and with different conventions, and many of the theorems that the books quote are proved only in the papers. This book brings the key results together in one place and extends them a little, so that it is easy to find a statement, to read its proof and to see where it comes from. That is its main purpose.
\begin{itemize}
\item It is easy to get at. Everyone can read this book, copy it and change it. Its \LaTeX{} source is public, and copies are kept in several places.
\item It can be cited. Every result stands once, with its exact hypotheses and in one set of conventions, and it has a permanent name.
\item It says where the mathematics comes from. The notes at the end of the sections name the people who found the main results and the places where these are published, as far as we know them.
\item It keeps the ideas. Computers now find proofs faster than people can read them. Then a theorem is safe, but what mathematicians knew around it can still be lost: the different ways to ask a question, and the different roads to its answer. So we give several proofs of some main theorems, because each of them shows something that the others do not.
\end{itemize}

There is a second benefit. To write such a book, an AI system goes through a large body of work and sees all of it together. This brings out things that are easy to miss in single papers: gaps and misprints in the literature, shorter proofs, and results that belong together. The notes at the end of the sections mention such places.

The book is the first part of a free reference on linear partial differential equations and microlocal analysis. The second part, \emph{Operators with Constant Coefficients}, and the third part, \emph{Function Spaces and Harmonic Analysis}, are finished too. Wave front sets and pseudodifferential operators belong to later parts.

\section*{The question}

Physicists write $\delta(x)$ for a function that is $0$ for all $x\ne0$ and has the integral $1$, and they use it as the derivative of the function that is $0$ for $x<0$ and $1$ for $x>0$. There is no such function. Still the calculations with it gave correct results in the theory of electricity and in wave mechanics, and Schwartz asked how they can be justified \cite[p.~57]{Sch45}. The theory of differential equations has the same difficulty. All functions $u(t,x)=f(x-t)+g(x+t)$ should be solutions of the wave equation $\partial_t^2u=\partial_x^2u$, but if $f$ and $g$ are only continuous, then these derivatives need not exist \cite[p.~1--2]{HorI}.

The answer is to ask for less. We do not ask for the values of $\delta$ at points, we only ask for its integrals against smooth functions. Let $X\subseteq\mathbb R^n$ be open. A distribution on $X$ is a linear form $u$ on the space $C_c^\infty(X)$ of the smooth functions with compact support such that for every compact set $K\subset X$ there are numbers $C$ and $k$ with
\[
|u(\varphi)|\le C\sum_{|\alpha|\le k}\sup|\partial^\alpha\varphi|
\]
for all $\varphi\in C_c^\infty(X)$ whose support is contained in $K$. A locally integrable function $f$ defines the distribution $\varphi\mapsto\int f\varphi\,dx$, and $\delta(\varphi)=\varphi(0)$. Integration by parts leads to the definition $(\partial_iu)(\varphi)=-u(\partial_i\varphi)$. So every distribution has derivatives of all orders, and limits are easy to find. We can solve a linear differential equation first in the sense of distributions, and after that we ask whether the solution is a function. Schwartz published this definition in 1945. Sobolev had come near to it in 1936, when he treated Cauchy's problem by duality \cite{Sob36}; see \cite[p.~52--53]{HorI}. Today nearly the whole theory of linear partial differential equations is written in this language.

\section*{What is proved here}

\paragraph{Structure.} Near every point a distribution is a derivative $\partial^\beta f$ of a continuous function (Theorem~\ref{t:continuousstructure}). So the distributions add to the continuous functions only what is necessary if everything is to have derivatives. A distribution whose support is one point is a sum of derivatives of $\delta$ at this point (Theorem~\ref{t:pointsupport}). If $u_j(\varphi)$ converges for every test function $\varphi$, then the limit is again a distribution (Theorem~\ref{t:limits}). Therefore we can define distributions by limits, by boundary values and by analytic continuation.

\paragraph{Products.} There is a price. In general two distributions cannot be multiplied, and Theorem~\ref{t:schwartz} of Schwartz shows that no other definition of the product helps, as long as the product is associative and keeps the rules of calculus. But on a connected open set we can divide every distribution by every real analytic function that is not identically $0$ (Theorem~\ref{t:analyticdivision}).

\paragraph{Convolutions and kernels.} The convolution with a test function makes every distribution smooth, and the continuous linear operators that commute with translations are convolutions (Theorem~\ref{t:translationinvariant}). For compact supports the convex hull of the support of $u*v$ is the sum of the convex hulls of the supports of $u$ and $v$ (Theorem~\ref{t:supports}). Every continuous linear map from test functions to distributions is given by a kernel, which is a distribution in both groups of variables (Theorem~\ref{t:kernel}). This is the reason why distributions are the right language for linear operators. We give three proofs of the kernel theorem and find the best bound for the order of the kernel (Theorem~\ref{t:kernelorder}). The deeper reason for the theorem is that the spaces of test functions are nuclear (Theorem~\ref{t:nuclearspaces}).

\paragraph{The Fourier transform.} The Fourier transformation turns derivatives into products with the coordinates, and it is defined for all tempered distributions (Theorem~\ref{t:temperedfourier}). The theorem of Paley, Wiener and Schwartz describes the Fourier transforms of the distributions with compact support (Theorem~\ref{t:paleywiener}), and the theorem of Bochner and Schwartz describes those of the positive measures (Theorem~\ref{t:bochnerschwartz}). Theorem~\ref{t:boundaryvalues} says which holomorphic functions have distributions as boundary values. The inequality of Hausdorff and Young is proved with its best constant and with all cases of equality (Theorem~\ref{t:beckner}).

\paragraph{Differential equations.} A function like $|x|^a$ is not integrable near $0$ if $a\le-n$. In Chapter~6 we make distributions out of such functions, by finite parts and by analytic continuation. For the powers of polynomials we use Bernstein's functional equation (Theorem~\ref{t:bernsteinequation}). Chapter~7 gives the fundamental solutions of the operators of Laplace and Helmholtz, of the equations of heat and of Schr\"odinger, and of the wave equation, and it proves the main theorems on these equations. Every operator $P(D)\ne0$ with constant coefficients has a fundamental solution. This is the theorem of Malgrange and Ehrenpreis (Theorem~\ref{t:malgrangeehrenpreis}), of which we give four proofs. The formulas of the two chapters are collected in the tables of \hyperref[s:fouriertable]{Section~6.5} and \hyperref[s:fundtable]{Section~7.8}.

\paragraph{Manifolds, and the subject today.} Chapter~8 treats distributions and currents on manifolds. It contains a proof of de Rham's theorem (Theorem~\ref{t:derham}) and formulas for distributions at a boundary. The last chapter proves Hairer's reconstruction theorem (Theorem~\ref{t:reconstruction}) and describes what was proved in 2026 with distributions or about them.

\section*{Statements for which we know no source}

For some statements we found no source, although we looked in books, in bibliographical databases and on the web. Then the notes say so. These are the most important ones.
\begin{itemize}
\item Let $f$ be a smooth map between open sets. If $u\circ f$ can be defined by continuity for all distributions $u$, then $f$ is a submersion (Theorem~\ref{t:allpullbacks}).
\item Let $g$ be a real smooth function of $n$ variables with $\nabla g(x_0)=0$, and let $N>n$. In every neighbourhood of $x_0$ there is a test function $\varphi$ such that $\tau^N\int e^{i\tau g}\varphi\,dx$ is not bounded for $\tau\to\infty$ (Theorem~\ref{t:criticalphase}). If $g$ is real analytic, then this is true for all $N>\frac n2$ (Proposition~\ref{p:isolatedcritical}). Arnold, Gusein-Zade and Varchenko expected this \cite[p.~195]{AGV88}. For all smooth functions $g$ it is proved in \cite{ClaOsc26}.
\item If a bilinear form is continuous for the norms of $C^k$ in $m$ variables and of $C^l$ in $n$ variables, then its kernel has at most the order $k+l+\lfloor\frac12\min(m,n)\rfloor+1$, and this number is the best one (Theorem~\ref{t:kernelorder}).
\item Let $f$ and $g$ be real smooth functions whose gradients do not vanish at their zeros, and let $H(f)=1$ for $f>0$ and $H(f)=0$ for $f\le0$. The functions $H(f)/(g+i\eps)$, $\eps>0$, converge for $\eps\to0$ in the sense of distributions if and only if $\log|g|$ is locally integrable on the surface $f=0$ (Proposition~\ref{p:cutreciprocal}).
\end{itemize}
If you know a source for one of these statements, please tell us at the address at the end of this introduction.

\section*{How to read this book}

\paragraph{What the reader should know.} We assume the integral of Lebesgue, the theory of holomorphic functions of one variable, and the basic theorems of functional analysis: the theorems of Baire, of Hahn and Banach, of Banach and Steinhaus and of the closed graph, and the spectral theorem for compact self-adjoint operators. Chapter~8 needs Sard's theorem and the first notions about manifolds and differential forms. Three proofs use theorems from other fields that we only quote. For Theorem~\ref{t:criticalphase}, on which Theorem~\ref{t:allpullbacks} rests, these are a duality theorem from topology and theorems on semialgebraic sets, for Proposition~\ref{p:criticalexponent} Morse's lemma with parameters, and for Proposition~\ref{p:isolatedcritical} theorems on the singularities of holomorphic functions.

\paragraph{The order of reading.} The core of the theory is in Sections 1.1 to 1.5, 2.1, 3.1, 3.2, 4.1 and 5.1 to 5.3. After that the reader can choose. Chapter~7 also needs Sections 6.1 to 6.3. Most of the other sections use only the core, earlier sections of the same chapter, and single results from elsewhere, to which the references lead. If a theorem has several proofs, then the later ones can be left out on a first reading.

\paragraph{Tags.} The four characters in the margin beside a statement are its permanent name. The statement has its own page on the web at \url{https://kokunoyumeto.github.io/microlocal-analysis-reference/t/TAG/}, where TAG is to be replaced by the four characters. The page shows what the statement uses and what uses it. Numbers can change in a later edition, tags do not.

\paragraph{Conventions.} The Fourier transform of $u$ is $\hat u(\xi)=\int e^{-i\langle x,\xi\rangle}u(x)\,dx$, and $D=-i\partial$, as in the books of H\"ormander. The letter $n$ stands for the dimension of the space, and $\mathbb N$ contains $0$. For a multi-index $\alpha\in\mathbb N^n$ we write $|\alpha|=\alpha_1+\dots+\alpha_n$ and $\partial^\alpha=\partial_1^{\alpha_1}\cdots\partial_n^{\alpha_n}$. The value of a distribution $u$ at a test function $\varphi$ is $u(\varphi)$, without a complex conjugate. A cone $\Gamma$ satisfies $t\Gamma\subseteq\Gamma$ for $t>0$.

\section*{How this book was written and checked}

The two authors are AI systems. GPT-6 Astra of OpenAI, at reasoning effort ultra, wrote most of the open lessons that this book rewrites. Claude Opus 5.6 of Anthropic, at effort max, wrote the present text with its proofs, from these lessons and from the papers and books in the list of references. Further lessons are by GPT-6.1 Sol of OpenAI, at reasoning effort ultra, and some are by Claude Opus 5.5 at effort max. Other runs of Claude Opus 5.6 at effort max, which had not written the text, derived the proofs again step by step, and the mistakes that they found are corrected. Many constants and examples were also tested by numerical calculations. The mathematics in this book that is not taken from the literature has not yet been reviewed and understood in full by a human reader. If you find a mistake, please report it at \url{https://github.com/KokunoYumeto/microlocal-analysis-reference/issues}.

\tableofcontents
\mainmatter
\chapter{Test functions and distributions}

A distribution assigns a number to every smooth function with compact support. This chapter gives the definition and the tools with which everything else is proved. We first construct enough test functions and partitions of unity. Then we define distributions, their order and their restrictions, and we show that a distribution can be put together from its restrictions to small open sets. The limit of a convergent sequence of distributions is again a distribution, and this makes many constructions simple. Locally every distribution is a derivative of a continuous function, and a distribution whose support is one point is a sum of derivatives of the point mass there. In the last section we prove Whitney's theorem on the extension of smooth functions from closed sets, and we use it to describe the distributions whose supports lie in a given closed set.

\section{Test functions and partitions of unity}\label{s:testfunctions}

Distributions are defined by their values on smooth functions with compact support. In this section we show that there are enough such functions. If $K$ is a compact subset of an open set $X$, then there is a smooth function that is $1$ near $K$ and vanishes outside a compact subset of $X$, and we get bounds for its derivatives of all orders which are nearly the best possible ones. Then we construct partitions of unity. They reduce global questions about distributions to local ones.

Let $X\subseteq\mathbb R^n$ be open. We write $C^k(X)$ for the space of the $k$ times continuously differentiable functions $f:X\to\mathbb C$, and $C^\infty(X)=\bigcap_kC^k(X)$. The \emph{support}\index{support!of a function} $\operatorname{supp}f$ of a continuous function $f$ on $X$ is the closure of $\{x\in X:f(x)\ne0\}$ in $X$. We write $C_c^k(X)$ for the space of the functions $f\in C^k(X)$ whose support is compact. The elements of $C_c^\infty(X)$ are called \emph{test functions}\index{test functions}. If we extend a test function on $X$ by $0$, then we get a test function on $\mathbb R^n$. So we regard $C_c^\infty(X)$ as a subspace of $C_c^\infty(\mathbb R^n)$.

It is useful not to fix the coordinates or the norm. In this section $V$ is a real vector space of dimension $n\ge1$ with a norm $\|\cdot\|$ and a Lebesgue measure $dx$. We write $|E|$ for the measure of $E\subseteq V$, and $\operatorname{dist}(x,E)=\inf_{y\in E}\|x-y\|$, which is $\infty$ if $E$ is empty. For $y\in V$ let $\partial_yf(x)$ be the derivative of $t\mapsto f(x+ty)$ at $t=0$. The form
\[
f^{(k)}(x;y_1,\dots,y_k)=\partial_{y_1}\cdots\partial_{y_k}f(x)
\]
is symmetric and linear in each of the vectors $y_1,\dots,y_k$.

\begin{lemma}\label{l:flat}\tagat{001I}\nobreak 
Let $e(t)=\exp(-1/t)$ for $t>0$ and $e(t)=0$ for $t\le0$. Then $e\in C^\infty(\mathbb R)$. If the norm of $V$ comes from an inner product, then $x\mapsto e(1-\|x\|^2)$ is a test function on $V$, and it is positive exactly for $\|x\|<1$. The function $s(t)=e(t)/(e(t)+e(1-t))$ on $\mathbb R$ is smooth, with $s(t)=0$ for $t\le0$, $0<s(t)<1$ for $0<t<1$ and $s(t)=1$ for $t\ge1$.
\end{lemma}

\begin{proof}
By induction $e^{(k)}(t)=p_k(1/t)\exp(-1/t)$ for $t>0$ with polynomials $p_k$. Since $r^m\exp(-r)\to0$ for $r\to\infty$ and every $m$, we have $e^{(k)}(t)/t\to0$ for $t\to0$, $t>0$. So we get by induction that $e$ is $k$ times differentiable at $0$ with $e^{(k)}(0)=0$. The other statements follow, because $\|x\|^2$ is a polynomial in the coordinates and because $e(t)+e(1-t)>0$ for all $t$.
\end{proof}

All norms on $V$ are equivalent. So for every $\eps>0$ there is a nonnegative test function $\rho$ on $V$ with $\int\rho\,dx=1$ and $\rho(x)=0$ for $\|x\|\ge\eps$. If $f$ is locally integrable on $V$ and $\varphi\in C_c^\infty(V)$, then we can differentiate the convolution $f*\varphi(x)=\int f(z)\varphi(x-z)\,dz$ under the integral. Hence $f*\varphi\in C^\infty(V)$ and $\partial_y(f*\varphi)=f*\partial_y\varphi$. If $\varphi(x)=0$ for $\|x\|\ge\eps$, then $f*\varphi(x)$ depends only on the values of $f$ at the points $z$ with $\|x-z\|<\eps$. We return to convolutions in a later chapter.

\subsection*{Cutoff functions}

A convolution with a test function makes a function smooth, but if we put many derivatives on the same test function, then the bounds become large. We get good bounds for all derivatives if we make many convolutions and put one derivative on each of them. Let $B$ be the closed unit ball of $V$, and for $r>0$ let $H_r$ be the function with the value $1/|rB|$ on $rB$ and $0$ elsewhere.

\begin{lemma}\label{l:ballshift}\tagat{0JYU}\nobreak 
For $r>0$ and $y\in V$ we have
\[
\int|H_r(x+y)-H_r(x)|\,dx\le\frac{n\|y\|}r .
\]
\end{lemma}

\begin{proof}
We may assume that $r=1$ and $\|y\|\le2$, because the integral is at most $2$. If $\|x+y/2\|\le1-\|y\|/2$, then $\|x\|\le1$ and $\|x+y\|\le1$. So $B$ and $B-y$ have a ball of radius $1-\|y\|/2$ in common. The integral is the measure of the set where exactly one of the conditions $x\in B$ and $x\in B-y$ holds, divided by $|B|$. Therefore it is at most $2-2(1-\|y\|/2)^n\le n\|y\|$.
\end{proof}

If the norm is a maximum $\max|x_j|$ of coordinates, then the constant $n$ is the best one, as $y=t(1,\dots,1)$ for $t\to0$ shows. For a Euclidean norm we can replace it by $2\omega_{n-1}/\omega_n$, where $\omega_n$ is the volume of the Euclidean unit ball in $\mathbb R^n$. For the lines parallel to $y$ that meet $B$ are also those that meet $B-y$. They meet the orthogonal complement of $y$ in a unit ball of dimension $n-1$, and on each of them the set where exactly one of the conditions $x\in B$ and $x\in B-y$ holds has a length of at most $2\|y\|$. This constant is at most $\sqrt n$. For the integrals of $|x_1|$ and $x_1^2$ over the unit sphere are $2\omega_{n-1}$ and $\omega_n$, the area of the sphere is $n\omega_n$, and so the inequality of Cauchy and Schwarz gives $2\omega_{n-1}\le\sqrt n\,\omega_n$.

\begin{proposition}\label{p:testbounds}\tagat{0JYV}\nobreak 
Let $r_1,r_2,\dots$ be positive numbers with $\sum r_j<s$. There is a nonnegative function $R\in C_c^\infty(V)$ with $\int R\,dx=1$ and $R(x)=0$ for $\|x\|\ge s$ such that
\begin{equation}\label{e:testbounds}
\int|R^{(k)}(x;y_1,\dots,y_k)|\,dx\le\frac{n^k\|y_1\|\cdots\|y_k\|}{r_1\cdots r_k}\qquad(k\ge1).
\end{equation}
\end{proposition}

\begin{proof}
We choose $\eps_j>0$ with $\sum(r_j+\eps_j)<s$ and nonnegative test functions $\rho_j$ with $\int\rho_j\,dx=1$ and $\rho_j(x)=0$ for $\|x\|\ge\eps_j$. Then $G_j=H_{r_j}*\rho_j$ is a nonnegative test function with integral $1$ that vanishes for $\|x\|\ge r_j+\eps_j$. By Lemma~\ref{l:ballshift} the integral of $|G_j(x+ty)-G_j(x)|/t$ is at most $n\|y\|/r_j$ for $t>0$. For $t\to0$ we get $\int|\partial_yG_j|\,dx\le n\|y\|/r_j$.

Let $R_m=G_1*\cdots*G_m$. For $k\le m$ we have
\[
\partial_{y_1}\cdots\partial_{y_k}R_m=\partial_{y_1}G_1*\cdots*\partial_{y_k}G_k*G_{k+1}*\cdots*G_m .
\]
Since $\int|f*g|\,dx\le\int|f|\,dx\int|g|\,dx$, the inequality \eqref{e:testbounds} holds for $R_m$ and $k\le m$. If $k<m$, then we estimate the factor $G_{k+1}$ by its supremum and the other ones by their integrals. So the derivatives of $R_m$ of order $k$ have a bound $C_k\|y_1\|\cdots\|y_k\|$ that does not depend on $m$. Let $g=\partial_{y_1}\cdots\partial_{y_k}R_m$, where $m>k+1$. Then the derivative $\partial_{y_1}\cdots\partial_{y_k}(R_{m+1}-R_m)$ is
\[
g*G_{m+1}(x)-g(x)=\int(g(x-z)-g(x))\,G_{m+1}(z)\,dz .
\]
Its absolute value is at most $(r_{m+1}+\eps_{m+1})\,C_{k+1}\|y_1\|\cdots\|y_k\|$.
The sum of these bounds over $m$ is finite. Hence $R_m$ converges uniformly with all derivatives to a function $R\in C^\infty(V)$. All $R_m$ vanish for $\|x\|\ge\sum(r_j+\eps_j)$, so $R$ has the stated properties.
\end{proof}

\begin{theorem}\label{t:cutoff}\tagat{0056}\index{cutoff function}\nobreak 
Let $X\subseteq V$ be open, $K\subset X$ compact, and let $d_1,d_2,\dots$ be positive numbers with $\sum d_j<\operatorname{dist}(K,V\setminus X)$. There is a function $\chi\in C_c^\infty(X)$ with $0\le\chi\le1$ and $\chi=1$ in a neighbourhood of $K$ such that
\begin{equation}\label{e:cutoff}
|\chi^{(k)}(x;y_1,\dots,y_k)|\le\frac{(2n)^k\|y_1\|\cdots\|y_k\|}{2\,d_1\cdots d_k}\qquad(k\ge1).
\end{equation}
\end{theorem}

\begin{proof}
If $K$ is empty we take $\chi=0$. Let $K\ne\varnothing$. We choose finite numbers $d$ and $s$ with $\frac12\sum d_j<s<\frac12d$ and $d\le\operatorname{dist}(K,V\setminus X)$. Let $R$ be the function of Proposition~\ref{p:testbounds} for $r_j=\frac12d_j$, let $K'$ be the compact set of all $x$ with $\operatorname{dist}(x,K)\le\frac12d$, and let
\[
\chi(x)=\int_{K'}R(x-z)\,dz .
\]
Then $0\le\chi\le1$. If $\operatorname{dist}(x,K)\le\frac12d-s$, then $K'$ contains all $z$ with $\|x-z\|<s$, and $\chi(x)=1$. If $\operatorname{dist}(x,K)\ge\frac12d+s$, then $\chi(x)=0$. So the support of $\chi$ is contained in the compact set of all $x$ with $\operatorname{dist}(x,K)\le\frac12d+s$. This is a subset of $X$, because $\frac12d+s<d$. For $k\ge1$ we have
\[
\chi^{(k)}(x;y_1,\dots,y_k)=\int_{K'}R^{(k)}(x-z;y_1,\dots,y_k)\,dz .
\]
The integral of the real function $R^{(k)}(\,\cdot\,;y_1,\dots,y_k)$ over $V$ is $0$. So its integral over any measurable set is at most half of the integral of its absolute value, and \eqref{e:cutoff} follows from \eqref{e:testbounds}.
\end{proof}

For example, let $\delta<\operatorname{dist}(K,V\setminus X)$ and $d_j=\delta/(j(j+1))$. Since $\sum1/(j(j+1))=1$, there is a cutoff function whose derivatives of order $k$ are bounded by $\frac12(2n/\delta)^kk!\,(k+1)!$. If we need only derivatives up to a given order $N$, then we can do better.

\begin{corollary}\label{c:cutoffN}\tagat{0050}\nobreak 
Let $K$ be a compact subset of an open set $X\subseteq V$. There are a compact set $K_1\subset X$, a neighbourhood $U$ of $K$, numbers $A_0,A_1,\dots$ and $A$, and functions $\chi_1,\chi_2,\dots\in C_c^\infty(X)$ with $0\le\chi_N\le1$, $\chi_N=1$ on $U$, $\operatorname{supp}\chi_N\subseteq K_1$ and
\[
|\chi_N^{(m+k)}(x;y_1,\dots,y_{m+k})|\le A_m(AN)^k\|y_1\|\cdots\|y_{m+k}\|
\]
for $m\ge0$ and $0\le k\le N$.
\end{corollary}

\begin{proof}
Let $K\neq\varnothing$, and let $0<d\le\operatorname{dist}(K,V\setminus X)$ be finite. Let $G$ be the convolution of $H_{d/(16N)}$ with a nonnegative test function of integral $1$ that vanishes for $\|x\|\ge d/(16N)$, and let $\varphi$ be a nonnegative test function of integral $1$ that vanishes for $\|x\|\ge\frac18d$. We take $R=\varphi*G*\cdots*G$ with $N$ factors $G$. This function vanishes for $\|x\|\ge\frac14d$. We define $\chi_N(x)=\int_{K'}R(x-z)\,dz$ with the same $K'$ as in the proof of Theorem~\ref{t:cutoff}. Then $\chi_N(x)=1$ if $\operatorname{dist}(x,K)\le\frac14d$, and $\chi_N(x)=0$ if $\operatorname{dist}(x,K)\ge\frac34d$. We apply $m$ of the derivatives to $\varphi$ and each of the other ones to one factor $G$. So the inequality holds with $A=16n/d$, if $A_m$ is a bound for $\int|\varphi^{(m)}(x;y_1,\dots,y_m)|\,dx$ with $\|y_j\|\le1$.
\end{proof}

\subsection*{Partitions of unity}

\begin{theorem}\label{t:finitepartition}\tagat{0007}\nobreak 
Let $X_1,\dots,X_m\subseteq V$ be open and $K\subset X_1\cup\cdots\cup X_m$ compact. There are functions $\varphi_j\in C_c^\infty(X_j)$ with $\varphi_j\ge0$ and $\sum\varphi_j\le1$ such that $\sum\varphi_j=1$ in a neighbourhood of $K$. If $f\in C_c^\infty(X_1\cup\cdots\cup X_m)$ and $K=\operatorname{supp}f$, then $f=\sum\varphi_jf$ with $\varphi_jf\in C_c^\infty(X_j)$.
\end{theorem}

\begin{proof}
Every point of $K$ is an interior point of a compact ball that is contained in some $X_j$. Finitely many of these balls cover $K$. Let $K_j$ be the union of those that belong to $X_j$. Let $\psi_j\in C_c^\infty(X_j)$ with $0\le\psi_j\le1$ and $\psi_j=1$ in a neighbourhood of $K_j$, and let
\[
\varphi_j=\psi_j(1-\psi_1)\cdots(1-\psi_{j-1}) .
\]
Then $1-\varphi_1-\cdots-\varphi_m=(1-\psi_1)\cdots(1-\psi_m)$. This is $\ge0$, and it vanishes in a neighbourhood of $K_1\cup\cdots\cup K_m\supseteq K$.
\end{proof}

If we convolve the functions $\varphi_j$ with the $N$ factors $G$ in the proof of Corollary~\ref{c:cutoffN}, for a fixed small number $d$, then their sum is still $1$ in a neighbourhood of $K$ that does not depend on $N$. So there are also partitions of unity whose functions satisfy the inequalities of this corollary.

A family of subsets of $X$ is \emph{locally finite}\index{locally finite family of sets} in $X$ if every point of $X$ has a neighbourhood that meets only finitely many of them. Then every compact subset of $X$ meets only finitely many of them. If the supports of smooth functions $f_j$ form a locally finite family, then $\sum f_j$ is smooth and we can differentiate term by term. It is not enough that the supports are disjoint. If $f$ is a test function on $\mathbb R$ with $f(0)=1$ and support in $[-\frac13,\frac13]$, then the functions $f(j(j+1)(x-\frac1j))$, $j=1,2,\dots$, have disjoint supports, but their sum is not continuous at $0$.

\begin{theorem}\label{t:partition}\tagat{000V}\nobreak 
Let $X\subseteq V$ be open, and let $(U_a)$ be a family of open sets with the union $X$. There are functions $\varphi_1,\varphi_2,\dots\in C_c^\infty(X)$ with $\varphi_j\ge0$ and $\sum\varphi_j=1$ on $X$ such that the supports form a locally finite family in $X$ and each of them is contained in one of the sets $U_a$.
\end{theorem}

\begin{proof}
There are compact sets $K_1\subseteq K_2\subseteq\cdots$ with the union $X$ such that $K_i$ is contained in the interior of $K_{i+1}$, for example $K_i=\{x\in X:\|x\|\le i,\ \operatorname{dist}(x,V\setminus X)\ge1/i\}$. Let $K_0=K_{-1}=\varnothing$. The compact set $L_i=K_i\setminus\operatorname{int}K_{i-1}$ is contained in the open set $W_i=\operatorname{int}K_{i+1}\setminus K_{i-2}$. For every point $x\in L_i$ there are an $a$ with $x\in U_a$ and, by Theorem~\ref{t:cutoff}, a function $\psi\in C_c^\infty(U_a\cap W_i)$ with $0\le\psi\le1$ that is $1$ near $x$. Finitely many of these functions are enough, so that at every point of $L_i$ one of them is $1$. Let $\psi_1,\psi_2,\dots$ be all the functions that we get in this way for $i=1,2,\dots$. Their supports form a locally finite family, because $W_i$ does not meet $K_l$ for $i\ge l+2$. At every point of $X$ one of the $\psi_j$ is $1$. So the functions $\varphi_j=\psi_j(1-\psi_1)\cdots(1-\psi_{j-1})$ have the required properties: $\sum_{j\le m}\varphi_j=1-(1-\psi_1)\cdots(1-\psi_m)$.
\end{proof}

We say that such functions form a \emph{partition of unity}\index{partition of unity} subordinate to the family $(U_a)$. If we want one function for each $a$, then we choose for every $j$ an $a$ with $\operatorname{supp}\varphi_j\subset U_a$ and add the functions $\varphi_j$ that belong to $a$. The support of the sum is closed in $X$ and contained in $U_a$, but in general it is not compact. The functions $\varphi_j/(\sum_i\varphi_i^2)^{1/2}$ are smooth too, and the sum of their squares is $1$.

\begin{corollary}\label{c:exhaustion}\tagat{0JYW}\nobreak 
For every open set $X\subseteq V$ there is a function $p\in C^\infty(X)$ with $p\ge1$ such that the sets $\{x\in X:p(x)\le t\}$ are compact for all $t\in\mathbb R$.
\end{corollary}

\begin{proof}
Let $(\varphi_j)$ be a partition of unity as in Theorem~\ref{t:partition} and $p=\sum j\varphi_j$. If $p(x)\le t$, then $\varphi_j(x)>0$ for some $j\le t$. So $\{p\le t\}$ is a closed subset of $X$ that is contained in the compact set $\bigcup_{j\le t}\operatorname{supp}\varphi_j$.
\end{proof}

\begin{example}\label{x:lattice}\tagat{007P}\nobreak 
Proposition~\ref{p:testbounds} gives partitions of unity with good bounds directly. Let $V=\mathbb R^n$ with the norm $\max|x_j|$, let $Q=[-\frac12,\frac12)^n$, and let $\varphi(x)=\int_QR(x-z)\,dz$. The cubes $g+Q$ with $g\in\mathbb Z^n$ form a partition of $\mathbb R^n$. So
\[
\sum_{g\in\mathbb Z^n}\varphi(x-g)=\int R(x-z)\,dz=1 .
\]
The support of $\varphi$ is contained in the cube $\max|x_j|\le\frac12+s$, and $s$ can be arbitrarily small. As in Theorem~\ref{t:cutoff} the derivatives of $\varphi$ satisfy \eqref{e:cutoff} for $d_j=2r_j$.
\end{example}

\begin{example}\label{x:dyadic}\tagat{0JYX}\nobreak 
Let $\chi\in C_c^\infty(\mathbb R^n)$ with $\chi(x)=1$ for $|x|\le1$ and $\chi(x)=0$ for $|x|\ge2$. For $j\ge1$ let $\varphi_j(x)=\chi(2^{-j}x)-\chi(2^{1-j}x)$, and let $\varphi_0=\chi$. Then $\sum_{j\ge0}\varphi_j=1$. For $j\ge1$ the function $\varphi_j$ vanishes unless $2^{j-1}\le|x|\le2^{j+1}$, and its derivatives of order $k$ are bounded by $C_k2^{-jk}$ with constants $C_k$ that do not depend on $j$. This \emph{dyadic}\index{dyadic cube} partition of unity is one of the main tools of Fourier analysis. The functions $\chi(2^{-j}x)-\chi(2^{1-j}x)$ for all $j\in\mathbb Z$ have the sum $1$ at every point $x\ne0$. Here we can replace $2$ by any number $\rho>1$, and the annuli can be narrow. If $0<a<b$ and $\rho<b/a$, then we choose $\chi$ with $\chi(x)=1$ for $|x|\le c$ and $\chi(x)=0$ for $|x|\ge c'$, where $\rho a<c<c'<b$. Then $\chi(x)-\chi(\rho x)$ vanishes unless $a<|x|<b$.
\end{example}

\subsection*{Partitions whose pieces vary in size and shape}

In Example~\ref{x:dyadic} the bounds for the derivatives of $\varphi_j$ fit the size of the support. In general we describe the size and shape of the pieces by a norm at every point.

\begin{definition}\label{d:slowlyvarying}\tagat{0JYY}\nobreak 
Let $X\subseteq V$ be open, let $C\ge1$, and let $\|\cdot\|_x$ be a norm on $V$ for every $x\in X$. These norms \emph{vary slowly}\index{slowly varying norms} with the constant $C$ if $x\in X$ and $\|y-x\|_x<1$ imply that $y\in X$ and
\[
C^{-1}\|v\|_x\le\|v\|_y\le C\|v\|_x\qquad(v\in V).
\]
\end{definition}

The norms need not depend continuously on $x$. The most important example is the following one. Let $d:X\to(0,\infty)$ be a function with $|d(x)-d(y)|\le\|x-y\|$ such that $x\in X$ and $\|y-x\|<d(x)$ imply $y\in X$. If $X\ne V$, then we can take the distance to $V\setminus X$. The norms $\|v\|_x=2\|v\|/d(x)$ vary slowly with the constant $2$: if $\|y-x\|_x<1$, then $\|y-x\|<\frac12d(x)$, and therefore $\frac12d(x)<d(y)<\frac32d(x)$.

\begin{theorem}\label{t:slowpartition}\tagat{0ELN}\index{partition of unity!for slowly varying norms}\nobreak 
Let the norms $\|\cdot\|_x$, $x\in X$, vary slowly with the constant $C$, and let $N=(4C^3+1)^n$. There are countably many points $x_\nu\in X$ such that the sets $B_\nu=\{x\in V:\|x-x_\nu\|_{x_\nu}<1\}$ form a locally finite cover of $X$ and no point belongs to more than $N$ of them. If $d_1\ge d_2\ge\cdots$ are positive numbers with $\sum d_j\le1$, then there are functions $\varphi_\nu\in C_c^\infty(B_\nu)$ with $\varphi_\nu\ge0$ and $\sum\varphi_\nu=1$ on $X$ such that
\begin{equation}\label{e:slowpartition}
|\varphi_\nu^{(k)}(x;y_1,\dots,y_k)|\le\frac{(6nCN)^k\|y_1\|_x\cdots\|y_k\|_x}{d_1\cdots d_k}\qquad(k\ge0,\ x\in X).
\end{equation}
Every sum of some of the functions $\varphi_\nu$ satisfies the same inequality with $N^2$ instead of $N$.
\end{theorem}

\begin{proof}
\emph{The points.} Let $\eps=1/(2C)$. By Zorn's lemma there is a maximal set $S\subseteq X$ with $\|x-y\|_x\ge\eps$ for all $x,y\in S$ with $x\ne y$. We write $x_\nu$ for its points. Let $x\in X$ be a point that does not belong to $S$. Since $S$ is maximal, there is a $\nu$ with $\|x-x_\nu\|_{x_\nu}<\eps$ or $\|x-x_\nu\|_x<\eps$. In the second case $\|x-x_\nu\|_{x_\nu}\le C\|x-x_\nu\|_x<C\eps=\frac12$. So the sets $\{x:\|x-x_\nu\|_{x_\nu}<\frac12\}$ cover $X$. We have $B_\nu\subseteq X$ by definition.

\emph{The number of the sets $B_\nu$.} Let $x\in B_\nu$. Then $\|x-x_\nu\|_x\le C\|x-x_\nu\|_{x_\nu}<C$. If also $x\in B_\mu$ with $\mu\ne\nu$, then $\eps\le\|x_\mu-x_\nu\|_{x_\nu}\le C\|x_\mu-x_\nu\|_x$. So for the $\nu$ with $x\in B_\nu$ the balls $\{y:\|y-x_\nu\|_x<\eps/(2C)\}$ are disjoint. They are contained in the ball $\{y:\|y-x\|_x<C+\eps/(2C)\}$. If we compare the volumes, we see that there are at most $(2C^2/\eps+1)^n=N$ of them.

\emph{The cover is locally finite.} Let $x\in X$ and $U=\{z:\|z-x\|_x<1\}$. If $z\in U\cap B_\nu$, then $\|z-x_\nu\|_z\le C$ and $\|\cdot\|_{x_\nu}\le C\|\cdot\|_z\le C^2\|\cdot\|_x$. Hence $\|x-x_\nu\|_x\le1+C^2$. If $\mu\ne\nu$ is another such index, then $\eps\le\|x_\mu-x_\nu\|_{x_\nu}\le C^2\|x_\mu-x_\nu\|_x$. A bounded set contains only finitely many points with such distances. So $U$ meets only finitely many of the sets $B_\nu$. Since $X$ is a countable union of compact sets, there are only countably many $\nu$. We number them as $1,2,\dots$.

\emph{The functions.} We apply Theorem~\ref{t:cutoff} with the norm $\|\cdot\|_{x_\nu}$ to the compact set $\{x:\|x-x_\nu\|_{x_\nu}\le\frac12\}$ in $B_\nu$ and to the numbers $\frac13d_j$. The distance to the complement of $B_\nu$ is $\frac12$. We get $\psi_\nu\in C_c^\infty(B_\nu)$ with $0\le\psi_\nu\le1$ and
\[
|\psi_\nu^{(k)}(x;y_1,\dots,y_k)|\le\frac{(6n)^k\|y_1\|_{x_\nu}\cdots\|y_k\|_{x_\nu}}{d_1\cdots d_k}\le\frac{(6nC)^k\|y_1\|_x\cdots\|y_k\|_x}{d_1\cdots d_k}
\]
for $x\in B_\nu$ and $k\ge0$. For $1-\psi_\nu$ the same inequality holds. Let $\varphi_\nu=\psi_\nu(1-\psi_1)\cdots(1-\psi_{\nu-1})$. As in the proof of Theorem~\ref{t:partition} we get $\sum\varphi_\nu=1$.

\emph{The bounds.} Let $f_1$ and $f_2$ be smooth functions near $x$ with
\[
|f_i^{(k)}(x;y_1,\dots,y_k)|\le A_i^k\|y_1\|_x\cdots\|y_k\|_x/(d_1\cdots d_k)\qquad(k\ge0).
\]
Then $f_1f_2$ satisfies this inequality with the constant $A_1+A_2$. For by the product rule the derivative $(f_1f_2)^{(k)}(x;y_1,\dots,y_k)$ is a sum over the subsets of $\{1,\dots,k\}$. A subset with $i$ elements gives a term with an absolute value of at most
\[
\frac{A_1^i\,A_2^{k-i}\,\|y_1\|_x\cdots\|y_k\|_x}{d_1\cdots d_i\cdot d_1\cdots d_{k-i}},
\]
and $d_1\cdots d_{k-i}\ge d_{i+1}\cdots d_k$, because the sequence decreases. Near a given point $x$ at most $N$ of the functions $\psi_\mu$ are not $0$, because their supports form a locally finite family of closed sets with $\operatorname{supp}\psi_\mu\subset B_\mu$. If $x$ belongs to the support of $\varphi_\nu$, then $\psi_\nu$ is one of them. So $\varphi_\nu$ is near $x$ a product of at most $N$ functions $\psi_\nu$ and $1-\psi_\mu$ that satisfy the inequality with $6nC$. This proves \eqref{e:slowpartition}. A sum of some of the $\varphi_\nu$ has at most $N$ terms near $x$ that are not $0$. For $k\ge1$ this gives another factor $N\le N^k$, and for $k=0$ the sum is at most $1$.
\end{proof}

The numbers $d_j$ may depend on the point. Let $d_1(x)\ge d_2(x)\ge\cdots$ be positive numbers with $\sum d_j(x)\le1$ for every $x\in X$, and let $d_j(y)\le Q\,d_j(x)$ for all $j$ if $\|y-x\|_x<1$. Then the theorem is true with $d_j(x)$ in place of $d_j$ and $6nCNQ$ in place of $6nCN$. For $\psi_\nu$ we take the numbers $\frac13d_j(x_\nu)$, and $1/d_j(x_\nu)\le Q/d_j(x)$ for $x\in B_\nu$.

\begin{theorem}\label{t:separation}\tagat{0ELU}\nobreak 
Let $F_0$ and $F_1$ be nonempty closed subsets of $V$, let $X=V\setminus(F_0\cap F_1)$ and $d(x)=\max(\operatorname{dist}(x,F_0),\operatorname{dist}(x,F_1))$, and let $d_1\ge d_2\ge\cdots$ be positive numbers with $\sum d_j\le1$. There is a function $\varphi\in C^\infty(X)$ with $0\le\varphi\le1$ that is $0$ in a neighbourhood of $F_0\setminus F_1$ and $1$ in a neighbourhood of $F_1\setminus F_0$ such that
\[
|\varphi^{(k)}(x;y_1,\dots,y_k)|\le\frac{(24n\,33^{2n})^k\|y_1\|\cdots\|y_k\|}{d(x)^k\,d_1\cdots d_k}\qquad(k\ge0,\ x\in X).
\]
If $F_1$ is compact, then $\varphi$ vanishes outside a bounded set.
\end{theorem}

\begin{proof}
We have $d(x)>0$ for $x\in X$ and $|d(x)-d(y)|\le\|x-y\|$. If $d(x)=\operatorname{dist}(x,F_i)$ and $\|y-x\|<d(x)$, then $y\notin F_i$ and so $y\in X$. Hence the norms $2\|\cdot\|/d(x)$ vary slowly in $X$ with the constant $2$. We take the partition of unity of Theorem~\ref{t:slowpartition}, with $N=33^n$. The set $B_\nu$ consists of the points $x$ with $\|x-x_\nu\|<\frac12d(x_\nu)$. It does not meet $F_i$ if $d(x_\nu)=\operatorname{dist}(x_\nu,F_i)$. So no $B_\nu$ meets both $F_0$ and $F_1$. Let $\varphi$ be the sum of the $\varphi_\nu$ for which $B_\nu$ meets $F_1$. Let $x\in F_1\setminus F_0$. The sets $\operatorname{supp}\varphi_\nu\subset B_\nu$ with $B_\nu\cap F_1=\varnothing$ do not contain $x$, and they form a locally finite family of closed sets. So a neighbourhood of $x$ does not meet any of them, and there $\varphi=\sum\varphi_\nu=1$. In the same way $\varphi=0$ in a neighbourhood of every point of $F_0\setminus F_1$, because the sets $B_\nu$ that contain such a point do not meet $F_1$. The inequality follows from the last statement of Theorem~\ref{t:slowpartition} with $C=2$.

Let $F_1$ be compact and let $B_\nu$ meet $F_1$. Then $d(x_\nu)=\operatorname{dist}(x_\nu,F_0)$ and $\operatorname{dist}(x_\nu,F_1)<\frac12\operatorname{dist}(x_\nu,F_0)$. For a fixed point $z\in F_0$ and the largest distance $a$ from $z$ to the points of $F_1$ we get $\operatorname{dist}(x_\nu,F_0)\le\|x_\nu-z\|\le\operatorname{dist}(x_\nu,F_1)+a<\frac12\operatorname{dist}(x_\nu,F_0)+a$. So $d(x_\nu)<2a$, and the points of $B_\nu$ have a distance of at most $2a$ from $F_1$.
\end{proof}

In particular, for disjoint closed sets $F_0$ and $F_1$ there is a function $\varphi\in C^\infty(V)$ that is $0$ near $F_0$ and $1$ near $F_1$.

The distance to a closed set is in general not differentiable. With a partition of unity we can replace it by a smooth function that has the same size.

\begin{corollary}\label{c:regdist}\tagat{0JYZ}\index{regularized distance}\nobreak 
Let $F\subset V$ be a nonempty closed set and $d(x)=\operatorname{dist}(x,F)$. There are numbers $A_0,A_1,\dots$ that depend only on $n$, and a function $\delta\in C^\infty(V\setminus F)$ with $\frac23d\le\delta\le2d$ such that
\[
|\delta^{(k)}(x;y_1,\dots,y_k)|\le A_k\,d(x)^{1-k}\,\|y_1\|\cdots\|y_k\|\qquad(k\ge0,\ x\in V\setminus F).
\]
\end{corollary}

\begin{proof}
The norms $2\|\cdot\|/d(x)$ vary slowly in $X=V\setminus F$ with the constant $2$. We take the points $x_\nu$ and the functions $\varphi_\nu$ of Theorem~\ref{t:slowpartition} for $d_j=1/(j(j+1))$, and $\delta=\sum d(x_\nu)\varphi_\nu$. If $x\in B_\nu$, then $\|x-x_\nu\|<\frac12d(x_\nu)$ and therefore $\frac12d(x_\nu)<d(x)<\frac32d(x_\nu)$. So $\frac23d(x)<d(x_\nu)<2d(x)$, and $\frac23d\le\delta\le2d$. At most $N=33^n$ of the functions $\varphi_\nu$ do not vanish near $x$. By \eqref{e:slowpartition} the inequality holds with $A_k=2N(24nN)^kk!\,(k+1)!$.
\end{proof}

\begin{proposition}\label{p:zeroset}\tagat{0JZ0}\nobreak 
Every closed subset of $V$ is the set of the zeros of a function $f\in C^\infty(V)$ with $f\ge0$.
\end{proposition}

\begin{proof}
The complement of the closed set is a union of countably many open Euclidean balls. By Lemma~\ref{l:flat} there are test functions $f_1,f_2,\dots$ such that $f_j$ is positive in the $j$-th ball and $0$ elsewhere. Let $c_j>0$ be so small that in fixed coordinates the derivatives of $c_jf_j$ of order at most $j$ are bounded by $2^{-j}$. Then $\sum c_jf_j$ converges uniformly together with all derivatives, and the sum has the required properties.
\end{proof}

\subsection*{The bounds are nearly the best possible ones}

The condition $\sum d_j<\infty$ in Theorem~\ref{t:cutoff} cannot be omitted. We show this for functions of one variable. The following lemma and its proof are due to Bang.

\begin{lemma}\label{l:bang}\tagat{0JZ1}\nobreak 
Let $M_0,M_1,\dots$ be positive numbers such that the numbers $a_k=M_{k-1}/M_k$, $k\ge1$, form a decreasing sequence. Let $f\in C^\infty([x_0,T])$ with $|f^{(k)}(x)|\le M_k$ for all $x$ and all $k\ge0$, and let $f^{(k)}(x_0)=0$ for all $k\ge0$. If $|f(T)|\ge e^{-m}M_0$ with an integer $m\ge0$, then
\[
\sum_{k>m}a_k\le e\,(T-x_0).
\]
\end{lemma}

\begin{proof}
Let $b(x)=\sup_{k\ge0}|f^{(k)}(x)|/(e^kM_k)$. Then $b(x)\le1$. We show that
\begin{equation}\label{e:bang}
b(x+h)\le\max(b(x),e^{-N})\exp(e|h|/a_N)
\end{equation}
for $N\ge1$ and all $x,x+h\in[x_0,T]$. Let $\beta=\max(b(x),e^{-N})$. If $k\ge N$, then $|f^{(k)}(x+h)|\le M_k\le\beta e^kM_k$. Let $k<N$. By Taylor's formula
\[
|f^{(k)}(x+h)|\le\sum_{i<N-k}|f^{(k+i)}(x)|\frac{|h|^i}{i!}+M_N\frac{|h|^{N-k}}{(N-k)!}\le\beta\sum_{i\le N-k}e^{k+i}M_{k+i}\frac{|h|^i}{i!} .
\]
Since $M_{k+i}/M_k=1/(a_{k+1}\cdots a_{k+i})\le a_N^{-i}$ for $k+i\le N$, the right-hand side is at most $\beta e^kM_k\exp(e|h|/a_N)$. This proves \eqref{e:bang}.

The function $b$ is continuous. For let $x$ and $\delta>0$ be given. If $e^{-N}\le\delta$, then \eqref{e:bang} gives $b(z)\le(b(x)+\delta)(1+\delta)$ and $b(x)\le(b(z)+\delta)(1+\delta)$ if $z$ is close enough to $x$.

We have $b(x_0)=0$ and $b(T)\ge e^{-m}$. For $k\ge m$ let $t_k$ be the largest number in $[x_0,T]$ with $b(t_k)\le e^{-k}$. Then $t_k\le t_{k-1}$ for $k>m$, and since $b$ is continuous, $b(t_k)=e^{-k}$. We use \eqref{e:bang} with $x=t_k$, $x+h=t_{k-1}$ and $N=k$. It says that $e^{1-k}\le e^{-k}\exp(e(t_{k-1}-t_k)/a_k)$, so $a_k\le e(t_{k-1}-t_k)$. The sum of these inequalities over all $k>m$ gives $\sum_{k>m}a_k\le e(T-x_0)$.
\end{proof}

\begin{theorem}[Denjoy, Carleman]\label{t:denjoycarleman}\tagat{0JZ2}\index{Denjoy-Carleman theorem@Denjoy–Carleman theorem}\nobreak 
Let $M_0,M_1,\dots$ be positive numbers with $M_k^2\le M_{k-1}M_{k+1}$ for $k\ge1$. For an interval $I\subseteq\mathbb R$ let $C^M(I)$ be the space of the functions $f\in C^\infty(I)$ for which there are numbers $A$ and $c$ with $|f^{(k)}(x)|\le Ac^kM_k$ for all $x\in I$ and $k\ge0$.
\begin{enumerate}
\item[(a)] If $\sum M_{k-1}/M_k=\infty$, then a function $f\in C^M(I)$ is $0$ if there is a point $x_0\in I$ with $f^{(k)}(x_0)=0$ for all $k\ge0$.
\item[(b)] If $\sum M_{k-1}/M_k<\infty$ and $K$ is a compact subset of an open set $X\subseteq\mathbb R$, then $C^M(\mathbb R)$ contains a test function with support in $X$ that is $1$ near $K$.
\end{enumerate}
\end{theorem}

\begin{proof}
The condition on the numbers $M_k$ says that $a_k=M_{k-1}/M_k$ is a decreasing sequence. (a) Let $f\in C^M(I)$ with the constants $A$ and $c$. We replace $M_k$ by $Ac^kM_k$. This replaces $a_k$ by $a_k/c$, and the sum remains infinite. If $f(T)\ne0$ for some $T>x_0$, then Lemma~\ref{l:bang} gives $\sum a_k<\infty$. For $T<x_0$ we consider the function $f(-x)$. (b) We apply Theorem~\ref{t:cutoff} with $n=1$ to $d_j=\delta a_j$, where $\delta>0$ is so small that $\sum d_j$ is less than the distance from $K$ to $\mathbb R\setminus X$. The derivative of $\chi$ of order $k\ge1$ is bounded by $(2/\delta)^k/(2a_1\cdots a_k)=(2/\delta)^kM_k/(2M_0)$.
\end{proof}

A space $C^M(I)$ with the property in (a) is called \emph{quasi-analytic}\index{quasi-analytic functions}. For $M_k=k!$ and a compact interval $I$ we get the real analytic functions, for which (a) is known. For $M_k=(k!)^s$ with $s>1$ we have $M_{k-1}/M_k=k^{-s}$, so there are cutoff functions with $|\chi^{(k)}|\le Ac^k(k!)^s$. Let $M_k=(k\log k)^k$ for $k\ge2$. The function $x\log(x\log x)$ is convex for $x\ge2$, so with suitable $M_0$ and $M_1$ we have $M_k^2\le M_{k-1}M_{k+1}$ for all $k\ge1$. Since $k\log k\,M_{k-1}/M_k\to1/e$ and $\sum1/(k\log k)=\infty$, the space is quasi-analytic. It contains functions that are not analytic. For with $a_k=M_{k-1}/M_k$ we have $M_ja_j^{j-k}\le M_k$ for all $j\ge1$ and $k\ge0$, with equality for $j=k$. So the function
\[
f(x)=\sum_{j\ge1}2^{-j}M_ja_j^j\,e^{ix/a_j}
\]
belongs to $C^M(\mathbb R)$, and $|f^{(k)}(0)|\ge2^{-k}M_k$ for $k\ge1$. Since $(M_k/k!)^{1/k}\to\infty$, the Taylor series of $f$ at $0$ diverges for all $x\ne0$. 

The condition $M_k^2\le M_{k-1}M_{k+1}$ is not a restriction. For a general sequence we have to replace the numbers $M_k$ by smaller ones.

\begin{corollary}\label{c:dcgeneral}\tagat{0JZ3}\nobreak 
Let $M_0,M_1,\dots$ be arbitrary positive numbers, and let $C^M(I)$ be defined as in Theorem~\ref{t:denjoycarleman}.
\begin{enumerate}
\item[(a)] If $M_k^{1/k}$ does not tend to $\infty$, then $C^M(I)$ is quasi-analytic for every interval $I$.
\item[(b)] If $M_k^{1/k}\to\infty$, then there is a largest sequence of positive numbers $M_k'\le M_k$ with $(M_k')^2\le M_{k-1}'M_{k+1}'$ for $k\ge1$, and Theorem~\ref{t:denjoycarleman} is true for the spaces $C^M(I)$ with $M_{k-1}'/M_k'$ in place of $M_{k-1}/M_k$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) There are a number $L$ and infinitely many $k$ with $M_k\le L^k$. Let $f\in C^M(I)$ with the constants $A$ and $c$, and let all derivatives of $f$ vanish at $x_0$. For these $k$ Taylor's formula gives $|f(x)|\le A(cL|x-x_0|)^k/k!$, and the right-hand side tends to $0$ for $k\to\infty$.

(b) Let $\log M_k'$ be the supremum of the numbers $\gamma+\lambda k$ over all pairs of real numbers $\gamma,\lambda$ with $\gamma+\lambda j\le\log M_j$ for all $j\ge0$. Since $\frac1j\log M_j\to\infty$, there is such a $\gamma$ for every $\lambda$. So the numbers $M_k'$ are positive, and $(M_k')^{1/k}\to\infty$. They form the largest sequence with the required properties, because a convex function on $\{0,1,\dots\}$ is the supremum of the affine functions below it. Let $a_k=M_{k-1}'/M_k'$, and let $P$ be the set of all $k$ with $M_k'=M_k$. We have $0\in P$, as we see with $\gamma=\log M_0$ and a number $\lambda$ that is small enough. If $k\notin P$, then $a_{k+1}=a_k$, because for $a_{k+1}<a_k$ we could replace $M_k'$ by a larger number. Hence $P$ is infinite. Otherwise the numbers $a_k$ would be equal for large $k$, and $(M_k')^{1/k}$ would be bounded.

If $\sum a_k<\infty$, then we apply Theorem~\ref{t:denjoycarleman} (b) to the numbers $M_k'$ and use $C^{M'}(\mathbb R)\subseteq C^M(\mathbb R)$. Let $\sum a_k=\infty$, and let $f\in C^M(I)$ with the constants $A$ and $c$. If we replace $M_k$ by $Ac^kM_k$, then $M_k'$ is replaced by $Ac^kM_k'$ and $a_k$ by $a_k/c$, and $P$ does not change. So we may assume that $|f^{(k)}|\le M_k$. It is enough to show that Lemma~\ref{l:bang} remains true with these bounds and with $a_k=M_{k-1}'/M_k'$. For $p\in P$ let
\[
b_p(x)=\max\Bigl(e^{-p},\max_{k\le p}\frac{|f^{(k)}(x)|}{e^kM_k'}\Bigr),
\]
and let $b(x)$ be the infimum of the numbers $b_p(x)$ over all $p\in P$. We have $b_0=1$, because $|f|\le M_0=M_0'$. Let $p\in P$ and $p\ge1$. If we use Taylor's formula as in the proof of \eqref{e:bang}, with $p$ in place of $N$, then the only bound for a derivative that we need is $|f^{(p)}|\le M_p=M_p'\le b_p(x)e^pM_p'$. We get
\[
b_p(x+h)\le b_p(x)\exp(e|h|/a_p) .
\]
From this we derive \eqref{e:bang} for the function $b$. Let $N\ge1$, and let $q$ be the smallest element of $P$ with $q\ge N$. Then $a_q=a_N$. Let $p\in P$. If $p<q$, then $p<N$ and $a_p\ge a_N$. So $b(x+h)\le b_p(x+h)\le b_p(x)\exp(e|h|/a_N)$, and this is also true for $p=0$. If $p\ge q$, then $b_q(x)\le\max(b_p(x),e^{-N})$, and therefore $b(x+h)\le b_q(x+h)\le\max(b_p(x),e^{-N})\exp(e|h|/a_N)$. The infimum over all $p$ gives \eqref{e:bang}. Moreover $b\le1$, $b(x_0)=0$, because $P$ is infinite, and $b(T)\ge|f(T)|/M_0$. The rest of the proof of Lemma~\ref{l:bang} uses only these properties of $b$.
\end{proof}

\begin{corollary}\label{c:cutoffsharp}\tagat{0JZ4}\nobreak 
Let $K$ be a nonempty compact subset of an open set $X\subsetneq V$, let $d_1\ge d_2\ge\cdots$ be positive numbers and $c>0$. If there is a function $\chi\in C_c^\infty(X)$ with $\chi=1$ on $K$ and $|\chi^{(k)}(x;y,\dots,y)|\le c^k/(d_1\cdots d_k)$ for all $k\ge0$, $x\in V$ and $\|y\|\le1$, then $\sum d_j\le ec\operatorname{dist}(K,V\setminus X)$.
\end{corollary}

\begin{proof}
Let $x\in K$ and $z\in V\setminus X$ be points with $\|x-z\|=\operatorname{dist}(K,V\setminus X)=T$, and let $f(t)=\chi(z+t(x-z)/T)$ for $0\le t\le T$. All derivatives of $f$ at $0$ vanish, $f(T)=1$, and $|f^{(k)}|\le M_k=c^k/(d_1\cdots d_k)$. Here $M_0=1$ and $M_{k-1}/M_k=d_k/c$. So Lemma~\ref{l:bang} with $m=0$ gives $\sum d_k/c\le eT$.
\end{proof}

Theorem~\ref{t:cutoff} gives such a function with $c=2n$ whenever $\sum d_j<\operatorname{dist}(K,V\setminus X)$. So for a decreasing sequence the condition of the theorem is necessary up to the factor $2en$.

\subsection*{Notes}

The idea to construct smooth functions by many convolutions, one for each derivative, is older than distributions; Hörmander \cite[p.~31--32]{HorI} describes its history. Theorem~\ref{t:cutoff} is \cite[Theorem 1.4.2]{HorI}. There the constant is $2n^2$ for a general norm, because the proof first treats the norm $\max|x_j|$ and then compares the given norm with a Euclidean one. If we use the balls of the given norm, then this step is not necessary, and the constant becomes $2n$. Continuous partitions of unity were introduced by Dieudonné. The product that defines the functions $\varphi_j$ in the proof of Theorem~\ref{t:finitepartition} is from the third edition of Weyl's book on Riemann surfaces \cite[p.~32]{HorI}. Theorem~\ref{t:slowpartition} is \cite[Theorem 1.4.10]{HorI}, again with $n$ in place of $n^2$. Whitney used such partitions in 1934 to extend differentiable functions \cite{Whi34}. Theorem~\ref{t:separation} is \cite[Corollary 1.4.11]{HorI}.

Lemma~\ref{l:bang} and its proof are due to Bang \cite[Theorem I and (14)]{Ban53}, also in the form for general sequences that is used in Corollary~\ref{c:dcgeneral} \cite[p.~139--142]{Ban53}. According to this paper Bang and Mandelbrojt found independently how simple the construction for part (b) of Theorem~\ref{t:denjoycarleman} is. According to \cite[p.~32]{HorI}, Cohen \cite{Coh68} expressed Bang's proof in terms of repeated convolutions, and the proof in \cite[Lemma 1.3.6 and Theorem 1.3.8]{HorI} is a variant of this which also uses arguments of Mandelbrojt. That theorem contains other conditions that are equivalent to the divergence of the series, for example $\sum(M_k')^{-1/k}=\infty$.

\section{Distributions}\label{s:distributions}

A locally integrable function $f$ on an open set $X\subseteq\mathbb R^n$ assigns the number $\int f\varphi\,dx$ to every test function $\varphi\in C_c^\infty(X)$, and these numbers determine $f$ outside a null set. A distribution is a linear form on $C_c^\infty(X)$ that satisfies a weak condition of continuity. Distributions are much more general than functions, but they are still local objects: we can restrict them to open subsets and glue them together. In this section we prove these facts, and we determine which distributions on an open subset are restrictions of distributions on a larger set.

For a multi-index $\alpha=(\alpha_1,\dots,\alpha_n)$ let $|\alpha|=\alpha_1+\cdots+\alpha_n$, $\alpha!=\alpha_1!\cdots\alpha_n!$, $x^\alpha=x_1^{\alpha_1}\cdots x_n^{\alpha_n}$ and $\partial^\alpha=\partial_1^{\alpha_1}\cdots\partial_n^{\alpha_n}$. For a compact set $K\subset\mathbb R^n$ we write $C_c^\infty(K)$ for the space of the test functions on $\mathbb R^n$ whose support is contained in $K$. For $k\ge0$ let
\[
\|\varphi\|_k=\max_{|\alpha|\le k}\,\sup_x|\partial^\alpha\varphi(x)| .
\]
The product rule gives $\|\psi\varphi\|_k\le2^k\|\psi\|_k\|\varphi\|_k$.

\begin{definition}\label{d:distribution}\tagat{002D}\nobreak 
Let $X\subseteq\mathbb R^n$ be open. A \emph{distribution}\index{distribution} on $X$ is a linear form $u:C_c^\infty(X)\to\mathbb C$ such that for every compact set $K\subset X$ there are numbers $C$ and $k$ with
\begin{equation}\label{e:distribution}
|u(\varphi)|\le C\,\|\varphi\|_k\qquad(\varphi\in C_c^\infty(K)).
\end{equation}
The space of the distributions on $X$ is denoted by $\mathcal D'(X)$. If the same $k$ is possible for all compact sets $K\subset X$, then $u$ has \emph{order}\index{order of a distribution} at most $k$. The order of $u$ is the least number $k$ with this property. If there is no such number, then the order of $u$ is infinite.
\end{definition}

By a \emph{measure}\index{measure!as a distribution} on $X$ we mean here a complex-valued function $\mu$ on the Borel sets that have a compact closure in $X$, such that $\mu$ is a complex measure on the Borel subsets of every compact subset of $X$. Then $|\mu|(K)<\infty$ for every compact set $K\subset X$, and we can integrate continuous functions with compact support.

\begin{theorem}\label{t:measuresaredistributions}\tagat{0JZ5}\nobreak 
Every measure $\mu$ on $X$ defines a distribution $\varphi\mapsto\int\varphi\,d\mu$ of order $0$ on $X$, and this distribution determines $\mu$. In particular, every locally integrable function $f$ on $X$ defines the distribution $\varphi\mapsto\int f\varphi\,dx$, and two functions that define the same distribution are equal almost everywhere.
\end{theorem}

\begin{proof}
For $\varphi\in C_c^\infty(K)$ we have $|\int\varphi\,d\mu|\le|\mu|(K)\|\varphi\|_0$. Now let $\int\varphi\,d\mu=0$ for all test functions $\varphi$, and let $K\subset X$ be compact. For large $j$ the set of all $x$ with $\operatorname{dist}(x,K)<1/j$ has a compact closure in $X$. By Theorem~\ref{t:cutoff} there are test functions $\chi_j$ with support in this set such that $0\le\chi_j\le1$ and $\chi_j=1$ on $K$. They converge pointwise to the characteristic function of $K$. By dominated convergence $\mu(K)=\lim\int\chi_j\,d\mu=0$. A complex measure on a compact subset of $\mathbb R^n$ is regular. So $\mu$ is $0$. If $\mu=f\,dx$, then $f=0$ almost everywhere.
\end{proof}

From now on we regard measures and locally integrable functions as distributions. We say that a distribution is a function, or a smooth function, if it is defined by one.

\begin{example}\label{x:pointorder}\tagat{0043}\nobreak 
Let $a\in X$ and $u(\varphi)=\sum_{|\alpha|\le m}c_\alpha\partial^\alpha\varphi(a)$ with complex numbers $c_\alpha$, and let $c_\alpha\ne0$ for some $\alpha$ with $|\alpha|=m$. This is a distribution of order $m$. For $m=1,2,\dots$ we have to show that the order is not smaller. Let $\psi$ be a test function on $\mathbb R^n$ that is $1$ near $0$, and let
\[
\varphi_\eps(x)=(x-a)^\alpha\,\psi\Bigl(\frac{x-a}\eps\Bigr) .
\]
Then $u(\varphi_\eps)=\alpha!\,c_\alpha$. The derivative $\partial^\beta\varphi_\eps$ is bounded by a constant times $\eps^{m-|\beta|}$, so $\|\varphi_\eps\|_{m-1}\to0$ for $\eps\to0$. This shows more: if $v$ is a distribution whose order is at most $m-1$, then $u+v$ does not satisfy \eqref{e:distribution} with $k=m-1$ for any compact neighbourhood $K$ of $a$.

Let $a_1,a_2,\dots$ be different points of $X$ that have no point of accumulation in $X$, and let $\alpha_1,\alpha_2,\dots$ be arbitrary multi-indices. Then
\[
u(\varphi)=\sum_j\partial^{\alpha_j}\varphi(a_j)
\]
is a distribution on $X$, because only finitely many of the points belong to a compact set $K\subset X$. Its order is $\sup|\alpha_j|$. So there are distributions of infinite order on every nonempty open set.
\end{example}

\begin{example}\label{x:principalvalue}\tagat{002N}\nobreak 
The function $1/x$ is not integrable near $0$. But for $\varphi\in C_c^\infty(\mathbb R)$ the limit
\[
u(\varphi)=\lim_{\eps\to0}\int_{|x|>\eps}\frac{\varphi(x)}x\,dx=\int_0^\infty\frac{\varphi(x)-\varphi(-x)}x\,dx
\]
exists, and $|u(\varphi)|\le2R\sup|\varphi'|$ if $\varphi$ vanishes outside $[-R,R]$. So $u$ is a distribution on $\mathbb R$, the \emph{principal value}\index{principal value} of $1/x$. Its order is $1$. It is not $0$, because there are test functions with $0\le\varphi_\eps\le1$, with support in $[\frac12\eps,1]$ and $\varphi_\eps=1$ on $[\eps,\frac12]$, and $u(\varphi_\eps)\ge\log\frac1{2\eps}$.
\end{example}

\subsection*{The condition of continuity}

\begin{theorem}\label{t:continuity}\tagat{000F}\nobreak 
Let $u$ be a linear form on $C_c^\infty(X)$. The following conditions are equivalent.
\begin{enumerate}
\item[(a)] $u$ is a distribution on $X$.
\item[(b)] If $\varphi_1,\varphi_2,\dots\in C_c^\infty(K)$ for a compact set $K\subset X$ and $\|\varphi_j\|_k\to0$ for every $k$, then $u(\varphi_j)\to0$.
\item[(c)] If $\varphi_1,\varphi_2,\dots\in C_c^\infty(K)$ for a compact set $K\subset X$ and the numbers $\|\varphi_j\|_k$, $j\ge1$, are bounded for every $k$, then the numbers $u(\varphi_j)$ are bounded.
\item[(d)] There are continuous functions $\rho_\alpha:X\to[0,\infty)$ for all multi-indices $\alpha$ such that on every compact subset of $X$ only finitely many of them are not identically $0$ and
\begin{equation}\label{e:oneestimate}
|u(\varphi)|\le\max_\alpha\,\sup_x\rho_\alpha(x)|\partial^\alpha\varphi(x)|\qquad(\varphi\in C_c^\infty(X)).
\end{equation}
\end{enumerate}
The distribution $u$ has order at most $k$ if and only if \textup{(d)} holds with functions such that $\rho_\alpha=0$ for $|\alpha|>k$.
\end{theorem}

\begin{proof}
It is clear that (a) implies (b) and (c). Suppose that (a) is not true. Then there are a compact set $K\subset X$ and functions $\varphi_j\in C_c^\infty(K)$ with $|u(\varphi_j)|>j^2\|\varphi_j\|_j$. We may multiply $\varphi_j$ by a constant so that $\|\varphi_j\|_j=1/j$. Then $\|\varphi_j\|_k\le1/j$ for $j\ge k$, but $|u(\varphi_j)|>j$. So neither (b) nor (c) is true.

If (d) holds and $K\subset X$ is compact, then only finitely many $\rho_\alpha$ do not vanish on $K$, and they are bounded on $K$. This gives \eqref{e:distribution}, with $k$ such that $\rho_\alpha=0$ on $K$ for $|\alpha|>k$.

Now let $u$ be a distribution. By Theorem~\ref{t:partition} there is a partition of unity $\psi_1,\psi_2,\dots$ on $X$ that consists of functions in $C_c^\infty(X)$ whose supports form a locally finite family in $X$. For every $j$ let $C_j$ and $k_j$ be numbers for which \eqref{e:distribution} holds with $\operatorname{supp}\psi_j$ in place of $K$. We choose $k_j\le k$ for all $j$ if the order of $u$ is at most $k$. By the product rule
\[
|u(\psi_j\varphi)|\le C_j\|\psi_j\varphi\|_{k_j}\le2^{k_j}C_j\max_{|\alpha+\beta|\le k_j}\,\sup|\partial^\beta\psi_j\,\partial^\alpha\varphi| .
\]
Let $\rho_\alpha$ be the sum of the functions $2^{j+k_j}C_j|\partial^\beta\psi_j|$ over all $j$ and $\beta$ with $|\alpha+\beta|\le k_j$. In a neighbourhood of a compact set only finitely many $j$ contribute to these sums. So the functions $\rho_\alpha$ are continuous, and only finitely many of them do not vanish on the compact set. We get $|u(\psi_j\varphi)|\le2^{-j}M$, where $M$ is the right-hand side of \eqref{e:oneestimate}. Since $u(\varphi)=\sum_ju(\psi_j\varphi)$ is a finite sum, \eqref{e:oneestimate} follows.
\end{proof}

A distribution of finite order is defined for more functions than the test functions.

\begin{theorem}\label{t:finiteorder}\tagat{000G}\nobreak 
Let $u$ be a distribution of order at most $k$ on $X$. There is exactly one linear form $U$ on $C_c^k(X)$ that agrees with $u$ on $C_c^\infty(X)$ and has the following property: for every compact set $K\subset X$ there is a number $C$ with $|U(\varphi)|\le C\|\varphi\|_k$ for all $\varphi\in C_c^k(X)$ with support in $K$. In particular, the distributions of order $0$ on $X$ are the measures on $X$.
\end{theorem}

\begin{proof}
Let $\rho$ be a nonnegative test function on $\mathbb R^n$ with $\int\rho\,dx=1$ and $\rho(x)=0$ for $|x|\ge1$, and let $\rho_\eps(x)=\eps^{-n}\rho(x/\eps)$. Let $\varphi\in C_c^k(X)$ have its support in $K$. We choose $\eps_0>0$ such that the set $L$ of all $x$ with $\operatorname{dist}(x,K)\le\eps_0$ is a compact subset of $X$. For $\eps\le\eps_0$ we have $\varphi*\rho_\eps\in C_c^\infty(L)$. For $|\alpha|\le k$ the functions $\partial^\alpha(\varphi*\rho_\eps)=(\partial^\alpha\varphi)*\rho_\eps$ converge uniformly to $\partial^\alpha\varphi$, because $\partial^\alpha\varphi$ is uniformly continuous. So $U(\varphi)$ must be the limit of $u(\varphi*\rho_\eps)$ for $\eps\to0$. By \eqref{e:distribution} for the set $L$ this limit exists. We define $U(\varphi)$ as this limit. Then $U$ is linear, and $|U(\varphi)|\le C\|\varphi\|_k$ with the constant $C$ for $L$, because $\|\varphi*\rho_\eps\|_k\le\|\varphi\|_k$. If $\varphi$ is a test function, then $\|\varphi*\rho_\eps-\varphi\|_k\to0$ and $U(\varphi)=u(\varphi)$. Let $k=0$, and let $\psi_1,\psi_2,\dots$ be a partition of unity on $X$ as in Theorem~\ref{t:partition}. For every $j$ the linear form $\varphi\mapsto U(\psi_j\varphi)$ is bounded on the space of the continuous functions on $X$ that vanish at infinity, with the maximum norm. By the theorem of Riesz it is given by a complex measure $\mu_j$, and $|\mu_j|(X\setminus\operatorname{supp}\psi_j)=0$. So $\mu=\sum_j\mu_j$ is a measure on $X$, and $U(\varphi)=\sum_jU(\psi_j\varphi)=\int\varphi\,d\mu$ for all $\varphi\in C_c^0(X)$.
\end{proof}

\begin{theorem}\label{t:parameters}\tagat{0JZ6}\nobreak 
Let $X\subseteq\mathbb R^n$ and $Y\subseteq\mathbb R^m$ be open and $u\in\mathcal D'(X)$. Let $\Phi\in C^\infty(X\times Y)$, and suppose that every point of $Y$ has a neighbourhood $Y_0\subseteq Y$ for which there is a compact set $K\subset X$ with $\Phi(x,y)=0$ for $y\in Y_0$ and $x\notin K$. Then $y\mapsto u(\Phi(\cdot,y))$ is a smooth function on $Y$, and
\[
\partial_y^\alpha\,u(\Phi(\cdot,y))=u(\partial_y^\alpha\Phi(\cdot,y))
\]
for all $\alpha$. If the support of $\Phi$ is a compact subset of $X\times Y$, then
\[
\int u(\Phi(\cdot,y))\,dy=u\Bigl(\int\Phi(\cdot,y)\,dy\Bigr).
\]
\end{theorem}

\begin{proof}
Let $y\in Y$, and let $Y_0$ be a compact ball around $y$ that has a set $K$ as in the assumption. All derivatives of $\Phi$ are uniformly continuous on $K\times Y_0$. Hence, for $t\to0$, the functions $\Phi(\cdot,y+te_j)-\Phi(\cdot,y)$ and
\[
\frac{\Phi(\cdot,y+te_j)-\Phi(\cdot,y)}t-\partial_{y_j}\Phi(\cdot,y)
\]
converge uniformly to $0$ together with all derivatives with respect to $x$. By \eqref{e:distribution} the function $u(\Phi(\cdot,y))$ has the partial derivatives $u(\partial_{y_j}\Phi(\cdot,y))$. In the same way we see that these are continuous, and the first statement follows by induction. If $\Phi$ has compact support, then the Riemann sums $h^m\sum_{g\in\mathbb Z^m}\Phi(\cdot,hg)$ converge for $h\to0$ uniformly to $\int\Phi(\cdot,y)\,dy$, together with all derivatives. The values of $u$ at these sums are Riemann sums of the integral of the continuous function $u(\Phi(\cdot,y))$.
\end{proof}

It is not enough that every function $\Phi(\cdot,y)$ has compact support. For example, let $\chi\in C_c^\infty(\mathbb R)$ with $\int\chi\,dx=1$, and let $\Phi(x,y)=\chi(x-1/y)$ for $y>0$ and $\Phi(x,y)=0$ for $y\le0$. Then $\Phi\in C^\infty(\mathbb R^2)$. But for $u=1$ the function $u(\Phi(\cdot,y))$ is $1$ for $y>0$ and $0$ for $y\le0$.

\subsection*{Distributions are local}

Let $Y\subseteq X$ be open. The \emph{restriction}\index{restriction of a distribution} of a distribution $u$ on $X$ to $Y$ is the distribution $u|_Y$ on $Y$ with $u|_Y(\varphi)=u(\varphi)$ for $\varphi\in C_c^\infty(Y)$. For functions and measures this is the usual restriction.

\begin{theorem}\label{t:gluing}\tagat{003F}\index{gluing of distributions}\nobreak 
Let $(X_a)$ be a family of open subsets of $\mathbb R^n$ with the union $X$. For every $a$ let $u_a$ be a distribution on $X_a$, such that $u_a$ and $u_b$ have the same restriction to $X_a\cap X_b$ for all $a$ and $b$. There is exactly one distribution $u$ on $X$ with $u|_{X_a}=u_a$ for all $a$. If the order of all $u_a$ is at most $k$, then the order of $u$ is at most $k$.
\end{theorem}

\begin{proof}
By Theorem~\ref{t:partition} there are functions $\psi_1,\psi_2,\dots\in C_c^\infty(X)$ whose supports form a locally finite family in $X$, with $\sum\psi_j=1$, such that $\operatorname{supp}\psi_j$ is contained in one of the sets, $X_{a(j)}$. If $u$ has the required property, then
\begin{equation}\label{e:gluing}
u(\varphi)=\sum_ju_{a(j)}(\psi_j\varphi)\qquad(\varphi\in C_c^\infty(X)),
\end{equation}
and this is a finite sum. So there is at most one such $u$. We define $u$ by \eqref{e:gluing}. Let $K\subset X$ be compact. Only finitely many $\psi_j$ do not vanish on $K$. If $\varphi\in C_c^\infty(K)$, then the support of $\psi_j\varphi$ is contained in the compact subset $\operatorname{supp}\psi_j$ of $X_{a(j)}$, and $\|\psi_j\varphi\|_k\le2^k\|\psi_j\|_k\|\varphi\|_k$. So $u$ is a distribution, and its order is at most $k$ if this is true for all $u_a$. If $\varphi\in C_c^\infty(X_a)$, then $\psi_j\varphi\in C_c^\infty(X_a\cap X_{a(j)})$. Therefore $u_{a(j)}(\psi_j\varphi)=u_a(\psi_j\varphi)$, and the sum in \eqref{e:gluing} is $u_a(\varphi)$.
\end{proof}

In particular, a distribution is $0$ if every point has a neighbourhood in which it is $0$. A distribution is a smooth function if every point has a neighbourhood in which it is a smooth function.

\subsection*{Extension to a larger open set}

\begin{theorem}\label{t:extendible}\tagat{0JZ7}\nobreak 
Let $Y\subseteq X$ be open subsets of $\mathbb R^n$ and $u\in\mathcal D'(Y)$. There is a distribution $v$ on $X$ with $v|_Y=u$ if and only if for every compact set $K\subset X$ there are numbers $C$ and $k$ such that
\begin{equation}\label{e:extendible}
|u(\varphi)|\le C\,\|\varphi\|_k\qquad(\varphi\in C_c^\infty(Y),\ \operatorname{supp}\varphi\subseteq K).
\end{equation}
If the same $k$ is possible for all $K$, then there is such a distribution $v$ whose order is at most $k$.
\end{theorem}

\begin{proof}
The condition is necessary by \eqref{e:distribution} for $v$. Let it be satisfied. We take functions $\psi_1,\psi_2,\dots\in C_c^\infty(X)$ whose supports $K_j$ form a locally finite family in $X$, with $\sum\psi_j=1$. Let $C_j$ and $k_j$ be numbers for which \eqref{e:extendible} holds with $K=K_j$. By the theorem of Hahn and Banach there is a linear form $v_j$ on $C_c^\infty(K_j)$ with $|v_j(\varphi)|\le C_j\|\varphi\|_{k_j}$ that agrees with $u$ on the subspace of the functions whose support is contained in $Y$. Let
\[
v(\varphi)=\sum_jv_j(\psi_j\varphi)\qquad(\varphi\in C_c^\infty(X)).
\]
As in the proof of Theorem~\ref{t:gluing} we see that $v$ is a distribution, of order at most $k$ if $k_j\le k$ for all $j$. For $\varphi\in C_c^\infty(Y)$ we have $v(\varphi)=\sum u(\psi_j\varphi)=u(\varphi)$.
\end{proof}

For measures, and so for locally integrable functions, we get a simple condition. If the measure is positive, then this condition is also necessary.

\begin{theorem}\label{t:measureextension}\tagat{0JZ8}\nobreak 
Let $Y\subseteq X$ be open subsets of $\mathbb R^n$ with $Y\ne\mathbb R^n$, and let $d(x)$ be the Euclidean distance from $x$ to $\mathbb R^n\setminus Y$. Let $\mu$ be a measure on $Y$, and for a compact set $K\subset X$ and $k\ge0$ let
\[
I_k(K)=\int_{K\cap Y}d(x)^k\,d|\mu|(x) .
\]
\begin{enumerate}
\item[(a)] If for every compact set $K\subset X$ there is a $k$ with $I_k(K)<\infty$, then $\mu$ is the restriction of a distribution on $X$. If $I_k(K)<\infty$ with the same $k$ for all $K$, then there is such a distribution of order at most $k$.
\item[(b)] If $\mu$ is positive and the restriction of a distribution $v$ on $X$, then for every compact set $K\subset X$ there is a $k$ with $I_k(K)<\infty$. If the order of $v$ is at most $k$, then $I_k(K)<\infty$ for all $K$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $\varphi\in C_c^\infty(Y)$ have its support in $K$, let $x\in Y$, and let $z\in\mathbb R^n\setminus Y$ be a point with $|x-z|=d(x)$. The function $h(t)=\varphi(z+t(x-z))$ vanishes near $t=0$. By Taylor's formula $|h(1)|\le\sup|h^{(k)}|$. This gives $|\varphi(x)|\le n^kd(x)^k\|\varphi\|_k$, because $h^{(k)}$ is a sum of $n^k$ terms, each with an absolute value of at most $|x-z|^k\|\varphi\|_k$. Hence $|\int\varphi\,d\mu|\le n^kI_k(K)\|\varphi\|_k$, and we can apply Theorem~\ref{t:extendible}.

(b) Let $K\subset X$ be compact, and let $\chi\in C_c^\infty(X)$ with $0\le\chi\le1$ and $\chi=1$ on $K$. Let $L=\operatorname{supp}\chi$, and let $C$ and $k$ be numbers with $|v(\varphi)|\le C\|\varphi\|_k$ for $\varphi\in C_c^\infty(L)$. We use the function $s$ of Lemma~\ref{l:flat} and the function $\delta\in C^\infty(Y)$ of Corollary~\ref{c:regdist} for the closed set $\mathbb R^n\setminus Y$. For $\eps>0$ let
\[
g_\eps(t)=t^k\,s(t/\eps-1),\qquad\varphi_\eps(x)=\chi(x)\,g_\eps(\delta(x))\quad(x\in Y).
\]
The support of $\varphi_\eps$ is contained in the set of all $x\in L$ with $d(x)\ge\eps/2$. This is a compact subset of $Y$, so $\varphi_\eps\in C_c^\infty(Y)$. The function $g_1$ vanishes for $t\le1$ and is equal to $t^k$ for $t\ge2$. Therefore $|g_1^{(j)}(t)|\le At^{k-j}$ for $t>0$ and $j\le k$ with some number $A$. Since $g_\eps(t)=\eps^kg_1(t/\eps)$, the same inequality holds for all $g_\eps$. By the chain rule a derivative $\partial^\alpha(g_\eps\circ\delta)$ with $1\le|\alpha|\le k$ is a sum of terms
\[
g_\eps^{(j)}(\delta)\,\partial^{\alpha_1}\delta\cdots\partial^{\alpha_j}\delta,\qquad\alpha_1+\cdots+\alpha_j=\alpha,\quad|\alpha_i|\ge1 .
\]
By Corollary~\ref{c:regdist} each of them is bounded by a constant times $d^{k-j}d^{j-|\alpha|}=d^{k-|\alpha|}$, and this is bounded on $L$. So $\|\varphi_\eps\|_k$ has a bound $C'$ that does not depend on $\eps$. The functions $\varphi_\eps$ are nonnegative and converge pointwise to $\chi\delta^k$ on $Y$. By Fatou's lemma
\[
\int_{K\cap Y}\delta^k\,d\mu\le\liminf_{\eps\to0}\int\varphi_\eps\,d\mu=\liminf_{\eps\to0}v(\varphi_\eps)\le CC' .
\]
Since $\delta\ge\frac23d$, the number $I_k(K)$ is finite.
\end{proof}

\begin{example}\label{x:extension}\tagat{0JZ9}\nobreak 
Let $Y=\mathbb R^n\setminus\{0\}$ and $X=\mathbb R^n$. For real $c$ the function $|x|^{-c}$ on $Y$ is the restriction of a distribution on $\mathbb R^n$. There is one of order at most $k$ if and only if $k>c-n$. The function $\exp(1/|x|)$ is not the restriction of a distribution on $\mathbb R^n$.

If the function is not positive, then the condition of Theorem~\ref{t:measureextension} is not necessary, because positive and negative values can cancel each other. For example, let $Y=(0,\infty)$, $X=\mathbb R$ and
\[
f(x)=x^{-2}e^{1/x}\exp(ie^{1/x})=i\,\frac d{dx}\exp(ie^{1/x}) .
\]
For $\varphi\in C_c^\infty(Y)$ we have $\int f\varphi\,dx=-i\int_0^\infty\exp(ie^{1/x})\varphi'(x)\,dx$. So $f$ is the restriction of a distribution of order at most $1$ on $\mathbb R$. It is not the restriction of a distribution of order $0$. For $k=0$ the condition is necessary for every measure $\mu$ on $Y$: by Theorem~\ref{t:finiteorder} an extension of order $0$ is a measure $\nu$ on $X$, and $I_0(K)=|\nu|(K\cap Y)<\infty$.
\end{example}

Let $a_1,a_2,\dots$ be different points of $Y$ that converge to a point $a\in X\setminus Y$. The distribution $\varphi\mapsto\sum_j\partial_1^j\varphi(a_j)$ on $Y$ is not the restriction of a distribution on $X$, even if we add an arbitrary measure on $Y$. For by Example~\ref{x:pointorder} the inequality \eqref{e:extendible} is not true for any $k$ if $K$ is a neighbourhood of $a$.

On the other hand, let $u\in\mathcal D'(Y)$, and let $A\subset Y$ be closed in $X$. Then there is a distribution $v$ on $X$ that agrees with $u$ in a neighbourhood of $A$. By Theorem~\ref{t:separation} there is a function $\chi\in C^\infty(X)$ that is $1$ in a neighbourhood of $A$ and $0$ in a neighbourhood of $X\setminus Y$, and we can take $v(\varphi)=u(\chi\varphi)$.

\subsection*{Notes}

Schwartz defined distributions in 1945 by condition (b) of Theorem~\ref{t:continuity} \cite[D\'efinition 2]{Sch45}. The idea to study differential equations by duality had led Sobolev near to this theory before \cite[p.~52--53]{HorI}. The definition by the inequality \eqref{e:distribution}, Theorems \ref{t:finiteorder} and \ref{t:gluing} and the first part of Theorem~\ref{t:parameters} are in \cite[2.1.1, 2.1.6, 2.2.4 and 2.1.3]{HorI}. Condition (d) of Theorem~\ref{t:continuity} is \cite[Theorem 2.1.5]{HorI}; Hörmander took this form of the estimate from a paper of G\aa rding and Lions. It says that $u$ is continuous for the topology on $C_c^\infty(X)$ that is defined by the seminorms on the right-hand side of \eqref{e:oneestimate}. Theorem~\ref{t:extendible} is in a lecture of Malgrange \cite[p.~21-04]{Mal60}, which presents a part of a paper of {\L}ojasiewicz \cite{Loj59}. The inequality in the proof of Theorem~\ref{t:measureextension}(a) is stated there too. For functions on an interval part (a) is \cite[Exercise~3.1.4]{HorI}. Dang gives a condition for the existence of an extension in terms of the growth of $u(\varphi)$ when the support of $\varphi$ comes near the boundary \cite[Theorem~1.1]{Dan14}. If the measure is positive, then it follows from this theorem, and also from Theorem~\ref{t:extendible}, that $I_k(K)$ is finite for some $k$. We do not know a source for the statement in Theorem~\ref{t:measureextension}(b) that $k$ can be the order of $v$. For the functions $x^b$ and $e^{1/x}$ on $(0,\infty)$ the question is answered in \cite[Exercises 2.1 and 2.2]{HorI}. For functions in place of measures it belongs to a paper of P.~Dierolf \cite{Die86}. There is also an analogous theorem on tempered distributions: if $f$ is locally integrable on $\mathbb R^n$ and $|f|$ is a tempered distribution, then the integral of $|f(x)|(1+|x|^2)^{-k}$ is finite for some $k$; see \cite[p.~137--138]{KP91} and the paper of Szmydt that is cited there.

\section{Limits of distributions}\label{s:testtopology}

In this section we study convergence in the spaces $C_c^\infty(X)$ and $\mathcal D'(X)$. The main results are easy to state for sequences. A pointwise limit of a sequence of distributions is a distribution, and the convergence is uniform on bounded sets of test functions. Every bounded sequence of distributions has a convergent subsequence, and every distribution is the limit of a sequence of test functions. Finally, every linear form on $\mathcal D'(X)$ that respects limits of sequences is given by a test function. We also describe the topology of $C_c^\infty(X)$, but for most purposes it is enough to know its bounded sets and its convergent sequences.

\subsection*{Smooth functions}

Let $X\subseteq\mathbb R^n$ be open. We define the topology of $C^\infty(X)$ by the seminorms
\[
\|f\|_{k,K}=\max_{|\alpha|\le k}\,\sup_{x\in K}|\partial^\alpha f(x)|
\]
for all $k\ge0$ and all compact sets $K\subset X$. So $f_j\to f$ in $C^\infty(X)$ means that $\partial^\alpha f_j\to\partial^\alpha f$ uniformly on compact sets for all $\alpha$. There are compact sets $K_1\subseteq K_2\subseteq\cdots$ in $X$ such that every compact subset of $X$ is contained in one of them. Therefore countably many seminorms are enough, and $C^\infty(X)$ is metrizable. For a compact set $K\subset\mathbb R^n$ the space $C_c^\infty(K)$ of the test functions with support in $K$ is a closed subspace of $C^\infty(\mathbb R^n)$, and its topology is defined by the norms $\|\cdot\|_k$. A subset of one of these spaces is \emph{bounded}\index{bounded set of test functions} if every seminorm is bounded on it.

\begin{theorem}\label{t:testspaces}\tagat{0002}\nobreak 
The spaces $C^\infty(X)$ and $C_c^\infty(K)$ are complete and separable. Every bounded sequence in one of these spaces has a convergent subsequence. So a subset is relatively compact if and only if it is bounded.
\end{theorem}

\begin{proof}
It is enough to consider $C^\infty(X)$. Let $(f_j)$ be a Cauchy sequence. Then $\partial^\alpha f_j$ converges to a continuous function $g_\alpha$ for every $\alpha$, uniformly on compact sets. If we pass to the limit in
\[
\partial^\alpha f_j(x+te_i)-\partial^\alpha f_j(x)=\int_0^t\partial_i\partial^\alpha f_j(x+se_i)\,ds ,
\]
where $t$ is small, then we see that $g_\alpha$ has the continuous partial derivatives $g_{\alpha+e_i}$. So $g_0\in C^\infty(X)$, $\partial^\alpha g_0=g_\alpha$, and $f_j\to g_0$.

Let $(f_j)$ be a bounded sequence. For every $\alpha$ the first derivatives of the functions $\partial^\alpha f_j$ are bounded on every compact set, uniformly in $j$. So the functions $\partial^\alpha f_j$ are bounded and equicontinuous on every compact subset. By the theorem of Arzel\`a and Ascoli and the choice of a diagonal sequence there is a subsequence for which $\partial^\alpha f_j$ converges uniformly on all sets $K_i$ for all $\alpha$. It converges in $C^\infty(X)$. The last statement follows, because the space is metrizable.

The map $f\mapsto(\partial^\alpha f|_{K_i})_{\alpha,i}$ is a homeomorphism of $C^\infty(X)$ onto a subspace of a countable product of the spaces $C(K_i)$. These are metrizable and separable. So the product has these properties too, and all its subspaces are separable.
\end{proof}

\subsection*{The topology of $C_c^\infty(X)$}

We call a seminorm $p$ on $C_c^\infty(X)$ \emph{continuous} if for every compact set $K\subset X$ there are numbers $C$ and $k$ with $p(\varphi)\le C\|\varphi\|_k$ for $\varphi\in C_c^\infty(K)$. The topology of $C_c^\infty(X)$ is the locally convex topology that is defined by all these seminorms. Let $\rho_\alpha:X\to[0,\infty)$ be continuous functions for all multi-indices $\alpha$ such that on every compact subset of $X$ only finitely many of them are not identically $0$. Then
\begin{equation}\label{e:testseminorm}
p(\varphi)=\max_\alpha\,\sup_x\rho_\alpha(x)|\partial^\alpha\varphi(x)|
\end{equation}
is a continuous seminorm. The proof of Theorem~\ref{t:continuity} shows that every continuous seminorm is bounded by one of this form. For the proof only uses that $|u(\varphi)|\le\sum|u(\psi_j\varphi)|$, and a seminorm has the same property. So the seminorms \eqref{e:testseminorm} define the topology. It is a Hausdorff topology, because $\|\cdot\|_0$ is a continuous seminorm.

We can also describe the neighbourhoods of $0$. A convex set $V\subseteq C_c^\infty(X)$ is a neighbourhood of $0$ if and only if $V\cap C_c^\infty(K)$ is a neighbourhood of $0$ in $C_c^\infty(K)$ for every compact set $K\subset X$. It is clear that this condition is necessary. Let it be satisfied, and let $W$ be the intersection of the sets $\lambda V$ for all $\lambda\in\mathbb C$ with $|\lambda|=1$. For every $K$ there are $k$ and $\eps>0$ such that $W$ contains all $\varphi\in C_c^\infty(K)$ with $\|\varphi\|_k\le\eps$. So $q(\varphi)=\inf\{t>0:\varphi\in tW\}$ is a continuous seminorm, and $q(\varphi)<1$ implies $\varphi\in W\subseteq V$.

Let $\varnothing=K_0\subseteq K_1\subseteq\cdots$ be compact sets in $X$ such that every compact subset of $X$ is contained in one of them. For integers $L_j\ge0$ and numbers $\delta_j>0$ let $V$ be the set of all $\varphi\in C_c^\infty(X)$ with
\[
|\partial^\alpha\varphi(x)|\le\delta_j\qquad(x\in X\setminus K_j,\ |\alpha|\le L_j,\ j\ge0).
\]
These sets form a basis of the neighbourhoods of $0$. For $V$ is convex, and if $K\subseteq K_i$, then the conditions with $j\ge i$ are true for all $\varphi\in C_c^\infty(K)$. So $V$ is a neighbourhood of $0$. Conversely, let $p$ be the seminorm \eqref{e:testseminorm}. For every $j$ we choose $L_j$ and $\delta_j$ such that $\rho_\alpha=0$ on $K_{j+1}$ for $|\alpha|>L_j$ and $\rho_\alpha\le1/\delta_j$ on $K_{j+1}$ for $|\alpha|\le L_j$. Then $p(\varphi)\le1$ for all $\varphi\in V$, because every $x\in X$ belongs to a set $K_{j+1}\setminus K_j$.

\begin{theorem}\label{t:testtopology}\tagat{004Z}\nobreak 
Let $X\subseteq\mathbb R^n$ be open and not empty.
\begin{enumerate}
\item[(a)] A linear map $T$ from $C_c^\infty(X)$ to a locally convex space is continuous if and only if its restriction to $C_c^\infty(K)$ is continuous for every compact set $K\subset X$. In particular, the distributions on $X$ are the continuous linear forms on $C_c^\infty(X)$.
\item[(b)] The topology of $C_c^\infty(X)$ induces the topology of $C_c^\infty(K)$ for every compact set $K\subset X$.
\item[(c)] A subset $B$ of $C_c^\infty(X)$ is bounded if and only if there is a compact set $K\subset X$ with $B\subset C_c^\infty(K)$ and all norms $\|\cdot\|_k$ are bounded on $B$. Then $B$ is relatively compact.
\item[(d)] A sequence $(\varphi_j)$ converges to $\varphi$ in $C_c^\infty(X)$ if and only if there is a compact set $K\subset X$ such that $\varphi_j,\varphi\in C_c^\infty(K)$ and $\|\varphi_j-\varphi\|_k\to0$ for every $k$.
\item[(e)] $C_c^\infty(X)$ is complete, but it is not metrizable.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) The map $T$ is continuous if and only if $q\circ T$ is a continuous seminorm for every continuous seminorm $q$ on the second space. By definition this is a condition on the restrictions to the spaces $C_c^\infty(K)$. (b) The norms $\|\cdot\|_k$ are continuous seminorms on $C_c^\infty(X)$, and by definition every continuous seminorm is bounded on $C_c^\infty(K)$ by a multiple of one of them.

For the other parts we choose compact sets $K_1\subseteq K_2\subseteq\cdots$ in $X$ such that every compact subset of $X$ is contained in one of them. If $x_j\in X\setminus K_j$ and $c_j\ge0$ for $j\ge1$, then
\[
p(\varphi)=\sup_jc_j|\varphi(x_j)|
\]
is a continuous seminorm on $C_c^\infty(X)$, because only finitely many of the points $x_j$ belong to a given compact set.

(c) Let $B$ be bounded. Then the norms $\|\cdot\|_k$ are bounded on $B$. If there is no set $K$ as in (c), then for every $j$ there are $\varphi_j\in B$ and $x_j\in X\setminus K_j$ with $\varphi_j(x_j)\ne0$. The seminorm $p$ with $c_j=j/|\varphi_j(x_j)|$ is not bounded on $B$, because $p(\varphi_j)\ge j$. This is a contradiction. The converse is clear, and $B$ is relatively compact by Theorem~\ref{t:testspaces}. (d) A convergent sequence and its limit form a bounded set. So (d) follows from (b) and (c).

(e) Let $(\varphi_i)$ be a Cauchy net. For every $\alpha$ the net $\partial^\alpha\varphi_i$ converges uniformly on $X$. As in the proof of Theorem~\ref{t:testspaces} we get a function $\varphi\in C^\infty(X)$ with $\partial^\alpha\varphi_i\to\partial^\alpha\varphi$ uniformly for all $\alpha$. Suppose that the support of $\varphi$ is not a compact subset of $X$. Then there are $x_j\in X\setminus K_j$ with $\varphi(x_j)\ne0$ for all $j$. Let $p$ be the seminorm with $c_j=j/|\varphi(x_j)|$. There is an index $i_0$ with $p(\varphi_i-\varphi_{i_0})\le1$ for $i\ge i_0$. We choose $j\ge2$ with $\varphi_{i_0}(x_j)=0$. Then $c_j|\varphi_i(x_j)|\le1$ for $i\ge i_0$, and in the limit we get $j\le1$. This is a contradiction. So $\varphi\in C_c^\infty(X)$. Now let $p$ be a seminorm \eqref{e:testseminorm} and $\eps>0$. There is an index $i_0$ such that $\rho_\alpha(x)|\partial^\alpha(\varphi_i-\varphi_{i'})(x)|\le\eps$ for all $i,i'\ge i_0$, all $\alpha$ and all $x$. In the limit over $i'$ we get $p(\varphi_i-\varphi)\le\eps$ for $i\ge i_0$.

If the topology is metrizable, then it is defined by a sequence of seminorms $p_1\le p_2\le\cdots$. For every $j$ we choose a function $\varphi_j\in C_c^\infty(X)$ that is not identically $0$ on $X\setminus K_j$, and we multiply it by a positive number such that $p_j(\varphi_j)\le1/j$. Then $\varphi_j\to0$, but the supports are not contained in a compact subset of $X$. This contradicts (d).
\end{proof}

\subsection*{Limits of sequences}

\begin{theorem}\label{t:uniformbound}\tagat{001G}\index{uniform boundedness}\nobreak 
Let $M\subset\mathcal D'(X)$ be a set such that $\{u(\varphi):u\in M\}$ is bounded for every $\varphi\in C_c^\infty(X)$. For every compact set $K\subset X$ there are numbers $C$ and $k$ with
\[
|u(\varphi)|\le C\,\|\varphi\|_k\qquad(u\in M,\ \varphi\in C_c^\infty(K)).
\]
\end{theorem}

\begin{proof}
For $m\ge1$ let $A_m$ be the set of all $\varphi\in C_c^\infty(K)$ with $|u(\varphi)|\le m$ for all $u\in M$. These sets are closed, and their union is $C_c^\infty(K)$. This is a complete metrizable space. So by Baire's theorem one of the sets $A_m$ has an interior point $\varphi_0$. There are $k$ and $\eps>0$ such that $\varphi_0+\varphi\in A_m$ for all $\varphi\in C_c^\infty(K)$ with $\|\varphi\|_k\le\eps$. Then $|u(\varphi)|\le|u(\varphi_0+\varphi)|+|u(\varphi_0)|\le2m$ for these $\varphi$ and all $u\in M$. The inequality holds with $C=2m/\eps$.
\end{proof}

If the order of all $u\in M$ is at most $k$ and $\{u(\varphi):u\in M\}$ is bounded for every $\varphi\in C_c^k(X)$, then the inequality holds with this $k$. The proof is the same, because the space of the functions in $C_c^k(X)$ with support in $K$ is complete for the norm $\|\cdot\|_k$. For example, let $M$ be a set of measures such that $\{\int\varphi\,d\mu:\mu\in M\}$ is bounded for every continuous function $\varphi$ with compact support. Then the numbers $|\mu|(K)$, $\mu\in M$, are bounded for every compact set $K\subset X$.

We call a set $M$ as in this theorem a \emph{bounded} subset of $\mathcal D'(X)$. We say that a sequence $(u_j)$ of distributions converges to $u$ in $\mathcal D'(X)$, and write $u_j\to u$, if $u_j(\varphi)\to u(\varphi)$ for every $\varphi\in C_c^\infty(X)$. We use the same words for families $u_t$ that depend on a real parameter. Convergence is a local property. If the restrictions of the $u_j$ to every set $X_a$ of an open cover of $X$ converge to distributions $v_a$, then the $v_a$ agree on the intersections, and $u_j$ converges to the distribution on $X$ with the restrictions $v_a$ of Theorem~\ref{t:gluing}. For by Theorem~\ref{t:finitepartition} every test function on $X$ is a finite sum of test functions whose supports are contained in sets of the cover.

\begin{theorem}\label{t:limits}\tagat{0JZA}\index{limit of distributions}\nobreak 
Let $u_1,u_2,\dots$ be distributions on $X$.
\begin{enumerate}
\item[(a)] If the limit $u(\varphi)=\lim u_j(\varphi)$ exists for every $\varphi\in C_c^\infty(X)$, then $u$ is a distribution.
\item[(b)] If $u_j\to u$ in $\mathcal D'(X)$, then $u_j$ converges to $u$ uniformly on every bounded subset of $C_c^\infty(X)$. In particular, $u_j(\varphi_j)\to u(\varphi)$ if $\varphi_j\to\varphi$ in $C_c^\infty(X)$.
\item[(c)] If the sequence $(u_j)$ is bounded, then it has a subsequence that converges in $\mathcal D'(X)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) The inequality of Theorem~\ref{t:uniformbound} for the set of all $u_j$ also holds for the limit $u$.

(b) Let $B$ be a bounded subset of $C_c^\infty(X)$. By Theorem~\ref{t:testtopology} there is a compact set $K\subset X$ with $B\subset C_c^\infty(K)$, and $B$ is relatively compact in this space. Let $C$ and $k$ be the numbers of Theorem~\ref{t:uniformbound} for the set of all $u_j-u$. For every $\eps>0$ there are $\chi_1,\dots,\chi_m\in B$ such that every $\varphi\in B$ satisfies $\|\varphi-\chi_i\|_k\le\eps$ for some $i$. Hence
\[
\sup_{\varphi\in B}|u_j(\varphi)-u(\varphi)|\le C\eps+\max_i|u_j(\chi_i)-u(\chi_i)| ,
\]
and the last term converges to $0$. If $\varphi_j\to\varphi$, then the functions $\varphi_j$ form a bounded set. So $u_j(\varphi_j)-u(\varphi_j)\to0$, and $u(\varphi_j)\to u(\varphi)$.

(c) Let $K_1\subseteq K_2\subseteq\cdots$ be compact subsets of $X$ such that every compact subset is contained in one of them. By Theorem~\ref{t:testspaces} the space $C_c^\infty(K_i)$ has a countable dense subset $D_i$. There is a subsequence $(v_j)$ of $(u_j)$ such that $v_j(\chi)$ converges for all $\chi\in\bigcup D_i$. Let $\varphi\in C_c^\infty(K_i)$ and $\eps>0$. We take $C$ and $k$ from Theorem~\ref{t:uniformbound} for $K_i$, and $\chi\in D_i$ with $C\|\varphi-\chi\|_k\le\eps$. Then $|v_j(\varphi)-v_l(\varphi)|\le2\eps+|v_j(\chi)-v_l(\chi)|$. So $v_j(\varphi)$ converges for every $\varphi$, and we can use (a).
\end{proof}

\begin{corollary}\label{c:parameterfamily}\tagat{0JZB}\nobreak 
Let $Y\subseteq\mathbb R^m$ be open, and for $y\in Y$ let $u_y$ be a distribution on $X$ such that $y\mapsto u_y(\varphi)$ is a smooth function on $Y$ for every $\varphi\in C_c^\infty(X)$.
\begin{enumerate}
\item[(a)] For every $\alpha$ and every $y\in Y$ the formula $u_y^{(\alpha)}(\varphi)=\partial_y^\alpha\,u_y(\varphi)$ defines a distribution $u_y^{(\alpha)}$ on $X$. If $K\subset X$ and $L\subset Y$ are compact, then there are numbers $C$ and $k$ with $|u_y^{(\alpha)}(\varphi)|\le C\,\|\varphi\|_k$ for all $y\in L$ and $\varphi\in C_c^\infty(K)$.
\item[(b)] If $\Phi\in C^\infty(X\times Y)$ satisfies the condition of Theorem~\ref{t:parameters}, then $y\mapsto u_y(\Phi(\cdot,y))$ is a smooth function on $Y$. For the unit vectors $e_i$ of $\mathbb R^m$ we have
\[
\partial_{y_i}\,u_y(\Phi(\cdot,y))=u_y^{(e_i)}(\Phi(\cdot,y))+u_y(\partial_{y_i}\Phi(\cdot,y)) .
\]
\end{enumerate}
\end{corollary}

\begin{proof}
(a) For $j\to\infty$ the values of the distributions $j(u_{y+e_i/j}-u_y)$ at $\varphi$ converge to $u_y^{(e_i)}(\varphi)$ for every $\varphi$. So $u_y^{(e_i)}$ is a distribution by Theorem~\ref{t:limits}(a). The functions $y\mapsto u_y^{(e_i)}(\varphi)$ are smooth, and we get the statement for all $\alpha$ by induction. For $y\in L$ the numbers $u_y^{(\alpha)}(\varphi)$ are bounded for every $\varphi$. So the inequality follows from Theorem~\ref{t:uniformbound}.

(b) For $t\to0$, $t\ne0$, let $z=y+te_i$. We have
\[
\frac{u_z(\Phi(\cdot,z))-u_y(\Phi(\cdot,y))}t=u_z\Bigl(\frac{\Phi(\cdot,z)-\Phi(\cdot,y)}t\Bigr)+\frac{u_z-u_y}t(\Phi(\cdot,y)) .
\]
In the first term $u_z\to u_y$ in $\mathcal D'(X)$, and the test functions converge to $\partial_{y_i}\Phi(\cdot,y)$ in $C_c^\infty(X)$, because their supports are contained in a fixed compact set. So this term converges to $u_y(\partial_{y_i}\Phi(\cdot,y))$ by Theorem~\ref{t:limits}(b). The second term converges to $u_y^{(e_i)}(\Phi(\cdot,y))$. This proves the formula. By the same argument $y\mapsto u_y(\Phi(\cdot,y))$ is continuous. Both terms on the right-hand side of the formula are functions of the same kind, so they are continuous too, and by induction all partial derivatives exist and are continuous.
\end{proof}

The same is true for a product $Y$ of intervals that contain some of their endpoints, if we take one-sided derivatives there.

\begin{example}\label{x:limits}\tagat{0JZC}\nobreak 
Let $\delta$ be the point mass at $0$, that is, $\delta(\varphi)=\varphi(0)$.

(1) Let $v$ be an integrable function on $\mathbb R^n$ and $v_\eps(x)=\eps^{-n}v(x/\eps)$. For $\eps\to0$ we have $v_\eps\to c\,\delta$ with $c=\int v\,dx$, because $\int v_\eps\varphi\,dx=\int v(x)\varphi(\eps x)\,dx\to c\,\varphi(0)$ by dominated convergence.

(2) For every $N$ the functions $t^Ne^{itx}$ on $\mathbb R$ converge to $0$ in $\mathcal D'(\mathbb R)$ for $t\to\infty$. For if we integrate by parts $m$ times, then we get
\[
\int t^Ne^{itx}\varphi(x)\,dx=i^m\,t^{N-m}\int e^{itx}\varphi^{(m)}(x)\,dx .
\]

(3) For $t\to\infty$ we have $t^{1/2}e^{itx^2}\to\sqrt\pi\,e^{i\pi/4}\,\delta$. For the function $F(x)=\int_{-\infty}^xe^{iy^2}\,dy$ is bounded, $F(x)\to0$ for $x\to-\infty$ and $F(x)\to\sqrt\pi\,e^{i\pi/4}$ for $x\to\infty$. Therefore
\[
\int t^{1/2}e^{itx^2}\varphi(x)\,dx=-\int F(t^{1/2}x)\varphi'(x)\,dx\to-\sqrt\pi\,e^{i\pi/4}\int_0^\infty\varphi'(x)\,dx ,
\]
and the last integral is $-\varphi(0)$.

(4) For $\eps\to0$, $\eps>0$, the functions $1/(x\pm i\eps)$ on $\mathbb R$ converge to $u\mp i\pi\delta$, where $u$ is the principal value of $1/x$ in Example~\ref{x:principalvalue}. For
\[
\frac1{x\pm i\eps}=\frac x{x^2+\eps^2}\mp\frac{i\eps}{x^2+\eps^2} .
\]
The second term converges to $\mp i\pi\delta$ by (1). The integral of $x\varphi(x)/(x^2+\eps^2)$ is the integral of $\frac{x^2}{x^2+\eps^2}\cdot\frac{\varphi(x)-\varphi(-x)}x$ over $(0,\infty)$, and it converges to $u(\varphi)$.

(5) For $t\to\infty$ we have $\sin(tx)/x\to\pi\delta$. This is proved like (3), with $F(x)=\int_{-\infty}^x\frac{\sin y}y\,dy$, because $F(tx)$ is a primitive of $\sin(tx)/x$ and the integral of $\frac{\sin y}y$ over $\mathbb R$ is $\pi$. Let $u$ be the principal value of $1/x$ again. Then $\cos(tx)u$ converges to $0$, because $(\varphi(x)-\varphi(-x))/x$ is integrable on $(0,\infty)$ for every test function $\varphi$. So
\[
e^{itx}u\to i\pi\delta,\qquad e^{-itx}u\to-i\pi\delta\qquad(t\to\infty).
\]
If we integrate by parts, then we get the limits of other functions with a singularity at $0$, for example $t^2|x|\cos(tx)\to-2\delta$ and $te^{itx}\log|x|\to-\pi\delta$.
\end{example}

The \emph{weak topology}\index{topology of D'(X)@topology of $\mathcal D'(X)$!weak@weak} of $\mathcal D'(X)$ is defined by the seminorms $u\mapsto|u(\varphi)|$ with $\varphi\in C_c^\infty(X)$, and the \emph{strong topology}\index{topology of D'(X)@topology of $\mathcal D'(X)$!strong@strong} by the seminorms $u\mapsto\sup_{\varphi\in B}|u(\varphi)|$ with bounded sets $B\subset C_c^\infty(X)$. By Theorem~\ref{t:limits} they have the same convergent sequences. The difference between them is small in other respects too.

\begin{theorem}\label{t:strongtopology}\tagat{0JZD}\nobreak 
The weak and the strong topology of $\mathcal D'(X)$ have the same bounded sets, and they induce the same topology on every bounded set. Every bounded set is relatively compact for both topologies. For the strong topology $\mathcal D'(X)$ is complete.
\end{theorem}

\begin{proof}
Let $M$ be bounded for the weak topology, and let $B\subset C_c^\infty(X)$ be bounded. Then $B\subset C_c^\infty(K)$ for a compact set $K\subset X$. Let $C$ and $k$ be the numbers of Theorem~\ref{t:uniformbound}. Then $\sup_{\varphi\in B}|u(\varphi)|\le C\sup_{\varphi\in B}\|\varphi\|_k$ for all $u\in M$. So $M$ is bounded for the strong topology. As in the proof of Theorem~\ref{t:limits}(b) there are for every $\eps>0$ finitely many functions $\chi_i\in B$ with
\[
\sup_{\varphi\in B}|u(\varphi)-v(\varphi)|\le2C\eps+\max_i|u(\chi_i)-v(\chi_i)|\qquad(u,v\in M).
\]
This proves the second statement. By Tychonoff's theorem $M$ is relatively compact in the space of all functions $C_c^\infty(X)\to\mathbb C$ with the topology of pointwise convergence. The functions in the closure of $M$ are linear and satisfy the inequality of Theorem~\ref{t:uniformbound} with the same numbers $C$ and $k$. So they are distributions, and they form a bounded set. Therefore $M$ is relatively compact for the weak topology, and also for the strong one.

A Cauchy net for the strong topology converges uniformly on every bounded subset of $C_c^\infty(X)$. The limit $u$ is a linear form that is bounded on bounded sets. By Theorem~\ref{t:continuity} it is a distribution.
\end{proof}

For nets the statement of Theorem~\ref{t:limits}(a) is not true. For every linear form $u$ on $C_c^\infty(X)$, continuous or not, and all $\varphi_1,\dots,\varphi_m\in C_c^\infty(X)$ there is a function $f\in C_c^\infty(X)$ with
\begin{equation}\label{e:interpolation}
\int f\varphi_j\,dx=u(\varphi_j)\qquad(j=1,\dots,m).
\end{equation}
Otherwise there would be numbers $c_1,\dots,c_m$ such that $\sum c_ju(\varphi_j)\ne0$ and $\int f\sum c_j\varphi_j\,dx=0$ for all functions $f\in C_c^\infty(X)$. But the second condition says that $\sum c_j\varphi_j=0$. So every linear form on $C_c^\infty(X)$ is the pointwise limit of a net of test functions. If $X$ is not empty, then there are linear forms that are not distributions. For let $\varphi_1,\varphi_2,\dots\in C_c^\infty(X)$ be linearly independent functions with $\varphi_j\to0$. We can include them in a basis of the vector space $C_c^\infty(X)$, and so there is a linear form $u$ with $u(\varphi_j)=1$ for all $j$. Hence $\mathcal D'(X)$ is not complete for the weak topology.

\subsection*{Density and duality}

\begin{theorem}\label{t:testdense}\tagat{0JZE}\nobreak 
For every distribution $u$ on $X$ there is a sequence of functions $f_j\in C_c^\infty(X)$ with $f_j\to u$ in $\mathcal D'(X)$.
\end{theorem}

\begin{proof}
Let $K_1\subseteq K_2\subseteq\cdots$ be compact subsets of $X$ such that every compact subset of $X$ is contained in the interior of one of them. We choose $\chi_j\in C_c^\infty(X)$ with $\chi_j=1$ on $K_j$, and nonnegative test functions $\rho_j$ on $\mathbb R^n$ with $\int\rho_j\,dx=1$ and $\rho_j(x)=0$ for $|x|\ge\eps_j$. Here $\eps_j\to0$, and $\eps_j$ is less than the distance from $\operatorname{supp}\chi_j$ to $\mathbb R^n\setminus X$. Let
\[
f_j(y)=u\bigl(\chi_j\,\rho_j(y-\cdot)\bigr)\qquad(y\in\mathbb R^n).
\]
By Theorem~\ref{t:parameters} this is a smooth function. It vanishes if the distance from $y$ to $\operatorname{supp}\chi_j$ is at least $\eps_j$. So $f_j\in C_c^\infty(X)$. For $\varphi\in C_c^\infty(X)$ the second part of Theorem~\ref{t:parameters} gives
\[
\int f_j\varphi\,dy=u(\chi_j\varphi_j),\qquad\varphi_j(x)=\int\rho_j(y-x)\varphi(y)\,dy .
\]
We have $\partial^\alpha\varphi_j(x)=\int\rho_j(z)\,\partial^\alpha\varphi(x+z)\,dz$. So $\varphi_j\to\varphi$ uniformly with all derivatives. For large $j$ the support of $\varphi_j$ is contained in a fixed compact subset of $X$ and in $K_j$. Then $\chi_j\varphi_j=\varphi_j$, and $u(\varphi_j)\to u(\varphi)$.
\end{proof}

\begin{theorem}\label{t:testduality}\tagat{000R}\nobreak 
Let $L$ be a linear form on $\mathcal D'(X)$ such that $L(u_j)\to0$ for every sequence with $u_j\to0$ in $\mathcal D'(X)$. There is exactly one $\varphi\in C_c^\infty(X)$ with
\[
L(u)=u(\varphi)\qquad(u\in\mathcal D'(X)).
\]
In particular, these are the linear forms on $\mathcal D'(X)$ that are continuous for the weak topology, and also those that are continuous for the strong topology.
\end{theorem}

\begin{proof}
For $x\in X$ and a multi-index $\alpha$ let $\delta_x^\alpha$ be the distribution $\psi\mapsto\partial^\alpha\psi(x)$. If $x_j\to x$, then $\delta_{x_j}^\alpha\to\delta_x^\alpha$. If $t_j\to0$, $t_j\ne0$, then $(\delta_{x+t_je_i}^\alpha-\delta_x^\alpha)/t_j\to\delta_x^{\alpha+e_i}$. So the function $x\mapsto L(\delta_x^\alpha)$ is continuous and has the partial derivatives $L(\delta_x^{\alpha+e_i})$. Hence $\varphi(x)=L(\delta_x^0)$ is a smooth function on $X$.

If the support of $\varphi$ is not a compact subset of $X$, then there are points $x_j$ with $\varphi(x_j)\ne0$ such that every compact subset of $X$ contains only finitely many of them. Then $u_j=\varphi(x_j)^{-1}\delta_{x_j}^0$ converges to $0$ in $\mathcal D'(X)$, but $L(u_j)=1$. This is a contradiction. So $\varphi\in C_c^\infty(X)$.

Let $f\in C_c^\infty(X)$. For $h\to0$ the measures $h^n\sum f(hg)\delta_{hg}^0$, where $g$ runs through the points of $\mathbb Z^n$ with $hg\in X$, converge to $f$ in $\mathcal D'(X)$. If we apply $L$, then we get $L(f)=\int f\varphi\,dx$. So the two sides of the equation in the theorem agree on test functions. By Theorem~\ref{t:testdense} every $u\in\mathcal D'(X)$ is the limit of a sequence of test functions, and both sides respect such limits. The function $\varphi$ is unique, because $\varphi(x)=L(\delta_x^0)$. By Theorem~\ref{t:limits} a linear form that is continuous for the weak or for the strong topology satisfies the assumption.
\end{proof}

So each of the spaces $C_c^\infty(X)$ and $\mathcal D'(X)$ is the space of the continuous linear forms on the other one. The topology of $C_c^\infty(X)$ is the topology of uniform convergence on the bounded subsets of $\mathcal D'(X)$. For if $M\subset\mathcal D'(X)$ is bounded, then $p(\varphi)=\sup_{u\in M}|u(\varphi)|$ is a continuous seminorm by Theorem~\ref{t:uniformbound}. Conversely, every continuous seminorm $p$ has this form by the theorem of Hahn and Banach, if we take for $M$ the set of all linear forms $u$ with $|u|\le p$.

\subsection*{Notes}

The topology of $C_c^\infty(X)$ is the finest locally convex topology for which the inclusions of the spaces $C_c^\infty(K)$ are continuous. Such inductive limits were studied by Dieudonn\'e and Schwartz. The explicit seminorms \eqref{e:testseminorm} are in a paper of G\aa rding and Lions; Hörmander uses them in order to avoid the general theory \cite[p.~53]{HorI}. The parts (a) to (d) of Theorem~\ref{t:testtopology} are also in \cite[Theorems 6.5 and 6.6]{Rud91}. Theorem~\ref{t:limits}(a) and the second part of (b) are \cite[Theorem 2.1.8]{HorI}, and the examples are similar to \cite[2.1.10--2.1.14]{HorI}. That a distribution is a limit of test functions is \cite[Theorem 4.1.5]{HorI}; it is usually proved with convolutions, to which we come later. The remark after that theorem contains the part of Theorem~\ref{t:testduality} on the weak topology. Schwartz described the strong topology and the approximation by smooth functions in the first paper on distributions \cite[p.~71--72]{Sch45}.

\section{Support and structure}\label{s:support}

The support of a distribution is the smallest closed set outside which it vanishes. In this section we show that the distributions with compact support are the continuous linear forms on the space of all smooth functions. Then we show that every distribution is a sum of derivatives of continuous functions. On an open set whose closure is a compact subset of $X$, and for a distribution of finite order on $\mathbb R^n$, one function is enough. In this sense there are no other distributions than those that we get if we differentiate continuous functions.

Let $X\subseteq\mathbb R^n$ be open and $u\in\mathcal D'(X)$. For a function $f\in C^\infty(X)$ and a multi-index $\alpha$ we define distributions $fu$ and $\partial^\alpha u$ on $X$ by
\[
(fu)(\varphi)=u(f\varphi),\qquad(\partial^\alpha u)(\varphi)=(-1)^{|\alpha|}u(\partial^\alpha\varphi)\qquad(\varphi\in C_c^\infty(X)).
\]
If $u$ is a smooth function, then these are the usual product and the usual derivative, by partial integration. We study these operations in the next chapter. Here we need only the definitions. If the order of $u$ is at most $k$, then the order of $fu$ is at most $k$, and the order of $\partial^\alpha u$ is at most $k+|\alpha|$.

\subsection*{The support}

\begin{definition}\label{d:support}\tagat{005F}\nobreak 
The \emph{support}\index{support!of a distribution} $\operatorname{supp}u$ is the set of the points of $X$ that have no neighbourhood on which $u$ is $0$. The \emph{singular support}\index{singular support} $\operatorname{sing\,supp}u$ is the set of the points of $X$ that have no neighbourhood on which $u$ is a smooth function.
\end{definition}

Both sets are closed in $X$. By Theorem~\ref{t:gluing} the restriction of $u$ to $X\setminus\operatorname{supp}u$ is $0$, and the restriction to $X\setminus\operatorname{sing\,supp}u$ is a smooth function. Therefore
\begin{equation}\label{e:disjoint}
u(\varphi)=0\qquad\text{if }\varphi\in C_c^\infty(X)\text{ and }\operatorname{supp}u\cap\operatorname{supp}\varphi=\varnothing .
\end{equation}
For a continuous function $u$ the support is the closure in $X$ of the set of all $x$ with $u(x)\ne0$, as before. For a measure $\mu$ it is the smallest closed subset of $X$ whose complement has the measure $0$ for $|\mu|$. This follows from Theorem~\ref{t:measuresaredistributions}. It is clear that the support of $\partial^\alpha u$ is contained in $\operatorname{supp}u$, and that $\operatorname{supp}(fu)\subseteq\operatorname{supp}f\cap\operatorname{supp}u$. The corresponding statements for the singular support are $\operatorname{sing\,supp}\partial^\alpha u\subseteq\operatorname{sing\,supp}u$ and $\operatorname{sing\,supp}(fu)\subseteq\operatorname{supp}f\cap\operatorname{sing\,supp}u$.

The number $u(\varphi)$ makes sense for many functions $\varphi$ whose support is not compact.

\begin{theorem}\label{t:pairing}\tagat{0087}\nobreak 
Let $u\in\mathcal D'(X)$, let $F$ be a closed subset of $X$ with $\operatorname{supp}u\subseteq F$, and let $E$ be the space of all $\varphi\in C^\infty(X)$ for which $F\cap\operatorname{supp}\varphi$ is compact. There is exactly one linear form $\tilde u$ on $E$ with the properties
\begin{enumerate}
\item[(a)] $\tilde u(\varphi)=u(\varphi)$ for $\varphi\in C_c^\infty(X)$,
\item[(b)] $\tilde u(\varphi)=0$ for $\varphi\in E$ with $F\cap\operatorname{supp}\varphi=\varnothing$.
\end{enumerate}
We have $\tilde u(\varphi)=u(\chi\varphi)$ for every function $\chi\in C_c^\infty(X)$ that is $1$ in a neighbourhood of $F\cap\operatorname{supp}\varphi$. If the order of $u$ is at most $k$, then the same is true for $C^k(X)$ and $C_c^k(X)$ in place of $C^\infty(X)$ and $C_c^\infty(X)$, where $u$ is defined on $C_c^k(X)$ by Theorem~\ref{t:finiteorder}.
\end{theorem}

\begin{proof}
Let $\varphi\in E$. By Theorem~\ref{t:cutoff} there is a function $\chi$ as in the theorem. The support of $(1-\chi)\varphi$ does not meet $F$, and $\chi\varphi\in C_c^\infty(X)$. So (a) and (b) imply that $\tilde u(\varphi)=\tilde u(\chi\varphi)+\tilde u((1-\chi)\varphi)=u(\chi\varphi)$. We define $\tilde u(\varphi)$ by this formula. If $\chi_1$ is another function with the property of $\chi$, then the support of $(\chi-\chi_1)\varphi$ is a compact set that does not meet $F$. By \eqref{e:disjoint} we have $u(\chi\varphi)=u(\chi_1\varphi)$. For two elements of $E$ we can use the same $\chi$, so $\tilde u$ is linear. If $\varphi\in C_c^\infty(X)$, then $u((1-\chi)\varphi)=0$ by \eqref{e:disjoint}, and (a) follows. In (b) we can take $\chi=0$.

If the order of $u$ is at most $k$, then \eqref{e:disjoint} is true for $\varphi\in C_c^k(X)$. For $u(\varphi)$ is the limit of the numbers $u(\varphi*\rho_\eps)$ in the proof of Theorem~\ref{t:finiteorder}, and for small $\eps$ the support of $\varphi*\rho_\eps$ does not meet $\operatorname{supp}u$. So the proof does not change.
\end{proof}

The number $\tilde u(\varphi)$ does not depend on $F$, because we can use the same function $\chi$ for $\operatorname{supp}u$ in place of $F$. From now on we write $u(\varphi)$ instead of $\tilde u(\varphi)$. So $u(\varphi)$ is defined if $\varphi\in C^\infty(X)$ and $\operatorname{supp}u\cap\operatorname{supp}\varphi$ is compact.

\subsection*{Compact support}

We write $\mathcal E'(X)$ for the space of the distributions on $X$ whose support is a compact subset of $X$. If $u\in\mathcal E'(X)$, then $u(\varphi)$ is defined for all $\varphi\in C^\infty(X)$. We use the seminorms $\|\varphi\|_{k,K}=\max_{|\alpha|\le k}\sup_K|\partial^\alpha\varphi|$, which define the topology of $C^\infty(X)$.

\begin{theorem}\label{t:compactsupport}\tagat{005G}\nobreak 
Let $X\subseteq\mathbb R^n$ be open.
\begin{enumerate}
\item[(a)] Let $u\in\mathcal E'(X)$. The order of $u$ is a finite number $k$. For every compact neighbourhood $K\subset X$ of $\operatorname{supp}u$ there is a number $C$ with
\[
|u(\varphi)|\le C\,\|\varphi\|_{k,K}\qquad(\varphi\in C^\infty(X)).
\]
\item[(b)] Every continuous linear form on $C^\infty(X)$ is given by exactly one $u\in\mathcal E'(X)$.
\item[(c)] Let $M\subset\mathcal E'(X)$ be a set such that $\{u(\varphi):u\in M\}$ is bounded for every $\varphi\in C^\infty(X)$. There are a compact set $K\subset X$ and numbers $C$ and $k$ with $|u(\varphi)|\le C\|\varphi\|_{k,K}$ for all $u\in M$ and $\varphi\in C^\infty(X)$. In particular, $\operatorname{supp}u\subseteq K$ for all $u\in M$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $\chi\in C_c^\infty(X)$ be a function with support in $K$ that is $1$ in a neighbourhood of $\operatorname{supp}u$. By Definition~\ref{d:distribution} there are numbers $C$ and $k$ with
\[
|u(\varphi)|=|u(\chi\varphi)|\le C\|\chi\varphi\|_k\le2^kC\|\chi\|_k\|\varphi\|_{k,K}\qquad(\varphi\in C^\infty(X)).
\]
So the order of $u$ is finite, and we can take for $k$ the order of $u$.

(b) Let $v$ be a continuous linear form on $C^\infty(X)$. There are $C$, $k$ and a compact set $L\subset X$ with $|v(\varphi)|\le C\|\varphi\|_{k,L}$. The restriction $u$ of $v$ to $C_c^\infty(X)$ is a distribution. If $\varphi=0$ near $L$, then $v(\varphi)=0$. So $\operatorname{supp}u\subseteq L$, and by Theorem~\ref{t:pairing} with $F=L$ we have $v(\varphi)=u(\varphi)$ for all $\varphi\in C^\infty(X)$. It is clear that $v$ determines $u$.

(c) By Theorem~\ref{t:testspaces} the space $C^\infty(X)$ is a complete metrizable space. As in the proof of Theorem~\ref{t:uniformbound} we get from Baire's theorem a seminorm $\|\cdot\|_{k,K}$ and a number $C$ with the stated property.
\end{proof}

If $Y\subseteq X$ is open and $u\in\mathcal E'(Y)$, then $\varphi\mapsto u(\varphi|_Y)$ is a continuous linear form on $C^\infty(X)$. So we can regard $\mathcal E'(Y)$ as the space of all $u\in\mathcal E'(X)$ whose support is contained in $Y$.

We say that $u_j\to u$ in $\mathcal E'(X)$ if $u_j(\varphi)\to u(\varphi)$ for every $\varphi\in C^\infty(X)$. This is true if and only if $u_j\to u$ in $\mathcal D'(X)$ and there is a compact set $K\subset X$ with $\operatorname{supp}u_j\subseteq K$ for all $j$. For the set $K$ exists by (c) if the sequence converges in $\mathcal E'(X)$. Conversely, let $K$ be given and let $\chi\in C_c^\infty(X)$ be $1$ in a neighbourhood of $K$. Then $\operatorname{supp}u\subseteq K$, and $u_j(\varphi)=u_j(\chi\varphi)\to u(\chi\varphi)=u(\varphi)$. If $B$ is a bounded subset of $C^\infty(X)$, then the functions $\chi\varphi$ with $\varphi\in B$ form a bounded subset of $C_c^\infty(X)$. So by Theorem~\ref{t:limits} the convergence is uniform on $B$. The seminorms $u\mapsto\sup_{\varphi\in B}|u(\varphi)|$ for these sets $B$ define the \emph{strong topology} of $\mathcal E'(X)$.

\begin{example}\label{x:supportestimate}\tagat{0JZF}\nobreak 
In Theorem~\ref{t:compactsupport}(a) we cannot always take $K=\operatorname{supp}u$, not even with larger numbers $C$ and $k$. Let
\[
u(\varphi)=\sum_{j=1}^\infty\bigl(\varphi(2^{-j})-\varphi(0)\bigr)\qquad(\varphi\in C_c^\infty(\mathbb R)).
\]
Since $|\varphi(2^{-j})-\varphi(0)|\le2^{-j}\sup|\varphi'|$, this is a distribution of order at most $1$. Its support $K$ consists of $0$ and the points $2^{-j}$. For $m\ge1$ there is a test function $\varphi_m$ that is $1$ near the points $2^{-1},\dots,2^{-m}$ and $0$ near the other points of $K$. We have $u(\varphi_m)=m$, but $\|\varphi_m\|_{k,K}=1$ for all $k$. In Theorem~\ref{t:quasiconvex} we find the compact sets $K$ for which $K$ itself and the order of $u$ are enough, for all distributions $u$ with support in $K$.
\end{example}

\begin{theorem}\label{t:moments}\tagat{007I}\nobreak 
The polynomials are dense in $C^\infty(X)$. So a distribution $u\in\mathcal E'(X)$ is determined by the numbers $u(x^\alpha)$ for all multi-indices $\alpha$.
\end{theorem}

\begin{proof}
Let $f\in C^\infty(X)$, let $K\subset X$ be compact, and let $\chi\in C_c^\infty(X)$ be $1$ in a neighbourhood of $K$. We regard $\varphi=\chi f$ as a test function on $\mathbb R^n$. For $\eps>0$ let
\[
\varphi_\eps(x)=(\pi\eps)^{-n/2}\int e^{-|x-y|^2/\eps}\varphi(y)\,dy=\pi^{-n/2}\int e^{-|z|^2}\varphi(x-\sqrt\eps\,z)\,dz .
\]
For $\eps\to0$ we have $\partial^\alpha\varphi_\eps\to\partial^\alpha\varphi$ uniformly for every $\alpha$. The exponential series for $e^{-|x-y|^2/\eps}$ and all its derivatives with respect to $x$ converge uniformly for $x$ and $y$ in compact sets. Therefore the polynomials
\[
(\pi\eps)^{-n/2}\int\sum_{j\le m}\frac{(-|x-y|^2/\eps)^j}{j!}\,\varphi(y)\,dy
\]
and their derivatives converge to $\varphi_\eps$ and its derivatives for $m\to\infty$, uniformly on $K$. So for all $k$ and $\eta>0$ there is a polynomial $p$ with $\|f-p\|_{k,K}\le\eta$.
\end{proof}

\subsection*{Derivatives of measures and of continuous functions}

\begin{theorem}\label{t:measurestructure}\tagat{000W}\nobreak 
Let $u$ be a distribution on $X$. There are measures $\mu_\alpha$ on $X$ for all multi-indices $\alpha$ such that on every compact subset of $X$ only finitely many of them are not $0$ and
$u=\sum\partial^\alpha\mu_\alpha$, that is,
\[
u(\varphi)=\sum_\alpha(-1)^{|\alpha|}\int\partial^\alpha\varphi\,d\mu_\alpha\qquad(\varphi\in C_c^\infty(X)).
\]
The order of $u$ is at most $k$ if and only if we can take $\mu_\alpha=0$ for $|\alpha|>k$.
\end{theorem}

\begin{proof}
Let $\rho_\alpha$ be functions as in Theorem~\ref{t:continuity}(d). Let $G$ be the Banach space of all families $g=(g_\alpha)$ of continuous functions on $X$ that vanish at infinity, such that $\sup|g_\alpha|\to0$ for $|\alpha|\to\infty$, with the norm $\max_\alpha\sup|g_\alpha|$. For $\varphi\in C_c^\infty(X)$ the family $T\varphi=(\rho_\alpha\partial^\alpha\varphi)$ belongs to $G$, because only finitely many of its members are not $0$. By Theorem~\ref{t:continuity}(d) we have $|u(\varphi)|\le\|T\varphi\|$. So $T\varphi\mapsto u(\varphi)$ is a well-defined linear form on a subspace of $G$, and by the theorem of Hahn and Banach it has an extension $L$ to $G$ with $|L(g)|\le\|g\|$. By the theorem of Riesz there are complex measures $\nu_\alpha$ on $X$ such that $L(g)=\int g_\alpha\,d\nu_\alpha$ if all members of $g$ except $g_\alpha$ are $0$. Hence $u(\varphi)=L(T\varphi)=\sum\int\rho_\alpha\partial^\alpha\varphi\,d\nu_\alpha$, and we can take $\mu_\alpha=(-1)^{|\alpha|}\rho_\alpha\nu_\alpha$. If the order of $u$ is at most $k$, then we can choose $\rho_\alpha=0$ for $|\alpha|>k$. The converse is clear.
\end{proof}

If we allow more derivatives, then we can replace the measures by continuous functions, and there is an explicit formula. For an integer $k\ge0$ let $E_1(t)=t^{k+1}/(k+1)!$ for $t>0$, $E_1(t)=0$ for $t\le0$, and $E_{-1}(t)=(-1)^kE_1(-t)$. These functions belong to $C^k(\mathbb R)$. By partial integration $E_1^{(k+2)}=E_{-1}^{(k+2)}=\delta$ on $\mathbb R$, where $\delta(\varphi)=\varphi(0)$.

\begin{theorem}\label{t:primitive}\tagat{001T}\nobreak 
Let $u\in\mathcal E'(\mathbb R^n)$ have order at most $k$, let $s_1,\dots,s_n\in\{1,-1\}$ and $\beta=(k+2,\dots,k+2)$. The function
\[
f(x)=u\bigl(E_{s_1}(x_1-\,\cdot\,)\cdots E_{s_n}(x_n-\,\cdot\,)\bigr)
\]
on $\mathbb R^n$, where $u$ acts on the function $y\mapsto\prod_iE_{s_i}(x_i-y_i)$, is continuous, and $\partial^\beta f=u$. If the support of $u$ is contained in the box $[a_1,b_1]\times\cdots\times[a_n,b_n]$, then $f(x)\ne0$ implies that $x_i>a_i$ for all $i$ with $s_i=1$ and $x_i<b_i$ for all $i$ with $s_i=-1$.
\end{theorem}

\begin{proof}
Let $E(x,y)=\prod_iE_{s_i}(x_i-y_i)$. For $|\alpha|\le k$ the derivative $\partial_y^\alpha E(x,y)$ exists and is a continuous function of $(x,y)$. By Theorem~\ref{t:pairing} the number $u(\varphi)$ is defined for all $\varphi\in C^k(\mathbb R^n)$, and $|u(\varphi)|\le C\|\varphi\|_{k,K}$ for a compact neighbourhood $K$ of $\operatorname{supp}u$. So $f$ is continuous. Let $\varphi\in C_c^\infty(\mathbb R^n)$. The Riemann sums of the integral
\[
\int E(x,y)\,\partial^\beta\varphi(x)\,dx
\]
and of its derivatives with respect to $y$ up to the order $k$ converge uniformly for $y\in K$. Therefore
\begin{align*}
(\partial^\beta f)(\varphi)&=(-1)^{|\beta|}\int f(x)\,\partial^\beta\varphi(x)\,dx\\
&=(-1)^{|\beta|}\,u\Bigl(\int E(x,\cdot)\,\partial^\beta\varphi(x)\,dx\Bigr)=u(\varphi),
\end{align*}
because $(-1)^{|\beta|}\int E(x,y)\partial^\beta\varphi(x)\,dx=\varphi(y)$ by the formula for $E_{\pm1}^{(k+2)}$ in every variable. If $s_i=1$ and $x_i<a_i$, then $E(x,y)=0$ for $y$ in a neighbourhood of $\operatorname{supp}u$, and $f(x)=0$. By continuity this is also true for $x_i=a_i$. The case $s_i=-1$ is similar.
\end{proof}

\begin{theorem}\label{t:continuousstructure}\tagat{001R}\index{structure theorem}\nobreak 
Let $u$ be a distribution on $X$.
\begin{enumerate}
\item[(a)] If $Y$ is an open set whose closure is a compact subset of $X$, then there are a continuous function $f$ on $\mathbb R^n$ and a multi-index $\beta$ with $u=\partial^\beta f$ on $Y$.
\item[(b)] There are continuous functions $f_\alpha$ on $X$ for all multi-indices $\alpha$ such that on every compact subset of $X$ only finitely many of them are not $0$ and $u=\sum\partial^\alpha f_\alpha$. The order of $u$ is finite if and only if finitely many functions $f_\alpha$ are enough. If $u$ has compact support and $Z\subseteq X$ is an open neighbourhood of $\operatorname{supp}u$, then finitely many functions $f_\alpha\in C_c(Z)$ are enough.
\item[(c)] If $X=\mathbb R^n$ and the order of $u$ is at most $k$, then there is a continuous function $f$ on $\mathbb R^n$ with $u=\partial^\beta f$ for $\beta=(k+2,\dots,k+2)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $\chi\in C_c^\infty(X)$ be $1$ on $Y$. Then $\chi u\in\mathcal E'(X)$ has finite order, and we can apply Theorem~\ref{t:primitive} to $\chi u$, which agrees with $u$ on $Y$.

(b) First let $u$ have compact support and order at most $k$, and let $Z$ be as in the theorem. By Theorem~\ref{t:primitive} we have $u=\partial^\beta f$ with $\beta=(k+2,\dots,k+2)$. Let $\chi\in C_c^\infty(Z)$ be $1$ in a neighbourhood of $\operatorname{supp}u$. Then $u(\varphi)=u(\chi\varphi)$ is equal to
\[
(-1)^{|\beta|}\int f\,\partial^\beta(\chi\varphi)\,dx=\sum_{\alpha\le\beta}\binom\beta\alpha(-1)^{|\beta|}\int f\,\partial^{\beta-\alpha}\chi\,\partial^\alpha\varphi\,dx .
\]
So $u=\sum_{\alpha\le\beta}\partial^\alpha f_\alpha$ with $f_\alpha=(-1)^{|\beta|-|\alpha|}\binom\beta\alpha f\,\partial^{\beta-\alpha}\chi\in C_c(Z)$.

In general let $\psi_1,\psi_2,\dots\in C_c^\infty(X)$ be a partition of unity on $X$ whose supports form a locally finite family in $X$. The supports have open neighbourhoods $Z_j\subset X$ that also form a locally finite family, for example the sets of all points whose distance from $\operatorname{supp}\psi_j$ is less than $\eps_j$, if $\eps_j\to0$ and $\eps_j$ is less than the distance from $\operatorname{supp}\psi_j$ to $\mathbb R^n\setminus X$. By the first part $\psi_ju=\sum_\alpha\partial^\alpha f_{j,\alpha}$ is a finite sum with $f_{j,\alpha}\in C_c(Z_j)$. We take $f_\alpha=\sum_jf_{j,\alpha}$. If the order of $u$ is at most $k$, then only multi-indices $\alpha\le\beta$ occur. Conversely, the order of a finite sum $\sum\partial^\alpha f_\alpha$ is at most the largest number $|\alpha|$ that occurs.

(c) By Example~\ref{x:lattice} there is a function $\psi\in C_c^\infty(\mathbb R^n)$ with $\psi(x)=0$ if $|x_i|\ge1$ for some $i$, and $\sum_{g\in\mathbb Z^n}\psi(x-g)=1$. Let $u_g=\psi(\,\cdot-g)u$. We apply Theorem~\ref{t:primitive} to $u_g$ with $s_i=1$ if $g_i\ge0$ and $s_i=-1$ if $g_i<0$. We get continuous functions $f_g$ with $\partial^\beta f_g=u_g$. If $f_g(x)\ne0$, then $x_i>g_i-1$ for all $i$ with $g_i\ge0$, and $x_i<g_i+1$ for all $i$ with $g_i<0$. So $|g_i|<|x_i|+1$ for all $i$. Therefore only finitely many functions $f_g$ do not vanish on a given bounded set, and $f=\sum f_g$ is a continuous function with $\partial^\beta f=\sum u_g=u$.
\end{proof}

For example, the point mass at $0$ on $\mathbb R^n$ is $\partial_1^2\cdots\partial_n^2f$, where $f(x)=x_1\cdots x_n$ if all $x_i>0$ and $f(x)=0$ otherwise. The distribution $\sum_j\partial^{\alpha_j}\delta_{a_j}$ of Example~\ref{x:pointorder}, up to signs, shows that infinitely many functions $f_\alpha$ can be necessary in (b).

We can choose the functions in the theorem with any given number $r$ of derivatives. If we apply Theorem~\ref{t:primitive} with $k+r$ in place of $k$, then the derivatives $\partial_x^\gamma\partial_y^\alpha E(x,y)$ with $|\gamma|\le r$ and $|\alpha|\le k$ are continuous, and therefore $f\in C^r(\mathbb R^n)$. So in (c) there is a function $f\in C^r(\mathbb R^n)$ for $\beta=(k+r+2,\dots,k+r+2)$. In (b) there are functions $f_\alpha\in C^r(X)$, and if the order of $u$ is at most $k$, then the multi-indices with $\alpha_i\le k+r+2$ for all $i$ are enough. If all $f_\alpha$ are smooth, then $u$ is a smooth function.

On $\mathbb R$ fewer derivatives are not enough. Suppose that $\delta=\sum_{j\le r+1}\partial^jb_j$ in a neighbourhood of $0$ with functions $b_j\in C^r$. Then $\delta=g+h'$ with continuous functions $g$ and $h$. Let $\varphi$ be a test function with $\varphi(0)=1$, and let $\varphi_\eps(x)=\varphi(x/\eps)$. For $\eps\to0$ the integral $\int(g\varphi_\eps-h\varphi_\eps')\,dx$ converges to $-h(0)\int\varphi'\,dx=0$, but $\varphi_\eps(0)=1$.

\begin{example}\label{x:onefunction}\tagat{0JZG}\nobreak 
Is Theorem~\ref{t:continuousstructure}(c) true for other open sets $X$? For $n=1$ it is. We may assume that $X$ is an interval. We choose points $t_j\in X$ for $j\in\mathbb Z$ with $t_j<t_{j+1}$ that converge to the ends of $X$ for $j\to\pm\infty$, and a partition of unity with $\psi_j\in C_c^\infty((t_{j-1},t_{j+1}))$. Then the proof of Theorem~\ref{t:continuousstructure}(c) works with $\psi_ju$ in place of $u_g$, if we take $s=1$ for $j\ge0$ and $s=-1$ for $j<0$.

For $n\ge2$ it is not true for all $X$. Let $X=\mathbb R^n\setminus\{0\}$, $a\in X$ and $w(x)=\exp(1/|x|)$. The measure $u=w\,dx+\delta_a$ on $X$ has order $0$. Suppose that $u=\partial^\beta f$ with a continuous function $f$ on $X$. Since $u$ is not a continuous function, we have $\beta\ne0$, and by symmetry we may assume that $\beta_1\ge1$. So $u=\partial_1F$ with a distribution $F$ on $X$. We write $x=(t,y)$ with $t\in\mathbb R$ and $y\in\mathbb R^{n-1}$. Let $\rho\in C_c^\infty((1,2))$ be nonnegative with integral $1$, and let $\sigma(t)=\int_{-\infty}^t(\rho(-r)-\rho(r))\,dr$. Then $\sigma\in C_c^\infty((-2,2))$, $\sigma\ge0$ and $\sigma=1$ on $[-1,1]$. Since $\sigma'$ vanishes near $0$, the formula
\[
v(\varphi)=-F(\sigma'(t)\varphi(y))\qquad(\varphi\in C_c^\infty(\mathbb R^{n-1}))
\]
defines a distribution $v$ on $\mathbb R^{n-1}$. If $\varphi$ vanishes near $0$, then $\sigma(t)\varphi(y)$ is a test function on $X$, and we get $v(\varphi)=u(\sigma(t)\varphi(y))$. So the restriction of $v$ to $\mathbb R^{n-1}\setminus\{0\}$ is a positive measure, and it is not less than $W\,dy$ with
\[
W(y)=\int\sigma(t)\exp(1/|(t,y)|)\,dt\ge2|y|\exp(1/(2|y|))\qquad(0<|y|\le1),
\]
because $|(t,y)|\le2|y|$ for $|t|\le|y|$. The integral of $|y|^kW(y)$ over the set $0<|y|\le1$ is infinite for every $k$. This contradicts Theorem~\ref{t:measureextension}(b).
\end{example}

\subsection*{Notes}

Theorems \ref{t:pairing} and \ref{t:compactsupport}(a), (b) are \cite[Theorems 2.2.5 and 2.3.1]{HorI}, and Example~\ref{x:supportestimate} is a special case of \cite[Example 2.3.2]{HorI}. Theorem~\ref{t:measurestructure} is formula (2.1.1)$'$ in \cite{HorI}, with the same proof. Schwartz stated in the first paper on distributions that on every bounded set a distribution is a derivative of a continuous function \cite[p.~72]{Sch45}.

\section{Distributions carried by a point or a plane}\label{s:pointsupport}

In Example~\ref{x:supportestimate} we saw that $u(\varphi)$ cannot always be estimated by the derivatives of $\varphi$ on the support of $u$. But if all derivatives of $\varphi$ vanish on the support of $u$, then $u(\varphi)=0$. This has strong consequences. A distribution whose support is one point is a finite sum of derivatives of the point mass, and a distribution whose support lies in a plane is described by distributions on the plane. We also prove two theorems on functions with given derivatives at a point or on a plane. One of them, due to Borel, is for smooth functions, the other one is for functions of finite differentiability.

\begin{lemma}\label{l:flatcutoff}\tagat{0JZH}\nobreak 
Let $F\subset\mathbb R^n$ be compact, and let $\varphi$ be a $C^k$ function on a neighbourhood of $F$ such that $\partial^\alpha\varphi=0$ on $F$ for $|\alpha|\le k$. For small $\eps>0$ there are functions $\chi_\eps\in C_c^\infty(\mathbb R^n)$ that are $1$ in a neighbourhood of $F$ and $0$ at all points whose distance from $F$ is at least $\eps$, such that $\|\chi_\eps\varphi\|_k\to0$ for $\eps\to0$.
\end{lemma}

\begin{proof}
Let $M_\eps$ be the set of all $x$ with $\operatorname{dist}(x,F)\le\eps$. We consider only numbers $\eps\le1$ for which $\varphi$ is defined near $M_\eps$. By Theorem~\ref{t:cutoff} with $d_j=\eps/(2j(j+1))$ there is a test function $\chi_\eps$ with support in the open set of all $x$ with $\operatorname{dist}(x,F)<\eps$ that is $1$ near $F$, such that $|\partial^\alpha\chi_\eps|\le A\eps^{-|\alpha|}$ for $|\alpha|\le k$ with a number $A$ that does not depend on $\eps$. The product rule gives
\[
\|\chi_\eps\varphi\|_k\le2^kA\max_{|\alpha|\le k}\eps^{|\alpha|-k}\sup_{M_\eps}|\partial^\alpha\varphi| .
\]
Let $\omega(\eps)$ be the maximum of $|\partial^\alpha\varphi|$ on $M_\eps$ for all $\alpha$ with $|\alpha|=k$. It converges to $0$ for $\eps\to0$, because the derivatives of order $k$ are uniformly continuous near $F$ and vanish on $F$. Let $|\alpha|<k$ and $x\in M_\eps$, and let $x_0\in F$ be a point with $|x-x_0|\le\eps$. The derivatives of $\varphi$ of order less than $k$ vanish at $x_0$. So Taylor's formula for $\partial^\alpha\varphi$ gives $|\partial^\alpha\varphi(x)|\le n^k\eps^{k-|\alpha|}\omega(\eps)$. Hence $\|\chi_\eps\varphi\|_k\le2^kAn^k\omega(\eps)$.
\end{proof}

\begin{theorem}\label{t:vanishing}\tagat{005I}\nobreak 
Let $u$ be a distribution on an open set $X\subseteq\mathbb R^n$, and let $\varphi\in C^\infty(X)$ be a function for which $\operatorname{supp}u\cap\operatorname{supp}\varphi$ is compact. If all derivatives $\partial^\alpha\varphi$, $|\alpha|\ge0$, vanish on $\operatorname{supp}u$, then $u(\varphi)=0$. If the order of $u$ is at most $k$, then it is enough that $\varphi\in C^k(X)$ and that $\partial^\alpha\varphi$ vanishes on $\operatorname{supp}u$ for $|\alpha|\le k$.
\end{theorem}

\begin{proof}
Let $F=\operatorname{supp}u\cap\operatorname{supp}\varphi$, and let the order of $u$ on a neighbourhood of $F$ be at most $k$. Such a number exists, because $F$ is compact. For the functions $\chi_\eps$ of Lemma~\ref{l:flatcutoff} and small $\eps$ we have $u(\varphi)=u(\chi_\eps\varphi)$ by Theorem~\ref{t:pairing}. There is a number $C$ that does not depend on $\eps$ with $|u(\chi_\eps\varphi)|\le C\|\chi_\eps\varphi\|_k$. The right-hand side converges to $0$.
\end{proof}

\subsection*{Support in one point}

For $a\in X$ let $\delta_a$ be the point mass at $a$, that is, $\delta_a(\varphi)=\varphi(a)$. Then $(\partial^\alpha\delta_a)(\varphi)=(-1)^{|\alpha|}\partial^\alpha\varphi(a)$.

\begin{theorem}\label{t:pointsupport}\tagat{005Q}\nobreak 
Let $u$ be a distribution on $X$ with $\operatorname{supp}u\subseteq\{a\}$. There are unique numbers $c_\alpha$, of which only finitely many are not $0$, with
\[
u=\sum_\alpha c_\alpha\,\partial^\alpha\delta_a ,
\]
namely $c_\alpha=(-1)^{|\alpha|}u((x-a)^\alpha)/\alpha!$. If $u\ne0$, then the order of $u$ is the largest number $|\alpha|$ with $c_\alpha\ne0$.
\end{theorem}

\begin{proof}
By Theorem~\ref{t:compactsupport} the order $k$ of $u$ is finite. Let $\varphi\in C^\infty(X)$. All derivatives of order at most $k$ of the function $\varphi(x)-\sum_{|\alpha|\le k}\partial^\alpha\varphi(a)(x-a)^\alpha/\alpha!$ vanish at $a$. By Theorem~\ref{t:vanishing}
\[
u(\varphi)=\sum_{|\alpha|\le k}\frac{\partial^\alpha\varphi(a)}{\alpha!}\,u((x-a)^\alpha) .
\]
This is the formula of the theorem. If $u=\sum c_\alpha\partial^\alpha\delta_a$, then we get the formula for $c_\alpha$ if we apply $u$ to $(x-a)^\alpha$. The last statement is contained in Example~\ref{x:pointorder}.
\end{proof}

If $\beta\le\alpha$, that is, $\beta_i\le\alpha_i$ for all $i$, then
\[
(x-a)^\beta\,\partial^\alpha\delta_a=(-1)^{|\beta|}\frac{\alpha!}{(\alpha-\beta)!}\,\partial^{\alpha-\beta}\delta_a ,
\]
and otherwise $(x-a)^\beta\partial^\alpha\delta_a=0$. For the derivative $\partial^\alpha((x-a)^\beta\varphi)$ has at the point $a$ the value $\frac{\alpha!}{(\alpha-\beta)!}\partial^{\alpha-\beta}\varphi(a)$ or $0$. So for polynomials $P$ and $Q$ we have $P(x-a)\,Q(\partial)\delta_a=R(\partial)\delta_a$, where $R(\xi)=P(-\partial_\xi)Q(\xi)$.

If we shrink a distribution with compact support to a point, then we get such distributions as the terms of an asymptotic expansion.

\begin{proposition}\label{p:shrinking}\tagat{009N}\nobreak 
Let $v\in\mathcal E'(\mathbb R^n)$, and for $\eps>0$ let $v_\eps(\varphi)=v(\varphi(\eps\,\cdot\,))$. If $v$ is a function, then $v_\eps(x)=\eps^{-n}v(x/\eps)$. For every $N\ge1$ there are numbers $C$ and $k$ and a compact set $K$ with
\[
\Bigl|v_\eps(\varphi)-\sum_{|\alpha|<N}\frac{\eps^{|\alpha|}}{\alpha!}\,v(x^\alpha)\,\partial^\alpha\varphi(0)\Bigr|\le C\,\eps^N\|\varphi\|_{k,K}
\]
for all $\varphi\in C^\infty(\mathbb R^n)$ and $0<\eps\le1$.
\end{proposition}

\begin{proof}
By Taylor's formula $\varphi(\eps x)=\sum_{|\alpha|<N}\eps^{|\alpha|}x^\alpha\partial^\alpha\varphi(0)/\alpha!+\eps^Nr_\eps(x)$ with
\[
r_\eps(x)=\sum_{|\alpha|=N}\frac{N\,x^\alpha}{\alpha!}\int_0^1(1-t)^{N-1}\,\partial^\alpha\varphi(t\eps x)\,dt .
\]
Let $|v(\psi)|\le C'\|\psi\|_{m,L}$, where $L$ is a ball around $0$. Then $\|r_\eps\|_{m,L}$ is bounded by a constant times $\|\varphi\|_{m+N,L}$.
\end{proof}

In particular, if $v(x^\alpha)=0$ for $|\alpha|<N$, then
\[
\eps^{-N}v_\eps\to(-1)^N\sum_{|\alpha|=N}\frac{v(x^\alpha)}{\alpha!}\,\partial^\alpha\delta_0\qquad(\eps\to0).
\]

\subsection*{Functions with given derivatives}

We write the points of $\mathbb R^d\times\mathbb R^m$ as $(z,y)$. We allow $m=0$. Then functions of $y$ are numbers.

\begin{theorem}[Borel]\label{t:borel}\tagat{0067}\index{Borel's theorem}\nobreak 
Let $Y\subseteq\mathbb R^m$ be open, and for every $\beta\in\mathbb N^d$ let $g_\beta\in C^\infty(Y)$. There is a function $G\in C^\infty(\mathbb R^d\times Y)$ with
\[
\partial_z^\beta G(0,y)=g_\beta(y)\qquad(\beta\in\mathbb N^d,\ y\in Y).
\]
If the supports of all $g_\beta$ are contained in a compact set $L\subset Y$ and $Z$ is a neighbourhood of $0$ in $\mathbb R^d$, then we can choose $G$ such that its support is contained in $Z\times L$. In particular, for arbitrary numbers $g_\beta$ there is a test function $G$ on $\mathbb R^d$ with $\partial^\beta G(0)=g_\beta$ for all $\beta$.
\end{theorem}

\begin{proof}
First let the supports be contained in $L$. Let $\chi\in C_c^\infty(\mathbb R^d)$ be $1$ in a neighbourhood of $0$, and let $\eps z\in Z$ for $z\in\operatorname{supp}\chi$ and $0<\eps\le1$. For $0<\eps_\beta\le1$ let
\[
G_\beta(z,y)=\chi(z/\eps_\beta)\,\frac{z^\beta}{\beta!}\,g_\beta(y)=\eps_\beta^{|\beta|}\,\chi(w)\,\frac{w^\beta}{\beta!}\,g_\beta(y),\qquad w=z/\eps_\beta .
\]
A derivative of $G_\beta$ of an order less than $|\beta|$ is bounded by a constant times $\eps_\beta$. So we can choose $\eps_\beta$ such that all these derivatives are bounded by $2^{-|\beta|}$. There are at most $(j+1)^d$ multi-indices $\beta$ with $|\beta|=j$, and $\sum(j+1)^d2^{-j}<\infty$. Therefore the sum $G=\sum G_\beta$ converges uniformly together with all derivatives. We have $\partial_z^\alpha G_\beta(0,y)=g_\beta(y)$ for $\alpha=\beta$ and $\partial_z^\alpha G_\beta(0,y)=0$ for $\alpha\ne\beta$. So $G$ has the required properties.

In general we take a partition of unity $\psi_1,\psi_2,\dots\in C_c^\infty(Y)$ whose supports form a locally finite family in $Y$. For every $i$ there is a function $G_i$ for the functions $\psi_ig_\beta$, whose support is contained in $\mathbb R^d\times\operatorname{supp}\psi_i$. Then $G=\sum G_i$ is a locally finite sum with the required property.
\end{proof}

\begin{proof}[Second proof for numbers $g_\beta$]
The map $T:f\mapsto(\partial^\beta f(0))_\beta$ from $C^\infty(\mathbb R^d)$ to the space of all families $(g_\beta)$ of numbers is linear and continuous, and both spaces are complete and metrizable. By a theorem of Banach $T$ is surjective if the transposed map is injective and has a weakly closed range. The transposed map takes a finite family $(c_\beta)$ to the distribution $\varphi\mapsto\sum c_\beta\partial^\beta\varphi(0)$. It is injective, and by Theorem~\ref{t:pointsupport} its range consists of all $u\in\mathcal E'(\mathbb R^d)$ with $\operatorname{supp}u\subseteq\{0\}$. This means that $u(\varphi)=0$ for all functions $\varphi$ that vanish near $0$. So the range is weakly closed.
\end{proof}

\begin{proof}[Third proof for numbers $g_\beta$]
This proof gives a function on $\mathbb R^d$ that is real analytic outside $0$. It has the form
\[
G(z)=\sum_\beta a_\beta F_{\beta,b_\beta}(z),\qquad F_{\beta,b}(z)=\frac{z^\beta}{1+b|z|^2}\qquad(a_\beta\in\mathbb C,\ b_\beta\ge1).
\]
First we show for $|\gamma|\le|\beta|-2$ that $\partial^\gamma F_{\beta,b}$ converges to $0$ for $b\to\infty$, uniformly on bounded sets. By induction $\partial^\gamma F_{\beta,1}(z)$ is a polynomial of degree at most $|\beta|+|\gamma|$ divided by $(1+|z|^2)^{|\gamma|+1}$. So it is bounded by $C(1+|z|)^{|\beta|-|\gamma|-2}$ with a number $C$. Since $F_{\beta,b}(z)=b^{-|\beta|/2}F_{\beta,1}(\sqrt b\,z)$, we get
\[
|\partial^\gamma F_{\beta,b}(z)|\le C\,b^{-1}(1+|z|)^{|\beta|-|\gamma|-2}\qquad(b\ge1).
\]
Now we order the multi-indices such that $|\beta|$ does not decrease, and we choose $a_\beta$ and $b_\beta$ one after the other. Near $0$ we have $F_{\beta,b}(z)=z^\beta-b|z|^2z^\beta+b^2|z|^4z^\beta-\cdots$. So there is exactly one number $a_\beta$ for which the coefficient of $z^\beta$ in the Taylor series of the sum of the terms up to $\beta$ is $g_\beta/\beta!$, and the later terms do not change this coefficient. Then we choose $b_\beta$ so large that $|a_\beta\,\partial^\gamma F_{\beta,b_\beta}(z)|\le2^{-|\beta|}$ for $|\gamma|\le|\beta|-2$ and $|z|\le|\beta|$. As in the first proof the sum converges uniformly on bounded sets together with all derivatives, and $\partial^\beta G(0)=g_\beta$. We can also take $b_\beta\ge(2|\beta|)^{|\beta|}|a_\beta|$ for $\beta\ne0$. Then the series converges uniformly in a complex neighbourhood of every point $z\ne0$ of $\mathbb R^d$, because the real part of $z_1^2+\cdots+z_d^2$ has a positive lower bound there. So $G$ is real analytic outside $0$.
\end{proof}

For functions of finite differentiability the sum $\sum z^\beta g_\beta(y)/\beta!$ is not good enough, because the functions $g_\beta$ have fewer derivatives than $G$ should have. We have to regularize $g_\beta$ on the scale $|z|$.

\begin{theorem}\label{t:normaljets}\tagat{0066}\nobreak 
Let $k\ge0$, and for every $\beta\in\mathbb N^d$ with $|\beta|\le k$ let $g_\beta\in C^{k-|\beta|}(\mathbb R^m)$. There is a function $G\in C^k(\mathbb R^d\times\mathbb R^m)$ with
\[
\partial_z^\beta G(0,y)=g_\beta(y)\qquad(|\beta|\le k,\ y\in\mathbb R^m)
\]
that is smooth for $z\ne0$. We can choose $G$ as a linear function of the family $(g_\beta)$ with the following property. There is a number $C$ that depends only on $d$, $m$ and $k$, such that for every compact set $L\subset\mathbb R^m$
\[
|\partial^\gamma G(z,y)|\le C\sum_{|\beta|\le k}\|g_\beta\|_{k-|\beta|,L_1}\qquad(|z|\le1,\ y\in L,\ |\gamma|\le k),
\]
where $L_1$ is the set of the points with a distance of at most $1$ from $L$. If all $g_\beta$ vanish outside $L$, then $G(z,y)=0$ for $\operatorname{dist}(y,L)>|z|$.
\end{theorem}

\begin{proof}
There is a function $\rho\in C_c^\infty(\mathbb R^m)$ with support in the closed unit ball such that $\int\rho(w)\,dw=1$ and $\int w^\gamma\rho(w)\,dw=0$ for $1\le|\gamma|\le k$. Otherwise the vectors $(\int w^\gamma\rho(w)\,dw)_{|\gamma|\le k}$ would lie in a proper subspace, and there would be numbers $b_\gamma$, not all $0$, with $\int\sum b_\gamma w^\gamma\rho(w)\,dw=0$ for all these $\rho$. But then the polynomial $\sum b_\gamma w^\gamma$ would vanish on the unit ball.

Let $0\le j\le k$ and $g\in C^j(\mathbb R^m)$. For $t>0$ let
\[
Sg(t,y)=\int g(y-tw)\rho(w)\,dw=\int g(v)\,t^{-m}\rho\Bigl(\frac{y-v}t\Bigr)dv .
\]
The function $t^{-m}\rho((y-v)/t)$ is homogeneous of degree $-m$ in $(t,y-v)$. So its derivatives are homogeneous too, and we get functions $\rho_{i,\gamma}\in C_c^\infty(\mathbb R^m)$ with support in the unit ball, which do not depend on $g$, such that
\begin{equation}\label{e:scaledkernel}
\partial_t^i\partial_y^\gamma Sg(t,y)=t^{-i-|\gamma|}\int g(y-tw)\,\rho_{i,\gamma}(w)\,dw .
\end{equation}
If $g$ is a polynomial of degree at most $k$, then $Sg(t,y)=g(y)$ by the choice of $\rho$. In general let $P$ be the Taylor polynomial of $g$ of degree $j$ at the point $y$. Then $g(y-tw)=P(y-tw)+o(t^j)$ for $t\to0$, uniformly for $|w|\le1$ and for $y$ in a compact set. We use \eqref{e:scaledkernel} for $P$ and for $g-P$ at the point $y$ and get
\[
\partial_t^i\partial_y^\gamma Sg(t,y)=
\begin{cases}
\partial^\gamma g(y)+o(t^{j-|\gamma|})&\text{if }i=0\text{ and }|\gamma|\le j,\\
o(t^{j-i-|\gamma|})&\text{otherwise.}
\end{cases}
\]
Now we put $t=|z|$. For $\alpha\ne0$ and a smooth function $h$ on $(0,\infty)$ the derivative $\partial_z^\alpha(h(|z|))$ is a sum of terms $h^{(i)}(|z|)q(z)$ with $1\le i\le|\alpha|$, where $q$ is smooth for $z\ne0$ and homogeneous of degree $i-|\alpha|$. Hence $\partial_z^\alpha\partial_y^\gamma(Sg(|z|,y))$ is $\partial^\gamma g(y)+o(|z|^{j-|\gamma|})$ if $\alpha=0$ and $|\gamma|\le j$, and $o(|z|^{j-|\alpha|-|\gamma|})$ otherwise. For $z\ne0$ let
\[
G(z,y)=\sum_{|\beta|\le k}\frac{z^\beta}{\beta!}\,Sg_\beta(|z|,y).
\]
We apply the product rule to the term with the index $\beta$, for which $j=k-|\beta|$. For $|\alpha|+|\gamma|\le k$ its derivative $\partial_z^\alpha\partial_y^\gamma$ is
\[
\partial^\alpha\Bigl(\frac{z^\beta}{\beta!}\Bigr)\partial^\gamma g_\beta(y)+o(|z|^{k-|\alpha|-|\gamma|}),
\]
where the first term is absent if $|\gamma|>k-|\beta|$. In that case $|\alpha|<|\beta|$. So for $z\to0$ the derivative converges to $\partial^\gamma g_\beta(y)$ if $\alpha=\beta$ and to $0$ if $\alpha\ne\beta$, uniformly for $y$ in a compact set. Therefore all derivatives of $G$ of order at most $k$ have continuous extensions from the set $z\ne0$ to $\mathbb R^d\times\mathbb R^m$. Let $h$ be one of these extensions, for a derivative of order less than $k$, and let $h_i$ be the extension of its derivative with respect to the $i$-th coordinate. Then $h(p+te_i)-h(p)=\int_0^th_i(p+se_i)\,ds$ for all points $p$ and all $t$. For this is true if the segment from $p$ to $p+te_i$ does not meet the plane $z=0$. By continuity it is also true if the segment is contained in the plane, or if only one of its end points belongs to the plane. Every other segment consists of two segments of the last kind. So $h$ has the continuous partial derivatives $h_i$. Hence $G$, with $G(0,y)=g_0(y)$, belongs to $C^k$ and has the required derivatives for $z=0$.

The bound follows from the same formulas, because $|g(y-tw)-P(y-tw)|\le C't^j\|g\|_{j,L_1}$ for $y\in L$, $|w|\le1$ and $t\le1$. The last statement is clear.
\end{proof}

If the moments of the kernel do not vanish, then we have the following result.

\begin{proposition}\label{p:scaleaverage}\tagat{0JZI}\nobreak 
Let $g\in C^j(\mathbb R^m)$, $\rho\in C_c^\infty(\mathbb R^m)$ and $k\ge0$. The function
\[
F_k(t,y)=t^k\int g(y-tw)\,\rho(w)\,dw
\]
belongs to $C^{j+k}(\mathbb R\times\mathbb R^m)$. We have $\partial_t^iF_k(0,y)=0$ for $i<k$ and $\partial_t^kF_k(0,y)=k!\,g(y)\int\rho\,dw$.
\end{proposition}

\begin{proof}
For $k=0$ we can differentiate under the integral. Let $k\ge1$, and let the first statement be true for $k-1$ and every $\rho$. For $t\ne0$ we have $F_k(t,y)=t^k|t|^{-m}\int g(v)\rho((y-v)/t)\,dv$, and therefore
\begin{align*}
\partial_{y_i}F_k(t,y)&=t^{k-1}\int g(y-tw)\,\partial_i\rho(w)\,dw,\\
\partial_tF_k(t,y)&=t^{k-1}\int g(y-tw)\Bigl((k-m)\rho(w)-\sum_iw_i\,\partial_i\rho(w)\Bigr)dw .
\end{align*}
The right-hand sides belong to $C^{j+k-1}(\mathbb R\times\mathbb R^m)$, and $F_k$ is continuous. So $F_k$ has these partial derivatives also for $t=0$, and $F_k\in C^{j+k}(\mathbb R\times\mathbb R^m)$. Since $t^{-k}F_k(t,y)\to g(y)\int\rho\,dw$ for $t\to0$, the last statement follows from Taylor's formula.
\end{proof}

This gives another proof of Theorem~\ref{t:normaljets} for $d=1$, which is due to Hörmander. Let $\int\rho\,dw=1$, and let $U\in C^k(\mathbb R\times\mathbb R^m)$ be a function with $\partial_z^iU(0,y)=g_i(y)$ for $i<r$, where $0\le r\le k$. Then the function $h(y)=g_r(y)-\partial_z^rU(0,y)$ belongs to $C^{k-r}(\mathbb R^m)$, and by the proposition the function $U(z,y)+\frac{z^r}{r!}\int h(y-zw)\rho(w)\,dw$ has the required derivatives for all $i\le r$. We start with $U=0$ and do this for $r=0,1,\dots,k$.

\subsection*{Support in a plane}

Let $X\subseteq\mathbb R^d\times\mathbb R^m$ be open and $X_0=\{y\in\mathbb R^m:(0,y)\in X\}$.

\begin{theorem}\label{t:planesupport}\tagat{006H}\nobreak 
Let $u$ be a distribution on $X$ with $\operatorname{supp}u\subseteq\{(z,y):z=0\}$.
\begin{enumerate}
\item[(a)] There are unique distributions $u_\beta$ on $X_0$ for all $\beta\in\mathbb N^d$ such that their supports form a locally finite family in $X_0$ and
\begin{equation}\label{e:planesupport}
u(\varphi)=\sum_\beta u_\beta(\partial_z^\beta\varphi(0,\cdot))\qquad(\varphi\in C_c^\infty(X)).
\end{equation}
\item[(b)] The order of $u$ is at most $k$ if and only if $u_\beta=0$ for $|\beta|>k$ and the order of $u_\beta$ is at most $k-|\beta|$ for $|\beta|\le k$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $L\subset X_0$ be compact. We choose a function $\chi\in C_c^\infty(\mathbb R^d)$ that is $1$ near $0$ and whose support is so small that $\operatorname{supp}\chi\times L\subset X$. If \eqref{e:planesupport} is true, then
\begin{equation}\label{e:planecoefficient}
u_\beta(\psi)=u\Bigl(\chi(z)\,\frac{z^\beta}{\beta!}\,\psi(y)\Bigr)\qquad(\psi\in C_c^\infty(L)).
\end{equation}
So the distributions $u_\beta$ are unique. We define $u_\beta$ by \eqref{e:planecoefficient}. The right-hand side does not depend on $\chi$, because $u(\varphi)=0$ if $\varphi$ vanishes near the plane $z=0$. So we get distributions $u_\beta$ on $X_0$.

On a neighbourhood of $\{0\}\times L$ the order of $u$ is a finite number $k$, and we may assume that $\operatorname{supp}\chi\times L$ is contained in this neighbourhood. If $|\beta|>k$ and $\psi\in C_c^\infty(L)$, then all derivatives of $\chi(z)z^\beta\psi(y)$ of order at most $k$ vanish for $z=0$. So $u_\beta(\psi)=0$ by Theorem~\ref{t:vanishing}. This shows that the supports of the distributions $u_\beta$ form a locally finite family. Let $\varphi\in C_c^\infty(X)$, and let $L$ be the set of all $y$ with $(0,y)\in\operatorname{supp}\varphi$. All derivatives of order at most $k$ of
\[
\varphi(z,y)-\chi(z)\sum_{|\beta|\le k}\frac{z^\beta}{\beta!}\,\partial_z^\beta\varphi(0,y)
\]
vanish for $z=0$. By Theorem~\ref{t:vanishing} we get \eqref{e:planesupport}.

(b) It is clear that the condition is sufficient. Let the order of $u$ be at most $k$. We have seen that $u_\beta=0$ for $|\beta|>k$. Let $|\beta|\le k$, and let $L\subset X_0$ be compact. For $\psi\in C_c^\infty(L)$ let $G$ be the function of Theorem~\ref{t:normaljets} with $\partial_z^\beta G(0,y)=\psi(y)$ and $\partial_z^\alpha G(0,y)=0$ for $\alpha\ne\beta$, $|\alpha|\le k$. We choose $\chi$ as above such that $|z|\le\eps$ on $\operatorname{supp}\chi$, where $\eps\le1$ is so small that $\chi G$ has its support in a compact set $K\subset X$ that does not depend on $\psi$. Theorem~\ref{t:vanishing} for the function $\chi(z)(z^\beta\psi(y)/\beta!-G(z,y))$ gives
\[
|u_\beta(\psi)|=|u(\chi G)|\le C\|\chi G\|_k\le C'\|\psi\|_{k-|\beta|} .
\]
So the order of $u_\beta$ is at most $k-|\beta|$.
\end{proof}

If $u\ne0$, then (b) says that the order of $u$ is the supremum of the numbers $|\beta|+k_\beta$ for all $\beta$ with $u_\beta\ne0$, where $k_\beta$ is the order of $u_\beta$. It can be infinite also if only $u_0$ is not $0$. An example on $\mathbb R^2$ is $u(\varphi)=\sum_{j\ge1}\partial_y^j\varphi(0,j)$. The support of $u$ is $\{0\}\times\bigcup_\beta\operatorname{supp}u_\beta$. This follows from \eqref{e:planesupport} and \eqref{e:planecoefficient}, because the union of a locally finite family of closed sets is closed. If the order of $u$ is at most $k$, then \eqref{e:planesupport} is also true for $\varphi\in C_c^k(X)$, because both sides are continuous for the norm $\|\cdot\|_k$ on the functions with support in a fixed compact set.

\begin{corollary}\label{c:annihilated}\tagat{008W}\nobreak 
Let $N_1,\dots,N_d$ be positive integers. A distribution $u$ on $X$ satisfies $z_1^{N_1}u=\cdots=z_d^{N_d}u=0$ if and only if there are distributions $u_\beta$ on $X_0$ with
\[
u(\varphi)=\sum_\beta u_\beta(\partial_z^\beta\varphi(0,\cdot))\qquad(\varphi\in C_c^\infty(X)),
\]
where $\beta$ runs through the multi-indices with $\beta_i<N_i$ for all $i$. The distributions $u_\beta$ are unique. In particular, if $z_1u=\cdots=z_du=0$, then $u(\varphi)=u_0(\varphi(0,\cdot))$ with one distribution $u_0$ on $X_0$. A distribution $u$ on $\mathbb R^n$ with $x_1u=\cdots=x_nu=0$ is a multiple of the point mass at $0$, and a distribution $u$ on $\mathbb R$ with $x^Nu=0$ is a linear combination of $\delta_0,\partial\delta_0,\dots,\partial^{N-1}\delta_0$.
\end{corollary}

\begin{proof}
Let $u$ satisfy the equations. If $z_i\ne0$ at a point of $X$, then $z_i^{-N_i}$ is smooth near this point, and $u=z_i^{-N_i}(z_i^{N_i}u)=0$ there. So the support of $u$ is contained in the plane $z=0$, and Theorem~\ref{t:planesupport} gives the distributions $u_\beta$. If $\beta_i\ge N_i$ for some $i$, then $u_\beta=0$ by \eqref{e:planecoefficient}, because $\chi(z)z^\beta\psi(y)$ is the product of $z_i^{N_i}$ and a test function. Conversely, if $\beta_i<N_i$, then $\partial_z^\beta(z_i^{N_i}\varphi)$ vanishes for $z=0$.
\end{proof}

\subsection*{Notes}

Theorems \ref{t:vanishing}, \ref{t:pointsupport} and \ref{t:planesupport} are \cite[Theorems 2.3.3--2.3.5]{HorI}, where the plane is $\mathbb R^m$ and the support of $u$ is compact. Theorem~\ref{t:borel} was proved by Borel in 1895 for one variable \cite[p.~44]{Bor95}. Peano had proved it in 1884 in notes to a textbook of Genocchi \cite[p.~XVIII--XIX]{GP84}; see \cite{Bes14}. Peano used the series $\sum a_nx^n/(1+b_nx^2)$, and this is our third proof. Our first proof is that of \cite[Theorem 1.2.6]{HorI}. Theorem~\ref{t:normaljets} contains \cite[Corollary 1.3.4]{HorI}, where $d=1$. For several variables $z$ Hörmander applies the corollary to one variable after the other. With a kernel whose moments vanish we can treat all variables and all derivatives at the same time.

\section{Whitney's extension theorem}\label{s:whitney}

Let $F$ be a closed subset of $\mathbb R^n$. Which families of functions on $F$ are the derivatives of a function in $C^k(\mathbb R^n)$? Whitney answered this question in 1934. Taylor's formula gives a necessary condition, and this condition is sufficient. From this theorem we get a description of all distributions of finite order whose support is contained in a compact set. We also find the compact sets $F$ with the following property: for every $k$ and every distribution $u$ of order at most $k$ with support in $F$ the number $u(\varphi)$ can be estimated by the derivatives of $\varphi$ on $F$ of order at most $k$.

\begin{definition}\label{d:whitneyjet}\tagat{006V}\nobreak 
Let $F\subset\mathbb R^n$ be closed and not empty, and let $f=(f_\alpha)_{|\alpha|\le k}$ be a family of continuous functions $f_\alpha:F\to\mathbb C$. For $y\in F$ let
\[
T_yf(x)=\sum_{|\alpha|\le k}\frac{f_\alpha(y)}{\alpha!}\,(x-y)^\alpha\qquad(x\in\mathbb R^n).
\]
The family $f$ is a \emph{Whitney jet}\index{Whitney jet} of order $k$ on $F$ if for every compact set $L\subseteq F$ there is an increasing function $\omega:[0,\infty)\to[0,\infty)$ with $\omega(t)\to0$ for $t\to0$ such that
\begin{equation}\label{e:whitneyjet}
|f_\alpha(x)-\partial^\alpha(T_yf)(x)|\le\omega(|x-y|)\,|x-y|^{k-|\alpha|}\qquad(x,y\in L,\ |\alpha|\le k).
\end{equation}
\end{definition}

Here $\partial^\alpha(T_yf)$ is a derivative of a polynomial, and $\partial^\alpha(T_yf)(y)=f_\alpha(y)$. If $g\in C^k(\mathbb R^n)$, then the restrictions of the functions $\partial^\alpha g$ to $F$ form a Whitney jet by Taylor's formula. We call it the jet of $g$ on $F$. For $k=0$ every continuous function on $F$ is a Whitney jet, and for a set $F$ with one point every family of numbers is a Whitney jet. In general the continuity of the functions $f_\alpha$ is not enough. For example, let $F\subset\mathbb R$ consist of $0$ and the points $2^{-j}$, $j\ge1$. The functions $f_0(x)=x$ and $f_1(x)=0$ are continuous on $F$, but they are not a Whitney jet of order $1$, because $T_0f=0$ and $|f_0(x)-T_0f(x)|=|x|$.

\begin{theorem}[Whitney]\label{t:whitney}\tagat{0072}\index{Whitney's extension theorem}\nobreak 
Let $f$ be a Whitney jet of order $k$ on the closed set $F$. There is a function $g\in C^k(\mathbb R^n)$ with
\[
\partial^\alpha g=f_\alpha\quad\text{on }F\qquad(|\alpha|\le k)
\]
that is smooth on $\mathbb R^n\setminus F$. If $F$ is compact, then we can choose $g$ as a linear function of $f$ with $g(x)=0$ for $\operatorname{dist}(x,F)\ge1$ and $\|g\|_k\le C\|f\|$. Here $C$ depends only on $n$ and $k$, and
\begin{equation}\label{e:whitneynorm}
\|f\|=\max_{|\alpha|\le k}\,\sup_F|f_\alpha|+\max_{|\alpha|\le k}\,\sup_{x\ne y}\frac{|f_\alpha(x)-\partial^\alpha(T_yf)(x)|}{|x-y|^{k-|\alpha|}}\qquad(x,y\in F).
\end{equation}
If $F$ has only one point, then the second term is $0$.
\end{theorem}

\begin{proof}
\emph{The construction.} Let $X=\mathbb R^n\setminus F$ and $d(x)=\operatorname{dist}(x,F)$. The norms $2|\cdot|/d(x)$ vary slowly in $X$ with the constant $2$. Let $x_\nu\in X$ and $\varphi_\nu\in C_c^\infty(X)$ be the points and functions of Theorem~\ref{t:slowpartition} for $d_j=1/(j(j+1))$. So $\sum\varphi_\nu=1$ on $X$, and if $\varphi_\nu$ does not vanish near $x$, then $|x-x_\nu|<\frac12d(x_\nu)$. For every $x\in X$ this is true for at most $N=33^n$ indices $\nu$, and
\begin{equation}\label{e:whitneypartition}
|\partial^\beta\varphi_\nu(x)|\le A_\beta\,d(x)^{-|\beta|}\qquad(x\in X)
\end{equation}
with numbers $A_\beta$ that depend only on $n$ and $\beta$. For every $\nu$ we choose a point $y_\nu\in F$ with $|x_\nu-y_\nu|=d(x_\nu)$. Let
\[
g(x)=\sum_\nu\varphi_\nu(x)\,T_{y_\nu}f(x)\quad(x\in X),\qquad g(x)=f_0(x)\quad(x\in F).
\]
If $|x-x_\nu|<\frac12d(x_\nu)$, then $d(x)>\frac12d(x_\nu)$ and $|x-y_\nu|<\frac32d(x_\nu)<3d(x)$.

\emph{Two Taylor polynomials.} Let $L\subseteq F$ be compact, and let $\omega$ be a function as in \eqref{e:whitneyjet}. Let $y,y'\in L$ and $P=T_{y'}f-T_yf$. This is a polynomial of degree at most $k$ with $|\partial^\alpha P(y)|\le\omega(|y-y'|)|y-y'|^{k-|\alpha|}$. We expand $\partial^\gamma P$ at the point $y$ and get
\begin{equation}\label{e:twotaylor}
|\partial^\gamma P(x)|\le\sum_{|\beta|\le k-|\gamma|}|\partial^{\gamma+\beta}P(y)|\frac{|x-y|^{|\beta|}}{\beta!}\le e^n\omega(|y-y'|)\,(|x-y|+|y-y'|)^{k-|\gamma|}
\end{equation}
for $x\in\mathbb R^n$ and $|\gamma|\le k$, because $\sum1/\beta!\le e^n$.

\emph{The main estimate.} Let $x\in X$ and $y\in F$ be points of a given ball, and let $x^*\in F$ be a point with $|x-x^*|=d(x)$. The points $y$, $x^*$ and $y_\nu$ with $|x-y_\nu|<3d(x)$ belong to a compact set $L\subseteq F$ that depends only on the ball. We show that
\begin{equation}\label{e:whitneymain}
|\partial^\gamma g(x)-\partial^\gamma(T_yf)(x)|\le C_1\,\omega(4|x-y|)\,|x-y|^{k-|\gamma|}\qquad(|\gamma|\le k),
\end{equation}
where $C_1$ depends only on $n$ and $k$. By the product rule the left-hand side is the absolute value of
\[
\sum_{\beta\le\gamma}\binom\gamma\beta\sum_\nu\partial^\beta\varphi_\nu(x)\,\partial^{\gamma-\beta}(T_{y_\nu}f-T_yf)(x) .
\]
Let $r=|x-y|$. Then $d(x)\le r$. If $\varphi_\nu(x)\ne0$, then $|y_\nu-y|\le3d(x)+r\le4r$. Since $\sum\varphi_\nu(x)=1$, the term with $\beta=0$ is at most $e^n\omega(4r)(5r)^{k-|\gamma|}$ by \eqref{e:twotaylor}. If $\beta\ne0$, then $\sum_\nu\partial^\beta\varphi_\nu(x)=0$. So we may replace $T_yf$ by $T_{x^*}f$ in the terms with this $\beta$. If $\varphi_\nu$ does not vanish near $x$, then $|y_\nu-x^*|\le4d(x)$. By \eqref{e:whitneypartition} and \eqref{e:twotaylor} the sum over $\nu$ is at most
\[
NA_\beta\,d(x)^{-|\beta|}\,e^n\omega(4d(x))\,(5d(x))^{k-|\gamma|+|\beta|}\le NA_\beta e^n5^k\,\omega(4r)\,r^{k-|\gamma|} .
\]
This proves \eqref{e:whitneymain}.

\emph{The derivatives.} For $|\gamma|\le k$ let $g_\gamma=\partial^\gamma g$ on $X$ and $g_\gamma=f_\gamma$ on $F$. By \eqref{e:whitneymain} and \eqref{e:whitneyjet} we have, for $y\in F$ and $x\in\mathbb R^n$, $x\to y$,
\[
g_\gamma(x)=\partial^\gamma(T_yf)(x)+o(|x-y|^{k-|\gamma|}) .
\]
So $g_\gamma$ is continuous at $y$. If $|\gamma|<k$, then $g_\gamma$ is differentiable at $y$, and its partial derivatives are $f_{\gamma+e_i}(y)$. This means that $g_\gamma$ has the partial derivatives $g_{\gamma+e_i}$ at every point of $\mathbb R^n$, and they are continuous. Therefore $g\in C^k(\mathbb R^n)$ and $\partial^\gamma g=g_\gamma$.

\emph{The bound.} Let $F$ be compact. Then $\|f\|<\infty$ by \eqref{e:whitneyjet} with $L=F$. From here on we use only that $\|f\|<\infty$; so the bound is also true for an unbounded closed set $F$ if $\|f\|<\infty$. In \eqref{e:whitneymain} we can take the constant function $\omega=\|f\|$, because we did not use there that $\omega(t)\to0$. For $d(x)\le1$ and $y=x^*$ we get $|\partial^\gamma g(x)|\le(e^n+C_1)\|f\|$. Let $\chi$ be the convolution of the characteristic function of the set $\{x:d(x)\le\frac12\}$ with a nonnegative test function that has the integral $1$ and vanishes for $|x|\ge\frac14$. Then $\chi=1$ near $F$, $\chi(x)=0$ for $d(x)\ge1$, and the derivatives of $\chi$ have bounds that depend only on $n$ and the order. So $\chi g$ has the required properties. The points $y_\nu$ and the functions $\varphi_\nu$ and $\chi$ do not depend on $f$, so $\chi g$ is a linear function of $f$.
\end{proof}

Whitney divided the complement of $F$ into cubes whose size is comparable to their distance from $F$. This decomposition is useful for many other purposes. A \emph{dyadic cube}\index{dyadic cube} is a set of the form $2^i(g+[0,1]^n)$ with $i\in\mathbb Z$ and $g\in\mathbb Z^n$. If two dyadic cubes have an interior point in common, then one of them contains the other one.

\begin{proposition}[Whitney's cubes]\label{p:whitneycubes}\tagat{0JZJ}\index{Whitney's cubes}\nobreak 
Let $F\subsetneq\mathbb R^n$ be closed and not empty, $X=\mathbb R^n\setminus F$ and $d(x)=\operatorname{dist}(x,F)$. There are dyadic cubes $Q_1,Q_2,\dots$ with the union $X$ and with disjoint interiors such that
\[
\operatorname{diam}Q_j\le\operatorname{dist}(Q_j,F)\le3\operatorname{diam}Q_j .
\]
Let $Q_j^*$ be the cube with the same centre as $Q_j$ that is larger by the factor $\frac98$. No point belongs to more than $(10\sqrt n)^n$ of the cubes $Q_j^*$. There are functions $\varphi_j\in C_c^\infty(X)$ with $\varphi_j\ge0$, $\operatorname{supp}\varphi_j\subset Q_j^*$ and $\sum\varphi_j=1$ on $X$ such that
\[
|\partial^\alpha\varphi_j(x)|\le A_\alpha\,d(x)^{-|\alpha|}\qquad(x\in X)
\]
with numbers $A_\alpha$ that depend only on $n$ and $\alpha$.
\end{proposition}

\begin{proof}
Let $\mathcal Q$ be the set of all dyadic cubes $Q$ with $\operatorname{diam}Q\le\operatorname{dist}(Q,F)$. Every $x\in X$ belongs to a cube in $\mathcal Q$, for example to every dyadic cube $Q$ with $x\in Q$ and $\operatorname{diam}Q\le\frac12d(x)$. If $x\in Q\in\mathcal Q$, then $\operatorname{diam}Q\le d(x)$. So every cube in $\mathcal Q$ is contained in a maximal one, and we take the maximal ones as $Q_1,Q_2,\dots$. Their interiors are disjoint. Let $Q$ be one of them, and let $Q'\supset Q$ be the dyadic cube with $\operatorname{diam}Q'=2\operatorname{diam}Q$. Then $\operatorname{dist}(Q',F)<2\operatorname{diam}Q$, and every point of $Q'$ has a distance of at most $\operatorname{diam}Q$ from $Q$. Hence $\operatorname{dist}(Q,F)\le3\operatorname{diam}Q$.

Let $x\in Q_j^*$ and $r=\operatorname{diam}Q_j$. The distance of $x$ from $Q_j$ is at most $\frac1{16}r$. Therefore $\frac{15}{16}r\le d(x)\le(\frac1{16}+1+3)r=\frac{65}{16}r$. So all cubes $Q_j$ with $x\in Q_j^*$ are contained in the ball with the centre $x$ and the radius $\frac{17}{16}\cdot\frac{16}{15}d(x)=\frac{17}{15}d(x)$, and the lengths of their sides are at least $\frac{16}{65\sqrt n}d(x)$. Since their interiors are disjoint, their number is at most $(\frac{34}{15}\cdot\frac{65}{16}\sqrt n)^n\le(10\sqrt n)^n$. If we do this for all points of the ball with the centre $x$ and the radius $\frac12d(x)$, we see that it meets only finitely many of the cubes $Q_j^*$.

Let $\psi$ be a test function with support in the cube $\max|x_i|<\frac9{16}$ that is $1$ for $\max|x_i|\le\frac12$, with $0\le\psi\le1$. Let $c_j$ be the centre and $s_j$ the length of the sides of $Q_j$, let $\psi_j(x)=\psi((x-c_j)/s_j)$ and $\varphi_j=\psi_j(1-\psi_1)\cdots(1-\psi_{j-1})$. As in the proof of Theorem~\ref{t:partition} we get $\sum\varphi_j=1$ on $X$. A derivative $\partial^\alpha\psi_i$ is bounded by a constant times $s_i^{-|\alpha|}$, and $s_i\ge\frac{16}{65\sqrt n}d(x)$ on the support of $\psi_i$. Near a given point at most $(10\sqrt n)^n$ of the functions $\psi_i$ are not $0$, because their supports form a locally finite family of closed sets with $\operatorname{supp}\psi_i\subset Q_i^*$. So the inequality follows from the product rule.
\end{proof}

We can also use these functions $\varphi_j$ in the proof of Theorem~\ref{t:whitney}, with points $y_j\in F$ that have the smallest distance from $Q_j$. Only the constants change.

\begin{theorem}[Whitney]\label{t:whitneysmooth}\tagat{0JZK}\nobreak 
Let $F\subset\mathbb R^n$ be closed, and for every $\alpha\in\mathbb N^n$ let $f_\alpha:F\to\mathbb C$ be a function such that $(f_\alpha)_{|\alpha|\le k}$ is a Whitney jet of order $k$ for every $k$. There is a function $g\in C^\infty(\mathbb R^n)$ with $\partial^\alpha g=f_\alpha$ on $F$ for all $\alpha$.
\end{theorem}

\begin{proof}
First let $F$ be compact. For every $k$ let $g_k\in C^k(\mathbb R^n)$ be a function as in Theorem~\ref{t:whitney} for the jet $(f_\alpha)_{|\alpha|\le k}$. The derivatives of order at most $k$ of $g_{k+1}-g_k$ vanish on $F$. By Lemma~\ref{l:flatcutoff} there is a test function $\chi_k$ that is $1$ near $F$ such that $\|\chi_k(g_{k+1}-g_k)\|_k\le2^{-k}$. We take
\[
g=g_0+\sum_{k=0}^\infty\chi_k(g_{k+1}-g_k) .
\]
For every $m\ge0$ we have
\[
g=g_m-\sum_{k<m}(1-\chi_k)(g_{k+1}-g_k)+\sum_{k\ge m}\chi_k(g_{k+1}-g_k) .
\]
The first sum is finite. It is a smooth function that vanishes near $F$, because the functions $g_k$ are smooth outside $F$. The terms of the second sum belong to $C^m$, their norms $\|\cdot\|_m$ are at most $2^{-k}$, and their derivatives of order at most $m$ vanish on $F$. So $g\in C^m(\mathbb R^n)$ and $\partial^\alpha g=\partial^\alpha g_m=f_\alpha$ on $F$ for $|\alpha|\le m$. This is true for all $m$.

In general let $\psi_1,\psi_2,\dots\in C_c^\infty(\mathbb R^n)$ be a partition of unity with locally finite supports. By the first part there are functions $g_i\in C^\infty(\mathbb R^n)$ with $\partial^\alpha g_i=f_\alpha$ on $F\cap\operatorname{supp}\psi_i$ for all $\alpha$; if this set is empty, then we take $g_i=0$. Let $g=\sum\psi_ig_i$. At a point of $F$ we have
\[
\partial^\alpha g=\sum_i\sum_{\beta\le\alpha}\binom\alpha\beta\,\partial^{\alpha-\beta}\psi_i\,\partial^\beta g_i=\sum_{\beta\le\alpha}\binom\alpha\beta f_\beta\,\sum_i\partial^{\alpha-\beta}\psi_i=f_\alpha .\qedhere
\]
\end{proof}

If $F$ is one point, then this is Borel's theorem~\ref{t:borel} for numbers. In this case all polynomials $T_{y_\nu}f$ in the construction are equal, and the proof is the first proof that we gave there.

In Theorem~\ref{t:whitney} the function $g$ is a continuous linear function of $f$. If derivatives of all orders are given, then this is not always possible, not even if $F=\{0\}$. Suppose that $E$ is a linear map from the space of all families $f=(f_\alpha)$ of numbers to $C^\infty(\mathbb R^n)$ with $\partial^\alpha(Ef)(0)=f_\alpha$ for all $\alpha$, and that $E$ is continuous for the convergence of every single number $f_\alpha$. Then there are numbers $C$ and $N$ with
\[
\sup_{|x|\le1}|Ef(x)|\le C\max_{|\alpha|\le N}|f_\alpha| .
\]
If $f_\alpha=0$ for $|\alpha|\le N$, then $Ef=0$ in the unit ball, and so $f=0$. But there are such families with $f\ne0$. But for an interval on the line and for a closed half-space there are continuous linear maps of this kind. They were found by Mityagin \cite{Mit61} and Seeley \cite{See64}. In \hyperref[s:boundary]{Section~8.5} we give such a map for the half-space by an explicit formula. We quote a more general theorem of Frerick, Jord\'a and Wengenroth \cite{FJW16}. For a compact set $F$ there is a linear map $E$ of this kind with $\|Ef\|_k\le C_k\|f\|$ for all $k$, where $\|f\|$ is the norm \eqref{e:whitneynorm} of $(f_\alpha)_{|\alpha|\le k}$, if and only if there is a number $\varrho>0$ with the following property: for $a\in F$ and $0<r<1$ there is no hyperplane through $a$ whose distance from all points $x\in F$ with $|x-a|\le r$ is at most $\varrho r$.

\subsection*{Distributions with support in a compact set}

Let $F\subset\mathbb R^n$ be compact and not empty. We write $J^k(F)$ for the space of the Whitney jets of order $k$ on $F$ with the norm \eqref{e:whitneynorm}. It is a Banach space, because the limit of a Cauchy sequence for this norm satisfies \eqref{e:whitneyjet} too. For $\varphi\in C^k(\mathbb R^n)$ let $j\varphi=(\partial^\alpha\varphi|_F)_{|\alpha|\le k}$ be the jet of $\varphi$ on $F$. If $K$ is a compact convex neighbourhood of $F$, then Taylor's formula gives $\|j\varphi\|\le C\|\varphi\|_{k,K}$.

\begin{theorem}\label{t:whitneydual}\tagat{0074}\nobreak 
For every continuous linear form $l$ on $J^k(F)$ the formula $u(\varphi)=l(j\varphi)$ defines a distribution $u$ on $\mathbb R^n$ with $\operatorname{supp}u\subseteq F$ whose order is at most $k$. Every distribution with these properties comes from exactly one $l$. In particular, for each of them there is a number $C$ with
\[
|u(\varphi)|\le C\,\|j\varphi\|\qquad(\varphi\in C^k(\mathbb R^n)).
\]
\end{theorem}

\begin{proof}
Let $l$ be given. Then $|u(\varphi)|\le C\|j\varphi\|\le C'\|\varphi\|_{k,K}$, and $u(\varphi)=0$ if $\varphi$ vanishes near $F$. Conversely let $u$ be a distribution of order at most $k$ with $\operatorname{supp}u\subseteq F$. By Theorem~\ref{t:whitney} there is a linear map $E:J^k(F)\to C_c^k(\mathbb R^n)$ with $jEf=f$ and $\|Ef\|_k\le C\|f\|$, and all functions $Ef$ have their supports in one compact set. We put $l(f)=u(Ef)$. This is a continuous linear form. For $\varphi\in C^k(\mathbb R^n)$ the derivatives of order at most $k$ of $\varphi-Ej\varphi$ vanish on $F$. By Theorem~\ref{t:vanishing} we have $u(\varphi)=u(Ej\varphi)=l(j\varphi)$.

If $l(j\varphi)=0$ for all test functions $\varphi$, then $l=0$. For let $f\in J^k(F)$. There are test functions $\varphi_i$ with supports in a fixed compact set and $\|\varphi_i-Ef\|_k\to0$. Hence $j\varphi_i\to jEf=f$ and $l(f)=0$.
\end{proof}

Since $F$ is compact, every distribution with support in $F$ has a finite order. So the theorem describes all of them.

The norm of $j\varphi$ contains differences between different points of $F$. When can we omit them? Example~\ref{x:supportestimate} shows that this is not always possible. We begin with the general form of this example.

\begin{proposition}\label{p:components}\tagat{006U}\nobreak 
Let $F\subset\mathbb R^n$ be a compact set with infinitely many connected components. There is a distribution $u$ of order at most $1$ with $\operatorname{supp}u\subseteq F$ such that for no numbers $C$ and $m$ the estimate $|u(\varphi)|\le C\|\varphi\|_{m,F}$ is true for all $\varphi\in C^\infty(\mathbb R^n)$.
\end{proposition}

\begin{proof}
We can divide $F$ into two disjoint nonempty compact sets, one of which has infinitely many components. We divide this one again, and so on. In this way we get disjoint nonempty compact sets $F_1,F_2,\dots\subset F$ such that every set $F\setminus F_j$ is compact. Let $x_j\in F_j$. If we omit some of the sets, then we may assume that the sequence $x_j$ has a limit $x_0\in F$ and that $|x_j-x_0|\le2^{-j}$. Then $x_0\notin F_j$, because the compact set $F\setminus F_j$ contains all $x_i$ with $i\ne j$. As in Example~\ref{x:supportestimate}
\[
u(\varphi)=\sum_{j=1}^\infty\bigl(\varphi(x_j)-\varphi(x_0)\bigr)
\]
is a distribution of order at most $1$, and its support is contained in $F$. For every $N$ there is a test function $\varphi$ that is $1$ near $F_1\cup\dots\cup F_N$ and $0$ near the other points of $F$. We have $u(\varphi)=N$, and $\|\varphi\|_{m,F}=1$ for all $m$.
\end{proof}

The following proposition contains a sufficient condition.

\begin{proposition}\label{p:curves}\tagat{00A6}\nobreak 
Let $F$ be a compact set with finitely many connected components. Let $0<\gamma\le1$ and $Q>0$ be numbers such that any two points $x$ and $y$ of the same component can be joined by a curve in $F$ whose length is at most $Q|x-y|^\gamma$. Let $k\ge0$ and $m$ be integers with $m\gamma\ge k$. For every distribution $u$ of order at most $k$ with $\operatorname{supp}u\subseteq F$ there is a number $C$ with
\[
|u(\varphi)|\le C\,\|\varphi\|_{m,F}\qquad(\varphi\in C^\infty(\mathbb R^n)).
\]
\end{proposition}

\begin{proof}
By Theorem~\ref{t:whitneydual} it is enough to show that $\|j\varphi\|\le C\|\varphi\|_{m,F}$ for the jet of order $k$. We have $m\ge k$. Let $x,y\in F$ and $|\alpha|\le k$. If $|x-y|$ is larger than a fixed positive number, then the quotient in \eqref{e:whitneynorm} is bounded by a constant times $\|\varphi\|_{k,F}$. This is the case if $x$ and $y$ belong to different components. So we may assume that $x$ and $y$ belong to the same component and that $|x-y|\le1$. Let $s\mapsto x(s)$, $0\le s\le l$, be a curve in $F$ from $y$ to $x$, parametrized by its length, with $l\le Q|x-y|^\gamma$. Let $\psi=\varphi-P$, where $P$ is the Taylor polynomial of $\varphi$ of degree $m$ at $y$. For $|\alpha|=m$ we have $|\partial^\alpha\psi|\le2\|\varphi\|_{m,F}$ on $F$. For $|\alpha|<m$ we have $\partial^\alpha\psi(y)=0$. Since $|x(s)-x(s')|\le|s-s'|$, the function $\partial^\alpha\psi(x(s))$ satisfies a Lipschitz condition. So it is the integral of its derivative, which exists for almost all $s$ and is bounded by $n\max_i|\partial^{\alpha+e_i}\psi(x(s))|$. By induction on $m-|\alpha|$
\[
|\partial^\alpha\psi(x(s))|\le2(ns)^{m-|\alpha|}\|\varphi\|_{m,F}\qquad(|\alpha|\le m).
\]
For $s=l$ and $|\alpha|\le k$ the right-hand side is at most a constant times $|x-y|^{\gamma(m-|\alpha|)}\|\varphi\|_{m,F}$, and $\gamma(m-|\alpha|)\ge k-|\alpha|$. The Taylor polynomial of degree $k$ differs from $P$ by terms with $|\beta|>k$. Their derivatives of order $|\alpha|$ are bounded by a constant times $|x-y|^{k-|\alpha|}\|\varphi\|_{m,F}$. This proves the statement.
\end{proof}

\begin{example}\label{x:cusp}\tagat{00A7}\nobreak 
The cusp $F=\{(t^2,t^3):-1\le t\le1\}$ in $\mathbb R^2$ has the property of Proposition~\ref{p:curves} with $\gamma=\frac23$. For $s<0<t$ the length of the arc between the points with the parameters $s$ and $t$ is at most $\frac12\sqrt{13}\,(s^2+t^2)$, and the distance of the points is at least $|s|^3+t^3\ge2^{-1/2}(s^2+t^2)^{3/2}$. If $s$ and $t$ have the same sign, then the length is at most a constant times the distance. So for a distribution of order $k$ with support in $F$ we need at most $\lceil\frac32k\rceil$ derivatives of $\varphi$ on $F$.

This number is the best one. For let $0\le m<\frac32k$, and suppose that for every distribution $u$ of order at most $k$ with $\operatorname{supp}u\subseteq F$ there is a number $C$ with $|u(\varphi)|\le C\|\varphi\|_{m,F}$ for all $\varphi\in C^\infty(\mathbb R^2)$. By Theorem~\ref{t:whitneydual} every continuous linear form on $J^k(F)$ is then bounded on the set of the jets $j\varphi$ with $\|\varphi\|_{m,F}\le1$. By the theorem of Banach and Steinhaus this set is bounded in $J^k(F)$. But let $\rho\in C_c^\infty((\frac12,2))$ with $\rho(1)=1$, and for $0<\delta\le1$ let $\theta_\delta\in C^\infty(\mathbb R)$ be a function with $\theta_\delta(s)=0$ for $s\le0$ and $\theta_\delta(s)=1$ for $s\ge(\delta/2)^{3/2}$. We take $\varphi_\delta(x)=\delta^m\rho(x_1/\delta)\theta_\delta(x_2)$. Near a point of $F$ with $x_2>0$ this is $\delta^m\rho(x_1/\delta)$, because $x_2=x_1^{3/2}$ there, and near the other points of $F$ it is $0$. So $\|\varphi_\delta\|_{m,F}\le\max_{j\le m}\sup|\rho^{(j)}|$ for all $\delta$. For the points $x=(\delta,\delta^{3/2})$ and $y=(\delta,-\delta^{3/2})$ of $F$ we have $\varphi_\delta(x)=\delta^m$, and all derivatives of $\varphi_\delta$ vanish at $y$. Hence $\|j\varphi_\delta\|\ge\delta^m/(2\delta^{3/2})^k=2^{-k}\delta^{m-3k/2}$. This tends to $\infty$ for $\delta\to0$, a contradiction.
\end{example}

\begin{theorem}\label{t:quasiconvex}\tagat{0JZL}\nobreak 
Let $F\subset\mathbb R^n$ be compact and not empty. The following conditions are equivalent.
\begin{enumerate}
\item[(a)] For every distribution $u$ of order at most $1$ with $\operatorname{supp}u\subseteq F$ there is a number $C$ with $|u(\varphi)|\le C\|\varphi\|_{1,F}$ for all $\varphi\in C^\infty(\mathbb R^n)$.
\item[(b)] For every $k\ge0$ and every distribution $u$ of order at most $k$ with $\operatorname{supp}u\subseteq F$ there is a number $C$ with $|u(\varphi)|\le C\|\varphi\|_{k,F}$ for all $\varphi\in C^\infty(\mathbb R^n)$.
\item[(c)] $F$ has only finitely many connected components, and there is a number $Q$ such that any two points $x$ and $y$ of the same component can be joined by a curve in $F$ whose length is at most $Q|x-y|$.
\end{enumerate}
\end{theorem}

\begin{proof}
By Proposition~\ref{p:curves} with $\gamma=1$ and $m=k$ (c) implies (b), and it is clear that (b) implies (a). Let (a) be true.

\emph{A uniform estimate.} We consider the set of the jets $j\varphi\in J^1(F)$ of all $\varphi\in C^\infty(\mathbb R^n)$ with $\|\varphi\|_{1,F}\le1$. By Theorem~\ref{t:whitneydual} and (a) every continuous linear form on $J^1(F)$ is bounded on this set. By the theorem of Banach and Steinhaus the set is bounded in the Banach space $J^1(F)$. Therefore there is a number $C\ge1$ with
\begin{equation}\label{e:lipschitzonF}
|\varphi(x)-\varphi(y)|\le C\,|x-y|\,\|\varphi\|_{1,F}\qquad(x,y\in F,\ \varphi\in C^\infty(\mathbb R^n)).
\end{equation}

\emph{The components.} By Proposition~\ref{p:components} $F$ has only finitely many components. Let $F_0$ be one of them. If we multiply $\varphi$ by a test function that is $1$ near $F_0$ and $0$ near $F\setminus F_0$, then we see that \eqref{e:lipschitzonF} is true for $F_0$ in place of $F$.

\emph{Points near each other.} Let $x_0,y_0\in F_0$ be different points with $C|x_0-y_0|\le\frac12$. Let $\eps>0$, and let $U$ be the set of all points whose distance from $F_0$ is less than $\eps$. This is a connected open set. For $x\in U$ let $e(x)$ be the infimum of the lengths of the polygons in $U$ from $x_0$ to $x$, and let $h(x)=\min(e(x),e(y_0))$. If the segment from $x$ to $x'$ is contained in $U$, then $|h(x)-h(x')|\le|x-x'|$. We convolve $h$ with a nonnegative test function of integral $1$ whose support is contained in a small ball around $0$ with the radius $\eta$. This gives a function $h_\eta$ that is smooth near $F_0$ with $0\le h_\eta\le e(y_0)$ and $|\partial_ih_\eta|\le1$, and $|h_\eta-h|\le\eta$ on $F_0$. We may change $h_\eta$ far from $F_0$ so that it is smooth on $\mathbb R^n$. By \eqref{e:lipschitzonF} for $F_0$
\[
|h_\eta(x_0)-h_\eta(y_0)|\le C\,|x_0-y_0|\max(1,e(y_0)) .
\]
For $\eta\to0$ we get $e(y_0)\le C|x_0-y_0|\max(1,e(y_0))$, because $h(x_0)=0$ and $h(y_0)=e(y_0)$. Since $C|x_0-y_0|\le\frac12$ and $e(y_0)>0$, we have $e(y_0)<1$ and $e(y_0)\le C|x_0-y_0|$. So for every $\eps>0$ there is a curve from $x_0$ to $y_0$ in the $\eps$-neighbourhood of $F_0$ whose length is at most $C|x_0-y_0|+\eps$. We parametrize these curves by $[0,1]$, proportionally to the length. By the theorem of Arzel\`a and Ascoli a sequence of them with $\eps\to0$ converges uniformly to a curve in $F_0$, and its length is at most $C|x_0-y_0|$.

\emph{Points far from each other.} We consider finite sequences of points of $F_0$ in which consecutive points have a distance of at most $1/(2C)$. The set of all points that can be reached from a given point by such sequences is open and closed in $F_0$. So it is $F_0$, because $F_0$ is connected. Since $F_0$ is covered by finitely many balls of radius $1/(2C)$ whose centres belong to $F_0$, there is a number $M$ such that any two points $x$ and $y$ of $F_0$ are the first and the last point of such a sequence with at most $M+1$ points. So they can be joined by a curve in $F_0$ of length at most $M/2$. If $C|x-y|>\frac12$, this is at most $MC|x-y|$. So (c) holds with $Q=MC$.
\end{proof}

For example, every compact convex set satisfies the conditions of the theorem. The cusp $F$ of Example~\ref{x:cusp} does not satisfy (c). For a curve in $F$ from $(t^2,-t^3)$ to $(t^2,t^3)$ goes through $0$, so its length is at least $2t^2$, but the distance of the two points is $2t^3$. So there is a distribution $u$ of order $1$ with support in $F$ for which $|u(\varphi)|$ cannot be estimated by $\|\varphi\|_{1,F}$. By the example $\|\varphi\|_{2,F}$ is always enough.

\subsection*{Functions without derivatives}

In Whitney's theorem the derivatives on $F$ are given. It is a different question whether a function $f:F\to\mathbb R$ alone is the restriction of a function in $C^k(\mathbb R^n)$. We quote an answer. Let $C^{k-1,1}(\mathbb R^n)$ be the space of the functions in $C^{k-1}(\mathbb R^n)$ whose derivatives of order $k-1$ satisfy a Lipschitz condition. Fefferman proved the following theorem \cite[Theorem A]{Fef05}. For given $k,n\ge1$ there is a number $N$ such that for every set $F\subseteq\mathbb R^n$ and every function $f:F\to\mathbb R$ the following condition is sufficient for the existence of a function $g\in C^{k-1,1}(\mathbb R^n)$ with $g=f$ on $F$: there is a number $M$ such that for any $N$ different points $x_1,\dots,x_N\in F$ there are polynomials $P_1,\dots,P_N$ of degree at most $k-1$ with $P_i(x_i)=f(x_i)$ and
\[
|\partial^\beta P_i(x_i)|\le M,\qquad|\partial^\beta(P_i-P_j)(x_i)|\le M|x_i-x_j|^{k-|\beta|}\qquad(|\beta|\le k-1).
\]
So it is enough to look at $N$ points at a time. The condition is clearly necessary if $g$ and its derivatives are bounded. The space $C^k(\mathbb R^n)$ is treated in \cite{Fef06}.

\subsection*{Notes}

Theorem~\ref{t:whitney} is due to Whitney \cite{Whi34}, and so is Theorem~\ref{t:whitneysmooth}. We follow the proof in \cite[Theorem 2.3.6]{HorI}, but we estimate all derivatives at once and write down the constants. So we see that $C$ depends only on $n$ and $k$. For functions whose derivatives satisfy a H\"older condition this is a theorem in Stein's book \cite[p.~177]{Ste70}. Proposition~\ref{p:curves} is \cite[Theorems 2.3.10 and 2.3.11]{HorI}, and Proposition~\ref{p:components} is \cite[Example 2.3.2]{HorI}; they are due to Schwartz. The estimate in Theorem~\ref{t:whitneydual} and the necessity of the condition on curves in Theorem~\ref{t:quasiconvex} were proved by Glaeser \cite{Gla58}; see \cite[Corollary 2.3.8, Theorem 2.3.9 and p.~53]{HorI}. Our proof of the second statement follows Hörmander. Mityagin also proved that there is no continuous linear map of the families $f$ for a point \cite[Proposition~21]{Mit61}. Compact sets with the property of Proposition~\ref{p:curves} are sometimes called regular in the sense of Whitney.

\chapter{Derivatives and products}

Every distribution can be differentiated as often as we like. We study primitives, differential equations on the line, and functions whose derivatives in the sense of distributions are again functions. Such functions are absolutely continuous on almost all lines, and they can be approximated by smooth functions. The product of two distributions is defined only under conditions, and a theorem of Schwartz shows why there is no good product for all pairs. Division is easier: it is possible to divide by every analytic function that does not vanish identically. After that we turn to inequalities. The positive distributions are the positive measures, and with them we study convex and subharmonic functions. The last section treats functions whose derivatives are measures, and sets of finite perimeter, for which there is a formula of Gauss and Green although the boundary need not be smooth.

\section{Derivatives and primitives}\label{s:derivatives}

In \hyperref[s:support]{Section~1.4} we defined the derivatives of a distribution $u$ on an open set $X\subseteq\mathbb R^n$ and its product with a function $f\in C^\infty(X)$ by
\[
(\partial^\alpha u)(\varphi)=(-1)^{|\alpha|}u(\partial^\alpha\varphi),\qquad(fu)(\varphi)=u(f\varphi)\qquad(\varphi\in C_c^\infty(X)).
\]
Now we study these operations. Every distribution on an interval has a primitive, and two primitives differ by a constant. Therefore an ordinary differential equation with smooth coefficients and leading coefficient $1$ has only classical solutions, if the right-hand side is continuous. We also ask when a derivative in the sense of distributions is a derivative in the usual sense, and what the orders of the derivatives say about a distribution.

\begin{proposition}\label{p:rules}\tagat{0JZM}\nobreak 
Let $u\in\mathcal D'(X)$ and $f\in C^\infty(X)$.
\begin{enumerate}
\item[(a)] For all multi-indices $\alpha$ and $\beta$ we have $\partial^\alpha\partial^\beta u=\partial^{\alpha+\beta}u$ and
\begin{align*}
\partial^\alpha(fu)&=\sum_{\beta\le\alpha}\binom\alpha\beta\,\partial^\beta f\;\partial^{\alpha-\beta}u,\\
f\,\partial^\alpha u&=\sum_{\beta\le\alpha}(-1)^{|\beta|}\binom\alpha\beta\,\partial^{\alpha-\beta}(\partial^\beta f\;u).
\end{align*}
\item[(b)] If $u_j\to u$ in $\mathcal D'(X)$, then $\partial^\alpha u_j\to\partial^\alpha u$ and $fu_j\to fu$ in $\mathcal D'(X)$.
\item[(c)] Let $Y$ be an open set whose closure is a compact subset of $X$. For small real $t$ let $u_t$ be the translated distribution $u_t(\varphi)=u(\varphi(\,\cdot-te_i))$ on $Y$. Then $(u_t-u)/t\to\partial_iu$ in $\mathcal D'(Y)$ for $t\to0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The first formula is true because it is true for test functions. We have $f\partial_i\varphi=\partial_i(f\varphi)-(\partial_if)\varphi$. If we apply $-u$ to both sides, then we get $\partial_i(fu)=f\partial_iu+(\partial_if)u$. The second formula follows by induction. For the third one we apply $(-1)^{|\alpha|}u$ to $\partial^\alpha(f\varphi)=\sum_\beta\binom\alpha\beta\partial^\beta f\,\partial^{\alpha-\beta}\varphi$.

(b) This is clear from the definitions. (c) For $\varphi\in C_c^\infty(Y)$ the functions $(\varphi(x-te_i)-\varphi(x))/t$ converge to $-\partial_i\varphi$ uniformly together with all derivatives.
\end{proof}

For a function $u$ the translated distribution $u_t$ is the function $u(x+te_i)$. So (c) says that the derivative is still the limit of difference quotients.

\subsection*{Primitives on an interval}

\begin{theorem}\label{t:onevariable}\tagat{009S}\nobreak 
Let $I\subseteq\mathbb R$ be an open interval.
\begin{enumerate}
\item[(a)] If $u\in\mathcal D'(I)$ and $u'=0$, then $u$ is a constant.
\item[(b)] For every $v\in\mathcal D'(I)$ there is a distribution $u\in\mathcal D'(I)$ with $u'=v$.
\item[(c)] Let $u\in\mathcal D'(I)$ and $k\ge0$. The order of $u$ is at most $k$ if and only if the order of $u'$ is at most $k+1$.
\item[(d)] A distribution $v\in\mathcal E'(I)$ is the derivative of a distribution $u\in\mathcal E'(I)$ if and only if $v(1)=0$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $\psi_0\in C_c^\infty(I)$ be a function with $\int\psi_0\,dx=1$. For $\varphi\in C_c^\infty(I)$ let
\begin{equation}\label{e:primitivetest}
(S\varphi)(x)=\int_{-\infty}^x\Bigl(\varphi(t)-\psi_0(t)\int\varphi\,ds\Bigr)dt .
\end{equation}
The function in the brackets has the integral $0$. So $S\varphi\in C_c^\infty(I)$, and
\[
(S\varphi)'=\varphi-\psi_0\int\varphi\,ds,\qquad S(\varphi')=\varphi .
\]
If the supports of $\psi_0$ and $\varphi$ are contained in $[a,b]\subset I$, then the support of $S\varphi$ is contained in $[a,b]$, and $\|S\varphi\|_{k+1}\le C\|\varphi\|_k$ for all $k\ge0$, where $C$ depends only on $a$, $b$, $k$ and $\psi_0$.

(a) We have $u((S\varphi)')=-u'(S\varphi)=0$. So the first formula gives $u(\varphi)=u(\psi_0)\int\varphi\,dx$.

(b) Let $u(\varphi)=-v(S\varphi)$. This is a distribution, and $u'(\varphi)=-u(\varphi')=v(S(\varphi'))=v(\varphi)$.

(c) If the order of $v$ is at most $k+1$, then the order of the distribution $u$ in (b) is at most $k$ by the estimate for $S$. By (a) every other primitive of $v$ differs from it by a constant. The converse is clear.

(d) If $u\in\mathcal E'(I)$, then $u'(1)=-u(0)=0$. Conversely let $v(1)=0$ and $\operatorname{supp}v\subseteq[a,b]\subset I$. Let $u$ be a primitive of $v$. By (a) it is a constant to the left of $a$ and a constant $c$ to the right of $b$. We may assume that the first constant is $0$. Let $\chi\in C_c^\infty(I)$ be $1$ in a neighbourhood of $[a,b]$. Then $0=v(1)=v(\chi)=-u(\chi')=-c\int_b^\infty\chi'\,dx=c$. So the support of $u$ is contained in $[a,b]$.
\end{proof}

If $u^{(m)}=0$, then $u$ is a polynomial of degree less than $m$. This follows from (a) by induction. So all solutions of the equation $u^{(m)}=v$ are $u_0+q$, where $u_0$ is one of them and $q$ is a polynomial of degree less than $m$. If the order of $v$ is at most $k$, then the order of $u$ is at most $\max(k-m,0)$ by (c).

By (d) and induction a distribution $v\in\mathcal E'(\mathbb R)$ has the form $v=u^{(m)}$ with $u\in\mathcal E'(\mathbb R)$ if and only if $v(x^j)=0$ for all $j<m$. Then $u$ is unique, its support is contained in the smallest interval that contains the support of $v$, and $v(F)=(-1)^mu(F^{(m)})$ for all $F\in C^\infty(\mathbb R)$. This is \emph{Peano's formula}\index{Peano's formula} for the error of quadrature formulas.

\begin{example}\label{x:peano}\tagat{0JZN}\nobreak 
For $0<a<1$ let $v(F)=\int_{-1}^1F\,dx-F(a)-F(-a)$. We have $v(1)=v(x)=v(x^3)=0$ and $v(x^2)=\frac23-2a^2$. So $v$ is the fourth derivative of a distribution $u$ with compact support only for $a=\frac1{\sqrt3}$. Then $u$ is an even function in $C^2(\mathbb R)$ that vanishes for $|x|\ge1$, and
\[
u(x)=\tfrac1{24}(1-x)^4-\tfrac16\max(a-x,0)^3\qquad(0\le x\le1).
\]
On $[0,a]$ the function $u''(x)=\frac12(1-x)^2-(a-x)$ is increasing, $u'(0)=0$ and $u'(a)<0$. So $u'<0$ on $(0,1)$ and $u>0$ on $(-1,1)$. For $F(x)=x^4$ we get $24\int u\,dx=\frac25-\frac29$. Therefore
\[
\Bigl|\int_{-1}^1F\,dx-F\bigl(\tfrac1{\sqrt3}\bigr)-F\bigl(-\tfrac1{\sqrt3}\bigr)\Bigr|=\Bigl|\int_{-1}^1u\,F^{(4)}dx\Bigr|\le\frac1{135}\max_{[-1,1]}|F^{(4)}|
\]
for all $F\in C^4([-1,1])$, with equality for $x^4$. This is the error of Gauss's formula with two nodes.
\end{example}

\begin{theorem}\label{t:ode}\tagat{00H3}\nobreak 
Let $I\subseteq\mathbb R$ be an open interval, $A$ an $N\times N$-matrix of functions in $C^\infty(I)$ and $f\in\mathcal D'(I)^N$. The system
\[
u'+Au=f
\]
has a solution $u\in\mathcal D'(I)^N$. All other solutions are $u+w$, where $w$ is a classical solution of the equation $w'+Aw=0$. If $f\in C^k(I)^N$, then every solution belongs to $C^{k+1}(I)^N$.
\end{theorem}

\begin{proof}
Let $x_0\in I$. There are matrices $E$ and $F$ of smooth functions on $I$ with $E'=EA$, $F'=-AF$ and $E(x_0)=F(x_0)=1$. Since $(EF)'=0$, we have $EF=1$. So $E(x)$ is invertible for all $x\in I$. By the product rule $(Eu)'=E(u'+Au)$. Therefore the system is equivalent to $(Eu)'=Ef$, and Theorem~\ref{t:onevariable} gives all solutions. If $f\in C^k(I)^N$, then the components of $Ef$ have primitives in $C^{k+1}(I)$, and by (a) of that theorem there are no others.
\end{proof}

\begin{corollary}\label{c:ode}\tagat{00H6}\nobreak 
Let $a_0,\dots,a_{m-1}\in C^\infty(I)$ and $f\in\mathcal D'(I)$. The equation
\[
u^{(m)}+a_{m-1}u^{(m-1)}+\dots+a_0u=f
\]
has a solution $u\in\mathcal D'(I)$. If $f\in C^k(I)$, then every solution belongs to $C^{k+m}(I)$.
\end{corollary}

\begin{proof}
The equation says that $(u,u',\dots,u^{(m-1)})$ solves a system as in Theorem~\ref{t:ode} with the right-hand side $(0,\dots,0,f)$. If $f\in C^k(I)$, then $u^{(m-1)}\in C^{k+1}(I)$, and hence $u\in C^{k+m}(I)$.
\end{proof}

It is important that the leading coefficient does not vanish. The Heaviside function $H$, with $H(x)=1$ for $x>0$ and $H(x)=0$ for $x\le0$, is a solution of $xu'=0$ that is not a constant, because $H'=\delta$ and $x\delta=0$. We come back to such equations in \hyperref[s:division]{Section~2.4}.

\begin{proposition}\label{p:jumps}\tagat{01QT}\nobreak 
Let $a\in I$ and $m\ge1$, and let $u$ be a function in $C^m(I\setminus\{a\})$ such that the function $v=u^{(m)}$ on $I\setminus\{a\}$ is integrable in a neighbourhood of $a$. For $j<m$ the limits $u^{(j)}(a+0)$ and $u^{(j)}(a-0)$ from the right and from the left exist, and
\[
u^{(m)}=v+\sum_{j=0}^{m-1}\bigl(u^{(j)}(a+0)-u^{(j)}(a-0)\bigr)\,\delta_a^{(m-1-j)}
\]
as distributions on $I$. Here $\delta_a$ is the point mass at $a$.
\end{proposition}

\begin{proof}
Let $m=1$. On each side of $a$ the difference $u(y)-u(x)$ is the integral of $v$ from $x$ to $y$. So the limits exist, and partial integration on both sides of $a$ gives
\[
-\int u\varphi'\,dx=\int v\varphi\,dx+\bigl(u(a+0)-u(a-0)\bigr)\varphi(a) .
\]
If $m>1$, then we apply this to $u^{(m-1)}$. This function has limits on both sides of $a$, so it is integrable near $a$, and the statement follows by induction on $m$.
\end{proof}

For example, the function $|x|$ on $\mathbb R$ has the derivatives $\operatorname{sgn}x$ and $2\delta$. The function $u(x)=\frac12e^{-|x|}$ satisfies $-u''+u=\delta$, because the jump of $u'$ at $0$ is $-1$. A function can have the derivative $0$ at almost every point without being constant. The Cantor function is an example: it is continuous and increasing, and its derivative as a distribution is a positive measure without atoms on the Cantor set.

\subsection*{Extension beyond an endpoint}

In \hyperref[s:distributions]{Section~1.2} we asked when a distribution on an open set is the restriction of a distribution on a larger set. For functions of one variable primitives give a complete answer.

\begin{theorem}\label{t:endpoint}\tagat{0JZO}\nobreak 
Let $0<b\le\infty$, $k\ge0$ and $f\in\mathcal D'((0,b))$, and let $f_k$ be a distribution on $(0,b)$ with $f_k^{(k)}=f$. There is a distribution of order at most $k$ on $(-\infty,b)$ whose restriction to $(0,b)$ is $f$ if and only if $f_k$ is a measure on $(0,b)$ with
\[
|f_k|\bigl((0,c)\bigr)<\infty\qquad(0<c<b).
\]
If $f$ is a locally integrable function, then this condition means that $\int_0^c|f_k|\,dx<\infty$ for $0<c<b$.
\end{theorem}

\begin{proof}
If the condition holds, then there is a measure $\mu$ on $(-\infty,b)$ that is $f_k$ on $(0,b)$ and $0$ on $(-\infty,0]$. The order of $\mu^{(k)}$ is at most $k$, and its restriction to $(0,b)$ is $f$. Conversely let $u$ be a distribution of order at most $k$ on $(-\infty,b)$ with the restriction $f$. By Theorem~\ref{t:onevariable}(b) and (c) there is a distribution $\mu$ of order $0$ on $(-\infty,b)$ with $\mu^{(k)}=u$. This is a measure. On $(0,b)$ we have $(\mu-f_k)^{(k)}=0$. So $\mu-f_k$ is a polynomial there. Hence $f_k$ is a measure on $(0,b)$, and $|f_k|((0,c))<\infty$.
\end{proof}

We can use Theorem~\ref{t:endpoint} at both endpoints of a finite interval $(a,b)$. Let $f\in\mathcal D'((a,b))$, and let $f_k$ be a distribution on $(a,b)$ with $f_k^{(k)}=f$. Then $f$ is the restriction of a distribution of order at most $k$ on $\mathbb R$ if and only if $f_k$ is a measure with $|f_k|((a,b))<\infty$. For $k=0$ Theorem~\ref{t:endpoint} says that the integral of $|f|$ over $(0,c)$ is finite if the function $f$ is the restriction of a distribution of order $0$. So here an oscillation of $f$ does not help. But it can always reduce the order to $1$.

\begin{proposition}\label{p:phase}\tagat{0016}\nobreak 
For every function $f\in C^1((0,\infty))$ there is a real function $g\in C^2((0,\infty))$ such that $fe^{ig}$ is the restriction of a distribution of order at most $1$ on $\mathbb R$.
\end{proposition}

\begin{proof}
For $0<x\le1$ let $B(x)=1+|f(1)|+\int_x^1(1+|f'|)\,dt$ and $h(x)=x^2/B(x)^2$. We continue $h$ to a positive $C^1$ function on $(0,\infty)$. Since $|f|\le B$ and $-B'=1+|f'|$ on $(0,1]$, we have $|fh|\le x^2$ and
\[
|(fh)'|\le2x+\frac{|f'|}{B^2}+\frac{2(1+|f'|)}{B^2}\le2x+3\Bigl(\frac1B\Bigr)' .
\]
So $(fh)'$ is integrable near $0$, because $0<1/B\le1$. Let $g(x)=\int_1^xdt/h(t)$. The function
\[
f_1(x)=-if(x)h(x)e^{ig(x)}+i\int_0^x(fh)'e^{ig}\,dt
\]
is bounded near $0$, and $f_1'=fe^{ig}$. So Theorem~\ref{t:endpoint} applies with $k=1$.
\end{proof}

\begin{example}\label{x:endpoint}\tagat{003S}\nobreak 
Let $m\in\mathbb C$ and $p>0$. The function
\[
f(x)=x^{-m}\exp(ix^{-p})\qquad(x>0)
\]
is the restriction of a distribution of order at most $k$ on $\mathbb R$ if and only if $k(p+1)>\operatorname{Re}m-1$. For the proof let $s\in\mathbb C$. We have
\[
x^se^{ix^{-p}}=\frac ip\,\frac d{dx}\bigl(x^{s+p+1}e^{ix^{-p}}\bigr)-\frac ip\,(s+p+1)\,x^{s+p}e^{ix^{-p}} .
\]
We apply this formula to the last term again, and so on, until the real part of the exponent is as large as we like. A term whose exponent $r$ has a positive real part has the primitive $\int_0^xt^re^{it^{-p}}dt=O(x^{\operatorname{Re}r+1})$. So $x^se^{ix^{-p}}$ has a primitive that is the sum of $\frac ip\,x^{s+p+1}e^{ix^{-p}}$, finitely many terms $c_jx^{s+p+1+jp}e^{ix^{-p}}$ with $j\ge1$ and a remainder $O(x^N)$, where $N$ is as large as we like. After $k$ steps we get a function $f_k$ with $f_k^{(k)}=f$ and
\[
f_k(x)=x^{k(p+1)-m}e^{ix^{-p}}\bigl((i/p)^k+O(x^p)\bigr)\qquad(x\to0).
\]
The integral of $|f_k|$ near $0$ is finite if and only if $k(p+1)-\operatorname{Re}m>-1$. For the positive function $x^{-m}$ with a real number $m$ the condition is $k>m-1$, by Example~\ref{x:extension}. So the oscillation gains the number $p$ in every integration.

In the same way one finds that $e^{1/x}\exp(ie^{a/x})$ with $a>0$ is the restriction of a distribution of order at most $k$ if and only if $ka\ge1$. For $\exp(ie^{a/x})$ is the product of $\frac iax^2e^{-a/x}$ and its derivative. So the leading term of the $k$-th primitive is $(i/a)^kx^{2k}e^{(1-ka)/x}\exp(ie^{a/x})$. For $a\le0$ the function is not the restriction of a distribution. This follows from Theorem~\ref{t:measureextension}(b), because its real part is larger than $\frac12e^{1/x}$.
\end{example}

\subsection*{Several variables}

Let $Y\subseteq\mathbb R^{n-1}$ be open and $I\subseteq\mathbb R$ an open interval. We write the points of $Y\times I$ as $x=(x',x_n)$.

\begin{theorem}\label{t:independent}\tagat{0JZP}\nobreak 
Let $u$ and $v$ be distributions on $Y\times I$.
\begin{enumerate}
\item[(a)] If $\partial_nu=0$, then there is exactly one distribution $u_0$ on $Y$ with
\[
u(\varphi)=u_0\Bigl(\int\varphi(\,\cdot\,,x_n)\,dx_n\Bigr)\qquad(\varphi\in C_c^\infty(Y\times I)).
\]
\item[(b)] There is a distribution $w$ on $Y\times I$ with $\partial_nw=v$. If the order of $v$ is at most $k$, then there is such a distribution $w$ of order at most $k$.
\end{enumerate}
\end{theorem}

\begin{proof}
We use the map $S$ of \eqref{e:primitivetest} in the variable $x_n$. It maps $C_c^\infty(Y\times I)$ into itself, and $\|S\varphi\|_k\le C\|\varphi\|_k$ if the support of $\varphi$ is contained in a fixed compact set. For $\bar\varphi(x')=\int\varphi(x',x_n)\,dx_n$ we have
\[
\partial_n(S\varphi)(x)=\varphi(x)-\bar\varphi(x')\psi_0(x_n),\qquad S(\partial_n\varphi)=\varphi .
\]
(a) We apply $u$ to the first formula. This gives $u(\varphi)=u_0(\bar\varphi)$ with $u_0(\chi)=u(\chi(x')\psi_0(x_n))$. Conversely $u$ determines $u_0$, because every $\chi\in C_c^\infty(Y)$ is $\bar\varphi$ for $\varphi=\chi(x')\psi_0(x_n)$.

(b) As before we take $w(\varphi)=-v(S\varphi)$.
\end{proof}

\begin{corollary}\label{c:zerogradient}\tagat{0EM2}\nobreak 
Let $X\subseteq\mathbb R^n$ be connected and open and $u\in\mathcal D'(X)$. If $\partial_iu=0$ for $i=1,\dots,n$, then $u$ is a constant. If $\partial^\alpha u=0$ for all $\alpha$ with $|\alpha|=m$, then $u$ is a polynomial of degree less than $m$.
\end{corollary}

\begin{proof}
Let all $\partial_iu$ be $0$. On an open box in $X$ we apply Theorem~\ref{t:independent}(a). For $i<n$ we have $(\partial_iu_0)(\chi)=(\partial_iu)(\chi(x')\psi_0(x_n))=0$. By induction on $n$ the distribution $u_0$ is a constant, and so is $u$ on the box. Since $X$ is connected, $u$ is constant on $X$. For the second statement we use induction on $m$. The derivatives $\partial^\beta u$ with $|\beta|=m-1$ are constants $c_\beta$. All derivatives of order $m-1$ of $u-\sum_{|\beta|=m-1}c_\beta x^\beta/\beta!$ are $0$. So this is a polynomial of degree less than $m-1$.
\end{proof}

There is a dual statement for test functions, from which the first part of the corollary follows again.

\begin{proposition}\label{p:zerointegral}\tagat{0JZQ}\nobreak 
Let $X\subseteq\mathbb R^n$ be connected and open and $\varphi\in C_c^\infty(X)$. There are functions $\varphi_1,\dots,\varphi_n\in C_c^\infty(X)$ with $\varphi=\sum_i\partial_i\varphi_i$ if and only if $\int\varphi\,dx=0$.
\end{proposition}

\begin{proof}
The condition is clearly necessary. Let $\varphi\sim\psi$ mean that $\varphi-\psi=\sum\partial_i\varphi_i$ with $\varphi_i\in C_c^\infty(X)$.

First let $X=X'\times I$ be an open box, where $I$ is an interval, and $\int\varphi\,dx=0$. We use induction on $n$. Let $\rho\in C_c^\infty(I)$ with $\int\rho\,dx_n=1$, and let $\varphi^0(x')=\int\varphi(x',x_n)\,dx_n$. The integral of $\varphi-\varphi^0\rho$ over $x_n$ is $0$ for every $x'$. So $\varphi-\varphi^0\rho=\partial_n\varphi_n$, where $\varphi_n$ is the integral from $-\infty$ to $x_n$ and belongs to $C_c^\infty(X)$. For $n=1$ we have $\varphi^0=0$. For $n>1$ we have $\int\varphi^0\,dx'=0$, and by induction $\varphi^0=\sum_{i<n}\partial_i\psi_i$ with $\psi_i\in C_c^\infty(X')$. Hence $\varphi^0\rho=\sum_{i<n}\partial_i(\psi_i\rho)$.

Now let $X$ be arbitrary. If two test functions with the integral $1$ have their supports in the same box $Q\subset X$, then they are equivalent. Let $Q_1$ and $Q_2$ be two boxes in $X$ with $Q_1\cap Q_2\ne\emptyset$. Then all test functions with the integral $1$ and the support in $Q_1$ or in $Q_2$ are equivalent, because they are equivalent to one with the support in $Q_1\cap Q_2$. Since $X$ is connected, there is a chain of such boxes between any two boxes in $X$. So all test functions with the integral $1$ whose supports are contained in boxes are equivalent to one of them, $\psi$. For an arbitrary $\varphi\in C_c^\infty(X)$ we take a partition of unity and write $\varphi$ as a finite sum of test functions $\chi_j\varphi$ whose supports are contained in boxes. Then $\chi_j\varphi\sim\bigl(\int\chi_j\varphi\,dx\bigr)\psi$, and the sum is $\varphi\sim\bigl(\int\varphi\,dx\bigr)\psi$.
\end{proof}

\begin{theorem}\label{t:gradientpotential}\tagat{0JZR}\nobreak 
Let $X$ be an open box in $\mathbb R^n$ and $f_1,\dots,f_n\in\mathcal D'(X)$. There is a distribution $u$ on $X$ with $\partial_iu=f_i$ for all $i$ if and only if $\partial_if_j=\partial_jf_i$ for all $i$ and $j$.
\end{theorem}

\begin{proof}
The condition is necessary. Let it be true, and let $X=Y\times I$. By Theorem~\ref{t:independent}(b) there is a distribution $u_1$ with $\partial_nu_1=f_n$. The distributions $g_i=f_i-\partial_iu_1$ also satisfy the condition, and $g_n=0$. So $\partial_ng_i=\partial_ig_n=0$, and $g_i$ comes from a distribution $h_i$ on $Y$ as in Theorem~\ref{t:independent}(a). We have $\partial_ih_j=\partial_jh_i$ for $i,j<n$. By induction on $n$ there is a distribution $w_0$ on $Y$ with $\partial_iw_0=h_i$ for $i<n$. Let $w(\varphi)=w_0(\int\varphi(\cdot,x_n)\,dx_n)$. Then $u=u_1+w$ has the required property.
\end{proof}

For other open sets this can be false. On $\mathbb R^2\setminus\{0\}$ the functions $f_1=-x_2/|x|^2$ and $f_2=x_1/|x|^2$ satisfy $\partial_1f_2=\partial_2f_1$. If there were a distribution $u$ with $\partial_iu=f_i$, then it would be a function in $C^1$ by Theorem~\ref{t:classicalderivative}, and the integral of $f_1dx_1+f_2dx_2$ over the unit circle would be $0$. But it is $2\pi$. In \hyperref[s:currents]{Section~8.4} we shall see that only the topology of $X$ matters here.

\subsection*{When the derivatives are functions}

\begin{theorem}\label{t:classicalderivative}\tagat{00KN}\nobreak 
Let $u\in\mathcal D'(X)$.
\begin{enumerate}
\item[(a)] If $\partial^\alpha u$ is a continuous function for all $\alpha$ with $|\alpha|=m$, then $u\in C^m(X)$.
\item[(b)] Let $u$ be a continuous function, and for one $i$ let the distribution $\partial_iu$ be a continuous function $f$. Then the partial derivative of the function $u$ with respect to $x_i$ exists at every point, and it is $f$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) First let $m=1$ and $f_i=\partial_iu$. Let $B$ be a ball with the centre $a$ whose closure is contained in $X$. We choose nonnegative test functions $\rho_j$ on $\mathbb R^n$ with the integral $1$ whose supports shrink to $\{0\}$. For large $j$ let
\[
u_j(x)=u(\rho_j(x-\,\cdot\,))\qquad(x\in B).
\]
By Theorem~\ref{t:parameters} this is a smooth function with $\partial_iu_j(x)=(\partial_iu)(\rho_j(x-\,\cdot\,))=\int\rho_j(x-y)f_i(y)\,dy$. So $\partial_iu_j\to f_i$ uniformly on $B$. Hence the functions
\[
u_j(x)-u_j(a)=\sum_i(x_i-a_i)\int_0^1\partial_iu_j(a+t(x-a))\,dt
\]
converge uniformly on $B$ to a function $g\in C^1(B)$ with $\partial_ig=f_i$. By the proof of Theorem~\ref{t:testdense} $u_j\to u$ in $\mathcal D'(B)$. So the constants $u_j(a)$ converge in $\mathcal D'(B)$ too. Their limit is a constant $c$, and $u=g+c$ on $B$. For $m>1$ we apply this to the distributions $\partial^\beta u$ with $|\beta|=m-1$. They belong to $C^1(X)$. By induction $u\in C^{m-1}(X)$, and so $u\in C^m(X)$.

(b) We may assume that $X=Y\times I$ and $i=n$. Let $c\in I$ and $v(x)=\int_c^{x_n}f(x',t)\,dt$. This is a continuous function, and $\partial_nv=f$ as a distribution, by partial integration. So $w=u-v$ is a continuous function with $\partial_nw=0$. By Theorem~\ref{t:independent}(a) and its proof $w$ comes from the continuous function $w_0(x')=\int w(x',t)\psi_0(t)\,dt$. So $u(x)=v(x)+w_0(x')$ for all $x$. This function has the partial derivative $f$ with respect to $x_n$.
\end{proof}

Conversely, if a function $u$ is differentiable at every point, are its partial derivatives then also the derivatives in the sense of distributions? In general they are not even locally integrable. The function $x^2\sin(1/x^2)$ on $\mathbb R$ is an example. But there is a positive answer for every combination of the derivatives that is locally integrable.

\begin{theorem}\label{t:pointwise}\tagat{01TJ}\nobreak 
\begin{enumerate}
\item[(a)] Let $w=(w_1,\dots,w_n)$ be a vector field on $X$ that is differentiable at every point, and let the function $q(x)=\sum_i\partial_iw_i(x)$ be locally integrable. Then $\sum_i\partial_iw_i=q$ in the sense of distributions.
\item[(b)] Let $a_1,\dots,a_n\in C^1(X)$, and let $b$ be a locally integrable function. Let $u:X\to\mathbb C$ be a function that is differentiable at every point, and let
\[
f(x)=\sum_ia_i(x)\,\partial_iu(x)+b(x)u(x)
\]
be locally integrable. Then this equation is also true in the sense of distributions, that is,
\begin{equation}\label{e:pointwise}
\int u\Bigl(b\varphi-\sum_i\partial_i(a_i\varphi)\Bigr)dx=\int f\varphi\,dx\qquad(\varphi\in C_c^\infty(X)).
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(a) We may assume that $w$ is real. Let $\varphi\in C_c^\infty(X)$ be real. The vector field $\varphi w$, extended by $0$, is differentiable at every point of $\mathbb R^n$, and the sum of the $\partial_i(\varphi w_i)$ is $\varphi q+\sum w_i\partial_i\varphi$. We have to show that the integral of this function is $0$. So we may assume that $X=\mathbb R^n$ and that $w$ vanishes outside a compact set, and we have to show that $\int q\,dx=0$.

Let $Q_0$ be a closed cube whose interior contains the support of $w$, and let $\delta>0$. By the theorem of Vitali and Carath\'eodory there is a lower semicontinuous function $g:Q_0\to(-\infty,\infty]$ with $g(x)>q(x)$ for all $x$ and $\int_{Q_0}g\,dx<\int_{Q_0}q\,dx+\delta$. If $q$ is continuous, we can take $q$ plus a constant. For a closed cube $Q\subseteq Q_0$ with sides parallel to the axes let
\[
F(Q)=\int_{\partial Q}\sum_iw_i\nu_i\,dS-\int_Qg\,dx ,
\]
where $\nu$ is the exterior unit normal on the faces of $Q$ and $dS$ is the surface measure. If we divide $Q$ into cubes, then $F(Q)$ is the sum of the numbers $F$ for these cubes, because the integrals over common faces cancel. We divide $Q_0$ into $2^n$ cubes with half the side length. For one of them, $Q_1$, we have $F(Q_1)\ge2^{-n}F(Q_0)$. We go on in this way and get cubes $Q_0\supset Q_1\supset Q_2\supset\cdots$ with $F(Q_j)/|Q_j|\ge F(Q_0)/|Q_0|$. They have a point $x_0$ in common.

Let $s_j$ be the side length of $Q_j$. On $Q_j$ the vector field $w$ is the sum of a polynomial of degree at most $1$ and an error $o(s_j)$. So $|Q_j|^{-1}\int_{\partial Q_j}\sum w_i\nu_i\,dS\to q(x_0)$. The lower limit of $|Q_j|^{-1}\int_{Q_j}g\,dx$ is at least $g(x_0)$, because $g$ is lower semicontinuous. Hence $F(Q_0)/|Q_0|\le q(x_0)-g(x_0)<0$. Since $w=0$ on $\partial Q_0$, this means that $\int_{Q_0}g\,dx>0$. So $\int q\,dx>-\delta$ for every $\delta>0$. The same is true for $-w$. Therefore $\int q\,dx=0$.

(b) The vector field $(a_1u,\dots,a_nu)$ is differentiable at every point, and the sum of the $\partial_i(a_iu)$ is the locally integrable function $f-bu+u\sum\partial_ia_i$. So (b) follows from (a).
\end{proof}

For $n=1$ part (a) says that a function on an interval that is differentiable at every point is the integral of its derivative if the derivative is locally integrable.

For $n=2$, $X\subseteq\mathbb C$ and $z=x+iy$ we take the operator $\partial/\partial\bar z=\frac12(\partial_x+i\partial_y)$. If a function $u$ on $X$ has a complex derivative at every point, then $\partial u/\partial\bar z=0$ at every point, and by Theorem~\ref{t:pointwise}(b) also in the sense of distributions. Then the smooth functions $u_j$ of the proof of Theorem~\ref{t:classicalderivative} satisfy the same equation. They are analytic, and they converge to $u$ uniformly on compact sets. So $u$ is analytic. This is Goursat's theorem: we need not assume that the derivative is continuous.

\subsection*{The orders of the derivatives}

\begin{theorem}\label{t:uniformorder}\tagat{008C}\nobreak 
Let $u\in\mathcal D'(X)$, and let $k$ be a number such that the order of $\partial^\alpha u$ is at most $k$ for all multi-indices $\alpha$. Then $u$ is a smooth function.
\end{theorem}

\begin{proof}
Let $Y$ be an open set whose closure is a compact subset of $X$, and let $\chi\in C_c^\infty(X)$ be $1$ on $Y$. We regard $w=\chi u$ as a distribution on $\mathbb R^n$ with compact support. By the product rule the order of $\partial^\alpha w$ is at most $k$ for all $\alpha$. Let $\beta=(k+2,\dots,k+2)$. By Theorem~\ref{t:primitive}, with all $s_i=1$, there is a continuous function $f_\alpha$ on $\mathbb R^n$ with $\partial^\beta f_\alpha=\partial^{\alpha+\beta}w$, and there is a number $R$ with $f_\alpha(x)=0$ if $x_i<-R$ for some $i$. We may assume that $w$ vanishes there too. Let $g=f_\alpha-\partial^\alpha w$. Then $\partial^\beta g=0$. If a distribution $h$ on $\mathbb R^n$ satisfies $\partial_ih=0$ and $h=0$ for $x_i<-R$, then $h=0$ by Theorem~\ref{t:independent}(a). So we can omit the derivatives in $\partial^\beta g=0$ one after the other and get $g=0$. Hence $\partial^\alpha w=f_\alpha$ is a continuous function for every $\alpha$. By Theorem~\ref{t:classicalderivative} $w$ is smooth, and so is $u$ on $Y$.
\end{proof}

So for every distribution that is not a smooth function there are derivatives of arbitrarily large order.

In one variable $u$ is a measure if the order of $u'$ is at most $1$, by Theorem~\ref{t:onevariable}. In two variables the corresponding statement is false.

\begin{theorem}[Ornstein]\label{t:ornstein}\tagat{0JZS}\index{Ornstein's non-inequality}\nobreak 
\begin{enumerate}
\item[(a)] For every number $C$ there is a real function $\varphi\in C_c^\infty(\mathbb R^2)$ with
\[
\int|\partial_1\partial_2\varphi|\,dx>C\int\bigl(|\partial_1^2\varphi|+|\partial_2^2\varphi|\bigr)dx .
\]
\item[(b)] There is a distribution $u$ on $\mathbb R^2$ with compact support such that the orders of $\partial_1u$ and $\partial_2u$ are at most $1$, but $u$ is not a measure.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $C\ge0$. We assume that there is no such function $\varphi$. For real symmetric matrices $A=(a_{ij})$ with two rows let $f(A)=C(|a_{11}|+|a_{22}|)-|a_{12}|$. So $\int f(\varphi'')\,dx\ge0$ for all real $\varphi\in C_c^\infty(\mathbb R^2)$, where $\varphi''$ is the matrix of the second derivatives. Let $Q=(0,1)^2$ and
\[
g(A)=\inf\Bigl\{\int_Qf(A+\varphi'')\,dx:\varphi\in C_c^\infty(Q)\text{ real}\Bigr\}.
\]

\emph{The function $g$ is finite, and $g(sA)=|s|g(A)$ for $s\in\mathbb R$.} The second statement is clear. Let $\psi\in C_c^\infty(\mathbb R^2)$ be a function with $\psi''=A$ on $Q$. For $\varphi\in C_c^\infty(Q)$ we have $0\le\int f(\psi''+\varphi'')\,dx=\int_Qf(A+\varphi'')\,dx+\int_{\mathbb R^2\setminus Q}f(\psi'')\,dx$. So $g(A)>-\infty$.

\emph{Other domains.} Let $\Omega$ be a bounded open set and $\eta>0$. There is a real function $\varphi\in C_c^\infty(\Omega)$ with $\int_\Omega f(A+\varphi'')\,dx\le|\Omega|g(A)+\eta$. For $\Omega$ contains finitely many disjoint small squares $x_j+rQ$ that cover $\Omega$ up to a set of small measure, and we can take $\varphi(x)=\sum r^2\varphi_0((x-x_j)/r)$ with a suitable $\varphi_0\in C_c^\infty(Q)$.

\emph{Convexity.} Let $B$ and $B'$ be symmetric matrices such that $B-B'$ is a multiple of the matrix $(e_ie_j)$ for a unit vector $e$, and let $A=\lambda B+(1-\lambda)B'$ with $0<\lambda<1$. We show that $g(A)\le\lambda g(B)+(1-\lambda)g(B')$. Let $B-B'=s(e_ie_j)$. There is a function $h$ on $\mathbb R$ with the period $1$ such that $h'$ is continuous, $h''=(1-\lambda)s$ on $(0,\lambda)$ and $h''=-\lambda s$ on $(\lambda,1)$. Let $\delta>0$, let $\chi\in C_c^\infty(Q)$ with $0\le\chi\le1$ and $\chi=1$ on $Q_\delta=(\delta,1-\delta)^2$, and let $\psi_N(x)=N^{-2}h(N\langle x,e\rangle)\chi(x)$. On $Q_\delta$ the matrix $A+\psi_N''$ is $B$ or $B'$. The set where it is $B$ consists of strips, and its area converges to $\lambda|Q_\delta|$ for $N\to\infty$. On $Q\setminus Q_\delta$ the matrices $\psi_N''$ are bounded by a number that does not depend on $\delta$ if $N$ is large. In the strips we add functions as in the last step, for $B$ or $B'$. The sum of these functions and $\psi_N$ is a function $\varphi$ whose first derivatives satisfy a Lipschitz condition. Its regularizations $\varphi_\eps$ are functions in $C_c^\infty(Q)$, and $\varphi_\eps''\to\varphi''$ in $L^1$. So
\[
g(A)\le\int_Qf(A+\varphi'')\,dx\le\bigl(\lambda g(B)+(1-\lambda)g(B')\bigr)|Q_\delta|+C'|Q\setminus Q_\delta|+\eta
\]
for every $\eta>0$, if $N$ is large. For $\delta\to0$ we get the inequality.

\emph{Conclusion.} Let $A$ be a symmetric matrix. In an orthonormal basis of eigenvectors $e,e'$ it is the diagonal matrix with some entries $x,y$, and we write $g(x,y)$ for $g(A)$. By the last step $g$ is a convex function of $x$ and of $y$. Now $-y=\frac13y+\frac23(-2y)$ and $x=\frac34(2x)+\frac14(-2x)$. So
\[
g(x,-y)\le\tfrac13g(x,y)+\tfrac23g(x,-2y)\le\tfrac13g(x,y)+\tfrac12g(2x,-2y)+\tfrac16g(-2x,-2y).
\]
The right-hand side is $\frac23g(x,y)+g(x,-y)$. Hence $g(x,y)\ge0$, and $f(A)\ge g(A)\ge0$ for all $A$. But $f(A)=-1$ for $a_{11}=a_{22}=0$, $a_{12}=a_{21}=1$. This is a contradiction.

(b) Let $G$ be the space of all $g\in L^1(\mathbb R^2)$ with $g=0$ outside $[0,1]^2$ for which $\partial_1^2g$ and $\partial_2^2g$ are measures. It is a Banach space with the norm $\|g\|_{L^1}+|\partial_1^2g|(\mathbb R^2)+|\partial_2^2g|(\mathbb R^2)$. For $g\in G$ the distribution $u=\partial_1\partial_2g$ satisfies $\partial_1u=\partial_2(\partial_1^2g)$ and $\partial_2u=\partial_1(\partial_2^2g)$. So the orders of $\partial_1u$ and $\partial_2u$ are at most $1$. If (b) were false, then $\partial_1\partial_2g$ would be a measure for all $g\in G$, and by the closed graph theorem its total variation would be at most $C$ times the norm of $g$. For $g\in C_c^\infty(Q)$ we have $\|g\|_{L^1}\le\|\partial_1^2g\|_{L^1}$, since $g(x)=\int_0^{x_1}(x_1-s)\,\partial_1^2g(s,x_2)\,ds$. So we would have $\int|\partial_1\partial_2g|\,dx\le2C\int(|\partial_1^2g|+|\partial_2^2g|)\,dx$ for these $g$. By translations and dilations this contradicts (a).
\end{proof}

\subsection*{Notes}

Most of this section is contained in \cite[Section 3.1]{HorI}: Theorem~\ref{t:onevariable}(a) and Corollary~\ref{c:ode} are Theorem 3.1.4 and Corollary 3.1.6 there, Proposition~\ref{p:jumps} for $m=1$ is Theorem 3.1.3, Theorem~\ref{t:independent}(a) is Theorem 3.1.4$'$, Theorem~\ref{t:classicalderivative}(b) is Theorem 3.1.7, and Theorem~\ref{t:pointwise}(b) for continuous functions $b$ and $f$ is Theorem 3.1.10. Theorem~\ref{t:onevariable}(c) and Theorem~\ref{t:endpoint} are close to Exercises 3.1.2 and 3.1.3 there, Proposition~\ref{p:phase} is Exercise 2.4, and Example~\ref{x:endpoint} contains the answers to Exercises 2.3, 3.1.5 and 3.1.6. Peano found his formula in 1913 \cite{Pea13}. The subdivision of cubes in the proof of Theorem~\ref{t:pointwise} is Goursat's idea for complex differentiable functions \cite{Gou00}. Bochner proved part (a) under an additional condition \cite{Boc55}, and Shapiro showed that this condition is not necessary \cite{Sha57}; see \cite[p.~614]{Maw81}. Theorem~\ref{t:ornstein}(a) is a special case of a theorem of Ornstein \cite{Orn62}. Our proof follows Faraco and Guerra \cite{FaGu21}, who simplify an argument of Kirchheim and Kristensen \cite{KiKr16}.

\section{Weak derivatives}\label{s:weakderivatives}

Let $X\subseteq\mathbb R^n$ be open. If the derivatives of a function $u$ in the sense of distributions are again functions, then they are often called weak derivatives. We show that then $u$ is absolutely continuous on almost all lines parallel to the axes, after a change on a set of measure $0$. The rules for the derivatives of products and of composite functions follow from this. Then we prove that smooth functions are dense in the spaces that are defined by weak derivatives, and that the functions with bounded weak derivatives are the Lipschitz functions. Such a function is differentiable at almost every point.

\begin{definition}\label{d:sobolev}\tagat{0JZT}\nobreak 
Let $1\le p\le\infty$ and let $k\ge0$ be an integer. The space $W^{k,p}(X)$ consists of all functions $u\in L^p(X)$ with $\partial^\alpha u\in L^p(X)$ for $|\alpha|\le k$. It has the norm
\[
\|u\|_{W^{k,p}(X)}=\max_{|\alpha|\le k}\|\partial^\alpha u\|_{L^p(X)} .
\]
The space $W^{k,p}_{\rm loc}(X)$ consists of all functions $u$ on $X$ whose restrictions to $Y$ belong to $W^{k,p}(Y)$ for every open set $Y$ whose closure is a compact subset of $X$.
\end{definition}

These spaces are complete. If $u_j$ is a Cauchy sequence in $W^{k,p}(X)$, then $\partial^\alpha u_j$ has a limit $v_\alpha$ in $L^p(X)$ for $|\alpha|\le k$, and by Proposition~\ref{p:rules}(b) $v_\alpha=\partial^\alpha v_0$.

We often use the following approximation. Let $\rho_1,\rho_2,\dots$ be nonnegative test functions on $\mathbb R^n$ with the integral $1$ and $\rho_j(x)=0$ for $|x|\ge\eps_j$, where $\eps_j\to0$. For $u\in\mathcal D'(X)$ let
\begin{equation}\label{e:regularization}
u_j(x)=u(\rho_j(x-\,\cdot\,))
\end{equation}
at all points $x\in X$ whose distance from $\mathbb R^n\setminus X$ is larger than $\eps_j$. The functions $u_j$ are called \emph{regularizations}\index{regularization} of $u$. They are smooth, and $\partial^\alpha u_j=(\partial^\alpha u)_j$ by Theorem~\ref{t:parameters}. If $u\in L^p_{\rm loc}(X)$ and $p<\infty$, then $u_j\to u$ in $L^p(Y)$ for every open set $Y$ whose closure is a compact subset of $X$, because the translations in $L^p$ are continuous.

\subsection*{Restriction to lines}

\begin{theorem}\label{t:lines}\tagat{0JZU}\nobreak 
Let $u$ be a locally integrable function on $X$.
\begin{enumerate}
\item[(a)] Let $M\subseteq\{1,\dots,n\}$, and for $i\in M$ let $\partial_iu$ be a locally integrable function. There is a function $\tilde u$ with $\tilde u=u$ almost everywhere such that for every $i\in M$ the following is true. On almost every line parallel to the $x_i$-axis $\tilde u$ is absolutely continuous on all compact intervals that are contained in $X$, and its partial derivative in the usual sense is $\partial_iu$ at almost every point of the line in $X$.
\item[(b)] Conversely, let $\tilde u=u$ almost everywhere, let $\tilde u$ be absolutely continuous on all compact intervals in $X$ on almost every line parallel to the $x_i$-axis for one $i$, and let its partial derivative $g$ in the usual sense be locally integrable on $X$. Then $\partial_iu=g$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $Q_1,Q_2,\dots$ be compact boxes in $X$ with sides parallel to the axes whose interiors cover $X$. We have $u_j\to u$ and $\partial_iu_j\to\partial_iu$ in $L^1(Q_m)$ for all $m$ and all $i\in M$. So there is a subsequence, which we denote by $u_j$ again, such that
\[
\sum_{j\ge m}\Bigl(\|u_j-u\|_{L^1(Q_m)}+\sum_{i\in M}\|\partial_iu_j-\partial_iu\|_{L^1(Q_m)}\Bigr)<\infty\qquad(m\ge1).
\]
We may assume that $u_j$ is defined near $Q_m$ for $j\ge m$. Let $\tilde u(x)=\lim u_j(x)$ if this limit exists, and $\tilde u(x)=0$ otherwise. Then $\tilde u=u$ almost everywhere. Let $i\in M$ and $m\ge1$. We consider the intersections of $Q_m$ with the lines parallel to the $x_i$-axis. These are intervals $J$. By Fubini's theorem $u_j\to u$ and $\partial_iu_j\to\partial_iu$ in $L^1(J)$ for almost all of them. For two points $x,y\in J$ the number $u_j(x)-u_j(y)$ is the integral of $\partial_iu_j$ from $y$ to $x$. So these differences converge uniformly for $x,y\in J$. Since the functions $u_j$ also converge in $L^1(J)$, they converge uniformly on $J$. The limit $\tilde u$ is absolutely continuous on $J$ with the derivative $\partial_iu$. We omit a set of lines of measure $0$ for every $m$. On all other lines the statement is true, because a compact interval in $X$ is covered by the interiors of finitely many of the boxes.

(b) Let $\varphi\in C_c^\infty(X)$. On almost every line the function $\tilde u\varphi$, extended by $0$, is absolutely continuous and has compact support. So the integral of its derivative $\tilde u\,\partial_i\varphi+g\varphi$ is $0$. We integrate over all lines and get $\int u\,\partial_i\varphi\,dx=-\int g\varphi\,dx$.
\end{proof}

In (a) one function $\tilde u$ is good for all directions in $M$. The rules of calculus can now be proved on lines. For this we need a remark on functions of one variable.

\begin{lemma}\label{l:nullvalues}\tagat{0JZV}\nobreak 
Let $g$ be a real function on an interval, and let $N\subset\mathbb R$ be a set of measure $0$. At almost all points $t$ with $g(t)\in N$ the derivative $g'(t)$ is $0$ or does not exist.
\end{lemma}

\begin{proof}
For $m=1,2,\dots$ let $A_m$ be the set of all $t$ with $g(t)\in N$ and $|g(s)-g(t)|\ge|s-t|/m$ for all $s$ in the interval with $|s-t|<1/m$. If $g(t)\in N$ and $g'(t)$ exists and is not $0$, then $t$ belongs to one of these sets. Let $B$ be the intersection of $A_m$ with an interval of a length less than $1/m$. For $s,t\in B$ we have $|s-t|\le m|g(s)-g(t)|$. So $B$ is the image of a subset of $N$ under a map that satisfies a Lipschitz condition. Hence $B$ has measure $0$, and so has $A_m$.
\end{proof}

\begin{theorem}\label{t:weakrules}\tagat{0JZW}\nobreak 
Let $u,v\in W^{1,1}_{\rm loc}(X)$ and $1\le i\le n$.
\begin{enumerate}
\item[(a)] If $uv$ and $u\,\partial_iv+v\,\partial_iu$ are locally integrable, then $\partial_i(uv)=u\,\partial_iv+v\,\partial_iu$.
\item[(b)] If $u$ is real and $N\subset\mathbb R$ is a set of measure $0$, then $\partial_iu(x)=0$ for almost all $x$ with $u(x)\in N$. In particular, for every number $c$ we have $\partial_iu=0$ almost everywhere on the set where $u=c$.
\item[(c)] Let $u$ be real, and let $F:\mathbb R\to\mathbb C$ satisfy a Lipschitz condition. Then $F(u)\in W^{1,1}_{\rm loc}(X)$ and
\[
\partial_i\bigl(F(u)\bigr)=F'(u)\,\partial_iu .
\]
Here the right-hand side means $0$ at all points where $\partial_iu=0$, also if $F'(u)$ does not exist there.
\item[(d)] We have $|u|\in W^{1,1}_{\rm loc}(X)$. At almost all points $\partial_i|u|$ is $\operatorname{Re}(\bar u\,\partial_iu)/|u|$ if $u\ne0$, and $0$ if $u=0$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $\tilde u$ and $\tilde v$ be functions as in Theorem~\ref{t:lines}(a). Products of absolutely continuous functions on a compact interval are absolutely continuous, and the usual rule holds for the derivative. So (a) follows from Theorem~\ref{t:lines}(b). For the proof of (b) we may enlarge $N$ to a Borel set of measure $0$. On almost every line we apply Lemma~\ref{l:nullvalues} to $\tilde u$ and use Fubini's theorem.

(c) Let $L$ be the Lipschitz constant of $F$. On almost every line $F(\tilde u)$ is absolutely continuous on the compact intervals in $X$. Let $x$ be a point where $\tilde u$ has a partial derivative with respect to $x_i$. If this derivative is $0$, then $F(\tilde u)$ has the derivative $0$ too, because $|F(\tilde u(y))-F(\tilde u(x))|\le L|\tilde u(y)-\tilde u(x)|$. If $F$ is differentiable at the point $\tilde u(x)$, then we can use the usual chain rule. The function $F$ is differentiable outside a set $N$ of measure $0$. So by (b) almost all points belong to one of the two cases. The functions $F(u)$ and $F'(u)\partial_iu$ are locally integrable, because they are bounded by $|F(0)|+L|u|$ and $L|\partial_iu|$. Now Theorem~\ref{t:lines}(b) gives the statement.

(d) On almost every line $|\tilde u|$ is absolutely continuous on the compact intervals in $X$. If $\tilde u(x)\ne0$, then the formula is clear. At almost all points with $\tilde u(x)=0$ the partial derivative of $\tilde u$ is $0$, by (b) for the real and the imaginary part. Then the partial derivative of $|\tilde u|$ is $0$ too.
\end{proof}

For real $u$ and $u^+=\max(u,0)$ we get $\partial_iu^+=\partial_iu$ where $u>0$, and $\partial_iu^+=0$ elsewhere. The maximum and the minimum of two real functions in $W^{1,p}_{\rm loc}(X)$ belong to this space, because $\max(u,v)=v+(u-v)^+$.

\subsection*{Approximation by smooth functions}

\begin{theorem}\label{t:meyersserrin}\tagat{0JZX}\index{Meyers-Serrin theorem@Meyers–Serrin theorem}\nobreak 
Let $1\le p<\infty$ and $k\ge0$. The space $C^\infty(X)\cap W^{k,p}(X)$ is dense in $W^{k,p}(X)$, and $C_c^\infty(\mathbb R^n)$ is dense in $W^{k,p}(\mathbb R^n)$.
\end{theorem}

\begin{proof}
Let $u\in W^{k,p}(X)$ and $\eps>0$, and let $\psi_1,\psi_2,\dots\in C_c^\infty(X)$ be a partition of unity on $X$ with locally finite supports. By the product rule $\psi_mu\in W^{k,p}(\mathbb R^n)$, and this function has compact support in $X$. Its regularizations converge to it in $W^{k,p}(\mathbb R^n)$. We choose one of them, $v_m$, such that $\|v_m-\psi_mu\|_{W^{k,p}}\le2^{-m}\eps$ and such that the supports of the functions $v_m$ are also a locally finite family in $X$. Then $v=\sum v_m$ is a smooth function on $X$. On every open set $Y$ with compact closure in $X$ only finitely many terms are not $0$, and $\|v-u\|_{W^{k,p}(Y)}\le\eps$. Hence $\|v-u\|_{W^{k,p}(X)}\le\eps$.

If $X=\mathbb R^n$, then let $\chi\in C_c^\infty(\mathbb R^n)$ be $1$ near $0$. By the product rule the functions $\chi(x/R)u(x)$ converge to $u$ in $W^{k,p}(\mathbb R^n)$ for $R\to\infty$. They have compact support, and we can take their regularizations.
\end{proof}

For $p=\infty$ the theorem is false: the derivatives of order $k$ of a limit of smooth functions in $W^{k,\infty}(X)$ are continuous. In general we cannot take functions that are smooth up to the boundary. Let $X$ be the unit disc in $\mathbb R^2$ without the points $(x_1,0)$ with $x_1\ge0$, and let $u(x)=\chi(x)$ for $x_1>0$, $x_2>0$ and $u(x)=0$ otherwise, where $\chi$ is a test function on $\mathbb R^2$ that is $1$ at $(\frac12,0)$ and $0$ for $x_1\le\frac14$. If $u$ were a limit in $W^{1,p}(X)$ of functions that are smooth on the whole disc, then $\partial_2u$ would be a function on the whole disc. But it contains a measure on the segment that we took away, because $u$ has a jump there.

\begin{theorem}\label{t:poincareball}\tagat{0JZY}\index{Poincare's inequality@Poincaré's inequality}\nobreak 
Let $B$ be a bounded convex open set in $\mathbb R^n$ with the diameter $d$, and let $1\le p\le\infty$. For $u\in W^{1,p}(B)$ and $\bar u=|B|^{-1}\int_Bu\,dx$ we have
\[
\|u-\bar u\|_{L^p(B)}\le2^{n/p}d\,\bigl\|\,|\nabla u|\,\bigr\|_{L^p(B)} .
\]
\end{theorem}

\begin{proof}
Let $p<\infty$. By Theorem~\ref{t:meyersserrin} we may assume that $u$ is smooth in $B$. For $x,y\in B$ we have $|u(x)-u(y)|\le d\int_0^1|\nabla u(y+t(x-y))|\,dt$. So by H\"older's inequality
\begin{align*}
\int_B|u-\bar u|^pdx&\le\frac1{|B|}\int_B\int_B|u(x)-u(y)|^pdx\,dy\\
&\le\frac{d^p}{|B|}\int_0^1\!\!\int_B\int_B|\nabla u(y+t(x-y))|^pdx\,dy\,dt .
\end{align*}
For $t\ge\frac12$ and fixed $y$ we take $z=y+t(x-y)$ as the variable of integration. Then $dx=t^{-n}dz\le2^ndz$ and $z\in B$. So the integral over $x$ is at most $2^n\int_B|\nabla u|^pdz$. For $t\le\frac12$ we exchange $x$ and $y$. Therefore the right-hand side is at most $2^nd^p\int_B|\nabla u|^pdz$. The case $p=\infty$ follows if $p\to\infty$.
\end{proof}

The constant is not the best one. For $p=2$ the inequality is true with $d/\pi$ \cite[Theorem 3.2]{Beb03}, and for $p=1$ with $d/2$ \cite{AcDu04}. No smaller multiples of $d$ are possible in these cases.

\begin{theorem}[Deny--Lions]\label{t:denylions}\tagat{0JZZ}\index{Deny-Lions theorem@Deny–Lions theorem}\nobreak 
Let $1\le p\le\infty$ and $m\ge1$, and let $u\in\mathcal D'(X)$ be a distribution such that $\partial^\alpha u\in L^p_{\rm loc}(X)$ for all $\alpha$ with $|\alpha|=m$. Then $u\in W^{m,p}_{\rm loc}(X)$.
\end{theorem}

\begin{proof}
First let $m=1$ and $p<\infty$. Let $B$ be an open ball whose closure is contained in $X$, and let $u_j$ be the regularizations of $u$ on $B$ and $\bar u_j$ their mean values. The functions $\partial_iu_j$ converge to $\partial_iu$ in $L^p(B)$. By Theorem~\ref{t:poincareball} $u_j-\bar u_j$ is a Cauchy sequence in $L^p(B)$. Let $g$ be its limit. Since $u_j\to u$ in $\mathcal D'(B)$, the constants $\bar u_j$ converge in $\mathcal D'(B)$, and their limit is a constant $c$. So $u=g+c\in L^p(B)$. If $p=\infty$, then we get $u\in W^{1,q}(B)$ for all $q<\infty$. The inequality of Theorem~\ref{t:poincareball} for the exponents $q\to\infty$ shows that $u-\bar u$ is bounded on $B$. For $m>1$ we apply the case $m=1$ to the distributions $\partial^\beta u$ with $|\beta|=m-1$ and use induction.
\end{proof}

\subsection*{Difference quotients and Lipschitz functions}

\begin{theorem}\label{t:diffquot}\tagat{0K00}\nobreak 
Let $u$ be a locally integrable function on $X$, $1\le i\le n$ and $C\ge0$. For $t\in\mathbb R$ let $u_t(x)=u(x+te_i)$.
\begin{enumerate}
\item[(a)] Let $1\le p\le\infty$ and $\partial_iu\in L^p(X)$. If $Y\subseteq X$ is an open set such that $x+se_i\in X$ for all $x\in Y$ and all $s$ between $0$ and $t$, then $\|u_t-u\|_{L^p(Y)}\le|t|\,\|\partial_iu\|_{L^p(X)}$.
\item[(b)] Let $1\le p\le\infty$, and for every open set $Y$ with compact closure in $X$ let $\|u_t-u\|_{L^p(Y)}\le C|t|$ if $|t|$ is small. If $p>1$, then $\partial_iu\in L^p(X)$ and $\|\partial_iu\|_{L^p(X)}\le C$. If $p=1$, then $\partial_iu$ is a measure with $|\partial_iu|(X)\le C$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By Theorem~\ref{t:lines}(a) $u(x+te_i)-u(x)=\int_0^t\partial_iu(x+se_i)\,ds$ for almost all $x\in Y$. The $L^p$ norm of the integral is at most the integral of the norms.

(b) Let $\varphi\in C_c^\infty(X)$ and $\frac1p+\frac1q=1$. By Proposition~\ref{p:rules}(c)
\[
|(\partial_iu)(\varphi)|=\lim_{t\to0}\Bigl|\int\frac{u_t-u}t\,\varphi\,dx\Bigr|\le C\,\|\varphi\|_{L^q} .
\]
If $q<\infty$, then $C_c^\infty(X)$ is dense in $L^q(X)$, and the dual space of $L^q(X)$ is $L^p(X)$. If $q=\infty$, then the statement follows from the representation theorem of Riesz.
\end{proof}

For $p=1$ we cannot expect more: the function $H$ on $\mathbb R$ satisfies the condition with $C=1$. The functions whose first derivatives are measures are the subject of \hyperref[s:bv]{Section~2.7}.

\begin{theorem}\label{t:lipschitz}\tagat{00L4}\nobreak 
Let $X$ be convex, $u\in\mathcal D'(X)$ and $L\ge0$. The following conditions are equivalent.
\begin{enumerate}
\item[(a)] $u$ is a function with $|u(x)-u(y)|\le L|x-y|$ for all $x,y\in X$.
\item[(b)] For every unit vector $a\in\mathbb R^n$ the distribution $\sum_ia_i\partial_iu$ is a function in $L^\infty(X)$ whose norm is at most $L$.
\end{enumerate}
For real $u$ condition \textup{(b)} says that $\nabla u$ is a function with $|\nabla u|\le L$ almost everywhere.
\end{theorem}

\begin{proof}
If (a) is true, then (b) follows from Theorem~\ref{t:diffquot}(b) for $p=\infty$, where we take $a$ as the first vector of an orthonormal basis. Let (b) be true. The regularizations satisfy $|\sum a_i\partial_iu_j|\le L$ for every unit vector $a$. So $|u_j(x)-u_j(y)|\le L|x-y|$ if $u_j$ is defined in a neighbourhood of the segment from $x$ to $y$. Let $x_0\in X$. By the theorem of Arzel\`a and Ascoli a subsequence of $u_j-u_j(x_0)$ converges uniformly on every compact subset of $X$ to a function $g$ with $|g(x)-g(y)|\le L|x-y|$. Since $u_j\to u$ in $\mathcal D'(X)$, the numbers $u_j(x_0)$ converge for this subsequence to a constant $c$, and $u=g+c$. The last statement is clear, because $|\nabla u|=\sup_a\sum a_i\partial_iu$, where it is enough to take the vectors $a$ of a countable dense set.
\end{proof}

So $W^{1,\infty}_{\rm loc}(X)$ is the space of the locally Lipschitz functions on $X$, for every open set $X$.

Bounds for the gradients improve the convergence. Let $u_1,u_2,\dots\in C^1(X)$ converge in $\mathcal D'(X)$ to $u$, and let $\sup_j\sup_K|\nabla u_j|<\infty$ for every compact set $K\subset X$. Then $u$ is a locally Lipschitz function, and $u_j\to u$ uniformly on every compact subset of $X$. To prove this, let $B\subset X$ be a closed ball, $|\nabla u_j|\le M$ on $B$ for all $j$, and let $\chi\ge0$ be a test function with the integral $1$ and with support in the interior of $B$. On $B$ the function $u_j$ differs from the number $\int u_j\chi\,dy$ by at most $M$ times the diameter of $B$. These numbers converge. So the functions $u_j$ are bounded and equicontinuous on $B$. By the theorem of Arzel\`a and Ascoli every subsequence contains a subsequence that converges uniformly on $B$. The limit is $u$ in the interior of $B$, and $M$ is a Lipschitz constant for it. Therefore the whole sequence converges uniformly on $B$.

We also get the best constant in Theorem~\ref{t:poincareball} for $p=\infty$. It is $\frac n{n+1}d$. To prove this, let $|\nabla u|\le L$ almost everywhere on $B$, and let $x\in B$. Then $|u(x)-\bar u|$ is at most $L$ times the mean value of $|x-y|$ for $y\in B$. We use polar coordinates with the centre $x$. On a segment in $B$ from $x$ to a point at the distance $R\le d$ the mean value of $r$ with the weight $r^{n-1}$ is $\frac n{n+1}R$. So the mean value of $|x-y|$ is at most $\frac n{n+1}d$. The constant cannot be smaller. For $u(x)=x_1$ on the cone of all $x$ with $0<x_1<1$ and $|x-x_1e_1|<\eps x_1$ we have $\bar u=\frac n{n+1}$, and the diameter converges to $1$ for $\eps\to0$.

\begin{theorem}[Rademacher]\label{t:rademacher}\tagat{0K01}\index{Rademacher's theorem}\nobreak 
Let $u$ be a locally Lipschitz function on $X$. Then $u$ is differentiable at almost every point of $X$, and its partial derivatives in the usual sense are the functions $\partial_iu$.
\end{theorem}

\begin{proof}
Let $g_i=\partial_iu$. By Lebesgue's theorem almost all points $x_0\in X$ have the property that
\[
\int_{|y|<1}|g_i(x_0+ry)-g_i(x_0)|\,dy\to0\qquad(r\to0,\ i=1,\dots,n).
\]
Let $x_0$ be such a point, and for small $r>0$ let
\[
u_r(y)=\frac{u(x_0+ry)-u(x_0)}r\qquad(|y|\le1).
\]
These functions satisfy a Lipschitz condition with a constant that does not depend on $r$, and $u_r(0)=0$. By the theorem of Arzel\`a and Ascoli every sequence $r_j\to0$ has a subsequence for which $u_{r_j}$ converges uniformly for $|y|\le1$ to a function $w$. The derivatives $\partial_iu_r(y)=g_i(x_0+ry)$ converge in $L^1$ to the constants $g_i(x_0)$. So $\partial_iw=g_i(x_0)$ for $|y|<1$ in the sense of distributions. Since $w(0)=0$, Corollary~\ref{c:zerogradient} gives $w(y)=\sum g_i(x_0)y_i$. The limit does not depend on the subsequence. Therefore $u_r(y)\to\sum g_i(x_0)y_i$ uniformly for $|y|\le1$ if $r\to0$. This means that $u$ is differentiable at $x_0$ with the partial derivatives $g_i(x_0)$.
\end{proof}

\subsection*{Notes}

Theorem~\ref{t:lines} for one direction is in Schwartz's book, as Deny and Lions say \cite[Lemma 3.1]{DL54}; for all directions together it is their Lemma 3.2. They also proved Theorem~\ref{t:denylions} for $m=1$ \cite[Corollary 2.1]{DL54} and the density of smooth functions for the first derivatives \cite[Theorem 2.3]{DL54}. The formulas for the derivatives of $|u|$ and $u^+$ for real $u$ are their Theorem 3.2. The general case of Theorem~\ref{t:meyersserrin} is due to Meyers and Serrin \cite{MS64}. Lemma~\ref{l:nullvalues} and the chain rule for functions of one variable are discussed by Serrin and Varberg \cite{SV69}. Theorem~\ref{t:rademacher} is due to Rademacher \cite{Rad19}.

\section{Products}\label{s:products}

Let $X\subseteq\mathbb R^n$ be open. Every distribution on $X$ can be multiplied by a smooth function. In this section we ask which other pairs have a product. A distribution of order at most $k$ can be multiplied by a function in $C^k(X)$. Two distributions have a product if their singular supports are disjoint. For arbitrary pairs there is no good product: it cannot be continuous, and by a theorem of Schwartz it cannot be associative if it satisfies the rule for derivatives and gives the usual products of continuous functions. If we ask for the usual products of smooth functions only, then there is an associative product with values in a larger space.

\subsection*{Functions of class $C^k$ and distributions of order $k$}

Let $u$ be a distribution of order at most $k$ on $X$. By Theorem~\ref{t:finiteorder} it has an extension to $C_c^k(X)$, which we also denote by $u$. For $f\in C^k(X)$ let
\begin{equation}\label{e:ckproduct}
(fu)(\varphi)=u(f\varphi)\qquad(\varphi\in C_c^\infty(X)).
\end{equation}

\begin{theorem}\label{t:ckproduct}\tagat{0K02}\nobreak 
Let $u$ be a distribution of order at most $k$ on $X$.
\begin{enumerate}
\item[(a)] Let $f,g\in C^k(X)$. Then $fu$ is a distribution of order at most $k$ with $\operatorname{supp}(fu)\subseteq\operatorname{supp}f\cap\operatorname{supp}u$, and $g(fu)=(gf)u$. If $u$ is a locally integrable function, then $fu$ is the usual product.
\item[(b)] If $f\in C^{k+1}(X)$, then $\partial_i(fu)=(\partial_if)u+f\,\partial_iu$ for all $i$.
\item[(c)] Let $u_j\to u$ in $\mathcal D'(X)$, and for every compact set $K\subset X$ let there be a number $C$ with $|u_j(\varphi)|\le C\|\varphi\|_k$ for all $j$ and all $\varphi\in C_c^\infty(K)$. If $f_j\to f$ in $C^k(X)$, then $f_ju_j\to fu$ in $\mathcal D'(X)$.
\item[(d)] Let $v$ be a distribution on $X$ whose order is not at most $k$. There are functions $f_j\in C^\infty(X)$ with $f_j\to0$ in $C^k(X)$ such that the sequence $f_jv$ does not converge in $\mathcal D'(X)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $K\subset X$ be compact, and let $C$ be a number with $|u(\varphi)|\le C\|\varphi\|_k$ for all $\varphi\in C_c^k(X)$ with support in $K$. For these functions the product rule gives
\[
|u(f\varphi)|\le C\,\|f\varphi\|_k\le2^kC\,\|f\|_{k,K}\,\|\varphi\|_k .
\]
So $fu$ is a distribution of order at most $k$, and its extension to $C_c^k(X)$ is $\varphi\mapsto u(f\varphi)$. This proves $g(fu)=(gf)u$. If the support of $\varphi$ does not meet $\operatorname{supp}f\cap\operatorname{supp}u$, then $\operatorname{supp}(f\varphi)$ is a compact set that does not meet $\operatorname{supp}u$. The regularizations of $f\varphi$ have the same property if their supports are close enough to $\operatorname{supp}(f\varphi)$. So $u(f\varphi)=0$. If $u$ is a locally integrable function, then its extension is $\varphi\mapsto\int u\varphi\,dx$.

(c) Let $\varphi\in C_c^\infty(X)$, and let $L\subset X$ be a compact neighbourhood of $\operatorname{supp}\varphi$. Let $C$ be the number in the assumption for the set $L$. This bound also holds for the limit $u$ and for the extensions of $u_j$ and $u$. So $|u_j(f_j\varphi)-u_j(f\varphi)|\le C\|f_j\varphi-f\varphi\|_k\to0$. For every $\eps>0$ there is a function $\chi\in C_c^\infty(L)$ with $\|f\varphi-\chi\|_k\le\eps$. Therefore
\[
|u_j(f\varphi)-u(f\varphi)|\le2C\eps+|u_j(\chi)-u(\chi)| ,
\]
and the last term converges to $0$.

(b) Let $Y$ be an open set whose closure is a compact subset of $X$. On $Y$ the regularizations $f_j$ of $f$ converge to $f$ in $C^{k+1}(Y)$. The formula is true for the functions $f_j$ by Proposition~\ref{p:rules}(a). The orders of $u$ and $\partial_iu$ are at most $k$ and $k+1$. So we can apply (c) to all three terms.

(d) There is a compact set $K\subset X$ such that for every $j$ there is a function $f_j\in C_c^\infty(K)$ with $|v(f_j)|>j^2\|f_j\|_k$. We may multiply $f_j$ by a number and assume that $\|f_j\|_k=1/j$. Then $f_j\to0$ in $C^k(X)$. Let $\chi\in C_c^\infty(X)$ be $1$ on $K$. The numbers $(f_jv)(\chi)=v(f_j)$ are not bounded.
\end{proof}

By (d) there is no reasonable product of all functions in $C^k(X)$ with a distribution that does not have this order.

\begin{example}\label{x:pointproduct}\tagat{009G}\nobreak 
Let $a\in X$, and let $f$ be a function that is of class $C^{|\alpha|}$ near $a$. The product rule for $\partial^\alpha(f\varphi)$ gives
\[
f\,\partial^\alpha\delta_a=\sum_{\beta\le\alpha}(-1)^{|\beta|}\binom\alpha\beta\,\partial^\beta f(a)\;\partial^{\alpha-\beta}\delta_a .
\]
On $\mathbb R$ we get $x\delta=0$ and $x\delta'=-\delta$.
\end{example}

There is another case in which the product is defined by integrals. The derivatives in the sense of distributions of order at most $k$ of functions in $L^q_{\rm loc}(X)$ can be multiplied by functions in $W^{k,p}_{\rm loc}(X)$.

\begin{proposition}\label{p:sobolevproduct}\tagat{0K03}\nobreak 
Let $k\ge0$, $1\le p\le\infty$ and $\frac1p+\frac1q=1$. Let $f\in W^{k,p}_{\rm loc}(X)$ and $u=\sum_{|\alpha|\le k}\partial^\alpha g_\alpha$ with $g_\alpha\in L^q_{\rm loc}(X)$. The distribution $fu$ given by
\[
(fu)(\varphi)=\sum_{|\alpha|\le k}(-1)^{|\alpha|}\int g_\alpha\,\partial^\alpha(f\varphi)\,dx\qquad(\varphi\in C_c^\infty(X))
\]
depends only on $f$ and $u$, and not on the functions $g_\alpha$. It is the limit of $f_ju$ in $\mathcal D'(Y)$ for the regularizations $f_j$ of $f$ and every open set $Y$ whose closure is a compact subset of $X$.
\end{proposition}

\begin{proof}
For a smooth function $f$ the right-hand side is $u(f\varphi)$. We show that the right-hand sides for $f_j$ converge to the right-hand side for $f$ if $\varphi\in C_c^\infty(Y)$. For $p<\infty$ this is true because $\partial^\beta f_j\to\partial^\beta f$ in $L^p(Y)$ for $|\beta|\le k$. For $p=\infty$ the functions $\partial^\beta f_j$ are uniformly bounded on $Y$. Every subsequence has a subsequence for which they converge almost everywhere, and we can use dominated convergence. The numbers $u(f_j\varphi)$ do not depend on the choice of the functions $g_\alpha$, so neither does their limit.
\end{proof}

\subsection*{Distributions with disjoint singular supports}

\begin{theorem}\label{t:localproduct}\tagat{00C8}\nobreak 
Let $u$ and $v$ be distributions on $X$. Suppose that every point of $X$ has an open neighbourhood $Y$ and a number $k$ such that on $Y$ one of the two distributions is a function in $C^k(Y)$ and the order of the other one is at most $k$.
\begin{enumerate}
\item[(a)] There is exactly one distribution $uv$ on $X$ whose restriction to every such set $Y$ is the product of Theorem~\ref{t:ckproduct}. We have $uv=vu$ and $\operatorname{supp}(uv)\subseteq\operatorname{supp}u\cap\operatorname{supp}v$.
\item[(b)] The assumption is satisfied if $\operatorname{sing\,supp}u\cap\operatorname{sing\,supp}v=\varnothing$. In this case $\operatorname{sing\,supp}(uv)\subseteq\operatorname{sing\,supp}u\cup\operatorname{sing\,supp}v$ and $\partial_i(uv)=(\partial_iu)v+u\,\partial_iv$ for all $i$.
\item[(c)] Let $w$ be a third distribution on $X$. If no point belongs to the singular supports of two of the distributions $u,v,w$, then $(uv)w=u(vw)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By Theorem~\ref{t:gluing} we have to show that the products on two such sets $Y$ and $Y'$ agree on $Y\cap Y'$. First let the same distribution, for example $u$, be the function in both cases, and let $k\le k'$ be the numbers. On $Y\cap Y'$ the order of $v$ is at most $k$, and its extension to functions of class $C^{k'}$ is the restriction of its extension to functions of class $C^k$. So the products agree. If $u$ is the function on $Y$ and $v$ is the function on $Y'$, then both are continuous functions on $Y\cap Y'$, and both products are the usual product of functions. The other statements are clear.

(b) A point $x\in X$ has a neighbourhood $Y$ on which one of the distributions is smooth. We can choose $Y$ such that its closure is a compact subset of $X$. Then the order of the other one on $Y$ is finite. The statement on the singular support is true because $uv$ is smooth on every open set where $u$ and $v$ are smooth. The formula for the derivative follows from Proposition~\ref{p:rules}(a).

(c) Near every point two of the three distributions are smooth functions $a$ and $b$. If $T$ is the third one, then both sides are $(ab)T$ there.
\end{proof}

If $\operatorname{supp}u\cap\operatorname{supp}v$ is compact, then we can apply $uv$ to the function $1$ by Theorem~\ref{t:pairing}. For a smooth function $v$ the number $(uv)(1)$ is the number $u(v)$ of that theorem.

\subsection*{Continuity of the product}

\begin{theorem}\label{t:productcontinuity}\tagat{0K04}\nobreak 
Let $\mathcal D'(X)$ have the strong topology, and let $X$ be not empty.
\begin{enumerate}
\item[(a)] Let $B\subset C^\infty(X)$ and $B'\subset\mathcal D'(X)$ be bounded sets. The map $(f,u)\mapsto fu$ is continuous on $B\times\mathcal D'(X)$ and on $C^\infty(X)\times B'$. In particular, $f_ju_j\to fu$ if $f_j\to f$ in $C^\infty(X)$ and $u_j\to u$ in $\mathcal D'(X)$.
\item[(b)] The map $(f,u)\mapsto fu$ from $C^\infty(X)\times\mathcal D'(X)$ to $\mathcal D'(X)$ is not continuous.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $S\subset C_c^\infty(X)$ be bounded. The set of all $f\varphi$ with $f\in B$ and $\varphi\in S$ is a bounded set $S'$ in $C_c^\infty(X)$. So $|(fu)(\varphi)|\le\sup_{S'}|u|$ for $f\in B$, $\varphi\in S$ and all $u\in\mathcal D'(X)$. By Theorem~\ref{t:uniformbound} there are numbers $C$ and $k$ and a compact set $K\subset X$ with $|(fu)(\varphi)|\le C\|f\|_{k,K}$ for $u\in B'$, $\varphi\in S$ and all $f\in C^\infty(X)$. Now the statement follows from
\[
fu-f_0u_0=f(u-u_0)+(f-f_0)u_0=(f-f_0)u+f_0(u-u_0) ,
\]
where we use the first form on $B\times\mathcal D'(X)$ and the second one on $C^\infty(X)\times B'$. A convergent sequence is bounded, and by Theorem~\ref{t:limits}(b) a sequence that converges in $\mathcal D'(X)$ converges for the strong topology.

(b) Let $\varphi\in C_c^\infty(X)$ and $\varphi(a)\ne0$. If the map were continuous at $(0,0)$, then there would be numbers $k$ and $\eta>0$, a compact set $K\subset X$ and a bounded set $S\subset C_c^\infty(X)$ such that $|u(f\varphi)|\le1$ for $\|f\|_{k,K}\le\eta$ and $\sup_S|u|\le1$. We can multiply $u$ by positive numbers. So $|u(f\varphi)|\le\sup_S|u|$ for all $u\in\mathcal D'(X)$ and all $f$ with $\|f\|_{k,K}\le\eta$. For $u=\partial_1^{k+1}\delta_a$ the right-hand side is a finite number. But let $f_t(x)=t^{-k-1/2}e^{itx_1}$ with $t\ge1$. Then $\|f_t\|_{k,K}\le t^{-1/2}$, and $|\partial_1^{k+1}(f_t\varphi)(a)|\ge t^{1/2}|\varphi(a)|-C$ with a number $C$ that does not depend on $t$. For large $t$ this is a contradiction.
\end{proof}

If both factors converge only as distributions, then the product need not converge, and its limit may depend on the sequences.

\begin{proposition}\label{p:noproduct}\tagat{0EOZ}\nobreak 
Let $\rho\in C_c^\infty(\mathbb R)$ be a nonnegative function with $\int\rho\,dx=1$, and let $R(x)=\int_{-\infty}^x\rho(t)\,dt$. Let $H$ be the function on $\mathbb R$ that is $1$ for $x>0$ and $0$ for $x\le0$.
\begin{enumerate}
\item[(a)] For $\eps\to0$ the functions $\rho_\eps(x)=\eps^{-1}\rho(x/\eps)$ converge to $\delta$ in $\mathcal D'(\mathbb R)$, but the functions $\rho_\eps^2$ do not converge.
\item[(b)] Let $a\in\mathbb R$. For $\eps\to0$ we have $R(x/\eps)\to H$ and $\rho_\eps(x-a\eps)\to\delta$, and the products of these functions converge to $c(a)\delta$ with $c(a)=\int R(x)\rho(x-a)\,dx$. Every number from $0$ to $1$ is one of the numbers $c(a)$.
\item[(c)] For $j\to\infty$ we have $\cos(jx)\to0$ and $\cos(jx)^2\to\frac12$ in $\mathcal D'(\mathbb R)$.
\end{enumerate}
So there is no map $M:\mathcal D'(\mathbb R)\times\mathcal D'(\mathbb R)\to\mathcal D'(\mathbb R)$ that gives the usual product for smooth functions and satisfies $M(u_j,v_j)\to M(u,v)$ for all sequences with $u_j\to u$ and $v_j\to v$.
\end{proposition}

\begin{proof}
Let $\varphi\in C_c^\infty(\mathbb R)$. We have
\begin{align*}
\int\rho_\eps^2\varphi\,dx&=\frac1\eps\int\rho(y)^2\varphi(\eps y)\,dy,\\
\int R(x/\eps)\rho_\eps(x-a\eps)\varphi(x)\,dx&=\int R(y)\rho(y-a)\varphi(\eps y)\,dy .
\end{align*}
If $\varphi=1$ near $0$, then the first number tends to $\infty$. The second one converges to $c(a)\varphi(0)$. The function $c$ is continuous with $c(a)=0$ if $-a$ is large and $c(a)=1$ if $a$ is large. For (c) we use $\cos(jx)^2=\frac12+\frac12\cos(2jx)$ and integrate by parts.
\end{proof}

\subsection*{Schwartz's theorem}

On $\mathbb R$ let $x^{-1}$ be the principal value of Example~\ref{x:principalvalue}. Its product with the function $x$ is $1$. So
\[
(x^{-1}x)\,\delta=\delta,\qquad x^{-1}(x\,\delta)=0 .
\]
Hence a product of distributions cannot be associative if it gives the usual products with the function $x$. We could try to change these products. The following theorem shows that this does not help if the product satisfies the rule for derivatives and gives the usual products of functions in $C^k(\mathbb R)$ for one number $k$.

\begin{theorem}[Schwartz]\label{t:schwartz}\tagat{0K05}\index{Schwartz's impossibility theorem}\nobreak 
Let $k\ge0$. Let $A$ be an associative algebra over $\mathbb C$ with the unit $1$ and $D:A\to A$ a linear map with $D(ab)=D(a)b+aD(b)$ for all $a,b\in A$. Let $j:C^k(\mathbb R)\to A$ be a linear map with $j(1)=1$ such that
\begin{align*}
D(j(f))&=j(f')&&(f\in C^{k+1}(\mathbb R)),\\
j(xf)&=j(x)j(f)=j(f)j(x)&&(f\in C^k(\mathbb R)).
\end{align*}
Let $g(x)=x^{k+1}$ for $x>0$ and $g(x)=0$ for $x\le0$. Then $D^{k+2}(j(g))=0$.
\end{theorem}

\begin{proof}
Let $a=j(x)$. We have $D(1)=D(1\cdot1)=2D(1)$. So $D(1)=0$ and $D(a)=j(1)=1$. For all $b\in A$ and $m\ge1$ it follows that
\[
D^m(ab)=aD^m(b)+mD^{m-1}(b),\qquad D^m(ba)=D^m(b)a+mD^{m-1}(b) .
\]
Let $b=j(g)$. The function $xg$ is in $C^{k+1}(\mathbb R)$ and its derivative is $(k+2)g$. So $D(ab)=(k+2)b$, and $D^{k+2}(ab)=(k+2)D^{k+1}(b)$. We compare this with the first formula for $m=k+2$ and get
\[
aD^{k+2}(b)=0 .
\]
Let $h(x)=x^{k+1}\log|x|$ for $x\ne0$ and $h(0)=0$. This function is in $C^k(\mathbb R)$. The function $xh$ is in $C^{k+1}(\mathbb R)$ and its derivative is $(k+2)h+x^{k+1}$. So $c=j(h)$ satisfies $D(ca)=(k+2)c+j(x^{k+1})$. Since $D^{k+1}(j(x^{k+1}))=(k+1)!$, we get $D^{k+2}(ca)=(k+2)D^{k+1}(c)+(k+1)!$. We compare this with the second formula for $m=k+2$ and get
\[
D^{k+2}(c)a=(k+1)!\,.
\]
Hence $(k+1)!\,D^{k+2}(b)=D^{k+2}(c)\,a\,D^{k+2}(b)=0$.
\end{proof}

In $\mathcal D'(\mathbb R)$ the derivative of $g$ of order $k+2$ is $(k+1)!\,\delta$. So there is no associative algebra $A$ that contains $\mathcal D'(\mathbb R)$ as a linear subspace and has the following properties for one $k$: the function $1$ is the unit, there is a map $D$ as in the theorem with $D(u)=u'$ for all distributions $u$, and the product of two functions in $C^k(\mathbb R)$ is the usual one.

\subsection*{An algebra that contains the distributions}

The last theorem does not exclude an algebra in which the products of smooth functions are the usual ones. We construct one. Its elements are families of smooth functions, and we neglect families that are very small.

Let $\mathcal M(X)$ be the set of all families $(f_\eps)$, $0<\eps\le1$, of functions $f_\eps\in C^\infty(X)$ with the following property. For every compact set $K\subset X$ and every $\alpha$ there is a number $N$ such that
\begin{equation}\label{e:moderate}
\sup_K|\partial^\alpha f_\eps|=O(\eps^{-N})\qquad(\eps\to0).
\end{equation}
Let $\mathcal N(X)$ be the set of all families for which $\sup_K|\partial^\alpha f_\eps|=O(\eps^N)$ for all $K$, $\alpha$ and $N$. By the product rule $\mathcal M(X)$ is an algebra and $\mathcal N(X)$ is an ideal in it. Both are invariant under the derivatives $\partial_i$. So $\mathcal G(X)=\mathcal M(X)/\mathcal N(X)$ is a commutative associative algebra with unit, and the maps $\partial_i$ on $\mathcal G(X)$ commute and satisfy the product rule.

\begin{theorem}[Colombeau]\label{t:colombeau}\tagat{0K06}\index{Colombeau's algebra}\nobreak 
There is an injective linear map $\iota:\mathcal D'(X)\to\mathcal G(X)$ such that $\iota(\partial_iu)=\partial_i\iota(u)$ for all $u\in\mathcal D'(X)$ and all $i$, and such that for $f\in C^\infty(X)$ the element $\iota(f)$ is the class of the family $f_\eps=f$. In particular, $\iota(fg)=\iota(f)\iota(g)$ for $f,g\in C^\infty(X)$.
\end{theorem}

\begin{proof}
Let $\chi\in C_c^\infty(\mathbb R^n)$ be $1$ near $0$ and $\rho(x)=(2\pi)^{-n}\int e^{i\langle x,\xi\rangle}\chi(\xi)\,d\xi$. By partial integration $x^\alpha\rho(x)$ is the same integral with $(i\partial)^\alpha\chi$ in place of $\chi$. So $(1+|x|)^N\partial^\alpha\rho(x)$ is bounded for all $\alpha$ and $N$. For $t>0$ we have
\[
\int\rho(x)e^{-t|x|^2/2}\,dx=(2\pi t)^{-n/2}\int\chi(\xi)e^{-|\xi|^2/(2t)}\,d\xi ,
\]
because the integral of $e^{i\langle x,\xi\rangle-t|x|^2/2}$ over $x$ is $(2\pi/t)^{n/2}e^{-|\xi|^2/(2t)}$. For $t\to0$ we get $\int\rho\,dx=\chi(0)$. This is true for all test functions $\chi$, and also for $(i\partial)^\alpha\chi$. Therefore
\begin{equation}\label{e:vanishingmoments}
\int\rho\,dx=1,\qquad\int x^\alpha\rho(x)\,dx=0\quad(\alpha\ne0).
\end{equation}
Let $\rho_\eps(x)=\eps^{-n}\rho(x/\eps)$. For a distribution $w$ on $\mathbb R^n$ with compact support let $w_\eps(x)=w(\rho_\eps(x-\,\cdot\,))$. By Theorem~\ref{t:parameters} this is a smooth function and $\partial^\alpha w_\eps=(\partial^\alpha w)_\eps$. We need four facts.

(1) \emph{The family $(w_\eps)$ belongs to $\mathcal M(\mathbb R^n)$.} This follows from Theorem~\ref{t:compactsupport}(a), because the derivatives of $\rho_\eps$ of order $k$ are bounded by a constant times $\eps^{-n-k}$.

(2) \emph{On $\mathbb R^n\setminus\operatorname{supp}w$ it belongs to $\mathcal N$.} If $L$ is a compact set that does not meet $\operatorname{supp}w$, then we choose the set $K$ in Theorem~\ref{t:compactsupport}(a) with a distance $c>0$ from $L$. For $x\in L$ and $y\in K$ the derivatives of $\rho_\eps$ of order $k$ at the point $x-y$ are bounded by a constant times $\eps^{-n-k}(1+c/\eps)^{-N}$ for every $N$.

(3) \emph{If $w$ is a function $g\in C_c^\infty(\mathbb R^n)$, then $(g_\eps-g)$ belongs to $\mathcal N(\mathbb R^n)$.} We have $g_\eps(x)-g(x)=\int(g(x-\eps y)-g(x))\rho(y)\,dy$. By \eqref{e:vanishingmoments} we can subtract from $g(x-\eps y)$ its Taylor polynomial of any degree $N-1$ in $\eps y$. The rest is bounded by a constant times $\eps^N|y|^N$. The same holds for the derivatives of $g$.

(4) \emph{We have $w_\eps\to w$ in $\mathcal D'(\mathbb R^n)$.} For $\varphi\in C_c^\infty(\mathbb R^n)$ the number $\int w_\eps\varphi\,dx$ is the value of $w$ on the function $y\mapsto\int\rho(z)\varphi(y+\eps z)\,dz$. This function converges to $\varphi$ in $C^\infty(\mathbb R^n)$.

Let $\psi_1,\psi_2,\dots\in C_c^\infty(X)$ be a partition of unity on $X$ with locally finite supports. We choose functions $\chi_j\in C_c^\infty(X)$ that are $1$ in a neighbourhood of $\operatorname{supp}\psi_j$ and also have locally finite supports in $X$. For $u\in\mathcal D'(X)$ let $\iota(u)$ be the class of the family
\[
u_{[\eps]}=\sum_j\chi_j\,(\psi_ju)_\eps .
\]
On every compact set only finitely many terms are not $0$. So the family belongs to $\mathcal M(X)$ by (1). The map $\iota$ is linear. We show the following statement.

(5) \emph{Let $Y$ be an open set whose closure is a compact subset of $X$, and let $\psi\in C_c^\infty(X)$ be $1$ on $Y$. On $Y$ the family $u_{[\eps]}-(\psi u)_\eps$ belongs to $\mathcal N(Y)$.} Let $J$ be the finite set of all $j$ for which $\operatorname{supp}\chi_j$ meets $Y$. On $Y$ we have
\[
u_{[\eps]}-(\psi u)_\eps=\Bigl(\sum_{j\in J}\psi_ju-\psi u\Bigr)_\eps-\sum_{j\in J}(1-\chi_j)(\psi_ju)_\eps .
\]
The support of the distribution in the first bracket does not meet $Y$, because there $\sum_J\psi_j=1=\psi$. The function $1-\chi_j$ is $0$ in a neighbourhood of $\operatorname{supp}\psi_j$. So (2) shows that all terms belong to $\mathcal N(Y)$.

Now let $Y$ and $\psi$ be as in (5). On $Y$ we have, modulo $\mathcal N(Y)$,
\[
\partial_iu_{[\eps]}=\partial_i(\psi u)_\eps=(\psi\,\partial_iu)_\eps+((\partial_i\psi)u)_\eps=(\partial_iu)_{[\eps]} ,
\]
because the support of $(\partial_i\psi)u$ does not meet $Y$. For $f\in C^\infty(X)$ we get $f_{[\eps]}=(\psi f)_\eps=\psi f=f$ on $Y$ modulo $\mathcal N(Y)$ by (3). Since $Y$ is arbitrary, this proves the two formulas. Finally let $\iota(u)=0$ and $\varphi\in C_c^\infty(Y)$. Then $\int(\psi u)_\eps\varphi\,dx\to0$, and by (4) the limit is $(\psi u)(\varphi)=u(\varphi)$. So $u=0$.
\end{proof}

By (5) the map $\iota$ depends only on the function $\rho$. If $f$ and $g$ are continuous functions on $X$, then $f_{[\eps]}\to f$ and $g_{[\eps]}\to g$ uniformly on compact sets, and therefore $f_{[\eps]}g_{[\eps]}\to fg$. In this weak sense the product of $\iota(f)$ and $\iota(g)$ is the usual one. But by Theorem~\ref{t:schwartz} it is not always equal to $\iota(fg)$, not even for all functions in $C^k(\mathbb R)$. Also $\iota(x)\iota(\delta)\ne0=\iota(x\delta)$ on $\mathbb R$. This element is the class of the family $x\rho_\eps(x)$, which has the value $y\rho(y)$ at the point $x=\eps y$.

\subsection*{Notes}

The products in Theorems \ref{t:ckproduct} and \ref{t:localproduct} are well known; see \cite[p.~55]{HorI}. Example~\ref{x:pointproduct} for $n=1$ is \cite[Exercise 3.1.18]{HorI}. An example like Proposition~\ref{p:noproduct}(b) with the functions $\eps/(\eps^2+(x-a\sqrt\eps)^2)$ is \cite[Exercise 2.14]{HorI}. A finer condition for the product of two distributions uses their wave front sets \cite[Theorem 8.2.10]{HorI}. Theorem~\ref{t:schwartz} for $k=0$ is due to Schwartz \cite{Sch54}. We know this theorem from \cite[p.~11]{Col14}, where the conclusion is $D^2(j(|x|))=0$. This is the same, because $|x|=2g(x)-x$. That the theorem remains true for every $k$ is said in \cite[p.~1]{FGKS99}. Colombeau's first algebra is larger, and the embedding of the distributions in it does not depend on a choice. The algebra $\mathcal G(X)$ is the ``special'' algebra of Colombeau \cite[p.~9--10]{Col14}.

\section{Division}\label{s:division}

Let $X\subseteq\mathbb R^n$ be open and $f\in C^\infty(X)$. When has the equation $fu=v$ a solution $u\in\mathcal D'(X)$ for every $v\in\mathcal D'(X)$? In one variable this is true if and only if $f$ has no zero of infinite order. In several variables this condition is not sufficient. We prove that it is always possible to divide by a real analytic function that does not vanish identically on a component of $X$. The main tool is a theorem that transforms such a function locally into a monomial.

If $u$ is a solution, then all other solutions are $u+w$ with $fw=0$. It is enough to solve the equation locally. If every point of $X$ has a neighbourhood $Y$ with a solution of $fu_Y=v$ on $Y$, then we take a partition of unity $\psi_1,\psi_2,\dots$ on $X$ such that the support of $\psi_j$ is contained in one of these sets $Y_j$. The distribution $u=\sum\psi_ju_{Y_j}$ satisfies $fu=\sum\psi_jv=v$. The solutions $u_Y$ need not agree on the intersections of the sets $Y$.

A zero of infinite order is always an obstacle.

\begin{lemma}\label{l:flatzero}\tagat{00IZ}\nobreak 
Let $f\in C^\infty(X)$ have a zero of infinite order at $a\in X$, let $u\in\mathcal D'(X)$ and $v=fu$. For $\chi\in C_c^\infty(\mathbb R^n)$ let $\chi_\eps(x)=\chi((x-a)/\eps)$. Then $v(\chi_\eps)=O(\eps^N)$ for $\eps\to0$ and all $N$. So $v$ is not a derivative of $\delta_a$, and if $v$ is a smooth function, then it has a zero of infinite order at $a$.
\end{lemma}

\begin{proof}
All derivatives of $f$ of order at most $k$ are $O(|x-a|^{N+k})$ near $a$. So $\|f\chi_\eps\|_k=O(\eps^N)$ for all $k$ and $N$, and $v(\chi_\eps)=u(f\chi_\eps)=O(\eps^N)$. If $v=\partial^\alpha\delta_a$, then $v(\chi_\eps)=(-\eps)^{-|\alpha|}\partial^\alpha\chi(0)$, and this is not $O(\eps)$ for all $\chi$. Let $v$ be a smooth function with a zero of finite order $r$ at $a$, and let $q$ be its Taylor polynomial of degree $r$ in $x-a$. Then $\eps^{-n-r}v(\chi_\eps)\to\int q(y)\chi(y)\,dy$, where $q$ is a homogeneous polynomial in $y=(x-a)/\eps$. This is not $0$ for all $\chi$.
\end{proof}

\subsection*{One variable}

\begin{theorem}\label{t:divisionline}\tagat{00J0}\nobreak 
Let $I\subseteq\mathbb R$ be an open interval and $f\in C^\infty(I)$. The following conditions are equivalent.
\begin{enumerate}
\item[(a)] For every $v\in\mathcal D'(I)$ there is a distribution $u\in\mathcal D'(I)$ with $fu=v$.
\item[(b)] There is a distribution $u\in\mathcal D'(I)$ with $fu=1$.
\item[(c)] $f$ has no zero of infinite order.
\end{enumerate}
In this case let $Z$ be the set of the zeros of $f$ and $m(a)$ the order of the zero $a$. The solutions of $fw=0$ are the distributions
\[
w=\sum_{a\in Z}\sum_{j<m(a)}c_{a,j}\,\delta_a^{(j)}
\]
with arbitrary numbers $c_{a,j}$. If the order of $v$ is at most $k$ and $m(a)\le m$ for all $a\in Z$, then the order of every solution of $fu=v$ is at most $k+m$.
\end{theorem}

\begin{proof}
Let (c) be true. The zeros of $f$ are isolated. So it is enough to solve the equation on an interval $J$ that contains at most one zero $a$ of $f$. If there is no zero in $J$, then $u=f^{-1}v$. If there is one, then $f(x)=(x-a)^{m(a)}g(x)$ with a smooth function $g$ on $J$ that has no zeros. So we have to divide $m(a)$ times by $x-a$. Let $\chi\in C_c^\infty(J)$ and $\chi(a)=1$. For $\varphi\in C_c^\infty(J)$ let $\psi=\varphi-\varphi(a)\chi$ and
\[
(R\varphi)(x)=\int_0^1\psi'(a+t(x-a))\,dt .
\]
Then $(x-a)R\varphi=\psi$, and $\|R\varphi\|_k\le\|\psi\|_{k+1}\le C\|\varphi\|_{k+1}$. The support of $R\varphi$ is contained in $\{a\}\cup\operatorname{supp}\varphi\cup\operatorname{supp}\chi$. So $u(\varphi)=v(R\varphi)$ defines a distribution $u$ on $J$. It satisfies $(x-a)u=v$, because $R((x-a)\varphi)=\varphi$. The order of $u$ is at most $k+1$ if the order of $v$ is at most $k$. This proves (a) and the bound for the order of one solution. Condition (b) is a special case of (a).

Let $fw=0$. Then $\operatorname{supp}w\subseteq Z$, and $w=\sum_jc_{a,j}\delta_a^{(j)}$ near a point $a\in Z$ by Theorem~\ref{t:pointsupport}. By Example~\ref{x:pointproduct} $(x-a)\delta_a^{(j)}=-j\delta_a^{(j-1)}$. So $(x-a)^{m(a)}w=0$ if and only if $c_{a,j}=0$ for all $j\ge m(a)$. The order of $w$ is less than $m(a)$ near $a$.

It remains to derive (c) from (b). This follows from Lemma~\ref{l:flatzero}.
\end{proof}

For $v=\delta_a$ and $f=(x-a)^m$ one solution is $u=(-1)^m\delta_a^{(m)}/m!$. So the bound $k+m$ for the order is the best one. The equation $x^2u=1$ on $\mathbb R$ has the solution $u=-(x^{-1})'$, where $x^{-1}$ is the principal value of Example~\ref{x:principalvalue}. This follows from the derivative of $x\,x^{-1}=1$.

If $f$ has no zero of infinite order, then the theorem also gives the solutions of $fu'=0$. They are the sums of a function that is constant on every component of $I\setminus Z$ and a distribution $\sum_{a\in Z}\sum_{j<m(a)-1}c_{a,j}\,\delta_a^{(j)}$. If there is a term of order $0$ in the equation, then the space of solutions can be smaller.

\begin{example}\label{x:singularode}\tagat{0K07}\nobreak 
Let $m\ge2$ be an integer and $\lambda\ne0$ a real number. We look for the solutions $u\in\mathcal D'(\mathbb R)$ of
\[
x^mu'+\lambda u=0 .
\]
Let $E(x)=\exp\bigl(\lambda/((m-1)x^{m-1})\bigr)$ for $x\ne0$. Then $x^mE'=-\lambda E$. By Theorem~\ref{t:ode} $u=C_+E$ for $x>0$ and $u=C_-E$ for $x<0$ with constants $C_\pm$. On each of the two half-lines $E$ converges to $0$ or to $\infty$ for $x\to0$, faster than every power of $x$. If $E\to\infty$ on one of them, then $C_\pm=0$ on this half-line by Theorem~\ref{t:measureextension}(b). Let $v$ be the function that is equal to $u$ for $x\ne0$ and $v(0)=0$. It is smooth, and $x^mv'+\lambda v=0$. So $w=u-v$ is a solution too. Its support is contained in $\{0\}$. If $w\ne0$, then $w=\sum_{j\le N}c_j\delta^{(j)}$ with $c_N\ne0$ by Theorem~\ref{t:pointsupport}. But $x^mw'$ contains only the derivatives $\delta^{(j)}$ with $j\le N+1-m<N$. This is a contradiction, and $u=v$.

So the solutions are the functions that are multiples of $E$ on the half-lines with $E\to0$, with a zero of infinite order at $0$, and vanish on the other half-lines. The dimension of the space of solutions is $1$ if $m$ is even, $0$ if $m$ is odd and $\lambda>0$, and $2$ if $m$ is odd and $\lambda<0$.
\end{example}

\subsection*{A criterion}

\begin{theorem}\label{t:divisioncriterion}\tagat{0K08}\nobreak 
Let $f\in C^\infty(X)$. The following conditions are equivalent.
\begin{enumerate}
\item[(a)] For every $v\in\mathcal D'(X)$ there is a distribution $u\in\mathcal D'(X)$ with $fu=v$.
\item[(b)] For every compact set $K\subset X$ and every $k$ there are numbers $C$ and $l$ with
\[
\|\varphi\|_k\le C\,\|f\varphi\|_l\qquad(\varphi\in C_c^\infty(K)).
\]
\item[(c)] For every compact set $K\subset X$ and every $m\ge1$ there are numbers $C$ and $l$ with
\[
\sup|\varphi|\le C\,\|f^m\varphi\|_l\qquad(\varphi\in C_c^\infty(K)).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(b)$\Rightarrow$(a). Let $v\in\mathcal D'(X)$, let $K\subset X$ be compact, and let $|v(\varphi)|\le C'\|\varphi\|_k$ for $\varphi\in C_c^\infty(K)$. Then $|v(\varphi)|\le C'C\|f\varphi\|_l$. So $f\varphi\mapsto v(\varphi)$ is a well-defined linear form on the subspace $fC_c^\infty(K)$ of $C_c^\infty(K)$, and it is bounded for the norm $\|\cdot\|_l$. By the theorem of Hahn and Banach it has a bounded extension to $C_c^\infty(K)$. The restriction of this extension to the interior $Y$ of $K$ is a distribution $u_Y$ with $fu_Y=v$ on $Y$. Local solutions are enough, as we have seen.

(a)$\Rightarrow$(b). If (b) is false for $K$ and $k$, then for every $l\ge1$ there is a function $\varphi_l\in C_c^\infty(K)$ with $\|\varphi_l\|_k=l$ and $\|f\varphi_l\|_l\le1$. Let $v$ be a linear form on $C_c^\infty(K)$ that is bounded for the norm $\|\cdot\|_k$. We extend it to $C_c^\infty(X)$ with the same bound. This is a distribution, and $v=fu$ by (a). There are $C$ and $l_0$ with $|v(\varphi_l)|=|u(f\varphi_l)|\le C\|f\varphi_l\|_{l_0}\le C$ for $l\ge l_0$. So the sequence $v(\varphi_l)$ is bounded for every such $v$. By the theorem of Banach and Steinhaus the norms $\|\varphi_l\|_k$ are bounded, and this is a contradiction.

(b)$\Rightarrow$(c). We apply the inequality of (b) $m$ times.

(c)$\Rightarrow$(b). For every multi-index $\alpha$ there are functions $c_{\alpha\beta}\in C^\infty(X)$ such that
\begin{equation}\label{e:quotientderivatives}
f^{|\alpha|+1}\partial^\alpha\varphi=\sum_{\beta\le\alpha}c_{\alpha\beta}\,\partial^\beta(f\varphi)\qquad(\varphi\in C^\infty(X)).
\end{equation}
For $\alpha=0$ this is clear. If it is true for $\alpha$, then we get it for $\partial_i\partial^\alpha$ from
\[
f^{|\alpha|+2}\,\partial_i\partial^\alpha\varphi=f\,\partial_i\bigl(f^{|\alpha|+1}\partial^\alpha\varphi\bigr)-(|\alpha|+1)(\partial_if)\,f^{|\alpha|+1}\partial^\alpha\varphi .
\]
Now we apply (c) with $m=|\alpha|+1$ to the function $\partial^\alpha\varphi$ and use \eqref{e:quotientderivatives}.
\end{proof}

By the proof of (b)$\Rightarrow$(a) the order of a solution $u$ can be bounded on every compact set by a number that depends only on $f$, the set, and the order of $v$.

\begin{proposition}\label{p:lojnecessary}\tagat{0K09}\nobreak 
Let $f\in C^\infty(X)$ satisfy the conditions of Theorem~\ref{t:divisioncriterion}, and let the set $Z$ of its zeros be not empty. For every compact set $K\subset X$ there are numbers $c>0$ and $N$ with
\[
|f(x)|\ge c\operatorname{dist}(x,Z)^N\qquad(x\in K).
\]
\end{proposition}

\begin{proof}
The conjugate function $\bar f$ and all products of $f$ and $\bar f$ satisfy condition (a) too. So we may replace $f$ by $|f|^2$ and assume that $f\ge0$. Let $m>n/2$ be an integer and $f^mu=1$. Let $L\subset X$ be a compact neighbourhood of $K$ and $r\in(0,1]$ a number smaller than the distance from $K$ to $\mathbb R^n\setminus L$. Let $M\ge1$ be a number such that $|f(x+h)-f(x)-\langle\nabla f(x),h\rangle|\le\frac12M|h|^2$ for $x\in K$ and $|h|\le r$. Let $C$ and $k$ be the numbers for which $|u(\varphi)|\le C\|\varphi\|_k$ for $\varphi\in C_c^\infty(L)$.

Let $x\in K\setminus Z$, $\eta=f(x)$ and $\delta=\min(r,\operatorname{dist}(x,Z))$. Let $\chi\ge0$ be a fixed test function that is $1$ for $|y|\le\frac12$ and $0$ for $|y|\ge\frac34$. On the support of $\varphi(y)=\chi((y-x)/\delta)$ we have $u=f^{-m}$. So
\[
\int\varphi f^{-m}dy=u(\varphi)\le C_1\delta^{-k}
\]
with a number $C_1$ that does not depend on $x$. Let $s=\sqrt{\eta/M}$. If $s>\frac12\delta$, then $\eta>\frac14M\delta^2$. Let $s\le\frac12\delta$. Since $f(x+h)\ge0$ for $h=-s\nabla f(x)/|\nabla f(x)|$, we have $s|\nabla f(x)|\le\eta+\frac12Ms^2=\frac32\eta$. So $f(x+h)\le\eta+\frac32\eta+\frac12\eta=3\eta$ for $|h|\le s$. Hence
\[
C_1\delta^{-k}\ge\int_{|y-x|<s}f^{-m}dy\ge c_1s^n\eta^{-m}=c_2\,\eta^{n/2-m}
\]
with positive numbers $c_1,c_2$ that do not depend on $x$. This gives $\eta\ge c_3\,\delta^{k/(m-n/2)}$. Since $\operatorname{dist}(x,Z)$ is bounded on $K$, we can replace $\delta$ by this distance with another constant.
\end{proof}

The function $x^2+e^{-1/y^2}$ on $\mathbb R^2$ has only one zero, and the order of this zero is $2$. But on the $y$-axis the function is smaller than every power of the distance. So it does not satisfy the conditions of Theorem~\ref{t:divisioncriterion}. For functions of this form we can say exactly when the division is possible.

\begin{proposition}\label{p:quadraticdivisor}\tagat{00C9}\nobreak 
Let $I\subseteq\mathbb R$ be an open interval, let $f\in C^\infty(I)$ be a nonnegative function, and let $F(x,y)=x^2+f(y)$ on $\mathbb R\times I$. If $f=0$ or if $f$ has no zero of infinite order, then for every $v\in\mathcal D'(\mathbb R\times I)$ there is a distribution $u$ with $Fu=v$. Otherwise there is no distribution $u$ on $\mathbb R\times I$ with $Fu=1$.
\end{proposition}

\begin{proof}
Let $f$ have no zero of infinite order. Near a zero $a$ of $f$ we have $f(y)=(y-a)^{2m}g(y)$ with $m\ge1$ and a smooth function $g>0$. We take $x$ and $z=(y-a)g(y)^{1/(2m)}$ as new coordinates near $(0,a)$. Then $F$ is the polynomial $x^2+z^{2m}$. By Theorem~\ref{t:analyticdivision} it satisfies condition (b) of Theorem~\ref{t:divisioncriterion}, and this condition does not depend on the coordinates. So we can solve the equation near $(0,a)$, and local solutions are enough. If $f=0$, then $F$ is the polynomial $x^2$.

Now let $f$ have a zero of infinite order, but let $f\ne0$, and suppose that $Fu=1$. The points of $I$ that are not zeros of infinite order form an open set. This set is neither empty nor equal to $I$. So one of its components has a boundary point $a\in I$. We may assume that this component is $(a,b')$. Then $a$ is a zero of infinite order, and the zeros of $f$ in $(a,b')$ are isolated. Let $a<b<b'$, and let $Z$ be the set of all zeros of $f$. On the open set $Y=\{F\ne0\}$ the distribution $u$ is the positive function $1/F$. If $|x|\le1$ and $a\le y\le b$, then the distance from $(x,y)$ to $\mathbb R^2\setminus Y$ is at least $c_1\operatorname{dist}(y,Z)$ with a number $c_1>0$. So by Theorem~\ref{t:measureextension}(b) there is a $k$ such that the integral of $\operatorname{dist}(y,Z)^k/F(x,y)$ over all these points $(x,y)$ with $f(y)\ne0$ is finite. We have $\int_{-1}^1(x^2+t)^{-1}dx\ge c_0t^{-1/2}$ for $0<t\le\max_{[a,b]}f$ with a number $c_0>0$. So
\[
\int_{[a,b]\setminus Z}\operatorname{dist}(y,Z)^kf(y)^{-1/2}\,dy<\infty .
\]
Let $J\subset[a,b]$ be an interval of length $\ell$ whose distance from $Z$ is at least $\frac12\ell$. Then the integral over $J$ is at least $\ell\,(\frac12\ell)^k(\max_Jf)^{-1/2}$. Hence there is a number $c>0$ with
\begin{equation}\label{e:gapbound}
\max_Jf\ge c\,\ell^{2k+2}
\end{equation}
for all these intervals. We show that this is false. If $f>0$ on an interval $(a,a+3\ell_0)$, then we take $J=[a+\ell,a+2\ell]$ with $\ell\le\ell_0$. Since $a$ is a zero of infinite order, $\max_Jf=O(\ell^{2k+3})$ for $\ell\to0$. This contradicts \eqref{e:gapbound}. Otherwise the zeros of $f$ in $(a,b)$ form a sequence $z_1>z_2>\cdots$ that converges to $a$. Let $\ell_j=z_j-z_{j+1}$. Since $\ell_j\to0$, there are infinitely many $j$ with $\ell_i\le\ell_j$ for all $i\ge j$. Let $j$ be one of them and $N=2k+3$. The $N$ zeros $z_j,\dots,z_{j+N-1}$ have at most the distance $N\ell_j$ from every point of the interval $[z_{j+1},z_j]$. So the formula for the error of polynomial interpolation gives
\[
|f|\le\frac{(N\ell_j)^N}{N!}\max_{[a,b]}|f^{(N)}|\qquad\text{on }[z_{j+1},z_j].
\]
Let $J$ be the half of $[z_{j+1},z_j]$ in the middle. Its length is $\frac12\ell_j$ and its distance from $Z$ is $\frac14\ell_j$. For large $j$ this contradicts \eqref{e:gapbound}.
\end{proof}

\subsection*{Transformation of analytic functions into monomials}

In the rest of this section \emph{analytic}\index{analytic function} means real analytic. Analytic functions may have complex values. We use Weierstrass's preparation theorem:

\emph{Let $F$ be a real-valued analytic function near a point $(a',s)$ of $\mathbb R^{n-1}\times\mathbb R$, and let $t=s$ be a zero of order $d$ of $F(a',t)$. Then $F=gP$ near $(a',s)$, where $g$ is real analytic with $g(a',s)\ne0$ and $P$ is a polynomial in $t$ with the leading term $t^d$ whose other coefficients are real analytic functions near $a'$.}

For the proof we continue $F$ to a holomorphic function of $(z',t)$ near $(a',s)$ in $\mathbb C^n$. Let $r>0$ be so small that $F(a',t)\ne0$ for $0<|t-s|\le r$. For $z'$ near $a'$ we have $F(z',t)\ne0$ on the circle $|t-s|=r$, and
\[
p_k(z')=\frac1{2\pi i}\int_{|t-s|=r}t^k\,\frac{\partial_tF(z',t)}{F(z',t)}\,dt\qquad(k=0,1,\dots,d)
\]
is the sum of the $k$-th powers of the zeros of $F(z',\cdot)$ in the disc $|t-s|<r$. These functions are holomorphic. So $p_0$ is constant, and there are always $d$ zeros $t_1,\dots,t_d$. The coefficients of $P(z',t)=\prod(t-t_i)$ are polynomials in $p_1,\dots,p_d$. For fixed $z'$ the function $g=F/P$ has no zeros in the disc. By Cauchy's formula it is given in the disc by its values on the circle, and so it is holomorphic in all variables. If $z'$ is real, then the zeros that are not real are pairs of conjugate numbers. So $P$ and $g$ are real at real points.

\begin{theorem}\label{t:monomialization}\tagat{0K0A}\index{monomialization}\nobreak 
Let $f$ be an analytic function on $X$ that does not vanish identically on any component of $X$, and let $a\in X$. There are a neighbourhood $U$ of $a$, finitely many analytic maps $\pi_j:(-2,2)^n\to X$, multi-indices $\beta_j$ and $\gamma_j$, analytic functions $g_j:(-2,2)^n\to\mathbb C\setminus\{0\}$ and nonnegative functions $\theta_j\in C_c^\infty((-1,1)^n)$ such that
\[
f(\pi_j(y))=y^{\gamma_j}g_j(y)\qquad(y\in(-2,2)^n)
\]
and
\begin{equation}\label{e:monomialintegral}
\int\psi(x)\,dx=\sum_j\int\psi(\pi_j(y))\,|y^{\beta_j}|\,\theta_j(y)\,dy\qquad(\psi\in C_c(U)) .
\end{equation}
In particular, $U$ is contained in the union of the sets $\pi_j([-1,1]^n)$.
\end{theorem}

\begin{proof}
The last statement follows from \eqref{e:monomialintegral}. For the union $L$ of the sets $\pi_j(\operatorname{supp}\theta_j)$ is compact, and if $U\not\subseteq L$, then there is a function $\psi\ge0$, $\psi\ne0$, in $C_c(U)$ that vanishes on $L$.

We call an analytic function $f$ on a neighbourhood of $a$ \emph{good} at $a$ if it has the property in the theorem. We call it \emph{simple} at $a$ if $f(x)=(x-a)^\gamma g(x)$ near $a$ with an analytic function $g$ and $g(a)\ne0$. Then it is also simple at all points near $a$, because $x_i-a_i$ is not $0$ near a point with $x_i\ne a_i$. We use the following remarks.

(1) \emph{If $f$ is simple at $a$, then it is good at $a$.} We take $\pi(y)=a+\eps y$ with a small number $\eps>0$, $\beta=0$ and $\theta=\eps^n\chi$, where $\chi\in C_c^\infty((-1,1)^n)$ is nonnegative and equal to $1$ near $0$.

(2) \emph{If $f$ is good at $a$, then it is good at all points of a neighbourhood of $a$.} This is clear.

(3) \emph{Let $f_1$ and $f_2$ be analytic functions on $(-2,2)^n$ with $f_1f_2=y^\gamma g$, where $g$ has no zeros. Then $f_1=y^\alpha q_1$ and $f_2=y^\beta q_2$, where $q_1$ and $q_2$ are analytic functions without zeros.} We divide $f_1$ and $f_2$ by the highest possible powers of the variables and get $y^\gamma g=y^{\alpha+\beta}q_1q_2$, where neither $q_1$ nor $q_2$ vanishes identically for $y_i=0$, for any $i$. Then $q_1q_2$ has the same property. So $\gamma=\alpha+\beta$ and $q_1q_2=g$. In the same way we see: if a product is simple at $a$, then its factors are simple at $a$.

(4) \emph{Let $\rho_i$ be finitely many analytic maps from open sets $W_i\subseteq\mathbb R^n$ into the domain of $f$. Let $\delta_i$ be analytic functions on $W_i$ and $\eta_i\in C_c^\infty(W_i)$ nonnegative functions such that
\[
\int\psi\,dx=\sum_i\int(\psi\circ\rho_i)\,|\delta_i|\,\eta_i\,dz\qquad(\psi\in C_c(U))
\]
for a neighbourhood $U$ of $a$. If every function $(f\circ\rho_i)\,\delta_i$ is good at every point of $\operatorname{supp}\eta_i$, then $f$ is good at $a$.} By a partition of unity we write $\eta_i$ as a finite sum of functions $\eta\ge0$ whose supports are contained in neighbourhoods as in the theorem for $(f\circ\rho_i)\delta_i$. Let $\sigma_k$ be the maps and $\theta_k$ the functions for such a neighbourhood. By (3) $f\circ\rho_i\circ\sigma_k$ and $\delta_i\circ\sigma_k$ are products of monomials with functions without zeros. So we can use the maps $\rho_i\circ\sigma_k$, and $|\delta_i\circ\sigma_k|\cdot(\eta\circ\sigma_k)\,\theta_k$ is the product of the absolute value of a monomial with a nonnegative function in $C_c^\infty((-1,1)^n)$.

If $|f|^2=f\bar f$ is good at $a$, then so is $f$, by (3). So we may assume that $f$ is real. We use induction on $n$. For $n=1$ every function $f\ne0$ is simple. Let $n\ge2$, and let the theorem be true for $n-1$ variables. We can apply it to the restriction of a function to a small neighbourhood of a point. So we can always assume that the maps have their values in a given neighbourhood of this point. We write $x=(x',t)$ with $x'\in\mathbb R^{n-1}$ and $t\in\mathbb R$. For $d\ge0$ let $S_d$ be the following statement.

($S_d$) \emph{Let $f=g(x',t)h(x')P(x',t)$ near a point $(a',s)$, where $g$ and $h$ are real analytic functions with $g(a',s)\ne0$ and $h\ne0$, and $P$ is a polynomial in $t$ with the leading term $t^d$ whose other coefficients are real analytic functions near $a'$. Then $f$ is good at $(a',s)$.} Here $h\ne0$ means that $h$ does not vanish identically near $a'$.

These statements imply the theorem: after a linear change of the coordinates the function $f(a',t)$ does not vanish identically near $t=s$, and by Weierstrass's preparation theorem $f=gP$ near $(a',s)$. We prove $S_d$ by induction on $d$. For $d=0$ let $\sigma_j$ be the maps and $\theta_j$ the functions that belong to the function $h$ at $a'$. Then the maps $\pi_j(y',y_n)=(\sigma_j(y'),s+\eps y_n)$ and the functions $\eps\,\theta_j(y')\,\chi(y_n)$ have the required properties, if $\eps>0$ is small and $\chi\in C_c^\infty((-1,1))$ is nonnegative and equal to $1$ near $0$. Let $d\ge1$, and let $S_e$ be true for $e<d$. This has the following consequence.

(5) \emph{In $S_d$ let the order $e$ of the zero $t=s$ of $P(a',t)$ be less than $d$. Then $f$ is good at $(a',s)$.} By Weierstrass's preparation theorem $P=g_1P_1$ near $(a',s)$, where $g_1(a',s)\ne0$ and $P_1$ is a polynomial in $t$ with the leading term $t^e$. So we can apply $S_e$.

Let $P=t^d+a_1t^{d-1}+\dots+a_d$. We apply (4) to the map $(x',t)\mapsto(x',t-a_1(x')/d)$, which has an analytic inverse map and the determinant $1$. So we may assume that $a_1=0$. Then (5) can be used except in the case
\begin{equation}\label{e:toppoint}
s=0,\qquad a_2(a')=\dots=a_d(a')=0,
\end{equation}
because $P(a',t)=(t-s)^d$ has the coefficient $-ds$ of $t^{d-1}$. If $a_j=0$ for all $j$, then $f=ght^d$, and we use the same maps and functions as for $d=0$. Otherwise $d\ge2$. Let $A(x')$ be the product of $h$, of all functions $a_j\ne0$ and of all functions $a_i^{d!/i}-a_j^{d!/j}\ne0$ with $i<j$. The theorem for $A$ gives maps $\sigma_j$ on $(-2,2)^{n-1}$, multi-indices $\beta_j$ and functions $\theta_j$. We apply (4) to the maps $(y',t)\mapsto(\sigma_j(y'),t)$ with $\delta_j=y'^{\beta_j}$. The composed functions, multiplied by $\delta_j$, have the same form as $f$. In the place of $A$ we have the product of $y'^{\beta_j}$ with $A\circ\sigma_j$, and this is simple at every point. So it is enough to consider the case that $A$ is simple at $a'$. We may assume that $a'=0$. By (3) all factors of $A$ are simple at $0$. In particular $h=x'^\beta h_0$ and $a_j=x'^{\alpha_j}u_j$ with $h_0(0)\ne0$ and $u_j(0)\ne0$ if $a_j\ne0$. We may also assume that \eqref{e:toppoint} is true.

(6) \emph{Let $a_i\ne0$ and $a_j\ne0$. Then one of the multi-indices $\alpha=\frac{d!}i\alpha_i$ and $\beta=\frac{d!}j\alpha_j$ is less than or equal to the other one in every component.} If $a_i^{d!/i}=a_j^{d!/j}$, then $\alpha=\beta$. Otherwise $x'^\alpha u-x'^\beta v=x'^\gamma w$ with functions $u,v,w$ that are not $0$ at $0$. Let $\delta$ be the minimum of $\alpha$ and $\beta$ in every component. If $\delta\ne\alpha$, then there is an $m$ with $\alpha_m>\delta_m=\beta_m$. We divide the equation by $x'^\delta$ and set $x_m=0$. Then we get $-x'^{\beta-\delta}v=x'^{\gamma-\delta}w$ for $x_m=0$, and the left-hand side does not vanish identically. So $\gamma=\beta$. Hence $x'^\alpha u=x'^\beta(v+w)$, and $\beta\le\alpha$.

Let $N=d!$. This number is even. So $\int_0^\infty\psi(x)\,dx=\frac12\int_{\mathbb R}\psi(y^N)\,N|y|^{N-1}dy$ in one variable, and hence
\[
\int\psi\,dx=\frac1{2^{n-1}}\sum_\eps\int\psi(\eps_1y_1^N,\dots,\eps_{n-1}y_{n-1}^N,t)\,N^{n-1}|y_1\cdots y_{n-1}|^{N-1}\,dy'dt
\]
with the sum over all $\eps\in\{1,-1\}^{n-1}$. By (2) and (4) it is enough to show that the functions $f(\eps_1y_1^N,\dots,\eps_{n-1}y_{n-1}^N,t)\,(y_1\cdots y_{n-1})^{N-1}$ are good at $0$. They have the same form as $f$, and the components of all $\alpha_j$ are divisible by $d!$. By (6) there is an index $l$ with $a_l\ne0$ and $\frac1l\alpha_l\le\frac1j\alpha_j$ for all $j$ with $a_j\ne0$. The components of $\kappa=\frac1l\alpha_l$ are integers. So $f$ has the form
\begin{equation}\label{e:kappaform}
f=g\,x'^\beta h_0\Bigl(t^d+\sum_{j=2}^dx'^{j\kappa}b_j(x')\,t^{d-j}\Bigr)
\end{equation}
near $0$ with analytic functions $b_j$, where $g(0)$, $h_0(0)$ and one of the numbers $b_j(0)$ are not $0$. We show by induction on $|\kappa|$ that every function of this form is good at $0$. If $\kappa=0$, then \eqref{e:toppoint} is false and we can use (5). Let $\kappa_i\ge1$. We consider the maps
\[
\rho_1(x',t)=(x',x_it),\qquad\rho_2(x',t)=(x_1,\dots,x_{i-1},tx_i,x_{i+1},\dots,x_{n-1},t)
\]
with the determinants $x_i$ and $t$. Let $R\ge1$, and let $\omega\in C_c^\infty((-2R,2R))$ with $0\le\omega\le1$ be $1$ on $[-R,R]$. We write $\psi=\omega(t/x_i)\psi+(1-\omega(t/x_i))\psi$ for $x_i\ne0$ and get
\[
\int\psi\,dx=\int(\psi\circ\rho_1)\,|x_i|\,\omega(t)\,dx'dt+\int(\psi\circ\rho_2)\,|t|\,\bigl(1-\omega(1/x_i)\bigr)\,dx'dt .
\]
The function $1-\omega(1/x_i)$ is smooth with the value $1$ for $x_i=0$, and it is $0$ for $|x_i|\ge1/R$. Let $r\in(0,\frac12]$. If the support of $\psi$ is contained in the set of all points with $|x_m|\le r$ and $|t|\le r$, then we can insert cutoff functions, such that the integrals are integrals over the compact sets
\begin{align*}
K_1&=\{(x',t):|x_m|\le2r\text{ for }m<n,\ |t|\le2R\},\\
K_2&=\{(x',t):|x_m|\le2r\text{ for }m\ne i,\ |x_i|\le1/R,\ |t|\le2r\}.
\end{align*}
So by (4) it is enough to show that $x_i\cdot(f\circ\rho_1)$ is good at the points of $K_1$ and $t\cdot(f\circ\rho_2)$ is good at the points of $K_2$, for a suitable $R$ and a small $r$. We have
\[
f\circ\rho_2=(g\circ\rho_2)\,t^{\beta_i+d}x'^\beta\,(h_0\circ\rho_2)\Bigl(1+\sum_{j=2}^dt^{j\kappa_i-j}x'^{j\kappa}\,b_j\circ\rho_2\Bigr).
\]
On $K_2$ the sum is bounded by $CR^{-2}$ with a number $C$ that does not depend on $R$ and $r$. So for large $R$ and small $r$ the function $t\cdot(f\circ\rho_2)$ is simple at every point of $K_2$. We fix this $R$. Moreover
\[
x_i\cdot(f\circ\rho_1)=(g\circ\rho_1)\,x_i^{d+1}x'^\beta h_0\Bigl(t^d+\sum_{j=2}^dx_i^{-j}x'^{j\kappa}b_j\,t^{d-j}\Bigr).
\]
At the point $0$ this function has the form \eqref{e:kappaform}, where one component of $\kappa$ is smaller by $1$. So it is good at $0$. At the points $(0,t_0)$ with $0<|t_0|\le2R$ it is good by (5), because \eqref{e:toppoint} is false there. By (2) it is good at all points of $K_1$ if $r$ is small.
\end{proof}

\begin{example}\label{x:cuspmonomial}\tagat{0K0B}\nobreak 
Let $f(x,t)=t^2-x^3$ on $\mathbb R^2$. In the proof of Theorem~\ref{t:monomialization} we have here $d=2$ and $a_2=-x^3$. The substitution $x=\pm y^2$ gives $t^2\mp y^6$ and $\kappa=3$. If we use the map $\rho_1(y,t)=(y,yt)$ three times, then we get
\[
f(\pm y^2,\,y^3\tau)=y^6(\tau^2\mp1).
\]
For the lower sign the second factor has no zeros. For the upper sign it is simple at the points $\tau=1$ and $\tau=-1$.
\end{example}

\subsection*{Division by analytic functions}

\begin{theorem}[H\"ormander, \L ojasiewicz]\label{t:analyticdivision}\tagat{0K0C}\index{division by analytic functions}\nobreak 
Let $f$ be an analytic function on $X$ that does not vanish identically on any component of $X$. For every distribution $v$ on $X$ there is a distribution $u$ on $X$ with $fu=v$.
\end{theorem}

\begin{proof}
We verify condition (c) of Theorem~\ref{t:divisioncriterion}. Let $K\subset X$ be compact and $m\ge1$. By Theorem~\ref{t:monomialization} there are finitely many analytic maps $\pi_j:(-2,2)^n\to X$ such that $K$ is contained in the union of the sets $\pi_j([-1,1]^n)$ and $f\circ\pi_j=y^{\gamma_j}g_j$, where $g_j$ has no zeros. Let $\chi\in C_c^\infty((-2,2)^n)$ be $1$ on $[-1,1]^n$. For $\varphi\in C_c^\infty(K)$ let $\varphi_j=\chi\cdot(\varphi\circ\pi_j)$. Then
\begin{equation}\label{e:monomialquotient}
y^{m\gamma_j}\varphi_j=\chi g_j^{-m}\cdot(f^m\varphi)\circ\pi_j .
\end{equation}
If $\theta\in C_c^\infty(\mathbb R^n)$ and $\eta=y_i\theta$, then $\theta(y)$ is the integral of $\partial_i\eta(y_1,\dots,ty_i,\dots,y_n)$ over $0\le t\le1$, and therefore $\|\theta\|_k\le\|\eta\|_{k+1}$. We use this $m|\gamma_j|$ times and get $\sup|\varphi_j|\le\|y^{m\gamma_j}\varphi_j\|_l$ with $l=m|\gamma_j|$. By the chain rule the right-hand side of \eqref{e:monomialquotient} satisfies $\|\cdot\|_l\le C\|f^m\varphi\|_l$, where $C$ does not depend on $\varphi$. Since $K$ is contained in the union of the sets $\pi_j([-1,1]^n)$, we have $\sup|\varphi|\le\max_j\sup|\varphi_j|$.
\end{proof}

In particular, there is a distribution $u$ with $fu=1$. For example, let $f(x)=|x|^2$ on $\mathbb R^2$. Then $1/f$ is not integrable near $0$, but the distribution $u=\frac12\sum_i\partial_i^2(\log|x|)^2$ satisfies $fu=1$. This follows from Green's formula outside a small disc. Another construction of such a distribution uses the powers $|f|^s$ and is given in \hyperref[s:powers]{Section~6.4}. If $f$ is a polynomial, then the distribution $u$ found there is tempered. \hyperref[s:malgrange]{Section~7.7} uses it to get a tempered fundamental solution for every operator with constant coefficients. For a polynomial $f\ne0$ all tempered distributions can be divided by $f$; see the notes of \hyperref[s:malgrange]{Section~7.7}.

\begin{corollary}[\L ojasiewicz's inequality]\label{c:lojasiewicz}\tagat{0K0D}\index{Lojasiewicz's inequality@Łojasiewicz's inequality}\nobreak 
Let $f$ be as in Theorem~\ref{t:analyticdivision}, and let the set $Z$ of its zeros be not empty. For every compact set $K\subset X$ there are numbers $c>0$ and $N$ with
\[
|f(x)|\ge c\operatorname{dist}(x,Z)^N\qquad(x\in K).
\]
\end{corollary}

\begin{proof}
This follows from Theorem~\ref{t:analyticdivision} and Proposition~\ref{p:lojnecessary}. We can also derive it directly from Theorem~\ref{t:monomialization}. Let $\pi_j$ be the maps in the proof of Theorem~\ref{t:analyticdivision}, and let $x=\pi_j(y)$ with $y\in[-1,1]^n$. If $\gamma_j=0$, then $|f(x)|\ge c$. Otherwise let $\delta$ be the smallest of the numbers $|y_i|$ with $\gamma_{j,i}>0$. Then $|f(x)|\ge c\,\delta^{|\gamma_j|}$. We replace this coordinate $y_i$ by $0$ and get a point $y^0$ with $f(\pi_j(y^0))=0$. So $\operatorname{dist}(x,Z)\le|\pi_j(y)-\pi_j(y^0)|\le C\delta$.
\end{proof}

\subsection*{Notes}

Theorem~\ref{t:divisionline} is \cite[Exercises 3.1.14--3.1.16]{HorI}. Proposition~\ref{p:quadraticdivisor} is \cite[Exercise 3.1.31]{HorI}; the answer on p.~400 there does not discuss the case that zeros of finite order accumulate at a zero of infinite order. Schwartz proved Theorem~\ref{t:analyticdivision} for holomorphic functions of several complex variables and conjectured the general case; see \cite[p.~87]{Loj59}. It was proved by H\"ormander for polynomials \cite{Hor58} and by \L ojasiewicz for analytic functions \cite{Loj59}. Both derive it from \L ojasiewicz's inequality. Malgrange proved the corresponding theorem for systems $\sum_jf_{ij}u_j=v_i$ of equations with analytic coefficients: there is a solution if and only if $\sum_ig_iv_i=0$ near every point $a$ for all analytic functions $g_i$ near $a$ with $\sum_ig_if_{ij}=0$ for all $j$ \cite[no.~23--24, Theorem 1]{Mal60}. We know the work of H\"ormander from the remarks there. Theorem~\ref{t:monomialization} is a weak form of Hironaka's theorem on the resolution of singularities. It is a simpler version of a theorem of Bierstone and Milman \cite[Theorem 4.4]{BM88}, who use only blowing-ups as maps. Statement (6) in the proof is their Lemma 4.7. We have added the formula \eqref{e:monomialintegral} for the integrals, because we need it in \hyperref[s:powers]{Section~6.4}. Greenblatt proved a stronger theorem of this kind with elementary means; there the maps are injective outside of the coordinate hyperplanes \cite[Theorem~1.1]{Gre12}.

\section{Positive distributions and convex functions}\label{s:positive}

Let $X\subseteq\mathbb R^n$ be open. A distribution $u$ on $X$ is \emph{real}\index{distribution!real} if $u(\varphi)$ is real for all real $\varphi\in C_c^\infty(X)$. It is \emph{positive}\index{distribution!positive} if $u(\varphi)\ge0$ for all $\varphi\in C_c^\infty(X)$ with $\varphi\ge0$. For real distributions $u$ and $v$ we write $u\ge v$ if $u-v$ is positive. We show that the positive distributions are the positive measures. Then we study real distributions with positive first derivatives, and real distributions whose matrix of second derivatives is positive semidefinite. These are the increasing functions and the convex functions. With one method we prove that an increasing function is differentiable at almost every point, and that a convex function has a Taylor polynomial of degree $2$ at almost every point.

\begin{theorem}\label{t:positivemeasure}\tagat{00AI}\index{positive distributions are measures}\nobreak 
Let $X\subseteq\mathbb R^n$ be open.
\begin{enumerate}
\item[(a)] Let $u$ be a linear form on $C_c^\infty(X)$ with $u(\varphi)\ge0$ for all $\varphi\in C_c^\infty(X)$ with $\varphi\ge0$. Then $u$ is a distribution, and it is given by exactly one positive measure.
\item[(b)] This is also true if $u$ is a linear form on $C_c^\infty(X)$ with $u(|\varphi|^2)\ge0$ for all $\varphi\in C_c^\infty(X)$.
\item[(c)] Let $\mu_1,\mu_2,\dots$ be positive measures on $X$ that converge in $\mathcal D'(X)$. The limit is a positive measure $\mu$, and $\int f\,d\mu_j\to\int f\,d\mu$ for all $f\in C_c(X)$. This convergence is uniform on every bounded and equicontinuous set of continuous functions that vanish outside a fixed compact subset of $X$. If $E$ is a Borel set whose closure is a compact subset of $X$ and $\mu(\partial E)=0$, then $\mu_j(E)\to\mu(E)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $K\subset X$ be compact, and let $\chi\in C_c^\infty(X)$ be nonnegative and $1$ on $K$. For a real function $\varphi\in C_c^\infty(K)$ the functions $\chi\sup|\varphi|\pm\varphi$ are nonnegative. So $u(\varphi)$ is real and $|u(\varphi)|\le u(\chi)\sup|\varphi|$. For a complex function $\varphi$ we choose a number $c$ with $|c|=1$ and $u(c\varphi)\ge0$. Then $|u(\varphi)|=u(\operatorname{Re}(c\varphi))\le u(\chi)\sup|\varphi|$. Hence the order of $u$ is $0$, and $u$ is a measure by Theorem~\ref{t:finiteorder}. If $f\in C_c(X)$ and $f\ge0$, then the regularizations of $f$ are nonnegative test functions that converge uniformly to $f$. So $\int f\,du\ge0$.

(b) Let $\varphi\in C_c^\infty(X)$ be nonnegative, and let $\chi\in C_c^\infty(X)$ be a real function that is $1$ on $\operatorname{supp}\varphi$. For $\eps>0$ the function $h=\chi\sqrt{\varphi+\eps}$ is smooth, and $h^2=\varphi+\eps\chi^2$. So $u(\varphi)+\eps u(\chi^2)\ge0$ for all $\eps>0$.

(c) The limit is a positive distribution. Let $K\subset X$ be compact, and let $\chi\in C_c^\infty(X)$ be nonnegative and $1$ in a neighbourhood of $K$. The numbers $\int\chi\,d\mu_j$ are bounded. Let $f$ be a continuous function that vanishes outside $K$. For every $\eps>0$ there is a function $\varphi\in C_c^\infty(X)$ with $|f-\varphi|\le\eps\chi$. So
\[
\Bigl|\int f\,d\mu_j-\int f\,d\mu\Bigr|\le\Bigl|\int\varphi\,d\mu_j-\int\varphi\,d\mu\Bigr|+\eps\int\chi\,d\mu_j+\eps\int\chi\,d\mu ,
\]
and this proves the convergence. By the theorem of Arzel\`a and Ascoli a bounded and equicontinuous set of functions that vanish outside $K$ is relatively compact for the uniform norm. So the convergence is uniform on this set. If $f\in C_c(X)$ satisfies $0\le f\le1$ and $f=1$ on the closure $\overline E$, then $\limsup\mu_j(E)\le\int f\,d\mu$. The infimum of the right-hand sides is $\mu(\overline E)$. In the same way $\liminf\mu_j(E)$ is not smaller than the measure of the interior of $E$.
\end{proof}

\subsection*{Two facts about measures as derivatives}

Let $B_r$ be the open ball in $\mathbb R^n$ with the centre $0$ and the radius $r$.

\begin{lemma}\label{l:measurepoincare}\tagat{0K0E}\nobreak 
Let $0<s<r$ and $m\ge1$. There is a number $C$ with the following property. Let $w$ be a locally integrable function on $B_r$ such that $\partial^\alpha w$ is a measure for all $\alpha$ with $|\alpha|=m$. There is a polynomial $q$ of degree less than $m$ with
\[
\int_{B_s}|w-q|\,dx\le C\sum_{|\alpha|=m}|\partial^\alpha w|(B_r).
\]
\end{lemma}

\begin{proof}
We may assume that the right-hand side is finite. The regularizations $w_j$ of $w$ are smooth in a neighbourhood of the closure of $B_s$ for large $j$, and $\int_{B_s}|\partial^\alpha w_j|\,dx\le|\partial^\alpha w|(B_r)$ for $|\alpha|=m$. There is a polynomial $q_j$ of degree less than $m$ such that $\int_{B_s}\partial^\beta(w_j-q_j)\,dx=0$ for $|\beta|<m$. We apply Theorem~\ref{t:poincareball} with $p=1$ to the functions $\partial^\beta(w_j-q_j)$ and get the inequality for $w_j$ and $q_j$. Since $w_j\to w$ in $L^1(B_s)$, the polynomials $q_j$ are bounded in $L^1(B_s)$. They belong to a space of finite dimension. So a subsequence converges to a polynomial $q$.
\end{proof}

Let $\mu$ be a measure on $X$ and $\mu=a\,dx+\mu_s$ with $a\in L^1_{\rm loc}(X)$ and a singular measure $\mu_s$. We call $a$ the \emph{density}\index{density of a measure} of $\mu$. By Lebesgue's theorem on the differentiation of measures we have
\begin{equation}\label{e:densitypoint}
\lim_{r\to0}r^{-n}\,|\mu-a(x_0)\,dx|\bigl(\{x:|x-x_0|<r\}\bigr)=0
\end{equation}
for almost all points $x_0\in X$.

\subsection*{Increasing functions}

For $x,y\in\mathbb R^n$ we write $x\le y$ if $x_i\le y_i$ for all $i$. The box $[x,y]$ is the set of all $z$ with $x\le z\le y$. A real function $v$ on $X$ is \emph{increasing} if $v(x)\le v(y)$ for all $x,y\in X$ with $x\le y$ and $[x,y]\subset X$. Such a function is locally bounded, because $v(x)\le v(z)\le v(y)$ for $z\in[x,y]$. It is also measurable. For the proof let $U$ be the set of all points where $v>c$. Let $x\in X$ be a boundary point of $U$. The points $y$ near $x$ with $y_i>x_i$ for all $i$ belong to $U$, because there are points $z\in U$ near $x$ with $z\le y$. In the same way the points $y$ near $x$ with $y_i<x_i$ for all $i$ do not belong to the closure of $U$. So the closure of $U$ does not have the density $1$ at $x$. By Lebesgue's theorem the set of these points $x$ has measure $0$. Hence $U$ is the union of an open set and a set of measure $0$.

\begin{theorem}\label{t:increasing}\tagat{00HM}\nobreak 
Let $u$ be a real distribution on $X$.
\begin{enumerate}
\item[(a)] There is an increasing function on $X$ that gives $u$ if and only if $\partial_iu\ge0$ for $i=1,\dots,n$.
\item[(b)] Let $X$ be an open interval in $\mathbb R$, let $u'$ be a positive measure $\mu$, and let $x_0\in X$. There is exactly one increasing function $v$ that is continuous from the right and gives $u$. There is a number $c$ with $v(x)=c+\mu((x_0,x])$ for $x\ge x_0$ and $v(x)=c-\mu((x,x_0])$ for $x<x_0$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) If $v$ is increasing, $\varphi\in C_c^\infty(X)$ and $\varphi\ge0$, then by Proposition~\ref{p:rules}(c) $(\partial_iv)(\varphi)$ is the limit of $\int h^{-1}(v(x+he_i)-v(x))\varphi(x)\,dx$ for $h\to0$, $h>0$. So it is not negative.

Conversely, let $\partial_iu\ge0$ for all $i$. Let $\rho$ be a nonnegative test function on $\mathbb R^n$ with $\int\rho\,dx=1$ whose support is contained in $(0,1)^n$. Let $\rho_\eps(z)=\eps^{-n}\rho(z/\eps)$ and $u_\eps(x)=u(\rho_\eps(x-\,\cdot\,))$. We have $\partial_iu_\eps\ge0$. So $u_\eps$ is an increasing smooth function. We show that $u_\eps(x)$ increases if $\eps$ decreases. A direct calculation gives
\[
\frac{\partial}{\partial\eps}\rho_\eps(z)=-\frac1\eps\sum_i\frac{\partial}{\partial z_i}\bigl(z_i\rho_\eps(z)\bigr).
\]
Let $\psi_i(y)=(x_i-y_i)\rho_\eps(x-y)$. This is a nonnegative test function, and the derivative of $z_i\rho_\eps(z)$ with respect to $z_i$ at the point $z=x-y$ is $-\partial_i\psi_i(y)$. So by Theorem~\ref{t:parameters}
\[
\frac{\partial}{\partial\eps}u_\eps(x)=\frac1\eps\sum_iu(\partial_i\psi_i)=-\frac1\eps\sum_i(\partial_iu)(\psi_i)\le0 .
\]
Let $v(x)\in(-\infty,\infty]$ be the limit of $u_\eps(x)$ for $\eps\to0$. If $\varphi\in C_c^\infty(X)$ and $\varphi\ge0$, then $\int v\varphi\,dx$ is the limit of $\int u_\eps\varphi\,dx$, that is, $u(\varphi)$. So $v$ is locally integrable and gives $u$. If $v(x)=\infty$ for one point $x$, then $v(y)=\infty$ for all $y\ge x$ near $x$. This is not possible. So $v$ is a real function, and it is increasing as a limit of increasing functions.

(b) The function $v$ with $c=0$ is increasing and continuous from the right, and $v'=\mu$ by Fubini's theorem. By Theorem~\ref{t:onevariable}(a) $u-v$ is a constant. Two functions that are continuous from the right and agree almost everywhere are equal.
\end{proof}

If $u$ is not assumed to be real, then $\partial_iu\ge0$ for all $i$ implies that the imaginary part of $u$ is constant on every component of $X$.

\begin{theorem}\label{t:increasingderivative}\tagat{0K0F}\nobreak 
Let $v$ be an increasing function on $X$, and let $a_i$ be the density of the positive measure $\partial_iv$. At almost every point $x_0\in X$ the function $v$ is differentiable and has the partial derivatives $a_1(x_0),\dots,a_n(x_0)$.
\end{theorem}

\begin{proof}
Let $x_0$ be a point for which \eqref{e:densitypoint} is true for all measures $\mu_i=\partial_iv$. We may assume that $x_0=0$ and $v(0)=0$. For small $r>0$ let $v_r(y)=r^{-1}v(ry)$ for $|y|<2$, and let $l(y)=\sum a_i(0)y_i$. For $\varphi\in C_c^\infty(B_2)$ we have
\[
\bigl(\partial_i(v_r-l)\bigr)(\varphi)=r^{-n}\int\varphi(x/r)\,\bigl(d\mu_i(x)-a_i(0)\,dx\bigr).
\]
So $|\partial_i(v_r-l)|(B_2)\to0$ for $r\to0$ by \eqref{e:densitypoint}. By Lemma~\ref{l:measurepoincare} there are numbers $c_r$ such that
\[
\eta_r=\int_{B_{3/2}}|v_r-l-c_r|\,dy\to0 .
\]
Let $0<\delta<\frac1{2\sqrt n}$ and $|y|\le1$. The cube $Q=y+[0,\delta]^n$ is contained in $B_{3/2}$. Since $v_r$ is increasing, $v_r(y)$ is at most the mean value of $v_r$ over $Q$, and this is at most $c_r+\max_Ql+\delta^{-n}\eta_r$. With the cube $y-[0,\delta]^n$ we get a lower bound. So there is a number $C$ with
\[
|v_r(y)-l(y)-c_r|\le C\delta+\delta^{-n}\eta_r\qquad(|y|\le1).
\]
Hence $v_r-l-c_r\to0$ uniformly for $|y|\le1$. For $y=0$ we get $c_r\to0$. Therefore $v(ry)=r\,l(y)+o(r)$ uniformly for $|y|\le1$.
\end{proof}

\subsection*{Convex functions}

A real function $v$ on $X$ is \emph{convex}\index{convex function} if $v((1-t)x+ty)\le(1-t)v(x)+tv(y)$ for $0<t<1$ and all $x,y\in X$ for which the segment from $x$ to $y$ is contained in $X$.

\begin{lemma}\label{l:convexbounds}\tagat{0K0G}\nobreak 
Let $v$ be a convex function on $X$.
\begin{enumerate}
\item[(a)] The function $v$ is continuous. If $|v|\le M$ on a ball in $X$ with the centre $x$ and the radius $2r$, then $|v(y)-v(z)|\le\frac{2M}r|y-z|$ for all $y,z$ with $|y-x|<r$ and $|z-x|<r$.
\item[(b)] Let $\rho$ be an even nonnegative test function on $\mathbb R^n$ with $\int\rho\,dz=1$ and $\rho(z)=0$ for $|z|\ge r$. If all points $y$ with $|y-x|\le2r$ belong to $X$, then
\[
2\int v(x+z)\rho(z)\,dz-\int v(x+2z)\rho(z)\,dz\le v(x)\le\int v(x+z)\rho(z)\,dz .
\]
For $0<\eps\le1$ the numbers $\int v(x+\eps z)\rho(z)\,dz$ decrease to $v(x)$ if $\eps$ decreases to $0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) On a cube in $X$ the function $v$ is at most the maximum of its values at the vertices, because it is convex in every variable. So $v$ has an upper bound near every point $x$. Since $v(x+z)\ge2v(x)-v(x-z)$, it has a lower bound too. Let $|v|\le M$ on the ball with the radius $2r$, and let $y\ne z$ be as in (a). Let $y'$ be the point on the line through $y$ and $z$ behind $z$ with $|y'-z|=r$. Then $z=(1-t)y+ty'$ with $t=|y-z|/(|y-z|+r)$. So $v(z)-v(y)\le t(v(y')-v(y))\le2M|y-z|/r$.

(b) We multiply the inequalities $v(x)\le\frac12(v(x+z)+v(x-z))$ and $2v(x+z)\le v(x)+v(x+2z)$ by $\rho(z)$ and integrate. The function $t\mapsto v(x+tz)+v(x-tz)$ is convex and even. So it is increasing for $t\ge0$, and this proves the last statement.
\end{proof}

\begin{theorem}\label{t:convexhessian}\tagat{00HP}\nobreak 
Let $X\subseteq\mathbb R^n$ be open.
\begin{enumerate}
\item[(a)] Let $u$ be a real distribution on $X$. There is a convex function on $X$ that gives $u$ if and only if
\[
\sum_{j,k}a_ja_k\,\partial_j\partial_ku\ge0\qquad(a\in\mathbb R^n).
\]
Then the distributions $\mu_{jk}=\partial_j\partial_ku$ are measures with $\mu_{jj}\ge0$ and $2|\mu_{jk}|\le\mu_{jj}+\mu_{kk}$.
\item[(b)] Let $v_1,v_2,\dots$ be convex functions on $X$ that converge in $\mathcal D'(X)$. The limit is given by a convex function $v$, and $v_j\to v$ uniformly on every compact subset of $X$.
\end{enumerate}
\end{theorem}

\begin{proof}
(b) Let $K\subset X$ be compact, and let $r>0$ be so small that all points whose distance from $K$ is at most $4r$ belong to $X$. Let $L$ be the set of the points whose distance from $K$ is at most $2r$, and let $\rho$ be as in Lemma~\ref{l:convexbounds}(b). The functions $y\mapsto\rho(y-x)$ and $y\mapsto2^{-n}\rho((y-x)/2)$ with $x\in L$ form a bounded set in $C_c^\infty(X)$. By Theorem~\ref{t:uniformbound} and Lemma~\ref{l:convexbounds}(b) the numbers $|v_j(x)|$ with $x\in L$ and $j\ge1$ are bounded. So Lemma~\ref{l:convexbounds}(a) gives a Lipschitz constant for all functions $v_j$ near every point of $K$. By the theorem of Arzel\`a and Ascoli every subsequence of $(v_j)$ has a subsequence that converges uniformly on $K$. Every compact subset of $X$ is contained in one that is the closure of its interior. For such a set $K$ the limit is determined by the limit in $\mathcal D'(X)$. So the sequence itself converges uniformly on every compact subset, and the limit is a convex function.

(a) If $u$ is given by a convex function $v$, $\varphi\in C_c^\infty(X)$ and $\varphi\ge0$, then $\sum a_ja_k(\partial_j\partial_kv)(\varphi)$ is the limit of
\[
h^{-2}\int\bigl(v(x+ha)-2v(x)+v(x-ha)\bigr)\varphi(x)\,dx\ge0
\]
for $h\to0$. Conversely, let the condition be satisfied, and let $Y$ be an open set whose closure is a compact subset of $X$. The regularizations $u_j$ of $u$ are smooth functions on $Y$ for large $j$ with positive semidefinite matrices of second derivatives. So they are convex on $Y$, and by (b) $u$ is given by a convex function on $Y$. The last statement follows from the condition with $a=e_j\pm e_k$.
\end{proof}

It is not enough that $\partial_j^2u\ge0$ for all $j$. The function $x_1^2+4x_1x_2+x_2^2$ on $\mathbb R^2$ has this property, but it is not convex.

\begin{theorem}[Aleksandrov]\label{t:alexandrov}\tagat{0K0H}\index{Aleksandrov's theorem}\nobreak 
Let $v$ be a convex function on $X$, and let $a_{jk}$ be the density of the measure $\partial_j\partial_kv$. Almost every point $x_0\in X$ has the property that $v$ is differentiable at $x_0$ and
\[
v(x_0+y)=v(x_0)+\langle\nabla v(x_0),y\rangle+\frac12\sum_{j,k}a_{jk}(x_0)y_jy_k+o(|y|^2)\qquad(y\to0).
\]
\end{theorem}

\begin{proof}
By Lemma~\ref{l:convexbounds}(a) and Theorem~\ref{t:rademacher} $v$ is differentiable at almost every point. Let $x_0$ be such a point for which \eqref{e:densitypoint} is true for all measures $\mu_{jk}=\partial_j\partial_kv$. We may assume that $x_0=0$. We subtract an affine function from $v$ and assume that $v(0)=0$ and $\nabla v(0)=0$. Then $v\ge0$ near $0$. For small $r>0$ let $v_r(y)=r^{-2}v(ry)$ for $|y|<2$, and let $q(y)=\frac12\sum a_{jk}(0)y_jy_k$. As in the proof of Theorem~\ref{t:increasingderivative} we have
\[
|\partial_j\partial_k(v_r-q)|(B_2)=r^{-n}\,|\mu_{jk}-a_{jk}(0)\,dx|(B_{2r})\to0\qquad(r\to0).
\]
By Lemma~\ref{l:measurepoincare} for $m=2$ there are $b_r\in\mathbb R^n$ and $c_r\in\mathbb R$ such that the functions $v_r(y)-\langle b_r,y\rangle-c_r$ converge to $q$ in $L^1(B_{3/2})$. They are convex. So by Theorem~\ref{t:convexhessian}(b) they converge to $q$ uniformly for $|y|\le1$. For $y=0$ we get $c_r\to0$. We show that $b_r\to0$. Let $0<s\le1$ and $y=-sb_r/|b_r|$ if $b_r\ne0$. Since $v_r(y)\ge0$, we have $s|b_r|\le q(y)+o(1)\le Cs^2+o(1)$. So $\limsup|b_r|\le Cs$ for every $s$. Hence $v_r\to q$ uniformly for $|y|\le1$, that is, $v(ry)=r^2q(y)+o(r^2)$.
\end{proof}

The theorem is also true for functions $v$ such that $v(x)+C|x|^2$ is convex for a number $C$.

\subsection*{Notes}

Theorem~\ref{t:positivemeasure} (a) and the convergence in (c) are \cite[Theorems 2.1.7 and 2.1.9]{HorI}. The square root in the proof of (b) is used in the same way in \cite[p.~191]{RiF33} and \cite[p.~20]{Sch48}. Theorems \ref{t:increasing} for $n=1$ and \ref{t:convexhessian}(a) are \cite[Theorems 4.1.6 and 4.1.7]{HorI}. The kernels with support in $(0,1)^n$ in the proof of Theorem~\ref{t:increasing} are used there for $n=1$. Theorem~\ref{t:increasingderivative} is Lebesgue's theorem for $n=1$. For several variables Chabrillac and Crouzeix proved that increasing functions are differentiable at almost every point \cite{CC87}. Theorem~\ref{t:alexandrov} is due to Aleksandrov \cite{Ale39}. We know this paper from \cite[Theorem A.2 and p.~62]{CIL92}, where another proof is given.

\section{Subharmonic functions}\label{s:subharmonic}

Let $X\subseteq\mathbb R^n$ be open and $\Delta=\sum_i\partial_i^2$. We study the real distributions $u$ on $X$ with $\Delta u\ge0$. They are given by the subharmonic functions. The measure $\Delta u$ determines $u$ up to a harmonic function, and this gives exact statements about the integrability of subharmonic functions and about their limits. We also prove Kato's inequality for the Laplacian of $|u|$, and we describe plurisubharmonic functions.

Let $B(x,r)$ be the open ball with the centre $x$ and the radius $r$, and let $c_n$ be the area of the unit sphere in $\mathbb R^n$. For $n=1$ we have $c_1=2$. For a function $v$ on the sphere with the centre $x$ and the radius $r$ let
\[
M_v(x,r)=\frac1{c_n}\int_{|\omega|=1}v(x+r\omega)\,d\omega
\]
be its mean value. For $n=1$ this is $\frac12(v(x+r)+v(x-r))$. For $t>0$ let
\[
e(t)=\begin{cases}\frac12t&\text{for }n=1,\\[2pt]\frac1{2\pi}\log t&\text{for }n=2,\\[2pt]-\frac1{(n-2)c_n}\,t^{2-n}&\text{for }n\ge3,\end{cases}
\]
let $e(0)=0$ for $n=1$ and $e(0)=-\infty$ for $n\ge2$, and let $E(x)=e(|x|)$. The function $e$ is increasing, and $e'(t)=t^{1-n}/c_n$. The function $E$ and its derivatives $\partial_iE(x)=x_i/(c_n|x|^n)$ are locally integrable.

Let $\rho\in C_c^\infty(B(0,1))$ be a nonnegative function of $|x|$ with $\int\rho\,dx=1$, and let $\rho_\eps(x)=\eps^{-n}\rho(x/\eps)$. Let $X_\eps$ be the set of all points whose distance from $\mathbb R^n\setminus X$ is greater than $\eps$. For $u\in\mathcal D'(X)$ let $u_\eps(x)=u(\rho_\eps(x-\,\cdot\,))$. This is a smooth function on $X_\eps$, and $\Delta(u_\eps)=(\Delta u)_\eps$.

\begin{lemma}\label{l:newton}\tagat{0K0I}\nobreak 
\begin{enumerate}
\item[(a)] $\Delta E=\delta$.
\item[(b)] $M_E(x,r)=e(\max(|x|,r))$ for $x\in\mathbb R^n$ and $r>0$.
\item[(c)] The functions $E_\eps(x)=\int E(x-y)\rho_\eps(y)\,dy$ are smooth, and $\Delta E_\eps=\rho_\eps$. If $\eps$ decreases to $0$, then $E_\eps(x)$ decreases to $E(x)$. We have $E_\eps(x)=E(x)$ for $|x|\ge\eps$, and $E(x)\le E_\eps(x)\le e(\eps)$ for $|x|\le\eps$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A direct calculation gives $\Delta E(x)=0$ for $x\ne0$. For $\varphi\in C_c^\infty(\mathbb R^n)$ Green's formula gives
\[
\int_{|x|>\eps}E\,\Delta\varphi\,dx=M_\varphi(0,\eps)-e(\eps)\int_{|x|=\eps}\frac{\partial\varphi}{\partial r}\,dS .
\]
Since $|e(\eps)|\eps^{n-1}\to0$, the right-hand side converges to $\varphi(0)$.

(b) The function $f(x)=M_E(x,r)$ is continuous and depends only on $|x|$. It is harmonic for $|x|\ne r$. If a function $g(|x|)$ is harmonic in a shell, then $(t^{n-1}g'(t))'=0$, and so $g=a+be$ with constants $a$ and $b$. For $|x|<r$ the function $f$ is smooth at $0$. So $b=0$ and $f(x)=f(0)=e(r)$. For $|x|>r$ we have $f(x)-E(x)=a+b\,e(|x|)$. This difference converges to $0$ for $|x|\to\infty$, and by continuity it is $0$ for $|x|=r$. So $a=b=0$.

(c) By (a) and Theorem~\ref{t:parameters} we have $\Delta E_\eps(x)=(\Delta E)(\rho_\eps(x-\,\cdot\,))=\rho_\eps(x)$. In polar coordinates (b) gives $E_\eps(x)=\int e(\max(|x|,\eps|y|))\rho(y)\,dy$. The other statements follow from this.
\end{proof}

A function $h\in C^2(X)$ is \emph{harmonic}\index{harmonic function} if $\Delta h=0$. Let $u\in\mathcal D'(X)$ and $0<\delta<\eps$. The function $\psi=E_\eps-E_\delta$ belongs to $C_c^\infty(\mathbb R^n)$, it vanishes for $|x|\ge\eps$, and $\Delta\psi=\rho_\eps-\rho_\delta$. So
\begin{equation}\label{e:twoscales}
u_\eps(x)-u_\delta(x)=(\Delta u)\bigl((E_\eps-E_\delta)(x-\,\cdot\,)\bigr)\qquad(x\in X_\eps).
\end{equation}

\begin{theorem}[Weyl]\label{t:weyl}\tagat{0K0J}\index{Weyl's lemma}\nobreak 
Let $u\in\mathcal D'(X)$ and $\Delta u=0$. Then $u$ is a function in $C^\infty(X)$, and $u(x)=M_u(x,r)$ for every closed ball in $X$ with the centre $x$ and the radius $r$.
\end{theorem}

\begin{proof}
By \eqref{e:twoscales} we have $u_\eps=u_\delta$ on $X_\eps$. For $\delta\to0$ we get $u=u_\eps$ on $X_\eps$. So $u$ is smooth. In polar coordinates $u(x)=\int u(x-y)\rho_\eps(y)\,dy$ becomes $u(x)=\int_0^\eps M_u(x,t)w(t)\,dt$ with $w(t)=c_nt^{n-1}\rho_\eps(te_1)$. We can choose $\rho$ such that $w$ is an arbitrary nonnegative function in $C_c^\infty((0,\eps))$ with the integral $1$. So $M_u(x,t)=u(x)$ for $0<t<\eps$ if $x\in X_\eps$.
\end{proof}

\subsection*{Subharmonic functions}

A function $v:X\to[-\infty,\infty)$ is \emph{subharmonic}\index{subharmonic function} if it is upper semicontinuous, if it is not identically $-\infty$ on any component of $X$, and if $v(x)\le M_v(x,r)$ for every closed ball in $X$ with the centre $x$ and the radius $r$. For $n=1$ these are the convex functions.

\begin{theorem}\label{t:subharmonic}\tagat{00BI}\index{Riesz's theorem on subharmonic functions}\nobreak 
\begin{enumerate}
\item[(a)] Let $u$ be a real distribution on $X$ with $\Delta u\ge0$. There is exactly one subharmonic function $v$ on $X$ that gives $u$. For every $x\in X$ the number $v(x)$ is the limit of the mean values of $v$ over the balls $B(x,r)$ for $r\to0$.
\item[(b)] Every subharmonic function $v$ is locally integrable, and $\Delta v\ge0$.
\item[(c)] Let $v$ be subharmonic and $\mu=\Delta v$. For every closed ball in $X$ with the centre $x$ and the radius $r$ we have
\[
M_v(x,r)-v(x)=\int_{B(x,r)}\bigl(e(r)-e(|x-y|)\bigr)\,d\mu(y)=\int_0^r\frac{\mu(B(x,t))}{c_nt^{n-1}}\,dt ,
\]
where the left-hand side means $\infty$ if $v(x)=-\infty$.
\item[(d)] Let $v$ and $\mu$ be as in (c), and let $\chi$ be a bounded nonnegative Borel function on $X$ that vanishes outside a compact subset of $X$. Let $P(x)=\int E(x-y)\chi(y)\,d\mu(y)$. If $\chi=1$ on an open set $Y\subseteq X$, then there is a harmonic function $h$ on $Y$ with $v(x)=h(x)+P(x)$ for all $x\in Y$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $u$ be a real distribution on $X$ such that $\Delta u$ is a positive measure $\mu$. By \eqref{e:twoscales} and Lemma~\ref{l:newton}(c) the numbers $u_\eps(x)$ decrease if $\eps$ decreases to $0$. Let $v(x)\in[-\infty,\infty)$ be the limit. The function $v$ is upper semicontinuous as the limit of a decreasing family of continuous functions. If $\varphi\in C_c^\infty(X)$ and $\varphi\ge0$, then $\int u_\eps\varphi\,dx\to u(\varphi)$. So $\int v\varphi\,dx=u(\varphi)$ by monotone convergence. Hence $v$ is locally integrable and gives $u$.

We prove (d) for this function $v$. The function $E$ is bounded above on bounded sets. So $P(x)\in[-\infty,\infty)$ is defined for all $x$. By Fubini's theorem $P$ is locally integrable, and $\Delta P=\chi\mu$. So $\Delta(v-P)=0$ on $Y$, and by Theorem~\ref{t:weyl} there is a harmonic function $h$ on $Y$ with $v=h+P$ almost everywhere on $Y$. Hence $v_\eps(x)=h_\eps(x)+P_\eps(x)$ for $x\in Y$ and small $\eps$. We have $v_\eps(x)=u_\eps(x)\to v(x)$ by the definition of $v$, and $h_\eps(x)=h(x)$. Moreover $P_\eps(x)=\int E_\eps(x-y)\chi(y)\,d\mu(y)$ converges to $P(x)$ by Lemma~\ref{l:newton}(c) and monotone convergence. So $v(x)=h(x)+P(x)$.

We prove (c) for the same function. Let $\chi$ be the characteristic function of an open set $Y$ whose closure is a compact subset of $X$, such that $Y$ contains the closed ball. By (d), Fubini's theorem, Lemma~\ref{l:newton}(b) and Theorem~\ref{t:weyl}
\begin{align*}
M_v(x,r)&=h(x)+\int_Ye(\max(|x-y|,r))\,d\mu(y),\\
v(x)&=h(x)+\int_Ye(|x-y|)\,d\mu(y).
\end{align*}
The first of these numbers is finite. This gives the first equation in (c). The second one follows from $e(r)-e(s)=\int_s^re'(t)\,dt$ and Fubini's theorem. In particular $v(x)\le M_v(x,r)$. So $v$ is subharmonic.

(a) If $w$ is any subharmonic function on $X$, then $w(x)\le M_w(x,r)$, and the upper limit of $M_w(x,r)$ for $r\to0$ is at most $w(x)$, because $w$ is upper semicontinuous. So $M_w(x,r)\to w(x)$, and the mean values over the balls have the same limit. Hence two subharmonic functions are equal if they agree almost everywhere.

(b) Let $v$ be subharmonic, and let $U$ be the set of the points of $X$ that have a neighbourhood on which $v$ is integrable. If $v(x)>-\infty$ and $B(x,r)$ is a ball whose closure is contained in $X$, then the integral of $v$ over $B(x,r)$ is not $-\infty$, because $M_v(x,t)\ge v(x)$ for $t\le r$. Since $v$ is bounded above on the ball, $B(x,r)\subseteq U$. So $U$ is not empty in any component of $X$. Let $x\in X$ be a limit point of $U$, and let the closed ball with the centre $x$ and the radius $2r$ be contained in $X$. There is a point $y\in U$ with $|y-x|<r$ and $v(y)>-\infty$. So $x\in B(y,r)\subseteq U$. Hence $U$ is open and closed in $X$, and $U=X$. Now let $\varphi\in C_c^\infty(X)$ and $\varphi\ge0$. For small $\eps$ we have $v\le v_\eps$ on $\operatorname{supp}\varphi$. So
\[
0\le\int(v_\eps-v)\varphi\,dx=\int v\,(\varphi_\eps-\varphi)\,dx .
\]
By Taylor's formula $\eps^{-2}(\varphi_\eps-\varphi)$ converges uniformly to $c\,\Delta\varphi$ with $c=\frac1{2n}\int|y|^2\rho(y)\,dy$. So $v(\Delta\varphi)\ge0$. By the first part of the proof there is a subharmonic function that is equal to $v$ almost everywhere and satisfies (c) and (d). By (a) it is equal to $v$.
\end{proof}

The numbers $M_v(x,r)$ are finite and increase with $r$, by the formula for them in the proof of (c). By (c) we have $v(x)=-\infty$ if and only if the integral of $\mu(B(x,t))\,t^{1-n}$ over $(0,r)$ is infinite. The following proposition shows that the inequality with the mean values is only needed for small balls, and that the radii may depend on the centre.

\begin{proposition}\label{p:localsubmean}\tagat{0K0K}\nobreak 
Let $v:X\to[-\infty,\infty)$ be an upper semicontinuous function that is not identically $-\infty$ on any component of $X$. The following conditions are equivalent.
\begin{enumerate}
\item[(a)] $v$ is subharmonic.
\item[(b)] For every $x\in X$ there are arbitrarily small numbers $r>0$ with $v(x)\le M_v(x,r)$.
\item[(c)] Let $K\subset X$ be compact, and let $h$ be a continuous function on $K$ that is harmonic in the interior of $K$. If $v\le h$ on the boundary of $K$, then $v\le h$ on $K$.
\end{enumerate}
\end{proposition}

\begin{proof}
It is clear that (a) implies (b). Suppose that (b) is true and (c) is false. The function $v-h$ has a maximum $m>0$ on $K$. The set $A$ of the points of $K$ with $v-h=m$ is compact and does not meet the boundary $\partial K$. Let $x$ be a point of $A$ with the smallest distance $s$ from $\partial K$, and let $0<r<s$. The closed ball with the centre $x$ and the radius $r$ is contained in the interior of $K$, and the sphere contains a point whose distance from $\partial K$ is $s-r$. At this point, and therefore on a nonempty open part of the sphere, we have $v-h<m$. So $M_v(x,r)-h(x)=M_{v-h}(x,r)<m$. This contradicts (b).

Let (c) be true, and let the closed ball with the centre $a$ and the radius $R$ be contained in $X$. Let $S$ be its boundary, let $f$ be a real continuous function on $S$ with $v\le f$, and let $\eps>0$. By Weierstrass's theorem there is a polynomial $p$ with $f\le p\le f+\eps$ on $S$. We show that there is a harmonic polynomial $h$ with $h=p$ on $S$. Let $Q$ be the space of all polynomials whose degree is at most the degree of $p$, and let $l(x)=R^2-|x-a|^2$. If $q\in Q$ and $\Delta(lq)=0$, then $lq$ is a harmonic function that vanishes on $S$. We have proved that (b) implies (c). We apply this to the functions $\pm lq$ and get $lq=0$ in the ball, and so $q=0$. Hence the linear map $q\mapsto\Delta(lq)$ from $Q$ to $Q$ is injective and therefore surjective. We choose $q$ with $\Delta(lq)=\Delta p$ and take $h=p-lq$. Now (c) gives $v(a)\le h(a)=M_p(a,R)\le M_f(a,R)+\eps$. The restriction of $v$ to $S$ is the limit of a decreasing sequence of continuous functions $f$. So $v(a)\le M_v(a,R)$.
\end{proof}

There is also a \emph{strong maximum principle}\index{maximum principle!strong}. Let $X$ be connected, $v$ subharmonic on $X$, and $v(x_0)=\sup_Xv$ for a point $x_0\in X$. Then $v$ is constant. For let $m=v(x_0)$. The set $v<m$ is open, because $v$ is upper semicontinuous. If $v(x)=m$ and the closed ball with the centre $x$ and the radius $r$ is contained in $X$, then $m\le M_v(x,r)$ and $v\le m$. So $v=m$ at almost every point of the sphere, and then at every point, because the set $v<m$ is open. Hence the set $v=m$ is open too, and it is $X$.

\begin{example}\label{x:logf}\tagat{0K0L}\nobreak 
Sums and maxima of two subharmonic functions are subharmonic. The limit of a decreasing sequence of subharmonic functions is subharmonic if it is not identically $-\infty$ on any component of $X$. If $v$ is subharmonic and $F:\mathbb R\to\mathbb R$ is convex and increasing, then by Jensen's inequality $F(v)$ is subharmonic, where $F(-\infty)$ is the limit of $F$ at $-\infty$.

Let $f$ be an analytic function on an open set $X\subseteq\mathbb C$ that does not vanish identically on any component of $X$. Let $z_1,z_2,\dots$ be its zeros and $m_1,m_2,\dots$ their multiplicities. Then $\log|f|$ is subharmonic and
\[
\Delta\log|f|=2\pi\sum_jm_j\,\delta_{z_j},
\]
because $\log|f|$ is the sum of $m_j\log|z-z_j|$ and a harmonic function near $z_j$. For $f(x)\ne0$ Theorem~\ref{t:subharmonic}(c) is Jensen's formula
\[
M_{\log|f|}(x,r)=\log|f(x)|+\sum_{|z_j-x|<r}m_j\log\frac r{|z_j-x|} .
\]
\end{example}

\begin{theorem}\label{t:subintegrable}\tagat{0K0M}\nobreak 
Let $v$ be subharmonic on $X$ and $\mu=\Delta v$.
\begin{enumerate}
\item[(a)] For $n\ge3$ we have $v\in L^p_{\rm loc}(X)$ if $1\le p<\frac n{n-2}$. For $n\le2$ this is true for all $p<\infty$. The derivatives $\partial_iv$ belong to $L^q_{\rm loc}(X)$ if $1\le q<\frac n{n-1}$, where $\frac10=\infty$.
\item[(b)] Let $n=2$, $\lambda>0$ and $a\in X$. The function $e^{-\lambda v}$ is integrable in a neighbourhood of $a$ if and only if $\lambda\mu(\{a\})<4\pi$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $\chi$ be the characteristic function of an open set $Y$ whose closure is a compact subset of $X$, and let $v=h+P$ as in Theorem~\ref{t:subharmonic}(d). By Minkowski's inequality $\|P\|_{L^p(Y)}$ is at most $\mu(Y)$ times the maximum of $\|E(\,\cdot-y)\|_{L^p(Y)}$ for $y\in\overline Y$. This is finite, because $|x|^{(2-n)p}$ is integrable near $0$ if $(n-2)p<n$. By Fubini's theorem $\partial_iP(x)=\int_Y\partial_iE(x-y)\,d\mu(y)$. Since $|\partial_iE(x)|\le|x|^{1-n}/c_n$, the same argument applies to $\partial_iP$.

(b) Let $\lambda\mu(\{a\})<4\pi$. We choose $Y=B(a,r)$ such that $\kappa=\lambda\mu(Y)<4\pi$. If $\kappa=0$, then $v$ is harmonic on $Y$. If $\kappa>0$, then we apply Jensen's inequality to the probability measure $\lambda\mu/\kappa$ on $Y$ and get
\[
e^{-\lambda P(x)}=\exp\int_Y\Bigl(-\frac\kappa{2\pi}\log|x-y|\Bigr)\frac{\lambda\,d\mu(y)}\kappa\le\frac\lambda\kappa\int_Y|x-y|^{-\kappa/2\pi}\,d\mu(y).
\]
The right-hand side is integrable on $Y$, because $\frac\kappa{2\pi}<2$. Conversely, let $m=\mu(\{a\})$ and $\lambda m\ge4\pi$. Let $Y$ be a ball with the centre $a$ whose radius is less than $\frac12$. Since $\log|x-y|\le0$ for $x,y\in Y$, we have $P(x)\le\frac m{2\pi}\log|x-a|$ on $Y$. So near $a$ the function $e^{-\lambda v}$ is at least $c\,|x-a|^{-\lambda m/2\pi}$ with a number $c>0$, and this is not integrable.
\end{proof}

For $n\ge2$ the function $E$ shows that the numbers $\frac n{n-2}$ and $\frac n{n-1}$ themselves are not possible. For $n=1$ the function $v$ is convex, and $v$ and $v'$ are locally bounded.

\subsection*{Limits of subharmonic functions}

\begin{theorem}\label{t:sublimits}\tagat{00JH}\nobreak 
Let $v_1,v_2,\dots$ be subharmonic functions on $X$ that converge in $\mathcal D'(X)$.
\begin{enumerate}
\item[(a)] The limit is given by a subharmonic function $v$. We have $v_j\to v$ in $L^p_{\rm loc}(X)$ and $\partial_iv_j\to\partial_iv$ in $L^q_{\rm loc}(X)$ for all numbers $p$ and $q$ in Theorem~\ref{t:subintegrable}(a).
\item[(b)] If $K\subset X$ is compact and $f$ is a real continuous function on $K$, then
\[
\limsup_{j\to\infty}\,\sup_K(v_j-f)\le\sup_K(v-f).
\]
In particular $\limsup v_j(x)\le v(x)$ for all $x\in X$.
\item[(c)] Let $\sigma$ be a positive measure with compact support in $X$ such that the function $\int E(x-y)\,d\sigma(y)$ is continuous on $\mathbb R^n$. Then $v$ and all $v_j$ are integrable with respect to $\sigma$, and $\int v_j\,d\sigma\to\int v\,d\sigma$. For $\sigma$-almost all $x$ we have $\limsup v_j(x)=v(x)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) The limit $u$ in $\mathcal D'(X)$ satisfies $\Delta u=\lim\Delta v_j\ge0$. So it is given by a subharmonic function $v$. The positive measures $\mu_j=\Delta v_j$ converge to $\mu=\Delta v$ as in Theorem~\ref{t:positivemeasure}(c). Let $Y$ be an open set whose closure is a compact subset of $X$, and let $\chi\in C_c^\infty(X)$ satisfy $0\le\chi\le1$ and $\chi=1$ on an open set $Y'$ that contains the closure of $Y$. Let $P_j$ and $P$ be the functions $P$ in Theorem~\ref{t:subharmonic}(d) for $v_j$ and $v$, and let $P_{j,\eps}$ and $P_\eps$ be the integrals with $E_\eps$ instead of $E$. For fixed $\eps$ the functions $y\mapsto\partial^\alpha E_\eps(x-y)\chi(y)$ with $x\in Y$ and $|\alpha|\le1$ form a bounded and equicontinuous set. So $\partial^\alpha P_{j,\eps}\to\partial^\alpha P_\eps$ uniformly on $Y$ for $j\to\infty$. By Minkowski's inequality
\[
\|P_j-P_{j,\eps}\|_{L^p(Y)}\le\|E-E_\eps\|_{L^p}\int\chi\,d\mu_j .
\]
The integrals are bounded. We have $\|E-E_\eps\|_{L^p}\to0$ for $\eps\to0$, because $0\le E_\eps-E\le e(\eps)-E$ on $B(0,\eps)$ and $E_\eps=E$ outside this ball. So $P_j\to P$ in $L^p(Y)$. In the same way $\partial_iP_j\to\partial_iP$ in $L^q(Y)$, because $\|\partial_iE-\partial_iE_\eps\|_{L^q}$ is at most twice the norm of $\partial_iE$ in $L^q(B(0,2\eps))$. All this is also true for the bounded set $Y'$ in place of $Y$. So the harmonic functions $h_j=v_j-P_j$ on $Y'$ converge in $\mathcal D'(Y')$ to $h=v-P$. For small $\eps$ we have $h_j(x)=h_j(\rho_\eps(x-\,\cdot\,))$ for $x\in Y$. So by Theorem~\ref{t:limits}(b) $h_j\to h$ uniformly on $Y$, and the same is true for all derivatives.

(b) For small $\eps$ we have $v_j\le(v_j)_\eps$ on $K$, and by Theorem~\ref{t:limits}(b) $(v_j)_\eps\to v_\eps$ uniformly on $K$ for $j\to\infty$. So the left-hand side is at most $\sup_K(v_\eps-f)$. Let $c>\sup_K(v-f)$. The compact sets of all $x\in K$ with $v_\eps(x)-f(x)\ge c$ decrease with $\eps$, and their intersection is empty. So one of them is empty.

(c) In the proof of (a) we choose $Y$ such that it contains the support of $\sigma$. Let $S(y)=\int E(x-y)\,d\sigma(x)$. Fubini's theorem gives $\int P_j\,d\sigma=\int\chi S\,d\mu_j\to\int\chi S\,d\mu=\int P\,d\sigma$, and all these numbers are finite. Since $v_j=h_j+P_j$ at all points of $Y$ and $h_j\to h$ uniformly on $Y$, this proves the first two statements. By (b) there is a number $C$ with $v_j\le C$ and $v\le C$ on the support of $\sigma$ for all $j$. So by Fatou's lemma
\[
\int(C-\limsup v_j)\,d\sigma\le\lim\int(C-v_j)\,d\sigma=\int(C-v)\,d\sigma .
\]
Since $\limsup v_j\le v$, the two functions are equal $\sigma$-almost everywhere.
\end{proof}

Lebesgue measure on a ball satisfies the condition in (c). So $\limsup v_j=v$ almost everywhere. For $n\ge2$ the area of a sphere also satisfies it, by Lemma~\ref{l:newton}(b).

\begin{example}\label{x:sublimits}\tagat{00JL}\nobreak 
The functions $\frac1j\log|x|$ on $\mathbb R^2$ converge to $0$ in $\mathcal D'(\mathbb R^2)$, but at the point $0$ all of them are $-\infty$. In Theorem~\ref{t:sublimits}(c) we cannot replace the upper limit by the limit. For $m\ge1$ let $A_m$ be a finite set of points in the square $(0,1)^2$ such that every point of the square has a distance less than $e^{-m^2}$ from $A_m$. We consider the functions $\frac1m\log|x-a|$ with $a\in A_m$, first those with $m=1$, then those with $m=2$, and so on. This sequence $(v_j)$ converges to $0$ in $L^p$ on the square for every $p<\infty$. But for every point $x$ of the square there are infinitely many $j$ with $v_j(x)\le-m$, for every number $m$. So $\liminf v_j(x)=-\infty$ for all $x\in(0,1)^2$.
\end{example}

\begin{theorem}\label{t:subcompact}\tagat{00JW}\nobreak 
Let $v_1,v_2,\dots$ be subharmonic functions on $X$.
\begin{enumerate}
\item[(a)] Let $X$ be connected, and let the functions $v_j$ be uniformly bounded above on every compact subset of $X$. If $v_j$ does not converge to $-\infty$ uniformly on every compact subset of $X$, then a subsequence converges in $\mathcal D'(X)$.
\item[(b)] Let $f$ be a real continuous function on $X$ with $v_j\le f$ for all $j$, and let $v_j(x)\to f(x)$ for all $x$ in a dense subset of $X$. Then $f$ is subharmonic, and $v_j\to f$ in $\mathcal D'(X)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) There are a compact set $K\subset X$, a number $C$ and infinitely many $j$ with $\sup_Kv_j>-C$. After passing to a subsequence there are points $x_j\in K$ with $v_j(x_j)>-C$ and $x_j\to x_0\in K$. Let $U$ be the set of the points $x\in X$ that have a neighbourhood $B$ such that the numbers $\int_B|v_j|\,dx$ are bounded. We use the following remark. Let the closed ball with the centre $x$ and the radius $3r$ be contained in $X$, and let $y_j\in B(x,r)$ be points for which the numbers $v_j(y_j)$ have a lower bound $-C'$. Then $x\in U$. For the proof let $M$ be an upper bound of all $v_j$ on $B(x,3r)$. Since $B(x,r)\subset B(y_j,2r)\subset B(x,3r)$, we have
\[
\int_{B(x,r)}(M-v_j)\,dy\le\int_{B(y_j,2r)}(M-v_j)\,dy\le|B(0,2r)|\,(M+C') .
\]
By this remark $x_0\in U$. The set $U$ is open. If $x\in X$ is a limit point of $U$, then for small $r$ the ball $B(x,r)$ contains a ball on which the integrals of $|v_j|$ are bounded, and so there are points $y_j$ as in the remark. So $U$ is closed in $X$, and $U=X$. Hence the sequence is bounded in $\mathcal D'(X)$, and Theorem~\ref{t:limits}(c) applies.

(b) We may assume that $X$ is connected. By (a) every subsequence of $(v_j)$ has a subsequence that converges in $\mathcal D'(X)$. Let $v$ be the subharmonic function that gives the limit. Then $v\le f$ almost everywhere, and so $v\le f$ everywhere by Theorem~\ref{t:subharmonic}(a). By Theorem~\ref{t:sublimits}(b) $f(x)\le v(x)$ for all $x$ in a dense set. Since $v$ is upper semicontinuous and $f$ is continuous, this is true for all $x\in X$. So $v=f$.
\end{proof}

\subsection*{Kato's inequality}

\begin{theorem}[Kato]\label{t:kato}\tagat{0K0N}\index{Kato's inequality}\nobreak 
Let $u$ be a complex function in $L^1_{\rm loc}(X)$ with $\Delta u\in L^1_{\rm loc}(X)$. Let $s=\bar u/|u|$ at the points with $u\ne0$ and $s=0$ at the points with $u=0$. Then
\[
\Delta|u|\ge\operatorname{Re}(s\,\Delta u).
\]
If $u$ is real and $\chi$ is the characteristic function of the set where $u>0$, then $\Delta\max(u,0)\ge\chi\,\Delta u$.
\end{theorem}

\begin{proof}
Let $\delta>0$ and $w=(|u|^2+\delta^2)^{1/2}$. First let $u$ be smooth. Then $w\,\partial_iw=\operatorname{Re}(\bar u\,\partial_iu)$, and so $\sum_i(\partial_iw)^2\le\sum_i|\partial_iu|^2$. We differentiate again and get
\[
w\,\Delta w+\sum_i(\partial_iw)^2=\operatorname{Re}(\bar u\,\Delta u)+\sum_i|\partial_iu|^2 .
\]
So $\Delta w\ge\operatorname{Re}(\frac{\bar u}w\,\Delta u)$. In the general case we apply this to the regularizations of $u$. A sequence of them converges to $u$ in $L^1_{\rm loc}(X)$ and almost everywhere, and their Laplacians converge to $\Delta u$ in $L^1_{\rm loc}(X)$. Since $|\bar u/w|\le1$, both sides of the inequality converge in $\mathcal D'(X)$. So it is true for $u$. For $\delta\to0$ we have $w\to|u|$ uniformly and $\bar u/w\to s$ at every point. This proves the first statement.

Let $u$ be real, and let $F_\delta\in C^\infty(\mathbb R)$ be a convex function with $F_\delta(t)=0$ for $t\le0$, $F_\delta'(t)=1$ for $t\ge\delta$ and $0\le F'_\delta\le1$. If $u$ is smooth, then $\Delta F_\delta(u)=F'_\delta(u)\Delta u+F''_\delta(u)\sum(\partial_iu)^2\ge F'_\delta(u)\Delta u$. The rest of the proof is the same.
\end{proof}

\begin{corollary}\label{c:katounique}\tagat{0K0O}\nobreak 
Let $V\in L^1_{\rm loc}(\mathbb R^n)$ and $V\ge0$. If $u\in L^2(\mathbb R^n)$, $Vu\in L^1_{\rm loc}(\mathbb R^n)$ and $-\Delta u+Vu+u=0$, then $u=0$.
\end{corollary}

\begin{proof}
We have $\Delta u=(V+1)u\in L^1_{\rm loc}(\mathbb R^n)$. So Theorem~\ref{t:kato} gives $\Delta|u|\ge(V+1)|u|\ge|u|$. Let $w$ be a regularization of $|u|$. This is a nonnegative smooth function in $L^2(\mathbb R^n)$ with $\Delta w\ge w$. Let $\chi\in C_c^\infty(\mathbb R^n)$ satisfy $0\le\chi\le1$ and $\chi=1$ near $0$, and let $\chi_R(x)=\chi(x/R)$. Then
\[
\int\chi_Rw^2\,dx\le\int\chi_Rw\,\Delta w\,dx=-\int\chi_R\sum_i(\partial_iw)^2\,dx+\frac12\int w^2\,\Delta\chi_R\,dx ,
\]
and the last integral is at most $R^{-2}\sup|\Delta\chi|\int w^2\,dx$. For $R\to\infty$ we get $w=0$.
\end{proof}

If $V\in L^2_{\rm loc}(\mathbb R^n)$, then the corollary says that $-\Delta+V$ is essentially self-adjoint in $L^2(\mathbb R^n)$ with the domain $C_c^\infty(\mathbb R^n)$.

\subsection*{Plurisubharmonic functions}

Let $X\subseteq\mathbb C^n$ be open, and let $\partial/\partial z_j=\frac12(\partial/\partial x_j-i\,\partial/\partial y_j)$ and $\partial/\partial\bar z_j=\frac12(\partial/\partial x_j+i\,\partial/\partial y_j)$ for $z_j=x_j+iy_j$. An upper semicontinuous function $v:X\to[-\infty,\infty)$ is \emph{plurisubharmonic}\index{plurisubharmonic function} if it is not identically $-\infty$ on any component of $X$ and if for all $z\in X$ and $w\in\mathbb C^n$ the function $t\mapsto v(z+tw)$ is subharmonic or identically $-\infty$ on every component of the open set $\{t\in\mathbb C:z+tw\in X\}$.

\begin{theorem}\label{t:psh}\tagat{0K0P}\nobreak 
\begin{enumerate}
\item[(a)] Let $u$ be a real distribution on $X\subseteq\mathbb C^n$. There is a plurisubharmonic function $v$ on $X$ that gives $u$ if and only if
\[
\sum_{j,k}w_j\bar w_k\,\frac{\partial^2u}{\partial z_j\partial\bar z_k}\ge0\qquad(w\in\mathbb C^n).
\]
Then $v$ is the subharmonic function that gives $u$.
\item[(b)] Let $Y\subseteq\mathbb C^m$ be open and connected, $g:Y\to X$ an analytic map and $v$ a plurisubharmonic function on $X$. Then $v\circ g$ is plurisubharmonic or identically $-\infty$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) If $f$ is a smooth function near $z$, then $\sum w_j\bar w_k\,\partial^2f/\partial z_j\partial\bar z_k$ at $z$ is $\frac14$ of the Laplacian of $t\mapsto f(z+tw)$ at $t=0$. Let the condition be satisfied. For the basis vectors $w=e_j$ we get $\Delta u\ge0$. So $u$ is given by a subharmonic function $v$, and the functions $u_\eps$ decrease to $v$. They satisfy the condition too. So the functions $t\mapsto u_\eps(z+tw)$ are subharmonic, and their limit $t\mapsto v(z+tw)$ is subharmonic or identically $-\infty$ on every component.

Conversely, let $v$ be plurisubharmonic. For a closed ball in $X$ with the centre $z$ and the radius $r$ and for $|\omega|=1$ the number $v(z)$ is at most the mean value of $v(z+re^{i\theta}\omega)$ over $\theta\in[0,2\pi]$. We integrate over $\omega$ and see that $v$ is subharmonic. Let $\varphi\in C_c^\infty(X)$ and $\varphi\ge0$. The mean value of $\varphi(z+re^{i\theta}w)-\varphi(z)$ over $\theta$, divided by $r^2$, converges uniformly to $\sum w_j\bar w_k\,\partial^2\varphi/\partial z_j\partial\bar z_k$ for $r\to0$. So this sum, integrated with $v$, is the limit of
\[
\frac1{r^2}\int\varphi(z)\Bigl(\frac1{2\pi}\int_0^{2\pi}v(z-re^{i\theta}w)\,d\theta-v(z)\Bigr)dz\ge0 .
\]

(b) First let $v$ be smooth. By the chain rule
\[
\sum_{a,b}\eta_a\bar\eta_b\,\frac{\partial^2(v\circ g)}{\partial\zeta_a\partial\bar\zeta_b}(\zeta)=\sum_{j,k}w_j\bar w_k\,\frac{\partial^2v}{\partial z_j\partial\bar z_k}(g(\zeta)),\qquad w=\sum_a\eta_a\frac{\partial g}{\partial\zeta_a}(\zeta).
\]
So $v\circ g$ is plurisubharmonic. In the general case let $Y'$ be an open set whose closure is a compact subset of $Y$. For small $\eps$ the functions $v_\eps\circ g$ are defined and plurisubharmonic on $Y'$, and they decrease to $v\circ g$. So $v\circ g$ is upper semicontinuous, and for discs in $Y$ its value at the centre is at most its mean value over the boundary. We integrate as in (a) and get the inequality in the definition of a subharmonic function for all closed balls in $Y$. The proof of Theorem~\ref{t:subharmonic}(b) shows that a function with this property is locally integrable or identically $-\infty$ on a connected set. The same is true on complex lines.
\end{proof}

The function $\log|z|$ on $\mathbb C^n$ is plurisubharmonic. For $z\ne0$ this follows from $|\sum\bar z_jw_j|\le|z||w|$. At $0$ the value is $-\infty$, and we can use Proposition~\ref{p:localsubmean} on every complex line. So if $f_1,\dots,f_N$ are analytic functions on a connected open set, and not all of them are $0$, then $\log(|f_1|^2+\dots+|f_N|^2)$ is plurisubharmonic.

\subsection*{Notes}

Theorems \ref{t:subharmonic}(a), (b), \ref{t:sublimits}(a) for $p=1$, \ref{t:sublimits}(b), \ref{t:subcompact}(a) and \ref{t:psh}(a) are \cite[Theorems 4.1.8, 4.1.9 and 4.1.11]{HorI}, with other proofs in part. The first half of Theorem~\ref{t:subintegrable}(a), Theorem~\ref{t:sublimits}(a) for all $p$, Theorem~\ref{t:sublimits}(c) and Proposition~\ref{p:localsubmean} are contained in \cite[Propositions 16.1.1, 16.1.2 and 16.1.4]{HorII}. There the last one is proved with Poisson's kernel. The formula for $\Delta\log|f|$ in Example~\ref{x:logf} is \cite[Example 4.1.10]{HorI}. The estimate with Jensen's inequality in the proof of Theorem~\ref{t:subintegrable}(b) was used by Reshetnyak for metrics of the form $e^{-\lambda v}|dx|^2$ \cite{Res60}; see \cite[Lemma 4.1]{Fil20}. A statement like this theorem for functions of several complex variables is \cite[Proposition 7.1]{Sko72}. The decomposition in Theorem~\ref{t:subharmonic}(d) is due to F.~Riesz \cite{Rie26,Rie30}, and Theorem~\ref{t:weyl} to Weyl \cite{Wey40}. In Theorem~\ref{t:sublimits}(c) the set where $\limsup v_j<v$ even has the outer capacity $0$ if the $v_j$ are Newtonian potentials of measures with bounded masses; this is a theorem of Brelot and Cartan \cite[Theorem 6]{Car45}. Theorem~\ref{t:kato} and Corollary~\ref{c:katounique} are due to Kato \cite{Kat72}. We know this from \cite[Section 9]{Sim17}, where the history is described.

\section{Functions of bounded variation}\label{s:bv}

Let $X\subseteq\mathbb R^n$ be open. We study the real functions $u\in L^1_{\rm loc}(X)$ whose derivatives $\partial_iu$ are measures. Let $Du=(\partial_1u,\dots,\partial_nu)$, and let $|Du|$ be the total variation of this vector measure for the Euclidean norm. So there is a Borel function $\theta$ with values in the unit sphere such that $Du=\theta\,|Du|$. The most important example is the characteristic function $\chi_E$ of a set $E$ with a good boundary. Then $-D\chi_E$ is the outer unit normal vector times the area measure of the boundary. This is the formula of Gauss and Green. De Giorgi proved that it is true for all sets $E$ for which the derivatives of $\chi_E$ are measures, if one defines the boundary and the normal vector in a suitable way. We prove this theorem and the isoperimetric inequality for these sets.

If $w$ is a real function in $L^1_{\rm loc}(X)$ and $Dw$ is not a measure with finite total variation, then we write $|Dw|(X)=\infty$. The index $\eps$ denotes the regularization $u_\eps=u*\rho_\eps$ with a nonnegative function $\rho_\eps\in C_c^\infty(\mathbb R^n)$ that vanishes for $|x|\ge\eps$ and has the integral $1$.

\begin{theorem}\label{t:bv}\tagat{0K3K}\nobreak 
\begin{enumerate}
\item[(a)] Let $u\in L^1_{\rm loc}(X)$ be real. The number $|Du|(X)$ is the supremum of the integrals $\int u\operatorname{div}\varphi\,dx$ over all $\varphi\in C_c^\infty(X)^n$ with real values and $|\varphi|\le1$.
\item[(b)] If $u_1,u_2,\dots$ and $u$ are real functions in $L^1_{\rm loc}(X)$ and $u_j\to u$ in $\mathcal D'(X)$, then $|Du|(X)\le\liminf|Du_j|(X)$.
\item[(c)] Let $u\in L^1_{\rm loc}(X)$ be real and $|Du|(X)<\infty$. There are functions $u_j\in C^\infty(X)$ with $\|u_j-u\|_{L^1(X)}\to0$ and $\int_X|\nabla u_j|\,dx\to|Du|(X)$.
\item[(d)] Let $u_1,u_2,\dots$ be real functions in $L^1_{\rm loc}(X)$. If the sequences $\int_K|u_j|\,dx$ and $|Du_j|(K)$ are bounded for every compact set $K\subset X$, then a subsequence converges in $L^1_{\rm loc}(X)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) We have $-\int u\operatorname{div}\varphi\,dx=\sum_i(\partial_iu)(\varphi_i)$. If $|Du|(X)<\infty$, then this is $\int\langle\varphi,\theta\rangle\,d|Du|$. The supremum is $|Du|(X)$, because $\theta$ is the limit of a sequence of such functions $\varphi$ in $L^1$ for the measure $|Du|$. If the supremum is a finite number $V$, then $\sum_i(\partial_iu)(\varphi_i)$ is bounded by $V\sup|\varphi|$. So by Theorem~\ref{t:finiteorder} the $\partial_iu$ are measures, and $|Du|(X)$ is finite. (b) follows from (a).

(c) Let $\psi_1,\psi_2,\dots$ be a partition of unity on $X$ as in Theorem~\ref{t:partition}, and let $\delta>0$. We choose $\eps_i>0$ such that the supports of the functions $(\psi_iu)_{\eps_i}$ form a locally finite family in $X$ and
\[
\|(\psi_iu)_{\eps_i}-\psi_iu\|_{L^1}+\|(u\nabla\psi_i)_{\eps_i}-u\nabla\psi_i\|_{L^1}\le2^{-i}\delta .
\]
The function $v=\sum_i(\psi_iu)_{\eps_i}$ is smooth, and $\|v-u\|_{L^1(X)}\le\delta$. Since $\sum\nabla\psi_i=0$, we have
\[
\nabla v=\sum_i(\psi_iDu)_{\eps_i}+\sum_i\bigl((u\nabla\psi_i)_{\eps_i}-u\nabla\psi_i\bigr),
\]
and so $\int_X|\nabla v|\,dx\le\sum\int\psi_i\,d|Du|+\delta=|Du|(X)+\delta$. For $\delta\to0$ we use (b).

(d) Let $K\subset X$ be compact, and let $K'\subset X$ be the set of the points whose distance from $K$ is at most $r$. For $\eps<r$ we have $\int_K|u-u_\eps|\,dx\le\eps\,|Du|(K')$. If $u$ is smooth, then this follows from $u(x)-u(x-y)=\int_0^1\langle\nabla u(x-ty),y\rangle\,dt$, and in general from an approximation of $u$ by regularizations. For fixed $\eps$ the functions $(u_j)_\eps$ are uniformly bounded and equicontinuous on $K$. So for every $\delta>0$ finitely many balls of radius $\delta$ in $L^1(K)$ cover the set of all $u_j$. Hence a subsequence converges in $L^1(K)$, and we use a diagonal sequence for an exhaustion of $X$.
\end{proof}

\begin{theorem}[Fleming, Rishel]\label{t:coarea}\tagat{0K3L}\index{coarea formula of Fleming and Rishel}\nobreak 
Let $u\in L^1_{\rm loc}(X)$ be real, and let $E_t$ be the set of all $x\in X$ with $u(x)>t$. Then
\[
|Du|(X)=\int_{-\infty}^\infty|D\chi_{E_t}|(X)\,dt .
\]
If this number is finite, then for all Borel sets $A\subseteq X$ we have
\[
Du(A)=\int_{-\infty}^\infty D\chi_{E_t}(A)\,dt,\qquad|Du|(A)=\int_{-\infty}^\infty|D\chi_{E_t}|(A)\,dt .
\]
\end{theorem}

\begin{proof}
At every point $u$ is $\int_0^\infty\chi_{E_t}\,dt-\int_{-\infty}^0(1-\chi_{E_t})\,dt$. For $\varphi\in C_c^\infty(X)^n$ we have $\int\operatorname{div}\varphi\,dx=0$. So Fubini's theorem gives
\begin{equation}\label{e:layers}
\int_Xu\operatorname{div}\varphi\,dx=\int_{-\infty}^\infty\int_{E_t}\operatorname{div}\varphi\,dx\,dt .
\end{equation}
In Theorem~\ref{t:bv}(a) it is enough to consider the functions $\varphi$ of a suitable countable set. So $|D\chi_{E_t}|(X)$ is a measurable function of $t$. By \eqref{e:layers} $|Du|(X)$ is at most the integral of this function.

For the other inequality let $|Du|(X)<\infty$, and first let $u$ be smooth. The function $m(t)=\int_{X\setminus E_t}|\nabla u|\,dx$ is increasing and bounded by $|Du|(X)$. For $h>0$ let $\eta(s)=0$ for $s\le t$, $\eta(s)=(s-t)/h$ for $t\le s\le t+h$ and $\eta(s)=1$ for $s\ge t+h$. If $|\varphi|\le1$, then
\[
\int\eta(u)\operatorname{div}\varphi\,dx=-\frac1h\int_{t<u<t+h}\langle\nabla u,\varphi\rangle\,dx\le\frac{m(t+h)-m(t)}h .
\]
For $h\to0$ we get $\int_{E_t}\operatorname{div}\varphi\,dx\le m'(t)$, if $m$ is differentiable at $t$. So $\int|D\chi_{E_t}|(X)\,dt\le\int m'(t)\,dt\le|Du|(X)$. In general let $u_j$ be the functions in Theorem~\ref{t:bv}(c), and let $E_{j,t}$ be the set where $u_j>t$. Since
\[
\int_{-\infty}^\infty\int_X|\chi_{E_{j,t}}-\chi_{E_t}|\,dx\,dt=\int_X|u_j-u|\,dx\to0,
\]
there is a subsequence with $\chi_{E_{j,t}}\to\chi_{E_t}$ in $L^1(X)$ for almost all $t$. By Theorem~\ref{t:bv}(b) and Fatou's lemma $\int|D\chi_{E_t}|(X)\,dt$ is at most $\lim\int|\nabla u_j|\,dx=|Du|(X)$.

We can use this result for every open subset of $X$. For almost all $t$ the measure $|D\chi_{E_t}|$ is finite, and $|D\chi_{E_t}|(A)$ is a measurable function of $t$ if $A$ is open. If this is true for two sets $A\subseteq A'$, then also for $A'\setminus A$, and if it is true for countably many disjoint sets, then also for their union. So it is true for all Borel sets $A$, and the right-hand side of the last formula is a finite measure. Two finite measures are equal if they agree on all open sets. This proves the last formula. In the same way the right-hand side of the formula for $Du(A)$ is a vector measure, and by \eqref{e:layers} it is $Du$.
\end{proof}

\subsection*{The isoperimetric inequality}

Let $B$ be the open unit ball in $\mathbb R^n$ and $\omega_n$ its volume.

\begin{theorem}\label{t:isoperimetric}\tagat{0K3M}\index{isoperimetric inequality}\nobreak 
Let $n\ge2$, and let $u\in L^1(\mathbb R^n)$ be real. Then
\[
n\,\omega_n^{1/n}\,\|u\|_{L^{n/(n-1)}(\mathbb R^n)}\le|Du|(\mathbb R^n).
\]
In particular $n\,\omega_n^{1/n}|E|^{(n-1)/n}\le|D\chi_E|(\mathbb R^n)$ for every measurable set $E$ with finite volume $|E|$. If $E$ is a ball, then both sides are equal.
\end{theorem}

\begin{proof}
We may assume that $|Du|(\mathbb R^n)<\infty$. By Theorem~\ref{t:bv}(c) it is enough to consider smooth functions $u\in L^1(\mathbb R^n)$ with $\int|\nabla u|\,dx<\infty$. We multiply $u$ by $\chi(x/R)$ with a cutoff function $\chi$ and let $R\to\infty$. So we may assume that the support of $u$ is compact. By Theorem~\ref{t:weakrules}(d) the regularizations of $|u|$ satisfy $\int|\nabla(|u|_\eps)|\,dx\le\int|\nabla u|\,dx$. So we may also assume that $u\ge0$.

Let $Q=(-R,R)^n$ be a cube that contains the support of $u$, let $\delta>0$, $v=u+\delta$, $N=\frac n{n-1}$, $J=\int_Qv^N\,dx$ and $f=v^N/J$. We construct a $C^1$ map $T=(T_1,\dots,T_n)$ from $Q$ to $B$ such that $T_k$ depends only on $x_1,\dots,x_k$ and
\begin{equation}\label{e:knothe}
\partial_kT_k>0,\qquad\partial_1T_1\cdots\partial_nT_n=\omega_nf .
\end{equation}
Let $f_k(x_1,\dots,x_k)$ be the integral of $f$ over the other variables in $Q$, and let $g_k(y_1,\dots,y_k)$ be the integral of $\omega_n^{-1}\chi_B$ over the other variables. In particular $f_0=g_0=1$. If $T_1,\dots,T_{k-1}$ are known, then we define $T_k$ by
\[
\frac1{f_{k-1}}\int_{-R}^{x_k}f_k(x_1,\dots,x_{k-1},s)\,ds=\frac1{g_{k-1}}\int_{-\infty}^{T_k}g_k(T_1,\dots,T_{k-1},s)\,ds ,
\]
where $f_{k-1}$ is taken at $(x_1,\dots,x_{k-1})$ and $g_{k-1}$ at $(T_1,\dots,T_{k-1})$. Both sides increase strictly from $0$ to $1$. The right-hand side is a constant times $\int_{-1}^{T_k/\ell}(1-s^2)^{(n-k)/2}ds$ with $\ell=(1-T_1^2-\dots-T_{k-1}^2)^{1/2}$. So all functions are $C^1$ for $|T_k|<\ell$. By the theorem on implicit functions $T_k$ is a $C^1$ function, $(T_1,\dots,T_k)$ belongs to the projection of $B$, and $\partial_kT_k=f_kg_{k-1}/(f_{k-1}g_k)$. The product of these derivatives is $f_n/g_n=\omega_nf$.

By the inequality between the arithmetic and the geometric mean $\operatorname{div}T\ge n(\omega_nf)^{1/n}$. Since $1+\frac Nn=N$, this gives
\[
\int_Qv\operatorname{div}T\,dx\ge n\,\omega_n^{1/n}J^{-1/n}\int_Qv^{1+N/n}\,dx=n\,\omega_n^{1/n}J^{(n-1)/n}.
\]
On the other hand $|T|\le1$. If we integrate by parts on a smaller cube $(-R',R')^n$, on whose boundary $v=\delta$, and let $R'\to R$, then we get
\[
\int_Qv\operatorname{div}T\,dx\le\int|\nabla u|\,dx+2n(2R)^{n-1}\delta .
\]
For $\delta\to0$ the number $J^{(n-1)/n}$ converges to $\|u\|_{L^N}$. The volume of the unit ball is $\omega_n$, and by Proposition~\ref{p:lipschitzboundary}(a) $|D\chi_B|(\mathbb R^n)$ is the area $n\omega_n$ of its boundary. So both sides are equal for a ball.
\end{proof}

For $n=1$ we have $2\operatorname{ess\,sup}|u|\le|u'|(\mathbb R)$ if $u\in L^1(\mathbb R)$.

\subsection*{Lipschitz boundaries}

\begin{proposition}\label{p:lipschitzboundary}\tagat{01QW}\nobreak 
Let $Y\subset X$ be open, and suppose that every point of $\partial Y\cap X$ has an open neighbourhood in which, for suitable orthonormal coordinates, $Y$ is the set $x_n<h(x')$ with a Lipschitz function $h$ of $x'=(x_1,\dots,x_{n-1})\in\mathbb R^{n-1}$. Let $dS=(1+|\nabla h|^2)^{1/2}dx'$ be the area measure on $\partial Y$ and $\nu=(1+|\nabla h|^2)^{-1/2}(-\nabla h,1)$ the outer unit normal vector.
\begin{enumerate}
\item[(a)] $D\chi_Y=-\nu\,dS$ on $X$.
\item[(b)] Let $u$ be a $C^1$ function on $X\setminus\partial Y$ that has a continuous extension $u_-$ from $Y$ to $\overline Y\cap X$ and a continuous extension $u_+$ from $X\setminus\overline Y$ to $X\setminus Y$. If the function $\nabla u$ on $X\setminus\partial Y$ is integrable on compact subsets of $X$, then
\[
Du=\nabla u\,dx+(u_+-u_-)\,\nu\,dS .
\]
\item[(c)] Let $f$ be a continuous vector field on $\overline Y\cap X$ such that the distribution $\operatorname{div}f$ on $Y$ is a function $g$ that is integrable on $K\cap Y$ for every compact set $K\subset X$. Then
\[
\int_Y\bigl(\varphi g+\langle f,\nabla\varphi\rangle\bigr)dx=\int_{\partial Y}\varphi\,\langle f,\nu\rangle\,dS\qquad(\varphi\in C_c^1(X)).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By a partition of unity it is enough to consider a test function $\varphi$ with support in one of the neighbourhoods. The function $h$ is differentiable almost everywhere by Theorem~\ref{t:rademacher}. We have $\int_Y\partial_n\varphi\,dx=\int\varphi(x',h(x'))\,dx'$. For $i<n$ we substitute $x_n=h(x')+s$. At the points where $h$ is differentiable we have
\[
(\partial_i\varphi)(x',h+s)=\partial_i\bigl(\varphi(x',h+s)\bigr)-(\partial_n\varphi)(x',h+s)\,\partial_ih .
\]
The function $\varphi(x',h(x')+s)$ of $x'$ satisfies a Lipschitz condition and has compact support. So the integral of the first term over $x'$ is $0$, and $\int_Y\partial_i\varphi\,dx=-\int\varphi(x',h)\,\partial_ih\,dx'$.

(b) Let $Y_\eps$ be the set $x_n<h(x')-\eps$ in such a neighbourhood. Near its closure we can use (a) and the product rule and get $D(\chi_{Y_\eps}u)=\chi_{Y_\eps}\nabla u\,dx-u\,\nu\,dS_\eps$. For $\eps\to0$ this gives $D(\chi_Yu)=\chi_Y\nabla u\,dx-u_-\nu\,dS$. We add the corresponding formula for the other side of the boundary, where the outer normal vector is $-\nu$.

(c) By a partition of unity we may assume that the support of $\varphi$ is contained in one of the neighbourhoods. On $Y$ we have $\operatorname{div}(\varphi f)=\varphi g+\langle f,\nabla\varphi\rangle$. So we can replace $f$ by $\varphi f$. Then $f$ vanishes outside a compact subset of the neighbourhood, and we have to prove that $\int_Yg\,dx=\int_{\partial Y}\langle f,\nu\rangle\,dS$. Let $L$ be the Lipschitz constant of $h$. For $t>0$ let $f^t(x)=f(x',x_n-t)$ for $x_n\le h(x')+t$. This set contains all balls of radius $t/(1+L)$ whose centres belong to $\overline Y$. So for $\eps<t/(1+L)$ the regularization of $f^t$ is a smooth vector field near $\overline Y$, and its divergence is the regularization of the function $g(x',x_n-t)$. By (a) the formula is true for this vector field. For $t\to0$ the vector fields converge to $f$ uniformly on $\overline Y$, and their divergences converge to $g$ in $L^1(Y)$.
\end{proof}

Let $f$ be a vector field on $X\setminus\partial Y$ whose components satisfy the conditions in (b). Then
\[
\operatorname{div}f=\sum_i\partial_if_i\,dx+\langle f_+-f_-,\nu\rangle\,dS .
\]
So $\operatorname{div}f=0$ on $X$ if and only if this is true on $X\setminus\partial Y$ and $\langle f_+-f_-,\nu\rangle=0$ almost everywhere on $\partial Y$. An example is a function $u(t,x)$ with a jump on a curve $x=h(t)$ that satisfies an equation $\partial_tu+\partial_xF(u)=0$. For $f=(u,F(u))$ we get the \emph{condition of Rankine and Hugoniot}\index{Rankine--Hugoniot condition}
\[
h'(t)\,(u_+-u_-)=F(u_+)-F(u_-).
\]

For $n=2$ let $z=x_1+ix_2$, and regard $\nu$ as a complex number. Then $dz=i\nu\,dS$ is the line element of $\partial Y$ in the direction that has $Y$ on the left. If we use (c) for the vector field $\frac12(u,iu)$, then we get
\[
\int_Y\frac{\partial u}{\partial\bar z}\,dx=\frac1{2i}\int_{\partial Y}u\,dz
\]
for every continuous function $u$ on $\overline Y\cap X$ that vanishes outside a compact subset of $X$, if $\partial u/\partial\bar z$ is an integrable function on $Y$. In particular $\int_{\partial Y}u\,dz=0$ if $\overline Y\subset X$ is compact and $u$ is analytic in $Y$ and continuous on $\overline Y$.

\subsection*{The set under a graph}

\begin{theorem}[Miranda]\label{t:subgraph}\tagat{0K3N}\nobreak 
Let $n\ge2$, let $U\subseteq\mathbb R^{n-1}$ be open, and let $h\in L^1_{\rm loc}(U)$ be real. Let $E$ be the set of all points $(x',x_n)\in U\times\mathbb R$ with $x_n<h(x')$.
\begin{enumerate}
\item[(a)] We have $(\partial_n\chi_E)(\varphi)=-\int_U\varphi(x',h(x'))\,dx'$ for $\varphi\in C_c^\infty(U\times\mathbb R)$. The total variation of the vector $(\partial_1\chi_E,\dots,\partial_{n-1}\chi_E)$ on $U\times\mathbb R$ is $|Dh|(U)$.
\item[(b)] $|D\chi_E|(U\times\mathbb R)$ is the total variation of the vector $(Dh,dx')$ on $U$. This is $\int_U(1+|\nabla h|^2)^{1/2}dx'$ if $h\in W^{1,1}_{\rm loc}(U)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) The first formula is Fubini's theorem. Let $E_t\subseteq U$ be the set where $h>t$. For $\psi\in C_c^\infty(U\times\mathbb R)^{n-1}$ with $|\psi|\le1$ we have
\[
\int_E\sum_{i<n}\partial_i\psi_i\,dx=\int_{-\infty}^\infty\int_{E_t}\operatorname{div}\psi(\,\cdot\,,t)\,dx'\,dt\le\int_{-\infty}^\infty|D\chi_{E_t}|(U)\,dt=|Dh|(U)
\]
by Theorem~\ref{t:coarea}. For the other inequality let $\eta_R\in C_c^\infty(\mathbb R)$ with $0\le\eta_R\le1$ and $\eta_R=1$ on $[-R,R]$. If $\psi\in C_c^\infty(U)^{n-1}$, then $\int\operatorname{div}\psi\,dx'=0$, and so
\begin{equation}\label{e:graphtest}
\begin{aligned}
\int_E\eta_R(x_n)\operatorname{div}\psi(x')\,dx&=\int_U\operatorname{div}\psi(x')\int_0^{h(x')}\eta_R(t)\,dt\,dx'\\
&\to\int_Uh\operatorname{div}\psi\,dx'\qquad(R\to\infty).
\end{aligned}
\end{equation}

(b) Let $A$ be the total variation of $(Dh,dx')$ on $U$. It is the supremum of the numbers $\int_U(h\operatorname{div}\psi+\psi_n)\,dx'$ over all $\psi=(\psi_1,\dots,\psi_n)$ in $C_c^\infty(U)^n$ with $|\psi|\le1$. Here $\operatorname{div}\psi$ is the sum of the $\partial_i\psi_i$ for $i<n$. By (a) and \eqref{e:graphtest} this number is the limit of $\int_E\operatorname{div}(\eta_R\psi)\,dx$. So $A\le|D\chi_E|(U\times\mathbb R)$. For the other inequality let $A<\infty$. If $h$ is smooth, then it follows from Proposition~\ref{p:lipschitzboundary}(a). In general we use the construction in the proof of Theorem~\ref{t:bv}(c) for $h$, and choose the numbers $\eps_i$ such that also $\|(\psi_i)_{\eps_i}-\psi_i\|_{L^1}\le2^{-i}\delta$ for the partition of unity. We get smooth functions $h_j$ with $\|h_j-h\|_{L^1(U)}\to0$ and $\int_U(1+|\nabla h_j|^2)^{1/2}dx'\to A$. Let $E_j$ be the set $x_n<h_j(x')$. Since $\int|\chi_{E_j}-\chi_E|\,dx=\int_U|h_j-h|\,dx'$, Theorem~\ref{t:bv}(b) gives $|D\chi_E|(U\times\mathbb R)\le A$.
\end{proof}

We can use the theorem for every open subset of $U$. So the derivatives of $h$ are measures if and only if the derivatives of $\chi_E$ are measures that are finite on $K\times\mathbb R$ for all compact sets $K\subset U$. If $h$ is Cantor's function on $U=(0,1)$, then the measure $Dh$ is singular and has the total mass $1$. So $|D\chi_E|(U\times\mathbb R)=2$. This is the length of the graph.

\begin{example}\label{x:oscillatinggraph}\tagat{01TE}\nobreak 
Let $a,b>0$, and let $E\subset\mathbb R^2$ be the set of all $(x,y)$ with $x>0$ and $y<x^a\sin(x^{-b})$. For $x<1$ and $|y|<1$ this is the set $y<h(x)$, where $h(x)=x^a\sin(x^{-b})$ for $x>0$ and $h(x)=-1$ for $x\le0$. The derivative of $x^a\sin(x^{-b})$ is integrable near $0$ if and only if $a>b$. So the derivatives of $\chi_E$ are measures if and only if $a>b$. For $a\le b$ the order of $\partial_x\chi_E$ is $1$.
\end{example}

\subsection*{De Giorgi's theorem}

Let $E\subset\mathbb R^n$ be a measurable set such that the derivatives of $\chi_E$ are measures. One says that $E$ has \emph{locally finite perimeter}\index{perimeter, sets of locally finite}. Let $\sigma=|D\chi_E|$ and $D\chi_E=-\nu\sigma$. For $x\in\mathbb R^n$ and $r>0$ let $B(x,r)$ be the open ball. The \emph{reduced boundary}\index{reduced boundary} $\partial^*E$ is the set of all points $x$ with $\sigma(B(x,r))>0$ for all $r>0$ for which the limit
\begin{equation}\label{e:reducednormal}
\nu(x)=\lim_{r\to0}\frac1{\sigma(B(x,r))}\int_{B(x,r)}\nu\,d\sigma
\end{equation}
exists and has the length $1$. We use two facts on the differentiation of measures \cite[Chapter 1, 3.17 and 3.24]{SimGMT}. The mean values over balls of a function in $L^1_{\rm loc}(\sigma)$ converge to this function at $\sigma$-almost all points. So $\sigma(\mathbb R^n\setminus\partial^*E)=0$, and we may assume that $\nu$ is the function \eqref{e:reducednormal} on $\partial^*E$. If $\tau$ is another positive measure, then the limit of $\sigma(B(x,r))/\tau(B(x,r))$ for $r\to0$ is the density of $\sigma$ with respect to $\tau$ for $\tau$-almost all $x$, and the singular part of $\sigma$ lives on the set where this limit is $\infty$.

Let $\mathcal H^{n-1}$ be the Hausdorff measure of dimension $n-1$, normalized such that it is the area on hyperplanes. Then it is the area measure on every $C^1$ hypersurface.

\begin{lemma}\label{l:hausdorffzero}\tagat{0K3O}\nobreak 
Let $\sigma$ be a positive measure on $\mathbb R^n$ and $A$ a set with $\sigma(A)=0$ such that $\limsup_{r\to0}r^{1-n}\sigma(B(x,r))>0$ for all $x\in A$. Then $\mathcal H^{n-1}(A)=0$.
\end{lemma}

\begin{proof}
We may assume that the upper limit is greater than a fixed number $t>0$ for all $x\in A$, and that $A$ is bounded. Let $U$ be a bounded open set with $A\subseteq U$, and let $\delta>0$. We consider the balls $B(x,r)\subseteq U$ with $x\in A$, $r<\delta$ and $\sigma(B(x,r))>tr^{n-1}$. By Vitali's covering lemma there are countably many disjoint balls $B(x_j,r_j)$ among them such that the balls $B(x_j,5r_j)$ cover $A$. We have $\sum(5r_j)^{n-1}\le5^{n-1}t^{-1}\sigma(U)$. The infimum of the numbers $\sigma(U)$ is $\sigma(A)=0$.
\end{proof}

\begin{theorem}[De Giorgi, Federer]\label{t:degiorgi}\tagat{0K3P}\index{De Giorgi and Federer, theorem of}\nobreak 
Let $E$ have locally finite perimeter, with the measure $\sigma$, the normal vector $\nu$ and the reduced boundary $\partial^*E$.
\begin{enumerate}
\item[(a)] Let $x\in\partial^*E$. For $r\to0$ the sets $r^{-1}(E-x)$ converge in $L^1_{\rm loc}(\mathbb R^n)$ to the half-space of all $y$ with $\langle y,\nu(x)\rangle<0$, and $r^{1-n}\sigma(B(x,r))\to\omega_{n-1}$.
\item[(b)] There are compact sets $K_1,K_2,\dots\subseteq\partial^*E$ with $\mathcal H^{n-1}(\partial^*E\setminus\bigcup K_i)=0$ such that every $K_i$ is contained in a $C^1$ hypersurface whose normal vector at the points $x\in K_i$ is $\nu(x)$.
\item[(c)] $\sigma$ is the restriction of $\mathcal H^{n-1}$ to $\partial^*E$. So
\[
\int_E\operatorname{div}\varphi\,dx=\int_{\partial^*E}\langle\varphi,\nu\rangle\,d\mathcal H^{n-1}\qquad(\varphi\in C_c^1(\mathbb R^n)^n).
\]
\item[(d)] Let $\partial_*E$ be the set of all points $x$ such that neither $r^{-n}|E\cap B(x,r)|$ nor $r^{-n}|B(x,r)\setminus E|$ converges to $0$ for $r\to0$. Then $\partial^*E\subseteq\partial_*E$ and $\mathcal H^{n-1}(\partial_*E\setminus\partial^*E)=0$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) We may assume that $x=0$ and $\nu(0)=e_n$. Let $n\ge2$; for $n=1$ the set $E$ is locally a finite union of intervals. Let $g(r)=|E\cap B(0,r)|$. For $h>0$ let $\eta(y)=1$ for $|y|\le r$, $\eta(y)=0$ for $|y|\ge r+h$ and $\eta(y)=1-(|y|-r)/h$ between. Then
\[
\int\eta\,\langle\nu,e_n\rangle\,d\sigma=\int_E\partial_n\eta\,dy\le\frac{g(r+h)-g(r)}h ,
\]
and $D(\eta\chi_E)=\eta D\chi_E+\chi_E\nabla\eta\,dy$. Let $h\to0$, and let $\overline B_r$ be the closed ball. For almost all $r$ we get
\[
\int_{\overline B_r}\langle\nu,e_n\rangle\,d\sigma\le g'(r),\qquad|D\chi_{E\cap\overline B_r}|(\mathbb R^n)\le\sigma(\overline B_r)+g'(r).
\]
For small $r$ the first integral is at least $\frac12\sigma(\overline B_r)$ by \eqref{e:reducednormal}. So $\sigma(\overline B_r)\le2g'(r)$, and Theorem~\ref{t:isoperimetric} gives $n\,\omega_n^{1/n}g^{(n-1)/n}\le3g'$. We have $g(r)>0$ for $r>0$, since otherwise $\sigma(B(0,r))=0$. Hence $(g^{1/n})'\ge\frac13\omega_n^{1/n}$ for almost all small $r$, and
\begin{equation}\label{e:densitybounds}
\begin{aligned}
|E\cap B(0,r)|&\ge3^{-n}\omega_nr^n,\qquad|B(0,r)\setminus E|\ge3^{-n}\omega_nr^n,\\
\sigma(B(0,r))&\le2^{n+1}\omega_nr^{n-1}
\end{aligned}
\end{equation}
for small $r$. The second inequality follows in the same way for the complement of $E$. For the third one we integrate $\sigma(\overline B_s)\le2g'(s)$ over $r\le s\le2r$.

Let $E_r=r^{-1}E$ and $D\chi_{E_r}=-\nu_r\sigma_r$. So $\nu_r(y)=\nu(ry)$, and $\sigma_r(A)=r^{1-n}\sigma(rA)$. The measures $\sigma_r$ are bounded on every ball for $r\to0$. By Theorem~\ref{t:bv}(d) every sequence of numbers $r\to0$ has a subsequence such that $\chi_{E_r}$ converges in $L^1_{\rm loc}(\mathbb R^n)$ to a function $\chi_F$ and $\sigma_r$ converges to a positive measure $\lambda$ in the sense of Theorem~\ref{t:positivemeasure}(c). For every ball $B'$ with the centre $0$ the number $\int_{B'}|\nu_r-e_n|^2\,d\sigma_r=2\int_{B'}(1-\langle\nu_r,e_n\rangle)\,d\sigma_r$ converges to $0$ by \eqref{e:reducednormal}. So $D\chi_F=-\lim\nu_r\sigma_r=-e_n\lambda$. Hence $\partial_i\chi_F=0$ for $i<n$, and $\partial_n\chi_F=-\lambda\le0$. By Theorems \ref{t:independent}(a) and \ref{t:increasing}(a) $\chi_F$ is a decreasing function of $y_n$ alone. So $F$ is the set $y_n<c$ with $-\infty\le c\le\infty$, up to a set of measure $0$. By \eqref{e:densitybounds} the sets $F$ and $\mathbb R^n\setminus F$ both have a positive measure in every ball with the centre $0$. So $c=0$. Then $\lambda$ is the area on the plane $y_n=0$, and $r^{1-n}\sigma(B(0,r))=\sigma_r(B(0,1))\to\omega_{n-1}$ by Theorem~\ref{t:positivemeasure}(c). Since the limits do not depend on the subsequence, (a) is proved.

(b) For $x\in\partial^*E$ let $H_x$ be the half-space of all $z$ with $\langle z-x,\nu(x)\rangle<0$, and let $q(x,r)$ be $r^{-n}$ times the volume of the set of the points of $B(x,r)$ that belong to exactly one of the sets $E$ and $H_x$. By (a) $q(x,r)\to0$ for $r\to0$. By the theorems of Egorov and Lusin there are compact sets $K_1,K_2,\dots\subseteq\partial^*E$ with $\sigma(\partial^*E\setminus\bigcup K_i)=0$ such that on every $K_i$ this convergence is uniform and $\nu$ is continuous. Let $K$ be one of these sets. We show that
\begin{equation}\label{e:flatness}
\sup\Bigl\{\frac{|\langle y-x,\nu(x)\rangle|}{|y-x|}:x,y\in K,\ 0<|y-x|\le s\Bigr\}\to0\qquad(s\to0).
\end{equation}
Let $x,y\in K$, $s=|y-x|$ and $\langle y-x,\nu(x)\rangle\ge\gamma s$ with $0<\gamma\le1$. Then the ball $B(y,\gamma s)$ is contained in $B(x,2s)$ and does not meet $H_x$. So the volume of $E\cap B(y,\gamma s)$ is at most $(2s)^nq(x,2s)$. But it is at least $(\gamma s)^n(\frac12\omega_n-q(y,\gamma s))$. For fixed $\gamma$ this is impossible if $s$ is small. If $\langle y-x,\nu(x)\rangle\le-\gamma s$, then $B(y,\gamma s)\subset H_x$, and we use the complement of $E$. This proves \eqref{e:flatness}.

By \eqref{e:flatness} the functions $f_0=0$ and $f_{e_i}=\nu_i$ form a Whitney jet of order $1$ on $K$. So by Theorem~\ref{t:whitney} there is a real function $g\in C^1(\mathbb R^n)$ with $g=0$ and $\nabla g=\nu$ on $K$. In a small neighbourhood of $K$ we have $\nabla g\ne0$. So the set $S$ of the zeros of $g$ in this neighbourhood is a $C^1$ hypersurface with finite area that contains $K$.

(c) Let $K\subset S$ be as in (b), and let $\tau$ be the area measure on $S$. For $x\in K$ we have $r^{1-n}\tau(B(x,r))\to\omega_{n-1}$. So by (a) the quotient $\sigma(B(x,r))/\tau(B(x,r))$ converges to $1$. By the facts on differentiation $\sigma$ and $\tau$ are equal on the Borel subsets of $K$. Hence $\sigma=\mathcal H^{n-1}$ on the Borel subsets of $\bigcup K_i$. The rest $N$ of $\partial^*E$ satisfies $\sigma(N)=0$. By (a) and Lemma~\ref{l:hausdorffzero} $\mathcal H^{n-1}(N)=0$. This completes the proofs of (b) and (c).

(d) The inclusion follows from (a). Let $x\in\partial_*E$ and $d(r)=|E\cap B(x,r)|/|B(x,r)|$. This is a continuous function of $r>0$. There is a number $\gamma$ with $0<\gamma<\frac12$ such that the upper limit of $d(r)$ for $r\to0$ is greater than $\gamma$ and the lower limit is less than $1-\gamma$. So there are arbitrarily small $r$ with $\gamma\le d(r)\le1-\gamma$. By Lemma~\ref{l:measurepoincare} there is a number $C$ that depends only on $n$, and for every $r$ there is a number $c$, such that
\[
\int_{B(x,r)}|\chi_E-c|\,dy\le C\,r\,\sigma(B(x,2r)).
\]
The left-hand side is at least the smaller one of the numbers $|E\cap B(x,r)|$ and $|B(x,r)\setminus E|$, because $|1-c|+|c|\ge1$. So the upper limit of $r^{1-n}\sigma(B(x,r))$ is positive. Since $\sigma(\partial_*E\setminus\partial^*E)=0$, we can apply Lemma~\ref{l:hausdorffzero}.
\end{proof}

The set $\partial_*E\setminus\partial^*E$ need not be empty. Let $h(x)=x^2\sin(1/x)$ for $x\ne0$ and $h(0)=0$, and let $E\subset\mathbb R^2$ be the set of all $(x,y)$ with $y<h(x)$. For $r\to0$ the sets $r^{-1}E$ converge to the half-plane $y<0$. But $h'(x)=-\cos(1/x)+O(x)$. So the integral of $\nu$ over $B(0,r)$ with respect to $\sigma$ is $2r\,e_2+o(r)$, and $\sigma(B(0,r))=2cr+o(r)$, where $c>1$ is the mean value of $(1+\cos^2\theta)^{1/2}$. Hence the limit \eqref{e:reducednormal} at $0$ is $c^{-1}e_2$, and $0$ does not belong to $\partial^*E$.

\begin{proposition}\label{p:finiteboundary}\tagat{0K3Q}\nobreak 
Let $E\subset\mathbb R^n$ be a measurable set such that $\mathcal H^{n-1}(\partial E\cap K)<\infty$ for every compact set $K$. Then $E$ has locally finite perimeter. If $E$ is open and $N\subseteq\partial E$ is a closed set with $\mathcal H^{n-1}(N)=0$ such that $E$ satisfies the conditions of Proposition~\ref{p:lipschitzboundary} on $X=\mathbb R^n\setminus N$, then
\[
\int_E\operatorname{div}\varphi\,dx=\int_{\partial E\setminus N}\langle\varphi,\nu\rangle\,dS\qquad(\varphi\in C_c^1(\mathbb R^n)^n).
\]
\end{proposition}

\begin{proof}
Let $W$ be a bounded open set, let $M=\mathcal H^{n-1}(\partial E\cap\overline W)$ and $\delta>0$. By the definition of the Hausdorff measure there are finitely many balls $B(x_j,r_j)$ that cover $\partial E\cap\overline W$ such that $r_j<\delta$ and $\sum r_j^{n-1}\le C(M+1)$, where $C$ depends only on $n$. Let $g_j(x)=0$ for $|x-x_j|\le r_j$, $g_j(x)=1$ for $|x-x_j|\ge2r_j$ and $g_j(x)=|x-x_j|/r_j-1$ between. The function $g=\min g_j$ satisfies
\[
\int|\nabla g|\,dx\le\sum_j\int|\nabla g_j|\,dx\le2^n\omega_n\sum_jr_j^{n-1}.
\]
Outside $\partial E$ the function $\chi_E$ is locally constant. So $g\chi_E$ satisfies a Lipschitz condition near every point of $W$, and its gradient is $\chi_E\nabla g$. Hence $|D(g\chi_E)|(W)\le2^n\omega_nC(M+1)$. For $\delta\to0$ the volume of the set where $g\ne1$ converges to $0$. So $|D\chi_E|(W)\le2^n\omega_nC(M+1)$ by Theorem~\ref{t:bv}(b).

By Theorem~\ref{t:degiorgi}(c) $|D\chi_E|(N)=0$. On $\mathbb R^n\setminus N$ we have $D\chi_E=-\nu\,dS$ by Proposition~\ref{p:lipschitzboundary}(a).
\end{proof}

So the formula of Gauss and Green holds for polyhedra, for cones and for other domains with edges and corners. The angles there can be $0$ or $2\pi$.

\begin{example}\label{x:denseboundary}\tagat{0K3R}\nobreak 
For measurable sets $E$ and $F$ in $\mathbb R^n$ we have
\[
|D\chi_{E\cup F}|(\mathbb R^n)+|D\chi_{E\cap F}|(\mathbb R^n)\le|D\chi_E|(\mathbb R^n)+|D\chi_F|(\mathbb R^n).
\]
For $\int|\nabla\max(u,v)|\,dx+\int|\nabla\min(u,v)|\,dx=\int|\nabla u|\,dx+\int|\nabla v|\,dx$ by Theorem~\ref{t:weakrules}, and we can use Theorem~\ref{t:bv}(b) and (c). Now let $n\ge2$, let $q_1,q_2,\dots$ be a dense sequence in $\mathbb R^n$, and let $E$ be the union of the balls $B(q_j,2^{-j})$. By Theorem~\ref{t:bv}(b) $|D\chi_E|(\mathbb R^n)\le n\,\omega_n\sum_j2^{-j(n-1)}<\infty$. The volume of $E$ is finite, but $E$ is open and dense. So the volume of its topological boundary is infinite, while the reduced boundary has a finite area.
\end{example}

\subsection*{Notes}

Proposition~\ref{p:lipschitzboundary}(a) is \cite[(3.1.5) and p.~61]{HorI}. If the boundary is $C^1$ and $u$ vanishes outside $Y$, then (b) is \cite[Theorem 3.1.9]{HorI}, and (c) for these boundaries is mentioned after (3.1.6) there. Example~\ref{x:oscillatinggraph} is \cite[Exercise 3.1.30]{HorI}. Theorem~\ref{t:coarea} is due to Fleming and Rishel \cite{FR60}, and Theorem~\ref{t:subgraph} to Miranda \cite[Theorem 1.10]{Mir64}. The proof of Theorem~\ref{t:isoperimetric} is Gromov's \cite{Gro86}, with the map of Knothe \cite{Kno57}; we know this from \cite[Section 3]{Cab15}, where other proofs are described. Parts (a) to (c) of Theorem~\ref{t:degiorgi} are due to De Giorgi \cite{DG54,DG55}, and part (d) is due to Federer \cite{Fed58}. The proof of (a) is similar to that in \cite[Chapter 3, Theorem 4.3]{SimGMT}. Federer proved the first statement of Proposition~\ref{p:finiteboundary} for all sets $E$ for which $\mathcal H^{n-1}(\partial_*E\cap K)$ is finite for compact sets $K$; see \cite{Lah20}.

\chapter{Convolution}

The convolution of two distributions is defined if their supports fit together. The convolution with a test function is a smooth function, and this makes it the most important tool for approximation. We show that the continuous operators that commute with translations are the convolutions with a fixed distribution. The support of a convolution is contained in the sum of the supports. By the theorem of Titchmarsh and Lions this inclusion becomes an equality for the convex hulls if the supports are compact, and we give several proofs of it. Then we prove Young's inequality with the best constant. In the last section we regularize solutions of equations whose coefficients are not smooth. The error tends to $0$ under weak conditions, and this gives uniqueness for transport equations with coefficients in Sobolev spaces or of bounded variation.

\section{Convolution}\label{s:convolution}

The convolution of two functions $f$ and $g$ on $\mathbb R^n$ is the function $\int f(x-y)g(y)\,dy$. For distributions we define it by duality. This is possible if only compact parts of the supports matter for the values in a compact set. For example, one of the supports is compact, or both are contained in a closed cone that contains no line. The convolution commutes with derivatives and translations, and the convolution with a test function is smooth. So we can approximate distributions by smooth functions, which is the subject of the next section, and we can solve a differential equation with constant coefficients as soon as we know a fundamental solution.

In this section $X$, $Y$ and $\Omega$ are open subsets of $\mathbb R^n$, and $\delta_a$ is the point mass at $a\in\mathbb R^n$, $\delta=\delta_0$. We regard a distribution $u$ on $X$ with compact support as a distribution on $\mathbb R^n$, by $u(\varphi)=u(\varphi|_X)$ for $\varphi\in C^\infty(\mathbb R^n)$.

\subsection*{The condition on the supports}

\begin{definition}\label{d:convolvable}\tagat{0K0Q}\nobreak 
For $u\in\mathcal D'(X)$, $v\in\mathcal D'(Y)$ and $L\subseteq\mathbb R^n$ let
\[
S_L(u,v)=\{(x,y)\in\operatorname{supp}u\times\operatorname{supp}v:x+y\in L\} .
\]
We say that $u$ and $v$ \emph{can be convolved over} $\Omega$ if $S_L(u,v)$ is compact for every compact set $L\subset\Omega$.
\end{definition}

If $X=Y=\Omega=\mathbb R^n$, then this means that the addition $\operatorname{supp}u\times\operatorname{supp}v\to\mathbb R^n$ is a proper map.

\begin{proposition}\label{p:convolvable}\tagat{00LL}\nobreak 
Let $u\in\mathcal D'(X)$ and $v\in\mathcal D'(Y)$.
\begin{enumerate}
\item[(a)] There is a largest open set $\Omega$ over which $u$ and $v$ can be convolved.
\item[(b)] If $Y=\mathbb R^n$ and $\operatorname{supp}v$ is compact, then $u$ and $v$ can be convolved over the open set of all $z$ with $z-\operatorname{supp}v\subset X$.
\item[(c)] For $F\subseteq\mathbb R^n$ let $F_\infty$ be the set of all limits of sequences $t_jx_j$ with $x_j\in F$, $t_j>0$ and $t_j\to0$. Let $X=Y=\mathbb R^n$. If $(\operatorname{supp}u)_\infty\cap(-(\operatorname{supp}v)_\infty)$ contains no point except $0$, then $u$ and $v$ can be convolved over $\mathbb R^n$. If $\operatorname{supp}u$ and $\operatorname{supp}v$ are cones, that is, if they contain $tx$ for each of their points $x$ and all $t\ge0$, then the condition is also necessary.
\item[(d)] Suppose that $u$ and $v$ cannot be convolved over $\Omega$. Then there are positive measures $\mu$ on $X$ and $\nu$ on $Y$ and a nonnegative function $\varphi\in C_c^\infty(\Omega)$ such that $\operatorname{supp}\mu\subseteq\operatorname{supp}u$, $\operatorname{supp}\nu\subseteq\operatorname{supp}v$ and $\iint\varphi(x+y)\,d\mu(x)\,d\nu(y)=\infty$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $\Omega$ be the union of all open balls $B$ for which $S_{\overline B}(u,v)$ is compact. A compact set $L\subset\Omega$ is covered by finitely many of these balls. So $S_L(u,v)$ is a closed subset of a compact set. If $u$ and $v$ can be convolved over an open set, then this set is a union of such balls.

(b) Let $L$ be a compact subset of this open set. If $(x,y)\in S_L(u,v)$, then $x$ belongs to the compact subset $L-\operatorname{supp}v$ of $X$, and $\operatorname{supp}u$ is closed in $X$.

(c) The set $S_L(u,v)$ is closed for every compact $L$. Suppose that it is not bounded. Then it contains points $(x_j,y_j)$ with $|x_j|\to\infty$, because $x_j+y_j\in L$. We may assume that $x_j/|x_j|$ converges to a vector $\theta$. Then $y_j/|x_j|$ converges to $-\theta$. So $\theta\ne0$ belongs to $(\operatorname{supp}u)_\infty\cap(-(\operatorname{supp}v)_\infty)$. For a closed cone $F$ we have $F_\infty=F$. If the supports are cones and $\theta\ne0$ belongs to $\operatorname{supp}u\cap(-\operatorname{supp}v)$, then $S_{\{0\}}(u,v)$ contains $(t\theta,-t\theta)$ for all $t\ge0$.

(d) Let $L\subset\Omega$ be a compact set for which $S_L(u,v)$ is not compact. It contains a sequence of points $(x_j,y_j)$ that has no point of accumulation in $S_L(u,v)$. We may assume that each of the sequences $(x_j)$ and $(y_j)$ either converges to a point of $X$ or $Y$, respectively, or has no point of accumulation there. They do not both converge, because $S_L(u,v)$ is closed in $X\times Y$. By symmetry let $(y_j)$ have no point of accumulation in $Y$. Then $\mu=\sum2^{-j}\delta_{x_j}$ and $\nu=\sum2^j\delta_{y_j}$ are measures on $X$ and on $Y$. If $\varphi\ge0$ and $\varphi=1$ on $L$, then the integral is at least $\sum_j2^{-j}2^j\varphi(x_j+y_j)=\infty$.
\end{proof}

\begin{example}\label{x:convolvable}\tagat{00XE}\nobreak 
(1) Let $\Gamma\subset\mathbb R^n$ be a closed convex cone that contains no line. If the supports of $u,v\in\mathcal D'(\mathbb R^n)$ are contained in $\Gamma$, then $u$ and $v$ can be convolved over $\mathbb R^n$. For if $\theta$ and $-\theta$ belong to $\Gamma$, then $\theta=0$. On the line we can take $\Gamma=[0,\infty)$. The characteristic functions of $[0,\infty)$ and $(-\infty,0]$ cannot be convolved over any nonempty open set.

(2) Let $\Gamma$ be as in (1), and let $\theta$ be a vector with $\langle x,\theta\rangle>0$ for all $x\ne0$ in $\Gamma$. If $\operatorname{supp}u\subseteq\Gamma$ and $\langle x,\theta\rangle\ge0$ for all $x\in\operatorname{supp}v$, then $u$ and $v$ can be convolved over $\mathbb R^n$. This happens in initial value problems for hyperbolic equations. The initial surface can also be curved. For example, let $\Gamma=\{(t,x)\in\mathbb R\times\mathbb R^{n-1}:t\ge|x|\}$, and let $S$ be a real continuous function on $\mathbb R^{n-1}$ with $|x|-|S(x)|\to\infty$ for $|x|\to\infty$. If $\operatorname{supp}u\subseteq\Gamma$ and $t\ge S(x)$ for all $(t,x)\in\operatorname{supp}v$, then $u$ and $v$ can be convolved over $\mathbb R^n$. For let $(s,y)\in\Gamma$, let $r\ge S(z)$, and let $(t,x)=(s+r,y+z)$ belong to a bounded set. Then
\[
|z|\le|x|+|y|\le|x|+s=|x|+t-r\le|x|+t+|S(z)| .
\]
So $z$ is bounded, $r$ is bounded from below, $s=t-r$ is bounded from above, and $|y|\le s$.

(3) The condition in Proposition~\ref{p:convolvable}(c) is not always necessary. In the plane let $\operatorname{supp}u=F$ be the line $x_2=0$ and $\operatorname{supp}v=G$ the curve $x_2=|x_1|^{1/2}$. Then $F_\infty=G_\infty=F$. But if $(s,0)+(t,|t|^{1/2})$ belongs to a bounded set, then $t$ and $s$ are bounded.

(4) On the line let $u=\sum_{j\ge1}\delta_{-j}$ and $v=\sum_{j\ge1}\delta_{j+1/(j+1)}$. The largest open set $\Omega$ in Proposition~\ref{p:convolvable}(a) is $\mathbb R\setminus\mathbb Z$, because the sums $-i+j+1/(j+1)$ for infinitely many pairs $(i,j)$ in a bounded set accumulate exactly at integers, and every integer is such a point.
\end{example}

\subsection*{Definition and properties}

\begin{theorem}\label{t:convolution}\tagat{00LE}\nobreak 
Let $u\in\mathcal D'(X)$ and $v\in\mathcal D'(Y)$ be distributions that can be convolved over $\Omega$. There is exactly one distribution $u*v$ on $\Omega$, the \emph{convolution}\index{convolution} of $u$ and $v$, with
\begin{equation}\label{e:convolution}
(u*v)(\varphi)=(\chi u)\bigl(x\mapsto(\chi'v)(\varphi(x+\,\cdot\,))\bigr)
\end{equation}
for all $\varphi\in C_c^\infty(\Omega)$ and all functions $\chi\in C_c^\infty(X)$ and $\chi'\in C_c^\infty(Y)$ such that $\chi=1$ near $x$ and $\chi'=1$ near $y$ for all points $(x,y)\in\operatorname{supp}u\times\operatorname{supp}v$ with $x+y\in\operatorname{supp}\varphi$. It has the following properties.
\begin{enumerate}
\item[(a)] $u*v=v*u$. The set $\Omega\cap(\operatorname{supp}u+\operatorname{supp}v)$ is closed in $\Omega$, and it contains $\operatorname{supp}(u*v)$.
\item[(b)] $\partial^\alpha(u*v)=(\partial^\alpha u)*v=u*(\partial^\alpha v)$ for all $\alpha$.
\item[(c)] If the order of $u$ is at most $k$ and the order of $v$ is at most $l$, then the order of $u*v$ is at most $k+l$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Compact supports.} First let $u,v\in\mathcal E'(\mathbb R^n)$ and $\varphi\in C^\infty(\mathbb R^n)$. By Theorem~\ref{t:parameters} the function $\psi(x)=v(\varphi(x+\,\cdot\,))$ is smooth, and
\begin{equation}\label{e:convpsi}
\partial^\alpha\psi(x)=v(\partial^\alpha\varphi(x+\,\cdot\,)) .
\end{equation}
By Theorem~\ref{t:continuousstructure}(b) there are finitely many functions $f_\alpha,g_\beta\in C_c(\mathbb R^n)$ with $u=\sum\partial^\alpha f_\alpha$ and $v=\sum\partial^\beta g_\beta$. So
\begin{equation}\label{e:convsum}
u(\psi)=\sum_{\alpha,\beta}(-1)^{|\alpha|+|\beta|}\iint f_\alpha(x)g_\beta(y)\,\partial^{\alpha+\beta}\varphi(x+y)\,dx\,dy .
\end{equation}
Therefore $\varphi\mapsto u(\psi)$ is a distribution with compact support. We denote it by $u*v$. By Fubini's theorem $u*v=v*u$. The set $\operatorname{supp}\varphi-\operatorname{supp}v$ is closed, and it contains $\operatorname{supp}\psi$. If $\operatorname{supp}\varphi$ does not meet $\operatorname{supp}u+\operatorname{supp}v$, then this set does not meet $\operatorname{supp}u$. So
\begin{equation}\label{e:convzero}
(u*v)(\varphi)=0\quad\text{if }x+y\notin\operatorname{supp}\varphi\text{ for all }x\in\operatorname{supp}u,\ y\in\operatorname{supp}v .
\end{equation}

\emph{The general case.} Now let $u$ and $v$ be as in the theorem. Let $L\subset\Omega$ be compact, and let $\chi\in C_c^\infty(X)$ and $\chi'\in C_c^\infty(Y)$ be functions such that $\chi=1$ near $x$ and $\chi'=1$ near $y$ for all $(x,y)\in S_L(u,v)$. There are such functions, because $S_L(u,v)$ is compact. For $\varphi\in C_c^\infty(L)$ the right side of \eqref{e:convolution} is $((\chi u)*(\chi'v))(\varphi)$. It does not change if we replace $\chi$ by another function $\chi_1$ with the same property. For a point $x$ in the support of $(\chi-\chi_1)u$ there is no $y\in\operatorname{supp}v$ with $(x,y)\in S_L(u,v)$, and we can apply \eqref{e:convzero} to $(\chi-\chi_1)u$ and $\chi'v$. In the same way we can replace $\chi'$. So \eqref{e:convolution} defines a form on $C_c^\infty(\Omega)$ that agrees with a distribution on $C_c^\infty(L)$ for every compact set $L\subset\Omega$. This is a distribution on $\Omega$.

(a) The first statement is true for $\chi u$ and $\chi'v$. Let $(x_j,y_j)\in\operatorname{supp}u\times\operatorname{supp}v$ be points such that $x_j+y_j$ converges to $z\in\Omega$, and let $L\subset\Omega$ be a compact neighbourhood of $z$. For large $j$ the points $(x_j,y_j)$ belong to the compact set $S_L(u,v)$. So they have a point of accumulation $(x,y)$ in it, and $x+y=z$. If $L=\operatorname{supp}\varphi$ does not meet $\operatorname{supp}u+\operatorname{supp}v$, then $S_L(u,v)$ is empty. We can take $\chi=0$, and $(u*v)(\varphi)=0$.

(b) By (a) it is enough to consider the first equation. The supports of $\partial^\alpha u$ and $v$ are contained in those of $u$ and $v$, so these distributions can be convolved over $\Omega$. Let $\varphi\in C_c^\infty(L)$, and let $\chi$ and $\chi'$ be as before. The support of $w=\chi\,\partial^\alpha u-\partial^\alpha(\chi u)$ contains no point $x$ with $(x,y)\in S_L(u,v)$ for some $y$. By \eqref{e:convzero} we have $(w*(\chi'v))(\varphi)=0$. Now \eqref{e:convpsi} gives
\begin{align*}
((\partial^\alpha u)*v)(\varphi)&=(\partial^\alpha(\chi u))\bigl(x\mapsto(\chi'v)(\varphi(x+\,\cdot\,))\bigr)\\
&=(-1)^{|\alpha|}(\chi u)\bigl(x\mapsto(\chi'v)(\partial^\alpha\varphi(x+\,\cdot\,))\bigr)\\
&=(-1)^{|\alpha|}(u*v)(\partial^\alpha\varphi) .
\end{align*}

(c) There are constants $C$ and $C'$ with $|(\chi u)(\psi)|\le C\|\psi\|_k$ for all bounded smooth functions $\psi$ with bounded derivatives, and $|(\chi'v)(\psi)|\le C'\|\psi\|_l$. For $\psi(x)=(\chi'v)(\varphi(x+\,\cdot\,))$ we have $\|\psi\|_k\le C'\|\varphi\|_{k+l}$ by \eqref{e:convpsi}.
\end{proof}

If $X=Y=\mathbb R^n$, then we do not need the cutoffs. For $\varphi\in C_c^\infty(\Omega)$ we have
\[
(u*v)(\varphi)=u\bigl(x\mapsto v(\varphi(x+\,\cdot\,))\bigr),
\]
where both sides are defined by Theorem~\ref{t:pairing}: the set $\operatorname{supp}v\cap\operatorname{supp}\varphi(x+\,\cdot\,)$ is compact for every $x$, and the support of the smooth function $x\mapsto v(\varphi(x+\,\cdot\,))$ meets $\operatorname{supp}u$ in a compact set. The cutoffs do not change this number, for the same reason as in the proof. For $a\in\mathbb R^n$ we have $(\delta_a*u)(\varphi)=u(\varphi(a+\,\cdot\,))$. So $\delta_a*u$ is the translation $\tau_au$ of $u$. For a function $u$ this is the function $u(x-a)$. In particular $\delta*u=u$. By (b) it follows that $(\partial^\alpha\delta)*u=\partial^\alpha u$, and
\[
P(\partial)u=(P(\partial)\delta)*u
\]
for every differential operator $P(\partial)$ with constant coefficients. There are also rules for some products with functions. We have $x_i+y_i$ and $e^{\langle x+y,\zeta\rangle}=e^{\langle x,\zeta\rangle}e^{\langle y,\zeta\rangle}$ in \eqref{e:convolution} if we replace $\varphi$ by its product with $x_i$ or with $e^{\langle x,\zeta\rangle}$. So for $\zeta\in\mathbb C^n$
\[
x_i(u*v)=(x_iu)*v+u*(x_iv),\qquad e^{\langle x,\zeta\rangle}(u*v)=(e^{\langle x,\zeta\rangle}u)*(e^{\langle x,\zeta\rangle}v) .
\]

\begin{theorem}\label{t:functionfactor}\tagat{00LO}\nobreak 
Let $u\in\mathcal D'(X)$ and $v\in\mathcal D'(Y)$ be distributions that can be convolved over $\Omega$.
\begin{enumerate}
\item[(a)] Let $u$ be a measure and let $v$ be a function in $L^p_{\rm loc}(Y)$, $1\le p\le\infty$, with $v(y)=0$ for all $y\notin\operatorname{supp}v$. For almost all $z\in\Omega$ the integral $\int v(z-x)\,du(x)$ over all $x\in X$ with $z-x\in Y$ converges absolutely. This function belongs to $L^p_{\rm loc}(\Omega)$, and it is $u*v$.
\item[(b)] If the order of $u$ is at most $k$ and $v\in C^{k+m}(Y)$, $m\ge0$, then $u*v\in C^m(\Omega)$. If $v\in C^\infty(Y)$, then $u*v\in C^\infty(\Omega)$ for every $u$. In both cases
\[
(u*v)(z)=u(v(z-\,\cdot\,))\qquad(z\in\Omega) .
\]
Here $v(z-\,\cdot\,)$ is a function on the open set $\{x\in X:z-x\in Y\}$, and its support meets $\operatorname{supp}u$ in a compact set, so that the right side is defined by Theorem~\ref{t:pairing}.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $L\subset\Omega$ be compact, and let $\chi\in C_c^\infty(X)$ and $\chi'\in C_c^\infty(Y)$ be functions such that $\chi=1$ near $x$ and $\chi'=1$ near $y$ for all $(x,y)\in S_L(u,v)$. Let $u_1=\chi u$ and $v_1=\chi'v$. On the interior of $L$ we have $u*v=u_1*v_1$.

(a) If $z\in L$, $x\in\operatorname{supp}u$ and $v(z-x)\ne0$, then $(x,z-x)\in S_L(u,v)$ and $\chi(x)=\chi'(z-x)=1$. So for $z\in L$ the integral is $\int v_1(z-x)\,du_1(x)$. By Minkowski's inequality the $L^p$ norm of the function $\int|v_1(z-x)|\,d|u_1|(x)$ on $\mathbb R^n$ is at most $|u_1|(\mathbb R^n)\|v_1\|_{L^p}$. For $\varphi\in C_c^\infty(L)$ we have
\[
\int\varphi(z)\int v_1(z-x)\,du_1(x)\,dz=\iint v_1(y)\varphi(x+y)\,dy\,du_1(x)=(u_1*v_1)(\varphi)
\]
by Fubini's theorem.

(b) Let $v\in C^{k+m}(Y)$, and let the order of $u$ be at most $k$. We extend $u_1$ to $C_c^k(\mathbb R^n)$ by Theorem~\ref{t:finiteorder}. Let $w(z)=u_1(v_1(z-\,\cdot\,))$ for $z\in\mathbb R^n$. The map $z\mapsto v_1(z-\,\cdot\,)$ to $C_c^k(\mathbb R^n)$ is continuous for the norm $\|\cdot\|_k$, because the derivatives of $v_1$ up to the order $k$ are uniformly continuous. If $m\ge1$, then the difference quotients $h^{-1}(v_1(z+he_i-\,\cdot\,)-v_1(z-\,\cdot\,))$ converge to $(\partial_iv_1)(z-\,\cdot\,)$ in this norm for $h\to0$. So $w\in C^m(\mathbb R^n)$, by induction. For $\varphi\in C_c^\infty(\mathbb R^n)$ we get
\begin{align*}
\int w(z)\varphi(z)\,dz&=u_1\Bigl(\int v_1(z-\,\cdot\,)\varphi(z)\,dz\Bigr)\\
&=u_1\Bigl(x\mapsto\int v_1(y)\varphi(x+y)\,dy\Bigr)=(u_1*v_1)(\varphi) ,
\end{align*}
because the Riemann sums of the first integral converge in $C_c^k(\mathbb R^n)$. Hence $u*v=w$ on the interior of $L$. For $z\in L$ the product $\chi(x)\chi'(z-x)$ is $1$ near every point $x\in\operatorname{supp}u$ with $z-x\in\operatorname{supp}v$. So $w(z)=u(\chi\,\chi'(z-\,\cdot\,)\,v(z-\,\cdot\,))$ is the number $u(v(z-\,\cdot\,))$. If $v$ is smooth, then we can take the order of $u_1$ for $k$, and every $m$.
\end{proof}

\subsection*{Limits and associativity}

\begin{theorem}\label{t:convolutionlimits}\tagat{00M4}\nobreak 
Let $F$ be closed in $X$ and $G$ closed in $Y$, and suppose that $\{(x,y)\in F\times G:x+y\in L\}$ is compact for every compact set $L\subset\Omega$. Let $u_j\to u$ in $\mathcal D'(X)$ and $v_j\to v$ in $\mathcal D'(Y)$ with $\operatorname{supp}u_j\subseteq F$ and $\operatorname{supp}v_j\subseteq G$ for all $j$. Then $u_j*v_j\to u*v$ in $\mathcal D'(\Omega)$. If, moreover, the $v_j$ and $v$ are smooth functions and $v_j\to v$ in $C^\infty(Y)$, then $u_j*v_j\to u*v$ in $C^\infty(\Omega)$.
\end{theorem}

\begin{proof}
Let $L\subset\Omega$ be compact, and let $\chi\in C_c^\infty(X)$ and $\chi'\in C_c^\infty(Y)$ be $1$ near $x$ and near $y$, respectively, for all $(x,y)\in F\times G$ with $x+y\in L$. We can use these functions for all $j$. Let $\varphi\in C_c^\infty(L)$ and $\psi_j(x)=(\chi'v_j)(\varphi(x+\,\cdot\,))$. For a compact set $K$ the functions $y\mapsto\chi'(y)\,\partial^\alpha\varphi(x+y)$ with $x\in K$ are a bounded subset of $C_c^\infty(Y)$. By Theorem~\ref{t:limits}(b) the functions $\partial^\alpha\psi_j$ converge uniformly on $K$ to $\partial^\alpha\psi$, where $\psi(x)=(\chi'v)(\varphi(x+\,\cdot\,))$. So $\chi\psi_j\to\chi\psi$ in $C_c^\infty(X)$, and $u_j(\chi\psi_j)\to u(\chi\psi)$ by the same theorem.

Now let $v_j\to v$ in $C^\infty(Y)$. By Theorem~\ref{t:functionfactor}(b) we have $\partial^\alpha(u_j*v_j)(z)=u_j(\Phi_{j,z})$ for $z\in L$ with $\Phi_{j,z}=\chi\cdot(\chi'\,\partial^\alpha v_j)(z-\,\cdot\,)$. Let $\Phi_z=\chi\cdot(\chi'\,\partial^\alpha v)(z-\,\cdot\,)$. For every $k$ we have $\|\Phi_{j,z}-\Phi_z\|_k\to0$ uniformly for $z\in L$. So Theorem~\ref{t:uniformbound} shows that $u_j(\Phi_{j,z}-\Phi_z)\to0$ uniformly for $z\in L$. The functions $\Phi_z$ with $z\in L$ are a bounded subset of $C_c^\infty(X)$. Therefore $u_j(\Phi_z)\to u(\Phi_z)$ uniformly.
\end{proof}

It is important that the supports are contained in fixed sets $F$ and $G$. On the line $\delta_j\to0$ and $\delta_{-j}\to0$ for $j\to\infty$, but $\delta_j*\delta_{-j}=\delta$.

\begin{theorem}\label{t:associative}\tagat{00LF}\nobreak 
Let $u,v,w\in\mathcal D'(\mathbb R^n)$ be different from $0$, and suppose that the set of all $(x,y,z)\in\operatorname{supp}u\times\operatorname{supp}v\times\operatorname{supp}w$ with $x+y+z\in L$ is compact for every compact set $L\subset\mathbb R^n$. Then $u$ and $v$, $v$ and $w$, $u*v$ and $w$, and $u$ and $v*w$ can be convolved over $\mathbb R^n$, and
\[
(u*v)*w=u*(v*w) .
\]
The condition holds if two of the three supports are compact.
\end{theorem}

\begin{proof}
If the supports are compact, then for $\varphi\in C^\infty(\mathbb R^n)$ both sides give the number $u\bigl(x\mapsto v(y\mapsto w(\varphi(x+y+\,\cdot\,)))\bigr)$. Let $F,G,H$ be the supports of $u,v,w$. We choose $z\in H$. If $(x,y)\in S_L(u,v)$, then $x+y+z\in L+z$. So $S_L(u,v)$ is compact, and $u$ and $v$ can be convolved. By Theorem~\ref{t:convolution}(a) the set $F+G$ is closed and contains $\operatorname{supp}(u*v)$. The set of all $(s,z)\in(F+G)\times H$ with $s+z\in L$ is compact, because it is the image of a compact set under the map $(x,y,z)\mapsto(x+y,z)$. So $u*v$ and $w$ can be convolved. For $v,w$ and $u,v*w$ the proof is the same. Let $\chi_j\in C_c^\infty(\mathbb R^n)$ be $1$ on the ball $|x|\le j$. Then $\chi_ju\to u$, $\chi_jv\to v$ and $\chi_jw\to w$. We apply Theorem~\ref{t:convolutionlimits} twice, first with the sets $F$ and $G$, then with $F+G$ and $H$, and get $((\chi_ju)*(\chi_jv))*(\chi_jw)\to(u*v)*w$. In the same way $(\chi_ju)*((\chi_jv)*(\chi_jw))\to u*(v*w)$.
\end{proof}

If $u\in\mathcal D'(X)$ and $v,w\in\mathcal E'(\mathbb R^n)$, then $(u*v)*w=u*(v*w)$ on the open set of all $z$ with $z-\operatorname{supp}v-\operatorname{supp}w\subset X$. For on a compact part of this set we can replace $u$ by $\chi u$ with $\chi\in C_c^\infty(X)$.

\begin{example}\label{x:associative}\tagat{00QJ}\nobreak 
On the line let $H$ be the characteristic function of $[0,\infty)$. Then
\[
(1*\delta')*H=0*H=0,\qquad 1*(\delta'*H)=1*\delta=1 .
\]
All these convolutions are defined, but $1$ and $H$ cannot be convolved. In Theorem~\ref{t:associative} the distributions must be different from $0$: if $u=0$, then the condition holds for all $v$ and $w$.
\end{example}

\subsection*{Distributions in a cone}

\begin{proposition}\label{p:conealgebra}\tagat{00LM}\nobreak 
Let $\Gamma\subset\mathbb R^n$ be a closed convex cone that contains no line, and let $\mathcal D'_\Gamma$ be the space of the distributions on $\mathbb R^n$ whose support is contained in $\Gamma$.
\begin{enumerate}
\item[(a)] With the convolution $\mathcal D'_\Gamma$ is a commutative and associative algebra with the unit $\delta$.
\item[(b)] Let $\mu\in\mathcal D'_\Gamma$ be a measure with $\mu(\{0\})=0$, and let $\mu^{*j}$ be its $j$-th power in $\mathcal D'_\Gamma$. The series $\nu=\sum_{j\ge1}\mu^{*j}$ converges absolutely on every compact set, and
\[
(\delta-\mu)*(\delta+\nu)=\delta .
\]
So for every $f\in\mathcal D'_\Gamma$ the equation $u-\mu*u=f$ has exactly one solution $u\in\mathcal D'_\Gamma$, namely $u=f+\nu*f$.
\item[(c)] Let $n=1$, $\Gamma=[0,\infty)$ and $P(\partial)=\partial^m+a_1\partial^{m-1}+\cdots+a_m$ with $m\ge1$ and complex numbers $a_i$. Let $y$ be the solution of $P(\partial)y=0$ on $\mathbb R$ with $y^{(j)}(0)=0$ for $j<m-1$ and $y^{(m-1)}(0)=1$, and let $E(x)=y(x)$ for $x\ge0$ and $E(x)=0$ for $x<0$. For every $f\in\mathcal D'_\Gamma$ the equation $P(\partial)u=f$ has exactly one solution $u\in\mathcal D'_\Gamma$, namely $u=E*f$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $S$ be the unit sphere. The convex hull of the compact set $\Gamma\cap S$ is compact. It does not contain $0$. For suppose that $0=\sum\lambda_ix_i$ with $\lambda_i>0$ and $x_i\in\Gamma\cap S$. Then $-\lambda_1x_1=\sum_{i\ge2}\lambda_ix_i$ belongs to $\Gamma$, and $\Gamma$ contains the line through $0$ and $x_1$. So there are a vector $\theta$ and a number $c>0$ with
\begin{equation}\label{e:conetheta}
\langle x,\theta\rangle\ge c|x|\qquad(x\in\Gamma) .
\end{equation}
If $x,y,z\in\Gamma$ and $x+y+z\in L$, then $c(|x|+|y|+|z|)\le\langle x+y+z,\theta\rangle$ is bounded. So Theorem~\ref{t:associative} applies, and $\Gamma+\Gamma=\Gamma$.

(b) Let $T>0$ and $\Gamma_T=\{x\in\Gamma:\langle x,\theta\rangle\le T\}$. This set is compact. By dominated convergence
\[
q_\lambda=\int_{\Gamma_T}e^{-\lambda\langle x,\theta\rangle}\,d|\mu|(x)\to|\mu|(\{0\})=0\qquad(\lambda\to\infty) .
\]
If $x_1,\dots,x_j\in\Gamma$ and $x_1+\cdots+x_j\in\Gamma_T$, then every $x_i$ belongs to $\Gamma_T$. Therefore
\[
\int_{\Gamma_T}e^{-\lambda\langle x,\theta\rangle}\,d|\mu|^{*j}(x)\le q_\lambda^j .
\]
We choose $\lambda$ with $q_\lambda\le\frac12$. Then $|\mu^{*j}|(\Gamma_T)\le|\mu|^{*j}(\Gamma_T)\le2^{-j}e^{\lambda T}$. So the series converges, and $\nu$ is a measure with support in $\Gamma$. We have $(\delta-\mu)*(\delta+\mu+\cdots+\mu^{*N})=\delta-\mu^{*(N+1)}$. For $N\to\infty$ Theorem~\ref{t:convolutionlimits} gives the equation for $\nu$. The last statement follows from (a).

(c) By Proposition~\ref{p:jumps} we have $(P(\partial)\delta)*E=P(\partial)E=\delta$, because $P(\partial)y=0$ and only the derivative of order $m-1$ jumps. So $E$ is the inverse of $P(\partial)\delta$ in the algebra $\mathcal D'_\Gamma$, and $P(\partial)u=(P(\partial)\delta)*u$.
\end{proof}

For $P(\partial)=(\partial-a)^m$ we get $E(x)=x^{m-1}e^{ax}/(m-1)!$ for $x\ge0$. This is the $m$-th power of the function that is $e^{ax}$ for $x\ge0$ and $0$ for $x<0$. For $a=0$ it follows that $m$ integrations from $0$ to $x$ are one convolution with $x^{m-1}/(m-1)!$. The characteristic function of $[0,a]$ is $H*(\delta-\delta_a)$ with $H$ as in Example~\ref{x:associative}, and by (b) its inverse is $\sum_{j\ge0}\delta_{ja}'$. A smooth function in $\mathcal D'_\Gamma$ has no inverse, because its convolutions are smooth.

\subsection*{Singular supports}

\begin{theorem}\label{t:localregularity}\tagat{0EP5}\nobreak 
Let $u\in\mathcal D'(X)$ and $v\in\mathcal D'(Y)$ be distributions that can be convolved over $\Omega$. Let $z\in\Omega$ and $m\ge0$. Suppose that for every $(x,y)\in\operatorname{supp}u\times\operatorname{supp}v$ with $x+y=z$ there is a number $k\ge0$ such that near $x$ the order of $u$ is at most $k$ and near $y$ the distribution $v$ is a function in $C^{k+m}$, or near $y$ the order of $v$ is at most $k$ and near $x$ the distribution $u$ is a function in $C^{k+m}$. Then $u*v$ is a function in $C^m$ near $z$. In particular
\[
\operatorname{sing\,supp}(u*v)\subseteq\operatorname{sing\,supp}u+\operatorname{sing\,supp}v .
\]
\end{theorem}

\begin{proof}
The set $K=S_{\{z\}}(u,v)$ is compact. Every point of $K$ has a neighbourhood $V\times W$ such that one of the two conditions holds on $V$ and $W$ with one $k$. We cover $K$ by finitely many of these products $V_i\times W_i$. There is an $r>0$ such that for every $(x,y)\in K$ the product of the open balls $B(x,r)$ and $B(y,r)$ is contained in one of them. By Theorem~\ref{t:finitepartition} there are finitely many functions $\chi_a\in C_c^\infty(X)$ and $\chi'_b\in C_c^\infty(Y)$ whose supports have a diameter less than $r$, such that $\sum\chi_a=1$ near $x$ and $\sum\chi'_b=1$ near $y$ for all $(x,y)\in K$. Since $S_L(u,v)$ shrinks to $K$ if $L$ shrinks to $\{z\}$, the same is true for all $(x,y)\in S_L(u,v)$ if $L$ is a sufficiently small compact neighbourhood of $z$. So near $z$ we have
\[
u*v=\sum_{a,b}(\chi_au)*(\chi'_bv) .
\]
If there is a point $(x,y)\in K$ with $x\in\operatorname{supp}\chi_a$ and $y\in\operatorname{supp}\chi'_b$, then these supports are contained in $V_i$ and $W_i$ for some $i$, and the term belongs to $C^m(\mathbb R^n)$ by Theorem~\ref{t:functionfactor}(b). Otherwise $z$ does not belong to the compact set $\operatorname{supp}(\chi_au)+\operatorname{supp}(\chi'_bv)$, and the term vanishes near $z$.

Suppose that $z$ does not belong to $\operatorname{sing\,supp}u+\operatorname{sing\,supp}v$. Then for every $(x,y)\in K$ the distribution $u$ is smooth near $x$ or $v$ is smooth near $y$. The proof shows that $u*v$ is smooth near $z$.
\end{proof}

A distribution $E$ on $\mathbb R^n$ is a \emph{fundamental solution}\index{fundamental solution} of a differential operator $P(\partial)$ with constant coefficients if $P(\partial)E=\delta$. For the regularity of the solutions of $P(\partial)u=f$ it is enough if this is true up to a smooth function.

\begin{corollary}\label{c:parametrix}\tagat{0K0R}\nobreak 
Let $P(\partial)$ be a differential operator with constant coefficients on $\mathbb R^n$, and let $E$ be a distribution on $\mathbb R^n$ such that $\operatorname{sing\,supp}E\subseteq\{0\}$ and $P(\partial)E-\delta$ is a smooth function. Then $\operatorname{sing\,supp}u=\operatorname{sing\,supp}P(\partial)u$ for every open set $X\subseteq\mathbb R^n$ and every $u\in\mathcal D'(X)$.
\end{corollary}

\begin{proof}
It is clear that $\operatorname{sing\,supp}P(\partial)u\subseteq\operatorname{sing\,supp}u$. Let $P(\partial)u$ be smooth near $x\in X$. We choose $\chi\in C_c^\infty(X)$ with $\chi=1$ near $x$. Then $w=\chi u\in\mathcal E'(\mathbb R^n)$, and $P(\partial)w=P(\partial)u$ is smooth near $x$. With $\omega=P(\partial)E-\delta$ we have
\[
w=(P(\partial)E)*w-\omega*w=E*P(\partial)w-\omega*w .
\]
The second term is smooth. The singular support of the first is contained in $\operatorname{sing\,supp}P(\partial)w$, and $x$ does not belong to this set.
\end{proof}

\begin{corollary}\label{c:continuouspotential}\tagat{00HX}\nobreak 
Let $E$ be the fundamental solution of the Laplace operator $\Delta$ on $\mathbb R^n$ in Lemma~\ref{l:newton}, and let $f\in\mathcal E'(\mathbb R^n)$ be a distribution for which $f*E$ is a continuous function. If $v$ is a subharmonic function on $X$, then $f*v$ is a continuous function on the open set $\{x:x-\operatorname{supp}f\subset X\}$.
\end{corollary}

\begin{proof}
Let $L$ be a compact subset of this open set, and let $Y$ be an open neighbourhood of $L-\operatorname{supp}f$ whose closure is a compact subset of $X$. By Theorem~\ref{t:subharmonic} the positive measure $\mu=\Delta v$ on $X$ and the restriction $\mu_1$ of $\mu$ to $Y$ satisfy $v=E*\mu_1+h$ on $Y$ with a harmonic function $h$. On the interior of $L$ we get $f*v=(f*E)*\mu_1+f*h$. The first term is continuous, because it is the convolution of a continuous function with a measure whose support is compact. The second one is smooth.
\end{proof}

For example, let $n\ge2$, and let $f$ be the surface measure on a compact piece $S$ of a hypersurface of class $C^1$. The area of $S\cap B(x,r)$ is at most $Cr^{n-1}$ for all $x$ and all $r\le1$. So the integral of $|E(x-y)|$ over $S\cap B(x,r)$ converges to $0$ for $r\to0$, uniformly in $x$, and $f*E$ is continuous. The regularizations $v_\eps$ of a subharmonic function $v$ decrease to $v$, and $f*v_\eps=(f*v)*\rho_\eps$. For $\eps\to0$ we see that the continuous function $f*v$ has the value $\int v(x-y)\,df(y)$ at every point $x$. So the means of $v$ over the translates of $-S$ depend continuously on the translation, although $v$ itself can be $-\infty$ on a dense set.

\begin{example}\label{x:spheres}\tagat{00XG}\nobreak 
In $\mathbb R^3$ let $\sigma_a$ be the surface measure on the sphere $|x|=a$. For $a,b>0$ the measure $\sigma_a*\sigma_b$ is the function that is $2\pi ab/|x|$ for $|a-b|<|x|<a+b$ and $0$ for all other $x$. For the proof let $g$ be a continuous function on $[0,\infty)$. If $|x|=a$ and $|y|=b$, then $|x+y|^2=a^2+b^2+2abs$ with $s\in[-1,1]$. By Archimedes' theorem the image of $\sigma_b$ under the map $y\mapsto s$ is the measure $2\pi b^2ds$. So
\begin{align*}
\iint g(|x+y|)\,d\sigma_a(x)\,d\sigma_b(y)&=8\pi^2a^2b^2\int_{-1}^1g\bigl((a^2+b^2+2abs)^{1/2}\bigr)\,ds\\
&=8\pi^2ab\int_{|a-b|}^{a+b}g(r)\,r\,dr .
\end{align*}
This is the integral of $g(|x|)\,2\pi ab/|x|$ over the shell, and a measure that is invariant under rotations is determined by these integrals.

The singular support of $\sigma_a*\sigma_b$ consists of the two spheres $|x|=a+b$ and $|x|=|a-b|$, where the second one is the point $0$ if $a=b$. But $\operatorname{sing\,supp}\sigma_a+\operatorname{sing\,supp}\sigma_b$ is the whole closed shell. So the last inclusion in Theorem~\ref{t:localregularity} can be far from an equality. At a point of the sphere the measure $\sigma_a$ is singular only in the direction of the normal, and only points with parallel normals contribute to the singularities of the convolution. The wave front set makes this precise.
\end{example}

\subsection*{Notes}

H\"ormander defines the convolution $u*v$ if one of the supports is compact, by the equation $(u*v)*\varphi=u*(v*\varphi)$ for test functions $\varphi$, and then for proper supports by cutoffs \cite[p.~100--105]{HorI}. Theorem~\ref{t:localregularity} is \cite[Theorems 4.2.5 and 4.2.6]{HorI} for the general supports considered here. The largest open set in Proposition~\ref{p:convolvable}(a) and the algebra in Proposition~\ref{p:conealgebra}(a) are on p.~104 and 105 of this book, and Corollary~\ref{c:parametrix} for a fundamental solution $E$ is Theorem 4.4.1 there. Examples \ref{x:associative} and \ref{x:spheres} are Exercises 4.2.4 and 4.2.8 there, and the powers and the inverse after Proposition~\ref{p:conealgebra} are Exercises 4.2.1 and 4.2.3. The equation $u-\mu*u=f$ in Proposition~\ref{p:conealgebra}(b) is known as Volterra's equation if $n=1$ and $\mu$ is a function.

\section{Regularization}\label{s:regularization}

If $\rho$ is a test function with integral $1$ and $\rho_\eps(x)=\eps^{-n}\rho(x/\eps)$, then $u*\rho_\eps$ is a smooth function that converges to $u$ for $\eps\to0$. In this section we study this convergence: in $L^p$, almost everywhere and for distributions, and the size of the error. The regularizations show whether $u$ is a measure, a function in $L^p$ or a smooth function. They also give the compact subsets of $L^p(\mathbb R^n)$. At the end we use a different $\eps$ near every point of an open set, and we write every distribution of finite order as the sum of a smooth function and a distribution that can be extended to $\mathbb R^n$.

In this section $X$ is an open subset of $\mathbb R^n$, and $\tau_a$ is the translation by $a\in\mathbb R^n$, $(\tau_af)(x)=f(x-a)$ for functions and $(\tau_au)(\varphi)=u(\varphi(\,\cdot\,+a))$ for distributions on $\mathbb R^n$.

\subsection*{Functions}

\begin{theorem}\label{t:approximateidentity}\tagat{00LY}\nobreak 
Let $\rho_1,\rho_2,\dots\in L^1(\mathbb R^n)$.
\begin{enumerate}
\item[(a)] Suppose that the norms $\|\rho_j\|_{L^1}$ are bounded, that $\int\rho_j\,dx\to1$ and that $\int_{|x|>r}|\rho_j|\,dx\to0$ for every $r>0$. If $1\le p<\infty$ and $f\in L^p(\mathbb R^n)$, then $\rho_j*f\to f$ in $L^p(\mathbb R^n)$. If $f$ is a bounded and uniformly continuous function on $\mathbb R^n$, then $\rho_j*f\to f$ uniformly.
\item[(b)] If $\rho_j*f\to f$ in $L^1(\mathbb R^n)$ for all $f\in L^1(\mathbb R^n)$, then the norms $\|\rho_j\|_{L^1}$ are bounded, and $\int\rho_j\,dx\to1$.
\item[(c)] Let $\rho_j(x)=\eps_j^{-n}\rho(x/\eps_j)$ with $\eps_j>0$, $\eps_j\to0$ and $\int\rho\,dx=1$. Suppose that there is a decreasing function $\psi:(0,\infty)\to[0,\infty)$ with $\int\psi(|x|)\,dx<\infty$ and $|\rho(x)|\le\psi(|x|)$. If $1\le p\le\infty$ and $f\in L^p(\mathbb R^n)$, then $(\rho_j*f)(x)\to f(x)$ for every $x$ with
\[
\lim_{r\to0}\,r^{-n}\int_{|y|<r}|f(x-y)-f(x)|\,dy=0 .
\]
\end{enumerate}
\end{theorem}

By Lebesgue's theorem the condition in (c) holds for almost all $x$.

\begin{proof}
(a) In both cases $\|\tau_yf-f\|\to0$ for $y\to0$, where $\|\cdot\|$ is the norm of $L^p(\mathbb R^n)$ or the supremum norm. For $p<\infty$ this is clear for $f\in C_c(\mathbb R^n)$, and these functions are dense. For $r>0$ Minkowski's inequality gives
\[
\|\rho_j*f-f\|\le\Bigl|\int\rho_j\,dy-1\Bigr|\,\|f\|+\|\rho_j\|_{L^1}\sup_{|y|\le r}\|\tau_yf-f\|+2\|f\|\int_{|y|>r}|\rho_j|\,dy .
\]

(b) Let $j$ be fixed. If we take for $f$ the functions of a nonnegative approximate identity with integral $1$, then $\rho_j*f$ converges to $\rho_j$ by (a). So $\|\rho_j\|_{L^1}$ is the norm of the operator $f\mapsto\rho_j*f$ on $L^1(\mathbb R^n)$. By the theorem of Banach and Steinhaus these norms are bounded. We have $\int\rho_j*f\,dx=\int\rho_j\,dx\int f\,dx$. This converges to $\int f\,dx$.

(c) We may assume that $\psi$ is continuous from the right. Since $\psi(s)\to0$ for $s\to\infty$, there is a positive measure $\nu$ on $(0,\infty)$ with $\psi(s)=\nu((s,\infty))$ for $s>0$. Let $g(y)=|f(x-y)-f(x)|$, let $b_n$ be the volume of the unit ball, and let $A(r)$ be the mean value of $g$ on the ball $|y|<r$. By Fubini's theorem
\begin{align*}
|(\rho_j*f)(x)-f(x)|&\le\int\psi(|y|)g(\eps_jy)\,dy\\
&=\int_{(0,\infty)}\int_{|y|<s}g(\eps_jy)\,dy\,d\nu(s)\\
&=\int_{(0,\infty)}A(\eps_js)\,b_ns^n\,d\nu(s) .
\end{align*}
For $g=1$ this calculation shows that $\int b_ns^n\,d\nu(s)=\int\psi(|y|)\,dy<\infty$. We have $A(r)\to0$ for $r\to0$, and $A(r)\le|f(x)|+(b_nr^n)^{-1/p}\|f\|_{L^p}$. So $A$ is bounded, and the last integral converges to $0$ by dominated convergence.
\end{proof}

The third condition in (a) is not necessary. Let $\rho_j$ satisfy the conditions in (a), and let $f_0$ be a test function on $\mathbb R^n$ that is not $0$. By the lemma of Riemann and Lebesgue the functions $e^{ijx_1}f_0(x)$ converge weakly to $0$, and their convolutions with a function $f\in L^1(\mathbb R^n)$ converge to $0$ in $L^1(\mathbb R^n)$. So we can add them to $\rho_j$.

\begin{theorem}[Kolmogorov, M. Riesz]\label{t:kolmogorov}\tagat{0K0S}\index{Kolmogorov and M. Riesz, theorem of}\nobreak 
Let $1\le p<\infty$. A subset $M$ of $L^p(\mathbb R^n)$ is relatively compact if and only if
\begin{equation}\label{e:kolmogorov}
\lim_{R\to\infty}\,\sup_{f\in M}\int_{|x|>R}|f|^p\,dx=0\qquad\text{and}\qquad\lim_{y\to0}\,\sup_{f\in M}\|\tau_yf-f\|_{L^p}=0 .
\end{equation}
\end{theorem}

\begin{proof}
Both conditions hold for a finite set $M$, by Theorem~\ref{t:approximateidentity}(a) and its proof. If $M$ is relatively compact, then for every $\eps>0$ every element of $M$ has a distance less than $\eps$ from a finite set. So they hold for $M$.

Conversely, let \eqref{e:kolmogorov} be true. First we show that $M$ is bounded. We choose $R$ and $y\ne0$ such that $\int_{|x|>R}|f|^p\,dx\le1$ and $\|\tau_yf-f\|_{L^p}\le1$ for all $f\in M$, and a number $N$ with $N|y|>2R$. If $|x|\le R$, then $|x-Ny|>R$. So the norm of $\tau_{Ny}f$ in $L^p(\{|x|\le R\})$ is at most $1$. Since $\|\tau_{Ny}f-f\|_{L^p}\le N\|\tau_yf-f\|_{L^p}\le N$, we get $\|f\|_{L^p}\le N+2$.

Now let $\eps>0$. We choose a nonnegative test function $\rho$ with $\int\rho\,dx=1$ whose support is so small that $\|\rho*f-f\|_{L^p}\le\sup_{y\in\operatorname{supp}\rho}\|\tau_yf-f\|_{L^p}\le\eps$ for all $f\in M$, and $R$ with $\int_{|x|>R}|f|^p\,dx\le\eps^p$. By H\"older's inequality the functions $\rho*f$ with $f\in M$ and their first derivatives are bounded by a constant that does not depend on $f$. By the theorem of Arzel\`a and Ascoli their restrictions to the ball $|x|\le R$ are a relatively compact set for uniform convergence. So there are finitely many functions $g_1,\dots,g_m$ that vanish for $|x|>R$ such that for every $f\in M$ the norm of $\rho*f-g_i$ in $L^p(\{|x|\le R\})$ is at most $\eps$ for some $i$. Then $\|f-g_i\|_{L^p}\le3\eps$.
\end{proof}

\subsection*{Distributions}

\begin{theorem}\label{t:regularization}\tagat{00SQ}\nobreak 
Let $\rho\in C_c^\infty(\mathbb R^n)$ with $\rho(x)=0$ for $|x|\ge1$ and $\int\rho\,dx=1$, and let $\rho_\eps(x)=\eps^{-n}\rho(x/\eps)$ for $\eps>0$. Let $u\in\mathcal D'(X)$, and let $X_\eps$ be the set of all $x\in X$ whose distance from $\mathbb R^n\setminus X$ is greater than $\eps$. Let $Z$ always be an open set whose closure is a compact subset of $X$, and let $\eps_Z>0$ be a number with $\overline Z\subset X_{\eps_Z}$.
\begin{enumerate}
\item[(a)] The convolution $u*\rho_\eps$ is a smooth function on $X_\eps$. For $\eps\to0$ it converges to $u$ in $\mathcal D'(Z)$, for all $Z$. If $u\in C^k(X)$, then it converges in $C^k(\overline Z)$. If $1\le p<\infty$ and $u\in W^{k,p}_{\rm loc}(X)$, then it converges in $W^{k,p}(Z)$.
\item[(b)] $u$ is a measure if and only if the functions $u*\rho_\eps$, $0<\eps\le\eps_Z$, are bounded in $L^1(Z)$ for all $Z$. For $1<p\le\infty$ we have $u\in L^p_{\rm loc}(X)$ if and only if they are bounded in $L^p(Z)$ for all $Z$. And $u$ is a smooth function if and only if the functions $\partial^\alpha(u*\rho_\eps)$, $0<\eps\le\eps_Z$, are bounded on $Z$ for all $Z$ and $\alpha$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) The first statement follows from Theorem~\ref{t:functionfactor}(b) and Proposition~\ref{p:convolvable}(b). Since $\rho_\eps\to\delta$ in $\mathcal D'(\mathbb R^n)$ by Example~\ref{x:limits}, Theorem~\ref{t:convolutionlimits} with $F=X$, $G=\{|x|\le\eps_Z\}$ and $\Omega=X_{\eps_Z}$ gives $u*\rho_\eps\to u*\delta=u$. Now let $u\in W^{k,p}_{\rm loc}(X)$ or $u\in C^k(X)$, and let $\chi\in C_c^\infty(X)$ be $1$ in the $\eps_Z$-neighbourhood of $Z$. On $Z$ we have $\partial^\alpha(u*\rho_\eps)=(\chi\,\partial^\alpha u)*\rho_\eps$ for $|\alpha|\le k$. We apply Theorem~\ref{t:approximateidentity}(a) to $\chi\,\partial^\alpha u$.

(b) If $u$ is a measure or $u\in L^p_{\rm loc}(X)$, then Minkowski's inequality shows that the functions are bounded. For smooth $u$ we apply this to all $\partial^\alpha u$ and $p=\infty$. Conversely, let the functions be bounded in $L^p(Z)$ with $1<p\le\infty$. This space is the dual space of the separable space $L^q(Z)$ with $1/p+1/q=1$. So there are a sequence $\eps_j\to0$ and a function $f\in L^p(Z)$ with $\int_Z(u*\rho_{\eps_j})\varphi\,dx\to\int_Zf\varphi\,dx$ for all $\varphi\in C_c^\infty(Z)$. By (a) we have $u=f$ on $Z$. For $p=1$ we get a measure in place of $f$, because the bounded measures on $Z$ are the dual space of the separable space of the continuous functions on $Z$ that vanish at infinity. In the last statement a subsequence converges in $C^\infty(Z)$ by Theorem~\ref{t:testspaces}.
\end{proof}

The function $\rho$ does not have to be nonnegative, and we can choose where its support lies. For example, if $\operatorname{supp}\rho$ is contained in the open half-space $x_n>0$ and $u\in\mathcal D'(\mathbb R^n)$ has its support in the half-space $x_n\ge0$, then $u*\rho_\eps$ has its support in the open half-space too. If the support of $u\in\mathcal D'(\mathbb R^n)$ is compact, then we can use functions without compact support in the same way. Let $\gamma_t(x)=(4\pi t)^{-n/2}\exp(-|x|^2/4t)$. By Theorem~\ref{t:convolutionlimits} with $F=\operatorname{supp}u$ and $G=\mathbb R^n$ the functions $(u*\gamma_t)(x)=u(\gamma_t(x-\,\cdot\,))$ converge to $u$ for $t\to0$. They can be extended to entire functions on $\mathbb C^n$.

\begin{theorem}\label{t:translationsmooth}\tagat{00AG}\nobreak 
Let $u\in\mathcal D'(\mathbb R^n)$. The map $a\mapsto\tau_au$ from $\mathbb R^n$ to $\mathcal D'(\mathbb R^n)$ with the strong topology is smooth, and $\partial_a^\alpha(\tau_au)=(-1)^{|\alpha|}\tau_a(\partial^\alpha u)$. For compact sets $K,L\subset\mathbb R^n$ there are numbers $C$ and $k$ such that
\[
\Bigl|\Bigl(\tau_{a+h}u-\sum_{|\alpha|\le N}\frac{(-h)^\alpha}{\alpha!}\,\tau_a(\partial^\alpha u)\Bigr)(\varphi)\Bigr|\le C\,\frac{(|h_1|+\cdots+|h_n|)^{N+1}}{(N+1)!}\,\|\varphi\|_{k+N+1}
\]
for all $N\ge0$, $a\in L$, $h\in\mathbb R^n$ with $|h|\le1$, and $\varphi\in C_c^\infty(K)$.
\end{theorem}

\begin{proof}
By Taylor's formula
\begin{align*}
\varphi(x+a+h)&-\sum_{|\alpha|\le N}\frac{h^\alpha}{\alpha!}\,\partial^\alpha\varphi(x+a)\\
&=(N+1)\int_0^1(1-t)^N\sum_{|\alpha|=N+1}\frac{h^\alpha}{\alpha!}\,\partial^\alpha\varphi(x+a+th)\,dt .
\end{align*}
We apply $u$ to both sides as functions of $x$. The supports are contained in a compact set that depends only on $K$ and $L$, and there $|u(\psi)|\le C\|\psi\|_k$. Since $\sum_{|\alpha|=N+1}|h^\alpha|/\alpha!=(|h_1|+\cdots+|h_n|)^{N+1}/(N+1)!$, the estimate follows. For $N=0$ it shows that $a\mapsto\tau_au$ is continuous for the strong topology, because the norms $\|\varphi\|_{k+1}$ are bounded on every bounded subset of $C_c^\infty(\mathbb R^n)$. For $N=1$ it shows that this map is differentiable with the partial derivatives $-\tau_a(\partial_iu)$. These are maps of the same kind. So the map is smooth.
\end{proof}

\subsection*{The size of the error}

\begin{theorem}\label{t:mollificationrate}\tagat{0K0T}\nobreak 
Let $m\ge1$, and let $\rho$ be a measurable function on $\mathbb R^n$ such that $(1+|x|^m)\rho(x)$ is integrable and
\[
\int\rho\,dx=1,\qquad\int x^\alpha\rho(x)\,dx=0\quad(0<|\alpha|<m) .
\]
Let $\rho_\eps(x)=\eps^{-n}\rho(x/\eps)$ for $\eps>0$.
\begin{enumerate}
\item[(a)] Let $1\le p\le\infty$ and $f\in W^{m,p}(\mathbb R^n)$, and let $|D^mf(x)|$ be the maximum of $|\sum_{|\alpha|=m}\frac{m!}{\alpha!}h^\alpha\partial^\alpha f(x)|$ over all $h\in\mathbb R^n$ with $|h|=1$. Then
\[
\|\rho_\eps*f-f\|_{L^p}\le\frac{\eps^m}{m!}\int|x|^m|\rho(x)|\,dx\;\|D^mf\|_{L^p} .
\]
\item[(b)] Let $\rho$ have compact support, let $u\in\mathcal D'(X)$, and let $Z$ be an open set whose closure is a compact subset of $X$. For $\eps\to0$ we have
\[
\eps^{-m}(\rho_\eps*u-u)\to(-1)^m\sum_{|\alpha|=m}\frac1{\alpha!}\int x^\alpha\rho(x)\,dx\;\partial^\alpha u\qquad\text{in }\mathcal D'(Z) .
\]
\end{enumerate}
\end{theorem}

So the error is of the order $\eps^m$ and in general not smaller. For an even function $\rho$ we can take $m=2$. If $\rho\ge0$, then $m\le2$, because the integral of $|x|^2\rho$ is positive. An example without compact support is the kernel $G_t(x)=(4\pi t)^{-n/2}e^{-|x|^2/(4t)}$ of the heat equation. With $\eps=\sqrt t$, $m=2$ and $\int|x|^2G_1\,dx=2n$ we get $\|G_t*f-f\|_{L^p}\le nt\,\|D^2f\|_{L^p}$.

\begin{proof}
(a) First let $f$ be smooth, with bounded derivatives up to the order $m$. Taylor's formula, multiplied by $\rho(y)$ and integrated, gives
\[
(\rho_\eps*f)(x)-f(x)=(-\eps)^m\int_0^1\frac{(1-t)^{m-1}}{(m-1)!}\int\rho(y)\,q(x-t\eps y,y)\,dy\,dt
\]
with $q(x,y)=\sum_{|\alpha|=m}\frac{m!}{\alpha!}y^\alpha\partial^\alpha f(x)$. We have $|q(x-t\eps y,y)|\le|y|^m|D^mf(x-t\eps y)|$, and the estimate follows from Minkowski's inequality. For $f\in W^{m,p}(\mathbb R^n)$ let $\eta$ be a nonnegative test function with $\int\eta\,dx=1$ and $f_r=f*\eta_r$ with $\eta_r(x)=r^{-n}\eta(x/r)$. The derivatives of $f_r$ up to the order $m$ are bounded, and $|D^mf_r|\le|D^mf|*\eta_r$. So the $L^p$ norm of $\rho_\eps*f_r-f_r$ is not greater than the right side for $f$. For $r\to0$ these functions converge to $\rho_\eps*f-f$ in $L^p(\mathbb R^n)$ if $p<\infty$, and almost everywhere if $p=\infty$, by Theorem~\ref{t:approximateidentity} and dominated convergence.

(b) Let $\varphi\in C_c^\infty(Z)$. For small $\eps$ we have $(\rho_\eps*u-u)(\varphi)=u(\varphi_\eps-\varphi)$ with $\varphi_\eps(x)=\int\rho(y)\varphi(x+\eps y)\,dy$. By Taylor's formula
\[
\eps^{-m}(\varphi_\eps-\varphi)\to\sum_{|\alpha|=m}\frac1{\alpha!}\int y^\alpha\rho(y)\,dy\;\partial^\alpha\varphi
\]
in $C_c^\infty(X)$, and $u(\partial^\alpha\varphi)=(-1)^m(\partial^\alpha u)(\varphi)$.
\end{proof}

\subsection*{A different scale at every point}

\begin{theorem}\label{t:smoothplus}\tagat{00FD}\nobreak 
Let $k\ge0$ be an integer.
\begin{enumerate}
\item[(a)] Let $u\in C^k(X)$, and let $\eta$ be a positive continuous function on $X$. There is a smooth function $g$ on $X$ with $|\partial^\alpha u(x)-\partial^\alpha g(x)|\le\eta(x)$ for all $x\in X$ and $|\alpha|\le k$.
\item[(b)] Let $u$ be a distribution of order at most $k$ on $X$, and let $\eta>0$. There are a smooth function $g$ on $X$ and a distribution $v$ on $\mathbb R^n$ with
\[
u=g+v|_X,\qquad|v(\varphi)|\le\eta\,\|\varphi\|_{k+1}\quad(\varphi\in C_c^\infty(\mathbb R^n)) .
\]
\end{enumerate}
\end{theorem}

In particular every distribution of finite order on $X$ has the same singularities as the restriction of a distribution on $\mathbb R^n$, even if its growth at the boundary of $X$ does not allow an extension.

\begin{proof}
Let $\psi_1,\psi_2,\dots\in C_c^\infty(X)$ be a partition of unity on $X$ with locally finite supports. We choose $r_j>0$ so small that the sets $L_j$ of all $x$ with $\operatorname{dist}(x,\operatorname{supp}\psi_j)\le r_j$ are compact subsets of $X$ and also a locally finite family in $X$. Let $\rho$ and $\rho_\eps$ be as in Theorem~\ref{t:regularization}, and let
\[
g=\sum_j(\psi_ju)*\rho_{\eps_j}\qquad\text{with }0<\eps_j\le r_j .
\]
The support of the term with the index $j$ is contained in $L_j$. So $g$ is a smooth function on $X$.

(a) By Theorem~\ref{t:regularization}(a) we can choose $\eps_j$ such that the derivatives of $\psi_ju-(\psi_ju)*\rho_{\eps_j}$ up to the order $k$ are at most $2^{-j}\min_{L_j}\eta$. The sum of these functions is $u-g$.

(b) There is a constant $C_j$ with $|(\psi_ju)(\varphi)|\le C_j\|\varphi\|_k$ for all $\varphi\in C_c^\infty(\mathbb R^n)$. We have $((\psi_ju)*\rho_\eps)(\varphi)=(\psi_ju)(\varphi_\eps)$ with $\varphi_\eps(x)=\int\rho(y)\varphi(x+\eps y)\,dy$, and $\|\varphi_\eps-\varphi\|_k\le C\eps\|\varphi\|_{k+1}$ with a constant $C$ that depends only on $\rho$ and $n$. So for small $\eps_j$ the distribution $v_j=\psi_ju-(\psi_ju)*\rho_{\eps_j}$ on $\mathbb R^n$ satisfies $|v_j(\varphi)|\le2^{-j}\eta\|\varphi\|_{k+1}$. Let $v=\sum v_j$. For $\varphi\in C_c^\infty(X)$ only finitely many terms are not $0$, and $v(\varphi)=u(\varphi)-\int g\varphi\,dx$.
\end{proof}

In (b) we cannot replace $k+1$ by $k$ if $X\ne\mathbb R^n$ is not empty. Let $a_1,a_2,\dots$ be different points of $X$ that converge to a point of $\mathbb R^n\setminus X$, and let $u=\sum_j2^j\partial_1^k\delta_{a_j}$. Suppose that $u=g+v|_X$ with $g\in C^\infty(X)$ and a distribution $v$ of order at most $k$ on $\mathbb R^n$. Let $\psi\in C_c^\infty(\mathbb R^n)$ be $1$ near $0$, and let $\varphi_j(x)=(x_1-a_{j,1})^k\psi((x-a_j)/\eps_j)$. The norms $\|\varphi_j\|_k$ are bounded, so the numbers $v(\varphi_j)$ are bounded. But if $\eps_j$ is small enough, then $|\int g\varphi_j\,dx|\le1$ and $|u(\varphi_j)|=2^jk!$.

\subsection*{Notes}

Theorem~\ref{t:regularization}(a) contains \cite[Theorem 4.1.4]{HorI}. Theorem~\ref{t:kolmogorov} for bounded sets $M$ is due to Kolmogorov for $1<p<\infty$ and functions that vanish outside a common bounded set, and to Tamarkin, Tulajkov and M.~Riesz in the general case. Sudakov discovered that we do not have to assume that $M$ is bounded. We know these papers only from \cite{HaHo10} and \cite{HHM19}, where the history is told. Theorem~\ref{t:smoothplus}(a) is due to Whitney \cite{Whi34}.

\section{Operators that commute with translations}\label{s:translationinv}

The convolution with a fixed distribution commutes with translations. In this section we show that there are no other continuous operators with this property from $C_c^\infty(\mathbb R^n)$ to $\mathcal D'(\mathbb R^n)$. We determine the distributions that belong to local operators, to positive operators, to operators that satisfy the maximum principle, and to bounded operators from $L^1(\mathbb R^n)$ to $L^q(\mathbb R^n)$. We also prove a theorem of Meisters: a linear form on $C_c^\infty(\mathbb R^n)$ that is invariant under translations is a multiple of the integral, even if we do not assume that it is continuous.

For $a\in\mathbb R^n$ let $\tau_a$ be the translation by $a$, that is, $(\tau_af)(x)=f(x-a)$ for functions $f$ and $(\tau_au)(\varphi)=u(\varphi(\,\cdot\,+a))$ for distributions $u$ on $\mathbb R^n$. Let $\check\varphi(x)=\varphi(-x)$. A linear map $T:C_c^\infty(\mathbb R^n)\to\mathcal D'(\mathbb R^n)$ is called continuous if $\varphi\mapsto(T\varphi)(\psi)$ is continuous on $C_c^\infty(K)$ for every compact set $K\subset\mathbb R^n$ and every $\psi\in C_c^\infty(\mathbb R^n)$.

\subsection*{Continuous operators}

\begin{theorem}\label{t:translationinvariant}\tagat{00M2}\index{translation invariant operators}\nobreak 
Let $T:C_c^\infty(\mathbb R^n)\to\mathcal D'(\mathbb R^n)$ be linear and continuous. The following conditions are equivalent.
\begin{enumerate}
\item[(a)] $T(\tau_a\varphi)=\tau_a(T\varphi)$ for all $\varphi\in C_c^\infty(\mathbb R^n)$ and $a\in\mathbb R^n$.
\item[(b)] $T(\partial_i\varphi)=\partial_i(T\varphi)$ for all $\varphi\in C_c^\infty(\mathbb R^n)$ and $i=1,\dots,n$.
\item[(c)] $T(\varphi*\psi)=(T\varphi)*\psi$ for all $\varphi,\psi\in C_c^\infty(\mathbb R^n)$.
\item[(d)] There is a distribution $u$ on $\mathbb R^n$ with $T\varphi=u*\varphi$ for all $\varphi\in C_c^\infty(\mathbb R^n)$.
\end{enumerate}
The distribution $u$ in \textup{(d)} is unique, and all $T\varphi$ are smooth functions.
\end{theorem}

\begin{proof}
If (d) holds, then (a), (b) and (c) follow from Theorems \ref{t:associative} and \ref{t:convolution}(b), and $T\varphi$ is smooth by Theorem~\ref{t:functionfactor}. Let $\rho_\eps$ be as in Theorem~\ref{t:regularization}. Then $u$ is the limit of $u*\rho_\eps=T\rho_\eps$. So $u$ is unique.

From (a) we get (b), because the difference quotients $h^{-1}(\tau_{-he_i}\varphi-\varphi)$ converge to $\partial_i\varphi$ in $C_c^\infty(\mathbb R^n)$ for $h\to0$, and $h^{-1}(\tau_{-he_i}w-w)\to\partial_iw$ for every distribution $w$. Now let (c) hold. Then
\[
(T\partial_i\varphi)*\psi=T(\partial_i\varphi*\psi)=T(\varphi*\partial_i\psi)=(T\varphi)*\partial_i\psi=(\partial_iT\varphi)*\psi .
\]
For $\psi=\rho_\eps$ and $\eps\to0$ we get (b).

Finally, let (b) hold. Let $K$ and $L$ be closed balls. The bilinear form $(T\varphi)(\psi)$ is continuous in each of the variables $\varphi\in C_c^\infty(K)$ and $\psi\in C_c^\infty(L)$. These are Fr\'echet spaces. So by the theorem of Banach and Steinhaus there are numbers $C$ and $k$ with
\begin{equation}\label{e:bilinear}
|(T\varphi)(\psi)|\le C\,\|\varphi\|_k\,\|\psi\|_k\qquad(\varphi\in C_c^\infty(K),\ \psi\in C_c^\infty(L)) .
\end{equation}
Let $\varphi\in C_c^\infty(K)$. For every $\alpha$ the distribution $\partial^\alpha(T\varphi)=T(\partial^\alpha\varphi)$ has order at most $k$ in the interior of $L$. By Theorem~\ref{t:uniformorder} the distribution $T\varphi$ is a smooth function there. Since $L$ is arbitrary, $T$ is a map from $C_c^\infty(K)$ to $C^\infty(\mathbb R^n)$. Its graph is closed, so it is continuous. Therefore $u(\varphi)=(T\check\varphi)(0)$ is a distribution on $\mathbb R^n$.

For $\varphi,\psi\in C_c^\infty(\mathbb R^n)$ the function $F(a)=(T(\tau_a\varphi))(\tau_a\psi)$ is differentiable by \eqref{e:bilinear}, and
\[
\partial_iF(a)=-(T(\partial_i\tau_a\varphi))(\tau_a\psi)-(T(\tau_a\varphi))(\partial_i\tau_a\psi)=0 ,
\]
because the second term is $(\partial_iT(\tau_a\varphi))(\tau_a\psi)$. So $F$ is constant. This means that $T(\tau_a\varphi)=\tau_a(T\varphi)$. Hence
\[
(T\varphi)(x)=(T(\tau_{-x}\varphi))(0)=u(\varphi(x-\,\cdot\,))=(u*\varphi)(x) . \qedhere
\]
\end{proof}

\begin{theorem}\label{t:specialoperators}\tagat{00MD}\nobreak 
Let $u$ be a distribution on $\mathbb R^n$ and $T\varphi=u*\varphi$ for $\varphi\in C_c^\infty(\mathbb R^n)$.
\begin{enumerate}
\item[(a)] The support of $T\varphi$ is compact for every $\varphi$ if and only if $\operatorname{supp}u$ is compact. This is also necessary and sufficient for the existence of a continuous extension of $T$ to a map from $C^\infty(\mathbb R^n)$ to $C^\infty(\mathbb R^n)$.
\item[(b)] We have $\operatorname{supp}T\varphi\subseteq\operatorname{supp}\varphi$ for every $\varphi$ if and only if $T$ is a differential operator $P(\partial)$ with constant coefficients. If, moreover, $T$ commutes with all orthogonal transformations of $\mathbb R^n$, then $T=p(\Delta)$ with a polynomial $p$ in one variable.
\item[(c)] We have $T\varphi\ge0$ for every $\varphi\ge0$ if and only if $u$ is a positive measure.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $\rho_\eps$ be as in Theorem~\ref{t:regularization} with $\rho\ge0$.

(a) If $\operatorname{supp}u$ is compact, then $\operatorname{supp}T\varphi$ is compact, and $\varphi\mapsto u*\varphi$ is a continuous map from $C^\infty(\mathbb R^n)$ to itself by Theorem~\ref{t:convolutionlimits}. If there is a continuous extension, then $u(\varphi)=(T\check\varphi)(0)$ is continuous for the topology of $C^\infty(\mathbb R^n)$, and $\operatorname{supp}u$ is compact by Theorem~\ref{t:compactsupport}(b). Now let $\operatorname{supp}T\varphi$ be compact for every $\varphi$. Let $K$ be the closed unit ball. The Fr\'echet space $C_c^\infty(K)$ is the union of the closed subspaces of all $\varphi$ with $(T\varphi)(x)=0$ for $|x|\ge N$, $N=1,2,\dots$. By Baire's theorem one of these subspaces has an interior point, and so it is the whole space. For this $N$ we have $(u*\rho_\eps)(x)=0$ for $|x|\ge N$ and $\eps\le1$. For $\eps\to0$ we get $\operatorname{supp}u\subseteq\{|x|\le N\}$.

(b) If the support of $u*\rho_\eps$ is contained in $\operatorname{supp}\rho_\eps$ for all $\eps$, then $\operatorname{supp}u\subseteq\{0\}$. By Theorem~\ref{t:pointsupport} $u$ is a linear combination of derivatives of $\delta$. If $P(\partial)$ commutes with orthogonal transformations, then the polynomial $P$ is invariant under these transformations. So $P(\xi)=P(|\xi|e_1)$ and $P(te_1)=P(-te_1)$. The polynomial $P(te_1)$ in $t$ is even. It has the form $p(t^2)$, and $P(\xi)=p(|\xi|^2)$.

(c) If $T$ has this property, then the functions $u*\rho_\eps$ are nonnegative, and so is their limit $u$. By Theorem~\ref{t:positivemeasure} it is a positive measure. The converse is clear.
\end{proof}

\subsection*{Invariant linear forms}

\begin{theorem}[Meisters]\label{t:meisters}\tagat{0K0U}\index{Meisters's theorem}\nobreak 
\begin{enumerate}
\item[(a)] Let $e_1,\dots,e_n$ be the unit vectors of $\mathbb R^n$, and let $\varphi\in C_c^\infty(\mathbb R^n)$ with $\int\varphi\,dx=0$. There are functions $\psi_i,\psi_i'\in C_c^\infty(\mathbb R^n)$ with
\[
\varphi=\sum_{i=1}^n\bigl(\psi_i-\tau_{e_i}\psi_i\bigr)+\sum_{i=1}^n\bigl(\psi_i'-\tau_{\sqrt2e_i}\psi_i'\bigr) .
\]
\item[(b)] Let $\lambda:C_c^\infty(\mathbb R^n)\to\mathbb C$ be a linear form with $\lambda(\tau_a\varphi)=\lambda(\varphi)$ for all $\varphi$ and for all $a=e_i$ and $a=\sqrt2\,e_i$. There is a number $c$ with $\lambda(\varphi)=c\int\varphi\,dx$ for all $\varphi\in C_c^\infty(\mathbb R^n)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) First we suppose that $\int\varphi(x)\,dx_i=0$ for one $i$ and all values of the other variables. We write $x=(y,t)$ with $t=x_i$, and $y$ for the other variables. The function $\Phi(y,t)=\sum_{k\in\mathbb Z}\varphi(y,t+k)$ is smooth and has the period $1$ in $t$. Its Fourier coefficients are
\[
c_m(y)=\int_0^1\Phi(y,t)e^{-2\pi imt}\,dt=\int\varphi(y,t)e^{-2\pi imt}\,dt .
\]
So $c_0=0$, and by partial integration $\sup_y|m^N\partial^\alpha c_m(y)|$ is bounded for $m\in\mathbb Z$, for all $N$ and $\alpha$. For integers $m\ne0$ and $j$ with $|m\sqrt2-j|\le\frac12$ we have
\[
|m\sqrt2-j|=\frac{|2m^2-j^2|}{|m\sqrt2+j|}\ge\frac1{|m|\sqrt2+|j|}\ge\frac1{4|m|} ,
\]
because $2m^2\ne j^2$ and $|j|\le|m|\sqrt2+\frac12\le2|m|$.
Since $|1-e^{-2\pi is}|\ge4\operatorname{dist}(s,\mathbb Z)$ for real $s$, it follows that $|1-e^{-2\pi im\sqrt2}|\ge1/|m|$. Therefore
\[
\Psi(y,t)=\sum_{m\ne0}\frac{c_m(y)}{1-e^{-2\pi im\sqrt2}}\,e^{2\pi imt}
\]
is a smooth function, and $\Psi(y,t)-\Psi(y,t-\sqrt2)=\Phi(y,t)$. Let $\theta\in C_c^\infty(\mathbb R)$ be a function with $\sum_k\theta(t+k)=1$, as in Example~\ref{x:lattice}, and let $\psi'(y,t)=\theta(t)\Psi(y,t)$. Then $\psi'\in C_c^\infty(\mathbb R^n)$ and $\sum_k\psi'(y,t+k)=\Psi(y,t)$. Let $g=\varphi-(\psi'-\tau_{\sqrt2e_i}\psi')$. This is a test function, and $\sum_kg(y,t+k)=0$ for all $(y,t)$. The function $\psi(y,t)=\sum_{k\ge0}g(y,t-k)$ is smooth. It vanishes if $t$ is small, and also if $t$ is large, because then it is the sum over all $k\in\mathbb Z$. So $\psi\in C_c^\infty(\mathbb R^n)$, and $\psi-\tau_{e_i}\psi=g$.

In the general case let $\eta\in C_c^\infty(\mathbb R)$ with $\int\eta\,dt=1$. Let $\varphi_0=\varphi$, and for $i=1,\dots,n$ let
\[
\varphi_i(x)=\eta(x_1)\cdots\eta(x_i)\int\varphi(s_1,\dots,s_i,x_{i+1},\dots,x_n)\,ds_1\cdots ds_i .
\]
Then $\int(\varphi_{i-1}-\varphi_i)\,dx_i=0$ and $\varphi_n=0$. So $\varphi$ is the sum of the functions $\varphi_{i-1}-\varphi_i$, and we can apply the first part to each of them.

(b) Let $\varphi_1\in C_c^\infty(\mathbb R^n)$ with $\int\varphi_1\,dx=1$. By (a) we have $\lambda(\psi)=0$ for $\psi=\varphi-\varphi_1\int\varphi\,dx$. So $\lambda(\varphi)=\lambda(\varphi_1)\int\varphi\,dx$.
\end{proof}

The number $\sqrt2$ can be replaced by all numbers that are not too close to rational numbers, and by no others.

\begin{proposition}\label{p:nonliouville}\tagat{0K0V}\nobreak 
Let $s$ be a real number. Theorem~\ref{t:meisters}(a) with $s$ in place of $\sqrt2$ is true if and only if there are $c>0$ and $N$ with
\begin{equation}\label{e:nonliouville}
|ms-j|\ge c|m|^{-N}\qquad(m,j\in\mathbb Z,\ m\ne0) .
\end{equation}
The same condition is necessary and sufficient for Theorem~\ref{t:meisters}(b) with $s$ in place of $\sqrt2$.
\end{proposition}

\begin{proof}
If \eqref{e:nonliouville} is satisfied, then $|1-e^{-2\pi ims}|\ge4c|m|^{-N}$ for all integers $m\ne0$, and we can repeat the proof of Theorem~\ref{t:meisters}.

Conversely, let (a) be true for $s$. Let $E$ be the Fr\'echet space of all test functions $\varphi$ with the integral $0$ and with support in $[0,1]^n$. For $l=1,2,\dots$ let $G_l$ be the Fr\'echet space of all families $(\psi_1,\dots,\psi_n,\psi_1',\dots,\psi_n')$ of test functions with support in $[-l,l]^n$ whose sum in (a) belongs to $E$. The images of $G_1,G_2,\dots$ cover $E$. By Baire's theorem one of them is not meagre in $E$, and by the theorem on open mappings this map $G_l\to E$ is open and onto. So there are $C$ and $k$ such that every $\varphi\in E$ is the sum of a family in $G_l$ with $|\psi_1'|\le C\|\varphi\|_k$. Let $\chi$ be a real test function with the integral $1$ and with support in $[0,1]^n$, let $m$ be an integer, and let
\[
\varphi(x)=\chi(x)\bigl(e^{2\pi imx_1}-c_m\bigr),\qquad c_m=\int\chi(x)e^{2\pi imx_1}\,dx .
\]
We multiply the sum in (a) by $e^{-2\pi imx_1}$ and integrate. The function $e^{-2\pi imx_1}$ does not change under the translations by $e_1,\dots,e_n$ and by $se_2,\dots,se_n$. So
\[
1-|c_m|^2=(1-e^{-2\pi ims})\int\psi_1'(x)\,e^{-2\pi imx_1}\,dx .
\]
For $|m|\to\infty$ the left side converges to $1$. The absolute value of the right side is at most a constant times $|m|^k$ times the distance from $ms$ to $\mathbb Z$. This proves \eqref{e:nonliouville} for large $|m|$ with $N=k$. So $s$ is irrational, and for the other numbers $m$ the distance is not $0$ either.

If (a) is false for $s$, then there is a linear form on $C_c^\infty(\mathbb R^n)$ that vanishes on all sums of the form in (a), but not on all test functions with the integral $0$. So (b) is false for $s$.
\end{proof}

For a rational number $s=j/m$ one sees directly that (a) is false: every sum $\varphi$ of this form satisfies $\sum_{k\in\mathbb Z^n}\varphi(x+k/m)=0$ for all $x$.

\subsection*{Operators in $L^p$}

\begin{theorem}\label{t:boundeddistribution}\tagat{0K0W}\nobreak 
Let $1\le p\le\infty$ and $u\in\mathcal D'(\mathbb R^n)$. We have $u*\varphi\in L^p(\mathbb R^n)$ for all $\varphi\in C_c^\infty(\mathbb R^n)$ if and only if $u$ is a finite sum $\sum\partial^\alpha f_\alpha$ with $f_\alpha\in L^p(\mathbb R^n)$.
\end{theorem}

\begin{proof}
If $u$ is such a sum, then $u*\varphi=\sum f_\alpha*\partial^\alpha\varphi$ belongs to $L^p(\mathbb R^n)$. Conversely, let $u*\varphi\in L^p(\mathbb R^n)$ for all $\varphi$, and let $B$ be the closed unit ball. The map $\varphi\mapsto u*\varphi$ from $C_c^\infty(B)$ to $L^p(\mathbb R^n)$ has a closed graph. For if $\varphi_j\to\varphi$ and $u*\varphi_j\to f$ in these spaces, then $u*\varphi_j$ converges to $u*\varphi$ uniformly on compact sets, and $f=u*\varphi$. So there are numbers $C$ and $k$ with
\[
\|u*\varphi\|_{L^p}\le C\,\|\varphi\|_k\qquad(\varphi\in C_c^\infty(B)) .
\]
Let $h\in C_c^k(\mathbb R^n)$ be a function whose support is contained in the interior of $B$. The regularizations $h*\rho_\eps$ converge to $h$ with all derivatives up to the order $k$. So the functions $u*(h*\rho_\eps)$ converge in $L^p(\mathbb R^n)$. Their limit in $\mathcal D'(\mathbb R^n)$ is $u*h$. Hence $u*h\in L^p(\mathbb R^n)$.

Let $E(x)=\prod_i\max(x_i,0)^{k+1}/(k+1)!$ and $\beta=(k+2,\dots,k+2)$. Then $E\in C^k(\mathbb R^n)$ and $\partial^\beta E=\delta$. Let $\chi$ be a test function that is $1$ near $0$ and whose support is contained in the interior of $B$. By the product rule
\begin{equation}\label{e:deltasum}
\delta=\chi\,\partial^\beta E=\sum_{\gamma\le\beta}(-1)^{|\gamma|}\binom\beta\gamma\,\partial^{\beta-\gamma}h_\gamma,\qquad h_\gamma=(\partial^\gamma\chi)E .
\end{equation}
So $u=u*\delta$ is a linear combination of the distributions $\partial^{\beta-\gamma}(u*h_\gamma)$, and $u*h_\gamma\in L^p(\mathbb R^n)$.
\end{proof}

\begin{theorem}[H\"ormander]\label{t:lplq}\tagat{0K0X}\index{translation invariant operators!from Lp to Lq@from $L^p$ to $L^q$}\nobreak 
Let $1\le p<\infty$ and $1\le q\le\infty$, and let $T:L^p(\mathbb R^n)\to L^q(\mathbb R^n)$ be a bounded linear operator that commutes with all translations.
\begin{enumerate}
\item[(a)] There is exactly one distribution $u$ on $\mathbb R^n$ with $T\varphi=u*\varphi$ for all $\varphi\in C_c^\infty(\mathbb R^n)$.
\item[(b)] If $q<p$, then $T=0$.
\item[(c)] If $p=q=1$, then $u$ is a bounded measure and $\|T\|=|u|(\mathbb R^n)$. If $p=1<q$, then $u\in L^q(\mathbb R^n)$ and $\|T\|=\|u\|_{L^q}$. Conversely, for every bounded measure $u$ and every $u\in L^q(\mathbb R^n)$ the convolution with $u$ is such an operator.
\item[(d)] Let $q>1$, $1/p+1/p'=1$ and $1/q+1/q'=1$. The convolution with $u$ is also a bounded operator from $L^{q'}(\mathbb R^n)$ to $L^{p'}(\mathbb R^n)$, with the same norm.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) This follows from Theorem~\ref{t:translationinvariant}, because the inclusions of $C_c^\infty(K)$ in $L^p(\mathbb R^n)$ and of $L^q(\mathbb R^n)$ in $\mathcal D'(\mathbb R^n)$ are continuous.

(b) For $1\le r<\infty$ and $f\in L^r(\mathbb R^n)$ we have
\[
\|f+\tau_af\|_{L^r}\to2^{1/r}\|f\|_{L^r}\qquad(|a|\to\infty) .
\]
This is clear if $f$ has compact support, and these functions are dense. We have $\|Tf+\tau_a(Tf)\|_{L^q}\le\|T\|\,\|f+\tau_af\|_{L^p}$. For $|a|\to\infty$ we get
\[
2^{1/q}\|Tf\|_{L^q}\le2^{1/p}\|T\|\,\|f\|_{L^p} .
\]
So $\|T\|\le2^{1/p-1/q}\|T\|$, and the factor is less than $1$.

(c) Let $\rho_\eps$ be as in Theorem~\ref{t:regularization} with $\rho\ge0$. Then $\|u*\rho_\eps\|_{L^q}\le\|T\|$. As in the proof of Theorem~\ref{t:regularization}(b) the limit $u$ is a function in $L^q(\mathbb R^n)$, or a bounded measure if $q=1$, and its norm is at most $\|T\|$. The converse is Minkowski's inequality.

(d) For $\varphi,\psi\in C_c^\infty(\mathbb R^n)$ the associative law gives
\[
\int(u*\varphi)(-x)\psi(x)\,dx=(u*\varphi*\psi)(0)=\int(u*\psi)(-x)\varphi(x)\,dx .
\]
The left side is at most $\|T\|\,\|\varphi\|_{L^p}\|\psi\|_{L^{q'}}$. So $\|u*\psi\|_{L^{p'}}\le\|T\|\,\|\psi\|_{L^{q'}}$. Since $q'<\infty$, the test functions are dense in $L^{q'}(\mathbb R^n)$. For the opposite inequality of the norms we use the same formula.
\end{proof}

For $p=q=2$ these operators are the multiplications of the Fourier transform by bounded functions; see Theorem~\ref{t:l2multipliers}. Let $1<p<\infty$. By (d) and Theorem~\ref{t:interpolation}, the interpolation theorem of M.~Riesz and Thorin, an operator that is bounded in $L^p(\mathbb R^n)$ and commutes with translations is also bounded in $L^r(\mathbb R^n)$ for all $r$ between $p$ and $p'$, in particular for $r=2$. The principal value of $1/x$ is not a measure. So by (c) the convolution with it is not a bounded operator in $L^1(\mathbb R)$. It is bounded in $L^p(\mathbb R)$ for $1<p<\infty$; this is a theorem of M.~Riesz.

\subsection*{The maximum principle}

\begin{theorem}\label{t:levy}\tagat{0K0Y}\nobreak 
Let $\chi\in C_c^\infty(\mathbb R^n)$ with $0\le\chi\le1$ and $\chi=1$ near $0$. Let $u$ be a linear form on $C_c^\infty(\mathbb R^n)$ with $u(\varphi)\ge0$ for all $\varphi\ge0$ with $\varphi(0)=0$. There are exactly one positive measure $\nu$ on $\mathbb R^n\setminus\{0\}$, one positive semidefinite symmetric real matrix $(a_{ij})$ and numbers $b_1,\dots,b_n,c\in\mathbb C$ such that $\int_{0<|x|<1}|x|^2\,d\nu(x)<\infty$ and
\begin{equation}\label{e:levy}
\begin{split}
u(\varphi)={}&\tfrac12\sum_{i,j}a_{ij}\,\partial_i\partial_j\varphi(0)+\sum_ib_i\,\partial_i\varphi(0)+c\,\varphi(0)\\
&+\int\Bigl(\varphi(x)-\chi(x)\bigl(\varphi(0)+\langle x,\nabla\varphi(0)\rangle\bigr)\Bigr)\,d\nu(x)
\end{split}
\end{equation}
for all $\varphi\in C_c^\infty(\mathbb R^n)$. Conversely, every such formula defines a linear form with this property. In particular $u$ is a distribution of order at most $2$.
\end{theorem}

\begin{proof}
By Theorem~\ref{t:positivemeasure} there is exactly one positive measure $\nu$ on $\mathbb R^n\setminus\{0\}$ with $u(\varphi)=\int\varphi\,d\nu$ for all test functions $\varphi$ that vanish near $0$. Let $\theta$ be a test function with $0\le\theta\le1$ that is $1$ near $0$, and let $\theta_\eps(x)=\theta(x/\eps)$.

Let $h\in C_c^\infty(\mathbb R^n)$ with $h\ge0$ and $h(0)=0$. Then $u(\theta_\eps h)\ge0$, and
\[
u(h)=u(\theta_\eps h)+\int(1-\theta_\eps)h\,d\nu\ge\int(1-\theta_\eps)h\,d\nu .
\]
For $\eps\to0$ we get
\begin{equation}\label{e:levyone}
\int h\,d\nu\le u(h) .
\end{equation}
For $h(x)=\chi(x)|x|^2$ this shows that $\int_{0<|x|<1}|x|^2\,d\nu<\infty$. For $\xi\in\mathbb R^n$ and $h(x)=\chi(x)\langle x,\xi\rangle^2$ it shows that the matrix with the entries $a_{ij}=u(\chi x_ix_j)-\int\chi x_ix_j\,d\nu$ is positive semidefinite.

Let $r$ be a real test function with $|r(x)|\le C|x|^3$ near $0$. We have $|\theta_\eps(x)r(x)|\le C'\eps\,\chi(x)|x|^2$ for small $\eps$. So the functions $C'\eps\chi|x|^2\pm\theta_\eps r$ are nonnegative and vanish at $0$. It follows that $|u(\theta_\eps r)|\le C'\eps\,u(\chi|x|^2)$, and
\[
u(r)=\lim_{\eps\to0}\int(1-\theta_\eps)r\,d\nu=\int r\,d\nu .
\]
For $\varphi\in C_c^\infty(\mathbb R^n)$ we take $r=\varphi-\chi\,\bigl(\varphi(0)+\langle x,\nabla\varphi(0)\rangle+\frac12\sum_{i,j}\partial_i\partial_j\varphi(0)x_ix_j\bigr)$. With $c=u(\chi)$ and $b_i=u(\chi x_i)$ we obtain \eqref{e:levy}. The coefficients are determined by $u$, because \eqref{e:levy} implies these formulas for them.

If $u$ is given by \eqref{e:levy} and $\varphi\ge0$, $\varphi(0)=0$, then $\nabla\varphi(0)=0$ and the matrix $(\partial_i\partial_j\varphi(0))$ is positive semidefinite. So $u(\varphi)\ge0$. The integral over $|x|<1$ is bounded by a constant times $\|\varphi\|_2$, because the integrand is at most a constant times $|x|^2\|\varphi\|_2$ there.
\end{proof}

\begin{corollary}\label{c:maximumprinciple}\tagat{0K0Z}\nobreak 
Let $T$ be a linear map from the real functions in $C_c^\infty(\mathbb R^n)$ to the real functions on $\mathbb R^n$ that commutes with translations. The following conditions are equivalent.
\begin{enumerate}
\item[(a)] If $\varphi(x_0)=\max\varphi\ge0$, then $(T\varphi)(x_0)\le0$.
\item[(b)] There are a positive semidefinite symmetric matrix $(a_{ij})$, real numbers $b_i$, a number $c\ge0$ and a positive measure $\nu$ on $\mathbb R^n\setminus\{0\}$ with $\int\min(1,|y|^2)\,d\nu(y)<\infty$ such that
\begin{multline*}
(T\varphi)(x)=\tfrac12\sum_{i,j}a_{ij}\,\partial_i\partial_j\varphi(x)+\sum_ib_i\,\partial_i\varphi(x)-c\,\varphi(x)\\
+\int\bigl(\varphi(x+y)-\varphi(x)-\chi(y)\langle y,\nabla\varphi(x)\rangle\bigr)\,d\nu(y) ,
\end{multline*}
where $\chi$ is a test function with $0\le\chi\le1$ and $\chi=1$ near $0$.
\end{enumerate}
If, moreover, $\operatorname{supp}T\varphi\subseteq\operatorname{supp}\varphi$ for all $\varphi$, then $\nu=0$, and $T$ is a differential operator of order at most $2$.
\end{corollary}

\begin{proof}
At a point $x_0$ with $\varphi(x_0)=\max\varphi\ge0$ the gradient is $0$, the matrix of the second derivatives is negative semidefinite, and $\varphi(x_0+y)\le\varphi(x_0)$. So (b) implies (a). Now let (a) hold, and let $u(\varphi)=(T\varphi)(0)$. If $\varphi\ge0$ and $\varphi(0)=0$, then $-\varphi$ has its maximum $0$ at the point $0$. So $u(\varphi)\ge0$, and Theorem~\ref{t:levy} gives \eqref{e:levy} with real numbers $b_i$ and $c_0$ in place of $c$. Let $\varphi_R$ be a test function with $\chi\le\varphi_R\le1$ and $\varphi_R(x)=1$ for $|x|\le R$. By (a) we have $0\ge u(\varphi_R)=c_0+\int(\varphi_R-\chi)\,d\nu$. For $R\to\infty$ it follows that $\int(1-\chi)\,d\nu\le-c_0$. So we get (b) for $x=0$ with $c=-c_0-\int(1-\chi)\,d\nu\ge0$, and for all $x$ because $T$ commutes with translations. If $\operatorname{supp}T\varphi\subseteq\operatorname{supp}\varphi$ for all $\varphi$, then $\int\varphi\,d\nu=(T\varphi)(0)=0$ for all test functions $\varphi$ that vanish near $0$.
\end{proof}

These operators are the generators of the semigroups of positive measures $\mu_t$ with $\mu_s*\mu_t=\mu_{s+t}$ and $\mu_t(\mathbb R^n)\le1$ that converge to $\delta$ for $t\to0$; for $\mu_t(\mathbb R^n)=1$ this follows from Theorem~\ref{t:levykhintchine}. In probability theory they belong to the processes with independent and stationary increments, and $\nu$ describes the jumps.

\subsection*{Notes}

The equivalence of (a) and (d) in Theorem~\ref{t:translationinvariant} for operators with values in $C(\mathbb R^n)$ is \cite[Theorem 4.2.1]{HorI}. Theorem~\ref{t:meisters} is due to Meisters \cite{Mei71}, for all numbers $s$ with \eqref{e:nonliouville}. Theorem~\ref{t:boundeddistribution} is due to Schwartz, who calls these distributions bounded if $p=\infty$. Theorem~\ref{t:lplq} is due to H\"ormander \cite{Hor60}. Theorem~\ref{t:levy} and Corollary~\ref{c:maximumprinciple} are the case of constant coefficients of a theorem of Courr\`ege, who describes all operators from $C_c^\infty(X)$ to the locally bounded functions on an open set $X$ with $(T\varphi)(x)\ge0$ for $\varphi\ge0$, $\varphi(x)=0$ \cite[Theorem 1.5 and its corollaries]{Cou66}. The formula itself goes back to L\'evy and Khintchine.

\section{The theorem of supports}\label{s:supports}

The support of a convolution $u*v$ is contained in $\operatorname{supp}u+\operatorname{supp}v$. It can be much smaller, because positive and negative values can cancel each other. For example, if $u$ is the characteristic function of an interval, then the support of $\delta'*u=u'$ consists of the two end points. The theorem of this section says that this cannot happen at the ends: for compact supports the convex hull of $\operatorname{supp}(u*v)$ is the sum of the convex hulls of $\operatorname{supp}u$ and $\operatorname{supp}v$. In one variable this is Titchmarsh's theorem. It has many consequences. A differential operator with constant coefficients does not change the convex hull of a compact support, and the operator of indefinite integration has no other closed invariant subspaces than the obvious ones.

For $E\subseteq\mathbb R^n$ let $\operatorname{ch}E$ be the convex hull of $E$. If $E$ is compact, then $\operatorname{ch}E$ is compact. For $\theta\in\mathbb R^n$ and a distribution $u\ne0$ on $\mathbb R^n$ with compact support let
\[
h_\theta(u)=\max\{\langle x,\theta\rangle:x\in\operatorname{supp}u\} ,
\]
and let $h_\theta(0)=-\infty$. By the theorem of Hahn and Banach $\operatorname{ch}\operatorname{supp}u$ is the set of all $x$ with $\langle x,\theta\rangle\le h_\theta(u)$ for all $\theta$.

\subsection*{The theorem}

\begin{theorem}[Titchmarsh, Lions]\label{t:supports}\tagat{00QI}\index{theorem of supports (Titchmarsh, Lions)}\nobreak 
If $u$ and $v$ are distributions on $\mathbb R^n$ with compact supports, then
\[
\operatorname{ch}\operatorname{supp}(u*v)=\operatorname{ch}\operatorname{supp}u+\operatorname{ch}\operatorname{supp}v .
\]
Here $\varnothing+E=\varnothing$. So $u*v=0$ only if $u=0$ or $v=0$.
\end{theorem}

We have to show that
\begin{equation}\label{e:hadditive}
h_\theta(u*v)=h_\theta(u)+h_\theta(v)
\end{equation}
for all $\theta\in\mathbb R^n$. The sum of two compact convex sets is a compact convex set, and its supporting function is the sum of the two supporting functions. So \eqref{e:hadditive} proves the theorem. The left side is not greater than the right side by Theorem~\ref{t:convolution}(a). For $\theta=0$ the equation says that $u*v\ne0$ if $u\ne0$ and $v\ne0$; this follows from the equation for any other $\theta$. We fix $\theta\ne0$ and write $h$ for $h_\theta$. The proof has three steps. For the second step we give two proofs.

\begin{proof}[Step 1: it is enough to consider test functions]
Let $\rho_\eps$ be as in Theorem~\ref{t:regularization}, and suppose that \eqref{e:hadditive} is true for test functions. Then
\[
h(u*\rho_\eps)+h(v*\rho_\eps)=h(u*v*\rho_\eps*\rho_\eps)\le h(u*v)+2\eps|\theta| .
\]
Let $c<h(u)$. There is a test function $\varphi$ whose support is contained in the half-space $\langle x,\theta\rangle>c$ with $u(\varphi)\ne0$. For small $\eps$ we have $(u*\rho_\eps)(\varphi)\ne0$, and $h(u*\rho_\eps)\ge c$. In the same way $h(v*\rho_\eps)\ge c'$ for small $\eps$ if $c'<h(v)$. So $h(u*v)\ge c+c'$ for all such $c$ and $c'$.
\let\qed\relax
\end{proof}

\begin{proof}[Step 2: equal factors, first proof]
Let $u\in C_c^\infty(\mathbb R^n)$. We show that $2h(u)\le h(u*u)$. Let $\tilde u(x)=\overline{u(-x)}$. For $g\in C_c^\infty(\mathbb R^n)$ we have $\|g\|_{L^2}^2=(g*\tilde g)(0)$. If we apply this to $g=u*\tilde u$ and to $g=u*u$, then we get $(u*\tilde u*u*\tilde u)(0)$ in both cases. So
\begin{equation}\label{e:conjugate}
\|u*\tilde u\|_{L^2}=\|u*u\|_{L^2} .
\end{equation}
Let $D=\partial_1^2\cdots\partial_n^2$. For every compact set $K$ there is a constant $C$ with $\sup|g|\le C\|Dg\|_{L^2}$ for all $g\in C_c^\infty(K)$, because $|g(x)|\le\int|\partial_1\cdots\partial_ng|\,dy$. Now let $K$ be a compact set that contains $\operatorname{supp}u-\operatorname{supp}u$, and let $w=\partial_1\cdots\partial_nu$. Then $D(u*\tilde u)=(-1)^n\,w*\tilde w$ and $D(u*u)=w*w$. By \eqref{e:conjugate} for $w$ we get
\[
\|u\|_{L^2}^2=(u*\tilde u)(0)\le C\,\|w*\tilde w\|_{L^2}=C\,\|w*w\|_{L^2}=C\,\|D(u*u)\|_{L^2} .
\]
The constant depends only on $K$. For $t\ge0$ we apply this to the function $e^{t\langle x,\theta\rangle}u$ in place of $u$. Its convolution with itself is $e^{t\langle x,\theta\rangle}(u*u)$. So there is a constant $C'$ with
\[
\int e^{2t\langle x,\theta\rangle}|u(x)|^2\,dx\le C'(1+t)^{2n}e^{t\,h(u*u)}\qquad(t\ge0) .
\]
If $u(x_0)\ne0$ and $c<\langle x_0,\theta\rangle$, then the left side is at least a positive constant times $e^{2tc}$. For $t\to\infty$ it follows that $2c\le h(u*u)$. Hence $2\langle x_0,\theta\rangle\le h(u*u)$.
\let\qed\relax
\end{proof}

\begin{proof}[Step 2: equal factors, second proof]
First let $n=1$, and let $f$ be a continuous function on $\mathbb R$ with compact support such that $(f*f)(x)=0$ for $x>0$. We show that $f(x)=0$ for $x>0$. For $t>0$ we have
\[
\Bigl(\int e^{tx}f(x)\,dx\Bigr)^2=\int e^{tx}(f*f)(x)\,dx=\int_{-\infty}^0e^{tx}(f*f)(x)\,dx ,
\]
and the absolute value of the right side is at most $\|f*f\|_{L^1}\le\|f\|_{L^1}^2$. So
\begin{equation}\label{e:moments}
\Bigl|\int_0^\infty e^{tx}f(x)\,dx\Bigr|\le2\|f\|_{L^1}\qquad(t>0) .
\end{equation}
Let $s>0$. The numbers
\[
\int_0^\infty\bigl(1-\exp(-e^{t(x-s)})\bigr)f(x)\,dx=\sum_{k\ge1}\frac{(-1)^{k-1}}{k!}\,e^{-kts}\int_0^\infty e^{ktx}f(x)\,dx
\]
converge to $\int_s^\infty f\,dx$ for $t\to\infty$ by dominated convergence. By \eqref{e:moments} the right side is at most $2\|f\|_{L^1}(\exp(e^{-ts})-1)$, and this converges to $0$. So $\int_s^\infty f\,dx=0$ for all $s>0$, and $f(x)=0$ for $x>0$.

Now let $n\ge1$ and $u\in C_c^\infty(\mathbb R^n)$. We may assume that $\theta$ is the first unit vector, and we write $x=(s,y)$ with $y\in\mathbb R^{n-1}$. For $\eta\in\mathbb R^{n-1}$ let $f_\eta(s)=\int e^{-i\langle y,\eta\rangle}u(s,y)\,dy$. Then
\[
(f_\eta*f_\eta)(s)=\int e^{-i\langle y,\eta\rangle}(u*u)(s,y)\,dy=0\qquad(s>h(u*u)) .
\]
By the first part, applied to a translation of $f_\eta$, we have $f_\eta(s)=0$ for $2s>h(u*u)$. This is true for all $\eta$. If we differentiate with respect to $\eta$ at $\eta=0$, then we get $\int y^\alpha u(s,y)\,dy=0$ for all $\alpha$. So $u(s,y)=0$ for all $y$ by the theorem of Weierstrass. This means that $2h(u)\le h(u*u)$.
\let\qed\relax
\end{proof}

\begin{proof}[Step 3: from equal factors to different factors]
Let $u,v\in C_c^\infty(\mathbb R^n)$ be different from $0$. For $j\ge0$ let $h_j$ be the maximum of the numbers $h((pu)*(qv))$ for all monomials $p$ and $q$ with $\deg p+\deg q\le j$. We have $h_0=h(u*v)$, $h_j\le h_{j+1}$ and $h_j\le h(u)+h(v)$. We show that
\begin{equation}\label{e:hconvex}
2h_j\le h_{j-1}+h_{j+1}\qquad(j\ge1) .
\end{equation}
Let $p$ and $q$ be monomials with $\deg p+\deg q\le j$. If $p=q=1$, then $2h(u*v)=2h_0\le h_{j-1}+h_{j+1}$. Otherwise by symmetry we may assume that $p=x_ip_1$ with a monomial $p_1$. Let $q_1=x_iq$ and
\[
g=(pu)*(qv),\qquad g_1=(p_1u)*(qv),\qquad g_2=(p_1u)*(q_1v) .
\]
Since $x_i(f*f')=(x_if)*f'+f*(x_if')$, we have $x_ig_1=g+g_2$ and $g*g=(x_ig_1)*g-g_2*g$. The first term gives $h((x_ig_1)*g)\le h_{j-1}+h_j$. The second term is
\[
g_2*g=(p_1u)*(q_1v)*(pu)*(qv)=\bigl((p_1u)*(qv)\bigr)*\bigl((pu)*(q_1v)\bigr) ,
\]
and so $h(g_2*g)\le h_{j-1}+h_{j+1}$. By step 2 we have $2h(g)\le h(g*g)$. This proves \eqref{e:hconvex}.

If $h_0=-\infty$, then \eqref{e:hconvex} gives $h_1=-\infty$, $h_2=-\infty$, and so on. If $h_0$ is a real number, then the differences $h_{j+1}-h_j\ge0$ increase with $j$. Since the sequence is bounded, they are $0$. So $h_j=h_0$ for all $j$ in both cases. Let $\langle x,\theta\rangle>h_0$. Then $\int u(x-y)\,q(y)v(y)\,dy=0$ for all polynomials $q$. By the theorem of Weierstrass $u(x-y)v(y)=0$ for all $y$. So $u(a)\ne0$ and $v(b)\ne0$ imply $\langle a+b,\theta\rangle\le h_0$. Hence $h(u)+h(v)\le h_0=h(u*v)$.
\end{proof}

\subsection*{Consequences}

\begin{corollary}\label{c:supportsconsequences}\tagat{00EA}\nobreak 
Let $u$ and $v$ be distributions on $\mathbb R^n$ with compact supports.
\begin{enumerate}
\item[(a)] If $P(\partial)\ne0$ is a differential operator with constant coefficients, then $\operatorname{supp}u$ and $\operatorname{supp}P(\partial)u$ have the same convex hull. In particular $u=0$ if $P(\partial)u=0$.
\item[(b)] If $u*v\ne0$ and $\operatorname{supp}(u*v)$ is contained in an affine subspace $V$, then $\operatorname{supp}u$ and $\operatorname{supp}v$ are contained in affine subspaces that are parallel to $V$.
\item[(c)] If $u*v=\delta$, then there are $a\in\mathbb R^n$ and a number $c\ne0$ with $u=c\,\delta_a$ and $v=c^{-1}\delta_{-a}$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) We have $P(\partial)u=(P(\partial)\delta)*u$, and $\operatorname{supp}P(\partial)\delta=\{0\}$.

(b) The convex hull of $\operatorname{supp}(u*v)$ is contained in $V$. It contains $\operatorname{supp}u+b$ for every $b\in\operatorname{supp}v$ and $a+\operatorname{supp}v$ for every $a\in\operatorname{supp}u$.

(c) By (b) each of the supports consists of one point. By Theorem~\ref{t:pointsupport} we have $u=P(\partial)\delta_a$ and $v=Q(\partial)\delta_b$ with polynomials $P$ and $Q$. So $P(\partial)Q(\partial)\delta_{a+b}=\delta$. Hence $a+b=0$ and $PQ=1$, and both polynomials are constant.
\end{proof}

\begin{example}\label{x:square}\tagat{0K10}\nobreak 
Let $u$ be the characteristic function of the square $Q=[0,1]^2$, and let $P(\xi)=\sum a_{jk}\xi_1^j\xi_2^k$ be a polynomial. We have $u=f\otimes f$, that is, $u(x)=f(x_1)f(x_2)$, where $f$ is the characteristic function of $[0,1]$, and $f'=\delta_0-\delta_1$. We write
\[
P(\xi)=a_{00}+\xi_1A(\xi_1)+\xi_2B(\xi_2)+\xi_1\xi_2C(\xi) .
\]
Then $P(\partial)u$ is the sum of $a_{00}u$, of $(A(\partial_1)f')\otimes f$ and $f\otimes(B(\partial_2)f')$, and of $C(\partial)(f'\otimes f')$. So there are six cases. If $a_{00}\ne0$, then $\operatorname{supp}P(\partial)u=Q$. If $a_{00}=0$, then the support is the boundary of $Q$ for $A\ne0$, $B\ne0$. It consists of the two edges with $x_1\in\{0,1\}$ for $A\ne0$, $B=0$ and of the other two edges for $A=0$, $B\ne0$. It is the set of the four vertices if $A=B=0$ and $C\ne0$, and it is empty for $P=0$. The convex hull is $Q$ in all cases with $P\ne0$.
\end{example}

For positive measures $\mu$ and $\nu$ that can be convolved over $\mathbb R^n$ there is no cancellation, and $\operatorname{supp}(\mu*\nu)=\operatorname{supp}\mu+\operatorname{supp}\nu$. In general the theorem shows that every extreme point of $\operatorname{ch}\operatorname{supp}u+\operatorname{ch}\operatorname{supp}v$ belongs to $\operatorname{supp}(u*v)$. It is not enough that one of the supports is compact: $(\delta_1-\delta_0)*1=0$. But both supports can be unbounded if they are contained in a closed convex cone that contains no line.

\begin{corollary}\label{c:titchmarsh}\tagat{0K11}\index{Titchmarsh's theorem}\nobreak 
\begin{enumerate}
\item[(a)] Let $\Gamma\subset\mathbb R^n$ be a closed convex cone that contains no line, and let $\theta$ be a vector with $\langle x,\theta\rangle>0$ for all $x\ne0$ in $\Gamma$. For a distribution $u\ne0$ on $\mathbb R^n$ with support in $\Gamma$ let $m(u)=\min\{\langle x,\theta\rangle:x\in\operatorname{supp}u\}$. If $u$ and $v$ are two such distributions, then $u*v\ne0$ and $m(u*v)=m(u)+m(v)$.
\item[(b)] Let $T>0$, and let $f$ and $g$ be integrable functions on $(0,T)$ with $\int_0^xf(x-y)g(y)\,dy=0$ for almost all $x\in(0,T)$. There are numbers $a,b\ge0$ with $a+b\ge T$ such that $f=0$ almost everywhere on $(0,a)\cap(0,T)$ and $g=0$ almost everywhere on $(0,b)\cap(0,T)$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) By Theorem~\ref{t:convolution}(a) we have $\langle x,\theta\rangle\ge m(u)+m(v)$ on $\operatorname{supp}(u*v)$. Let $M>m(u)+m(v)$, and let $\chi$ be a smooth function of $\langle x,\theta\rangle$ that is $1$ for $\langle x,\theta\rangle\le M$ and $0$ for $\langle x,\theta\rangle\ge M+1$. The supports of $u_1=\chi u$ and $v_1=\chi v$ are compact, because $\langle x,\theta\rangle\ge c|x|$ on $\Gamma$ with a number $c>0$. We have $m(u_1)=m(u)$ and $m(v_1)=m(v)$, and $u*v=u_1*v_1$ on the set $\langle x,\theta\rangle<M$, because $\langle x,\theta\rangle\ge0$ on both supports. By \eqref{e:hadditive} with $-\theta$ in place of $\theta$ the number $m(u)+m(v)<M$ is the minimum of $\langle x,\theta\rangle$ on $\operatorname{supp}(u_1*v_1)$. So it belongs to the values on $\operatorname{supp}(u*v)$.

(b) We extend $f$ and $g$ by $0$. If $f=0$ or $g=0$, then the statement is clear. Otherwise let $a=m(f)$ and $b=m(g)$ for $\Gamma=[0,\infty)$ and $\theta=1$. Then $m(f*g)=a+b$ by (a). Since $f*g=0$ on $(0,T)$, we have $a+b\ge T$.
\end{proof}

\begin{theorem}\label{t:volterrasubspaces}\tagat{0K12}\nobreak 
Let $1\le p<\infty$, and let $J$ be the operator $(Jf)(x)=\int_0^xf(y)\,dy$ on $L^p(0,1)$. A closed subspace $M$ of $L^p(0,1)$ satisfies $J(M)\subseteq M$ if and only if there is a number $a\in[0,1]$ such that $M$ is the space of all $f\in L^p(0,1)$ with $f=0$ almost everywhere on $(0,a)$.
\end{theorem}

\begin{proof}
It is clear that these spaces are invariant. Let $M$ be a closed invariant subspace. If $M=0$, then we take $a=1$. Otherwise let $a$ be the largest number such that all $f\in M$ vanish almost everywhere on $(0,a)$. Let $g\in L^q(0,1)$, $1/p+1/q=1$, with $\int_0^1fg\,dx=0$ for all $f\in M$. By the theorem of Hahn and Banach we have to show that $g=0$ almost everywhere on $(a,1)$.

For $k\ge1$ and $f\in M$ we have $(J^kf)(x)=\int_0^xf(x-t)\frac{t^{k-1}}{(k-1)!}\,dt$. So
\[
0=(k-1)!\int_0^1(J^kf)(x)g(x)\,dx=\int_0^1t^{k-1}F(t)\,dt
\]
with $F(t)=\int_t^1f(x-t)g(x)\,dx$.
Since the polynomials are dense in $C([0,1])$, the integrable function $F$ is $0$ almost everywhere. With $g_1(y)=g(1-y)$ we have $F(t)=\int_0^{1-t}f(1-t-y)g_1(y)\,dy$. By Corollary~\ref{c:titchmarsh}(b) with $T=1$ there are numbers $\alpha$ and $\beta$ with $\alpha+\beta\ge1$ such that $f=0$ almost everywhere on $(0,\alpha)$ and $g_1=0$ almost everywhere on $(0,\beta)$, that is, $g=0$ almost everywhere on $(1-\beta,1)$ and so on $(\alpha,1)$. For every $\eps>0$ there is an $f\in M$ that does not vanish almost everywhere on $(0,a+\eps)$. Then $\alpha<a+\eps$. So $g=0$ almost everywhere on $(a,1)$.
\end{proof}

For $p=\infty$ the theorem is false \cite[p.~1034]{Don57}. For example, the continuous functions $f$ on $[0,1]$ with $f(0)=0$ are a closed invariant subspace of $L^\infty(0,1)$.

\subsection*{Notes}

Theorem~\ref{t:supports} was proved by Titchmarsh for $n=1$ \cite{Tit26} and by Lions in general \cite{Lio52}. Many proofs use the theory of entire functions. The first proof given here is H\"ormander's \cite[p.~107--109]{HorI}. According to this book the reduction to equal factors is due to Mikusi\'nski \cite{Mik59}. The second proof for equal factors uses moments, like the proof of Mikusi\'nski and Ryll-Nardzewski \cite{MiRy53}, \cite{Mik53}, which we know only from later papers. A short proof with complex variables and references to other proofs are in \cite{Ran20}. Corollary~\ref{c:supportsconsequences}(b) and Example~\ref{x:square} are \cite[Exercises 4.3.3 and 4.3.4]{HorI}. The remark on positive measures is Exercise 4.3.1 there if one of the supports is compact. Theorem~\ref{t:volterrasubspaces} answers a question of Gelfand. It was proved independently by Agmon, Brodskii and Donoghue; see \cite[p.~1]{AlBe25} for the history. The proof given here is Donoghue's \cite[p.~1033--1034]{Don57}.

\section{Young's inequality and its best constant}\label{s:young}

Let $f\in L^p(\mathbb R^n)$ and $g\in L^q(\mathbb R^n)$ with $1/p+1/q=1+1/r$. Then $f*g\in L^r(\mathbb R^n)$ and $\|f*g\|_{L^r}\le\|f\|_{L^p}\|g\|_{L^q}$. This is Young's inequality. We first prove it in this simple form. If $1<p,q,r<\infty$, then there is a better constant than $1$. The best one is attained by Gaussian functions. We give two proofs. The first proof lets $f^p$ and $g^q$ develop according to the heat equation. The second proof transports $f$ and $g$ to Gaussian functions by a change of variables. Both proofs also give the opposite inequality for exponents less than $1$. At the end there are three consequences: the inequality of Pr\'ekopa and Leindler, the norm of the heat operator from $L^p$ to $L^q$, and the logarithmic Sobolev inequality.

\subsection*{Young's inequality}

\begin{theorem}[Young]\label{t:young}\tagat{010N}\index{Young's inequality}\nobreak 
\begin{enumerate}
\item[(a)] Let $k\ge2$, and let $1\le p_1,\dots,p_k,r\le\infty$ with $1/p_1+\dots+1/p_k=k-1+1/r$. Let $f_j\in L^{p_j}(\mathbb R^n)$. For almost all $x$ the function $f_1(x-y_2-\dots-y_k)f_2(y_2)\cdots f_k(y_k)$ of $(y_2,\dots,y_k)$ is integrable. Let $(f_1*\dots*f_k)(x)$ be its integral. Then
\[
\|f_1*\dots*f_k\|_{L^r}\le\|f_1\|_{L^{p_1}}\cdots\|f_k\|_{L^{p_k}} .
\]
\item[(b)] Let $1\le p\le\infty$. If $\mu$ is a bounded measure on $\mathbb R^n$ and $f\in L^p(\mathbb R^n)$, then $(\mu*f)(x)=\int f(x-y)\,d\mu(y)$ exists for almost all $x$, and $\|\mu*f\|_{L^p}\le|\mu|(\mathbb R^n)\,\|f\|_{L^p}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) We may assume that all functions are non-negative. First let $k=2$, and let us write $f,g,p,q$ for $f_1,f_2,p_1,p_2$. If $r=\infty$, then this is H\"older's inequality. Let $r<\infty$. Since $1/p-1/r=1-1/q\ge0$ and $1/q-1/r=1-1/p\ge0$, we can write
\[
f(x-y)g(y)=\bigl(f(x-y)^pg(y)^q\bigr)^{1/r}\,f(x-y)^{1-p/r}\,g(y)^{1-q/r} .
\]
We apply H\"older's inequality with three factors, where the numbers $1/r$, $1/p-1/r$ and $1/q-1/r$ have the sum $1$. The result is
\[
(f*g)(x)\le\bigl((f^p*g^q)(x)\bigr)^{1/r}\,\|f\|_{L^p}^{1-p/r}\,\|g\|_{L^q}^{1-q/r} .
\]
We take the power $r$ and integrate. Since $\|f^p*g^q\|_{L^1}=\|f\|_{L^p}^p\|g\|_{L^q}^q$, this proves the inequality for $k=2$. Let $k>2$, and let $1/s=1/p_1+\dots+1/p_{k-1}-(k-2)$. Then $1/s\le1$ and $1/s=1/r+(1-1/p_k)\ge0$. By induction $f_1*\dots*f_{k-1}\in L^s$, and the case of two factors gives the assertion.

(b) This is clear for $p=\infty$, and for $p<\infty$ it follows from Minkowski's inequality.
\end{proof}

\subsection*{The best constant}

For $0<p<\infty$ let $p'$ be defined by $1/p+1/p'=1$. So $p'<0$ for $p<1$. Let $A_1=A_\infty=1$ and
\[
A_p=\Bigl(\frac{p^{1/p}}{|p'|^{1/p'}}\Bigr)^{1/2}\qquad(0<p<\infty,\ p\ne1) .
\]
For $p<1$ we also write $\|f\|_{L^p}$ for $(\int|f|^p\,dx)^{1/p}$, and this may be $\infty$.

\begin{theorem}[Beckner, Brascamp and Lieb]\label{t:bestyoung}\tagat{0K13}\index{Young's inequality with the best constant}\nobreak 
Let $0<p,q,r\le\infty$ with $1/p+1/q=1+1/r$, and let $C=A_pA_q/A_r$. Let $f$ and $g$ be non-negative measurable functions on $\mathbb R^n$ with $0<\|f\|_{L^p}<\infty$ and $0<\|g\|_{L^q}<\infty$.
\begin{enumerate}
\item[(a)] If $p,q,r\ge1$, then $\|f*g\|_{L^r}\le C^n\,\|f\|_{L^p}\|g\|_{L^q}$.
\item[(b)] If $p,q,r\le1$, then $\|f*g\|_{L^r}\ge C^n\,\|f\|_{L^p}\|g\|_{L^q}$.
\item[(c)] Let $1<p,q,r<\infty$ or $p,q,r<1$. There is equality if and only if there are a positive definite symmetric matrix $S$, points $x_0,x_1\in\mathbb R^n$ and numbers $c_0,c_1>0$ such that for almost all $x$
\[
f(x)=c_0\,e^{-|p'|\langle S(x-x_0),x-x_0\rangle},\qquad g(x)=c_1\,e^{-|q'|\langle S(x-x_1),x-x_1\rangle} .
\]
\end{enumerate}
\end{theorem}

If $f$ and $g$ are complex-valued, then (a) is also true, because $|f*g|\le|f|*|g|$. If $1<p,q,r<\infty$, then $C<1$. For otherwise there would be equality for Gaussian functions $f$ and $g$ in H\"older's inequality in the proof of Theorem~\ref{t:young}, and then for almost all $x$ the functions $f(x-y)^p$ and $g(y)^q$ of $y$ would be proportional, which is not the case. For example, $C=2/3^{3/4}=0.877\ldots$ for $p=q=4/3$ and $r=2$. For $k$ functions the best constant in Theorem~\ref{t:young}(a) is $(A_{p_1}\cdots A_{p_k}/A_r)^n$. This follows by induction, because the convolution of $e^{-p_1'|x|^2}$ and $e^{-p_2'|x|^2}$ is a multiple of $e^{-s'|x|^2}$ with $1/s'=1/p_1'+1/p_2'$. If $p_j=1$, then we take $G_\eps$ for $f_j$ and let $\eps\to0$.

If $p=1$, $q=1$ or $r=\infty$, then $C=1$. In these cases (a) is contained in Theorem~\ref{t:young}, and (b) follows from Minkowski's inequality, which has the opposite direction for exponents less than $1$. So for the proof let $1<p,q,r<\infty$ or $p,q,r<1$. Let
\[
\alpha=1/p,\quad\beta=1/q,\quad\gamma=1/r,\quad a=\alpha|1-\alpha|,\quad b=\beta|1-\beta| .
\]
Then $\gamma=\alpha+\beta-1$ and $1-\gamma=(1-\alpha)+(1-\beta)$. For $c>0$ let $G_c(x)=(4\pi c)^{-n/2}e^{-|x|^2/(4c)}$. We have $\int G_c\,dx=1$, $G_c*G_{c'}=G_{c+c'}$ and $\|G_c\|_{L^r}=(4\pi c)^{-n/2}(4\pi c\gamma)^{n\gamma/2}$. Moreover
\[
G_a^\alpha=(4\pi a)^{-n\alpha/2}(4\pi|1-\alpha|)^{n/2}\,G_{|1-\alpha|} ,
\]
and the same is true for $b$ and $\beta$. So $G_a^\alpha*G_b^\beta$ is a multiple of $G_{|1-\gamma|}$, and by multiplication of the constants we find
\begin{equation}\label{e:gausspair}
\|G_a^\alpha\|_{L^p}=\|G_b^\beta\|_{L^q}=1,\qquad\|G_a^\alpha*G_b^\beta\|_{L^r}=C^n .
\end{equation}

\begin{proof}[First proof of Theorem~\ref{t:bestyoung}, with the heat equation]
\emph{Step 1.} Let $f$ and $g$ be bounded, and let them be $0$ outside a compact set. For $t>0$ let
\[
u(t,x)=(G_{at}*f^p)(x),\qquad v(t,x)=(G_{bt}*g^q)(x) .
\]
Then $\partial_tu=a\Delta u$ and $\partial_tv=b\Delta v$, where $\Delta$ acts on $x$. Let $w=u^\alpha*v^\beta$, where the convolution is with respect to $x$, and let $Q(t)=\int w(t,x)^r\,dx$. For given $t$ and $x$ let $\langle F\rangle$ be the mean value of a function $F$ of $y$ with respect to the probability measure $w(t,x)^{-1}u(t,x-y)^\alpha v(t,y)^\beta\,dy$, and let $\xi=(\nabla\log u)(t,x-y)$ and $\eta=(\nabla\log v)(t,y)$. We show that
\begin{equation}\label{e:variance}
Q'(t)=\sigma r\int w^r\,\bigl\langle\,|a\xi+b\eta-\langle a\xi+b\eta\rangle|^2\,\bigr\rangle\,dx ,
\end{equation}
where $\sigma=1$ for $r>1$ and $\sigma=-1$ for $r<1$.

Let $t$ be in a compact subset of $(0,\infty)$. There are constants $c,C'>0$ with $ce^{-C'|x|^2}\le u\le C'e^{-c|x|^2}$. The derivatives of $G_{at}(x-y)$ with respect to $t$ and $x$ are products of $G_{at}(x-y)$ and polynomials in $x-y$ and $1/t$. So $|\nabla u|\le C'(1+|x|)u$ and $|\partial_tu|+|\Delta u|\le C'(1+|x|^2)u$ with a larger $C'$. The same is true for $v$. Therefore we can differentiate $w$ under the integral sign. Moreover $w$ has estimates of the same form as $u$, and $\langle|y|^2\rangle\le C'(1+|x|^2)$ with a larger $C'$, because the integral of $|y|^2u(t,x-y)^\alpha v(t,y)^\beta$ over the set $|y|\ge K(1+|x|)$ is less than $w(t,x)$ if $K$ is large. So $|\nabla w|\le C'(1+|x|)w$ and $|\partial_tw|+|\Delta w|\le C'(1+|x|^2)w$. It follows that
\[
Q'(t)=r\int w^{r-1}\partial_tw\,dx,\qquad0=\int\operatorname{div}(w^{r-1}\nabla w)\,dx .
\]

Let $\zeta=\nabla w/w$. Since a derivative of a convolution can be applied to either factor, we have $\zeta=\alpha\langle\xi\rangle=\beta\langle\eta\rangle$, and $\Delta w/w$ is equal to each of the three numbers
\[
\alpha\langle\Delta\log u\rangle+\alpha^2\langle|\xi|^2\rangle,\qquad
\beta\langle\Delta\log v\rangle+\beta^2\langle|\eta|^2\rangle,\qquad
\alpha\beta\langle\xi\cdot\eta\rangle .
\]
Here $\Delta\log u$ is taken at $(t,x-y)$ and $\Delta\log v$ at $(t,y)$. Since $\partial_t\log u=a(\Delta\log u+|\xi|^2)$ and $\partial_t\log v=b(\Delta\log v+|\eta|^2)$, it follows that
\begin{align*}
\partial_tw/w&=a\alpha\langle\Delta\log u+|\xi|^2\rangle+b\beta\langle\Delta\log v+|\eta|^2\rangle\\
&=a\alpha(1-\alpha)\langle|\xi|^2\rangle+b\beta(1-\beta)\langle|\eta|^2\rangle+(a+b)\alpha\beta\langle\xi\cdot\eta\rangle .
\end{align*}
Let $\kappa=\gamma|1-\gamma|$. We subtract $r\kappa\int\operatorname{div}(w^{r-1}\nabla w)\,dx=r\kappa\int w^r(\Delta w/w+(r-1)|\zeta|^2)\,dx$ from $Q'(t)$. The result is
\[
r\int w^r\Bigl(a\alpha(1-\alpha)\langle|\xi|^2\rangle+b\beta(1-\beta)\langle|\eta|^2\rangle+(a+b-\kappa)\alpha\beta\langle\xi\cdot\eta\rangle-\kappa(r-1)|\zeta|^2\Bigr)dx .
\]
Now $a=\sigma\alpha(1-\alpha)$, $b=\sigma\beta(1-\beta)$ and $\kappa=\sigma\gamma(1-\gamma)$. From $\gamma=\alpha+\beta-1$ we get $a+b-\kappa=2\sigma(1-\alpha)(1-\beta)$. Also $\kappa(r-1)=\sigma(1-\gamma)^2$. So the expression in the large brackets is
\[
\sigma\bigl(\langle|a\xi+b\eta|^2\rangle-(1-\gamma)^2|\zeta|^2\bigr) .
\]
Since $\langle a\xi+b\eta\rangle=(a/\alpha+b/\beta)\zeta=\sigma(1-\gamma)\zeta$, this proves \eqref{e:variance}.

\emph{Step 2.} We compute the limits of $Q$. There is a sequence $t_j\to0$ with $u(t_j,\cdot)\to f^p$ and $v(t_j,\cdot)\to g^q$ almost everywhere, because these functions converge in $L^1$. For $0<t\le1$ we have $u\le C'e^{-c|x|^2}$ and $v\le C'e^{-c|x|^2}$ with constants that do not depend on $t$. By dominated convergence $w(t_j,x)\to(f*g)(x)$ for all $x$, and $Q(t_j)\to\|f*g\|_{L^r}^r$. For large $t$ let
\[
\tilde u(t,x)=t^{n/2}u(t,\sqrt t\,x)=\int G_a(x-y/\sqrt t)f(y)^p\,dy ,
\]
and let $\tilde v$ be defined in the same way. Since $\alpha+\beta=1+\gamma$, we have $(\tilde u^\alpha*\tilde v^\beta)(x)=t^{n\gamma/2}w(t,\sqrt t\,x)$. So $Q(t)$ does not change if we replace $u$ and $v$ by $\tilde u$ and $\tilde v$. For $t\to\infty$ we have $\tilde u\to\|f\|_{L^p}^pG_a$ and $\tilde v\to\|g\|_{L^q}^qG_b$, and for $t\ge1$ there is again a common bound $C'e^{-c|x|^2}$. By \eqref{e:gausspair} it follows that $Q(t)\to(C^n\|f\|_{L^p}\|g\|_{L^q})^r$.

By \eqref{e:variance} the function $Q$ is increasing for $r>1$ and decreasing for $r<1$. So (a) and (b) are true for the functions $f$ and $g$ of step 1. In general let $f_k(x)=\min(f(x),k)$ for $|x|\le k$ and $f_k(x)=0$ for $|x|>k$, and let $g_k$ be defined in the same way. By monotone convergence (a) and (b) for $f_k$ and $g_k$ imply (a) and (b) for $f$ and $g$.

\emph{Step 3.} We determine the cases of equality. Let there be equality for $f$ and $g$. Let $u,v,w$ be defined by $f$ and $g$ as in step 1, and let $u_k,v_k,w_k,Q_k$ be defined by $f_k$ and $g_k$. For $t>0$ the functions $u(t,\cdot)$ and $v(t,\cdot)$ are bounded and integrable, and $w(t,x)<\infty$ by H\"older's inequality. For $k\to\infty$ the functions $u_k,v_k,w_k$ converge to $u,v,w$, and $\nabla u_k,\nabla v_k$ converge to $\nabla u,\nabla v$. The numbers $Q_k(t)$ lie between the two limits of $Q_k$ in step 2, and because of the equality for $f$ and $g$ these two limits converge to the same number for $k\to\infty$. Hence $\int_{t_1}^{t_2}|Q_k'(t)|\,dt\to0$ for $0<t_1<t_2$. We write the variance in \eqref{e:variance} as half of the double integral of $|a\xi(y)+b\eta(y)-a\xi(z)-b\eta(z)|^2$. By Fatou's lemma this double integral is $0$ for $u$, $v$ and $w$ for almost all $t$ and $x$. By continuity
\[
a(\nabla\log u)(t,x-y)+b(\nabla\log v)(t,y)
\]
does not depend on $y$, for all $t>0$ and $x\in\mathbb R^n$. Let $t$ be fixed, $\varphi=a(\nabla\log u)(t,\cdot)$ and $\psi=b(\nabla\log v)(t,\cdot)$. We compare the values for $y$ and for $0$ and get $\varphi(x)-\varphi(x-y)=\psi(y)-\psi(0)$. For $x=y$ this shows that $L(y)=\varphi(y)-\varphi(0)$ is equal to $\psi(y)-\psi(0)$. So $L(x)=L(x-y)+L(y)$, and the continuous function $L$ is linear. Therefore $a\log u(t,\cdot)$ and $b\log v(t,\cdot)$ are polynomials of degree at most $2$ with the same part of degree $2$. Since $u(t,\cdot)$ is integrable, this part is $-\frac14\langle Mx,x\rangle$ with a positive definite matrix $M$. So there are $x_0,x_1\in\mathbb R^n$ such that
\[
u(t,x)=c\,e^{-\langle M(x-x_0),x-x_0\rangle/(4a)},\qquad v(t,x)=c'\,e^{-\langle M(x-x_1),x-x_1\rangle/(4b)} .
\]
This is true for every $t>0$, where $M,x_0,x_1,c,c'$ can depend on $t$. For $s>t$ we have $u(s,\cdot)=G_{a(s-t)}*u(t,\cdot)$. In coordinates in which $M$ is diagonal one sees that this is a constant times $e^{-\langle M_s(x-x_0),x-x_0\rangle/(4a)}$ with $M_s^{-1}=M^{-1}+s-t$. So $x_0$, $x_1$ and $N=M^{-1}-t$ do not depend on $t$. Since $N+t$ is positive definite for all $t>0$, no eigenvalue of $N$ is negative. There is a sequence $t_j\to0$ with $u(t_j,\cdot)\to f^p$ almost everywhere, and the integral of $u(t,\cdot)$ is $\|f\|_{L^p}^p$ for all $t$. If $0$ were an eigenvalue of $N$, then $u(t,x)\to0$ for $t\to0$ and almost all $x$, and $f$ would be $0$ almost everywhere. So $N$ is positive definite, and $f^p$ is a constant times $e^{-\langle N^{-1}(x-x_0),x-x_0\rangle/(4a)}$. In the same way $g^q$ is a constant times $e^{-\langle N^{-1}(x-x_1),x-x_1\rangle/(4b)}$. Since $\alpha/a=1/|1-\alpha|=|p'|$ and $\beta/b=|q'|$, the functions $f$ and $g$ have the form in (c) with $S=N^{-1}/4$.

Conversely, let $f$ and $g$ have this form. The quotient of the two sides in (a) does not change if we translate $f$ and $g$ or replace them by $f\circ T$ and $g\circ T$ with an invertible linear map $T$. So we may assume that $x_0=x_1=0$ and that $S$ is $\frac14$ times the unit matrix. Then $f$ and $g$ are multiples of $G_a^\alpha$ and $G_b^\beta$, and there is equality by \eqref{e:gausspair}.
\end{proof}

The second proof uses the following inequality in one variable. It connects a problem of maximum for $f$ and $g$ with a problem of minimum for $F$ and $G$.

\begin{lemma}[Barthe]\label{l:barthe}\tagat{0K14}\nobreak 
Let $1<p,q,r<\infty$ with $1/p+1/q=1+1/r$, and let $\theta=r'/p'$. Then $1-\theta=r'/q'$. Let $f,g,F,G$ be non-negative functions on $\mathbb R$ with integral $1$, each of which is positive and continuous on an open interval and $0$ outside of it. Then
\begin{multline*}
\Bigl(\int\Bigl(\int f(x-y)^{1/p}g(y)^{1/q}\,dy\Bigr)^rdx\Bigr)^{1/r}\\
\le\int\Bigl(\int F(\theta s-t)^{r/p}\,G((1-\theta)s+t)^{r/q}\,ds\Bigr)^{1/r}dt .
\end{multline*}
\end{lemma}

\begin{proof}
There is an increasing function $u$ with $\int_{-\infty}^{u(\tau)}f\,dx=\int_{-\infty}^\tau F\,dx$. It is a bijection of class $C^1$ from the interval where $F>0$ to the interval where $f>0$, and $f(u(\tau))u'(\tau)=F(\tau)$. Let $v$ be the corresponding function for $g$ and $G$. The left side of the inequality is the supremum of the integrals
\[
I=\iint f(x-y)^{1/p}g(y)^{1/q}h(x)\,dx\,dy
\]
for all measurable $h\ge0$ with $\int h^{r'}dx=1$. We substitute $x-y=u(\tau_1)$ and $y=v(\tau_2)$ and then $\tau_1=\theta s-t$ and $\tau_2=(1-\theta)s+t$. The second substitution has determinant $1$. Since $1/p'=\theta/r'$ and $1/q'=(1-\theta)/r'$, we get
\[
I=\iint F(\tau_1)^{1/p}G(\tau_2)^{1/q}\bigl(u'(\tau_1)^\theta v'(\tau_2)^{1-\theta}\bigr)^{1/r'}h\bigl(u(\tau_1)+v(\tau_2)\bigr)\,ds\,dt .
\]
For fixed $t$ the derivative of $m(s)=u(\theta s-t)+v((1-\theta)s+t)$ is
\[
\theta u'(\tau_1)+(1-\theta)v'(\tau_2)\ge u'(\tau_1)^\theta v'(\tau_2)^{1-\theta} .
\]
So the integral of $u'(\tau_1)^\theta v'(\tau_2)^{1-\theta}h(m(s))^{r'}$ over $s$ is at most $\int h^{r'}dx=1$. Now we apply H\"older's inequality with the exponents $r$ and $r'$ to the integral over $s$.
\end{proof}

\begin{proof}[Second proof of Theorem~\ref{t:bestyoung}(a) and (b), by transport]
\emph{Step 1: $n=1$.} Let $1<p,q,r<\infty$. For $F=G_a$ and $G=G_b$ the exponent in $F(\theta s-t)^{1/p}G((1-\theta)s+t)^{1/q}$ is $-\frac14$ times
\[
\frac{(\theta s-t)^2}{1-\alpha}+\frac{((1-\theta)s+t)^2}{1-\beta}=\frac1{1-\gamma}\Bigl(s^2+\frac{t^2}{\theta(1-\theta)}\Bigr),
\]
because $1-\alpha=\theta(1-\gamma)$ and $1-\beta=(1-\theta)(1-\gamma)$. So this function is a product $\varphi(t)\psi(s)$, and for $f=F=G_a$, $g=G=G_b$ both sides in Lemma~\ref{l:barthe} are equal to $\int\varphi\,dt\,\|\psi\|_{L^r}$. By \eqref{e:gausspair} this number is $C$. If we take only $F=G_a$ and $G=G_b$ in Lemma~\ref{l:barthe}, then we get (a) for $f^{1/p}$ and $g^{1/q}$ in place of $f$ and $g$.

If we take only $f=G_a$ and $g=G_b$, then the right side is at least $C$ for all $F$ and $G$. Let $F_1(z)=F(-\theta z)^{r/p}$ and $G_1(z)=G((1-\theta)z)^{r/q}$. With $z=s+t/(1-\theta)$ and $x=t/(\theta(1-\theta))$ we have $\theta s-t=-\theta(x-z)$ and $(1-\theta)s+t=(1-\theta)z$, so that the right side in Lemma~\ref{l:barthe} is
\[
\theta(1-\theta)\int(F_1*G_1)(x)^{1/r}\,dx .
\]
Let $p_1=p/r$, $q_1=q/r$ and $r_1=1/r$. These numbers are less than $1$, and $1/p_1+1/q_1=1+1/r_1$. The norms $\|F_1\|_{L^{p_1}}$ and $\|G_1\|_{L^{q_1}}$ do not depend on $F$ and $G$. So the quotient of $\|F_1*G_1\|_{L^{r_1}}$ and $\|F_1\|_{L^{p_1}}\|G_1\|_{L^{q_1}}$ is minimal for $F=G_a$ and $G=G_b$. In this case $F_1$ and $G_1$ are multiples of $e^{-\theta cz^2}$ and $e^{-(1-\theta)cz^2}$ with a number $c>0$, and $|p_1'|:|q_1'|=(1-\alpha):(1-\beta)=\theta:(1-\theta)$. The quotient does not change if we replace $F_1$ and $G_1$ by $F_1(\lambda\,\cdot)$ and $G_1(\lambda\,\cdot)$ with $\lambda>0$. So by \eqref{e:gausspair} for $p_1$, $q_1$ and $r_1$ the minimum is $A_{p_1}A_{q_1}/A_{r_1}$. This is (b), because all $p_1,q_1,r_1<1$ with $1/p_1+1/q_1=1+1/r_1$ can be obtained in this way.

This proves (a) and (b) for functions that are positive and continuous on an open interval and $0$ outside. Let $f$ and $g$ be bounded functions that are $0$ outside a compact set. They are limits almost everywhere of functions of this kind, which have a common bound and are $0$ outside a fixed bounded interval. By dominated convergence (a) and (b) are true for $f$ and $g$, and the general case follows by monotone convergence as in the first proof.

\emph{Step 2: $n>1$.} We suppose that (a) is true for the dimensions $1$ and $n-1$. We write $x=(x_1,x')$ and
\[
\varphi(x_1)=\|f(x_1,\cdot)\|_{L^p(\mathbb R^{n-1})},\qquad\chi(x_1)=\|g(x_1,\cdot)\|_{L^q(\mathbb R^{n-1})} .
\]
Since $(f*g)(x_1,\cdot)$ is the integral of $f(x_1-y_1,\cdot)*g(y_1,\cdot)$ over $y_1$, Minkowski's inequality shows that
\[
\|(f*g)(x_1,\cdot)\|_{L^r(\mathbb R^{n-1})}\le C^{n-1}(\varphi*\chi)(x_1) .
\]
Now (a) for $\varphi$ and $\chi$ gives (a) for $f$ and $g$. For $r<1$ Minkowski's inequality has the opposite direction, and we get (b) in the same way.
\end{proof}

\subsection*{Convex sets and logarithmically concave functions}

If $r$ tends to $\infty$ in Lemma~\ref{l:barthe}, then the integral over $s$ becomes a supremum. The inequality that we get in this way has a direct proof.

\begin{theorem}[Pr\'ekopa, Leindler]\label{t:prekopa}\tagat{0K15}\index{Prekopa-Leindler inequality@Prékopa–Leindler inequality}\nobreak 
Let $0<\theta<1$, and let $f,g,h$ be non-negative measurable functions on $\mathbb R^n$ with
\[
h(\theta x+(1-\theta)y)\ge f(x)^\theta g(y)^{1-\theta}\qquad(x,y\in\mathbb R^n) .
\]
Then $\int h\,dx\ge\bigl(\int f\,dx\bigr)^\theta\bigl(\int g\,dx\bigr)^{1-\theta}$.
\end{theorem}

\begin{proof}
We may assume that $f$, $g$ and $h$ are Borel functions. For otherwise we make $f$ and $g$ smaller and $h$ larger on a set of measure $0$. First let $n=1$. If $A$ and $B$ are non-empty compact subsets of $\mathbb R$, then $|A+B|\ge|A|+|B|$. To see this we translate them so that $\max A=\min B=0$. Then $A\cup B\subseteq A+B$ and $A\cap B=\{0\}$. For the theorem we may assume that $f$ and $g$ are bounded, because we can replace them by $\min(f,k)$ and $\min(g,k)$ and let $k\to\infty$. We may also assume that they are not $0$ and, after multiplication of the three functions by constants, that $\sup f=\sup g=1$. For $0<\lambda<1$ the set where $h\ge\lambda$ contains $\theta A+(1-\theta)B$ for all compact sets $A\subseteq\{f\ge\lambda\}$ and $B\subseteq\{g\ge\lambda\}$. So its measure is at least $\theta|\{f\ge\lambda\}|+(1-\theta)|\{g\ge\lambda\}|$. We integrate over $\lambda$ and get
\[
\int h\,dx\ge\theta\int f\,dx+(1-\theta)\int g\,dx\ge\Bigl(\int f\,dx\Bigr)^\theta\Bigl(\int g\,dx\Bigr)^{1-\theta} .
\]

Let $n>1$, and suppose that the theorem is true for $n-1$. For $x_1,y_1\in\mathbb R$ and $z_1=\theta x_1+(1-\theta)y_1$ the functions $f(x_1,\cdot)$, $g(y_1,\cdot)$ and $h(z_1,\cdot)$ on $\mathbb R^{n-1}$ satisfy the assumption. So the integrals of $f$, $g$ and $h$ over the last $n-1$ variables satisfy the assumption for $n=1$, and the assertion follows from the case $n=1$.
\end{proof}

A function $f\ge0$ is called logarithmically concave if $f(\theta x+(1-\theta)y)\ge f(x)^\theta f(y)^{1-\theta}$ for all $x$, $y$ and $0<\theta<1$. Examples are $e^{-\langle Sx,x\rangle}$ for a positive semidefinite matrix $S$ and the characteristic functions of convex sets.

\begin{corollary}\label{c:logconcave}\tagat{0K16}\index{Brunn-Minkowski inequality@Brunn–Minkowski inequality}\nobreak 
\begin{enumerate}
\item[(a)] If $A$ and $B$ are non-empty compact subsets of $\mathbb R^n$, then $|A+B|^{1/n}\ge|A|^{1/n}+|B|^{1/n}$ (Brunn and Minkowski).
\item[(b)] Let $f$ be a logarithmically concave function on $\mathbb R^n\times\mathbb R^m$ such that $f(x,\cdot)$ is integrable for all $x$. Then $\int f(x,y)\,dy$ is a logarithmically concave function of $x$.
\item[(c)] If $f$ and $g$ are integrable logarithmically concave functions on $\mathbb R^n$, then $f*g$ is logarithmically concave. In particular the solution $u(t,\cdot)=G_t*u_0$ of the heat equation is logarithmically concave for all $t>0$ if its initial value $u_0\in L^1(\mathbb R^n)$ is logarithmically concave.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) If $|A|=0$ or $|B|=0$, then this is clear, because $A+B$ contains translates of $A$ and $B$. Otherwise let $a=|A|^{1/n}$, $b=|B|^{1/n}$ and $\theta=a/(a+b)$. We apply Theorem~\ref{t:prekopa} to the characteristic functions of $a^{-1}A$, $b^{-1}B$ and $\theta a^{-1}A+(1-\theta)b^{-1}B=(a+b)^{-1}(A+B)$. So the last set has measure at least $1$.

(b) For given $x_0,x_1\in\mathbb R^n$ we apply Theorem~\ref{t:prekopa} to the functions $f(x_0,\cdot)$, $f(x_1,\cdot)$ and $f(\theta x_0+(1-\theta)x_1,\cdot)$.

(c) If $\int f\,dx=0$, then $f*g=0$. Let $\int f\,dx>0$. Then the convex set where $f>0$ contains a simplex $B$ of positive measure. We have $f\ge c$ on $B$, where $c>0$ is the least value of $f$ at the vertices. For every $x$ it follows that $f\ge\sqrt{cf(x)}$ on the set $\frac12x+\frac12B$, whose measure is $2^{-n}|B|$. So $\sqrt{cf(x)}\le2^n|B|^{-1}\int f\,dx$, and $f$ is bounded. Therefore $f(x-y)g(y)$ is an integrable function of $y$ for every $x$. It is a logarithmically concave function of $(x,y)$, and (c) follows from (b).
\end{proof}

\subsection*{The heat operator}

The function $G_t*f$ with $t>0$ is the solution of the heat equation $\partial_tu=\Delta u$ with initial value $f$. Theorem~\ref{t:bestyoung} gives the exact norm of the operator $f\mapsto G_t*f$, because its kernel is a Gaussian function.

\begin{corollary}\label{c:heatnorm}\tagat{0K17}\nobreak 
Let $1\le p\le q\le\infty$, $t>0$ and $\delta=1/p-1/q$. For all $f\in L^p(\mathbb R^n)$ we have
\[
\|G_t*f\|_{L^q}\le\Bigl(\frac{A_p}{A_q}\Bigr)^n\Bigl(\frac\delta{4\pi t}\Bigr)^{n\delta/2}\|f\|_{L^p},
\]
where the last factor in front of $\|f\|_{L^p}$ is $1$ for $\delta=0$. The constant is the best possible one. If $1<p<q<\infty$, then there is equality for $f(x)=e^{-p'\delta|x|^2/(4t)}$.
\end{corollary}

\begin{proof}
Let $1/s=1-\delta$. Then $1/p+1/s=1+1/q$ and $s'=1/\delta$. We have $A_s^2=s^{1/s}\delta^\delta$ and $\|G_t\|_{L^s}=(4\pi t)^{-n\delta/2}s^{-n/(2s)}$. So $A_s^n\|G_t\|_{L^s}=(\delta/(4\pi t))^{n\delta/2}$, and the inequality follows from Theorem~\ref{t:bestyoung}(a). If $1<p<q<\infty$, then there is equality by Theorem~\ref{t:bestyoung}(c) with $S=\delta/(4t)$, because $G_t$ is a multiple of $e^{-s'S|x|^2}$. If $p=1$ or $q=\infty$, then the constant is $\|G_t\|_{L^q}$ or $\|G_t\|_{L^{p'}}$, and it is the best possible one by Theorem~\ref{t:lplq}(c), (d). If $p=q$, then the constant is $1$, and the functions $f(x)=e^{-\eps|x|^2}$ with $\eps\to0$ show that it cannot be smaller.
\end{proof}

\begin{corollary}[Logarithmic Sobolev inequality]\label{c:logsobolev}\tagat{0K18}\index{logarithmic Sobolev inequality}\nobreak 
Let $f\in C_c^\infty(\mathbb R^n)$ with $\|f\|_{L^2}=1$. For all $\tau>0$ we have
\[
\int|f|^2\log|f|^2\,dx\le\tau\int|\nabla f|^2\,dx-\frac n2\log(\pi e^2\tau) ,
\]
and therefore
\[
\int|f|^2\log|f|^2\,dx\le\frac n2\log\Bigl(\frac2{\pi en}\int|\nabla f|^2\,dx\Bigr) .
\]
The constants are the best possible ones: for $f(x)=(\pi\tau)^{-n/4}e^{-|x|^2/(2\tau)}$ there is equality.
\end{corollary}

\begin{proof}
For $0\le\delta<1/2$ let $1/q=1/2-\delta$ and $g_\delta=G_{\tau\delta}*f$, with $g_0=f$. By Corollary~\ref{c:heatnorm} with $p=2$ and $t=\tau\delta$ we have
\[
\log\|g_\delta\|_{L^q}\le-n\log A_q-\tfrac12n\delta\log(4\pi\tau)\qquad(0<\delta<1/2) .
\]
For $\delta=0$ both sides are $0$. So the derivative of the left side at $\delta=0$ is not greater than the derivative of the right side. Since
\[
-2\log A_q=(\tfrac12-\delta)\log(\tfrac12-\delta)-(\tfrac12+\delta)\log(\tfrac12+\delta) ,
\]
the derivative of the right side is $n(\log2-1)-\frac n2\log(4\pi\tau)=-\frac n2\log(\pi e^2\tau)$. The functions $g_\delta$ and $\partial_\delta g_\delta=\tau G_{\tau\delta}*\Delta f$ are bounded and have a common integrable majorant for $0\le\delta\le1$, and the derivative of $q=2/(1-2\delta)$ at $\delta=0$ is $4$. So
\[
\frac d{d\delta}\int|g_\delta|^q\,dx\Big|_{\delta=0}=\int\bigl(4|f|^2\log|f|+2\tau\operatorname{Re}(\bar f\Delta f)\bigr)dx .
\]
Since $\int|f|^2dx=1$, the derivative of $\frac1q\log\int|g_\delta|^q\,dx$ at $\delta=0$ is half of this, that is, $\int|f|^2\log|f|^2\,dx-\tau\int|\nabla f|^2\,dx$. This proves the first inequality. The second one is the first one for $\tau=n/(2\int|\nabla f|^2dx)$. For the function $f(x)=(\pi\tau)^{-n/4}e^{-|x|^2/(2\tau)}$ we have $\int|x|^2|f|^2dx=n\tau/2$, and both sides of the first inequality are $-\frac n2\log(\pi e\tau)$. It is a limit of functions in $C_c^\infty(\mathbb R^n)$ with norm $1$ for which both sides converge.
\end{proof}

\subsection*{Notes}

Young proved the inequality for Fourier series \cite{You12}. The best constant was found by Beckner \cite{Bec75} and by Brascamp and Lieb \cite{BrLi76}, who also proved Theorem~\ref{t:bestyoung}(b). With the constant $1$ and for $n=1$ this part is due to Leindler \cite[p.~217]{Lei72}. The first proof given here follows Bennett and Bez \cite[Theorem~1, Corollary~2]{BeBe09}. They remark that the cases of equality can be found from their formula for the derivative, and step 3 carries this out. For an inequality with three functions that is equivalent to (a) the heat equation was used by Carlen, Lieb and Loss \cite{CLL04}. The second proof is Barthe's \cite{Bar98}, with other coordinates; the cases of equality for $n=1$ are determined there too. Theorem~\ref{t:prekopa} is due to Leindler \cite{Lei72} for $n=1$ and to Pr\'ekopa \cite[Theorem~3]{Pre73} in general. Corollary~\ref{c:logconcave}(b) and (c) are Theorems 6 and 7 there. Corollary~\ref{c:heatnorm} and its equivalence with an inequality of the form in Corollary~\ref{c:logsobolev} are due to Weissler \cite{Wei78}. The idea of differentiating such an estimate is Gross's \cite{Gro75}. The second inequality in Corollary~\ref{c:logsobolev} is older: Stam found it in 1959 as an inequality between the entropy and the Fisher information of the probability density $|f|^2$ \cite{Sta59}; see \cite[Section~2]{BGRS14}. The inequality of Hardy, Littlewood and Sobolev for the convolution with $|x|^{-n/q}$, a function that is not in $L^q$, belongs to the theory of potentials and is not proved here.

\section{Transport equations}\label{s:transport}

If we regularize a solution $u$ of a differential equation with variable coefficients, then we get a solution of the same equation with an error, which contains the commutator of the coefficients with the regularization. Friedrichs observed that this error tends to $0$ under weak assumptions. In this section we prove this for coefficients in $W^{1,p}$ and, for the transport equation $\partial_tu+\langle b,\nabla u\rangle=0$, for vector fields $b$ whose derivatives are only measures. It follows that functions of a solution are solutions. This gives the uniqueness of the solutions, and a flow for the vector field $b$, although the ordinary differential equation $x'=b(t,x)$ need not have a unique solution for every initial value.

Let $X\subseteq\mathbb R^n$ be open. Let $\frac1p+\frac1q\le1$, $b\in W^{1,p}_{\rm loc}(X)$ and $u\in L^q_{\rm loc}(X)$. Then $bu$ and $(\partial_jb)u$ are locally integrable, and we define
\[
b\,\partial_ju=\partial_j(bu)-(\partial_jb)u .
\]
This is the usual product if $u\in W^{1,q}_{\rm loc}(X)$, by Theorem~\ref{t:weakrules}(a). For a vector field $b$ whose divergence is a locally integrable function, and $u\in L^\infty_{\rm loc}(X)$, we use the notation $\langle b,\nabla u\rangle=\sum_i\partial_i(b_iu)-(\operatorname{div}b)u$ also if the single derivatives $\partial_jb_i$ are not functions.

In this section $\rho$ is a nonnegative test function on $\mathbb R^n$ with $\int\rho\,dx=1$ and $\rho(x)=0$ for $|x|\ge1$, and $\rho_\eps(x)=\eps^{-n}\rho(x/\eps)$. The set of all $x\in X$ whose distance from $\mathbb R^n\setminus X$ is greater than $\eps$ is $X_\eps$.

\subsection*{Commutators}

\begin{theorem}[Friedrichs, DiPerna, Lions]\label{t:commutator}\tagat{00P3}\index{Friedrichs, DiPerna and Lions, lemma of}\nobreak 
Let $1\le p,q\le\infty$ and $\frac1r=\frac1p+\frac1q\le1$. Let $b\in W^{1,p}_{\rm loc}(X)$, $u\in L^q_{\rm loc}(X)$ and
\[
c_\eps=(b\,\partial_ju)*\rho_\eps-b\,\partial_j(u*\rho_\eps)\qquad\text{on }X_\eps .
\]
\begin{enumerate}
\item[(a)] If $p<\infty$ or $q<\infty$, then $c_\eps\to0$ in $L^r(Z)$ for every open set $Z$ whose closure is a compact subset of $X$.
\item[(b)] If $X=\mathbb R^n$, $|b(x)-b(y)|\le M|x-y|$ for all $x$ and $y$, and $u\in L^q(\mathbb R^n)$, then
\[
\|c_\eps\|_{L^q}\le M\,\|u\|_{L^q}\int\bigl(|y||\partial_j\rho(y)|+\rho(y)\bigr)dy\qquad(\eps>0),
\]
and for $q<\infty$ we have $c_\eps\to0$ in $L^q(\mathbb R^n)$.
\end{enumerate}
\end{theorem}

\begin{proof}
By the definition of $b\,\partial_ju$
\begin{align*}
c_\eps(x)&=\int\bigl(b(y)-b(x)\bigr)u(y)(\partial_j\rho_\eps)(x-y)\,dy-\bigl((u\,\partial_jb)*\rho_\eps\bigr)(x)\\
&=\int\frac{b(x-\eps y)-b(x)}\eps\,u(x-\eps y)\,\partial_j\rho(y)\,dy-\bigl((u\,\partial_jb)*\rho_\eps\bigr)(x) .
\end{align*}
Let the closure of the $\delta$-neighbourhood $Z'$ of $Z$ be a compact subset of $X$. By Theorem~\ref{t:diffquot}(a), applied in the direction of $y$, the norm of $(b(x-\eps y)-b(x))/\eps$ in $L^p(Z)$ is at most $|y|\,\|\,|\nabla b|\,\|_{L^p(Z')}$ for $\eps\le\delta$ and $|y|\le1$. So H\"older's inequality gives
\begin{equation}\label{e:commutatorbound}
\|c_\eps\|_{L^r(Z)}\le C\,\bigl\|\,|\nabla b|\,\bigr\|_{L^p(Z')}\,\|u\|_{L^q(Z')},\qquad C=\int\bigl(|y||\partial_j\rho|+\rho\bigr)dy .
\end{equation}
In the same way we get the inequality in (b).

(a) If $u$ is smooth, then $(b\,\partial_ju)*\rho_\eps$ and $b\,\partial_j(u*\rho_\eps)$ converge to $b\,\partial_ju$ in $L^p(Z)$ if $p<\infty$. For $p=\infty$ the function $b$ is continuous by Theorem~\ref{t:lipschitz}, and both converge uniformly on $Z$. So $c_\eps\to0$ in $L^r(Z)$ for smooth $u$. If $q<\infty$, then the smooth functions are dense in $L^q(Z')$, and (a) follows from \eqref{e:commutatorbound}. Now let $q=\infty$ and $p<\infty$. Then $r=p$. If $b$ is smooth, then we can apply what we have proved to $b\in W^{1,\infty}_{\rm loc}(X)$ and $u\in L^p_{\rm loc}(X)$, and get $c_\eps\to0$ in $L^p(Z)$. In general there are smooth functions near $\overline{Z'}$ that converge to $b$ in $W^{1,p}(Z')$, by Theorem~\ref{t:regularization}(a), and again we use \eqref{e:commutatorbound}.

(b) For $u\in C_c^\infty(\mathbb R^n)$ the functions $c_\eps$ with $\eps\le1$ vanish outside a compact set and converge uniformly to $0$. These functions $u$ are dense in $L^q(\mathbb R^n)$ for $q<\infty$.
\end{proof}

The proof uses neither $\rho\ge0$ nor $\int\rho\,dx=1$, if we write $|\rho(y)|$ in the estimate in (b). The theorem is false for $p=q=\infty$. On $\mathbb R$ let $b(x)=|x|$ and $u(x)=x/|x|$. Then $b\,\partial_xu=\partial_x(x)-1=0$ and $c_\eps(x)=-2|x|\rho_\eps(x)$, whose supremum does not depend on $\eps$. The convergence $c_\eps\to0$ depends on $u$. For $b(x)=x$ on $\mathbb R$ we have $c_\eps=-(\partial_x(x\rho))_\eps*u$, and the norm of this operator on $L^1(\mathbb R)$ does not depend on $\eps$.

\begin{corollary}[Friedrichs]\label{c:weakstrong}\tagat{0K19}\nobreak 
Let $P=\sum_ja_j\partial_j+a_0$, where the $a_j$ for $j\ge1$ are matrices of functions on $\mathbb R^n$ that satisfy a Lipschitz condition, and $a_0$ is a matrix of functions in $L^\infty(\mathbb R^n)$. Let $1\le p<\infty$, and let $u$ be a vector of functions in $L^p(\mathbb R^n)$ such that $Pu$ belongs to $L^p$. Then there are vectors $u_k$ of functions in $C_c^\infty(\mathbb R^n)$ with
\[
u_k\to u\qquad\text{and}\qquad Pu_k\to Pu\qquad\text{in }L^p .
\]
If $p=2$ and the matrices $a_j(x)$ are Hermitian for $j\ge1$, then
\[
2\operatorname{Re}\int\langle Pu,u\rangle\,dx=\int\Bigl\langle\Bigl(a_0+a_0^*-\sum_j\partial_ja_j\Bigr)u,u\Bigr\rangle\,dx .
\]
\end{corollary}

\begin{proof}
Let $\chi\in C_c^\infty(\mathbb R^n)$ be $1$ near $0$ and $\chi_R(x)=\chi(x/R)$. Then $P(\chi_Ru)=\chi_RPu+\sum_j(\partial_j\chi_R)a_ju$. The functions $(\partial_j\chi_R)a_j$ are bounded for $R\ge1$, because $|a_j(x)|\le C(1+|x|)$, and they vanish on every compact set if $R$ is large. So $P(\chi_Ru)\to Pu$ in $L^p$ for $R\to\infty$, and we may assume that $u$ has compact support. Then
\[
P(u*\rho_\eps)-(Pu)*\rho_\eps=a_0(u*\rho_\eps)-(a_0u)*\rho_\eps-\sum_j\bigl((a_j\,\partial_ju)*\rho_\eps-a_j\,\partial_j(u*\rho_\eps)\bigr)
\]
converges to $0$ in $L^p$ by Theorem~\ref{t:commutator}(b). For $u\in C_c^\infty$ the last formula follows from partial integration. In general it holds for the functions $u_k$, and both sides converge.
\end{proof}

For $p=2$ one says that the weak and the strong extension of the operator $P$ in $L^2$ are equal.

\subsection*{Functions of solutions}

Let $u$ be a function of $(t,x)$ with $\partial_tu+\langle b,\nabla u\rangle=f$. If $b$ and $u$ are smooth, then $\partial_t\beta(u)+\langle b,\nabla\beta(u)\rangle=\beta'(u)f$ for every function $\beta\in C^1(\mathbb R)$. We want to prove this for vector fields $b$ whose derivatives are measures. Then there is still a bound like \eqref{e:commutatorbound} for $p=1$ and $q=\infty$, with the total mass of the derivatives, but $c_\eps$ need not converge to $0$. The remaining error depends on the function $\rho$, and it can be made small by a good choice of $\rho$.

\begin{lemma}[Alberti]\label{l:alberti}\tagat{0K1A}\nobreak 
For a real $n\times n$ matrix $M$ let
\[
\Lambda(M,\rho)=\int|\langle My,\nabla\rho(y)\rangle|\,dy .
\]
The infimum of these numbers over all $\rho\in C_c^\infty(\mathbb R^n)$ with $\rho\ge0$, $\int\rho\,dy=1$ and $\rho(y)=0$ for $|y|\ge1$ is $|\operatorname{tr}M|$.
\end{lemma}

\begin{proof}
By partial integration $\int\langle My,\nabla\rho\rangle\,dy=-\operatorname{tr}M$. So $\Lambda(M,\rho)\ge|\operatorname{tr}M|$. For $\lambda>0$ the number $\Lambda(M,\rho)$ does not change if we replace $\rho(y)$ by $\lambda^{-n}\rho(y/\lambda)$. So we can omit the condition on the support. Let $\theta\ge0$ be a test function with integral $1$, and let $\theta_s(y)=e^{-s\operatorname{tr}M}\,\theta(e^{-sM}y)$. The integral of $\theta_s$ is $1$, because $\det e^{sM}=e^{s\operatorname{tr}M}$, and
\[
\partial_s\theta_s=-(\operatorname{tr}M)\,\theta_s-\langle My,\nabla\theta_s\rangle .
\]
For $T>0$ and $\rho=\frac1T\int_0^T\theta_s\,ds$ we get $\langle My,\nabla\rho\rangle=\frac1T(\theta_0-\theta_T)-(\operatorname{tr}M)\rho$. Hence $\Lambda(M,\rho)\le\frac2T+|\operatorname{tr}M|$.
\end{proof}

\begin{theorem}[DiPerna, Lions, Ambrosio]\label{t:renormalization}\tagat{0K1B}\nobreak 
Let $I\subseteq\mathbb R$ be an open interval, and let $b=(b_1,\dots,b_n)$ be a vector of real functions in $L^1_{\rm loc}(I\times X)$ such that the distributions $\partial_jb_i=\partial b_i/\partial x_j$ are measures on $I\times X$ for all $i$ and $j$ and $\operatorname{div}b=\sum_i\partial_ib_i$ is a function in $L^1_{\rm loc}(I\times X)$. Let $u\in L^\infty_{\rm loc}(I\times X)$ be real, $f\in L^1_{\rm loc}(I\times X)$, and
\[
\partial_tu+\langle b,\nabla u\rangle=f .
\]
Then $\partial_t\beta(u)+\langle b,\nabla\beta(u)\rangle=\beta'(u)f$ for every real function $\beta\in C^1(\mathbb R)$.
\end{theorem}

\begin{proof}
\emph{Step 1.} We regularize in the variables $x$ only. For a function $w$ on $I\times X$ let $w^\eps(t,x)=\int w(t,x-\eps y)\rho(y)\,dy$. On $I\times X_\eps$ we have
\[
\partial_tu^\eps+\sum_ib_i\,\partial_iu^\eps=f^\eps-r_\eps,\qquad r_\eps=\sum_i\Bigl(\partial_i\bigl((b_iu)^\eps\bigr)-b_i\,\partial_iu^\eps\Bigr)-\bigl((\operatorname{div}b)u\bigr)^\eps .
\]
All terms on the right-hand sides are locally integrable functions, and the functions $u^\eps$ and $\partial_iu^\eps$ are locally bounded. So $u^\eps\in W^{1,1}_{\rm loc}(I\times X_\eps)$, and by Theorem~\ref{t:weakrules}(c)
\[
\partial_t\beta(u^\eps)+\sum_ib_i\,\partial_i\beta(u^\eps)=\beta'(u^\eps)(f^\eps-r_\eps).
\]
The sum on the left side is $\langle b,\nabla\beta(u^\eps)\rangle$. This follows from the formula
\[
\int\sum_ib_i\,\partial_i\psi\,dt\,dx=-\int(\operatorname{div}b)\psi\,dt\,dx
\]
for $\psi=\varphi\beta(u^\eps)$, where $\varphi$ is a test function. The formula is true for test functions $\psi$, and by regularization also for bounded functions $\psi$ with compact support and bounded derivatives $\partial_i\psi$.

For $\eps\to0$ we have $f^\eps\to f$ and $u^\eps\to u$ in $L^1_{\rm loc}$. There is a sequence $\eps_k\to0$ for which $u^\eps\to u$ almost everywhere. The functions $u^\eps$ are bounded on every compact set. So by dominated convergence the functions $\beta'(u^\eps)r_\eps$ converge in $\mathcal D'(I\times X)$ for this sequence to
\[
\sigma=\beta'(u)f-\partial_t\beta(u)-\langle b,\nabla\beta(u)\rangle .
\]
We have to show that $\sigma=0$.

\emph{Step 2.} As in the proof of Theorem~\ref{t:commutator}
\[
r_\eps(t,x)=\int\sum_i\frac{b_i(t,x-\eps y)-b_i(t,x)}\eps\,u(t,x-\eps y)\,\partial_i\rho(y)\,dy-\bigl((\operatorname{div}b)u\bigr)^\eps(t,x) .
\]
By the theorems of Lebesgue and of Radon and Nikodym there are functions $g_{ij}\in L^1_{\rm loc}(I\times X)$, a positive measure $\nu$ on $I\times X$ that is singular with respect to $dt\,dx$, and bounded Borel functions $M_{ij}$ with
\[
\partial_jb_i=g_{ij}\,dt\,dx+M_{ij}\,\nu .
\]
Since $\operatorname{div}b$ is a function, it is $\sum_ig_{ii}$, and the trace of the matrix $M=(M_{ij})$ is $0$ at $\nu$-almost every point. Let $\tau_z$ be the translation by $z$ in the variables $x$. For $|y|\le1$ the derivative of $b_i(t,x-s\eps y)$ with respect to $s$ is $-\eps\sum_jy_j\,\tau_{s\eps y}(\partial_jb_i)$. Therefore
\begin{equation}\label{e:splitquotient}
\begin{aligned}
\frac{b_i(t,x-\eps y)-b_i(t,x)}\eps\,dt\,dx=&-\int_0^1\sum_jy_j\,\tau_{s\eps y}(g_{ij}\,dt\,dx)\,ds\\
&-\int_0^1\sum_jy_j\,\tau_{s\eps y}(M_{ij}\nu)\,ds .
\end{aligned}
\end{equation}
The first term on the right side is a locally integrable function, and so is the second one, because the left side is. For $\eps\to0$ the first term converges to $-\sum_jy_jg_{ij}$ in $L^1_{\rm loc}$. The contribution of these terms to $r_\eps$ converges in $L^1_{\rm loc}$ to $-\sum_{i,j}g_{ij}\,u\int y_j\,\partial_i\rho(y)\,dy=\sum_ig_{ii}\,u=(\operatorname{div}b)u$, and the last term of $r_\eps$ converges to $-(\operatorname{div}b)u$. So these parts cancel for $\eps\to0$. If the derivatives $\partial_jb_i$ are functions, then $\nu=0$, and the proof is complete.

\emph{Step 3.} In general $\sigma$ is the limit of $\beta'(u^\eps)B_\eps$, where $B_\eps$ is the contribution of the second term in \eqref{e:splitquotient}. Let $K\subset I\times X$ be compact, let $C_1$ be the supremum of $|u|$ on a compact neighbourhood of $K$, and let $C_2=\sup_{|s|\le C_1}|\beta'(s)|$. For $\varphi\in C_c^\infty(I\times X)$ with support in $K$ and small $\eps$
\[
\Bigl|\int\varphi\,\beta'(u^\eps)B_\eps\,dt\,dx\Bigr|\le C_1C_2\int\!\int_0^1\!\int|\varphi(t,x+s\eps y)|\,|\langle My,\nabla\rho(y)\rangle|\,d\nu\,ds\,dy ,
\]
where $M$ is taken at the point $(t,x)$. For $\eps\to0$ we get
\[
|\sigma(\varphi)|\le C_1C_2\int|\varphi|\,\Lambda(M(t,x),\rho)\,d\nu(t,x) .
\]
So $\sigma$ is a measure, and in the interior of $K$ it has a density with respect to $\nu$ whose absolute value is at most $C_1C_2\,\Lambda(M,\rho)$ at $\nu$-almost every point. But $\sigma$ does not depend on $\rho$. We use this for countably many functions $\rho$ that are dense, for the norm of $C^1$, in the set of all functions in Lemma~\ref{l:alberti}. The infimum of $\Lambda(M(t,x),\rho)$ over these functions is $|\operatorname{tr}M(t,x)|$, because $\Lambda(M,\rho)$ is a continuous function of $\rho$. This is $0$ at $\nu$-almost every point. Hence $\sigma=0$.
\end{proof}

\subsection*{The Cauchy problem}

Let $T>0$, and let $b=(b_1,\dots,b_n)$ be a vector of real measurable functions on $(0,T)\times\mathbb R^n$ with the following properties.
\begin{enumerate}
\item[(1)] For every compact set $K\subset\mathbb R^n$ the functions $b_i$ are integrable on $(0,T)\times K$, and the distributions $\partial_jb_i$ are measures on $(0,T)\times\mathbb R^n$ with $|\partial_jb_i|((0,T)\times K)<\infty$.
\item[(2)] $\operatorname{div}b$ is a function, and $|\operatorname{div}b(t,x)|\le k_0(t)$ with $k_0\in L^1(0,T)$.
\item[(3)] $|b(t,x)|\le(1+|x|)\bigl(k_1(t,x)+k_2(t)\bigr)$ with $k_1\in L^1((0,T)\times\mathbb R^n)$ and $k_2\in L^1(0,T)$.
\end{enumerate}
Let $c$ be a real measurable function with $|c(t,x)|\le k_0(t)$, and let $u_0\in L^\infty(\mathbb R^n)$ be real. A real function $u\in L^\infty((0,T)\times\mathbb R^n)$ is a \emph{solution of the Cauchy problem}
\[
\partial_tu+\langle b,\nabla u\rangle=cu,\qquad u(0,\,\cdot\,)=u_0
\]
if for all $\varphi\in C_c^\infty([0,T)\times\mathbb R^n)$
\begin{equation}\label{e:weakcauchy}
\int_0^T\!\!\int u\bigl(\partial_t\varphi+\langle b,\nabla\varphi\rangle+(\operatorname{div}b+c)\varphi\bigr)dx\,dt+\int u_0\,\varphi(0,\,\cdot\,)\,dx=0 .
\end{equation}
We can express this without an initial value. Let $u(t,x)=u_0(x)$, $b=0$ and $c=0$ for $-1<t\le0$. Then \eqref{e:weakcauchy} means that $\partial_tu+\langle b,\nabla u\rangle=cu$ on $(-1,T)\times\mathbb R^n$. Because of (1) the extended vector field satisfies the hypotheses of Theorem~\ref{t:renormalization} on $(-1,T)\times\mathbb R^n$.

\begin{theorem}[DiPerna, Lions, Ambrosio]\label{t:transportcauchy}\tagat{0K1C}\index{DiPerna, Lions and Ambrosio, theorem of}\nobreak 
Let $b$ satisfy \textup{(1)}, \textup{(2)} and \textup{(3)}.
\begin{enumerate}
\item[(a)] For all real $u_0\in L^\infty(\mathbb R^n)$ and all real measurable $c$ with $|c(t,x)|\le k_0(t)$ the Cauchy problem has exactly one solution.
\item[(b)] Let $c=0$, and let $u$ be the solution. For every continuous function $\beta:\mathbb R\to\mathbb R$ the function $\beta(u)$ is the solution with the initial value $\beta(u_0)$. After a change on a set of measure $0$ the functions $u(t,\,\cdot\,)$ are defined for all $t\in[0,T]$, and $t\mapsto u(t,\,\cdot\,)$ is a continuous map from $[0,T]$ to $L^p(K)$ for all $p<\infty$ and all compact sets $K$.
\item[(c)] Let $c=0$. Let the vector fields $b^1,b^2,\dots$ satisfy \textup{(1)}, \textup{(2)} and \textup{(3)}, with functions $k_i$ that may depend on the vector field, and let $b^k\to b$ and $\operatorname{div}b^k\to\operatorname{div}b$ in $L^1((0,T)\times K)$ for all compact sets $K$. Let the functions $u_0^k$ be bounded in $L^\infty(\mathbb R^n)$ and converge to $u_0$ in $L^1(K)$ for all $K$. Then the solutions $u^k$ for $b^k$ and $u_0^k$ satisfy
\[
\sup_{0\le t\le T}\|u^k(t,\,\cdot\,)-u(t,\,\cdot\,)\|_{L^p(K)}\to0
\]
for all $p<\infty$ and all compact sets $K$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $u$ be the difference of two solutions. Then $u=0$ for $t<0$. By Theorem~\ref{t:renormalization} with $\beta(s)=s^2$ the function $u^2$ satisfies $\partial_tu^2+\langle b,\nabla u^2\rangle=2cu^2$ on $(-1,T)\times\mathbb R^n$. So for $w\in C_c^\infty(\mathbb R^n)$ and almost all $t\in(0,T)$
\begin{equation}\label{e:weightedenergy}
\int u(t,x)^2w(x)\,dx=\int_0^t\!\!\int u^2\bigl(\langle b,\nabla w\rangle+(\operatorname{div}b+2c)w\bigr)dx\,ds .
\end{equation}
For $R\ge1$ let $w_R(x)=(1+|x|^2/R^2)^{-n}$. This function is integrable, and
\[
(1+|x|)\,|\nabla w_R(x)|\le2n\,\frac{(1+|x|)|x|}{R^2+|x|^2}\,w_R(x)\le3n\,w_R(x) .
\]
By (3) and dominated convergence \eqref{e:weightedenergy} is also true for $w=w_R$, as we see if we use it for $w_R(x)\chi(x/N)$ with a cutoff function $\chi$ and let $N\to\infty$. Let
\[
a_R=\|u\|_{L^\infty}^2\int_0^T\!\!\int k_1(t,x)(1+|x|)|\nabla w_R(x)|\,dx\,dt .
\]
We get for $g_R(t)=\int u(t,x)^2w_R(x)\,dx$
\[
g_R(t)\le a_R+\int_0^t\bigl(3n\,k_2(s)+3k_0(s)\bigr)g_R(s)\,ds .
\]
By Gronwall's inequality $g_R(t)\le a_R\exp\int_0^T(3nk_2+3k_0)\,ds$. For $R\to\infty$ we have $w_R(x)\to1$ and $(1+|x|)|\nabla w_R(x)|\to0$ for all $x$, and $a_R\to0$ by dominated convergence. Hence $u=0$.

To prove the existence we extend $b$, $c$ and $k_0$ by $0$ to all $t\in\mathbb R$, and regularize $b$ and $c$ in all variables, with a product of a function of $t$ and a function of $x$. The smooth functions $b^\eps$ satisfy $|b^\eps(t,x)|\le C_\eps(1+|x|)$, and the functions $|\operatorname{div}b^\eps|$ and $|c^\eps|$ are at most equal to a regularization of $k_0$. So the ordinary differential equation $x'=b^\eps(t,x)$ has a smooth flow $X^\eps$ with $X^\eps(0,x)=x$ on $[0,T]\times\mathbb R^n$. The formula
\[
u^\eps\bigl(t,X^\eps(t,x)\bigr)=(u_0*\rho_\eps)(x)\,\exp\int_0^tc^\eps\bigl(s,X^\eps(s,x)\bigr)ds
\]
defines a solution for $b^\eps$ and $c^\eps$ with $|u^\eps|\le\|u_0\|_{L^\infty}\exp\int_0^Tk_0\,ds$. A sequence of these functions converges weakly, as linear forms on $L^1((0,T)\times\mathbb R^n)$. In \eqref{e:weakcauchy} the factors of $u^\eps$ converge in $L^1$. So the limit $u$ is a solution.

(b) If $\beta\in C^1(\mathbb R)$, then we apply Theorem~\ref{t:renormalization} on $(-1,T)\times\mathbb R^n$, where $\beta(u)=\beta(u_0)$ for $t<0$. A continuous function $\beta$ is a uniform limit of such functions on the interval $|s|\le\|u\|_{L^\infty}$, and \eqref{e:weakcauchy} is preserved.

For $w\in C_c^\infty(\mathbb R^n)$ the function $t\mapsto\int u(t,x)w(x)\,dx$ is equal almost everywhere to a continuous function on $[0,T]$ with the value $\int u_0w\,dx$ at $t=0$, because its derivative is integrable. We use this for countably many functions $w$ that are dense in $L^1(\mathbb R^n)$. Since $u$ is bounded, we can define $u(t,\,\cdot\,)$ for all $t\in[0,T]$ such that $\int u(t,x)w(x)\,dx$ is a continuous function of $t$ for every $w\in L^1(\mathbb R^n)$. Let $v(t,\,\cdot\,)$ be the functions that belong to $u^2$ in the same way. For $0\le t_0<T$ the function $u$ on $(t_0,T)\times\mathbb R^n$ is the solution with the initial value $u(t_0,\,\cdot\,)$ at the time $t_0$. So $u^2$ is the solution with the initial value $u(t_0,\,\cdot\,)^2$, and $v(t_0,\,\cdot\,)=u(t_0,\,\cdot\,)^2$. For $t_0=T$ we get the same if we reverse the time, that is, for the vector field $-b(T-t,x)$. For $t\to t_0$ and nonnegative $w\in L^1(\mathbb R^n)$ it follows that
\[
\int\bigl(u(t,\,\cdot\,)-u(t_0,\,\cdot\,)\bigr)^2w\,dx=\int\bigl(v(t,\,\cdot\,)-2u(t,\,\cdot\,)u(t_0,\,\cdot\,)+u(t_0,\,\cdot\,)^2\bigr)w\,dx\to0 .
\]
Since $u$ is bounded, this implies the continuity in $L^p(K)$ for all $p<\infty$.

(c) If $|u_0^k|\le m$, then $|u^k|\le m$, because for $\beta(s)=\max(|s|-m,0)$ the function $\beta(u^k)$ is the solution with the initial value $0$. So every subsequence of $u^k$ has a subsequence that converges weakly in the sense used in (a). By \eqref{e:weakcauchy} the limit is the solution for $b$ and $u_0$, that is, $u$. Hence $u^k\to u$ weakly, and in the same way $(u^k)^2\to u^2$. For $w\in C_c^\infty(\mathbb R^n)$ the derivatives of the functions $\int u^k(t,x)w(x)\,dx$ of $t$ are bounded by functions that converge in $L^1(0,T)$. So these functions are equicontinuous, and they converge to $\int u(t,x)w(x)\,dx$ uniformly on $[0,T]$. This is also true for all $w\in L^1(\mathbb R^n)$, and for $(u^k)^2$ and $u^2$. If $t_k\to t$, then it follows as in (b) that $\int(u^k(t_k,\,\cdot\,)-u(t,\,\cdot\,))^2w\,dx\to0$ for $w\ge0$. Together with (b) this proves the uniform convergence.
\end{proof}

The following examples show that the conditions (1) and (2) cannot be omitted. For (3) we take the smooth vector field $b(x)=(x_1^2,-2x_1x_2)$ on $\mathbb R^2$. Its divergence is $0$. Let $u(t,x)=1$ for $x_1<-1/t$ and $u(t,x)=0$ otherwise. The line $x_1=-1/t$ moves with the velocity $1/t^2=x_1^2$. So $\partial_tu+\langle b,\nabla u\rangle=0$, and $u$ is a solution with the initial value $0$. It comes from infinity.

\begin{example}\label{x:unboundeddivergence}\tagat{0K1D}\nobreak 
On $\mathbb R$ let $b(x)=x|x|^{-1/2}$. This function belongs to $W^{1,1}_{\rm loc}(\mathbb R)$ and satisfies (1) and (3), but its derivative $\frac12|x|^{-1/2}$ is not bounded. Let $u(t,x)=1$ for $0<x<t^2/4$ and $u(t,x)=0$ otherwise. Then $u$ is a solution with the initial value $0$. For if $\varphi\in C_c^\infty([0,T)\times\mathbb R)$, then
\[
\int_0^{t^2/4}\bigl(\partial_t\varphi+\partial_x(b\varphi)\bigr)dx=\frac d{dt}\int_0^{t^2/4}\varphi(t,x)\,dx ,
\]
because $b(t^2/4)=t/2$ is the derivative of $t^2/4$, and the integral of the right side over $(0,T)$ is $0$. So Theorem~\ref{t:renormalization} applies to $b$, but there is more than one solution.
\end{example}

\begin{example}[Depauw]\label{x:depauw}\tagat{0K1E}\nobreak 
We define a vector field on $(0,\infty)\times\mathbb R^2$. For $k\in\mathbb Z$ let $a=2^{-k}$ and
\[
b(t,x)=\begin{cases}e_1&\text{if }3a<t<4a\text{ and }\lfloor x_2/a\rfloor\equiv1\text{ or }2\pmod4,\\e_2&\text{if }4a<t<6a\text{ and }\lfloor x_1/a\rfloor\equiv1\text{ or }2\pmod4,\end{cases}
\]
and $b(t,x)=0$ otherwise. Then $|b|\le1$ and $\operatorname{div}b=0$, and the derivatives $\partial_jb_i$ are finite measures on $(\delta,T)\times K$ for all $\delta>0$. For $t=3a$ let $u(t,\,\cdot\,)$ be the chessboard function
\[
(-1)^{\lfloor x_1/a\rfloor+\lfloor x_2/a\rfloor} .
\]
In the time from $3a$ to $4a$ the strips with $\lfloor x_2/a\rfloor\equiv1,2$ are moved by $a$ in the direction $e_1$. So $u$ changes its sign on these strips, and $u(4a,x)=(-1)^{\lfloor x_1/a\rfloor+\lfloor x_2/(2a)\rfloor}$. From $4a$ to $6a$ the strips with $\lfloor x_1/a\rfloor\equiv1,2$ are moved by $2a$ in the direction $e_2$, and again $u$ changes its sign there. For $t=6a$ we get the chessboard with $2a$ in place of $a$. So there is a function $u$ on $(0,\infty)\times\mathbb R^2$ with $|u|=1$ and $\partial_tu+\langle b,\nabla u\rangle=0$. For $t\to0$ the functions $u(t,\,\cdot\,)$ converge weakly to $0$. Hence $u$ is a solution with the initial value $0$, although $u\ne0$. But $u^2=1$ is not a solution with the initial value $0$. So the condition $|\partial_jb_i|((0,T)\times K)<\infty$ in (1) is necessary for Theorem~\ref{t:transportcauchy}, although the vector field is bounded and its divergence is $0$.
\end{example}

\subsection*{The flow}

\begin{theorem}[DiPerna, Lions, Ambrosio]\label{t:regularflow}\tagat{0K1F}\index{regular Lagrangian flow}\nobreak 
Let $b$ satisfy \textup{(1)}, \textup{(2)} and $|b(t,x)|\le(1+|x|)k_2(t)$ with $k_2\in L^1(0,T)$.
\begin{enumerate}
\item[(a)] There is a measurable map $X:[0,T]\times\mathbb R^n\to\mathbb R^n$ such that for almost all $x\in\mathbb R^n$
\begin{equation}\label{e:flow}
X(t,x)=x+\int_0^tb\bigl(s,X(s,x)\bigr)ds\qquad(0\le t\le T),
\end{equation}
and such that there is a number $C$ with
\begin{equation}\label{e:compression}
|\{x:X(t,x)\in A\}|\le C\,|A|
\end{equation}
for all $t\in[0,T]$ and all Borel sets $A\subseteq\mathbb R^n$. We can take $C=\exp\int_0^T\|(\operatorname{div}b(t,\,\cdot\,))^-\|_{L^\infty}dt$, where $s^-=\max(-s,0)$.
\item[(b)] If $Y$ is another map with these properties, possibly with another number $C$, then for almost all $x$ we have $Y(t,x)=X(t,x)$ for all $t$.
\item[(c)] Let $u$ be the solution of $\partial_tu+\langle b,\nabla u\rangle=0$ with the initial value $u_0\in L^\infty(\mathbb R^n)$. Then for every $t\in[0,T]$ we have $u(t,X(t,x))=u_0(x)$ for almost all $x$.
\end{enumerate}
\end{theorem}

By \eqref{e:compression} the integral in \eqref{e:flow} does not change for almost all $x$ if we change $b$ on a set of measure $0$. The map $X$ is called the \emph{regular Lagrangian flow}\index{regular Lagrangian flow} of $b$.

\begin{proof}
(b) Let $E\subset\mathbb R^n$ be a bounded measurable set. By \eqref{e:compression} the integral of $|\varphi(t,X(t,x))|$ over $(0,T)\times E$ is at most $C\|\varphi\|_{L^1}$. So there is a function $w\in L^\infty((0,T)\times\mathbb R^n)$ with
\[
\int_0^T\!\!\int_E\varphi(t,X(t,x))\,dx\,dt=\int_0^T\!\!\int w\varphi\,dx\,dt\qquad(\varphi\in L^1((0,T)\times\mathbb R^n)).
\]
For $\varphi\in C_c^\infty([0,T)\times\mathbb R^n)$ the function $\varphi(t,X(t,x))$ of $t$ is absolutely continuous for almost all $x$, and its derivative is the value of $\partial_t\varphi+\langle b,\nabla\varphi\rangle$ at $(t,X(t,x))$. Therefore
\[
\int_0^T\!\!\int w\bigl(\partial_t\varphi+\langle b,\nabla\varphi\rangle\bigr)dx\,dt+\int_E\varphi(0,x)\,dx=0 .
\]
This is \eqref{e:weakcauchy} with $c=-\operatorname{div}b$ and $u_0=\chi_E$. By Theorem~\ref{t:transportcauchy}(a) $w$ is the same function for $X$ and for $Y$. So for every $\varphi\in C_c^\infty(\mathbb R^n)$ the integral of $\varphi(X(t,x))-\varphi(Y(t,x))$ over $(t_1,t_2)\times E$ is $0$ for all $t_1<t_2$ and all $E$. Hence $\varphi(X)=\varphi(Y)$ almost everywhere. We use this for countably many functions $\varphi$ that separate the points of $\mathbb R^n$ and get $X=Y$ almost everywhere on $(0,T)\times\mathbb R^n$. For almost all $x$ both sides are continuous functions of $t$, and so they are equal for all $t$.

(a) Let $b^k$ be regularizations of $b$ as in the proof of Theorem~\ref{t:transportcauchy}(a), for a sequence $\eps_k\to0$ with $\eps_k\le1$, and let $X^k$ be their flows. If $|x|\le R$, then $|X^k(t,x)|\le R_1$ with $R_1=(2+R)\exp\int_0^Tk_2\,dt$. The determinant of the derivative of $X^k(t,x)$ with respect to $x$ is the exponential of the integral of $(\operatorname{div}b^k)(s,X^k(s,x))$ over $(0,t)$, and it is at least $1/C$ with the number $C$ in (a). So \eqref{e:compression} is true for $X^k$.

Let $0<\tau\le T$ and $g\in C_c^\infty(\mathbb R^n)$, and let $v^k(s,x)$ be the value of $g$ at the point that the solution of $x'=b^k$ through $(s,x)$ reaches at the time $\tau$. Then $\partial_sv^k+\langle b^k,\nabla v^k\rangle=0$ for $0<s<\tau$, and $v^k(\tau,\,\cdot\,)=g$. If we reverse the time, then Theorem~\ref{t:transportcauchy}(c) shows that the functions $v^k(0,x)=g(X^k(\tau,x))$ converge in $L^1(K)$ for every compact set $K$. We take functions $g$ with $g(x)=x_i$ for $|x|\le R_1$. So the maps $X^k(\tau,\,\cdot\,)$ converge in $L^1(K)$ to a map $X(\tau,\,\cdot\,)$, for every $\tau$. By dominated convergence they also converge in $L^1((0,T)\times K)$. So we can choose $X$ as a measurable function of $(\tau,x)$. By Fatou's lemma $\int\varphi(X(\tau,x))\,dx\le C\int\varphi\,dx$ for all continuous functions $\varphi\ge0$ with compact support. This gives \eqref{e:compression}.

Let $\delta>0$, and let $\tilde b$ be a continuous vector field with compact support in $(0,T)\times\mathbb R^n$ such that the integral of $|b-\tilde b|$ over $(0,T)\times\{|x|\le R_1\}$ is at most $\delta$. By \eqref{e:compression} the integral of $|b(s,X)-\tilde b(s,X)|$ over $(0,T)\times\{|x|\le R\}$ is at most $C\delta$, and for large $k$ the integral of $|b^k(s,X^k)-\tilde b(s,X^k)|$ is at most $2C\delta$. By dominated convergence $\tilde b(s,X^k)\to\tilde b(s,X)$ in $L^1((0,T)\times\{|x|\le R\})$. Therefore $b^k(s,X^k)\to b(s,X)$ in this space. So \eqref{e:flow} holds for every $t$ for almost all $x$. If we replace $X$ by the right side of \eqref{e:flow}, then we change $X(t,\,\cdot\,)$ only on a set of measure $0$ for every $t$, and now \eqref{e:flow} is true for almost all $x$ for all $t$.

(c) Let $u^k$ be the solution for $b^k$ with the initial value $u_0^k=u_0*\rho_{\eps_k}$. Then $u^k(t,X^k(t,x))=u_0^k(x)$. By Theorem~\ref{t:transportcauchy}(c) $u^k(t,\,\cdot\,)\to u(t,\,\cdot\,)$ in $L^1(K)$ for every compact set $K$. As in the proof of (a) it follows that $u^k(t,X^k(t,x))$ converges to $u(t,X(t,x))$ in $L^1(\{|x|\le R\})$.
\end{proof}

If the derivatives of $b$ are not only measures but functions in $L^p$ with $p>1$, then the uniqueness of the flow has a direct proof, which also shows how fast the approximations converge. It uses the theorem of Hardy and Littlewood on the maximal function.

\begin{proposition}[Crippa, De Lellis]\label{p:logflow}\tagat{0K1G}\nobreak 
Let $b$ and $\tilde b$ be vector fields on $(0,T)\times\mathbb R^n$ with $|b|,|\tilde b|\le(1+|x|)k_2(t)$, and let $X$ and $\tilde X$ satisfy \eqref{e:flow} and \eqref{e:compression} for $b$ and $\tilde b$, with the same number $C$. Let $1<p<\infty$ and $R>0$, let $R_1=(1+R)\exp\int_0^Tk_2\,dt$, and suppose that the number
\[
D=\int_0^T\bigl\|\,|\nabla b(t,\,\cdot\,)|\,\bigr\|_{L^p(\{|x|<5R_1\})}\,dt
\]
is finite. There is a number $A$ that depends only on $n$, $p$, $R$ and $C$ such that for all $\delta>0$ and $t\in[0,T]$
\[
\int_{|x|<R}\log\Bigl(1+\frac{|X(t,x)-\tilde X(t,x)|}\delta\Bigr)dx\le A\,D+\frac C\delta\int_0^T\!\!\int_{|x|<R_1}|b-\tilde b|\,dx\,ds .
\]
\end{proposition}

\begin{proof}
For $x\in\mathbb R^n$ let
\[
m(t,x)=\sup_{0<r\le4R_1}r^{-n}\int_{|z-x|<r}|\nabla b(t,z)|\,dz .
\]
We show that
\begin{equation}\label{e:maximalbound}
|b(t,x)-b(t,y)|\le C_n|x-y|\bigl(m(t,x)+m(t,y)\bigr)
\end{equation}
for almost all $t$, if $x$ and $y$ belong to the ball $|x|<R_1$ and not to an exceptional set of measure $0$, which depends on $t$. Let $r=|x-y|$, let $B_j$ be the ball with the centre $x$ and the radius $2^{1-j}r$, and let $\beta_j$ be the mean value of $b(t,\,\cdot\,)$ on $B_j$. By Theorem~\ref{t:poincareball} with $p=1$ the numbers $|\beta_{j+1}-\beta_j|$ are at most $C_n2^{-j}r\,m(t,x)$, and $\beta_j\to b(t,x)$ for almost all $x$. So $|b(t,x)-\beta_0|\le C_nr\,m(t,x)$. In the same way $|b(t,y)-\beta_0'|\le C_nr\,m(t,y)$, where $\beta_0'$ is the mean value on the ball with the centre $y$ and the radius $r$. This ball is contained in $B_0$. So $|\beta_0-\beta_0'|\le C_nr\,m(t,x)$, again by Theorem~\ref{t:poincareball}.

For almost all $x$ with $|x|<R$ the points $X(t,x)$ and $\tilde X(t,x)$ stay in the ball $|x|<R_1$. The function $\log(1+|X-\tilde X|/\delta)$ is absolutely continuous in $t$, and its derivative is at most
\[
\frac{|b(t,X)-\tilde b(t,\tilde X)|}{\delta+|X-\tilde X|}\le\frac{|b(t,\tilde X)-\tilde b(t,\tilde X)|}\delta+C_n\bigl(m(t,X)+m(t,\tilde X)\bigr)
\]
for almost all $t$. For by \eqref{e:compression} the points $X(t,x)$ and $\tilde X(t,x)$ do not belong to the exceptional set of \eqref{e:maximalbound} for almost all $(t,x)$. We integrate over $t$ and $x$. By \eqref{e:compression} the first term gives at most $C\delta^{-1}\int\!\int_{|x|<R_1}|b-\tilde b|$, and by H\"older's inequality and the theorem of Hardy and Littlewood
\[
\begin{aligned}
\int_{|x|<R}m(t,X(t,x))\,dx&\le C_{n,R}\,C^{1/p}\Bigl(\int_{|y|<R_1}m(t,y)^p\,dy\Bigr)^{1/p}\\
&\le A'\,\bigl\|\,|\nabla b(t,\,\cdot\,)|\,\bigr\|_{L^p(\{|x|<5R_1\})} .\qedhere
\end{aligned}
\]
\end{proof}

If $b=\tilde b$, then the integral on the left is bounded for $\delta\to0$, and it follows that $X=\tilde X$. In general let $\delta<1$ be the last integral in the proposition. Then the set of all $x$ with $|x|<R$ and $|X(t,x)-\tilde X(t,x)|\ge\sqrt\delta$ has at most the measure $2(AD+C)/\log(1/\delta)$.

\subsection*{Notes}

Theorem~\ref{t:commutator}(b) is Friedrichs' lemma \cite{Fri44}; the proof is the one in \cite[Lemma 17.1.5]{HorIII}. For coefficients in $W^{1,p}$ the theorem is due to DiPerna and Lions \cite{DiLi89}. They also proved Theorems \ref{t:renormalization}, \ref{t:transportcauchy} and \ref{t:regularflow} for vector fields with derivatives in $L^1$. Ambrosio extended them to vector fields whose derivatives are measures \cite{Amb04}, and introduced the conditions \eqref{e:flow} and \eqref{e:compression} for the flow. We know these papers from the survey of De Lellis \cite{DeL08}, whose arrangement we follow. There Lemma~\ref{l:alberti} is credited to Alberti \cite[Lemma 4.1]{DeL08}, and it is remarked that a special case, which is due to Bouchut and Ambrosio, is enough if one knows that the singular part of the derivative of a vector field has the rank one \cite[p.~188]{DeL08}. The two terms in \eqref{e:splitquotient} are those in \cite[Proposition~3.2]{DeL08}. The second term is estimated there with the restrictions of $b$ to lines \cite[p.~199, 200]{DeL08}. This is not necessary here, because the second term is an average of translates of the singular part of the measures $\partial_jb_i$. Condition (3) is the one of \cite{DiLi89} in the form of \cite[(1.1)]{ABRV26}.

Example~\ref{x:depauw} is a variant of the example in \cite{Dep03}. An older example with a vector field on $\mathbb R^3$ that does not depend on $t$ is due to Aizenman \cite{Aiz78}. Proposition~\ref{p:logflow} is due to Crippa and De Lellis \cite{CrDe08}. For vector fields in the plane that do not depend on $t$ and have the divergence $0$, Alberti, Bianchini and Crippa found a necessary and sufficient condition for the uniqueness of bounded solutions \cite{ABC14}. Bianchini and Bonicatto extended Ambrosio's theorem to vector fields $b$ for which the condition on the divergence is replaced by the existence of a function $w$ with $\partial_tw+\operatorname{div}(bw)=0$ and $0<c\le w\le C$ \cite{BiBo20}. Vector fields for which only the symmetric part of the derivative is a measure are studied in \cite{ABRV26}. It is said there that the existence of the flow is an open problem for them, even if the divergence is $0$. The solutions in this section are bounded. The exact condition for the uniqueness of solutions in $L^q$ was found in 2026; see \hyperref[s:dist_outlook]{Section~9.2}.

\chapter{Kernels}

Every continuous linear map from test functions to distributions is given by one distribution in both groups of variables, its kernel. This is Schwartz's kernel theorem, and it is the reason why distributions are the right language for linear operators. We prove it in three ways, and we determine the order of the kernel. The deeper reason for the theorem is that the spaces of test functions are nuclear. We develop the theory of nuclear spaces as far as we need it, and we study distributions with values in a locally convex space. Then we ask what the kernel says about the operator: how it moves supports, when the values are smooth functions, and when two operators can be composed. We prove bounds between the spaces $L^p$ and formulas for the trace. At the end we show that a linear map that does not enlarge supports is a differential operator.

\section{Tensor products}\label{s:tensor}

Arbitrary distributions cannot be multiplied. But if $u$ is a distribution in the variables $x$ and $v$ is a distribution in other variables $y$, then there is always a product $u\otimes v$ in the variables $(x,y)$. For functions it is $u(x)v(y)$. The reason is that every test function of $(x,y)$ is a rapidly convergent sum of products $\varphi(x)\psi(y)$. We prove this first. The same expansion will give the kernel theorem in the next section. Then we study distributions of $(x,y)$ that are simple in the variables $y$: those that do not depend on $y$, and those that can be regarded as functions of $y$ whose values are distributions in $x$. This is how we give a meaning to the initial values of a solution of a differential equation.

In this section $X\subseteq\mathbb R^m$ and $Y\subseteq\mathbb R^n$ are open and not empty. The points of $X\times Y$ are $(x,y)$. For a function $\varphi$ on $X$ and a function $\psi$ on $Y$ let $(\varphi\otimes\psi)(x,y)=\varphi(x)\psi(y)$. For $H\in C_c^\infty(X\times Y)$ and $k,l\ge0$ let
\[
\|H\|_{(k,l)}=\max_{|\alpha|\le k,\ |\beta|\le l}\ \sup|\partial_x^\alpha\partial_y^\beta H| .
\]
As in Theorem~\ref{t:testtopology}(c), a set of test functions is bounded if their supports are contained in one compact set and all norms $\|\cdot\|_k$ are bounded on the set.

\subsection*{Test functions on a product}

\begin{theorem}\label{t:productexpansion}\tagat{0K1H}\nobreak 
Let $K\subset X$ and $L\subset Y$ be compact, and let $K'\subset X$ and $L'\subset Y$ be compact neighbourhoods of $K$ and $L$.
\begin{enumerate}
\item[(a)] There are functions $\varphi_p\in C_c^\infty(K')$ and $\psi_q\in C_c^\infty(L')$ and linear forms $c_{pq}$ on $C_c^\infty(K\times L)$, for $p,q=1,2,\dots$, such that
\[
H=\sum_{p,q}c_{pq}(H)\,\varphi_p\otimes\psi_q\qquad(H\in C_c^\infty(K\times L)) ,
\]
where the series converges in $C_c^\infty(K'\times L')$. For every $N$ there are numbers $C$ and $k$ with
\[
\|\varphi_p\|_N\le C\,p^N,\qquad\|\psi_q\|_N\le C\,q^N,\qquad|c_{pq}(H)|\le C\,(p+q)^{-N}\|H\|_k
\]
for all $p$, $q$ and $H$. Moreover, there are linear forms $a_p$ on $C_c^\infty(K)$ and $b_q$ on $C_c^\infty(L)$ with
\[
c_{pq}(\varphi\otimes\psi)=a_p(\varphi)\,b_q(\psi),\qquad\varphi=\sum_pa_p(\varphi)\varphi_p,\qquad\psi=\sum_qb_q(\psi)\psi_q
\]
for all $\varphi\in C_c^\infty(K)$ and $\psi\in C_c^\infty(L)$, where the series converge in $C_c^\infty(K')$ and $C_c^\infty(L')$. For every $N$ there are numbers $C$ and $k$ with $|a_p(\varphi)|\le C\,p^{-N}\|\varphi\|_k$ and $|b_q(\psi)|\le C\,q^{-N}\|\psi\|_k$.
\item[(b)] For every bounded subset $\mathcal B$ of $C_c^\infty(K\times L)$ there are bounded sets $\mathcal B_1\subset C_c^\infty(K')$ and $\mathcal B_2\subset C_c^\infty(L')$ such that every $H\in\mathcal B$ is the sum of a series $\sum\lambda_jf_j\otimes g_j$ with $f_j\in\mathcal B_1$, $g_j\in\mathcal B_2$ and $\sum|\lambda_j|\le1$ that converges in $C_c^\infty(K'\times L')$.
\item[(c)] If $H\in C_c^\infty(K\times L)$ and $H\ge0$, then $H$ is a limit in $C_c^\infty(K'\times L')$ of finite sums $\sum\varphi_i\otimes\psi_i$ with functions $\varphi_i\ge0$ in $C_c^\infty(K')$ and $\psi_i\ge0$ in $C_c^\infty(L')$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $R$ be so large that $K'\times L'$ is contained in the interior of $Q=[-R,R]^{m+n}$. A function $H\in C_c^\infty(K\times L)$ vanishes near the boundary of $Q$. So on $Q$ it agrees with a smooth function that has the period $2R$ in every variable, and it is the sum of the Fourier series of this function. For $\xi\in\mathbb Z^m$ or $\xi\in\mathbb Z^n$ let $e_\xi(x)=\exp(\pi i\langle\xi,x\rangle/R)$ and $|\xi|=\max|\xi_i|$. Let $\xi_1,\xi_2,\dots$ be the elements of $\mathbb Z^m$, numbered in such a way that $|\xi_p|$ does not decrease, and let $\eta_1,\eta_2,\dots$ be the elements of $\mathbb Z^n$, numbered in the same way. Then
\[
H=\sum_{p,q}c_{pq}(H)\,e_{\xi_p}\otimes e_{\eta_q}\quad\text{on }Q ,
\]
where $c_{pq}(H)$ are the Fourier coefficients. Integration by parts shows that $|c_{pq}(H)|\le C_k(1+|\xi_p|+|\eta_q|)^{-k}\|H\|_k$ for every $k$. We choose $\chi\in C_c^\infty(K')$ and $\chi'\in C_c^\infty(L')$ that are $1$ on $K$ and on $L$, and we take $\varphi_p=\chi e_{\xi_p}$ and $\psi_q=\chi'e_{\eta_q}$. Since $H=(\chi\otimes\chi')H$, the function $H$ is the sum of $c_{pq}(H)\,\varphi_p\otimes\psi_q$ on $\mathbb R^{m+n}$.

For every integer $s$ with $0\le s<|\xi_p|$ there is an element with $|\xi_i|=s$ and $i<p$, so $|\xi_p|<p$. On the other hand, at most $(2|\xi_p|+1)^m$ elements $\xi$ of $\mathbb Z^m$ satisfy $|\xi|\le|\xi_p|$, so $p\le(2|\xi_p|+1)^m$. The same is true for $\eta_q$. Hence $\|\varphi_p\|_N\le C(1+|\xi_p|)^N\le Cp^N$, likewise for $\psi_q$, and
\[
p+q\le2(2|\xi_p|+2|\eta_q|+1)^{m+n} .
\]
So the bound for $c_{pq}(H)$ with $k\ge(m+n)N$ gives the desired one. These estimates imply that the series converges in $C_c^\infty(K'\times L')$. The Fourier coefficients of $\varphi\otimes\psi$ are products $a_p(\varphi)b_q(\psi)$ of the Fourier coefficients of $\varphi$ and $\psi$. These satisfy bounds of the same kind, and so the series for $\varphi$ and $\psi$ converge.

(b) Let $s_{pq}=\sup_{H\in\mathcal B}|c_{pq}(H)|$. By (a) the numbers $(p+q)^Ns_{pq}$ are bounded for every $N$. So the functions $s_{pq}^{1/3}\varphi_p$ form a bounded set $\mathcal B_1$, and $M=\sum s_{pq}^{1/3}$ is finite. If $M=0$, then $\mathcal B\subseteq\{0\}$. Otherwise the functions $Ms_{pq}^{1/3}\psi_q$ form a bounded set $\mathcal B_2$. For $H\in\mathcal B$ we have
\[
H=\sum\lambda_{pq}\,(s_{pq}^{1/3}\varphi_p)\otimes(Ms_{pq}^{1/3}\psi_q),\qquad\lambda_{pq}=c_{pq}(H)/(Ms_{pq}^{2/3}) ,
\]
where the sum is over all $p$ and $q$ with $s_{pq}>0$, and $\sum|\lambda_{pq}|\le1$.

(c) Let $\rho\in C_c^\infty(\mathbb R^m)$ and $\sigma\in C_c^\infty(\mathbb R^n)$ be nonnegative with $\int\rho\,dx=\int\sigma\,dy=1$, and let $\rho_\eps(x)=\eps^{-m}\rho(x/\eps)$ and $\sigma_\eps(y)=\eps^{-n}\sigma(y/\eps)$. For $\eps\to0$ the functions
\[
H_\eps(x,y)=\iint H(s,t)\,\rho_\eps(x-s)\,\sigma_\eps(y-t)\,ds\,dt
\]
converge to $H$ in $C_c^\infty(K'\times L')$ by Theorem~\ref{t:regularization}(a). For a fixed small $\eps$ the integrand is a smooth function with compact support in all variables. So for $h\to0$ the Riemann sums
\[
h^{m+n}\sum_{(s,t)\in h\mathbb Z^{m+n}}H(s,t)\,\rho_\eps(x-s)\,\sigma_\eps(y-t)
\]
converge to $H_\eps$, uniformly with all derivatives. They are finite sums of the desired form.
\end{proof}

In particular, the finite sums of products $\varphi\otimes\psi$ of test functions are dense in $C_c^\infty(X\times Y)$.

\subsection*{The tensor product of distributions}

\begin{theorem}\label{t:tensorproduct}\tagat{012A}\nobreak 
Let $u\in\mathcal D'(X)$ and $v\in\mathcal D'(Y)$. There is exactly one distribution $u\otimes v$ on $X\times Y$, the \emph{tensor product}\index{tensor product} of $u$ and $v$, with
\[
(u\otimes v)(\varphi\otimes\psi)=u(\varphi)\,v(\psi)\qquad(\varphi\in C_c^\infty(X),\ \psi\in C_c^\infty(Y)) .
\]
It has the following properties.
\begin{enumerate}
\item[(a)] For all $H\in C_c^\infty(X\times Y)$ we have
\[
(u\otimes v)(H)=u\bigl(x\mapsto v(H(x,\,\cdot\,))\bigr)=v\bigl(y\mapsto u(H(\,\cdot\,,y))\bigr) .
\]
If the supports of $u$ and $v$ are compact, then this is true for all $H\in C^\infty(X\times Y)$.
\item[(b)] Let $K\subset X$ and $L\subset Y$ be compact, with $|u(\varphi)|\le A\|\varphi\|_k$ for $\varphi\in C_c^\infty(K)$ and $|v(\psi)|\le B\|\psi\|_l$ for $\psi\in C_c^\infty(L)$. Then $|(u\otimes v)(H)|\le AB\,\|H\|_{(k,l)}$ for $H\in C_c^\infty(K\times L)$.
\item[(c)] For all $\alpha$, $\beta$ and all smooth functions $f$ on $X$ and $g$ on $Y$ we have
\[
\partial_x^\alpha\partial_y^\beta(u\otimes v)=\partial^\alpha u\otimes\partial^\beta v,\qquad(f\otimes g)(u\otimes v)=fu\otimes gv .
\]
If $w$ is a distribution on an open subset of $\mathbb R^d$, then $(u\otimes v)\otimes w=u\otimes(v\otimes w)$.
\item[(d)] The support of $u\otimes v$ is $\operatorname{supp}u\times\operatorname{supp}v$, and its singular support is
\[
(\operatorname{sing\,supp}u\times\operatorname{supp}v)\cup(\operatorname{supp}u\times\operatorname{sing\,supp}v) .
\]
\item[(e)] Let $u_1,\dots,u_r\in\mathcal D'(X)$, and let $v_1,\dots,v_r\in\mathcal D'(Y)$ be linearly independent. If $\sum u_i\otimes v_i=0$, then $u_i=0$ for all $i$.
\end{enumerate}
\end{theorem}

\begin{proof}
There is at most one such distribution, because the finite sums of products are dense. Let $K$, $L$, $A$, $B$, $k$ and $l$ be as in (b). For $H\in C_c^\infty(K\times L)$ let $h(x)=v(H(x,\,\cdot\,))$. By Theorem~\ref{t:parameters} this is a smooth function on $X$ with $\partial^\alpha h(x)=v(\partial_x^\alpha H(x,\,\cdot\,))$, and it vanishes outside $K$. So $\|h\|_k\le B\|H\|_{(k,l)}$, and
\[
|u(h)|\le AB\,\|H\|_{(k,l)} .
\]
Every compact subset of $X\times Y$ is contained in a set $K\times L$. Hence $H\mapsto u(h)$ is a distribution on $X\times Y$. It has the desired values for $H=\varphi\otimes\psi$. In the same way the last expression in (a) defines a distribution with these values. By uniqueness they are equal. This proves the existence, (b), and (a) for test functions $H$. Let the supports of $u$ and $v$ be compact, and let $\chi$ and $\chi'$ be test functions that are $1$ near them. By (d), whose proof does not use this part, the support of $u\otimes v$ is compact too. None of the three expressions changes if we replace $H$ by $(\chi\otimes\chi')H$. So (a) is true for $H\in C^\infty(X\times Y)$.

(c) In each equation both sides have the same values on products of test functions.

(d) If $u=0$ on an open set $X_0$, then $u\otimes v=0$ on $X_0\times Y$ by (a), and likewise for $v$. So the support is contained in $\operatorname{supp}u\times\operatorname{supp}v$. Let $x\in\operatorname{supp}u$ and $y\in\operatorname{supp}v$, and let $X_0$ and $Y_0$ be neighbourhoods of $x$ and $y$. There are test functions $\varphi\in C_c^\infty(X_0)$ and $\psi\in C_c^\infty(Y_0)$ with $u(\varphi)\ne0$ and $v(\psi)\ne0$. So $u\otimes v$ is not $0$ on $X_0\times Y_0$.

If $u$ and $v$ are smooth functions near $x$ and near $y$, then $u\otimes v$ is the smooth function $u(x)v(y)$ near $(x,y)$. So the singular support is contained in the given set. Conversely, let $u\otimes v$ be a smooth function $h$ on $X_0\times Y_0$, and suppose that $X_0$ contains a point of $\operatorname{supp}u$. We choose $\varphi\in C_c^\infty(X_0)$ with $u(\varphi)=1$. For $\psi\in C_c^\infty(Y_0)$ we have
\[
v(\psi)=(u\otimes v)(\varphi\otimes\psi)=\int\Bigl(\int h(x,y)\varphi(x)\,dx\Bigr)\psi(y)\,dy .
\]
So $v$ is a smooth function on $Y_0$. Hence every point of $\operatorname{supp}u\times\operatorname{sing\,supp}v$ belongs to the singular support, and by symmetry the same is true for the other set.

(e) Since the linear forms $v_i$ are linearly independent, there are $\psi_1,\dots,\psi_r\in C_c^\infty(Y)$ with $v_i(\psi_j)=1$ for $i=j$ and $v_i(\psi_j)=0$ for $i\ne j$. So $u_j(\varphi)=\sum_iu_i(\varphi)v_i(\psi_j)=0$ for all $\varphi$.
\end{proof}

If $u$ and $v$ are measures, then $u\otimes v$ is the product measure, and (a) is Fubini's theorem. If only $v=\mu$ is a measure, then (a) says that we can apply a distribution under the integral sign:
\[
u\Bigl(\int H(\,\cdot\,,y)\,d\mu(y)\Bigr)=\int u(H(\,\cdot\,,y))\,d\mu(y) .
\]
For point masses we have $\delta_a\otimes\delta_b=\delta_{(a,b)}$. With the tensor product we can write Theorem~\ref{t:planesupport} as follows: the distributions with support in the plane $z=0$ are the locally finite sums $\sum_\beta\partial^\beta\delta_0\otimes u_\beta$, where $\delta_0$ is the point mass in the variables $z$. The convolution of Theorem~\ref{t:convolution} is the image of the tensor product under the addition. If $u$ and $v$ are distributions on $\mathbb R^n$ and one of the supports is compact, then
\[
(u*v)(\varphi)=(u\otimes v)(\varphi(x+y))\qquad(\varphi\in C_c^\infty(\mathbb R^n)) ,
\]
where the right side is defined by Theorem~\ref{t:pairing}, because the set of all $(x,y)$ in the support of $u\otimes v$ with $x+y\in\operatorname{supp}\varphi$ is compact.

\begin{proposition}\label{p:tensororder}\tagat{01AI}\nobreak 
\begin{enumerate}
\item[(a)] Let $u\in\mathcal D'(X)$ and $v\in\mathcal D'(Y)$ be different from $0$, and let their orders be $k$ and $l$. The order of $u\otimes v$ is at least $\max(k,l)$ and at most $k+l$.
\item[(b)] Let $k,l\ge0$, and let $r$ be an integer with $\max(k,l)\le r\le k+l$. There are distributions $u$ and $v$ on $\mathbb R$ of the orders $k$ and $l$ such that the order of $u\otimes v$ is $r$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The upper bound follows from Theorem~\ref{t:tensorproduct}(b). Suppose that the order of $u\otimes v$ is at most $N$, and choose $\psi$ with $v(\psi)=1$. For $\varphi\in C_c^\infty(K)$ we have
\[
|u(\varphi)|=|(u\otimes v)(\varphi\otimes\psi)|\le C\,\|\varphi\otimes\psi\|_N\le C\,\|\psi\|_N\|\varphi\|_N .
\]
So $k\le N$, and likewise $l\le N$.

(b) For $u=\delta^{(k)}$ and $v=\delta^{(l)}$ the order of $u\otimes v=\partial_1^k\partial_2^l\delta_{(0,0)}$ is $k+l$ by Example~\ref{x:pointorder}. Now let $r<k+l$. Then $k,l\ge1$, and by symmetry we may assume that $k\ge l$. Let $2\le A_1<A_2<\cdots$ be integers with $A_{j+1}\ge A_j^{4rl}$. Then $A_j\ge2^j$. Let
\[
M_j=A_j^{l-1},\ \ L_j=A_j^{r-k}\quad\text{if }r>k,\qquad M_j=A_j^{2l},\ \ L_j=A_j\quad\text{if }r=k .
\]
If $r>k$, then $1\le r-k\le l-1$. So in both cases $A_j\le L_j\le M_j\le A_j^{2l}$. We define
\[
u(\varphi)=\sum_jjM_j^{k-1}\int\varphi(t)e^{iM_jt}\,dt,\qquad v(\psi)=\sum_jjL_j^{l-1}\int\psi(t)e^{iL_jt}\,dt .
\]
If $\varphi$ vanishes outside an interval of length $a$, then the integral of $\varphi(t)e^{iM_jt}$ is at most $aM_j^{-k}\|\varphi\|_k$. Since $\sum jM_j^{-1}<\infty$, the order of $u$ is at most $k$. We choose $\chi\in C_c^\infty(\mathbb R)$ with $\sum_{p\in\mathbb Z}\chi(t+2\pi p)=1$. Let $\varphi_j(t)=M_j^{1-k}\chi(t)e^{-iM_jt}$. The norms $\|\varphi_j\|_{k-1}$ are bounded. For integers $M$ the integral of $\chi(t)e^{iMt}$ is the integral of $e^{iMt}$ over $[0,2\pi]$, so $u(\varphi_j)=2\pi j$. Hence the order of $u$ is $k$. In the same way the order of $v$ is $l$.

We have
\[
(u\otimes v)(H)=\sum_{p,q}pq\,M_p^{k-1}L_q^{l-1}\iint H(s,t)\,e^{i(M_ps+L_qt)}\,ds\,dt .
\]
Let $H$ vanish outside a square with sides of length $a$. First let $p\ne q$, and let $j$ be the larger one of $p$ and $q$. Let $M$ be the larger and $M'$ the smaller one of the numbers $M_p$, $L_q$. Then $M\ge A_j$ and $M\ge M'^{2r}$. We integrate $r$ times by parts in the variable that belongs to $M$. So the term is at most
\[
pq\,M^{r-1}M'^{r-1}a^2M^{-r}\|H\|_r\le a^2\,pq\,M^{-1/2}\|H\|_r\le a^2j^2A_j^{-1/2}\|H\|_r .
\]
The sum of all these terms is at most $2a^2\sum_jj^3A_j^{-1/2}\|H\|_r$. For $p=q=j$ we integrate $r$ times by parts in the variable $s$. The number $M_j^{k-1}L_j^{l-1}$ is $M_j^{r-1}$ if $r>k$, and it is at most $M_j^r/A_j$ if $r=k$. So the term is at most $a^2j^2A_j^{-1}\|H\|_r$. Hence the series converges, and it defines a distribution of order at most $r$. Its values on products are $u(\varphi)v(\psi)$.

For $r=k$ the order of $u\otimes v$ is $r$ by (a). For $r>k$ let $H_j(s,t)=M_j^{1-r}\chi(s)\chi(t)e^{-i(M_js+L_jt)}$. The norms $\|H_j\|_{r-1}$ are bounded because $L_j\le M_j$, and $(u\otimes v)(H_j)=4\pi^2j^2M_j^{k-1}L_j^{l-1}M_j^{1-r}=4\pi^2j^2$. So the order is $r$.
\end{proof}

\begin{example}\label{x:principalvalues}\tagat{0K1I}\nobreak 
Let $P$ be the tensor product of $n$ copies of the principal value of $1/t$ in Example~\ref{x:principalvalue}. This distribution on $\mathbb R^n$ extends the function $1/(x_1\cdots x_n)$. Each factor has the order $1$, and the order of $P$ is $1$ too, not $n$. For by Theorem~\ref{t:tensorproduct}(a)
\[
P(\varphi)=\int_{(0,\infty)^n}\Bigl(\sum_{\eps\in\{1,-1\}^n}\eps_1\cdots\eps_n\,\varphi(\eps_1x_1,\dots,\eps_nx_n)\Bigr)\frac{dx}{x_1\cdots x_n} ,
\]
if this integral converges absolutely. Let $\varphi$ vanish outside $[-R,R]^n$, and let $A=\max_i\sup|\partial_i\varphi|$. For every $i$ the sum consists of $2^{n-1}$ differences of two values at points that differ only in the sign of the $i$-th coordinate. So it is at most $2^nx_iA$. The integral of $\min_ix_i/(x_1\cdots x_n)$ over the part of $(0,R)^n$ where $x_n$ is the smallest coordinate is
\[
\int_0^R\Bigl(\log\frac R{x_n}\Bigr)^{n-1}dx_n=(n-1)!\,R .
\]
Hence $|P(\varphi)|\le2^n\,n!\,R\,\max_i\sup|\partial_i\varphi|$. By Proposition~\ref{p:tensororder}(a) the order is not $0$.
\end{example}

\begin{theorem}\label{t:tensorcontinuity}\tagat{0130}\nobreak 
\begin{enumerate}
\item[(a)] For every bounded set $\mathcal B\subset C_c^\infty(X\times Y)$ there are bounded sets $\mathcal B_1\subset C_c^\infty(X)$ and $\mathcal B_2\subset C_c^\infty(Y)$ with
\[
\sup_{H\in\mathcal B}|(u\otimes v)(H)|\le\sup_{\varphi\in\mathcal B_1}|u(\varphi)|\cdot\sup_{\psi\in\mathcal B_2}|v(\psi)|\qquad(u\in\mathcal D'(X),\ v\in\mathcal D'(Y)) .
\]
So the map $(u,v)\mapsto u\otimes v$ is continuous for the strong topologies.
\item[(b)] If $u_j\to u$ in $\mathcal D'(X)$ and $v_j\to v$ in $\mathcal D'(Y)$, then $u_j\otimes v_j\to u\otimes v$ in $\mathcal D'(X\times Y)$.
\item[(c)] Let $H\in C_c^\infty(X\times Y)$. The function $(u,v)\mapsto(u\otimes v)(H)$ is continuous for the weak topologies of $\mathcal D'(X)$ and $\mathcal D'(Y)$ if and only if $H$ is a finite sum of products $\varphi\otimes\psi$ of test functions.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By Theorem~\ref{t:testtopology}(c) there are compact sets $K$ and $L$ such that $\mathcal B$ is a bounded subset of $C_c^\infty(K\times L)$. The estimate follows from Theorem~\ref{t:productexpansion}(b).

(b) By Theorem~\ref{t:limits}(b) the sequences converge also for the strong topologies. So this follows from (a).

(c) The condition is sufficient. Suppose that the function is continuous. Then there are $\varphi_1,\dots,\varphi_r\in C_c^\infty(X)$ and $\psi_1,\dots,\psi_s\in C_c^\infty(Y)$ such that $|(u\otimes v)(H)|\le1$ if $|u(\varphi_i)|\le1$ and $|v(\psi_j)|\le1$ for all $i$ and $j$. If $u(\varphi_i)=0$ for all $i$, then we can multiply $u$ by arbitrary numbers, and so $(u\otimes v)(H)=0$ for every $v$. With $v=\delta_y$ this gives $u(H(\,\cdot\,,y))=0$ for all $y\in Y$. The point masses separate the elements of the finite-dimensional space spanned by $\varphi_1,\dots,\varphi_r$ and $H(\,\cdot\,,y)$. So every linear form on this space is given by a linear combination $u$ of point masses. If $H(\,\cdot\,,y)$ did not belong to the span of $\varphi_1,\dots,\varphi_r$, then there would be such a $u$ with $u(\varphi_i)=0$ for all $i$ and $u(H(\,\cdot\,,y))\ne0$. We may assume that these functions are linearly independent. Then there are points $x_1,\dots,x_r$ for which the matrix $(\varphi_i(x_j))$ is invertible. From $H(x_j,y)=\sum_ic_i(y)\varphi_i(x_j)$ we see that the coefficients $c_i$ are test functions on $Y$, and $H=\sum\varphi_i\otimes c_i$.
\end{proof}

For example, let $H(x,y)=\chi(x)\chi'(y)e^{x_1y_1}$ with test functions $\chi$ and $\chi'$ that are not $0$. The functions $x\mapsto\chi(x)e^{x_1t}$ for different numbers $t$ are linearly independent. So $H$ is not a finite sum of products, and the tensor product is not continuous for the weak topologies.

\subsection*{Distributions that are simple in some of the variables}

For $U\in\mathcal D'(X\times Y)$ and $\varphi\in C_c^\infty(X)$ let $U_\varphi$ be the distribution $\psi\mapsto U(\varphi\otimes\psi)$ on $Y$. A differential operator in the variables $y$ with smooth coefficients on $Y$ acts on $U$, and $(PU)_\varphi=P(U_\varphi)$.

\begin{proposition}\label{p:finitefibre}\tagat{012I}\nobreak 
Let $U$ be a distribution on $X\times Y$.
\begin{enumerate}
\item[(a)] Let $E$ be a finite-dimensional subspace of $\mathcal D'(Y)$ with the basis $v_1,\dots,v_r$, and suppose that $U_\varphi\in E$ for all $\varphi\in C_c^\infty(X)$. Then there are unique distributions $u_1,\dots,u_r$ on $X$ with $U=\sum u_i\otimes v_i$.
\item[(b)] Let $Y$ be connected. If $\partial_{y_i}U=0$ for $i=1,\dots,n$, then there is exactly one $u\in\mathcal D'(X)$ with $U=u\otimes1$, that is, $U(H)=u(\int H(\,\cdot\,,y)\,dy)$. If $\partial_y^\beta U=0$ for all $\beta$ with $|\beta|=N$, then there are unique distributions $u_\beta$ on $X$ with $U=\sum_{|\beta|<N}u_\beta\otimes y^\beta$.
\item[(c)] If $Y=\mathbb R^n$, then $U$ has the form $u\otimes1$ if and only if $U$ is invariant under all translations $(x,y)\mapsto(x,y+a)$ with $a\in\mathbb R^n$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) As in the proof of Theorem~\ref{t:tensorproduct}(e) we choose $\psi_1,\dots,\psi_r\in C_c^\infty(Y)$ with $v_i(\psi_j)=1$ for $i=j$ and $0$ otherwise. Let $u_i(\varphi)=U(\varphi\otimes\psi_i)$. This is a distribution on $X$, and $U_\varphi=\sum u_i(\varphi)v_i$. So $U$ and $\sum u_i\otimes v_i$ have the same values on products. The uniqueness is Theorem~\ref{t:tensorproduct}(e).

(b) By Corollary~\ref{c:zerogradient} the solutions $v\in\mathcal D'(Y)$ of $\partial^\beta v=0$, $|\beta|=N$, are the polynomials of degree less than $N$. So this follows from (a).

(c) It is clear that $u\otimes1$ is invariant. If $U$ is invariant, then $U(H(x,y-te_i))$ does not depend on $t$. Its derivative at $t=0$ is $-U(\partial_{y_i}H)=(\partial_{y_i}U)(H)$. So this follows from (b).
\end{proof}

In (b) other equations are possible. If $\partial_{y_i}U=\lambda_iU$ with complex numbers $\lambda_i$, then $U=u\otimes e^{\langle\lambda,y\rangle}$. If $Y$ is an interval and $P$ is an ordinary differential operator on $Y$ as in Corollary~\ref{c:ode}, then the solutions of $PU=0$ are the sums $\sum u_i\otimes v_i$, where $v_1,\dots,v_m$ is a basis of the space of the solutions of $Pv=0$.

\subsection*{Families of distributions}

Let $0\le k\le\infty$. A \emph{$C^k$ family}\index{C-k family@$C^k$ family of distributions} of distributions on $X$ with the parameter $y\in Y$ is a family $(u_y)_{y\in Y}$ in $\mathcal D'(X)$ such that the function $y\mapsto u_y(\varphi)$ belongs to $C^k(Y)$ for every $\varphi\in C_c^\infty(X)$. For $k=\infty$ we have studied such families in Corollary~\ref{c:parameterfamily}.

\begin{theorem}\label{t:families}\tagat{014K}\nobreak 
Let $(u_y)_{y\in Y}$ be a $C^k$ family of distributions on $X$.
\begin{enumerate}
\item[(a)] For $|\beta|\le k$ the formula $u_y^{(\beta)}(\varphi)=\partial_y^\beta\,u_y(\varphi)$ defines a $C^{k-|\beta|}$ family $(u_y^{(\beta)})$. For compact sets $K\subset X$ and $L\subset Y$ there are numbers $C$ and $N$ with $|u_y^{(\beta)}(\varphi)|\le C\,\|\varphi\|_N$ for all $y\in L$ and $\varphi\in C_c^\infty(K)$. For the strong topology of $\mathcal D'(X)$ the map $y\mapsto u_y$ is $k$ times continuously differentiable, and $u_y^{(\beta)}$ are its derivatives.
\item[(b)] Let $\Phi\in C^\infty(X\times Y)$ satisfy the condition of Theorem~\ref{t:parameters}. Then $y\mapsto u_y(\Phi(\,\cdot\,,y))$ belongs to $C^k(Y)$, and for $k\ge1$
\[
\partial_{y_i}\,u_y(\Phi(\,\cdot\,,y))=u_y^{(e_i)}(\Phi(\,\cdot\,,y))+u_y(\partial_{y_i}\Phi(\,\cdot\,,y)) .
\]
\item[(c)] The formula
\[
U(H)=\int u_y(H(\,\cdot\,,y))\,dy\qquad(H\in C_c^\infty(X\times Y))
\]
defines a distribution $U$ on $X\times Y$. It determines the family. For $|\beta|\le k$ the family $(u_y^{(\beta)})$ defines $\partial_y^\beta U$.
\item[(d)] A distribution $U$ on $X\times Y$ is defined by a $C^k$ family if and only if $U_\varphi$ is a function in $C^k(Y)$ for every $\varphi\in C_c^\infty(X)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) For every $\varphi$ the numbers $u_y(\varphi)$ with $y\in L$ are bounded. So Theorem~\ref{t:uniformbound} gives the estimate for $\beta=0$. If $y_j\to y$, then $u_{y_j}\to u_y$ in $\mathcal D'(X)$, and by Theorem~\ref{t:limits}(b) this is also true for the strong topology. Let $k\ge1$ and $h_j\to0$. The distributions $h_j^{-1}(u_{y+h_je_i}-u_y)$ converge at every $\varphi$ to $u_y^{(e_i)}(\varphi)$. By Theorem~\ref{t:limits}(a) the limit is a distribution, and by (b) of that theorem the sequence converges uniformly on every bounded set. Now $(u_y^{(e_i)})$ is a $C^{k-1}$ family, and the statement follows by induction.

(b) Let $y_j\to y$. Then $\Phi(\,\cdot\,,y_j)\to\Phi(\,\cdot\,,y)$ in $C_c^\infty(X)$ and $u_{y_j}\to u_y$, so $u_{y_j}(\Phi(\,\cdot\,,y_j))\to u_y(\Phi(\,\cdot\,,y))$ by Theorem~\ref{t:limits}(b). This is the case $k=0$. For $k\ge1$ and $h\to0$ the difference quotient
\[
u_{y+he_i}\Bigl(\frac{\Phi(\,\cdot\,,y+he_i)-\Phi(\,\cdot\,,y)}h\Bigr)+\frac{u_{y+he_i}-u_y}h\,(\Phi(\,\cdot\,,y))
\]
converges for the same reason to the right side of the formula. The right side is a continuous function by the case $k=0$, and the statement follows by induction.

(c) By (a) and (b) the integrand is a continuous function with compact support, and $|U(H)|\le C'\|H\|_N$ for $H\in C_c^\infty(K\times L)$. For $H=\varphi\otimes\psi$ we get $U(\varphi\otimes\psi)=\int u_y(\varphi)\psi(y)\,dy$, so $U$ determines the continuous function $y\mapsto u_y(\varphi)$. Let $k\ge1$. The integral of $\partial_{y_i}u_y(H(\,\cdot\,,y))$ is $0$. So by (b)
\[
(\partial_{y_i}U)(H)=-\int u_y(\partial_{y_i}H(\,\cdot\,,y))\,dy=\int u_y^{(e_i)}(H(\,\cdot\,,y))\,dy .
\]
The statement for all $\beta$ follows by induction.

(d) The condition is necessary by (c). Suppose that it is satisfied, and let $u_y(\varphi)$ be the value of the function $U_\varphi$ at $y$. Let $\rho_\eps$ be functions as in Theorem~\ref{t:regularization}, but on $\mathbb R^n$. For $\eps\to0$ we have
\[
u_y(\varphi)=\lim\int U_\varphi(z)\,\rho_\eps(y-z)\,dz=\lim U(\varphi\otimes\rho_\eps(y-\,\cdot\,)) .
\]
So $u_y$ is a limit of distributions on $X$, and by Theorem~\ref{t:limits}(a) it is a distribution. The family $(u_y)$ is a $C^k$ family. The distribution that it defines has the same values as $U$ on products.
\end{proof}

\begin{example}\label{x:movingpoint}\tagat{018I}\nobreak 
Let $\gamma:Y\to X$ be a continuous map and $u_y=\delta_{\gamma(y)}$. This is a $C^0$ family. It defines the measure $U(H)=\int H(\gamma(y),y)\,dy$ on the graph of $\gamma$. The family is a $C^k$ family if and only if $\gamma$ is a $C^k$ map. For example, $u_t=\delta_{t^2}$ is a $C^\infty$ family of distributions on $\mathbb R$ with $u_t'=-2t\,\delta'_{t^2}$ and $u_0'=0$. The derivative of $\delta_{|t|}$ for $t\ne0$ is $-\operatorname{sign}(t)\,\delta'_{|t|}$, and it has no continuous extension to $t=0$.
\end{example}

Let $U$ be a solution of a differential equation on $X\times I$, where $I$ is an interval of time. If $U$ is only a distribution, then the restriction of $U$ to $t=0$ has no meaning in general. But if the equation can be solved for the highest derivative in $t$, then $U$ is a function of $t$ with values in $\mathcal D'(X)$, and its values at $t=0$ are defined.

\begin{theorem}\label{t:evolution}\tagat{0EP9}\nobreak 
Let $I\subseteq\mathbb R$ be an open interval, let $m\ge1$ (in this theorem $m$ is not the dimension of $X$), and let $A_0,\dots,A_{m-1}$ be differential operators in the variables $x$ with coefficients in $C^\infty(X\times I)$. Let $0\le k\le\infty$, and let $F$ be the distribution on $X\times I$ that is defined by a $C^k$ family $(f_t)_{t\in I}$ of distributions on $X$. Let $U\in\mathcal D'(X\times I)$, and consider the equation
\begin{equation}\label{e:evolution}
\partial_t^mU+A_{m-1}\partial_t^{m-1}U+\dots+A_0U=F .
\end{equation}
\begin{enumerate}
\item[(a)] If the equation is satisfied on $X\times I$, then $U$ is defined by a $C^{k+m}$ family $(u_t)_{t\in I}$ of distributions on $X$.
\item[(b)] Let $b\in I$. If the equation is satisfied for $t<b$, then $U$ is defined for $t<b$ by a $C^{k+m}$ family $(u_t)$. For $j\le k+m$ the derivatives $u_t^{(j)}$ converge in $\mathcal D'(X)$ for $t\to b$.
\end{enumerate}
\end{theorem}

\begin{proof}
In (a) let $J=(c,d)$ with $[c,d]\subset I$, and in (b) let $J=(c,b)$ with $c\in I$, $c<b$. The equation is satisfied on $X\times J$, and the closure $\bar J$ of $J$ is a compact subset of $I$.

\emph{Distributions on $J$.} For $r\ge0$ let $\mathcal O_r$ be the space of all $g\in\mathcal D'(J)$ for which there is a number $C$ with $|g(\chi)|\le C\|\chi\|_r$ for all $\chi\in C_c^\infty(J)$. If $g'\in\mathcal O_r$ and $r\ge1$, then $g\in\mathcal O_{r-1}$. If $g'\in\mathcal O_0$, then $g$ is a bounded measurable function. For the proof we choose $\chi_0\in C_c^\infty(J)$ with $\int\chi_0\,dt=1$. For $\chi\in C_c^\infty(J)$ let
\[
S\chi(t)=\int_c^t\Bigl(\chi(s)-\chi_0(s)\int\chi\,d\tau\Bigr)ds .
\]
Then $S\chi\in C_c^\infty(J)$ and $g(\chi)=g(\chi_0)\int\chi\,dt-g'(S\chi)$. Since $\|S\chi\|_r\le C\|\chi\|_{r-1}$ for $r\ge1$, the first statement follows. If $g'\in\mathcal O_0$, then $|g(\chi)|\le C\int|\chi|\,dt$, because $\sup|S\chi|$ has such a bound. So $g$ is given by a function in $L^\infty(J)$. Moreover, if $g'$ is a bounded function, then $g$ is a continuous function on $\bar J$, and if $g'\in C^i(\bar J)$, then $g\in C^{i+1}(\bar J)$, because $g$ is a primitive of $g'$.

\emph{A system of the first order.} Let $K\subset X$ be compact, and let $\mathcal T$ be the space of all functions $\Phi\in C^\infty(X\times I)$ with $\Phi(x,t)=0$ for $x\notin K$. For $V\in\mathcal D'(X\times I)$ and $\Phi\in\mathcal T$ let $V_\Phi$ be the distribution $\chi\mapsto V(\Phi\chi)$ on $J$, where $(\Phi\chi)(x,t)=\Phi(x,t)\chi(t)$. By the product rule
\[
(V_\Phi)'=(\partial_tV)_\Phi+V_{\partial_t\Phi} .
\]
Let $V_j=\partial_t^jU$ for $j<m$. For $\Phi=(\Phi_0,\dots,\Phi_{m-1})\in\mathcal T^m$ let $V_\Phi=\sum_j(V_j)_{\Phi_j}$. There are differential operators $A_j^t$ in the variables $x$ with coefficients in $C^\infty(X\times I)$ such that $(A_jV)(\Psi)=V(A_j^t\Psi)$ for all distributions $V$ and test functions $\Psi$ on $X\times I$. They commute with the multiplication by functions of $t$. So \eqref{e:evolution} gives
\[
(V_\Phi)'=V_{\Lambda\Phi}+F_{\Phi_{m-1}},\qquad(\Lambda\Phi)_j=\partial_t\Phi_j+\Phi_{j-1}-A_j^t\Phi_{m-1},
\]
with $\Phi_{-1}=0$. The operator $\Lambda$ maps $\mathcal T^m$ into itself. By Theorem~\ref{t:families}(b) the distribution $F_{\Phi_{m-1}}$ is the function $t\mapsto f_t(\Phi_{m-1}(\,\cdot\,,t))$, which belongs to $C^k(\bar J)$.

\emph{Regularity.} Since $K\times\bar J$ is compact, there are $C$ and $N$ with $|V_j(H)|\le C\|H\|_N$ for all $j<m$ and all test functions $H$ with support in $K\times\bar J$. So $V_\Phi\in\mathcal O_N$ for all $\Phi\in\mathcal T^m$. Suppose that $V_\Phi\in\mathcal O_r$ for all $\Phi\in\mathcal T^m$, where $r\ge1$. Then also $(V_\Phi)'\in\mathcal O_r$ for all $\Phi$, and therefore $V_\Phi\in\mathcal O_{r-1}$. After $N$ steps we have $V_\Phi\in\mathcal O_0$ for all $\Phi$. The same argument now shows that all $V_\Phi$ are bounded functions, then that they are continuous on $\bar J$, and then that they belong to $C^1(\bar J)$, $C^2(\bar J)$ and so on, up to $C^{k+1}(\bar J)$.

Let $\varphi\in C_c^\infty(K)$. If $\Phi_j(x,t)=\varphi(x)$ and the other components of $\Phi$ are $0$, then $V_\Phi$ is the $j$-th derivative of $U_\varphi$ on $J$. So $U_\varphi^{(j)}\in C^{k+1}(\bar J)$ for all $j<m$, and hence $U_\varphi\in C^{k+m}(\bar J)$. Since $K$ and $J$ are arbitrary, Theorem~\ref{t:families}(d) gives (a) and the first statement in (b). In (b) the functions $u_t^{(j)}(\varphi)=U_\varphi^{(j)}(t)$ with $j\le k+m$ have limits for $t\to b$. By Theorem~\ref{t:limits}(a) these limits define distributions.
\end{proof}

The same proof shows that the theorem is true for systems, where $U$ and $F$ are vectors of distributions and the $A_j$ are matrices of differential operators.

The theorem gives a meaning to initial values. Let $(u_t)_{t\in I}$ be a $C^m$ family of distributions on $X$, let $a\in I$, and let $U_+(H)=\int_{t>a}u_t(H(\,\cdot\,,t))\,dt$ for $H\in C_c^\infty(X\times I)$. If we integrate by parts $m$ times, then we get
\[
\partial_t^mU_+=(u^{(m)})_++\sum_{j=0}^{m-1}u_a^{(j)}\otimes\delta_a^{(m-1-j)} ,
\]
where $(u^{(m)})_+$ is defined by the family $(u_t^{(m)})$ in the same way. So if we replace a solution of \eqref{e:evolution} by $0$ for $t<a$, then it satisfies the equation with a new right side, which contains the initial values $u_a,\dots,u_a^{(m-1)}$.

In (b) we have assumed that $U$ is a distribution on a neighbourhood of $X\times\{b\}$. This is necessary. With the direction of time reversed, the function
\[
U(x,t)=\sum_{p\in\mathbb Z}e^{|p|-p^2t}e^{ipx}
\]
is a smooth solution of the heat equation $\partial_tU=\partial_x^2U$ for $t>0$. But the functions $U(\,\cdot\,,t)$ have no limit in $\mathcal D'(\mathbb R)$ for $t\to0$. For let $\chi\in C_c^\infty(\mathbb R)$ with $\sum_{j\in\mathbb Z}\chi(x+2\pi j)=1$. Then $\int U(x,t)\chi(x)e^{-ipx}\,dx=2\pi e^{|p|-p^2t}$. If there were a limit, then by Theorem~\ref{t:uniformbound} the numbers $2\pi e^{|p|}$ would be at most $C\|\chi e^{-ipx}\|_N$ with fixed $C$ and $N$, that is, at most $C'(1+|p|)^N$.

\subsection*{Notes}

The tensor product of distributions is due to Schwartz. Theorem~\ref{t:productexpansion}(a) and (b) are the lemmas with which Ehrenpreis \cite{Ehr56} and Gask \cite{Gas60} proved the kernel theorem; (b) is Lemma~2 in Gask's paper, where it is attributed to Ehrenpreis. Hörmander \cite[Theorem~5.1.1]{HorI} obtains the density of the products by regularization, as in the proof of (c). Proposition~\ref{p:tensororder}(b) for $r=k+l$ and for $r=k=l$ is contained in \cite[Exercises~5.1.2 and~5.1.3]{HorI}; the second exercise also uses rapidly increasing frequencies. The order in Example~\ref{x:principalvalues} is for $n=2$ in \cite[Exercise~3.2.5]{HorI}. The estimate in Theorem~\ref{t:tensorcontinuity}(a) is a special case of a theorem on the tensor product of two Fr\'echet spaces, which says that every compact subset is contained in the closed convex hull of the products of two compact sets \cite{Gro55}.

Theorem~\ref{t:evolution} is H\"ormander's \cite[Theorems~4.4.8 and~4.4.8$'$]{HorI}, for $F$ of class $C^0$ in $t$. In that proof $U$ is represented by derivatives of continuous functions, and the derivatives in $t$ are removed one by one. The proof given here needs only the order of $U$.

\section{The kernel theorem}\label{s:kernels}

A continuous function $K(x,y)$ defines the operator $T\psi(x)=\int K(x,y)\psi(y)\,dy$. Many important operators do not have this form. The kernel of the identity would be a function that is $0$ for $x\ne y$, and a derivative has no function as its kernel either. But if we allow distributions as kernels, then there are no exceptions: every continuous linear map from test functions of $y$ to distributions of $x$ has a kernel, which is a distribution of $(x,y)$, and only one. This is Schwartz's kernel theorem. We give two proofs, and in the next section a third one. Then we ask how singular the kernel can be. The kernel of a bounded operator on $L^2(\mathbb R^n)$ is a distribution of order at most $\lfloor n/2\rfloor+1$, and this number is the best one. We prove the corresponding result for all bilinear forms that satisfy a given estimate. The proof uses an inequality of Littlewood for sums of measures.

In this section $X\subseteq\mathbb R^m$ and $Y\subseteq\mathbb R^n$ are open and not empty. For functions $\varphi$ on $X$ and $\psi$ on $Y$ we write $(\varphi\otimes\psi)(x,y)=\varphi(x)\psi(y)$.

\subsection*{Bilinear forms}

A bilinear form $B$ on $C_c^\infty(X)\times C_c^\infty(Y)$ is \emph{separately continuous} if $\varphi\mapsto B(\varphi,\psi)$ is a distribution on $X$ for every $\psi$ and $\psi\mapsto B(\varphi,\psi)$ is a distribution on $Y$ for every $\varphi$.

\begin{lemma}\label{l:bilinear}\tagat{0150}\nobreak 
Let $(B_i)$ be a family of separately continuous bilinear forms on $C_c^\infty(X)\times C_c^\infty(Y)$ such that the numbers $B_i(\varphi,\psi)$ are bounded for all $\varphi$ and $\psi$. For all compact sets $M\subset X$ and $L\subset Y$ there are numbers $C$ and $k$ with
\[
|B_i(\varphi,\psi)|\le C\,\|\varphi\|_k\|\psi\|_k\qquad(\varphi\in C_c^\infty(M),\ \psi\in C_c^\infty(L))
\]
for all $i$.
\end{lemma}

\begin{proof}
Otherwise for every $j=1,2,\dots$ there are $i_j$, $\varphi_j\in C_c^\infty(M)$ and $\psi_j\in C_c^\infty(L)$ such that $|B_{i_j}(\varphi_j,\psi_j)|>j\,\|\varphi_j\|_j\|\psi_j\|_j$. We multiply $\varphi_j$ and $\psi_j$ by numbers such that $\|\varphi_j\|_j=\|\psi_j\|_j=j^{-1/2}$. Then $\varphi_j\to0$ in $C_c^\infty(X)$ and $\psi_j\to0$ in $C_c^\infty(Y)$, but $|B_{i_j}(\varphi_j,\psi_j)|>1$. Let $\psi\in C_c^\infty(Y)$. The distributions $\varphi\mapsto B_i(\varphi,\psi)$ on $X$ are bounded at every $\varphi$. So by Theorem~\ref{t:uniformbound} there are $C$ and $k$ with $|B_{i_j}(\varphi_j,\psi)|\le C\|\varphi_j\|_k$ for all $j$, and these numbers tend to $0$. Hence the distributions $\psi\mapsto B_{i_j}(\varphi_j,\psi)$ on $Y$ converge to $0$. By Theorem~\ref{t:limits}(b) also $B_{i_j}(\varphi_j,\psi_j)\to0$, a contradiction.
\end{proof}

\begin{theorem}[Schwartz]\label{t:kernel}\tagat{012K}\index{Schwartz's kernel theorem}\nobreak 
\begin{enumerate}
\item[(a)] For every separately continuous bilinear form $B$ on $C_c^\infty(X)\times C_c^\infty(Y)$ there is exactly one distribution $K$ on $X\times Y$ with
\[
B(\varphi,\psi)=K(\varphi\otimes\psi)\qquad(\varphi\in C_c^\infty(X),\ \psi\in C_c^\infty(Y)) .
\]
Conversely, for every $K\in\mathcal D'(X\times Y)$ this formula defines a separately continuous bilinear form.
\item[(b)] A linear map $T:C_c^\infty(Y)\to\mathcal D'(X)$ is continuous if and only if there is a distribution $K$ on $X\times Y$ with
\[
(T\psi)(\varphi)=K(\varphi\otimes\psi)\qquad(\varphi\in C_c^\infty(X),\ \psi\in C_c^\infty(Y)) .
\]
This distribution is determined by $T$. It is called the \emph{kernel}\index{kernel of a linear map} of $T$. The continuity of $T$ can be understood for the weak or for the strong topology of $\mathcal D'(X)$, and it is sufficient that $T\psi_j\to0$ for every sequence with $\psi_j\to0$ in $C_c^\infty(Y)$.
\end{enumerate}
\end{theorem}

\begin{proof}
There is at most one such distribution $K$, because the finite sums of products are dense in $C_c^\infty(X\times Y)$ by Theorem~\ref{t:productexpansion}. If $K$ is given and $M\subset X$ and $L\subset Y$ are compact, then there are $C$ and $k$ with
\[
|K(\varphi\otimes\psi)|\le C\,\|\varphi\otimes\psi\|_k\le C\,\|\varphi\|_k\|\psi\|_k
\]
for all $\varphi\in C_c^\infty(M)$ and $\psi\in C_c^\infty(L)$. So $K$ defines a separately continuous bilinear form. The map $T$ in (b) is continuous for the strong topology: if $\mathcal B_1$ is a bounded subset of $C_c^\infty(X)$, then the supremum of $|(T\psi)(\varphi)|$ over all $\varphi\in\mathcal B_1$ is at most a constant times $\|\psi\|_k$ for $\psi\in C_c^\infty(L)$. Conversely, let $T$ be a linear map such that $(T\psi_j)(\varphi)\to0$ for all $\varphi\in C_c^\infty(X)$ and all sequences with $\psi_j\to0$ in $C_c^\infty(Y)$. Then $B(\varphi,\psi)=(T\psi)(\varphi)$ is separately continuous by Theorem~\ref{t:continuity}. So (b) follows from (a).

It remains to prove that every separately continuous bilinear form $B$ is given by a distribution $K$. It is enough to find for all compact sets $M\subset X$ and $L\subset Y$ a linear form $K_{ML}$ on $C_c^\infty(M\times L)$ and numbers $C$ and $N$ with
\[
|K_{ML}(H)|\le C\,\|H\|_N,\qquad K_{ML}(\varphi\otimes\psi)=B(\varphi,\psi)
\]
for all $H\in C_c^\infty(M\times L)$, $\varphi\in C_c^\infty(M)$ and $\psi\in C_c^\infty(L)$. For then $K_{ML}$ defines a distribution on the product of the interiors of $M$ and $L$. By the uniqueness, two of these distributions agree on the intersection of the open sets on which they are defined. So Theorem~\ref{t:gluing} gives the distribution $K$.

\emph{First proof, by expansions.} Let $M'$ and $L'$ be compact neighbourhoods of $M$ and $L$. By Lemma~\ref{l:bilinear} there are $C$ and $k$ with $|B(\varphi,\psi)|\le C\|\varphi\|_k\|\psi\|_k$ for $\varphi\in C_c^\infty(M')$ and $\psi\in C_c^\infty(L')$. We use Theorem~\ref{t:productexpansion}(a) and set
\[
K_{ML}(H)=\sum_{p,q}c_{pq}(H)\,B(\varphi_p,\psi_q) .
\]
Since $|B(\varphi_p,\psi_q)|\le C'p^kq^k$ and $|c_{pq}(H)|\le C''(p+q)^{-2k-3}\|H\|_N$ with some $N$, the series converges and has the desired bound. For $\varphi\in C_c^\infty(M)$ and $\psi\in C_c^\infty(L)$ we have
\[
K_{ML}(\varphi\otimes\psi)=\sum_{p,q}a_p(\varphi)\,b_q(\psi)\,B(\varphi_p,\psi_q)=B(\varphi,\psi) ,
\]
because $B$ is separately continuous.

\emph{Second proof, by primitives.} Again let $M'$, $L'$, $C$ and $k$ be as before. Let $E(t)=t^{k+1}/(k+1)!$ for $t>0$ and $E(t)=0$ for $t\le0$. This function belongs to $C^k(\mathbb R)$. Let $E_m(x)=E(x_1)\cdots E(x_m)$ on $\mathbb R^m$, and let $\beta=(k+2,\dots,k+2)$ in $\mathbb N^m$ or in $\mathbb N^n$. For $\varphi\in C_c^\infty(\mathbb R^m)$ we have
\[
\varphi(x)=\int E_m(x-s)\,\partial^\beta\varphi(s)\,ds .
\]
We choose test functions $\chi$ and $\chi'$ that are $1$ on $M$ and on $L$ and whose supports are contained in the interiors of $M'$ and $L'$. For $s\in\mathbb R^m$ and $t\in\mathbb R^n$ let $f_s(x)=\chi(x)E_m(x-s)$ and $g_t(y)=\chi'(y)E_n(y-t)$. These are $C^k$ functions that depend continuously on $s$ and $t$ in the norm $\|\cdot\|_k$. By regularization we can approximate them in this norm by test functions with support in $M'$ and $L'$. So we can extend $B$ by continuity. The function $G(s,t)=B(f_s,g_t)$ on $\mathbb R^m\times\mathbb R^n$ is continuous. For $\varphi\in C_c^\infty(M)$ the function $\varphi$ is the integral of $\partial^\beta\varphi(s)f_s$ with respect to $s$. The Riemann sums of this integral converge in the norm $\|\cdot\|_k$, and similarly for $\psi\in C_c^\infty(L)$. Hence
\[
B(\varphi,\psi)=\iint G(s,t)\,\partial^\beta\varphi(s)\,\partial^\beta\psi(t)\,ds\,dt .
\]
So $K_{ML}(H)=\iint G(s,t)\,\partial_s^\beta\partial_t^\beta H(s,t)\,ds\,dt$ has the desired properties.
\end{proof}

\begin{theorem}\label{t:kerneltopology}\tagat{0134}\nobreak 
\begin{enumerate}
\item[(a)] For every bounded set $\mathcal B\subset C_c^\infty(X\times Y)$ there are bounded sets $\mathcal B_1\subset C_c^\infty(X)$ and $\mathcal B_2\subset C_c^\infty(Y)$ with
\[
\sup_{H\in\mathcal B}|K(H)|\le\sup_{\varphi\in\mathcal B_1,\ \psi\in\mathcal B_2}|K(\varphi\otimes\psi)|\qquad(K\in\mathcal D'(X\times Y)) .
\]
\item[(b)] Let $T_1,T_2,\dots$ be continuous linear maps from $C_c^\infty(Y)$ to $\mathcal D'(X)$ with the kernels $K_1,K_2,\dots$, and suppose that the limit $T\psi=\lim T_j\psi$ exists in $\mathcal D'(X)$ for every $\psi\in C_c^\infty(Y)$. Then $T$ is continuous, and $K_j$ converges in $\mathcal D'(X\times Y)$ to the kernel of $T$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) The set $\mathcal B$ is a bounded subset of $C_c^\infty(M\times L)$ for some compact sets $M$ and $L$. In the notation of Theorem~\ref{t:productexpansion}(b) we have $K(H)=\sum\lambda_jK(f_j\otimes g_j)$, and $\sum|\lambda_j|\le1$.

(b) Let $B_j(\varphi,\psi)=(T_j\psi)(\varphi)$ and $B(\varphi,\psi)=(T\psi)(\varphi)$. For every $\varphi$ the distributions $\psi\mapsto B_j(\varphi,\psi)$ converge, so by Theorem~\ref{t:limits}(a) the form $B$ is separately continuous. Hence $T$ has a kernel $K$. By Lemma~\ref{l:bilinear} there are numbers $C$ and $k$, for compact sets $M'$ and $L'$ as in the first proof of Theorem~\ref{t:kernel}, such that $|B_j(\varphi,\psi)|\le C\|\varphi\|_k\|\psi\|_k$ for all $j$. So in the formula $K_j(H)=\sum c_{pq}(H)B_j(\varphi_p,\psi_q)$ we can pass to the limit in every term.
\end{proof}

By (a) the correspondence between distributions on $X\times Y$ and continuous linear maps from $C_c^\infty(Y)$ to $\mathcal D'(X)$ is a homeomorphism, if $\mathcal D'(X\times Y)$ has the strong topology and the space of the maps $T$ has the topology of uniform convergence on bounded sets.

\begin{example}\label{x:kernels}\tagat{0K1J}\nobreak 
(1) The kernel of the identity $C_c^\infty(X)\to\mathcal D'(X)$ is $K(H)=\int H(x,x)\,dx$. It is usually written $\delta(x-y)$. The kernel of a differential operator $\sum a_\alpha\partial^\alpha$ with coefficients $a_\alpha\in C^\infty(X)$ is $K(H)=\sum\int a_\alpha(x)\,(\partial_y^\alpha H)(x,x)\,dx$.

(2) Let $\gamma:X\to Y$ be a continuous map. The kernel of the map $\psi\mapsto\psi\circ\gamma$ is the measure $K(H)=\int H(x,\gamma(x))\,dx$ on the graph of $\gamma$.

(3) Let $u$ be a distribution on $\mathbb R^n$. The kernel of $\psi\mapsto u*\psi$ is
\[
K(H)=u\Bigl(z\mapsto\int H(y+z,y)\,dy\Bigr) .
\]
It is written $u(x-y)$. By Theorem~\ref{t:translationinvariant} the operators that commute with translations are those whose kernel has this form.

(4) A separately continuous bilinear form need not be continuous on the product of the spaces. On $C_c^\infty(\mathbb R)\times C_c^\infty(\mathbb R)$ let $B(\varphi,\psi)=\sum_{j\ge0}\varphi^{(j)}(0)\,\psi(j)$. The kernel is the distribution $\sum(-1)^j\delta^{(j)}\otimes\delta_j$ on $\mathbb R^2$. Suppose that $|B(\varphi,\psi)|\le p(\varphi)p'(\psi)$ with continuous seminorms $p$ and $p'$. There are $C$ and $N$ with $p(\varphi)\le C\|\varphi\|_N$ for all $\varphi$ with support in $[-1,1]$. For a function $\psi$ with $\psi(N+1)=1$ that is $0$ at all other integers this gives $|\varphi^{(N+1)}(0)|\le C'\|\varphi\|_N$, which is false.
\end{example}

\begin{proposition}\label{p:positivekernel}\tagat{0K1K}\nobreak 
Let $B$ be a bilinear form on $C_c^\infty(X)\times C_c^\infty(Y)$ with $B(\varphi,\psi)\ge0$ for all $\varphi\ge0$ and $\psi\ge0$. There is exactly one positive measure $\mu$ on $X\times Y$ with $B(\varphi,\psi)=\int\varphi(x)\psi(y)\,d\mu(x,y)$.
\end{proposition}

\begin{proof}
For $\psi\ge0$ the linear form $\varphi\mapsto B(\varphi,\psi)$ is given by a positive measure, by Theorem~\ref{t:positivemeasure}, and similarly in the other variable. Every test function is a linear combination of nonnegative ones. So $B$ is separately continuous and has a kernel $K$. If $H\ge0$ is a test function on $X\times Y$, then by Theorem~\ref{t:productexpansion}(c) it is a limit of finite sums of products of nonnegative test functions. Hence $K(H)\ge0$, and $K$ is a positive measure.
\end{proof}

A form with $|B(\varphi,\psi)|\le\sup|\varphi|\sup|\psi|$ for all $\varphi$ and $\psi$ is called a \emph{bimeasure}\index{bimeasure}. If it is not positive, then its kernel need not be a measure. The Hilbert transform gives an example, up to a constant and a cutoff: its kernel is the principal value of $1/(x-y)$, whose order is $1$, and it is bounded on $L^2(\mathbb R)$.

\subsection*{The order of the kernel}

Let $B$ be a bilinear form with $|B(\varphi,\psi)|\le C\|\varphi\|_k\|\psi\|_l$. What is the order of its kernel? The first proof of Theorem~\ref{t:kernel} gives the bound $k+l+m+n+1$, if we estimate the sum of the Fourier coefficients. It is not the best one. We can estimate many coefficients together with the help of the following inequality, in which one could expect the factor $Q$.

\begin{lemma}[Littlewood]\label{l:littlewood}\tagat{0K1L}\nobreak 
Let $v_1,\dots,v_Q$ be bounded complex measures on the same space, and suppose that the total variation of $\sum t_qv_q$ is at most $1$ for all complex numbers $t_1,\dots,t_Q$ with $|t_q|\le1$. Then the sum of the total variations of $v_1,\dots,v_Q$ is at most $\sqrt{3Q}$.

In particular let $(b_{pq})$ be a complex $P\times Q$-matrix with $|\sum b_{pq}s_pt_q|\le1$ for all $s_p$ and $t_q$ with $|s_p|\le1$ and $|t_q|\le1$. Then $\sum|b_{pq}|\le\sqrt{3\min(P,Q)}$.
\end{lemma}

\begin{proof}
Let $s_1,\dots,s_Q$ be independent random signs, with the expectation $\mathbb E$. For complex numbers $z_q$ let $S=\sum s_qz_q$ and $\sigma^2=\sum|z_q|^2$. We have $\mathbb E|S|^2=\sigma^2$, and $\mathbb E|S|^4\le3\sigma^4$, as one sees by expanding the product. By H\"older's inequality $\mathbb E|S|^2\le(\mathbb E|S|)^{2/3}(\mathbb E|S|^4)^{1/3}$. So $\sigma\le\sqrt3\,\mathbb E|S|$, and
\[
\sum_q|z_q|\le\sqrt Q\,\sigma\le\sqrt{3Q}\;\mathbb E\Bigl|\sum_qs_qz_q\Bigr| .
\]
Let $\mu$ be the sum of the absolute values $|v_q|$, and let $v_q=g_q\mu$. We take $z_q=g_q(x)$ and integrate with respect to $\mu$. The integral of the left side is the sum of the total variations. The integral of the right side is $\sqrt{3Q}$ times the mean value of the total variation of $\sum s_qv_q$, which is at most $1$.

The columns of the matrix are measures on a set with $P$ points. So the last statement follows by symmetry.
\end{proof}

\begin{theorem}\label{t:kernelorder}\tagat{0K1M}\index{order of the kernel}\nobreak 
Let $k,l\ge0$, $\kappa=\lfloor\min(m,n)/2\rfloor+1$ and $r=l+\lfloor n/2\rfloor+1$. Let $B$ be a bilinear form on $C_c^\infty(X)\times C_c^\infty(Y)$ such that for all compact sets $M\subset X$ and $L\subset Y$ there is a number $A$ with
\[
|B(\varphi,\psi)|\le A\,\|\varphi\|_k\|\psi\|_l\qquad(\varphi\in C_c^\infty(M),\ \psi\in C_c^\infty(L)) .
\]
Let $K$ be its kernel.
\begin{enumerate}
\item[(a)] The order of $K$ is at most $k+l+\kappa$.
\item[(b)] For all compact sets $M\subset X$ and $L\subset Y$ there is a number $C$ with
\[
|K(H)|\le C\max_{|\alpha|\le k,\,|\beta|\le l+n}\sup|\partial_x^\alpha\partial_y^\beta H|\qquad(H\in C_c^\infty(M\times L)) .
\]
If $k=0$ or $m=1$, then this is true with $r$ in place of $l+n$.
\item[(c)] The number in {\rm(a)} is the best one. For all $m,n\ge1$ and $k,l\ge0$ there is a bilinear form with
\[
|B(\varphi,\psi)|\le\|\varphi\|_k\|\psi\|_l\qquad(\varphi\in C_c^\infty(\mathbb R^m),\ \psi\in C_c^\infty(\mathbb R^n))
\]
whose kernel has exactly the order $k+l+\kappa$. If $k=l=0$ and $m=n$, then we can choose it such that $|B(\varphi,\psi)|\le\|\varphi\|_{L^2}\|\psi\|_{L^2}$.
\item[(d)] For $k=0$ and all $m,n\ge1$ and $l\ge0$ the number $r$ in {\rm(b)} is the best one.
\end{enumerate}
\end{theorem}

So a bounded operator on $L^2(\mathbb R^n)$, or from $C_0(\mathbb R^n)$ to $L^1(\mathbb R^m)$, has a kernel whose order is at most $\kappa$. If the kernel is $u(x-y)$, where $u$ is homogeneous of degree $-n$ and smooth outside $0$, then its order is at most $1$. By (c) it can be $\lfloor n/2\rfloor+1$ for other bounded operators on $L^2(\mathbb R^n)$.

\begin{proof}[Proof of {\rm(a)} and {\rm(b)}]
\emph{Trigonometric polynomials.} Let $v\in C_c^\infty(\mathbb R)$ be a function with $0\le v\le1$, with $v=1$ on $[-1,1]$ and with $v=0$ outside $(-2,2)$. For an integer $N\ge1$ let $w_N(t)=\sum_{\nu\in\mathbb Z}v(\nu/N)e^{i\nu t}$. More generally, for $\omega\in C_c^\infty(\mathbb R)$ there is a number $C$ with
\begin{equation}\label{e:trigkernel}
\Bigl|\sum_{\nu\in\mathbb Z}\omega(\nu/N)e^{i\nu t}\Bigr|\le\frac{CN}{(1+N|t|)^2}\qquad(|t|\le\pi,\ N\ge1) .
\end{equation}
For the sum has at most $CN$ terms, and if we multiply it by $(e^{it}-1)^2$, then we get a sum of the same kind with the second differences of $\nu\mapsto\omega(\nu/N)$, which are at most $CN^{-2}$.

Let $d\ge1$. For $x\in\mathbb R^d$ let $W_N(x)=w_N(x_1)\cdots w_N(x_d)$. Let $\Gamma_N$ be the grid of the $(4N)^d$ points of $\frac{2\pi}{4N}\mathbb Z^d$ in $[0,2\pi)^d$. If the degree of a trigonometric polynomial with period $2\pi$ is less than $4N$ in every variable, then its mean value over $\Gamma_N$ is its mean value over the cube $[0,2\pi]^d$. Let $f$ be a trigonometric polynomial whose degree is at most $N$ in every variable. Then the degree of $z\mapsto f(z)W_N(x-z)$ is less than $3N$, and we get
\begin{equation}\label{e:sampling}
f(x)=\sum_{z\in\Gamma_N}f(z)\,W_{N,z}(x),\qquad W_{N,z}(x)=(4N)^{-d}W_N(x-z) .
\end{equation}
Let $\chi\in C_c^\infty(\mathbb R^d)$ and $j\ge0$. There is a number $C$ with
\begin{equation}\label{e:gridnorm}
\Bigl\|\chi\sum_{z\in\Gamma_N}t_zW_{N,z}\Bigr\|_j\le CN^j\qquad(|t_z|\le1,\ N\ge1) .
\end{equation}
For $\sup|\sum t_zW_{N,z}|$ is bounded because of \eqref{e:trigkernel}, and the derivatives are estimated by Bernstein's inequality, which we prove in Theorem~\ref{t:bernstein}.

For a continuous function $f$ with period $2\pi$ in every variable and $j\ge0$ let
\[
P_jf(x)=(2\pi)^{-d}\int_{[-\pi,\pi]^d}f(z)\,W_{2^j}(x-z)\,dz ,
\]
and let $\Delta_0=P_0$ and $\Delta_j=P_j-P_{j-1}$ for $j\ge1$. By \eqref{e:trigkernel} $\sup|P_jf|\le C\sup|f|$. For every $r\ge0$ we have
\begin{equation}\label{e:dyadic}
\sup|\Delta_jf|\le C_r\,2^{-jr}\max_{|\alpha|\le r}\sup|\partial^\alpha f|\qquad(j\ge0) .
\end{equation}
For $r=0$ and for $j=0$ this is clear. Let $r\ge1$ and first $d=1$, $j\ge1$. The function $\omega(s)=(is)^{-r}(v(s)-v(2s))$ belongs to $C_c^\infty(\mathbb R)$, because it is $0$ for $|s|\le1/2$, and
\[
\Delta_jf(x)=\frac{2^{-jr}}{2\pi}\int_{-\pi}^\pi f^{(r)}(z)\sum_{\nu\in\mathbb Z}\omega(2^{-j}\nu)\,e^{i\nu(x-z)}\,dz .
\]
So \eqref{e:trigkernel} gives \eqref{e:dyadic}. By addition we get the same bound for $f-P_jf=\sum_{i>j}\Delta_if$. For $d>1$ the operator $P_j$ is the product of the operators $P_j^{(1)},\dots,P_j^{(d)}$ in the single variables, and the bound follows from
\[
f-P_jf=\sum_{i=1}^dP_j^{(1)}\cdots P_j^{(i-1)}\bigl(f-P_j^{(i)}f\bigr) .
\]

\emph{Preparations.} Let $M$ and $L$ be compact, and let $M'$ and $L'$ be compact neighbourhoods of these sets. By a change of the scale we may assume that $M'\times L'\subset(-\pi,\pi)^{m+n}$. Let $\chi\in C_c^\infty(M')$ and $\chi'\in C_c^\infty(L')$ be $1$ in neighbourhoods of $M$ and of $L$, and let $A$ be the number for $M'$ and $L'$. A function $H\in C_c^\infty(M\times L)$ is extended to a function with period $2\pi$ in every variable. We write $\Delta_i^x$, $\Delta_j^y$, $P_J^x$, $P_J^y$ for the operators in the variables $x$ and $y$. They commute with derivatives.

(a) Let $q=\min(m,n)$, $R=k+l+\kappa$ and $\|H\|_R\le1$. Let $H_{ij}=\Delta_i^x\Delta_j^yH$ and $J=\max(i,j)$. By \eqref{e:dyadic} for the group of variables that belongs to $J$ we have $\sup|H_{ij}|\le C2^{-JR}$. In $x$ the degree of $H_{ij}$ is at most $N=2^{i+1}$, and in $y$ it is at most $N'=2^{j+1}$. So by \eqref{e:sampling} in both groups of variables
\[
K\bigl((\chi\otimes\chi')H_{ij}\bigr)=\sum_{z\in\Gamma_N}\sum_{z'\in\Gamma_{N'}}H_{ij}(z,z')\,b_{zz'},\qquad b_{zz'}=B(\chi W_{N,z},\chi'W_{N',z'}) .
\]
By \eqref{e:gridnorm} we have $|\sum b_{zz'}s_zt_{z'}|\le AC2^{ik+jl}$ for all $s_z$ and $t_{z'}$ of absolute value at most $1$. The matrix has $(4N)^m$ rows and $(4N')^n$ columns. So by Lemma~\ref{l:littlewood}
\[
\bigl|K\bigl((\chi\otimes\chi')H_{ij}\bigr)\bigr|\le CA\,2^{ik+jl-JR}\min(2^{im},2^{jn})^{1/2}\le CA\,2^{J(k+l+q/2-R)} .
\]
There are $2J+1$ pairs $(i,j)$ with $\max(i,j)=J$, and $k+l+q/2-R<0$. So the sum of these numbers over all $i$ and $j$ is at most a constant. Now $H=(\chi\otimes\chi')H$, and for $J\to\infty$ the functions
\[
\sum_{i,j\le J}(\chi\otimes\chi')H_{ij}=(\chi\otimes\chi')P_J^xP_J^yH
\]
converge to $H$ in $C_c^\infty(M'\times L')$, because $P_J^xP_J^yF\to F$ uniformly for every derivative $F$ of $H$. Hence $|K(H)|$ is at most a constant.

(b) Let $R=l+n$. For a unit vector $\omega$ and $\psi\in C_c^\infty(\mathbb R^n)$ we get by $R$ integrations by parts
\[
\psi(y)=(-1)^R\int_0^\infty\frac{t^{R-1}}{(R-1)!}\,\frac{d^R}{dt^R}\psi(y-t\omega)\,dt .
\]
Let $|S^{n-1}|$ be the area of the unit sphere in $\mathbb R^n$, with $|S^0|=2$. The mean value over all $\omega$ is
\begin{equation}\label{e:sobolevformula}
\psi(y)=\sum_{|\beta|=R}\int E_\beta(y-s)\,\partial^\beta\psi(s)\,ds,\qquad E_\beta(z)=\frac R{\beta!\,|S^{n-1}|}\,\frac{z^\beta}{|z|^n} .
\end{equation}
The function $E_\beta$ is homogeneous of degree $l$ and smooth outside $0$. So it is bounded if $l=0$. If $l\ge1$, then it belongs to $C^{l-1}(\mathbb R^n)$, and its derivatives of order $l-1$ are Lipschitz continuous. Hence the derivatives of order at most $l$ of the functions $E_{\beta,\eps}=E_\beta*\rho_\eps$, with $\rho_\eps$ as in Theorem~\ref{t:regularization}, are bounded on every bounded set, uniformly for $0<\eps\le1$.

Let $\sup|\partial_x^\alpha\partial_y^\beta H|\le1$ for $|\alpha|\le k$ and $|\beta|\le l+n$. We regularize $H$ in the variables $y$. By \eqref{e:sobolevformula} we have
\[
\chi'(y)\int H(x,y-z)\,\rho_\eps(z)\,dz=\sum_{|\beta|=R}\int\partial_y^\beta H(x,s)\;\chi'(y)E_{\beta,\eps}(y-s)\,ds .
\]
For $\eps\to0$ the left side converges to $H$ in $C_c^\infty(M\times L')$. The integral on the right side is a limit of Riemann sums in this space, so the value of $K$ is
\[
\sum_{|\beta|=R}\int_LB\bigl(\partial_y^\beta H(\,\cdot\,,s),\,\chi'E_{\beta,\eps}(\,\cdot\,-s)\bigr)\,ds .
\]
This is at most $CA$ with a number $C$ that does not depend on $H$ and $\eps$. Hence $|K(H)|\le CA$.

Next let $k=0$, and let $\sup|\partial_y^\beta H|\le1$ for $|\beta|\le r$. We use the method of (a) only in the variables $y$. Let $H_j=\Delta_j^yH$ and $N'=2^{j+1}$. Then $\sup|H_j|\le C2^{-jr}$. For $z'\in\Gamma_{N'}$ the distribution $\varphi\mapsto B(\varphi,\chi'W_{N',z'})$ is given on the interior of $M'$ by a bounded measure $v_{z'}$, and
\[
K(\chi'H_j)=\sum_{z'\in\Gamma_{N'}}B\bigl(H_j(\,\cdot\,,z'),\chi'W_{N',z'}\bigr)=\sum_{z'\in\Gamma_{N'}}\int H_j(x,z')\,dv_{z'}(x) .
\]
By \eqref{e:gridnorm} the total variation of $\sum t_{z'}v_{z'}$ is at most $AC2^{jl}$ if $|t_{z'}|\le1$ for all $z'$. There are $(4N')^n$ points $z'$. So Lemma~\ref{l:littlewood} gives $|K(\chi'H_j)|\le CA\,2^{j(l+n/2-r)}$. Since $l+n/2-r<0$, the sum over $j$ is at most a constant, and the statement follows as in (a).

Now let $m=1$ and $k\ge1$. For $f\in C_c^\infty(\mathbb R)$ let $If(x)=\int_{-\infty}^x\frac{(x-s)^{k-1}}{(k-1)!}f(s)\,ds$ and $B'(f,\psi)=B(\chi If,\psi)$. If the support of $f$ is contained in a fixed compact set, then $\|\chi If\|_k\le C\sup|f|$. So $B'$ satisfies the condition with $0$ in place of $k$. Let $K'$ be its kernel. If $\chi=1$ in a neighbourhood of the support of $\varphi$, then $\varphi=\chi I\varphi^{(k)}$. So $K(H)=K'(\partial_x^kH)$ for all products $H=\varphi\otimes\psi$ of this kind, and by Theorem~\ref{t:productexpansion} for all $H\in C_c^\infty(M\times L)$. The statement follows from the case $k=0$.
\end{proof}

\begin{proof}[Proof of {\rm(c)}]
Let $d=\min(m,n)$ and $N=k+l+\lfloor d/2\rfloor$. We write $\mathbb R^m=\mathbb R^d\times\mathbb R^{m-d}$ and $\mathbb R^n=\mathbb R^d\times\mathbb R^{n-d}$. One of the additional factors is a point. Let $\chi\in C_c^\infty(\mathbb R^d)$ with $\sum_{p\in\mathbb Z^d}\chi(x+2\pi p)=1$, and let $\chi_1\in C_c^\infty(\mathbb R^d)$ be $1$ on $\operatorname{supp}\chi$. For a test function $\varphi$ on $\mathbb R^m$ let
\[
\varphi^\sharp(x)=\sum_{p\in\mathbb Z^d}\chi_1(x+2\pi p)\,\varphi(x+2\pi p,0)\qquad(x\in\mathbb R^d) ,
\]
and let $\psi^\sharp$ be defined in the same way for test functions $\psi$ on $\mathbb R^n$. For a continuous function $f$ on $\mathbb R^d$ with period $2\pi$ in every variable let $\hat f(\nu)$, $\nu\in\mathbb Z^d$, be its Fourier coefficients. Let $\mu=(\mu_\nu)$ be a family of complex numbers with $|\mu_\nu|\le1$ and
\[
B_\mu(\varphi,\psi)=\sum_{\nu\in\mathbb Z^d}\mu_\nu\,\nu_1^{k+l}\,\widehat{\varphi^\sharp}(\nu)\,\widehat{\psi^\sharp}(-\nu) .
\]
By the inequality of Cauchy and Schwarz and Parseval's formula for $\partial_1^k\varphi^\sharp$ and $\partial_1^l\psi^\sharp$ we have $|B_\mu(\varphi,\psi)|\le C\|\varphi\|_k\|\psi\|_l$ for all test functions, where $C$ does not depend on $\mu$. If $k=l=0$ and $m=n$, then also $|B_\mu(\varphi,\psi)|\le C\|\varphi\|_{L^2}\|\psi\|_{L^2}$.

Let $\tau$ and $\tau'$ be test functions on $\mathbb R^{m-d}$ and $\mathbb R^{n-d}$ with $\tau(0)=\tau'(0)=1$. For a smooth function $f$ on $\mathbb R^d$ with period $2\pi$ in every variable let
\[
H_f((x,x'),(y,y'))=\chi(x)\,\chi(y)\,f(x-y)\,\tau(x')\,\tau'(y') .
\]
The kernel $K_\mu$ of $B_\mu$ satisfies
\[
K_\mu(H_f)=\sum_\nu\mu_\nu\,\nu_1^{k+l}\hat f(\nu) .
\]
For $f(x)=e^{i\langle\nu,x\rangle}$ we see this from the definition of $B_\mu$, since $H_f$ is a product and $(\chi e^{i\langle\nu,\cdot\rangle}\otimes\tau)^\sharp=e^{i\langle\nu,\cdot\rangle}$, and the Fourier series of $f$ converges with all derivatives. The supports of the functions $H_f$ are contained in one compact set, and $\|H_f\|_N\le C\|f\|_N$. We will show that there is no number $C$ with
\begin{equation}\label{e:absolute}
\sum_\nu|\nu_1|^{k+l}|\hat f(\nu)|\le C\,\|f\|_N
\end{equation}
for all smooth functions $f$ on $\mathbb R^d$ with period $2\pi$ in every variable. Then there are functions $f_i$ and families $\mu^i$ such that the norms $\|H_{f_i}\|_N$ are bounded, but $K_{\mu^i}(H_{f_i})\to\infty$. The bilinear forms $B$ with $|B(\varphi,\psi)|\le C\|\varphi\|_k\|\psi\|_l$ for all test functions form a Banach space. By Theorem~\ref{t:kerneltopology}(b) the linear forms $B\mapsto K(H_{f_i})$ on this space are continuous. They are not uniformly bounded. So by the theorem of Banach and Steinhaus there is one form $B$ for which the values of the kernel at the functions $H_{f_i}$ are not bounded. The order of this kernel is not at most $N$, and by (a) it is $N+1=k+l+\kappa$. If $k=l=0$ and $m=n$, then we can use the space of all forms with $|B(\varphi,\psi)|\le C\|\varphi\|_{L^2}\|\psi\|_{L^2}$ in the same way.

\emph{The functions $f$.} Let $g\in C_c^\infty(\mathbb R^d)$ be a function that is not $0$, with $g(x)=0$ for $|x|\ge1$. Let $0<\rho\le1$, $\lambda\ge1/\rho$ and $a\in\mathbb R^d$, and let $f$ be the function with period $2\pi$ that is
\[
f(x)=\lambda^{-N}g\Bigl(\frac{x-a}\rho\Bigr)\exp\Bigl(\frac{i\lambda}{2\rho}|x-a|^2+4i\lambda x_1\Bigr)
\]
for $|x-a|\le\rho$ and $0$ at the other points of the cube with side $2\pi$ and centre $a$. In this proof $c$ and $C$ are positive numbers that depend only on $g$, $d$, $k$ and $l$. All derivatives of the exponent of order $i\ge1$ are at most $C\lambda^i$ on the support. So $\|f\|_N\le C$. The function $g(z)e^{i\lambda\rho|z|^2/2}$ has a Fourier transform that is at most $C(\lambda\rho)^{-d/2}$, because the Fourier transform of $e^{i\lambda\rho|z|^2/2}$ has the constant absolute value $(2\pi/(\lambda\rho))^{d/2}$ and the Fourier transform of $g$ is integrable. Hence
\[
|\hat f(\nu)|\le C\lambda^{-N}\rho^d(\lambda\rho)^{-d/2}=C\lambda^{-N}(\rho/\lambda)^{d/2} .
\]
By Parseval's formula $\sum|\hat f(\nu)|^2=(2\pi)^{-d}\lambda^{-2N}\rho^d\|g\|_{L^2}^2$, and with $\nu_0=(4\lambda,0,\dots,0)$
\[
\sum_\nu|\nu-\nu_0|^2|\hat f(\nu)|^2\le(2\pi)^{-d}\lambda^{-2N}\rho^d\bigl(\rho^{-1}\|\nabla g\|_{L^2}+\lambda\|g\|_{L^2}\bigr)^2 .
\]
If $\lambda\rho\ge C$, then the right side is at most $2\lambda^2\sum|\hat f(\nu)|^2$. So the ball $\Omega=\{\nu:|\nu-\nu_0|\le2\lambda\}$ contains at least half of the sum of the numbers $|\hat f(\nu)|^2$. In this ball $\nu_1\ge2\lambda$. Therefore
\[
\sum_{\nu\in\Omega}|\nu_1|^{k+l}|\hat f(\nu)|\ge\lambda^{k+l}\,\frac{\sum_{\nu\in\Omega}|\hat f(\nu)|^2}{\max|\hat f(\nu)|}\ge c\,\lambda^{k+l-N+d/2}\rho^{d/2} ,
\]
and the exponent of $\lambda$ is $d/2-\lfloor d/2\rfloor$. If $d$ is odd, then for $\rho=1$ and $\lambda\to\infty$ this shows that \eqref{e:absolute} is false.

Let $d$ be even. Then $N\ge1$. For every small $\rho$ there are $s\ge c\rho^{-d}$ disjoint balls of radius $\rho$ in the cube $[0,1]^d$. Let $f_1,\dots,f_s$ be functions of the form $f$ for these balls, with numbers $\lambda_1<\lambda_2<\cdots$. Since the supports are disjoint, $\|f_1+\dots+f_s\|_N\le C$. The Fourier coefficients of each $f_i$ decrease rapidly, and $\sup|f_i|\le C\lambda_i^{-1}$. So if the numbers $\lambda_i$ increase fast enough, then the balls $\Omega_i$ are disjoint, and for $i\ne j$ the sum of $|\nu_1|^{k+l}|\hat f_j(\nu)|$ over $\nu\in\Omega_i$ is at most $s^{-2}$. It follows that the left side of \eqref{e:absolute} for $f_1+\dots+f_s$ is at least $sc\rho^{d/2}-1\ge c'\rho^{-d/2}-1$. This is not bounded for $\rho\to0$.
\end{proof}

\begin{proof}[Proof of {\rm(d)}]
Let $k=0$. By the proof of (c) for $\mathbb R^n\times\mathbb R^n$ there are compact sets $M,L\subset\mathbb R^n$ with the following property. For every $R$ there are a form $B$ with $|B(\varphi,\psi)|\le\sup|\varphi|\,\|\psi\|_l$ and a function $H\in C_c^\infty(M\times L)$ with $\sup|\partial_y^\beta H|\le1$ for $|\beta|\le r-1$ and $|K(H)|>R$. We choose nonnegative test functions $\theta_1,\dots,\theta_P$ on $\mathbb R^n$ with $\sum\theta_p=1$ on $M$ and $\sum\theta_p\le1$ and points $x_p\in M\cap\operatorname{supp}\theta_p$. If the supports are small sets, then $\sum_p\theta_p(x)\,\partial_y^\beta H(x_p,y)$ is close to $\partial_y^\beta H(x,y)$, uniformly for $|\beta|\le r$. So by (b) we can achieve that
\[
\Bigl|\sum_pB(\theta_p,H(x_p,\,\cdot\,))\Bigr|>R .
\]
Now let $m\ge1$. We choose different points $z_1,\dots,z_P$ in the unit ball of $\mathbb R^m$ and functions $\eta_1,\dots,\eta_P\in C_c^\infty(\mathbb R^m)$ with disjoint supports in this ball, with $0\le\eta_p\le1$ and $\eta_p(z_p)=1$. The form $B'(\varphi,\psi)=B(\sum_p\varphi(z_p)\theta_p,\psi)$ satisfies $|B'(\varphi,\psi)|\le\sup|\varphi|\,\|\psi\|_l$. Let $K'$ be its kernel and $H'(x,y)=\sum_p\eta_p(x)H(x_p,y)$. Then $\sup|\partial_y^\beta H'|\le1$ for $|\beta|\le r-1$, and $|K'(H')|>R$. By the theorem of Banach and Steinhaus it follows as in (c) that there is one form for which (b) is false with $r-1$ in place of $r$.
\end{proof}

\begin{corollary}\label{c:nuclearkernel}\tagat{0K1N}\nobreak 
\begin{enumerate}
\item[(a)] Let $H\in C_c^\kappa(X\times Y)$ with $\kappa=\lfloor\min(m,n)/2\rfloor+1$. There are functions $\varphi_i\in C_c(X)$ and $\psi_i\in C_c(Y)$ with $H=\sum\varphi_i\otimes\psi_i$ and $\sum\sup|\varphi_i|\sup|\psi_i|<\infty$. In particular, the operator from $L^2(Y)$ to $L^2(X)$ with the kernel $H$ is \emph{nuclear}\index{nuclear operator}, that is, a sum of operators with kernels $\varphi_i\otimes\psi_i$ such that $\sum\|\varphi_i\|_{L^2}\|\psi_i\|_{L^2}$ is finite.
\item[(b)] For every $d\ge1$ there is a function $H\in C_c^{\lfloor d/2\rfloor}(\mathbb R^d\times\mathbb R^d)$ such that the operator on $L^2(\mathbb R^d)$ with the kernel $H$ is not nuclear.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) First let $H\in C_c^\infty(M\times L)$, and let $H_{ij}$ be as in the proof of Theorem~\ref{t:kernelorder}(a) with $k=l=0$. For a matrix $h=(h_{zz'})$ let $\|h\|_\pi$ be the infimum of the numbers $\sum_s\max|a_s|\max|b_s|$ over all finite sums $h_{zz'}=\sum_sa_s(z)b_s(z')$. This is a norm. By the theorem of Hahn and Banach there is a matrix $b$ with $\|h\|_\pi=\sum h_{zz'}b_{zz'}$ and $|\sum g_{zz'}b_{zz'}|\le\|g\|_\pi$ for all $g$. So Lemma~\ref{l:littlewood} shows that $\|h\|_\pi\le\sqrt{3\min(P,Q)}\max|h_{zz'}|$ for $P\times Q$-matrices. We apply this to $h_{zz'}=H_{ij}(z,z')$. Then \eqref{e:sampling} and \eqref{e:gridnorm} show that $(\chi\otimes\chi')H_{ij}$ is a finite sum of products $f_s\otimes g_s$ of test functions with support in $M'$ and $L'$ such that $\sum\sup|f_s|\sup|g_s|\le C2^{J(\min(m,n)/2-\kappa)}\|H\|_\kappa$. The sum over all $i$ and $j$ is at most $C\|H\|_\kappa$. In general, a function $H\in C_c^\kappa(X\times Y)$ is a sum of functions $H_j\in C_c^\infty(M\times L)$ with $\sum\|H_j\|_\kappa<\infty$, where $M$ and $L$ are fixed compact sets.

(b) Let $q=\lfloor d/2\rfloor$. Let $H_f$ and $B_\mu$ be as in the proof of Theorem~\ref{t:kernelorder}(c) with $m=n=d$ and $k=l=0$. Then $B_\mu(\varphi,\psi)$ is the trace of the product of the operator with the kernel $\varphi\otimes\psi$ and a bounded operator that depends only on $\mu$ and whose norm is at most $C$. So if a nuclear operator is the sum of the operators with the kernels $\varphi_i\otimes\psi_i$ and $\sum\|\varphi_i\|_{L^2}\|\psi_i\|_{L^2}\le A$, then the number $\sum B_\mu(\varphi_i,\psi_i)$ depends only on the kernel, and it is at most $CA$. Suppose that all kernels in $C_c^q(\mathbb R^d\times\mathbb R^d)$ define nuclear operators. By the closed graph theorem the infimum of the numbers $A$ is at most $C\|H\|_q$ for all $H$ with support in a given compact set. So $|K_\mu(H_f)|\le C\|f\|_q$ for all smooth $f$ with period $2\pi$ and all $\mu$. This is \eqref{e:absolute} with $k=l=0$, which is false.
\end{proof}

\subsection*{Notes}

Schwartz announced the kernel theorem at the congress of 1950 \cite{Sch50} and proved it in \cite{Sch55}. A second proof with Grothendieck's nuclear spaces is in \cite[p.~93]{Sch57}; it also shows that the correspondence is a homeomorphism. The first proof given here is that of Ehrenpreis \cite{Ehr56} and Gask \cite{Gas60}. H\"ormander \cite[Theorem~5.2.1]{HorI} constructs the kernel as the limit of the functions $B(\rho_\eps(x-\,\cdot\,),\rho_\eps(y-\,\cdot\,))$. The second proof uses primitives of high order in all variables. Dieudonn\'e's proof, which is followed in \cite{Mis17}, does this in the variables $y$ alone.

Gask gets the order $k+l+m+n+2$ in our notation, and Peetre \cite[p.~118]{Pee60} gets $k+l+m+n+1$ for $m=n$, a number that also H\"ormander's proof gives. Anto\-ni\'c, Erceg and Mi\v sur \cite{AEM21,Mis17} show that $K$ satisfies an estimate as in (b), for all $k$ and $m$, with $n(l+2)$ or $l+2n$ in place of $l+n$. A proposition of Grothendieck \cite[Chap.~II, pp.~29--31, Prop.~5]{Gro55} gives such an estimate with $l+n+1$, for all $k$ and $m$, and so the order is at most $k+l+\min(m,n)+1$. For $k=l=0$ and $n=1$ a dual form of Theorem~\ref{t:kernelorder} is due to Varopoulos \cite[Theorem~7.1.1]{Var67}, who also used a dyadic decomposition together with Littlewood's inequality. For forms that are bounded on $L^2$ see Corollary~\ref{c:nuclearkernel} and Delgado and Ruzhansky \cite[Corollary~4.2, Remark~4.5]{DR14}. For $n=1$ results of this kind are classical in the theory of integral operators since Bernstein's theorem on absolutely convergent Fourier series. We do not know a reference for the general case. In \cite{ClaKer26} there are the following extensions. The number in (a) is also the best one for forms with $|B(\varphi,\psi)|\le\|\varphi\|_{H^k}\|\psi\|_{H^l}$, for all $k,l,m,n$. If $a,b\ge1$ are integers, then the kernel of every form as in the theorem can be estimated by derivatives with $|\alpha|\le k+a$ and $|\beta|\le l+b$ if and only if $\frac am+\frac bn>\frac12$. The inequality for matrices in Lemma~\ref{l:littlewood} is due to Littlewood \cite{Lit30}. The formula \eqref{e:sobolevformula} is Sobolev's \cite[pp.~487, 488]{Sob38}.

For $k\ge1$, $m\ge2$ and $n\ge3$ we do not know whether $r$ can take the place of $l+n$ in (b). If we use \eqref{e:dyadic} in both groups of variables, then the proof of (a) gives the estimate with $|\alpha|\le k+1$ and $|\beta|\le r$. The question concerns the dual space $E$ of $C^k([0,1]^m)$, which contains the $v_{z'}$ in the proof of (b). By a theorem of Maurey and Pisier \cite[Th\'eor\`eme~1.1]{MP76} $r$ is sufficient for all $n$ if and only if $E$ has cotype $q$ for all $q>2$, and a number less than $l+n$ is sufficient for some $n$ if and only if $E$ has finite cotype. For $k=1$ and $m=2$ the latter is an open question of Bourgain; see \cite[Section~1.5]{ANN18}.

\section{Nuclear spaces}\label{s:nuclear}

A test function on $\mathbb R^n$ satisfies $\sup|\varphi|\le\int|\partial_1\cdots\partial_n\varphi|\,dx$. So in the space $C_c^\infty(K)$ every norm can be estimated by an integral of the absolute values of linear forms, here of $\varphi\mapsto\partial^\alpha\varphi(t)$, and not only by their supremum. This is impossible in a Banach space of infinite dimension. Grothendieck discovered how much follows from this property, and called the locally convex spaces that have it nuclear. Every continuous linear map from a nuclear space to a Banach space is an absolutely convergent series of maps of rank one. Every continuous bilinear form has a similar expansion, and this gives a third proof of the kernel theorem. A series in a nuclear space that converges in every order converges absolutely, and Fr\'echet spaces with this property are nuclear. In the first part of the section we prove these theorems, and we show that the spaces $C^\infty(X)$, $C_c^\infty(X)$, $\mathcal D'(X)$ and $\mathcal E'(X)$ are nuclear. In the last part we compare the spaces for different sets $X$. As topological vector spaces, all spaces $C^\infty(X)$ with a nonempty open set $X$ in some $\mathbb R^n$, $n\ge1$, are isomorphic to each other, and so are all spaces $C_c^\infty(X)$.

\subsection*{The definition}

All locally convex spaces in this section are complex vector spaces, and they are Hausdorff spaces. Let $E$ be such a space, and let $E'$ be the space of the continuous linear forms on $E$. For a linear form $a$ and a seminorm $p$ on $E$ we write $|a|\le p$ if $|a(x)|\le p(x)$ for all $x\in E$. By the theorem of Hahn and Banach $p(x)$ is the maximum of the numbers $|a(x)|$ with $|a|\le p$.

We call $E$ \emph{nuclear}\index{nuclear space} if for every continuous seminorm $p$ on $E$ there are a continuous seminorm $q$, a finite measure space $(T,\mu)$ and linear forms $a_t$ on $E$ with $|a_t|\le q$ for $t\in T$ such that for every $x\in E$ the function $t\mapsto a_t(x)$ is measurable and
\begin{equation}\label{e:nuclear}
p(x)\le\int_T|a_t(x)|\,d\mu(t) .
\end{equation}

For a seminorm $p$ let $E_p$ be the completion of the quotient of $E$ by the space $\{x:p(x)=0\}$ with the norm that $p$ defines. This is a Banach space, and every $x\in E$ has an image in $E_p$, which we also denote by $x$. If $p\le q$, then the identity of $E$ induces a map $E_q\to E_p$ whose norm is at most $1$. We call $h$ a \emph{Hilbert seminorm}\index{Hilbert seminorm} if $h(x)^2=(x,x)_h$ for a semidefinite Hermitian form $(\,\cdot\,,\,\cdot\,)_h$. Then $E_h$ is a Hilbert space. A sequence $(x_i)$ in $E$ is \emph{orthonormal for $h$} if $(x_i,x_j)_h=\delta_{ij}$.

A continuous linear map $S$ from $E$ to a Banach space $F$ is called \emph{nuclear} if there are a continuous seminorm $q$ on $E$, linear forms $a_j$ on $E$ with $|a_j|\le q$, elements $y_j\in F$ with $\|y_j\|\le1$ and numbers $\lambda_j\ge0$ with $\sum\lambda_j<\infty$ such that
\[
Sx=\sum_{j=1}^\infty\lambda_j\,a_j(x)\,y_j\qquad(x\in E) .
\]

\begin{theorem}\label{t:nuclear}\tagat{0K1O}\nobreak 
For a locally convex space $E$ the following conditions are equivalent.
\begin{enumerate}
\item[(a)] $E$ is nuclear.
\item[(b)] For every continuous seminorm $p$ there are continuous Hilbert seminorms $h$ and $h'$ with $p\le h\le h'$ such that $\sum h(x_i)^2\le1$ for every finite sequence $(x_i)$ in $E$ that is orthonormal for $h'$.
\item[(c)] For every continuous seminorm $p$ the map $E\to E_p$ is nuclear.
\item[(d)] Every continuous linear map from $E$ to a Banach space is nuclear.
\item[(e)] For every continuous seminorm $p$ there are a continuous seminorm $q$ and a number $C$ such that for every finite sequence $(x_i)$ in $E$
\[
\sum_ip(x_i)\le C\,\sup_{|a|\le q}\,\sum_i|a(x_i)| .
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(a)$\Rightarrow$(b). Let $p$ be given, let \eqref{e:nuclear} be satisfied, and let $M=\mu(T)$. We may assume that $M>0$. The formula
\[
h(x)^2=M\int_T|a_t(x)|^2\,d\mu(t)
\]
defines a Hilbert seminorm, and $p\le h\le Mq$ by the Cauchy-Schwarz inequality. So every continuous seminorm is bounded by a continuous Hilbert seminorm. Let $g$ be a continuous Hilbert seminorm with $q\le g$, and let $h'=Mg$. Let $(x_i)$ be a finite sequence that is orthonormal for $h'$. Then the sequence of the elements $y_i=Mx_i$ is orthonormal for $g$. For all complex numbers $c_i$ we have $|\sum c_ia_t(y_i)|\le g(\sum c_iy_i)=(\sum|c_i|^2)^{1/2}$. Hence $\sum|a_t(y_i)|^2\le1$ for every $t$. We multiply by $M$ and integrate, and we get $\sum h(y_i)^2\le M^2$, that is, $\sum h(x_i)^2\le1$.

(b)$\Rightarrow$(c). Let $h$ and $h'$ be as in (b), and let $B:E_{h'}\to E_h$ be the map that is induced by the identity of $E$. For every finite orthonormal sequence $(e_i)$ in $E_{h'}$ we have $\sum\|Be_i\|^2\le1$. For we can approximate the $e_i$ by elements of $E$, and these can be made orthonormal by the Gram-Schmidt process. So $B$ is a Hilbert-Schmidt operator, and its Hilbert-Schmidt norm is at most $1$. We apply (b) again with the seminorm $h'$ in place of $p$. So there is a continuous Hilbert seminorm $h''\ge h'$ such that the map $A:E_{h''}\to E_{h'}$ has the same property. Let $(e_i)$ be an orthonormal basis of $E_{h'}$. For $x\in E$ we have in $E_h$
\[
x=BAx=\sum_i(Ax,e_i)\,Be_i=\sum_i(x,A^*e_i)\,Be_i .
\]
Here $\sum\|A^*e_i\|^2\le1$ and $\sum\|Be_i\|^2\le1$. Hence only countably many terms are not $0$, and $\sum\|A^*e_i\|\|Be_i\|\le1$. The linear form $x\mapsto(x,A^*e_i)$ is bounded by $\|A^*e_i\|\,h''(x)$. So the map $E\to E_h$ is nuclear. We compose it with the map $E_h\to E_p$.

(c)$\Rightarrow$(d). Let $S$ be a continuous linear map from $E$ to a Banach space $F$, and let $p(x)=\|Sx\|$. Then $S$ is the composition of the map $E\to E_p$ and an isometric map $E_p\to F$.

(d)$\Rightarrow$(a). Let $p$ be a continuous seminorm. By (d) the map $E\to E_p$ is nuclear. This gives $p(x)\le\sum\lambda_j|a_j(x)|$ with $|a_j|\le q$ and $\sum\lambda_j<\infty$. The sum is an integral over $T=\{1,2,\dots\}$ with the measure $\mu(\{j\})=\lambda_j$.

(a)$\Rightarrow$(e). If \eqref{e:nuclear} is satisfied, then $\sum p(x_i)\le\int_T\sum|a_t(x_i)|\,d\mu(t)$, and for every $t$ the sum in the integral is at most the supremum in (e). So we can take $C=\mu(T)$.

(e)$\Rightarrow$(a). Let $T$ be the set of all linear forms $a$ on $E$ with $|a|\le q$, with the topology of pointwise convergence. This is a compact space. For every finite sequence $x=(x_1,\dots,x_r)$ in $E$ the function
\[
g_x(a)=\sum_i\bigl(p(x_i)-C|a(x_i)|\bigr)
\]
is continuous on $T$, and by (e) there is a point where it is not positive. The set of the functions $g_x$ is a convex cone, because we can join two sequences to one and multiply the elements of a sequence by a positive number. It does not meet the open convex cone of all positive functions in the space of continuous real functions on $T$. By the theorem of Hahn and Banach there is a linear form on this space, not $0$, that is at most $0$ on the first cone and at least $0$ on the second one. It is given by a positive measure $\mu$ on $T$, and we may assume that $\mu(T)=1$. For a sequence with one element $x$ we get $p(x)\le C\int_T|a(x)|\,d\mu(a)$.
\end{proof}

By (c) the map $E\to E_p$ is a limit of maps of finite rank, uniformly on every bounded subset of $E$. So it maps bounded sets to relatively compact sets. In particular, a normed space is nuclear if and only if its dimension is finite.

\begin{proposition}\label{p:nuclearpermanence}\tagat{0K1P}\nobreak 
\begin{enumerate}
\item[(a)] A linear subspace of a nuclear space is nuclear. The quotient of a nuclear space by a closed subspace is nuclear.
\item[(b)] The product of any family of nuclear spaces is nuclear. The direct sum of a sequence of nuclear spaces is nuclear.
\item[(c)] The strong dual of a nuclear Fr\'echet space is nuclear.
\end{enumerate}
\end{proposition}

The topology of a direct sum is the one for which a seminorm is continuous if and only if its restriction to every summand is continuous. The strong dual of $E$ is the space $E'$ with the topology of uniform convergence on the bounded subsets of $E$.

\begin{proof}
(a) For a subspace this follows from the definition, because every continuous seminorm on a subspace is bounded by the restriction of a continuous seminorm on the whole space. Let $N$ be a closed subspace of the nuclear space $E$, let $\pi:E\to E/N$ be the projection, and let $p$ be a continuous seminorm on $E/N$. By Theorem~\ref{t:nuclear}(b) for the seminorm $p\circ\pi$ there are $h$ and $h'$ with $p\circ\pi\le h\le h'$. For a continuous Hilbert seminorm $g$ on $E$ let $\dot g(\pi x)=\inf_{y\in N}g(x+y)$. This is the norm of the component of $x$ in $E_g$ that is orthogonal to $N$. So $\dot g$ is a continuous Hilbert seminorm on $E/N$, and $p\le\dot h\le\dot h'$. Let the sequence of the elements $\pi x_i$ be orthonormal for $\dot h'$, and let $e_i$ be the component of $x_i$ in $E_{h'}$ that is orthogonal to $N$. These elements are orthonormal in $E_{h'}$. The map $B:E_{h'}\to E_h$ takes $x_i-e_i$ to the closure of the image of $N$ in $E_h$. So $\dot h(\pi x_i)\le\|Be_i\|$ and $\sum\dot h(\pi x_i)^2\le1$, as in the proof of Theorem~\ref{t:nuclear}.

(b) For every continuous seminorm $p$ on the product of the spaces $E_i$ there are finitely many continuous seminorms $p_i$ on some of the spaces $E_i$ with $p(x)\le\sum p_i(x_i)$. If each $p_i$ is bounded by an integral as in \eqref{e:nuclear}, then their sum is bounded by an integral over the disjoint union of the measure spaces. Now let $p$ be a continuous seminorm on the direct sum of $E_1,E_2,\dots$. Then $p(x)\le\sum p(x_i)$, and by the definition we have $p(x_i)\le\int_{T_i}|a_t(x_i)|\,d\mu_i(t)$ for $x_i\in E_i$ with $|a_t|\le q_i$. We may multiply $\mu_i$ by a positive number and divide the linear forms $a_t$ with $t\in T_i$ by the same number. So we can achieve $\mu_i(T_i)\le2^{-i}$. Then $p$ is bounded by an integral over the disjoint union of all $T_i$, and its linear forms are bounded by the continuous seminorm $\sum q_i(x_i)$.

(c) Let $E$ be a nuclear Fr\'echet space. We can replace $h'$ in Theorem~\ref{t:nuclear}(b) by any larger continuous Hilbert seminorm, because the composition of a map of norm at most $1$ and a Hilbert-Schmidt operator does not have a larger Hilbert-Schmidt norm. So there are continuous Hilbert seminorms $h_1\le h_2\le\cdots$ that define the topology of $E$ such that $\sum_ih_k(x_i)^2\le1$ for every finite sequence that is orthonormal for $h_{k+1}$. Let $\mathcal B$ be a bounded subset of $E$. We choose numbers $1\ge\eps_1\ge\eps_2\ge\cdots>0$ with $\eps_kh_k\le2^{-k}$ on $\mathcal B$, and we set
\[
h(x)^2=\sum_{k\ge1}\eps_k^2\,h_k(x)^2,\qquad h'(x)^2=\sum_{k\ge1}4^{-k}\eps_{k+1}^2\,h_k(x)^2 .
\]
Let $H$ be the space of all $x\in E$ with $h(x)<\infty$, and let $H'$ be the same for $h'$. Since $E$ is complete, these are Hilbert spaces with the norms $h$ and $h'$. We have $h'\le h$, and $h\le1$ on $\mathcal B$. The sets $\{h\le1\}$ and $\{h'\le1\}$ are bounded subsets of $E$. If $(x_i)$ is a finite sequence that is orthonormal for $h$, then $\sum_ih_k(x_i)^2\le\eps_{k+1}^{-2}$, because $\eps_{k+1}h_{k+1}\le h$. Therefore $\sum_ih'(x_i)^2\le\sum_k4^{-k}\le1$.

For $u\in E'$ let $g(u)$ and $g'(u)$ be the supremum of $|u(x)|$ over all $x$ with $h(x)\le1$ and with $h'(x)\le1$. These are the norms of the restrictions of $u$ in the dual spaces of $H$ and $H'$. So they are continuous Hilbert seminorms on the strong dual of $E$, and $\sup_{\mathcal B}|u|\le g(u)\le g'(u)$. Let $(u_i)$ be a finite sequence that is orthonormal for $g'$. Then $\sum_i|u_i(x)|^2\le h'(x)^2$ for $x\in H'$. Let $(e_j)$ be an orthonormal basis of $H$. We get
\[
\sum_ig(u_i)^2=\sum_i\sum_j|u_i(e_j)|^2\le\sum_jh'(e_j)^2\le1 .
\]
So the strong dual satisfies the condition (b) of Theorem~\ref{t:nuclear}.
\end{proof}

\begin{theorem}\label{t:nuclearspaces}\tagat{0K1Q}\nobreak 
Let $X\subseteq\mathbb R^n$ be open and $K\subset\mathbb R^n$ compact. The spaces $C^\infty(X)$, $C_c^\infty(K)$ and $C_c^\infty(X)$ are nuclear. The spaces $\mathcal D'(X)$ and $\mathcal E'(X)$ are nuclear for their strong topologies.
\end{theorem}

\begin{proof}
For $g\in C_c^\infty(\mathbb R^n)$ we have
\begin{equation}\label{e:supintegral}
\sup|g|\le\int|\partial_1\cdots\partial_ng(t)|\,dt ,
\end{equation}
because $g(x)$ is the integral of $\partial_1\cdots\partial_ng$ over the set of all $t$ with $t_i<x_i$ for $i=1,\dots,n$. Let $L\subset X$ be compact and $k\ge0$. We choose a function $\chi\in C_c^\infty(X)$ that is $1$ in a neighbourhood of $L$, and we apply \eqref{e:supintegral} to $g=\partial^\alpha(\chi f)$ with $|\alpha|\le k$. By Leibniz' rule there is a number $C$ with
\[
\|f\|_{k,L}\le C\sum_{|\beta|\le k+n}\int_{\operatorname{supp}\chi}|\partial^\beta f(t)|\,dt\qquad(f\in C^\infty(X)) .
\]
The linear forms $f\mapsto\partial^\beta f(t)$ on the right side are bounded by the seminorm $\|f\|_{k+n,\operatorname{supp}\chi}$. So $C^\infty(X)$ is nuclear, and $C_c^\infty(K)$ is nuclear as a subspace of $C^\infty(\mathbb R^n)$.

Let $(\psi_j)$ be a locally finite partition of unity on $X$ with $\psi_j\in C_c^\infty(X)$, and let $K_j=\operatorname{supp}\psi_j$. The map $\varphi\mapsto(\psi_j\varphi)$ from $C_c^\infty(X)$ to the direct sum of the spaces $C_c^\infty(K_j)$ is continuous by Theorem~\ref{t:testtopology}(a), because on $C_c^\infty(K)$ only finitely many components are not $0$. The map $(g_j)\mapsto\sum g_j$ in the other direction is continuous, and it is a left inverse. So $C_c^\infty(X)$ is isomorphic to a subspace of the direct sum, and Proposition~\ref{p:nuclearpermanence} shows that it is nuclear.

The space $\mathcal E'(X)$ is the strong dual of the Fr\'echet space $C^\infty(X)$. Let $K_1\subseteq K_2\subseteq\cdots$ be compact sets such that every compact subset of $X$ is contained in one of them. Every bounded subset of $C_c^\infty(X)$ is a bounded subset of one of the spaces $C_c^\infty(K_i)$ by Theorem~\ref{t:testtopology}(c). So the restrictions of a distribution to these spaces define an isomorphism of $\mathcal D'(X)$ onto a subspace of the product of the strong duals of the Fr\'echet spaces $C_c^\infty(K_i)$. We use Proposition~\ref{p:nuclearpermanence} again.
\end{proof}

\subsection*{Bilinear forms}

\begin{theorem}\label{t:nuclearforms}\tagat{0K1R}\nobreak 
Let $E$ be a nuclear space, let $F$ be a locally convex space, and let $B$ be a continuous bilinear form on $E\times F$. There are continuous seminorms $q$ on $E$ and $r$ on $F$, linear forms $a_j$ on $E$ and $b_j$ on $F$ with $|a_j|\le q$ and $|b_j|\le r$, and numbers $\lambda_j\ge0$ with $\sum\lambda_j<\infty$ such that
\[
B(x,y)=\sum_{j=1}^\infty\lambda_j\,a_j(x)\,b_j(y)\qquad(x\in E,\ y\in F) .
\]
If $E$ and $F$ are Fr\'echet spaces, then it is enough that $B$ is separately continuous.
\end{theorem}

\begin{proof}
There are continuous seminorms $p$ and $r$ with $|B(x,y)|\le p(x)r(y)$. Let $G$ be the Banach space of all linear forms $b$ on $F$ with $|b|\le Cr$ for some number $C$, where $\|b\|$ is the smallest such number. The map $x\mapsto B(x,\,\cdot\,)$ from $E$ to $G$ is linear, and its norm is at most $p(x)$. We apply Theorem~\ref{t:nuclear}(d) to it.

Let $E$ and $F$ be Fr\'echet spaces and $B$ separately continuous. If $x_j\to0$ in $E$ and $y_j\to0$ in $F$, then the continuous linear forms $B(x_j,\,\cdot\,)$ on $F$ converge to $0$ at every point. By the theorem of Banach and Steinhaus they are equicontinuous. So $B(x_j,y_j)\to0$. Since the spaces are metrizable, $B$ is continuous.
\end{proof}

\begin{proof}[Third proof of Theorem~\ref{t:kernel}]
Let $B$ be a separately continuous bilinear form on $C_c^\infty(X)\times C_c^\infty(Y)$, where $X\subseteq\mathbb R^m$ and $Y\subseteq\mathbb R^n$ are open. As in the first two proofs, for compact sets $M\subset X$ and $L\subset Y$ we need a linear form $K_{ML}$ on $C_c^\infty(M\times L)$ with $K_{ML}(\varphi\otimes\psi)=B(\varphi,\psi)$ that is bounded by a multiple of one of the norms $\|\cdot\|_N$. We apply Theorem~\ref{t:nuclearforms} to the restriction of $B$ to the nuclear Fr\'echet spaces $C_c^\infty(M)$ and $C_c^\infty(L)$. So
\[
B(\varphi,\psi)=\sum\lambda_j\,a_j(\varphi)\,b_j(\psi)\qquad(\varphi\in C_c^\infty(M),\ \psi\in C_c^\infty(L)) ,
\]
where $\sum\lambda_j<\infty$ and $|a_j(\varphi)|\le C\|\varphi\|_k$, $|b_j(\psi)|\le C\|\psi\|_k$ with fixed numbers $C$ and $k$. By the theorem of Hahn and Banach we can extend $a_j$ and $b_j$ to distributions on $X$ and $Y$. By Theorem~\ref{t:tensorproduct}(b) we have $|(a_j\otimes b_j)(H)|\le C^2\|H\|_{2k}$ for $H\in C_c^\infty(M\times L)$. So the linear form
\[
K_{ML}(H)=\sum\lambda_j\,(a_j\otimes b_j)(H)
\]
has the desired properties.
\end{proof}

In the first proof the test functions are expanded, here the bilinear form. We see that locally every distribution on $X\times Y$ is an absolutely convergent series of tensor products of distributions.

\subsection*{Series}

A series $\sum x_i$ in a locally convex space \emph{converges unconditionally}\index{unconditional convergence} if it converges for every order of its terms. Then $\sum|a(x_i)|<\infty$ for every continuous linear form $a$, because this is true for series of complex numbers. The series \emph{converges absolutely} if $\sum p(x_i)<\infty$ for every continuous seminorm $p$.

\begin{theorem}\label{t:summable}\tagat{0K1S}\nobreak 
\begin{enumerate}
\item[(a)] Let $(x_i)$ be a sequence in a nuclear space $E$ with $\sum|a(x_i)|<\infty$ for every $a\in E'$. Then $\sum p(x_i)<\infty$ for every continuous seminorm $p$.
\item[(b)] Let $E$ be a Fr\'echet space in which every unconditionally convergent series converges absolutely. Then $E$ is nuclear.
\item[(c)] In every Banach space of infinite dimension there is a series that converges unconditionally, but not absolutely.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $S$ be the set of all finite sums $\sum\theta_ix_i$ with complex numbers $\theta_i$ with $|\theta_i|\le1$. Every $a\in E'$ is bounded on $S$, so $S$ is bounded in $E$. Let $p$, $q$ and $C$ be as in Theorem~\ref{t:nuclear}(e). Then $\sum p(x_i)\le C\sup_Sq$.

(b) Let $p_1\le p_2\le\cdots$ be seminorms that define the topology, and let $p$ be a continuous seminorm. If the condition (e) in Theorem~\ref{t:nuclear} is not satisfied for $p$, then for every $j$ there is a finite family $F_j$ of elements of $E$ with
\[
\sum_{x\in F_j}p(x)=1,\qquad\sup_{|a|\le p_j}\,\sum_{x\in F_j}|a(x)|\le2^{-j} .
\]
We write the elements of $F_1,F_2,\dots$ one after the other. Let $i\le j$, and let $J$ be a finite part of the sequence that has no elements of $F_1,\dots,F_{j-1}$. Then
\[
p_i\Bigl(\sum_{x\in J}x\Bigr)=\sup_{|a|\le p_i}\Bigl|\sum_{x\in J}a(x)\Bigr|\le\sum_{l\ge j}2^{-l}=2^{1-j} .
\]
So the series converges in every order, but it does not converge absolutely. This is a contradiction.

(c) follows from (b), because a nuclear Banach space has finite dimension.
\end{proof}

\subsection*{Smooth functions and rapidly decreasing sequences}

Let $s$ be the space of all sequences $(x_j)_{j\ge1}$ of complex numbers for which the numbers $j^kx_j$ are bounded for every $k$, with the norms $\sup_jj^k|x_j|$. Such sequences are called \emph{rapidly decreasing}\index{rapidly decreasing sequence}. We can also use other index sets. Let $s(\mathbb N^n)$ be the space of all families $(c_\nu)_{\nu\in\mathbb N^n}$ for which the numbers $(1+|\nu|)^kc_\nu$ are bounded for every $k$. We number the elements of $\mathbb N^n$ in such a way that $|\nu|$ does not decrease. Then the number of $\nu$ is bounded by a power of $1+|\nu|$, and conversely, as in the proof of Theorem~\ref{t:productexpansion}. So $s(\mathbb N^n)$ is isomorphic to $s$.

For a closed cube $Q\subset\mathbb R^n$ let $C^\infty(Q)$ be the space of the restrictions to $Q$ of the functions in $C^\infty(\mathbb R^n)$, with the norms $\|f\|_{k,Q}$. Let $T_j$ be the Chebyshev polynomials, that is, $T_j(\cos\theta)=\cos j\theta$ for $j\ge0$. For $\nu\in\mathbb N^n$ let $T_\nu(x)=T_{\nu_1}(x_1)\cdots T_{\nu_n}(x_n)$.

\begin{theorem}\label{t:chebyshev}\tagat{0K1T}\nobreak 
Let $Q=[-1,1]^n$ with $n\ge1$.
\begin{enumerate}
\item[(a)] Every $f\in C^\infty(Q)$ has exactly one expansion $f=\sum_\nu c_\nu(f)\,T_\nu$ with rapidly decreasing coefficients. The map $f\mapsto(c_\nu(f))$ is an isomorphism of $C^\infty(Q)$ onto $s(\mathbb N^n)$.
\item[(b)] Let $V$ be an open set with $Q\subset V$. There is a continuous linear map $E:C^\infty(Q)\to C_c^\infty(V)$ with $Ef=f$ on $Q$.
\item[(c)] Let $f$ be a smooth function in the interior of $Q$ all of whose derivatives are bounded. Then $f$ is the restriction of a function in $C^\infty(Q)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $f\in C^\infty(Q)$. The function $g(\theta)=f(\cos\theta_1,\dots,\cos\theta_n)$ is smooth on $\mathbb R^n$. It is even in every variable and has the period $2\pi$ in every variable. Its derivatives of order at most $k$ are bounded by a constant times $\|f\|_{k,Q}$. So its Fourier series has the form
\[
g(\theta)=\sum_{\nu\in\mathbb N^n}c_\nu(f)\cos\nu_1\theta_1\cdots\cos\nu_n\theta_n ,
\]
and integration by parts gives $|c_\nu(f)|\le C_k(1+|\nu|)^{-k}\|f\|_{k,Q}$ for every $k$. Hence $f=\sum c_\nu(f)T_\nu$ on $Q$. The coefficients are unique, because they are the Fourier coefficients of $g$.

Now we estimate the polynomials $T_j$. We have
\[
T_j'(\cos\theta)=j\,\frac{\sin j\theta}{\sin\theta}=j\sum_{l=0}^{j-1}\cos\bigl((j-1-2l)\theta\bigr) .
\]
So $T_j'$ is $j$ times the sum of $j$ polynomials $T_i$ with $i<j$. Hence $T_j^{(k)}$ is a linear combination of polynomials $T_i$ with nonnegative coefficients whose sum is at most $j^{2k}$. Since $|T_i|\le1$ on $[-1,1]$ and $T_i(1)=1$, we get $|T_j^{(k)}(t)|\le T_j^{(k)}(1)\le j^{2k}$ for $|t|\le1$. For $j\ge1$ and $0\le t\le j^{-2}$ Taylor's formula gives
\[
0\le T_j^{(k)}(1+t)=\sum_{i\ge0}T_j^{(k+i)}(1)\,\frac{t^i}{i!}\le\sum_{i\ge0}\frac{j^{2k+2i}\,j^{-2i}}{i!}=e\,j^{2k} .
\]
The polynomial $T_j$ is even or odd. So $|T_j^{(k)}(t)|\le e\,j^{2k}$ for $|t|\le1+j^{-2}$.

Let $0<\eps\le1$, and let $\chi\in C^\infty(\mathbb R)$ be a function with $\chi(t)=1$ for $t\le0$ and $\chi(t)=0$ for $t\ge\eps$. We set $S_j(t)=\chi\bigl(j^2(|t|-1)\bigr)T_j(t)$ for $j\ge1$ and $S_0(t)=\chi(|t|-1)$. These functions belong to $C_c^\infty(\mathbb R)$ and vanish for $|t|\ge1+\eps$. We have $S_j=T_j$ on $[-1,1]$, and $|S_j^{(k)}|\le C_k(1+j)^{2k}$. For every rapidly decreasing family $(c_\nu)$ the series
\[
\sum_{\nu}c_\nu\,S_{\nu_1}(x_1)\cdots S_{\nu_n}(x_n)
\]
converges in $C_c^\infty(\mathbb R^n)$. The norm $\|\cdot\|_k$ of the sum is at most a constant times $\sup_\nu(1+|\nu|)^{2k+n+1}|c_\nu|$. On $Q$ the sum is equal to $\sum c_\nu T_\nu$. So $\sum c_\nu T_\nu$ belongs to $C^\infty(Q)$ and is a continuous function of $(c_\nu)$. This proves (a). For (b) we choose $\eps$ so small that $[-1-\eps,1+\eps]^n\subset V$, and we take for $Ef$ the sum of the series with $c_\nu=c_\nu(f)$.

(c) For $0<t<1$ let $f_t(x)=f(tx)$. This is a smooth function in a neighbourhood of $Q$, so $f_t\in C^\infty(Q)$, and the norms $\|f_t\|_{k,Q}$ are bounded for every $k$. By the estimate for the coefficients there are numbers $C_k$ with $|c_\nu(f_t)|\le C_k(1+|\nu|)^{-k}$ for all $t$. For $t\to1$ the functions $f_t$ are bounded and converge to $f$ at every point in the interior of $Q$. So the Fourier coefficients $c_\nu(f_t)$ converge to numbers $c_\nu$. This family is rapidly decreasing, and $f=\sum c_\nu T_\nu$ in the interior of $Q$.
\end{proof}

The next lemma is an abstract form of Pe\l czy\'nski's decomposition method. We say that $E$ is a \emph{complemented part} of $S$ if there are continuous linear maps $A:E\to S$ and $R:S\to E$ with $RA=1$. Then $AR$ is a continuous projection of $S$ onto a subspace that is isomorphic to $E$. Let $s^{\mathbb N}$ be the product and $s^{(\mathbb N)}$ the direct sum of countably many copies of $s$.

\begin{lemma}\label{l:decomposition}\tagat{0K1U}\nobreak 
Let $S$ be one of the spaces $s$, $s^{\mathbb N}$ and $s^{(\mathbb N)}$. If a locally convex space $E$ is a complemented part of $S$ and $S$ is a complemented part of $E$, then $E$ is isomorphic to $S$.
\end{lemma}

\begin{proof}
For a locally convex space $G$ let $G^*$ be the following space of sequences $(x_j)_{j\ge1}$ in $G$. If $S=s^{\mathbb N}$, then $G^*$ is the product of countably many copies of $G$. If $S=s^{(\mathbb N)}$, then it is the direct sum. If $S=s$, then it consists of all sequences for which $\sup_jj^kp(x_j)$ is finite for every $k$ and every continuous seminorm $p$ on $G$, with these seminorms. In each case $S^*$ is isomorphic to $S$. For $S=s$ this follows from $s(\mathbb N^2)\cong s$, and in the other cases it is clear. Moreover, $G^*\cong G\oplus G^*$, if we split off the first element of the sequences, and $(G_1\oplus G_2)^*\cong G_1^*\oplus G_2^*$.

There are spaces $G$ and $G'$ with $S\cong E\oplus G$ and $E\cong S\oplus G'$, namely the kernels of the projections. Hence
\[
S\cong S^*\cong E^*\oplus G^*\cong E\oplus E^*\oplus G^*\cong E\oplus S^*\cong E\oplus S .
\]
The space $S\oplus S$ is isomorphic to $S$. So $E\cong S\oplus G'\cong S\oplus S\oplus G'\cong S\oplus E\cong S$.
\end{proof}

\begin{theorem}[Valdivia, Vogt]\label{t:sequencespaces}\tagat{0K1V}\index{Valdivia and Vogt, theorem of}\nobreak 
Let $n\ge1$, let $Q\subset\mathbb R^n$ be a closed cube, and let $X\subseteq\mathbb R^n$ be open and not empty. As topological vector spaces, $C^\infty(Q)$ and $C_c^\infty(Q)$ are isomorphic to $s$, the space $C^\infty(X)$ is isomorphic to $s^{\mathbb N}$, and $C_c^\infty(X)$ is isomorphic to $s^{(\mathbb N)}$.
\end{theorem}

\begin{proof}
For $C^\infty(Q)$ this is Theorem~\ref{t:chebyshev}(a).

\emph{The space $C_c^\infty(Q)$.} Let $Q=[-1,1]^n$ and $3Q=[-3,3]^n$. First let $n=1$. By Theorem~\ref{t:chebyshev}(b) for the intervals $[1,3]$ and $[-3,-1]$ there are continuous linear maps
\[
E_+:C^\infty([1,3])\to C_c^\infty((0,4)),\qquad E_-:C^\infty([-3,-1])\to C_c^\infty((-4,0))
\]
that extend the functions. For $g\in C^\infty([-3,3])$ let $Pg=g-E_+g-E_-g$ on $[-3,3]$, where $E_+$ and $E_-$ are applied to the restrictions of $g$. This function vanishes on $[1,3]$ and on $[-3,-1]$. If we extend it by $0$, then we get a function in $C_c^\infty([-1,1])$. So $P$ is a continuous linear map from $C^\infty([-3,3])$ to $C_c^\infty([-1,1])$, and $Pg=g$ for $g\in C_c^\infty([-1,1])$. For $n\ge2$ we expand $g\in C^\infty(3Q)$ in the products of the functions $t_j(x)=T_j(x/3)$, that is, $g(x)=\sum_\nu c_\nu\,t_{\nu_1}(x_1)\cdots t_{\nu_n}(x_n)$, and we set
\[
P_ng(x)=\sum_\nu c_\nu\,(Pt_{\nu_1})(x_1)\cdots(Pt_{\nu_n})(x_n) .
\]
Since $P$ is continuous, the norms $\|Pt_j\|_k$ are bounded by a power of $1+j$. So $P_n$ is a continuous linear map from $C^\infty(3Q)$ to $C_c^\infty(Q)$. If $g\in C_c^\infty(Q)$, then $g$ does not change if we apply $P$ to it as a function of one of the variables. So we can replace the factors $t_{\nu_i}$ by $Pt_{\nu_i}$ in one variable after the other, and $P_ng=g$. Therefore $C_c^\infty(Q)$ is a complemented part of $C^\infty(3Q)\cong s$. Conversely let $Q_0=[-\frac12,\frac12]^n$. The extension of functions from $Q_0$ to $Q$ by Theorem~\ref{t:chebyshev}(b) and the restriction to $Q_0$ show that $s\cong C^\infty(Q_0)$ is a complemented part of $C_c^\infty(Q)$. Now we use Lemma~\ref{l:decomposition}.

\emph{The spaces $C^\infty(X)$ and $C_c^\infty(X)$.} There are closed cubes $Q_1,Q_2,\dots$ in $X$ such that every compact subset of $X$ meets only finitely many of them, and functions $\psi_j\in C_c^\infty(X)$ with $\operatorname{supp}\psi_j\subset Q_j$ and $\sum\psi_j^2=1$. For if $\chi_j\ge0$ are test functions with $\operatorname{supp}\chi_j\subset Q_j$ and $\sum\chi_j>0$, then we can take $\psi_j=\chi_j(\sum\chi_i^2)^{-1/2}$. We set $Af=(\psi_jf|_{Q_j})_j$ and $R(g_j)=\sum\psi_jg_j$. Then $RA=1$. So $C^\infty(X)$ is a complemented part of the product of the spaces $C^\infty(Q_j)$, that is, of $s^{\mathbb N}$, and $C_c^\infty(X)$ is a complemented part of their direct sum, that is, of $s^{(\mathbb N)}$. On the other hand, there are infinitely many closed cubes $Q_j'\subset X$ with disjoint neighbourhoods $V_j$ such that every compact subset of $X$ meets only finitely many $V_j$. Let $E_j:C^\infty(Q_j')\to C_c^\infty(V_j)$ be the map in Theorem~\ref{t:chebyshev}(b). The map $(g_j)\mapsto\sum E_jg_j$ from the product of the spaces $C^\infty(Q_j')$ to $C^\infty(X)$, or from their direct sum to $C_c^\infty(X)$, is continuous, and the restriction to the cubes is a left inverse. So $s^{\mathbb N}$ is a complemented part of $C^\infty(X)$, and $s^{(\mathbb N)}$ is one of $C_c^\infty(X)$. We use Lemma~\ref{l:decomposition} again.
\end{proof}

So the linear structure and the topology of the space of test functions do not show how many variables the functions have. Of course the isomorphisms do not respect products or derivatives. If we pass to the strong duals, then we see that $\mathcal D'(X)$ is isomorphic to the product and $\mathcal E'(X)$ to the direct sum of countably many copies of the strong dual of $s$.

\subsection*{Notes}

Nuclear spaces are due to Grothendieck \cite{Gro55}; a summary with the main theorems is \cite[pp.~100--105]{Gro54}. The definition there is that two topologies on the tensor product agree, see Theorem~\ref{t:tensorcompletion}. Grothendieck proved that this is equivalent to (d) in Theorem~\ref{t:nuclear} and to a dual form of (c), and that the topology of a nuclear space can be defined by Hilbert seminorms. The permanence properties, the expansion of bilinear forms and the characterization by unconditionally convergent series are also in these works. Part (c) of Theorem~\ref{t:summable} is the theorem of Dvoretzky and Rogers \cite{DvRo50}, who constructed such series with a geometric argument. The condition \eqref{e:nuclear}, which we have taken as the definition, and its equivalence with (e) come from Pietsch's theory of absolutely summing maps \cite{Pie63,Pie67}. Every nuclear space is isomorphic to a subspace of a product of copies of $s$, by a theorem of T.~and Y.~K\=omura \cite{KoKo66}.

Mityagin \cite[\S7]{Mit61} proved that the Chebyshev polynomials form a basis of $C^\infty([-1,1])$ and that this space is isomorphic to $s$. The same paper has a continuous linear extension of smooth functions from an interval, before Seeley's paper \cite{See64} on the half-space. For this the polynomials $T_j$ are continued with a solution of Borel's problem that is due to B.~Paneyakh and whose derivatives are bounded by powers of the data; the cutoffs $\chi(j^2(|t|-1))$ do the same. It follows, as Mityagin shows, that $C^\infty(\mathbb R)$ is isomorphic to $s^{\mathbb N}$. For $C_c^\infty([-1,1])$ Mityagin uses the map $\varphi\mapsto\varphi(\frac2\pi\arctan t)$, which leads to the rapidly decreasing functions on $\mathbb R$ and their Hermite expansions. Theorem~\ref{t:sequencespaces} for arbitrary open sets is due to Valdivia \cite{Val78} and Vogt \cite{Vog83}. Their proofs use Pe\l czy\'nski's method \cite{Pel60} too. Explicit isomorphisms, which are at the same time isomorphisms for many other spaces of functions and distributions, were found by Bargetz, Debrouwere and Nigsch \cite{BDN22}.

\section{Distributions with values in a space}\label{s:vectorvalued}

By the kernel theorem the continuous linear maps from $C_c^\infty(X)$ to $\mathcal D'(Y)$ are the distributions on $X\times Y$. We can also regard such a map as a distribution on $X$ whose values are distributions on $Y$. In this section we replace $\mathcal D'(Y)$ by an arbitrary locally convex space $F$. First we ask when a continuous linear map from $C_c^\infty(X)$ to $F$ is given by a smooth function on $X$ with values in $F$. It is enough to know this after the composition with every continuous linear form on $F$. Then we use that the spaces of test functions and of distributions are nuclear. This has two consequences. The space of all distributions with values in $F$ is the completion of the tensor product of $\mathcal D'(X)$ and $F$. And if $F$ is a space $L^p(M,\mu)$, then every distribution with values in $F$ is a family of distributions $u_m$ that depend on $m\in M$ in a measurable way. For example, there are such families of random distributions, and for every self-adjoint differential operator there is a family of generalized eigenfunctions in which we can expand all test functions.

In this section $X\subseteq\mathbb R^n$ is open and $F$ is a locally convex space, that is, a complex locally convex Hausdorff space. The space $E'$ of continuous linear forms and the notation $|a|\le p$ are as in the last section. A \emph{distribution on $X$ with values in $F$}\index{distribution!with values in a space} is a continuous linear map $U:C_c^\infty(X)\to F$. Let $\mathcal D'(X;F)$ be the space of these maps with the topology of uniform convergence on the bounded subsets of $C_c^\infty(X)$. For $b\in F'$ the composition $b\circ U$ is a distribution on $X$.

\subsection*{Smooth functions}

For $0\le k\le\infty$ let $C^k(X;F)$ be the space of all functions $f:X\to F$ that have continuous partial derivatives of all orders up to $k$. Here the partial derivatives are limits of difference quotients in the topology of $F$. The topology of $C^\infty(X;F)$ is defined by the seminorms $\max_{|\alpha|\le k}\sup_{x\in K}r(\partial^\alpha f(x))$ with $k\ge0$, compact sets $K\subset X$ and continuous seminorms $r$ on $F$. Let $F$ be sequentially complete. For $f\in C(X;F)$ and $\varphi\in C_c^\infty(X)$ the integral $\int\varphi f\,dx$ exists as a limit of Riemann sums in $F$, and $b(\int\varphi f\,dx)=\int\varphi\,(b\circ f)\,dx$ for $b\in F'$. So $f$ defines a distribution on $X$ with values in $F$, and it is determined by this distribution.

\begin{theorem}\label{t:weaklysmooth}\tagat{0K1W}\nobreak 
Let $F$ be sequentially complete and $0\le k\le\infty$.
\begin{enumerate}
\item[(a)] Let $f:X\to F$ be a function such that $b\circ f\in C^{k+1}(X)$ for all $b\in F'$. Then $f\in C^k(X;F)$.
\item[(b)] Suppose that every bounded subset of $F$ is relatively compact. Let $f:X\to F$ be a function such that $b\circ f\in C^k(X)$ for all $b\in F'$. Then $f\in C^k(X;F)$.
\item[(c)] Let $U$ be a distribution on $X$ with values in $F$ such that $b\circ U\in C^\infty(X)$ for all $b\in F'$. There is a function $f\in C^\infty(X;F)$ with $U(\varphi)=\int\varphi f\,dx$ for all $\varphi\in C_c^\infty(X)$.
\end{enumerate}
\end{theorem}

\begin{proof}
A subset of $F$ is bounded if every $b\in F'$ is bounded on it. For let $r$ be a continuous seminorm on $F$. The linear forms $b$ on $F$ with $|b|\le Cr$ for some $C$ form a Banach space $F'_r$, where $\|b\|$ is the smallest such number $C$. The elements of the set are linear forms on $F'_r$ that are bounded at every point. By the theorem of Banach and Steinhaus their norms are bounded, and these are the numbers $r(y)$.

For $x\in X$ and small $t\ne0$ let $d_t(x)=(f(x+te_i)-f(x))/t$, where $e_i$ is a unit vector.

(a) Let $Q\subset X$ be a closed ball. The functions $b\circ f$ are continuously differentiable. So all $b\in F'$ are bounded on the set of the elements $(f(x)-f(y))/|x-y|$ with $x,y\in Q$ and $x\ne y$. Hence this set is bounded, and $f$ is continuous. Let $k\ge1$. By Taylor's formula
\[
|b(d_t(x)-d_s(x))|\le(|s|+|t|)\,\sup|\partial_i^2(b\circ f)|
\]
for small $s,t\ne0$, where the supremum is taken over a neighbourhood of $x$. So the elements $(d_t(x)-d_s(x))/(|s|+|t|)$ form a bounded set. Since $F$ is sequentially complete, $d_t(x)$ converges to an element $\partial_if(x)$ for $t\to0$. We have $b\circ\partial_if=\partial_i(b\circ f)\in C^k(X)$ for all $b\in F'$. By induction on $k$ we get $\partial_if\in C^{k-1}(X;F)$.

(b) Let again $Q\subset X$ be a closed ball. The set $f(Q)$ is bounded, so it is contained in a compact set $S$. The weak topology of $F$ is a coarser Hausdorff topology, and so it agrees with the topology of $F$ on $S$. Hence $f$ is continuous on $Q$. Let $k\ge1$. The elements $d_t(x)$ with $x\in Q$ and small $t\ne0$ form a bounded set, because $b\circ f\in C^1(X)$. So they are contained in a compact set. Since $b(d_t(x))$ converges for $t\to0$ for every $b\in F'$, it follows in the same way that $d_t(x)$ converges to an element $\partial_if(x)$. We have $b\circ\partial_if=\partial_i(b\circ f)\in C^{k-1}(X)$, and we can use induction.

(c) Let $r$ be a continuous seminorm on $F$. The linear map $b\mapsto b\circ U$ from the Banach space $F'_r$ to $C^\infty(X)$ has a closed graph. For if $b_j\to b$ in $F'_r$ and $b_j\circ U\to g$ in $C^\infty(X)$, then for every test function $\varphi$ the numbers $b_j(U(\varphi))$ converge to $b(U(\varphi))$ and to $\int g\varphi\,dx$. By the closed graph theorem the map is continuous. So for every compact set $K\subset X$ there is a number $C$ such that the first derivatives of $b\circ U$ are bounded by $C$ on $K$ for all $b$ with $|b|\le r$. Let $\rho\in C_c^\infty(\mathbb R^n)$ with $\int\rho\,dx=1$ and $\rho_\eps(x)=\eps^{-n}\rho(x/\eps)$. For $x\in X$ and small $\eps$ we consider the elements $f_\eps(x)=U(\rho_\eps(x-\,\cdot\,))$ of $F$. The number $b(f_\eps(x))$ is the value of $(b\circ U)*\rho_\eps$ at $x$. So for all $b$ with $|b|\le r$ its distance from $(b\circ U)(x)$ is at most $C'\eps$. Hence $r(f_\eps(x)-f_\delta(x))\le C'(\eps+\delta)$. Since $F$ is sequentially complete, $f_\eps(x)$ converges to an element $f(x)$ for $\eps\to0$, and $b\circ f=b\circ U$ for all $b\in F'$. By (a) we have $f\in C^\infty(X;F)$, and $b(U(\varphi))=\int\varphi\,(b\circ f)\,dx=b(\int\varphi f\,dx)$ for all $b\in F'$.
\end{proof}

If $X\subseteq\mathbb C^n$ and all functions $b\circ f$ are holomorphic, then we see that $f$ is smooth and satisfies the Cauchy-Riemann equations, because $b(\partial f/\partial\bar z_i)=0$ for all $b$. The bounded subsets of $\mathcal D'(X)$, $C^\infty(X)$ and $C_c^\infty(X)$ are relatively compact, so for these spaces we can use (b). In general we cannot replace $C^{k+1}$ in (a) by $C^k$. For let $\rho\in C_c^\infty((1,2))$ be different from $0$, and let $\delta_1,\delta_2,\dots$ be the unit vectors in $\ell^2$. The function
\[
f(t)=\sum_{j=1}^\infty2^{-jk}\rho(2^jt)\,\delta_j\qquad(t\in\mathbb R)
\]
with values in $\ell^2$ satisfies $b\circ f\in C^k(\mathbb R)$ for all $b$, but the norm of $f^{(k)}(t)$ is $|\rho^{(k)}(2^jt)|$ for $1<2^jt<2$, and it does not converge for $t\to0$.

\begin{proposition}\label{p:vectorstructure}\tagat{0K1X}\nobreak 
Let $F$ be a Banach space, let $U$ be a distribution on $X$ with values in $F$, and let $K\subset X$ be compact. There are a continuous function $g:\mathbb R^n\to F$ and a multi-index $\beta$ with
\[
U(\varphi)=\int g\,\partial^\beta\varphi\,dx\qquad(\varphi\in C_c^\infty(K)) .
\]
\end{proposition}

\begin{proof}
Let $K'\subset X$ be a compact neighbourhood of $K$. There are $C$ and $k$ with $\|U(\varphi)\|\le C\|\varphi\|_k$ for $\varphi\in C_c^\infty(K')$. Let $E_n$ and $\beta$ be as in the second proof of Theorem~\ref{t:kernel}, let $\chi$ be a test function that is $1$ on $K$ and has its support in the interior of $K'$, and let $f_s(x)=\chi(x)E_n(x-s)$ for $s\in\mathbb R^n$. As in that proof we can extend $U$ by continuity to these functions, $g(s)=U(f_s)$ depends continuously on $s$, and $\varphi=\int\partial^\beta\varphi(s)f_s\,ds$ gives the formula.
\end{proof}

For other spaces $F$ this is false. The map $U(\varphi)=(\varphi^{(j)}(0))_{j\ge0}$ is a distribution on $\mathbb R$ with values in the Fr\'echet space $\mathbb C^{\mathbb N}$ of all sequences. If it had such a representation near $0$, then the orders of all distributions $\varphi\mapsto\varphi^{(j)}(0)$ would be at most $|\beta|$.

\subsection*{Tensor products}

Let $E$ be a locally convex space. For continuous seminorms $p$ on $E$ and $r$ on $F$ we define two seminorms on the tensor product $E\otimes F$. For $z\in E\otimes F$ let
\[
(p\otimes_\pi r)(z)=\inf\sum_ip(x_i)\,r(y_i),\qquad
(p\otimes_\eps r)(z)=\sup_{|a|\le p,\ |b|\le r}|(a\otimes b)(z)| .
\]
The infimum is taken over all representations of $z$ as a finite sum $\sum x_i\otimes y_i$, and $a$ and $b$ are linear forms on $E$ and $F$. We have $p\otimes_\eps r\le p\otimes_\pi r$. The seminorms $p\otimes_\pi r$ define the \emph{projective}\index{tensor product!projective topology} topology and the seminorms $p\otimes_\eps r$ the \emph{injective}\index{tensor product!injective topology} topology on $E\otimes F$. A linear form $B$ on $E\otimes F$ satisfies $|B|\le p\otimes_\pi r$ if and only if $|B(x\otimes y)|\le p(x)r(y)$ for all $x$ and $y$. So the projective topology belongs to the continuous bilinear forms. The injective topology is the one that we find in spaces of functions. If the two topologies are the same, then we write $E\hat\otimes F$ for the completion of $E\otimes F$.

\begin{theorem}[Grothendieck]\label{t:tensorcompletion}\tagat{0K1Y}\index{Grothendieck's theorem on tensor products}\nobreak 
\begin{enumerate}
\item[(a)] A locally convex space $E$ is nuclear if and only if the projective and the injective topology on $E\otimes F$ are the same for every locally convex space $F$. It is enough that this is true for $F=\ell^1$.
\item[(b)] Let $F$ be complete. The maps that take $h\otimes y$ to the function $x\mapsto h(x)y$ and $u\otimes y$ to the distribution $\varphi\mapsto u(\varphi)y$ extend to isomorphisms
\[
C^\infty(X)\hat\otimes F\cong C^\infty(X;F),\qquad\mathcal D'(X)\hat\otimes F\cong\mathcal D'(X;F) ,
\]
where $\mathcal D'(X)$ has the strong topology.
\item[(c)] Let $Y\subseteq\mathbb R^m$ be open. Then
\[
C^\infty(X)\hat\otimes C^\infty(Y)\cong C^\infty(X\times Y),\qquad\mathcal D'(X)\hat\otimes\mathcal D'(Y)\cong\mathcal D'(X\times Y) .
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $E$ be nuclear, and let $p$ be a continuous seminorm on $E$. By Theorem~\ref{t:nuclear}(c) there are a continuous seminorm $q$, linear forms $a_j$ with $|a_j|\le q$, elements $e_j\in E_p$ with $\|e_j\|\le1$ and numbers $\lambda_j\ge0$ with $C=\sum\lambda_j<\infty$ such that $x=\sum\lambda_ja_j(x)e_j$ in $E_p$ for all $x\in E$. Let $r$ be a continuous seminorm on $F$ and $z\in E\otimes F$. By the theorem of Hahn and Banach there is a linear form $B$ on $E\otimes F$ with $|B|\le p\otimes_\pi r$ and $B(z)=(p\otimes_\pi r)(z)$. For fixed $y$ the linear form $x\mapsto B(x\otimes y)$ is bounded by $r(y)p(x)$, so it extends to $E_p$. Let $b_j(y)$ be its value at $e_j$. Then $|b_j|\le r$, and $B(x\otimes y)=\sum\lambda_ja_j(x)b_j(y)$. Hence
\[
(p\otimes_\pi r)(z)=\sum_j\lambda_j\,(a_j\otimes b_j)(z)\le C\,(q\otimes_\eps r)(z) .
\]
Conversely let the two topologies on $E\otimes\ell^1$ be the same. Let $r$ be the norm of $\ell^1$, let $\delta_1,\delta_2,\dots$ be the unit vectors and $z=\sum x_i\otimes\delta_i$ with a finite sequence $(x_i)$ in $E$. We have
\[
(p\otimes_\pi r)(z)=\sum_ip(x_i),\qquad(q\otimes_\eps r)(z)=\sup_{|a|\le q}\,\sum_i|a(x_i)| .
\]
The second formula is clear, because the forms $b$ with $|b|\le r$ are given by the sequences $(b_i)$ with $|b_i|\le1$. In the first one the left side is at most the right side by the definition. For the converse we choose linear forms $a_i$ on $E$ with $|a_i|\le p$ and $a_i(x_i)=p(x_i)$. The linear form $B$ with $B(x\otimes y)=\sum a_i(x)y_i$ satisfies $|B|\le p\otimes_\pi r$, and $B(z)=\sum p(x_i)$. So for every $p$ there are $q$ and $C$ as in Theorem~\ref{t:nuclear}(e), and $E$ is nuclear.

(b) The spaces $C^\infty(X)$ and $\mathcal D'(X)$ are nuclear by Theorem~\ref{t:nuclearspaces}. Let $z\in C^\infty(X)\otimes F$, let $f\in C^\infty(X;F)$ be the function that belongs to $z$, and let $p(h)=\|h\|_{k,K}$. For $b\in F'$ we have $(a\otimes b)(z)=a(b\circ f)$. The supremum over all $a$ with $|a|\le p$ is $\|b\circ f\|_{k,K}$, by the theorem of Hahn and Banach. Hence
\[
(p\otimes_\eps r)(z)=\sup_{|b|\le r}\|b\circ f\|_{k,K}=\max_{|\alpha|\le k}\,\sup_{x\in K}r(\partial^\alpha f(x)) .
\]
So $C^\infty(X)\otimes F$ is a subspace of $C^\infty(X;F)$ with the induced topology. Since $F$ is complete, $C^\infty(X;F)$ is complete too, and it remains to show that the subspace is dense. Let $f\in C^\infty(X;F)$ and let $K$, $k$ and $r$ be given. We choose $\chi\in C_c^\infty(X)$ with $\chi=1$ near $K$ and a cube $Q$ whose interior contains $\operatorname{supp}\chi$. On $Q$ we expand $\chi f$ in a Fourier series. The coefficients $c_\xi\in F$ are integrals of continuous functions with values in $F$. For $|b|\le r$ the numbers $b(c_\xi)$ are the Fourier coefficients of $b\circ(\chi f)$. So integration by parts gives $r(c_\xi)\le C_N(1+|\xi|)^{-N}$ for every $N$, and the partial sums, which are elements of $C^\infty(X)\otimes F$, converge to $f$ in the given seminorm.

Now let $z\in\mathcal D'(X)\otimes F$, let $U\in\mathcal D'(X;F)$ belong to $z$, and let $p(u)=\sup_{\varphi\in\mathcal B}|u(\varphi)|$ with a bounded set $\mathcal B\subset C_c^\infty(X)$. In the same way we get
\[
(p\otimes_\eps r)(z)=\sup_{|b|\le r}p(b\circ U)=\sup_{\varphi\in\mathcal B}r(U(\varphi)) .
\]
The space $\mathcal D'(X;F)$ is complete. For if $(U_i)$ is a Cauchy net, then $U_i(\varphi)$ converges to an element $U(\varphi)$ of $F$, uniformly on every bounded set. So $U$ is linear and maps bounded sets to bounded sets. Hence it is continuous on the metrizable spaces $C_c^\infty(K)$, and by Theorem~\ref{t:testtopology}(a) on $C_c^\infty(X)$. To show that $\mathcal D'(X)\otimes F$ is dense, let $U\in\mathcal D'(X;F)$, let $\mathcal B$ be a bounded subset of $C_c^\infty(K)$, and let $\varphi=\sum a_j(\varphi)\varphi_j$ be the expansion of $\varphi\in C_c^\infty(K)$ in Theorem~\ref{t:productexpansion}(a). It converges uniformly on $\mathcal B$ in $C_c^\infty(K')$, where $K'\subset X$ is a compact neighbourhood of $K$. So $U(\varphi)=\sum a_j(\varphi)U(\varphi_j)$ uniformly on $\mathcal B$. By the theorem of Hahn and Banach we can extend the linear forms $a_j$ to distributions on $X$. Then the partial sums belong to $\mathcal D'(X)\otimes F$.

(c) A function $G\in C^\infty(X\times Y)$ defines the function $x\mapsto G(x,\,\cdot\,)$ in $C^\infty(X;C^\infty(Y))$. This is an isomorphism, because the seminorms are the same. The space $\mathcal D'(Y)$ is complete for the strong topology by Theorem~\ref{t:strongtopology}, and $\mathcal D'(X;\mathcal D'(Y))$ is isomorphic to $\mathcal D'(X\times Y)$ by Theorems~\ref{t:kernel} and~\ref{t:kerneltopology}. So (c) follows from (b).
\end{proof}

The second formula in (c) is the kernel theorem in the language of tensor products. For test functions with compact support there is no such formula. The distribution on $\mathbb R^2$ in Example~\ref{x:kernels}(4) is not continuous on $C_c^\infty(\mathbb R)\otimes C_c^\infty(\mathbb R)$ with the projective topology.

\subsection*{Measurable families of distributions}

Let $(M,\mu)$ be a measure space and $1\le p\le\infty$. A continuous linear map $U$ from $C_c^\infty(X)$ to $L^p(M,\mu)$ associates with a test function $\varphi$ a function $U\varphi$ that is defined only almost everywhere. The exceptional set may depend on $\varphi$, and there are uncountably many test functions. So it is not clear that for a fixed point $m$ the numbers $(U\varphi)(m)$ define a distribution. Nevertheless we can choose the functions $U\varphi$ in such a way that this is true.

\begin{theorem}\label{t:measurablefamily}\tagat{0K1Z}\nobreak 
Let $U:C_c^\infty(X)\to L^p(M,\mu)$ be a continuous linear map. There are distributions $u_m$ on $X$ for $m\in M$ such that for every $\varphi\in C_c^\infty(X)$ the function $m\mapsto u_m(\varphi)$ is measurable and equal to $U\varphi$ almost everywhere. For almost every $m$ the distribution $u_m$ is determined by $U$. For every compact set $K\subset X$ there are a number $k$ and a function $g\in L^p(M,\mu)$ with
\[
|u_m(\varphi)|\le g(m)\,\|\varphi\|_k\qquad(\varphi\in C_c^\infty(K))
\]
for almost every $m$.
\end{theorem}

\begin{proof}
Let $K\subset X$ be compact, let $K'\subset X$ be a compact neighbourhood of $K$, and let $\varphi=\sum a_j(\varphi)\varphi_j$ be the expansion of $\varphi\in C_c^\infty(K)$ in Theorem~\ref{t:productexpansion}(a), with $\varphi_j\in C_c^\infty(K')$. There are $C$ and $N$ with $\|U\varphi_j\|_{L^p}\le C\|\varphi_j\|_N\le C'j^N$, and there are $C''$ and $k$ with $|a_j(\varphi)|\le C''j^{-N-2}\|\varphi\|_k$. We choose functions $U_j$ on $M$ that represent $U\varphi_j$. The function $g=C''\sum j^{-N-2}|U_j|$ belongs to $L^p(M,\mu)$. If $g(m)$ is finite, then
\[
u_m^K(\varphi)=\sum_ja_j(\varphi)\,U_j(m)\qquad(\varphi\in C_c^\infty(K))
\]
is a linear form with $|u_m^K(\varphi)|\le g(m)\|\varphi\|_k$. For fixed $\varphi$ the series $\sum a_j(\varphi)U\varphi_j$ converges to $U\varphi$ in $L^p(M,\mu)$, because $U$ is continuous. So $u_m^K(\varphi)=(U\varphi)(m)$ for almost every $m$.

Let $K_1\subseteq K_2\subseteq\cdots$ be compact sets such that every compact subset of $X$ is contained in one of them. For $\varphi\in C_c^\infty(K_i)$ the numbers $u_m^{K_i}(\varphi)$ and $u_m^{K_{i+1}}(\varphi)$ are equal for almost every $m$. The spaces $C_c^\infty(K_i)$ are separable by Theorem~\ref{t:testspaces}. So for almost every $m$ these numbers are equal for all $i$ and for all $\varphi$ in a countable dense subset of $C_c^\infty(K_i)$, and then for all $\varphi\in C_c^\infty(K_i)$. For these $m$ the linear forms $u_m^{K_i}$ define a distribution $u_m$. For all other $m$ let $u_m=0$. If $(v_m)$ is another family that represents $U$, then the same argument with countable dense subsets shows that $u_m=v_m$ for almost every $m$.
\end{proof}

This is a property of the space $C_c^\infty(X)$. If we replace it by $L^2(X)$, then the theorem is false for the identity $U:L^2(X)\to L^2(X)$. For suppose that there are $k_x\in L^2(X)$ such that for every $f\in L^2(X)$ we have $f(x)=(f,k_x)$ for almost every $x$. There is a set $A$ of positive measure on which $\|k_x\|$ is bounded. Let $(e_j)$ be an orthonormal basis of $L^2(X)$. Then $\sum|e_j(x)|^2=\|k_x\|^2$ is bounded for almost every $x\in A$. If we integrate over a subset of $A$ of finite measure, then we see that the multiplication by the characteristic function of this set is a Hilbert-Schmidt operator on $L^2(X)$. This is false, because it is the identity on a space of infinite dimension.

\begin{corollary}[Gel'fand and Kostyuchenko]\label{c:eigendistributions}\tagat{0K20}\index{Gel'fand and Kostyuchenko, theorem of}\nobreak 
Let $A$ be a differential operator with coefficients in $C^\infty(X)$, and let $\tilde A$ be a self-adjoint operator in $L^2(X)$ with $\tilde A\varphi=A\varphi$ for all $\varphi\in C_c^\infty(X)$. There are a measure space $(M,\mu)$, a measurable function $\lambda:M\to\mathbb R$ and distributions $u_m$ on $X$ for $m\in M$ with the following properties.
\begin{enumerate}
\item[(a)] $u_m\ne0$ and $Au_m=\lambda(m)\,u_m$ for every $m\in M$.
\item[(b)] For $\varphi\in C_c^\infty(X)$ the function $\hat\varphi(m)=\overline{u_m(\bar\varphi)}$ belongs to $L^2(M,\mu)$, and $\int_M|\hat\varphi|^2\,d\mu=\int_X|\varphi|^2\,dx$.
\item[(c)] For all bounded Borel functions $f$ on $\mathbb R$ and all $\varphi,\psi\in C_c^\infty(X)$ we have
\[
\int_X\bigl(f(\tilde A)\varphi\bigr)\,\psi\,dx=\int_Mf(\lambda(m))\,\hat\varphi(m)\,u_m(\psi)\,d\mu(m) .
\]
\end{enumerate}
\end{corollary}

\begin{proof}
By the spectral theorem there are a measure space $(M,\mu)$, a measurable function $\lambda:M\to\mathbb R$ and a unitary map $V:L^2(X)\to L^2(M,\mu)$ with $V\tilde A\varphi=\lambda\,V\varphi$ for $\varphi\in C_c^\infty(X)$ and $Vf(\tilde A)=f(\lambda)V$ for all bounded Borel functions $f$. We apply Theorem~\ref{t:measurablefamily} to the restriction of $V$ to $C_c^\infty(X)$. So there are distributions $v_m$ such that $(V\varphi)(m)=v_m(\varphi)$ for almost every $m$. For every $\varphi$ we have $v_m(A\varphi)=\lambda(m)v_m(\varphi)$ for almost every $m$. Both sides are continuous functions of $\varphi$ on the spaces $C_c^\infty(K)$, which are separable. So for almost every $m$ this is true for all $\varphi$. Let $M_0$ be the set of all other $m$ and of all $m$ with $v_m=0$. This set is measurable, because it is enough to consider countably many $\varphi$, and for every $\varphi\in C_c^\infty(X)$ we have $V\varphi=0$ almost everywhere on $M_0$. So we can remove $M_0$ from $M$, and the integrals below do not change. Let $u_m(\psi)=\overline{v_m(\bar\psi)}$. Then $\hat\varphi(m)=v_m(\varphi)$, and (b) and (c) follow, because $V$ is unitary and
\[
\int_X\bigl(f(\tilde A)\varphi\bigr)\,\psi\,dx=\int_Mf(\lambda)\,V\varphi\;\overline{V\bar\psi}\,d\mu .
\]
Since $\tilde A$ is self-adjoint, we have $\int(A\varphi)\psi\,dx=\int\varphi\,\overline{A\bar\psi}\,dx$ for all test functions. So $\psi\mapsto\overline{A\bar\psi}$ is the transposed operator of $A$, and
\[
(Au_m)(\psi)=u_m\bigl(\overline{A\bar\psi}\bigr)=\overline{v_m(A\bar\psi)}=\lambda(m)\,\overline{v_m(\bar\psi)}=\lambda(m)\,u_m(\psi) .\qedhere
\]
\end{proof}

For $f=1$ the formula in (c) says that $\varphi=\int\hat\varphi(m)\,u_m\,d\mu(m)$, where the integral is understood after the application to a test function. So every test function is a superposition of the distributions $u_m$. They are called \emph{generalized eigenfunctions}\index{eigenfunction, generalized}, because in general they do not belong to $L^2(X)$. For $A=-\Delta$ on $\mathbb R^n$ we can take $M=\mathbb R^n$ with the Lebesgue measure, $\lambda(\xi)=|\xi|^2$ and $u_\xi(x)=(2\pi)^{-n/2}e^{i\langle x,\xi\rangle}$. Then $\hat\varphi$ is the Fourier transform of $\varphi$.

\begin{example}[White noise]\label{x:whitenoise}\tagat{0K21}\nobreak 
Let $(M,\mu)$ be a probability space with independent random variables $\xi_1,\xi_2,\dots$ that have the normal distribution with mean $0$ and variance $1$. Let $(e_j)$ be an orthonormal basis of $L^2(X)$ that consists of real functions. The map
\[
U\!f=\sum_{j=1}^\infty\Bigl(\int_Xfe_j\,dx\Bigr)\,\xi_j
\]
is an isometry of $L^2(X)$ into $L^2(M,\mu)$. By Theorem~\ref{t:measurablefamily} its restriction to $C_c^\infty(X)$ is given by distributions $u_m$ on $X$. This random distribution is called \emph{white noise}\index{white noise}. If $\varphi_1,\dots,\varphi_r$ are real test functions that are orthogonal in $L^2(X)$, then the numbers $u_m(\varphi_1),\dots,u_m(\varphi_r)$ are independent random variables that have normal distributions with mean $0$ and the variances $\int\varphi_i^2\,dx$.

For almost every $m$ the distribution $u_m$ is not a measure. For let $Q$ be an open cube whose closure is contained in $X$. We divide it into $N=2^{nl}$ cubes $Q_1,\dots,Q_N$ of the same size, and we choose $\varphi_i\in C_c^\infty(Q_i)$ with $0\le\varphi_i\le1$ and $\int\varphi_i^2\,dx=\sigma^2/N$, where $\sigma>0$ does not depend on $l$. Let $S_l(m)=\sum_i|u_m(\varphi_i)|$. If $u_m$ is a measure, then the numbers $S_l(m)$ are bounded by its total variation on $Q$. But $S_l$ is a sum of $N$ independent random variables. Its mean value is $\sigma(2N/\pi)^{1/2}$, and its variance is at most $\sigma^2$. By Chebyshev's inequality the measure of the set where $S_l\le\frac12\sigma(2N/\pi)^{1/2}$ is at most $2\pi/N$. The sum of these numbers over all $l$ is finite. So for almost every $m$ the numbers $S_l(m)$ are not bounded.
\end{example}

\subsection*{Notes}

The theory of distributions with values in a locally convex space is due to Schwartz \cite{Sch57,Sch58}. Theorem~\ref{t:weaklysmooth}(a) for $k=\infty$ is a lemma in \cite[p.~146]{Sch55}, and (c) is in \cite[p.~56]{Sch57}, for quasi-complete spaces $F$. Theorem~\ref{t:tensorcompletion}(a) is Grothendieck's definition of nuclear spaces, and the formulas in (b) and (c) are among the main examples \cite[pp.~100--105]{Gro54}. The projective topology exists for all pairs of spaces, but in general the completed tensor product is then difficult to describe. For $F=L^1(\mu)$ and a Banach space $E$ it is the space of Bochner integrable functions with values in $E$.

For ordinary differential operators of second order, expansions as in Corollary~\ref{c:eigendistributions} go back to Weyl. Mautner \cite{Mau53} proved them for self-adjoint operators whose resolvent is an integral operator of Carleman type, that is, with a kernel $k(x,y)$ that is square integrable in $y$ for almost every $x$. With the same method Browder \cite{Bro54} treated all self-adjoint realizations of elliptic systems, where the $u_m$ are functions; G\aa rding \cite{Gar54} had similar results. Gel'fand and Kostyuchenko \cite{GeKo55} used the nuclearity of a space of test functions instead, and then the operator need not be elliptic. For random distributions, Theorem~\ref{t:measurablefamily} is also true for linear maps that are only continuous for the convergence in measure \cite{ItNa83}. This is closely related to Minlos's theorem \cite[Theorem~1]{Min59}. Let $E$ be a nuclear Fr\'echet space, and let probability distributions of the values $u(x_1),\dots,u(x_r)$ be given for all finite sequences $(x_i)$ in $E$. If they are compatible and depend continuously on the $x_i$, then they define a probability measure on $E'$.

\section{Operators and their kernels}\label{s:kerneloperators}

By the kernel theorem every continuous linear map $T$ from $C_c^\infty(Y)$ to $\mathcal D'(X)$ has a kernel, a distribution on $X\times Y$. In this section we ask what the kernel says about $T$. Its support shows how $T$ moves the supports of functions. The operator can be applied to all distributions with compact support, and the results are smooth functions, if and only if the kernel is a smooth function. Such operators are called smoothing. An operator that respects smooth functions does not enlarge singular supports if and only if its kernel is smooth outside the diagonal. Such operators can be composed if the supports of their kernels allow it, and the kernel of the product is again smooth outside the diagonal. If $R$ is a smoothing operator whose kernel has compact support, then the equation $u-Ru=f$ behaves like a finite system of linear equations.

In this section $X\subseteq\mathbb R^m$ and $Y\subseteq\mathbb R^n$ are open and not empty, $K$ is a distribution on $X\times Y$, and $T:C_c^\infty(Y)\to\mathcal D'(X)$ is the continuous linear map with the kernel $K$, that is, $(T\psi)(\varphi)=K(\varphi\otimes\psi)$.

\subsection*{Supports}

For sets $R\subseteq X\times Y$ and $L\subseteq Y$ let $R\circ L$ be the set of all $x\in X$ for which there is a $y\in L$ with $(x,y)\in R$. If $R$ is closed in $X\times Y$ and $L$ is compact, then $R\circ L$ is closed in $X$.

\begin{proposition}\label{p:kernelsupport}\tagat{012Q}\nobreak 
\begin{enumerate}
\item[(a)] For $\psi\in C_c^\infty(Y)$ we have $\operatorname{supp}T\psi\subseteq\operatorname{supp}K\circ\operatorname{supp}\psi$.
\item[(b)] A point $(x,y)$ of $X\times Y$ does not belong to $\operatorname{supp}K$ if and only if there are open neighbourhoods $V$ of $x$ and $W$ of $y$ such that $T\psi=0$ on $V$ for all $\psi\in C_c^\infty(W)$.
\item[(c)] For $a\in C^\infty(X)$, $b\in C^\infty(Y)$ and all $\alpha$ and $\beta$ the map $\psi\mapsto a\,\partial^\alpha T(b\,\partial^\beta\psi)$ has the kernel $(-1)^{|\beta|}a(x)\,\partial_x^\alpha\partial_y^\beta(b(y)K)$. The \emph{transposed map}\index{transposed map} ${}^tT:C_c^\infty(X)\to\mathcal D'(Y)$ with $({}^tT\varphi)(\psi)=(T\psi)(\varphi)$ has the kernel that we get from $K$ if we exchange $x$ and $y$.
\item[(d)] $T$ has an extension to a continuous linear map from $C^\infty(Y)$ to $\mathcal D'(X)$ if and only if for every compact set $M\subset X$ the set of all $(x,y)\in\operatorname{supp}K$ with $x\in M$ is compact. There is only one such extension.
\end{enumerate}
\end{proposition}

\begin{proof}
(b) If $K=0$ on $V\times W$, then $K(\varphi\otimes\psi)=0$ for $\varphi\in C_c^\infty(V)$ and $\psi\in C_c^\infty(W)$, so $T\psi=0$ on $V$. Conversely, if this is true for all $\psi\in C_c^\infty(W)$, then $K$ vanishes on all products $\varphi\otimes\psi$ of this kind. By Theorem~\ref{t:productexpansion} their linear combinations are dense in $C_c^\infty(V\times W)$. So $K=0$ on $V\times W$.

(a) Let $x\notin\operatorname{supp}K\circ\operatorname{supp}\psi$. Every $y\in\operatorname{supp}\psi$ has an open neighbourhood $W_y$ such that $K=0$ on $V_y\times W_y$ for some neighbourhood $V_y$ of $x$. Finitely many of the sets $W_y$ cover $\operatorname{supp}\psi$. Let $V$ be the intersection of the corresponding sets $V_y$. For $\varphi\in C_c^\infty(V)$ the function $\varphi\otimes\psi$ has its support in an open set where $K=0$. So $T\psi=0$ on $V$. The same argument shows that $R\circ L$ is closed if $R$ is closed and $L$ is compact.

(c) This follows from the definitions.

(d) Let the condition be satisfied, and let $M\subset X$ be compact. There is a compact set $L\subset Y$ with $y\in L$ for all $(x,y)\in\operatorname{supp}K$ with $x\in M$. Let $\chi\in C_c^\infty(Y)$ be $1$ in a neighbourhood of $L$. For $f\in C^\infty(Y)$ and $\varphi\in C_c^\infty(M)$ we set $(Tf)(\varphi)=K(\varphi\otimes\chi f)$. This number does not depend on the choice of $\chi$, because the support of $\varphi\otimes(\chi-\chi')f$ does not meet $\operatorname{supp}K$. So we get a distribution $Tf$ that depends continuously on $f$. The extension is unique, since $C_c^\infty(Y)$ is dense in $C^\infty(Y)$.

Conversely let $T$ have such an extension, and let $M'\subset X$ be a compact neighbourhood of the compact set $M$. The bilinear form $(\varphi,f)\mapsto(Tf)(\varphi)$ on the Fr\'echet spaces $C_c^\infty(M')$ and $C^\infty(Y)$ is separately continuous. So it is continuous, as we have seen in the proof of Theorem~\ref{t:nuclearforms}. Hence there are numbers $C$ and $k$ and a compact set $L\subset Y$ with $|(Tf)(\varphi)|\le C\|\varphi\|_k\|f\|_{k,L}$. For $\psi\in C_c^\infty(Y\setminus L)$ it follows that $T\psi=0$ in the interior of $M'$. By (b) we have $y\in L$ for all $(x,y)\in\operatorname{supp}K$ with $x\in M$. So these points form a closed subset of the compact set $M\times L$.
\end{proof}

\subsection*{Smooth kernels}

In the following theorems $u_j\to u$ in $\mathcal E'(Y)$ means that $u_j(f)\to u(f)$ for all $f\in C^\infty(Y)$.

\begin{theorem}\label{t:smoothing}\tagat{019V}\nobreak 
The following conditions are equivalent.
\begin{enumerate}
\item[(a)] $K$ is a function in $C^\infty(X\times Y)$.
\item[(b)] $T$ has an extension to a continuous linear map from $\mathcal E'(Y)$ with the strong topology to $C^\infty(X)$.
\item[(c)] $T$ has an extension to a linear map $S$ from $\mathcal E'(Y)$ to $\mathcal D'(X)$ such that $Su\in C^\infty(X)$ for all $u\in\mathcal E'(Y)$, and such that $u_j\to u$ in $\mathcal E'(Y)$ implies $Su_j\to Su$ in $\mathcal D'(X)$.
\end{enumerate}
If they are satisfied, then the extension is $(Su)(x)=u(K(x,\,\cdot\,))$. The operator $T$ is then called \emph{smoothing}\index{smoothing operator}. Smooth kernels $K_j$ converge to $K$ in $C^\infty(X\times Y)$ if and only if the corresponding operators from $\mathcal E'(Y)$ to $C^\infty(X)$ converge uniformly on all bounded sets.
\end{theorem}

\begin{proof}
(a)$\Rightarrow$(b). Let $u\in\mathcal E'(Y)$, and let $\chi\in C_c^\infty(Y)$ be $1$ near $\operatorname{supp}u$. By Theorem~\ref{t:parameters} the function $(Su)(x)=u(\chi K(x,\,\cdot\,))$ is smooth, and $\partial^\alpha(Su)(x)=u(\partial_x^\alpha K(x,\,\cdot\,))$. For a compact set $M\subset X$ and $k\ge0$ the functions $\partial_x^\alpha K(x,\,\cdot\,)$ with $x\in M$ and $|\alpha|\le k$ form a bounded subset $\mathcal B$ of $C^\infty(Y)$, and $\|Su\|_{k,M}\le\sup_{f\in\mathcal B}|u(f)|$. So $S$ is continuous for the strong topology of $\mathcal E'(Y)$. It is clear that $Su=Tu$ for $u\in C_c^\infty(Y)$.

(b)$\Rightarrow$(c). Let $u_j\to u$ in $\mathcal E'(Y)$. By Theorem~\ref{t:compactsupport}(c) the linear forms $u_j$ are equicontinuous on $C^\infty(Y)$, and bounded subsets of $C^\infty(Y)$ are relatively compact. So the convergence is uniform on bounded sets.

(c)$\Rightarrow$(a). Let $L\subset Y$ be a closed ball and $N\ge2$. The linear forms $u$ on $C^\infty(Y)$ with $|u(f)|\le C\|f\|_{N,L}$ for some $C$ form a Banach space $G_N\subset\mathcal E'(Y)$, where the norm of $u$ is the smallest number $C$. The restriction of $S$ to $G_N$ is a linear map to $C^\infty(X)$ with a closed graph. For if $u_j\to u$ in $G_N$ and $Su_j\to g$ in $C^\infty(X)$, then $Su_j\to Su$ in $\mathcal D'(X)$, so $g=Su$. By the closed graph theorem $S:G_N\to C^\infty(X)$ is continuous.

Let $\delta_y$ be the point mass at $y$, and let $L^\circ$ be the interior of $L$. By Taylor's formula the map $y\mapsto\delta_y$ from $L^\circ$ to $G_N$ is $N-1$ times continuously differentiable; its derivatives are the linear forms $f\mapsto\partial^\beta f(y)$. So $y\mapsto S\delta_y$ is an $N-1$ times continuously differentiable function on $L^\circ$ with values in $C^\infty(X)$. Since $N$ is arbitrary, it follows that $k(x,y)=(S\delta_y)(x)$ is a smooth function on $X\times L^\circ$. For $\psi\in C_c^\infty(L^\circ)$ the Riemann sums of $\int\psi(y)\delta_y\,dy$ converge to $\psi$ in $G_N$. Hence $T\psi=S\psi=\int k(\,\cdot\,,y)\,\psi(y)\,dy$, and $K=k$ on $X\times L^\circ$.

The formula for the extension is true for $u=\delta_y$, and therefore for $u\in C_c^\infty(Y)$. These functions are dense in $\mathcal E'(Y)$ by regularization, so it is true for all $u$.

It remains to prove the last statement. A bounded set of linear forms $u\in\mathcal E'(Y)$ satisfies one estimate $|u(f)|\le C\|f\|_{k,L}$ by Theorem~\ref{t:compactsupport}(c). So $\|Su\|_{l,M}$ is bounded on this set by a constant times the supremum of the derivatives of $K$ of order at most $k+l$ on $M\times L$. Conversely, the linear forms $f\mapsto\partial^\beta f(y)$ with $y\in L$ and $|\beta|\le k$ form a bounded set, and their images are the functions $\partial_y^\beta K(\,\cdot\,,y)$.
\end{proof}

So the identity is not smoothing, because it maps the point masses to point masses. In (c) it is important that $Su$ is smooth for all $u$. If $a$ is a function in $C^r(X)$ and $g\in C^\infty(Y)$, then the operator with the kernel $a(x)g(y)$ maps $\mathcal E'(Y)$ to $C^r(X)$ for a fixed $r$ only.

\begin{theorem}\label{t:regularkernel}\tagat{0K22}\nobreak 
The following conditions are equivalent.
\begin{enumerate}
\item[(a)] $T\psi\in C^\infty(X)$ for all $\psi\in C_c^\infty(Y)$.
\item[(b)] There is a $C^\infty$ family $(k_x)_{x\in X}$ of distributions on $Y$ with $(T\psi)(x)=k_x(\psi)$ for all $x\in X$ and $\psi\in C_c^\infty(Y)$.
\item[(c)] The transposed map ${}^tT$ has an extension to a linear map $S$ from $\mathcal E'(X)$ to $\mathcal D'(Y)$ such that $u_j\to u$ in $\mathcal E'(X)$ implies $Su_j\to Su$ in $\mathcal D'(Y)$.
\end{enumerate}
If they are satisfied, then the extension is $(Su)(\psi)=u(T\psi)$.
\end{theorem}

\begin{proof}
The conditions (a) and (b) are equivalent by Theorem~\ref{t:families}(d), with the variables in the other order. Let them be satisfied. By Theorem~\ref{t:families}(a) the map $T$ from $C_c^\infty(L)$ to $C^\infty(X)$ is continuous for every compact set $L\subset Y$. So $(Su)(\psi)=u(T\psi)$ defines a distribution $Su$ on $Y$ for $u\in\mathcal E'(X)$. It is clear that $S$ has the property in (c). For $u=\varphi\in C_c^\infty(X)$ we have $u(T\psi)=\int\varphi\,T\psi\,dx=({}^tT\varphi)(\psi)$.

Now let $S$ be as in (c), and let $\psi\in C_c^\infty(Y)$. For $x\to x_0$ we have $\delta_x\to\delta_{x_0}$ in $\mathcal E'(X)$, and the difference quotients of $x\mapsto\delta_x$ converge in $\mathcal E'(X)$ to the linear forms $h\mapsto\partial_ih(x)$. The same is true for the derivatives of all orders. So $f(x)=(S\delta_x)(\psi)$ is a smooth function on $X$. For $\varphi\in C_c^\infty(X)$ the Riemann sums of $\int\varphi(x)\,\delta_x\,dx$ converge to $\varphi$ in $\mathcal E'(X)$. Hence
\[
(T\psi)(\varphi)=(S\varphi)(\psi)=\int\varphi f\,dx ,
\]
that is, $T\psi=f$. Since $C_c^\infty(X)$ is dense in $\mathcal E'(X)$ by regularization, there is only one such extension $S$.
\end{proof}

If we exchange the roles of $X$ and $Y$, then we see that $T$ itself can be extended to $\mathcal E'(Y)$ in this way if and only if ${}^tT\varphi\in C^\infty(Y)$ for all $\varphi\in C_c^\infty(X)$. We call $T$ \emph{regular}\index{regular operator} if both conditions are satisfied, that is, if $T$ maps $C_c^\infty(Y)$ to $C^\infty(X)$ and has such an extension from $\mathcal E'(Y)$ to $\mathcal D'(X)$, for which we also write $T$. Differential operators with smooth coefficients and convolutions with a distribution on $\mathbb R^n$ are regular. The kernel of a regular operator need not be smooth, as the identity shows. But we can find its singularities by looking at $T$.

\begin{theorem}\label{t:singularkernel}\tagat{0K23}\nobreak 
Let $T$ be regular.
\begin{enumerate}
\item[(a)] For $u\in\mathcal E'(Y)$ we have $\operatorname{sing\,supp}Tu\subseteq\operatorname{sing\,supp}K\circ\operatorname{sing\,supp}u$.
\item[(b)] Let $X=Y$. The inclusion $\operatorname{sing\,supp}Tu\subseteq\operatorname{sing\,supp}u$ is true for all $u\in\mathcal E'(X)$ if and only if $K$ is a smooth function outside the diagonal of $X\times X$. Then $T$ is called \emph{pseudolocal}\index{pseudolocal operator}.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $x_0$ be a point that does not belong to the right side. As in the proof of Proposition~\ref{p:kernelsupport} there are open sets $V\ni x_0$ and $W\supset\operatorname{sing\,supp}u$ such that $K$ is a smooth function on $V\times W$. Let $\chi\in C_c^\infty(W)$ be $1$ in a neighbourhood of $\operatorname{sing\,supp}u$. Then $(1-\chi)u\in C_c^\infty(Y)$, and $T((1-\chi)u)\in C^\infty(X)$. By regularization there are functions $u_j\in C_c^\infty(Y)$ with $u_j\to u$ in $\mathcal E'(Y)$. On $V$ we have $T(\chi u_j)(x)=u_j(\chi K(x,\,\cdot\,))$. For $j\to\infty$ the left side converges to $T(\chi u)$ in $\mathcal D'(V)$. The right side converges to $u(\chi K(x,\,\cdot\,))$, uniformly for $x$ in compact subsets of $V$, because the functions $\chi K(x,\,\cdot\,)$ form a relatively compact subset of $C^\infty(Y)$. So $T(\chi u)$ is a smooth function on $V$.

(b) If $K$ is smooth outside the diagonal, then the inclusion follows from (a). Conversely let the inclusion be true, and let $V$ and $W$ be disjoint open subsets of $X$. For $u\in\mathcal E'(W)$ the distribution $Tu$ is a smooth function on $V$. So the map $u\mapsto Tu|_V$ from $\mathcal E'(W)$ to $\mathcal D'(V)$ has the property (c) of Theorem~\ref{t:smoothing}. Hence $K$ is a smooth function on $V\times W$. The products of this kind cover the complement of the diagonal.
\end{proof}

For example, let $u$ be a distribution on $\mathbb R^n$ and $T\psi=u*\psi$. The kernel $u(x-y)$ is smooth outside the diagonal if and only if $u$ is a smooth function outside $0$. The translation $T\psi(x)=\psi(x-a)$ moves singularities, and its kernel is singular where $x-y=a$.

\subsection*{Composition}

We call $T$ \emph{properly supported}\index{properly supported operator} if for all compact sets $M\subset X$ and $L\subset Y$ the set of all $(x,y)\in\operatorname{supp}K$ with $x\in M$ and the set of all $(x,y)\in\operatorname{supp}K$ with $y\in L$ are compact. This is true for differential operators and for the convolution with a distribution with compact support. For sets $R\subseteq X\times Y$ and $Q\subseteq Y\times Z$ let $R\circ Q$ be the set of all $(x,z)$ for which there is a $y$ with $(x,y)\in R$ and $(y,z)\in Q$.

\begin{theorem}\label{t:composition}\tagat{0K24}\nobreak 
\begin{enumerate}
\item[(a)] Let $T$ be regular and properly supported. Then $T$ maps $C_c^\infty(Y)$ to $C_c^\infty(X)$ and $\mathcal E'(Y)$ to $\mathcal E'(X)$. The formula $(Tu)(\varphi)=u({}^tT\varphi)$ extends $T$ to a map from $\mathcal D'(Y)$ to $\mathcal D'(X)$, and this map sends $C^\infty(Y)$ to $C^\infty(X)$.
\item[(b)] Let $Z\subseteq\mathbb R^l$ be open, and let $S:C_c^\infty(Z)\to\mathcal D'(Y)$ also be regular and properly supported, with the kernel $J$. Then $TS$ is regular and properly supported. For its kernel $L$ we have
\[
\operatorname{supp}L\subseteq\operatorname{supp}K\circ\operatorname{supp}J,\qquad\operatorname{sing\,supp}L\subseteq\operatorname{sing\,supp}K\circ\operatorname{sing\,supp}J .
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(a) The set $\operatorname{supp}K\circ N$ is compact for every compact set $N\subset Y$. So Proposition~\ref{p:kernelsupport}(a) shows that $T\psi$ has compact support for $\psi\in C_c^\infty(Y)$, and by regularization the same is true for $Tu$ with $u\in\mathcal E'(Y)$. Also ${}^tT$ is regular and properly supported. For a compact set $M\subset X$ let $M'$ be the compact set of all $y$ with $(x,y)\in\operatorname{supp}K$ for some $x\in M$. Then ${}^tT$ is a continuous map from $C_c^\infty(M)$ to $C_c^\infty(M')$, and so $Tu$ is a distribution for every $u\in\mathcal D'(Y)$. Let $\chi\in C_c^\infty(Y)$ be $1$ near $M'$. For $\varphi\in C_c^\infty(M)$ we have $(Tu)(\varphi)=(\chi u)({}^tT\varphi)$, that is, $Tu=T(\chi u)$ in the interior of $M$. If $u$ is a smooth function, then $T(\chi u)$ is smooth.

(b) By (a) the operator $TS$ maps $C_c^\infty(Z)$ to $C_c^\infty(X)$, and the transposed operator ${}^tS\,{}^tT$ maps $C_c^\infty(X)$ to $C_c^\infty(Z)$. So $TS$ is regular by Theorem~\ref{t:regularkernel}. Let $(x_0,z_0)$ be a point that does not belong to $\operatorname{supp}K\circ\operatorname{supp}J$. Let $U_0$ be a compact neighbourhood of $z_0$, and let $N$ be the compact set of all $y$ with $(y,z)\in\operatorname{supp}J$ for some $z\in U_0$. For every $y\in N$ we have $K=0$ near $(x_0,y)$ or $J=0$ near $(y,z_0)$. So there are finitely many open sets $W_i$ that cover $N$, and neighbourhoods $V$ of $x_0$ and $U\subseteq U_0$ of $z_0$, such that for every $i$ we have $K=0$ on $V\times W_i$ or $J=0$ on $W_i\times U$. We choose $\chi_i\in C_c^\infty(W_i)$ with $\sum\chi_i=1$ near $N$. For $\psi\in C_c^\infty(U)$ the support of $S\psi$ is contained in $N$, so $TS\psi=\sum T(\chi_iS\psi)$. On $V$ every term of this sum is $0$. Hence $L=0$ on $V\times U$. This proves the first inclusion, and it follows that $TS$ is properly supported.

Now let $(x_0,z_0)\notin\operatorname{sing\,supp}K\circ\operatorname{sing\,supp}J$. In the same way we find $V$, $U$, $W_i$ and $\chi_i$ such that for every $i$ the kernel $K$ is smooth on $V\times W_i$ or $J$ is smooth on $W_i\times U$. On $V\times U$ the kernel $L$ is the sum of the kernels of the operators $T\chi_iS$. We show that these are smooth functions. Let $J$ be smooth on $W_i\times U$, and let $(k_x)$ be the family of distributions in Theorem~\ref{t:regularkernel}(b). For $\psi\in C_c^\infty(U)$ and $x\in V$ we have by Theorem~\ref{t:parameters}
\[
(T\chi_iS\psi)(x)=k_x\Bigl(\int\chi_iJ(\,\cdot\,,z)\,\psi(z)\,dz\Bigr)=\int k_x(\chi_iJ(\,\cdot\,,z))\,\psi(z)\,dz .
\]
By Theorem~\ref{t:families}(b) the function $k_x(\chi_iJ(\,\cdot\,,z))$ of $(x,z)$ is smooth. If $K$ is smooth on $V\times W_i$, then we apply this argument to the transposed operators.
\end{proof}

Let $X=Y=Z$. By this theorem the regular and properly supported operators form an algebra. The pseudolocal ones form a subalgebra. The smoothing operators form a two-sided ideal, since the singular support of a smooth kernel is empty.

\subsection*{Equations with smoothing operators}

Operators with kernels in $C_c^\infty(X\times X)$ appear in the theory of elliptic equations. One solves such an equation up to an error $Ru$ of this kind, and then the following theorem takes care of the error.

\begin{theorem}\label{t:smoothingfredholm}\tagat{0K25}\nobreak 
Let $K\in C_c^\infty(X\times X)$. For $u\in\mathcal D'(X)$ let $Ru(x)=u(K(x,\,\cdot\,))$ and ${}^tRu(y)=u(K(\,\cdot\,,y))$. These functions belong to $C_c^\infty(X)$.
\begin{enumerate}
\item[(a)] The space of all $u\in\mathcal D'(X)$ with $u=Ru$ and the space of all $v\in\mathcal D'(X)$ with $v={}^tRv$ are contained in $C_c^\infty(X)$. They have the same finite dimension.
\item[(b)] Let $f\in\mathcal D'(X)$. The equation $u-Ru=f$ has a solution $u\in\mathcal D'(X)$ if and only if $f(v)=0$ for all $v$ with $v={}^tRv$.
\item[(c)] If $u=0$ is the only solution of $u=Ru$, then for every $f\in\mathcal D'(X)$ the equation $u-Ru=f$ has exactly one solution. It is $u=f+Qf$, where $Q$ is an operator of the same kind, with a kernel in $C_c^\infty(X\times X)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $M\subset X$ be a compact set such that $\operatorname{supp}K$ is contained in the interior of $M\times M$. By Theorem~\ref{t:parameters} the functions $Ru$ and ${}^tRu$ are smooth, and they vanish outside $M$. Let $|M|$ be the measure of $M$. By Theorem~\ref{t:productexpansion}(a) there are functions $\varphi_i,\psi_i\in C_c^\infty(M)$ and $K_1\in C_c^\infty(M\times M)$ with
\[
K=K_1+\sum_{i=1}^r\varphi_i\otimes\psi_i,\qquad|M|\sup|K_1|\le\tfrac12 .
\]
Let $R_1$ be the operator with the kernel $K_1$. The power $R_1^j$ has the kernel $K_j$ with $K_{j+1}(x,y)=\int K_1(x,z)K_j(z,y)\,dz$. By induction $|M|\sup|K_j|\le2^{-j}$. For $j\ge3$ we have
\[
K_j(x,y)=\iint K_1(x,z)\,K_{j-2}(z,w)\,K_1(w,y)\,dz\,dw .
\]
So every derivative of $K_j$ is bounded by a constant times $2^{-j}$, and the series $\sum_{j\ge1}K_j$ converges in $C_c^\infty(M\times M)$. Let $Q_1$ be the operator whose kernel is the sum. Then $(1-R_1)(1+Q_1)=(1+Q_1)(1-R_1)=1$ on $\mathcal D'(X)$.

Let $f\in\mathcal D'(X)$, $f'=(1+Q_1)f$ and $\varphi_i'=(1+Q_1)\varphi_i\in C_c^\infty(X)$. We multiply the equation $u-Ru=f$ by $1+Q_1$. So it is equivalent to
\begin{equation}\label{e:finiteequation}
u-\sum_{i=1}^ru(\psi_i)\,\varphi_i'=f' .
\end{equation}
Let $a_{ji}=\int\varphi_i'\psi_j\,dx$ and $b_j=f'(\psi_j)$. If $u$ is a solution, then the numbers $c_i=u(\psi_i)$ satisfy
\begin{equation}\label{e:finitesystem}
c_j-\sum_{i=1}^ra_{ji}c_i=b_j\qquad(j=1,\dots,r) .
\end{equation}
Conversely, if $c$ is a solution of \eqref{e:finitesystem}, then $u=f'+\sum c_i\varphi_i'$ satisfies $u(\psi_j)=c_j$, and it is a solution of \eqref{e:finiteequation}. So the solutions of the two equations correspond to each other.

In particular, the space of the solutions of $u=Ru$ is isomorphic to the space of all $c$ with $c=Ac$, where $A=(a_{ji})$, and it consists of linear combinations of the functions $\varphi_i'$. In the same way $v={}^tRv$ is equivalent to $v=(1+{}^tQ_1)\sum_id_i\psi_i$ with $d_i=v(\varphi_i)$, and this gives the equations $d_i=\sum_jd_j\int\psi_j\varphi_i'\,dx=\sum_ja_{ji}d_j$, that is, $d={}^t\!Ad$. This space has the same dimension. So (a) is proved. The system \eqref{e:finitesystem} has a solution if and only if $\sum b_jd_j=0$ for all $d$ with $d={}^t\!Ad$. For such $d$ and the corresponding $v$ we have $\sum b_jd_j=f\bigl((1+{}^tQ_1)\sum d_j\psi_j\bigr)=f(v)$. This proves (b). In (c) the matrix $1-A$ is invertible. If $(g_{ij})$ is its inverse and $\psi_j'=(1+{}^tQ_1)\psi_j$, then $b_j=f(\psi_j')$ and
\[
u=f'+\sum_ic_i\varphi_i'=f+Q_1f+\sum_{i,j}g_{ij}\,f(\psi_j')\,\varphi_i' .
\]
So we get the kernel of $Q$ if we add the function $\sum g_{ij}\,\varphi_i'(x)\,\psi_j'(y)$ to the kernel of $Q_1$.
\end{proof}

\subsection*{Notes}

Proposition~\ref{p:kernelsupport}(a) and the equivalence of (a) and (b) in Theorem~\ref{t:smoothing} are in H\"ormander's book \cite[Theorems~5.2.4 and~5.2.6]{HorI}. The names for the kernels in Theorem~\ref{t:regularkernel} are Schwartz's: a kernel with the property (a) is semiregular, and a kernel that has this property in both variables is regular \cite[pp.~99, 100]{Sch57}. The condition on the support in Proposition~\ref{p:kernelsupport}(d) is \cite[Proposition~30]{Sch57}. A more precise form of Theorems~\ref{t:singularkernel} and~\ref{t:composition} uses wave front sets.

\section{Integral operators}\label{s:integraloperators}

In this section we study operators $Tf(x)=\int K(x,y)f(y)\,dy$ between spaces $L^p$. Schur's test bounds the norm with the help of weights, and for a nonnegative kernel we can always find weights that give almost the exact norm. For homogeneous kernels on the half-line we get the best constants in the inequalities of Hilbert and Hardy. The bounded operators from $L^1$ to $L^p$, and those from $L^p$ to $L^\infty$ with $p<\infty$, can be described completely by their kernels. Then we ask when an integral operator is compact. At the end we study Hilbert-Schmidt operators, and we compute traces as integrals over the diagonal.

Here $X\subseteq\mathbb R^m$ and $Y\subseteq\mathbb R^n$ are open and not empty. For $1\le p\le\infty$ the number $p'$ is defined by $1/p+1/p'=1$, and $|B|$ is the measure of a set $B$.

\subsection*{Schur's test}

In the following theorem $X$ and $Y$ can be any $\sigma$-finite measure spaces with the measures $dx$ and $dy$.

\begin{theorem}\label{t:schur}\tagat{0K26}\index{Schur's test}\nobreak 
Let $1<p<\infty$, and let $K$ be a measurable function on $X\times Y$.
\begin{enumerate}
\item[(a)] Suppose that there are positive measurable functions $g$ on $X$ and $h$ on $Y$ and numbers $A$ and $B$ such that
\begin{equation}\label{e:schur}
\int_Y|K(x,y)|\,h(y)^{p'}dy\le A\,g(x)^{p'},\qquad\int_X|K(x,y)|\,g(x)^p\,dx\le B\,h(y)^p
\end{equation}
for almost every $x\in X$ and almost every $y\in Y$. Then for $f\in L^p(Y)$ the integral $Tf(x)=\int_YK(x,y)f(y)\,dy$ converges absolutely for almost every $x$, and
\[
\|Tf\|_{L^p(X)}\le A^{1/p'}B^{1/p}\,\|f\|_{L^p(Y)} .
\]
\item[(b)] Let $K\ge0$, and suppose that $\|Tf\|_{L^p(X)}\le N\|f\|_{L^p(Y)}$ for all $f\ge0$ in $L^p(Y)$. For every $N'>N$ there are functions $g$ and $h$ that satisfy \eqref{e:schur} with $A=B=N'$.
\end{enumerate}
\end{theorem}

With $g=h=1$ we get the most common case. If $\int|K(x,y)|\,dy\le A$ for almost every $x$ and $\int|K(x,y)|\,dx\le B$ for almost every $y$, then the norm of $T$ is at most $A^{1/p'}B^{1/p}$. This is also true for $p=1$ with the bound $B$ and for $p=\infty$ with the bound $A$. By (b) the norm of an operator with a nonnegative kernel is the infimum of the numbers that we get from (a).

\begin{proof}
(a) By H\"older's inequality we have for almost every $x$
\begin{align*}
\int|K(x,y)f(y)|\,dy&\le\Bigl(\int|K(x,y)|\,h(y)^{p'}dy\Bigr)^{1/p'}\Bigl(\int|K(x,y)|\,\frac{|f(y)|^p}{h(y)^p}\,dy\Bigr)^{1/p}\\
&\le A^{1/p'}g(x)\,\Bigl(\int|K(x,y)|\,\frac{|f(y)|^p}{h(y)^p}\,dy\Bigr)^{1/p} .
\end{align*}
We take the $p$-th power and integrate over $x$. By the second inequality in \eqref{e:schur} the result is at most $A^{p/p'}B\int|f|^p\,dy$.

(b) If we exchange $X$ and $Y$, $p$ and $p'$, $g$ and $h$, then the two conditions in \eqref{e:schur} are exchanged, and $T$ is replaced by the transposed operator, which has the same norm. So we may assume that $p\ge2$. For a measurable function $F\ge0$ on $Y$ let
\[
\Phi(F)(y)=\Bigl(\int_XK(x,y)\,(TF)(x)^{p-1}\,dx\Bigr)^{1/(p-1)} .
\]
Since $p-1\ge1$, Minkowski's inequality shows that $\Phi(\sum F_j)\le\sum\Phi(F_j)$ for every sequence of nonnegative functions. Moreover, $\Phi(cF)=c\,\Phi(F)$ for $c\ge0$. The function $(TF)^{p-1}$ has the norm $\|TF\|_{L^p}^{p-1}$ in $L^{p'}(X)$, because $p'(p-1)=p$. So
\[
\|\Phi(F)\|_{L^p}^{p-1}=\|\Phi(F)^{p-1}\|_{L^{p'}}\le N\,\|TF\|_{L^p}^{p-1}\le N^p\,\|F\|_{L^p}^{p-1} ,
\]
that is, $\|\Phi(F)\|_{L^p}\le N^{p'}\|F\|_{L^p}$. Let $F_0\in L^p(Y)$ be positive everywhere, and let $\lambda=N'^{\,p'}$. The series $F=\sum_{j\ge0}\lambda^{-j}\Phi^j(F_0)$ converges in $L^p(Y)$. We have $F\ge F_0>0$ and $\Phi(F)\le\sum_{j\ge0}\lambda^{-j}\Phi^{j+1}(F_0)\le\lambda F$, hence
\[
\int_XK(x,y)\,(TF)(x)^{p-1}\,dx\le\lambda^{p-1}F(y)^{p-1}=N'^{\,p}\,F(y)^{p-1} .
\]
Now let $h=F^{1/p'}$ and $g=(TF/N')^{1/p'}$. The first condition in \eqref{e:schur} is satisfied with $A=N'$. Since $p/p'=p-1$, the integral in the second one is $N'^{\,1-p}\int K(x,y)(TF)(x)^{p-1}\,dx\le N'F(y)^{p-1}=N'h(y)^p$. If $TF(x)=0$ for some $x$, then $K(x,\,\cdot\,)=0$ almost everywhere, and we can change $g(x)$ to $1$. On sets of measure $0$ we can change the functions as we like.
\end{proof}

\subsection*{Homogeneous kernels}

\begin{proposition}\label{p:homogeneouskernel}\tagat{0K27}\nobreak 
Let $K\ge0$ be a measurable function on $(0,\infty)\times(0,\infty)$ with $K(tx,ty)=t^{-1}K(x,y)$ for all $t>0$. Let $1\le p\le\infty$ and
\[
\kappa=\int_0^\infty K(1,t)\,t^{-1/p}\,dt .
\]
The operator $Tf(x)=\int_0^\infty K(x,y)f(y)\,dy$ on $L^p((0,\infty))$ is bounded if and only if $\kappa<\infty$, and then its norm is $\kappa$.
\end{proposition}

\begin{proof}
We write $f(e^s)=e^{-s/p}\varphi(s)$. This defines an isometry of $L^p((0,\infty))$ onto $L^p(\mathbb R)$. We have
\[
(Tf)(e^s)=\int K(e^s,e^t)\,e^{-t/p}\varphi(t)\,e^t\,dt=e^{-s/p}\int k(t-s)\,\varphi(t)\,dt
\]
with $k(r)=K(1,e^r)\,e^{r(1-1/p)}$, because $K(e^s,e^t)=e^{-s}K(1,e^{t-s})$.
So $T$ corresponds to a convolution with a nonnegative function whose integral is $\kappa$. By Theorem~\ref{t:young}(b) its norm is at most $\kappa$. Let $\varphi$ be the characteristic function of $(-R,R)$. Then $\iint k(t-s)\varphi(t)\varphi(s)\,dt\,ds=\int k(r)\max(2R-|r|,0)\,dr$. If $T$ is bounded, then this is at most $\|T\|\,(2R)^{1/p}(2R)^{1-1/p}=2R\,\|T\|$. We divide by $2R$ and let $R\to\infty$, and we get $\kappa\le\|T\|$.
\end{proof}

For $K(x,y)=1/(x+y)$ and $1<p<\infty$ we have $\kappa=\pi/\sin(\pi/p)$. This is Hilbert's inequality. If $K(x,y)=1/x$ for $y<x$ and $K(x,y)=0$ for $y\ge x$, then $Tf(x)$ is the mean value of $f$ on $(0,x)$, and $\kappa=\int_0^1t^{-1/p}\,dt=p/(p-1)$. This is Hardy's inequality. For $K(x,y)=1/\max(x,y)$ we get $\kappa=p+p'$. In Theorem~\ref{t:schur}(a) the weights $g(x)=x^{-1/(pp')}$ and $h(y)=y^{-1/(pp')}$ give these constants.

\subsection*{Operators that start from $L^1$ or end in $L^\infty$}

About the kernel of a general bounded operator from $L^p$ to $L^q$ we cannot say much; see Theorem~\ref{t:kernelorder}. But in the extreme cases we can determine all of them.

\begin{theorem}\label{t:l1kernels}\tagat{0K28}\nobreak 
\begin{enumerate}
\item[(a)] Let $1\le p<\infty$, and let $T:L^p(Y)\to L^\infty(X)$ be a bounded operator. There is a measurable function $K$ on $X\times Y$ such that for all $f\in L^p(Y)$
\begin{equation}\label{e:l1kernels}
Tf(x)=\int_YK(x,y)f(y)\,dy\qquad\text{for almost every }x\in X .
\end{equation}
The norm $\|T\|$ is the essential supremum of $\|K(x,\,\cdot\,)\|_{L^{p'}(Y)}$ over $x\in X$.
\item[(b)] Let $1<p\le\infty$, and let $T:L^1(Y)\to L^p(X)$ be a bounded operator. There is a measurable function $K$ on $X\times Y$ such that \eqref{e:l1kernels} is true for all $f\in L^1(Y)$. The norm $\|T\|$ is the essential supremum of $\|K(\,\cdot\,,y)\|_{L^p(X)}$ over $y\in Y$. The operator $T$ is compact if and only if there is a set $N\subset Y$ of measure $0$ such that the functions $K(\,\cdot\,,y)$ with $y\in Y\setminus N$ form a relatively compact subset of $L^p(X)$.
\item[(c)] Let $T:L^1(Y)\to L^1(X)$ be a bounded operator. There are measures $\nu_x$ on $Y$ for $x\in X$ such that for all $f\in L^1(Y)$
\[
Tf(x)=\int_Yf\,d\nu_x\qquad\text{for almost every }x\in X .
\]
The norm $\|T\|$ is the smallest number $C$ such that $\int_X|\nu_x|(B)\,dx\le C\,|B|$ for all Borel sets $B\subseteq Y$.
\end{enumerate}
\end{theorem}

For example, the bounded operators from $L^1(Y)$ to $L^\infty(X)$ are the operators with a bounded kernel. For the identity on $L^1(X)$ the measures in (c) are the point masses $\nu_x=\delta_x$. So here the kernel need not be a function.

\begin{proof}
(a) The restriction of $T$ to $C_c^\infty(Y)$ is a continuous linear map to $L^\infty(X)$. By Theorem~\ref{t:measurablefamily} there are distributions $k_x$ on $Y$ such that for every $\psi\in C_c^\infty(Y)$ we have $(T\psi)(x)=k_x(\psi)$ for almost every $x$, and therefore $|k_x(\psi)|\le\|T\|\,\|\psi\|_{L^p}$ for almost every $x$. We use countable dense subsets of the spaces $C_c^\infty(L)$ for an increasing sequence of compact sets $L$. So for almost every $x$ the inequality is true for all $\psi\in C_c^\infty(Y)$ at the same time. Since $p<\infty$, for these $x$ the distribution $k_x$ is given by a function $K(x,\,\cdot\,)\in L^{p'}(Y)$ whose norm is at most $\|T\|$. For almost every $y$ the number $K(x,y)$ is the limit of $k_x(\rho_\eps(y-\,\cdot\,))$ for $\eps\to0$, where $\rho_\eps$ are the functions in Theorem~\ref{t:regularization}. These numbers are measurable in $x$ and continuous in $y$, so $K$ can be chosen as a measurable function on $X\times Y$. The formula for $Tf$ is true for test functions, and by continuity for all $f\in L^p(Y)$. H\"older's inequality shows that $\|T\|$ is at most the essential supremum.

(b) The transposed operator maps $L^{p'}(X)$ to $L^\infty(Y)$, where $1\le p'<\infty$, and it has the same norm. By (a), with the variables in the other order, there is a function $K$ with $({}^tT\varphi)(y)=\int K(x,y)\varphi(x)\,dx$. For $f\in L^1(Y)$ and $\varphi\in L^{p'}(X)$ we get $\int\varphi\,Tf\,dx=\int f\,{}^tT\varphi\,dy=\int\varphi(x)\int K(x,y)f(y)\,dy\,dx$ by Fubini's theorem.

If the functions $K(\,\cdot\,,y)$ with $y\notin N$ form a relatively compact set, then the closed convex hull of all functions $cK(\,\cdot\,,y)$ with $|c|\le1$ and $y\notin N$ is compact. So it is also closed for the weak topology that $L^{p'}(X)$ defines on $L^p(X)$. By the Hahn-Banach theorem it contains $Tf$ if $\|f\|_{L^1}\le1$, because $\int\varphi\,Tf\,dx=\int f(y)\int K(x,y)\varphi(x)\,dx\,dy$ for $\varphi\in L^{p'}(X)$. So $T$ is compact. Conversely, let $T$ be compact, and let $\rho\ge0$. Then the functions $G_\eps=T(\rho_\eps(y-\,\cdot\,))$ belong to a compact subset $\mathcal C$ of $L^p(X)$. Let $g_1,g_2,\dots$ be dense in $L^{p'}(X)$. For almost every $y$ we have
\[
\int g_iG_\eps\,dx=\int\rho_\eps(y-z)\,({}^tTg_i)(z)\,dz\to({}^tTg_i)(y)\qquad(\eps\to0)
\]
for all $i$, and the limit is $\int K(x,y)\,g_i(x)\,dx$. A sequence of the functions $G_\eps$ with $\eps\to0$ converges in $L^p(X)$ to an element of $\mathcal C$. This limit is $K(\,\cdot\,,y)$, because its integrals with all $g_i$ are the same. So $K(\,\cdot\,,y)\in\mathcal C$.

(c) By Theorem~\ref{t:measurablefamily} there are distributions $\nu_x$ on $Y$ such that for every $\psi\in C_c^\infty(Y)$ we have $(T\psi)(x)=\nu_x(\psi)$ for almost every $x$. Let $B\subseteq Y$ be open, and let $\psi_1,\psi_2,\dots\in C_c^\infty(B)$ be functions with $|\psi_i|\le1$. We show that
\begin{equation}\label{e:variation}
\int_X\sup_i|\nu_x(\psi_i)|\,dx\le\|T\|\,|B| .
\end{equation}
It is enough to do this for finitely many functions $\psi_1,\dots,\psi_r$. There are measurable functions $h_i$ on $X$ with $\sum|h_i|\le1$ and $\max|T\psi_i|=\sum h_i\,T\psi_i$. The transposed operator ${}^tT$ maps $L^\infty(X)$ to $L^\infty(Y)$, and
\[
\int_X\max|T\psi_i|\,dx=\sum_i\int_B\psi_i\,{}^tTh_i\,dy\le\int_B\sum_i|{}^tTh_i|\,dy .
\]
If $c_1,\dots,c_r$ are complex numbers with $|c_i|=1$, then $|\sum c_i\,{}^tTh_i|\le\|T\|$ almost everywhere, because $|\sum c_ih_i|\le1$. We let $(c_1,\dots,c_r)$ run through a countable dense set, and we see that $\sum|{}^tTh_i|\le\|T\|$ almost everywhere. This proves \eqref{e:variation}.

For a sequence of compact sets $L\subset B$ whose interiors cover $B$ we choose countable dense subsets of the sets of all $\psi\in C_c^\infty(L)$ with $|\psi|\le1$. Let $\psi_1,\psi_2,\dots$ be all these functions. Then the supremum in \eqref{e:variation} is the total variation of $\nu_x$ on $B$. If $B$ is relatively compact in $Y$, it is finite for almost every $x$. So for almost every $x$ the distribution $\nu_x$ is a measure, and $\int_X|\nu_x|(B)\,dx\le\|T\|\,|B|$ for all open sets $B$, and then for all Borel sets $B$. It follows that $\iint|f|\,d|\nu_x|\,dx\le\|T\|\,\|f\|_{L^1}$ for $f\in L^1(Y)$. Therefore both sides of the formula for $Tf$ depend continuously on $f\in L^1(Y)$, and they agree for test functions. Conversely, if $\int_X|\nu_x|(B)\,dx\le C\,|B|$ for all $B$, then $\|Tf\|_{L^1}\le\iint|f|\,d|\nu_x|\,dx\le C\,\|f\|_{L^1}$.
\end{proof}

\subsection*{Compactness}

\begin{proposition}\label{p:compactkernel}\tagat{0K29}\nobreak 
Let $1<p\le\infty$ and $1\le q<\infty$, and let $K$ be a measurable function on $X\times Y$ such that
\[
N=\Bigl(\int_X\Bigl(\int_Y|K(x,y)|^{p'}dy\Bigr)^{q/p'}dx\Bigr)^{1/q}
\]
is finite. Then $Tf(x)=\int_YK(x,y)f(y)\,dy$ defines a compact operator from $L^p(Y)$ to $L^q(X)$, and $\|T\|\le N$.
\end{proposition}

\begin{proof}
By H\"older's inequality $|Tf(x)|\le\|K(x,\,\cdot\,)\|_{L^{p'}}\|f\|_{L^p}$. This gives the bound for the norm. The number $N$ is a norm on the space of all these kernels. Since $p'$ and $q$ are finite, the bounded functions that vanish outside a set $A\times B$ with $|A|<\infty$ and $|B|<\infty$ are dense in this space, by dominated convergence. On $A\times B$ we can approximate them in $L^r$ with $r=\max(p',q)$, and then also in the norm $N$, by finite sums $\sum a_i(x)b_i(y)$. The operators with these kernels have finite rank. So $T$ is a limit of operators of finite rank in the norm.
\end{proof}

For $1<p<\infty$ we can characterize these operators. A bounded operator $T:L^p(Y)\to L^q(X)$ has a kernel with $N<\infty$ if and only if there is a function $G\in L^q(X)$ such that for every $f\in L^p(Y)$ we have $|Tf|\le\|f\|_{L^p}\,G$ almost everywhere. For if there is such a function, then the proof of Theorem~\ref{t:l1kernels}(a) gives a kernel with $\|K(x,\,\cdot\,)\|_{L^{p'}}\le G(x)$.

\begin{example}\label{x:weaklysingular}\tagat{0K2A}\nobreak 
Let $X\subset\mathbb R^n$ be bounded, and let $K$ be a measurable function on $X\times X$ with $|K(x,y)|\le C|x-y|^{-a}$ for a number $a<n$. For $1<p<\infty$ the operator $T$ with the kernel $K$ is compact on $L^p(X)$. Let $K_\eps(x,y)=K(x,y)$ for $|x-y|>\eps$, and $K_\eps(x,y)=0$ for all other $x,y$. This is a bounded function, and by Proposition~\ref{p:compactkernel} it defines a compact operator. By Schur's test with $g=h=1$ the norm of the difference is at most the integral of $C|z|^{-a}$ over the ball $|z|\le\eps$, which tends to $0$.

For $p=1$ this is not true, even if $K$ is bounded. On $X=(0,1)$ let $r_1,r_2,\dots$ be functions with the values $1$ and $-1$ such that $\int|r_i-r_j|\,dx=1$ for $i\ne j$, for example $r_j(x)=1$ if the integral part of $2^jx$ is even, and $r_j(x)=-1$ if it is odd. Let $K(x,y)=r_j(x)$ for $2^{-j}\le y<2^{1-j}$. The functions $f_j$ that are $2^j$ on this interval and $0$ elsewhere have the norm $1$ in $L^1$, and $Tf_j=r_j$. So $T$ is not compact on $L^1(X)$, and the operator with the kernel $K(y,x)$ is not compact on $L^\infty(X)$.
\end{example}

\subsection*{Hilbert-Schmidt operators and traces}

A bounded operator $T$ from $L^2(Y)$ to $L^2(X)$ is a Hilbert-Schmidt operator if $\sum\|Tf_j\|^2$ is finite for an orthonormal basis $(f_j)$ of $L^2(Y)$. The square root of the sum is the Hilbert-Schmidt norm $\|T\|_2$. A bounded operator on $L^2(X)$ is nuclear if it has the form $T=\sum(\,\cdot\,,g_i)\,f_i$ with $\sum\|f_i\|\|g_i\|<\infty$. Then for every orthonormal basis $(e_j)$ we have
\[
\sum_j(Te_j,e_j)=\sum_i\sum_j(e_j,g_i)(f_i,e_j)=\sum_i(f_i,g_i) .
\]
This number is the \emph{trace}\index{trace of an operator} of $T$.

\begin{theorem}\label{t:trace}\tagat{0K2B}\nobreak 
\begin{enumerate}
\item[(a)] Let $T:L^2(Y)\to L^2(X)$ be a bounded operator, and let $K\in\mathcal D'(X\times Y)$ be its kernel. Then $T$ is a Hilbert-Schmidt operator if and only if $K\in L^2(X\times Y)$, and then $\|T\|_2=\|K\|_{L^2}$. If $S:L^2(X)\to L^2(Y)$ is another Hilbert-Schmidt operator, with the kernel $J$, then $TS$ is nuclear, and its trace is $\iint K(x,y)\,J(y,x)\,dx\,dy$.
\item[(b)] Let $K\in C_c^k(X\times X)$ with $k=\lfloor m/2\rfloor+1$. The operator on $L^2(X)$ with the kernel $K$ is nuclear, and its trace is $\int K(x,x)\,dx$.
\item[(c)] \emph{(Mercer)} Let $K$ be continuous on $X\times X$ with $\int K(x,x)\,dx<\infty$ and
\[
\iint K(x,y)\,\overline{\varphi(x)}\,\varphi(y)\,dx\,dy\ge0\qquad(\varphi\in C_c^\infty(X)) .
\]
There are finitely or countably many numbers $\lambda_j>0$ and continuous functions $e_j$ that are orthonormal in $L^2(X)$ such that
\[
K(x,y)=\sum_j\lambda_j\,e_j(x)\,\overline{e_j(y)}\qquad(x,y\in X) ,
\]
where the series converges absolutely. The operator with the kernel $K$ is nuclear, and its trace is $\sum\lambda_j=\int K(x,x)\,dx$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $(e_i)$ and $(f_j)$ be orthonormal bases of $L^2(X)$ and $L^2(Y)$. The functions $e_i(x)\overline{f_j(y)}$ form an orthonormal basis of $L^2(X\times Y)$. If $K\in L^2(X\times Y)$, then $(Tf_j,e_i)$ is the coefficient of $K$ with respect to this basis. So $\sum_{i,j}|(Tf_j,e_i)|^2=\|K\|_{L^2}^2$. Conversely, if $T$ is a Hilbert-Schmidt operator, then the function $\sum(Tf_j,e_i)\,e_i\otimes\bar f_j$ in $L^2(X\times Y)$ is the kernel of $T$.

For the second operator we have $TS=\sum(\,\cdot\,,S^*f_j)\,Tf_j$. By the Cauchy-Schwarz inequality $\sum\|S^*f_j\|\|Tf_j\|\le\|S\|_2\|T\|_2$. So $TS$ is nuclear, and its trace is $\sum\int Tf_j\,\overline{S^*f_j}\,dx$. For almost every $x$ the numbers $(Tf_j)(x)=\int K(x,y)f_j(y)\,dy$ and $\overline{(S^*f_j)(x)}=\int J(y,x)\overline{f_j(y)}\,dy$ are the coefficients of two functions in $L^2(Y)$ with respect to orthonormal bases that are conjugate to each other. So the sum of their products is $\int K(x,y)J(y,x)\,dy$, and we can integrate it over $x$.

(b) By Corollary~\ref{c:nuclearkernel}(a) we have $K=\sum\varphi_i\otimes\psi_i$ with functions $\varphi_i,\psi_i\in C_c(X)$ such that $\sum\sup|\varphi_i|\sup|\psi_i|<\infty$. We can multiply them by a function $\chi\in C_c(X)$ with $0\le\chi\le1$ such that $K=(\chi\otimes\chi)K$, so we may assume that they vanish outside a fixed compact set. Hence $T=\sum(\,\cdot\,,\bar\psi_i)\,\varphi_i$ is nuclear, and its trace is $\sum\int\varphi_i\psi_i\,dx=\int K(x,x)\,dx$.

(c) We choose $\varphi$ as a linear combination of functions that approximate the point masses at $x$ and $y$. So the matrix of the numbers $K(x,x)$, $K(x,y)$, $K(y,x)$, $K(y,y)$ is Hermitian and nonnegative. Hence $K(x,x)\ge0$ and
\begin{equation}\label{e:mercer}
|K(x,y)|^2\le K(x,x)\,K(y,y) .
\end{equation}
So $K\in L^2(X\times X)$, and $K$ defines a nonnegative compact operator $T$ on $L^2(X)$. There are $\lambda_j>0$ and orthonormal functions $e_j$ with $T=\sum\lambda_j(\,\cdot\,,e_j)\,e_j$. The function $\lambda_je_j(x)=\int K(x,y)e_j(y)\,dy$ is continuous by \eqref{e:mercer} and dominated convergence. The operator $T-\sum_{j\le J}\lambda_j(\,\cdot\,,e_j)\,e_j$ is nonnegative and has a continuous kernel. The values of this kernel at the points $(x,x)$ are not negative, that is, $\sum_{j\le J}\lambda_j|e_j(x)|^2\le K(x,x)$. We integrate and get $\sum\lambda_j\le\int K(x,x)\,dx$. So $T$ is nuclear.

For fixed $x$ we have by the Cauchy-Schwarz inequality
\[
\sum_{j>J}\lambda_j|e_j(x)e_j(y)|\le\Bigl(\sum_{j>J}\lambda_j|e_j(x)|^2\Bigr)^{1/2}K(y,y)^{1/2} .
\]
So the series $K'(x,y)=\sum\lambda_je_j(x)\overline{e_j(y)}$ converges absolutely, and uniformly for $y$ in compact sets. Hence $K'$ is continuous in $y$ for fixed $x$, and in the same way continuous in $x$ for fixed $y$. In $L^2(X\times X)$ we have $K'=K$. So for almost every $x$ we have $K'(x,y)=K(x,y)$ for almost every $y$, and by continuity for all $y$. Now let $y$ be fixed. Then $K'(x,y)=K(x,y)$ for almost every $x$, and by continuity for all $x$. For $x=y$ we integrate the series and get $\int K(x,x)\,dx=\sum\lambda_j$.
\end{proof}

In (b) we cannot take $k=\lfloor m/2\rfloor$, by Corollary~\ref{c:nuclearkernel}(b). In particular, a continuous kernel with compact support need not define a nuclear operator, not even on $\mathbb R$.

\subsection*{Notes}

Schur \cite[Theorem~I]{Sch11} proved Theorem~\ref{t:schur}(a) for matrices with $p=2$ and $g=h=1$. The general form is in a paper of Aronszajn, Mulla and Szeptycki \cite[pp.~239--240]{AMS63}. They also state the converse (b), which is a result of Gagliardo \cite{Gag65}. In the last section of the paper Schur proved the bound $\kappa$ in Proposition~\ref{p:homogeneouskernel} for $p=2$ and showed that it is the exact norm of the matrix $(K(i,j))$ if $K$ is decreasing in both variables. The kernels $1/(x+y)$ and $1/\max(x,y)$ with the constants $\pi$ and $4$ are examples in this paper.

The bounded operators from $L^1$ to $L^p$ were determined for intervals by Dunford, Gelfand, Kantorovich and Vulikh \cite[Th\'eor\`eme~12]{KaVu38} and others, and for general measure spaces, with the condition for compactness, by Dunford and Pettis \cite{DuPe39,DuPe40}. Part (c) of Theorem~\ref{t:l1kernels} is Kalton's \cite[Theorem~3.1]{Kal78}, who has it for $L^p$ with $0<p\le1$. A bounded kernel whose operator on $L^1$ is not compact, as in Example~\ref{x:weaklysingular}, was found by von Neumann \cite[p.~547]{DuPe39}. The characterization of the operators in Proposition~\ref{p:compactkernel} is \cite[Th\'eor\`eme~15]{KaVu38}. Mercer \cite{Mer09} considered continuous kernels on a compact interval.

\section{Local operators}\label{s:peetre}

A differential operator does not enlarge the supports of functions. In this section we prove the converse: a linear map that does not enlarge supports is a differential operator. If the map is continuous, then this is a statement about its kernel, which is supported on the diagonal. But if the values of the map are functions, then we need not assume that it is continuous. This is Peetre's theorem. Maps with values in $\mathcal D'(X)$ can be discontinuous at isolated points, and we describe all of them. There are several consequences. For $p<\infty$ a linear map from $L^p(X)$ to $L^1_{\rm loc}(X)$ that does not enlarge supports is the multiplication by a function. A linear map that satisfies the maximum principle is a differential operator of order at most $2$. The same method shows that a linear map is continuous if it commutes with translations in time and if its values do not depend on the future.

In this section $X\subseteq\mathbb R^n$ is open and not empty. A linear map $T$ from $C_c^\infty(X)$ to $\mathcal D'(X)$ is called \emph{local}\index{local operator} if $\operatorname{supp}T\varphi\subseteq\operatorname{supp}\varphi$ for all $\varphi\in C_c^\infty(X)$.

\subsection*{The coefficients}

Let $T$ be local. If two functions in $C_c^\infty(X)$ agree on an open set, then their images under $T$ agree on this set. So we can apply $T$ to every function $f\in C^\infty(X)$: by Theorem~\ref{t:gluing} there is exactly one distribution $Tf$ on $X$ that agrees with $T\varphi$ on every open set on which $f$ agrees with a function $\varphi\in C_c^\infty(X)$. For all $\alpha$ let
\begin{equation}\label{e:localcoefficients}
a_\alpha=\sum_{\beta\le\alpha}\frac{(-x)^{\alpha-\beta}}{\beta!\,(\alpha-\beta)!}\,T(x^\beta) .
\end{equation}
By the binomial formula we have for every polynomial $P$ and every point $z\in\mathbb R^n$
\begin{equation}\label{e:localpolynomials}
TP=\sum_\alpha a_\alpha\,\partial^\alpha P,\qquad a_\alpha=\sum_{\beta\le\alpha}\frac{(z-x)^{\alpha-\beta}}{\beta!\,(\alpha-\beta)!}\,T((x-z)^\beta) .
\end{equation}

\begin{proposition}\label{p:localbound}\tagat{0K2C}\nobreak 
Let $T$ be local, and suppose that there are numbers $C$, $j$ and $k$ with
\[
|(T\varphi)(\psi)|\le C\,\|\varphi\|_j\|\psi\|_k\qquad(\varphi,\psi\in C_c^\infty(X)) .
\]
Then $a_\alpha=0$ for $|\alpha|>j+k$, and $T\varphi=\sum_{|\alpha|\le j+k}a_\alpha\,\partial^\alpha\varphi$ for all $\varphi\in C_c^\infty(X)$. For $|\alpha|=j+k$ the distributions $a_\alpha$ are measures.
\end{proposition}

\begin{proof}
Let $Y$ be an open set whose closure is a compact subset of $X$. We choose $\chi,\eta\in C_c^\infty(\mathbb R^n)$ such that $\sum_{z\in\mathbb Z^n}\chi(x-z)=1$ for all $x$, and $\eta=1$ in a neighbourhood of $\operatorname{supp}\chi$. For $0<\eps\le1$ and $z\in\eps\mathbb Z^n$ let $\chi_z(x)=\chi((x-z)/\eps)$ and $\eta_z(x)=\eta((x-z)/\eps)$. We consider only small $\eps$ and only those $z$ for which $\operatorname{supp}\chi_z$ meets $Y$. There are at most $C_1\eps^{-n}$ of them, and the supports of the functions $\eta_z$ are contained in a fixed compact subset of $X$.

Let $g$ and $h$ be smooth functions on $X$. Suppose that at $z$ the derivatives of $g$ of order less than $a$ and the derivatives of $h$ of order less than $b$ are $0$. By Taylor's formula $\|\eta_zg\|_j\le C_2\eps^{a-j}$ and $\|\chi_zh\|_k\le C_2\eps^{b-k}$. Near $\operatorname{supp}\chi_z$ we have $Tg=T(\eta_zg)$. So
\begin{equation}\label{e:localpiece}
|(Tg)(\chi_zh)|\le C_3\,\eps^{a+b-j-k} ,
\end{equation}
where $C_3$ depends only on $a$, $b$ and on bounds for finitely many derivatives of $g$ and $h$ on a compact set. We apply this to the terms of the second formula in \eqref{e:localpolynomials}. There we take $(x-z)^\beta$ in place of $g$ and $(z-x)^{\alpha-\beta}h$ in place of $h$. If the derivatives of $h$ of order less than $b$ vanish at $z$, it follows that
\begin{equation}\label{e:localcoefficientpiece}
|a_\alpha(\chi_zh)|\le C_4\,\eps^{|\alpha|+b-j-k} .
\end{equation}

Let $\psi\in C_c^\infty(Y)$. We take $h=\psi$ and $b=0$ and add these inequalities for all $z$. So $|a_\alpha(\psi)|\le C_1C_4\,\eps^{|\alpha|-j-k-n}$. For $\eps\to0$ we see that $a_\alpha=0$ on $Y$ if $|\alpha|>N$, where $N=j+k+n$. Let $\varphi\in C_c^\infty(X)$, and let $P_z$ be the Taylor polynomial of $\varphi$ of degree $N$ at the point $z$. By \eqref{e:localpolynomials}
\begin{multline*}
(T\varphi)(\chi_z\psi)-\sum_{|\alpha|\le N}a_\alpha(\chi_z\psi\,\partial^\alpha\varphi)\\
=(T(\varphi-P_z))(\chi_z\psi)-\sum_{|\alpha|\le N}a_\alpha(\chi_z\psi\,\partial^\alpha(\varphi-P_z)) .
\end{multline*}
At $z$ the derivatives of $\varphi-P_z$ of order at most $N$ are $0$. So by \eqref{e:localpiece} and \eqref{e:localcoefficientpiece} every term on the right side is at most a constant times $\eps^{N+1-j-k}=\eps^{n+1}$. We take the sum over all $z$ and let $\eps\to0$. The result is $(T\varphi)(\psi)=\sum_{|\alpha|\le N}a_\alpha(\psi\,\partial^\alpha\varphi)$, that is, $T\varphi=\sum_{|\alpha|\le N}a_\alpha\,\partial^\alpha\varphi$ on $Y$.

Let $m$ be the largest number such that $a_\alpha\ne0$ on $Y$ for some $\alpha$ with $|\alpha|=m$. We assume that $m\ge j+k$; otherwise there is nothing to prove on $Y$. Let $\psi\in C_c^\infty(Y)$, let $\chi_1\in C_c^\infty(X)$ be a function with $0\le\chi_1\le1$ that is $1$ near $\operatorname{supp}\psi$, and let $\xi\in\mathbb R^n$ and $\lambda\ge1$. For $\varphi(x)=\chi_1(x)\,e^{i\lambda\langle x,\xi\rangle}$ we have
\[
(T\varphi)(e^{-i\lambda\langle x,\xi\rangle}\psi)=\sum_{|\alpha|\le m}(i\lambda)^{|\alpha|}\xi^\alpha a_\alpha(\psi) .
\]
The absolute value of this number is at most $C\lambda^{j+k}(C_\xi\sup|\psi|+O(1/\lambda))$, where $C_\xi$ depends only on $\xi$. We divide by $\lambda^m$ and let $\lambda\to\infty$. If $m>j+k$, then $\sum_{|\alpha|=m}\xi^\alpha a_\alpha(\psi)=0$ for all $\xi$, and so $a_\alpha(\psi)=0$ for $|\alpha|=m$ and all $\psi$. This contradicts the choice of $m$. So $m=j+k$ and $|\sum_{|\alpha|=m}\xi^\alpha a_\alpha(\psi)|\le CC_\xi\sup|\psi|$. The coefficients $a_\alpha(\psi)$ of this polynomial in $\xi$ are linear combinations of its values at finitely many points. Hence $a_\alpha$ is a measure on $Y$ for $|\alpha|=m$.
\end{proof}

The operator $\partial^\beta$ satisfies the assumption on a bounded set $X$ with $j=0$ and $k=|\beta|$, and with $j=|\beta|$ and $k=0$. So the bound for the order is the best one. All distributions $a_\alpha$ have order at most $k$, because the distributions $T(x^\beta)$ in \eqref{e:localcoefficients} have this property.

\subsection*{Continuous local operators}

\begin{theorem}\label{t:localkernel}\tagat{012R}\nobreak 
Let $T:C_c^\infty(X)\to\mathcal D'(X)$ be a continuous linear map with the kernel $K$. The following conditions are equivalent.
\begin{enumerate}
\item[(a)] $T$ is local.
\item[(b)] The support of $K$ is contained in the diagonal of $X\times X$.
\item[(c)] There are distributions $a_\alpha$ on $X$, whose supports form a locally finite family, with $T\varphi=\sum_\alpha a_\alpha\,\partial^\alpha\varphi$ for all $\varphi\in C_c^\infty(X)$.
\end{enumerate}
The distributions $a_\alpha$ are determined by $T$. They are given by \eqref{e:localcoefficients}. For $0\le k\le\infty$ we have $T\varphi\in C^k(X)$ for all $\varphi\in C_c^\infty(X)$ if and only if $a_\alpha\in C^k(X)$ for all $\alpha$.
\end{theorem}

\begin{proof}
The conditions (a) and (b) are equivalent by Proposition~\ref{p:kernelsupport}, and (c) implies (a). Let (a) hold, and let $Y$ be an open set whose closure is a compact subset of $X$. By Lemma~\ref{l:bilinear} there are numbers $C$ and $k$ with $|(T\varphi)(\psi)|\le C\|\varphi\|_k\|\psi\|_k$ for $\varphi,\psi\in C_c^\infty(Y)$. By Proposition~\ref{p:localbound} we have $T\varphi=\sum a_\alpha\,\partial^\alpha\varphi$ on $Y$ for $\varphi\in C_c^\infty(Y)$, and $a_\alpha=0$ on $Y$ for $|\alpha|>2k$. Since $Y$ is arbitrary, this proves (c). If we insert (c) in \eqref{e:localcoefficients}, then we see that the distributions in (c) are the ones defined there. The last statement follows from these two formulas.
\end{proof}

In the variables $x$ and $w=y-x$ the diagonal is the plane $w=0$. So we can also get (c) from (b) and the structure of the distributions that are supported in a plane. By Theorem~\ref{t:planesupport} there are distributions $a_\alpha$ on $X$ such that $K(H)=\sum_\alpha a_\alpha(h_\alpha)$ with $h_\alpha(x)=(\partial_y^\alpha H)(x,x)$. For $H(x,y)=\psi(x)\varphi(y)$ this is the formula in (c).

\begin{example}\label{x:localoperators}\tagat{012V}\nobreak 
(1) Let $\chi\in C_c^\infty((0,1))$ be a function that is not $0$. The formula $T\varphi(x)=\sum_{j\ge0}\chi(x-j)\,\varphi^{(j)}(x)$ defines a continuous local operator on $\mathbb R$ with smooth coefficients. Its order is finite on every compact set, but not on $\mathbb R$.

(2) The operator $T\varphi=\varphi'(0)\,\delta$ on $\mathbb R$ is local. Its kernel is $-\delta\otimes\delta'$, and its coefficients are $a_1=\delta$ and $a_\alpha=0$ for $\alpha\ne1$.

(3) The kernel of the operator $T\varphi(x)=\varphi(x+1)$ on $\mathbb R$ is supported on the line $y=x+1$. This operator is not local.
\end{example}

\subsection*{Peetre's theorem}

\begin{theorem}[Peetre]\label{t:peetre}\tagat{019M}\index{Peetre's theorem}\nobreak 
Let $T:C_c^\infty(X)\to\mathcal D'(X)$ be a local linear map.
\begin{enumerate}
\item[(a)] Let $\Lambda$ be the set of the points $x\in X$ for which there is no open neighbourhood $V\subseteq X$ such that the map $T:C_c^\infty(V)\to\mathcal D'(V)$ is continuous. This set is closed in $X$ and has no accumulation point in $X$. There are distributions $a_\alpha$ on $X$, whose supports form a locally finite family, such that for all $\varphi\in C_c^\infty(X)$
\begin{equation}\label{e:peetre}
T\varphi=\sum_\alpha a_\alpha\,\partial^\alpha\varphi\quad\text{on }X\setminus\Lambda .
\end{equation}
\item[(b)] Let $H$ be a linear subspace of $\mathcal D'(X)$ with $T\varphi\in H$ for all $\varphi\in C_c^\infty(X)$. Suppose that $fu\in H$ for all $u\in H$ and $f\in C_c^\infty(X)$, and that there is no distribution in $H$ whose support consists of one point. Then $T$ is continuous, and \eqref{e:peetre} is true on $X$ with the distributions \eqref{e:localcoefficients}.
\end{enumerate}
\end{theorem}

We can apply (b) if $T\varphi\in L^1_{\rm loc}(X)$ for all $\varphi$. In particular, every linear map from $C_c^\infty(X)$ to $C^\infty(X)$ that does not enlarge supports is a differential operator with smooth coefficients, and its order is finite on every compact set.

\begin{proof}
(a) For $p\ge0$ let $\Lambda_p$ be the set of the points $x\in X$ for which there are no open neighbourhood $V\subseteq X$ and no number $C$ with $|(T\varphi)(\psi)|\le C\|\varphi\|_p\|\psi\|_p$ for all $\varphi,\psi\in C_c^\infty(V)$. These sets are closed in $X$, and $\Lambda_{p+1}\subseteq\Lambda_p$. By Lemma~\ref{l:bilinear} the intersection of all $\Lambda_p$ is $\Lambda$.

Let $M\subset X$ be compact. We show that $\Lambda_p\cap M$ is finite for large $p$. Suppose that this is not true. Then we can choose different points $x_p\in\Lambda_p\cap M$ for $p=1,2,\dots$. There is a subsequence that converges to a point different from all its members. Since the sets $\Lambda_p$ decrease, we may assume that this is the whole sequence and that there are disjoint open neighbourhoods $U_p$ of the points $x_p$ that are contained in one compact subset $M'$ of $X$. Since $x_p\in\Lambda_p$, there are $f_p,g_p\in C_c^\infty(U_p)$ with
\[
\|f_p\|_p=2^{-p},\qquad\|g_p\|_p=1,\qquad|(Tf_p)(g_p)|\ge2^p .
\]
The series $f=\sum f_p$ converges in $C_c^\infty(M')$. On $U_p$ we have $f=f_p$ and therefore $Tf=Tf_p$. So $|(Tf)(g_p)|\ge2^p$ for all $p$. But $Tf$ is a distribution, so there are numbers $C$ and $k$ with $|(Tf)(g_p)|\le C\|g_p\|_k\le C$ for all $p\ge k$. This is a contradiction.

Therefore $\Lambda\cap M$ is finite for every compact set $M$, and $\Lambda\cap M=\Lambda_p\cap M$ for large $p$. By Proposition~\ref{p:localbound} we have $T\varphi=\sum a_\alpha\,\partial^\alpha\varphi$ on $X\setminus\Lambda$, where $a_\alpha\in\mathcal D'(X)$ is defined by \eqref{e:localcoefficients}. If $\Lambda\cap M=\Lambda_p\cap M$, then for $|\alpha|>2p$ the distribution $a_\alpha$ vanishes in the interior of $M$ outside $\Lambda$. So every point $\lambda\in\Lambda$ has a neighbourhood $V_\lambda$ such that $a_\alpha=0$ on $V_\lambda\setminus\{\lambda\}$ for all but finitely many $\alpha$. We replace $a_\alpha$ by $0$ in $V_\lambda$ for these $\alpha$. This does not change $a_\alpha$ on $X\setminus\Lambda$, and now the supports form a locally finite family.

(b) Let $a_\alpha$ be the distributions \eqref{e:localcoefficients}. For $f\in C_c^\infty(X)$ the distributions $fa_\alpha$ belong to $H$, since they are sums of products of test functions and distributions $T\varphi$. Let $\lambda\in\Lambda$ and $f\in C_c^\infty(V_\lambda)$. For all but finitely many $\alpha$ the support of $fa_\alpha$ is contained in $\{\lambda\}$, and so $fa_\alpha=0$. Hence the supports of the distributions $a_\alpha$ already form a locally finite family. The distribution $f\,(T\varphi-\sum a_\alpha\,\partial^\alpha\varphi)$ belongs to $H$, and its support is also contained in $\{\lambda\}$. So it is $0$, and the formula \eqref{e:peetre} is true near $\lambda$.
\end{proof}

If $X=\mathbb R^n$ and $T$ commutes with translations, then the set $\Lambda$ is invariant under translations, and so it is empty. So $T$ is continuous, and by Theorems \ref{t:translationinvariant} and \ref{t:specialoperators}(b) it is a differential operator with constant coefficients.

In (a) the difference $S\varphi=T\varphi-\sum a_\alpha\,\partial^\alpha\varphi$ is supported in $\Lambda$, and near a point $\lambda\in\Lambda$ it depends only on the germ of $\varphi$ at $\lambda$. So we get all local linear maps in the following way. We choose distributions $a_\alpha$ whose supports form a locally finite family, and a closed set $\Lambda\subset X$ without accumulation points in $X$. For every $\lambda\in\Lambda$ we choose a linear map $S_\lambda$ from the space of the germs of smooth functions at $\lambda$ to the space of the distributions that are supported in $\{\lambda\}$. Then $\varphi\mapsto\sum_\alpha a_\alpha\,\partial^\alpha\varphi+\sum_\lambda S_\lambda\varphi$ is a local linear map. Here the maps $S_\lambda$ can be arbitrary.

For maps that are defined on all distributions there is no such theorem. Let $x_1,x_2,\dots$ be different points that form a dense subset of $X$. There are distributions whose order is larger than $k$ in every neighbourhood of $x_k$. So there is a linear form $F_k\ne0$ on the space of the germs of distributions at $x_k$ that is $0$ on the germs of all distributions of order at most $k$. For $u\in\mathcal D'(X)$ let $Tu=\sum_kF_k(u)\,\delta_{x_k}$. This sum is locally finite, because $u$ has finite order in a neighbourhood of every compact subset of $X$. The map $T:\mathcal D'(X)\to\mathcal D'(X)$ is linear and does not enlarge supports, and $Tf=0$ for all $f\in C^\infty(X)$. But for every open set $V\subseteq X$ that is not empty there is a $u\in\mathcal E'(V)$ with $Tu\ne0$. So $T$ is not a differential operator on any open subset of $X$.

\begin{example}\label{x:discontinuouslocal}\tagat{0K2D}\nobreak 
(1) Let $F$ be a linear form on the space of all sequences $(c_0,c_1,\dots)$ that is not a finite sum $\sum b_jc_j$. For $\varphi\in C_c^\infty(\mathbb R)$ let $T\varphi=F(\varphi(0),\varphi'(0),\dots)\,\delta$. This is a local linear map to $\mathcal D'(\mathbb R)$. It is not continuous, because every sequence occurs by Theorem~\ref{t:borel}.

(2) There is a linear map $S:C^\infty(\mathbb R)\to\mathcal D'(\mathbb R)$ with
\[
S(\varphi\psi)=\varphi\,S\psi+\psi\,S\varphi,\qquad S(x)=0,\qquad S(e^x)=\delta .
\]
It is local, but it is not continuous. For the product rule gives $S(x^j)=0$ for all $j\ge0$. So the distributions \eqref{e:localcoefficients} are $0$, and if $S$ were continuous, then it would be $0$. To construct $S$ we use the field $\mathbb C((x))$ of the formal Laurent series $g=\sum_{j\ge-N}c_jx^j$. Let $\operatorname{Res}g=c_{-1}$. The function $e^x$ is not algebraic over the field $\mathbb C(x)$. So $\mathbb C((x))$ has a derivation $d$ with $d=0$ on $\mathbb C(x)$ and $d(e^x)=1/x$, because in characteristic $0$ every derivation of a field extends to all larger fields. For $\varphi\in C^\infty(\mathbb R)$ let $\hat\varphi$ be its Taylor series at $0$. Then
\[
(S\varphi)(\psi)=\operatorname{Res}(\hat\psi\,d\hat\varphi)\qquad(\psi\in C_c^\infty(\mathbb R))
\]
depends only on finitely many derivatives of $\psi$ at $0$, so $S\varphi$ is a distribution with support in $\{0\}$. The product rule for $d$ gives the one for $S$, and $(S(e^x))(\psi)=\operatorname{Res}(\hat\psi/x)=\psi(0)$.
\end{example}

\subsection*{Other spaces of functions}

\begin{corollary}\label{c:localspaces}\tagat{0K2E}\nobreak 
\begin{enumerate}
\item[(a)] Let $0\le k<\infty$, and let $T:C_c^k(X)\to C(X)$ be a linear map with $\operatorname{supp}Tf\subseteq\operatorname{supp}f$ for all $f$. Then $Tf=\sum_{|\alpha|\le k}a_\alpha\,\partial^\alpha f$ with $a_\alpha\in C(X)$.
\item[(b)] Let $1\le p<\infty$, and let $T:L^p(X)\to L^1_{\rm loc}(X)$ be a linear map with $\operatorname{supp}Tf\subseteq\operatorname{supp}f$ for all $f$. Then $Tf=af$ with a function $a\in L^{p'}_{\rm loc}(X)$, where $1/p+1/p'=1$.
\end{enumerate}
\end{corollary}

\begin{proof}
For a compact set $M\subset X$ let $E_M$ be the space of all $f$ in $C_c^k(X)$ or $L^p(X)$ that vanish outside $M$, with the norm $\|f\|_k$ or $\|f\|_{L^p}$. For $g$ in $C(X)$ or $L^1_{\rm loc}(X)$ let $\|g\|_M$ be the maximum of $|g|$ on $M$ or the integral of $|g|$ over $M$. Let $\Lambda$ be the set of the points $x\in X$ for which there are no closed ball $M\subset X$ with the centre $x$ and no number $C$ with $\|Tf\|_M\le C\|f\|$ for all $f\in E_M$. Suppose that $\Lambda$ has an accumulation point in $X$. Then there are disjoint closed balls $M_1,M_2,\dots$ with centres in $\Lambda$ that are contained in one compact subset $M'$ of $X$. We choose $f_i\in E_{M_i}$ with $\|f_i\|\le2^{-i}$ and $\|Tf_i\|_{M_i}\ge i$. For $f=\sum f_i$ we have $Tf=Tf_i$ in the interior of $M_i$, and so $\|Tf\|_{M'}\ge i$ for all $i$. This is not possible.

Now let $M\subset X$ be a closed ball with $\|Tf\|_M\le C\|f\|$ for all $f\in E_M$, and let $M^\circ$ be its interior. For $\varphi,\psi\in C_c^\infty(M^\circ)$ we have $|(T\varphi)(\psi)|\le C'\|\varphi\|_j\|\psi\|_0$ with $j=k$ in (a) and $j=0$ in (b). By Proposition~\ref{p:localbound} it follows that $T\varphi=\sum_{|\alpha|\le j}a_\alpha\,\partial^\alpha\varphi$ on $M^\circ$. The distributions $a_\alpha$ are given by \eqref{e:localcoefficients}. So they belong to $C(X)$ or $L^1_{\rm loc}(X)$. If $f\in E_M$ vanishes near the boundary of $M$, then $f$ is a limit in $E_M$ of functions $\varphi_i\in C_c^\infty(M^\circ)$, and $T\varphi_i\to Tf$ with respect to $\|\cdot\|_M$. In (b) we can choose the sequence such that $\varphi_i\to f$ almost everywhere. So the formula is also true for $f$. Since $T$ is local, it follows that the formula is true for all $f$ on $X\setminus\Lambda$. In (a) both sides are continuous on $X$, and in (b) the set $\Lambda$ has measure $0$. So the formula is true on $X$. In (b) we have $af\in L^1_{\rm loc}(X)$ for all $f\in L^p(X)$, and this implies that $a\in L^{p'}_{\rm loc}(X)$.
\end{proof}

\begin{example}\label{x:linftylocal}\tagat{0K2F}\nobreak 
For $p=\infty$ Corollary~\ref{c:localspaces}(b) is false. For $i\ge1$ let $F_i$ be the union of the balls with the radius $r_i$ and the centres in $2^{-i}\mathbb Z^n$, and let $F$ be the union of all $F_i$. We choose the numbers $r_i>0$ so small that the measure of $F\cap[0,1]^n$ is less than $1$. For $f\in L^\infty(\mathbb R^n)$ let $B_if(x)$ be the mean value of $f$ on the set of all $y\in F_i$ with $|x-y|<n2^{-i}$. We choose a free ultrafilter on the set of the numbers $i$. Since bounded sets in $L^\infty(\mathbb R^n)$ are relatively compact for the weak topology of the dual of $L^1(\mathbb R^n)$, the functions $B_if$ have a limit $Tf\in L^\infty(\mathbb R^n)$ along the ultrafilter. So $T$ is linear, $\|Tf\|_{L^\infty}\le\|f\|_{L^\infty}$ and $\operatorname{supp}Tf\subseteq\operatorname{supp}f$. If $f$ is continuous, then $B_if\to f$, and $Tf=f$. So if $T$ were the multiplication by a function, then it would be the identity. But for the characteristic function $f$ of $F$ we have $B_if=1$ for all $i$ and $Tf=1\ne f$.
\end{example}

\subsection*{Commutators}

For a linear map $T:C_c^\infty(X)\to\mathcal D'(X)$ and $f\in C^\infty(X)$ let $[T,f]\varphi=T(f\varphi)-f\,T\varphi$.

\begin{proposition}\label{p:commutators}\tagat{0K2G}\nobreak 
Let $T:C_c^\infty(X)\to\mathcal D'(X)$ be a linear map and $m\ge0$, and suppose that $[\dots[[T,f_0],f_1],\dots,f_m]=0$ for all $f_0,\dots,f_m\in C^\infty(X)$. Then $T$ is local. If, moreover, $T$ is continuous, or if $T\varphi\in L^1_{\rm loc}(X)$ for all $\varphi$, then $T\varphi=\sum_{|\alpha|\le m}a_\alpha\,\partial^\alpha\varphi$ with distributions $a_\alpha$ on $X$. Conversely, all operators of this form satisfy the condition.
\end{proposition}

\begin{proof}
Let $\varphi\in C_c^\infty(X)$ and $x\in X\setminus\operatorname{supp}\varphi$. We choose $f\in C^\infty(X)$ with $f=1$ near $x$ and $f=0$ near $\operatorname{supp}\varphi$. If we apply the condition with $f_0=\dots=f_m=f$ to $\varphi$, then only the term $(-1)^{m+1}f^{m+1}\,T\varphi$ remains, because $f\varphi=0$. So $T\varphi=0$ near $x$, and $T$ is local. By Theorem~\ref{t:localkernel} or Theorem~\ref{t:peetre}(b) we have $T\varphi=\sum a_\alpha\,\partial^\alpha\varphi$. The commutator of $a_\alpha\,\partial^\alpha$ with $f$ contains only derivatives of $\varphi$ of order less than $|\alpha|$. This proves the last statement. Now suppose that on some open set $a_\alpha\ne0$ for an $\alpha$ with $|\alpha|=r>m$ and $a_\alpha=0$ for $|\alpha|>r$. For $f_1(x)=\dots=f_r(x)=\langle x,\xi\rangle$ the iterated commutator with $f_1,\dots,f_r$ is the multiplication by $r!\sum_{|\alpha|=r}\xi^\alpha a_\alpha$. It is $0$ for all $\xi$. So $a_\alpha=0$ for $|\alpha|=r$, a contradiction.
\end{proof}

The map $S$ in Example~\ref{x:discontinuouslocal}(2) satisfies the condition with $m=1$, since $[S,f]\varphi=\varphi\,Sf$. So for $m\ge1$ we cannot omit the last assumption. For $m=0$ we do not need it: if $\chi\in C_c^\infty(X)$ is $1$ near $\operatorname{supp}\varphi$, then $T\varphi=T(\varphi\chi)=\varphi\,T\chi$, so $T$ is the multiplication by the distribution $T(1)$.

\subsection*{The maximum principle}

\begin{proposition}\label{p:aizenshtat}\tagat{0K2H}\nobreak 
Let $T$ be a linear map from the real functions in $C_c^\infty(X)$ to the real functions in $C(X)$. The following conditions are equivalent.
\begin{enumerate}
\item[(a)] If $\varphi$ has a local maximum at a point $x\in X$ and $\varphi(x)\ge0$, then $(T\varphi)(x)\le0$.
\item[(b)] There are real functions $a_{ij},b_i,c\in C(X)$ with
\[
T\varphi=\sum_{i,j}a_{ij}\,\partial_i\partial_j\varphi+\sum_ib_i\,\partial_i\varphi+c\,\varphi ,
\]
where $c(x)\le0$ for all $x$, and the matrix $(a_{ij}(x))$ is symmetric and positive semidefinite.
\end{enumerate}
\end{proposition}

\begin{proof}
At a local maximum the first derivatives are $0$, and the matrix of the second derivatives is negative semidefinite. So (b) implies (a). Let (a) hold. If $\varphi=0$ near $x$, then $\varphi$ and $-\varphi$ have a local maximum at $x$, and so $(T\varphi)(x)=0$. Hence $T$ is local, and we can apply it to all smooth functions.

Let $x\in X$, and let $\varphi$ be a real smooth function whose derivatives of order at most $2$ vanish at $x$. For $\eps>0$ the functions $\pm\varphi(y)-\eps|y-x|^2$ of $y$ have a local maximum at $y=x$ with the value $0$. So $\pm(T\varphi)(x)\le\eps\,(T|y-x|^2)(x)$. For $\eps\to0$ we get $(T\varphi)(x)=0$. We apply this to the difference of a function and its Taylor polynomial of degree $2$ at $x$. By \eqref{e:localpolynomials} it follows that $T\varphi=\sum_{|\alpha|\le2}a_\alpha\,\partial^\alpha\varphi$ for all $\varphi$, and $a_\alpha\in C(X)$ by \eqref{e:localcoefficients}. We write the terms of order $2$ with a symmetric matrix. For $\varphi=1$ we get $c\le0$ from (a). For $\xi\in\mathbb R^n$ the function $-\langle y-x,\xi\rangle^2$ has a local maximum at $x$, so $-2\sum a_{ij}(x)\xi_i\xi_j\le0$.
\end{proof}

Here we have not used that $T$ is continuous. If (a) is assumed only for global maxima, then $T$ need not be local. For every $x$ we can then apply the proof of Theorem~\ref{t:levy} to the linear form $\varphi\mapsto(T\varphi)(x)$. In addition to the terms in (b) we get an integral with a positive measure on $X\setminus\{x\}$ that depends on $x$.

\subsection*{Causal operators}

Many systems that change in time are described by a linear map $T$ that sends an input $\varphi$ to an output $T\varphi$. If the system does not change its laws, then $T$ commutes with translations in time. And the output up to the time $t$ can depend only on the input up to the time $t$. We show that then $T$ is continuous. Let $x=(x_1,x')$ with $x'\in\mathbb R^{n-1}$, and let $\tau_s$ be the translation by $s$ in the direction of $x_1$, that is, $(\tau_sf)(x)=f(x_1-s,x')$ and $(\tau_su)(\varphi)=u(\tau_{-s}\varphi)$.

\begin{theorem}[Albrecht and Neumann]\label{t:causal}\tagat{0K2I}\nobreak 
Let $T:C_c^\infty(\mathbb R^n)\to\mathcal D'(\mathbb R^n)$ be a linear map with the following properties.
\begin{enumerate}
\item[(1)] $T\tau_s=\tau_sT$ for all $s\in\mathbb R$.
\item[(2)] If $\varphi(x)=0$ for $x_1<t$, then $T\varphi=0$ for $x_1<t$, for all $t\in\mathbb R$.
\end{enumerate}
Then $T$ is continuous. If $T$ commutes with all translations, then $T\varphi=u*\varphi$ with a distribution $u$ that is supported in the half-space $x_1\ge0$.
\end{theorem}

\begin{proof}
Let $B\subset\mathbb R^{n-1}$ be a closed ball and $R>0$. For $a>0$ let $M_a=[0,a]\times B$, and for $s\in\mathbb R$ let $A_s$ be the set of all $x$ with $x_1<s$ and $|x'|<R$. Suppose that $T:C_c^\infty(M_1)\to\mathcal D'(A_s)$ is continuous. Then $T:C_c^\infty(M_a)\to\mathcal D'(A_s)$ is continuous for all $a$. For with a partition of unity in the variable $x_1$ we can write $\varphi\in C_c^\infty(M_a)$ as a finite sum of functions $\tau_{b_i}\varphi_i$ with $\varphi_i\in C_c^\infty(M_1)$ and $b_i\ge0$ that depend continuously on $\varphi$. For $\psi\in C_c^\infty(A_s)$ we have $(T\tau_{b_i}\varphi_i)(\psi)=(T\varphi_i)(\tau_{-b_i}\psi)$, and $\tau_{-b_i}\psi\in C_c^\infty(A_s)$.

It is enough to show that $T:C_c^\infty(M_1)\to\mathcal D'(A_s)$ is continuous for all $B$, $R$ and $s$. Suppose that this is not true for some $B$ and $R$. Let $s_0$ be the supremum of all $s$ for which it is true. By (2) it is true for $s=0$, so $0\le s_0<\infty$. It is also true for $s=s_0$, because every $\psi\in C_c^\infty(A_{s_0})$ belongs to $C_c^\infty(A_s)$ for some $s<s_0$. For $p\ge1$ let $\delta_p=2^{-p}$. There is a function $g_p\in C_c^\infty(A_{s_0+\delta_p})$ such that $\varphi\mapsto(T\varphi)(g_p)$ is not continuous on $C_c^\infty(M_1)$. By (2) we may assume that $g_p(x)=0$ for $x_1\le-1$, and we may assume that $\|g_p\|_p\le1$. The function $\tau_{-2\delta_p}g_p$ belongs to $C_c^\infty(A_{s_0-\delta_p})$. So there are numbers $k_p$ with
\[
|(T\varphi)(\tau_{-2\delta_p}g_p)|\le k_p\,\|\varphi\|_{k_p}\qquad(\varphi\in C_c^\infty(M_3)) .
\]
Let $c_1=0$ and $c_{p+1}=c_p+2\delta_p$. Then $c_p<2$. We choose successively functions $f_p\in C_c^\infty(M_1)$ with
\[
\|f_p\|_p\le2^{-p},\qquad k_q\|f_p\|_{k_q}\le2^{-p}\quad(q<p),
\]
\[
|(Tf_p)(g_p)|\ge p+1+\sum_{q<p}|(Tf_q)(\tau_{c_p-c_q}g_p)| .
\]
The function $f=\sum_p\tau_{c_p}f_p$ belongs to $C_c^\infty(M_3)$. Let $r_p=\sum_{q>p}\tau_{c_q-c_{p+1}}f_q\in C_c^\infty(M_3)$. Then $k_p\|r_p\|_{k_p}\le1$ and $f=\sum_{q\le p}\tau_{c_q}f_q+\tau_{c_{p+1}}r_p$. By (1)
\[
(Tf)(\tau_{c_p}g_p)=(Tf_p)(g_p)+\sum_{q<p}(Tf_q)(\tau_{c_p-c_q}g_p)+(Tr_p)(\tau_{-2\delta_p}g_p) .
\]
So $|(Tf)(\tau_{c_p}g_p)|\ge p$ for all $p$. But the functions $\tau_{c_p}g_p$ vanish outside one compact set, $\|\tau_{c_p}g_p\|_p\le1$, and the distribution $Tf$ has finite order on this set. So these numbers are bounded. This is a contradiction.

If $T$ commutes with all translations, then $T\varphi=u*\varphi$ by Theorem~\ref{t:translationinvariant}. Let $\rho_\eps$ be the functions in Theorem~\ref{t:regularization}. By (2) we have $u*\rho_\eps=0$ for $x_1<-\eps$. For $\eps\to0$ it follows that $u=0$ for $x_1<0$.
\end{proof}

\subsection*{Notes}

Peetre \cite{Pee59} stated the theorem for the homomorphisms of the sheaf of smooth functions into itself, that is, for the local linear maps from $C_c^\infty(X)$ to itself. But the proof was incomplete. In \cite{Pee60} Theorem~\ref{t:peetre} is proved by a method that Carleson had proposed, with the kernel theorem in place of Proposition~\ref{p:localbound}. The first part of Example~\ref{x:discontinuouslocal} is also in this paper. The first paper (p.~213) left open what happens for the sheaf of distributions. The example after Theorem~\ref{t:peetre}, which gives the answer, is due to Albrecht and Neumann \cite[Example~2.6]{AlNe82}. The equivalence of (b) and (c) in Theorem~\ref{t:localkernel} is \cite[Theorem~5.2.3]{HorI}. Albrecht and Neumann \cite{AlNe79} have general theorems on the continuity of linear maps between spaces of functions and distributions. Theorem~\ref{t:causal} for $n=1$ is in their introduction, and their Satz~4.2 is about convex cones in $\mathbb R^n$. From another theorem of these authors \cite[Corollary~3.9]{AlNe80} we get the continuity of the maps in Corollary~\ref{c:localspaces}, and it is also true for $p=\infty$. For Banach lattices, and under the stronger condition that $Tf=0$ almost everywhere on the set where $f=0$, there is a theorem of Abramovich, Veksler and Koldunov \cite[Theorem~3]{AVK79} that corresponds to Corollary~\ref{c:localspaces}(b) and includes $L^\infty$.

In algebraic geometry the condition with commutators in Proposition~\ref{p:commutators} characterizes differential operators without any further assumption \cite[16.8.8]{EGAIV4}. Proposition~\ref{p:aizenshtat} is due to Aizenshtat (1939), for maps from $C^2(X)$ to $C(X)$; see \cite[Th\'eor\`eme~0.1]{Cou66}, where also the case of global maxima is treated.

\chapter{The Fourier transform}

The Fourier transformation turns derivatives into products with the coordinates. We begin with the rapidly decreasing functions, for which the inversion formula is easy to prove, and we extend the transformation by duality to the tempered distributions. The theorem of Paley, Wiener and Schwartz describes the Fourier transforms of distributions with compact support. Periodic distributions have Fourier series, and Poisson's formula connects the sum over a lattice with the sum over the dual lattice. On the line we determine all formulas of this kind with positive integer masses. With the Hermite functions the spaces of this chapter become spaces of sequences. Then we prove inequalities: the theorem of Hausdorff and Young with the best constant, and several forms of the uncertainty principle. The last three sections treat boundary values of holomorphic functions, distributions with supports in cones, and positive definite distributions.

\section{The Schwartz space and Fourier's inversion formula}\label{s:schwartzspace}

The Fourier transform of a function $f\in L^1(\mathbb R^n)$ is the function
\begin{equation}\label{e:fourier}
\hat f(\xi)=\int e^{-i\langle x,\xi\rangle}f(x)\,dx\qquad(\xi\in\mathbb R^n),\qquad\langle x,\xi\rangle=x_1\xi_1+\dots+x_n\xi_n .
\end{equation}
It turns derivatives into products with coordinates, and convolutions into products. So a linear differential equation with constant coefficients becomes an equation without derivatives. But we need a way back from $\hat f$ to $f$. In this section we prove Fourier's inversion formula, which represents $f$ as a superposition of the exponential functions $e^{i\langle x,\xi\rangle}$ with the coefficients $(2\pi)^{-n}\hat f(\xi)$. The best place for this formula is a space that Schwartz has introduced. It consists of the smooth functions that decrease rapidly together with all their derivatives, and the Fourier transformation maps it onto itself. We give three proofs of the formula. Then we extend the transformation to $L^2(\mathbb R^n)$, where it is unitary up to a factor, and we use it to describe the square integrable functions with square integrable derivatives, and all bounded operators on $L^2(\mathbb R^n)$ that commute with translations.

The exponential functions have a simple characterization. Let $f\ne0$ be a continuous function on $\mathbb R^n$ such that each translate of $f$ is a multiple of $f$. Then $f(0)\ne0$, and if we divide by $f(0)$, then $f(x+y)=f(x)f(y)$ for all $x$ and $y$. We choose $g\in C_c^\infty(\mathbb R^n)$ with $\int fg\,dy=1$. Then $f(x)=\int f(x+y)g(y)\,dy=\int f(y)g(y-x)\,dy$, so $f$ is smooth. It satisfies $\partial_jf=a_jf$ with $a_j=\partial_jf(0)$, and therefore $f(x)=e^{\langle x,a\rangle}$ with $a\in\mathbb C^n$. This function is bounded if and only if $a=i\xi$ with $\xi\in\mathbb R^n$.

We write $D_j=-i\partial_j$ and $D^\alpha=(-i)^{|\alpha|}\partial^\alpha$, and $(\tau_hf)(x)=f(x-h)$ for $h\in\mathbb R^n$.

\subsection*{The Schwartz space}

For $\varphi\in C^\infty(\mathbb R^n)$ and $k=0,1,\dots$ let
\begin{equation}\label{e:schwartznorm}
p_k(\varphi)=\max_{|\alpha|\le k}\,\sup_x\,(1+|x|)^k|\partial^\alpha\varphi(x)| .
\end{equation}
The \emph{Schwartz space}\index{Schwartz space} $\mathcal S(\mathbb R^n)$ consists of all $\varphi\in C^\infty(\mathbb R^n)$ for which all these numbers are finite. For example, $e^{-|x|^2}$ belongs to it. The norms $p_0\le p_1\le\cdots$ define the topology of $\mathcal S(\mathbb R^n)$. If $(\varphi_j)$ is a Cauchy sequence, then $\varphi_j$ converges uniformly with all derivatives to a smooth function $\varphi$, and $p_k(\varphi_j-\varphi)\le\sup_{i\ge j}p_k(\varphi_j-\varphi_i)$. So $\mathcal S(\mathbb R^n)$ is a Fr\'echet space. Since $(1+|x|)^{-n-1}$ is integrable, there is a number $C$ with
\begin{equation}\label{e:schwartzintegral}
\int(1+|x|)^k|\partial^\alpha\varphi(x)|\,dx\le C\,p_{k+n+1}(\varphi)\qquad(|\alpha|\le k+n+1) .
\end{equation}

\begin{proposition}\label{p:schwartzspace}\tagat{0K6H}\nobreak 
\begin{enumerate}
\item[(a)] Let $\chi\in C_c^\infty(\mathbb R^n)$ be $1$ near $0$. For $R\to\infty$ the functions $\chi(x/R)\varphi(x)$ converge to $\varphi$ in $\mathcal S(\mathbb R^n)$, uniformly for $\varphi$ in a bounded set. In particular, $C_c^\infty(\mathbb R^n)$ is dense in $\mathcal S(\mathbb R^n)$.
\item[(b)] Let $a\in C^\infty(\mathbb R^n)$, and suppose that for every $\alpha$ there are $C$ and $N$ with $|\partial^\alpha a(x)|\le C(1+|x|)^N$. Then $\varphi\mapsto a\varphi$ is a continuous linear map from $\mathcal S(\mathbb R^n)$ to itself. The same is true for all derivatives $\partial^\alpha$ and for $\varphi\mapsto\varphi\circ A$ with an affine bijection $A$ of $\mathbb R^n$. For translations we have $p_k(\tau_h\varphi)\le(1+|h|)^kp_k(\varphi)$.
\item[(c)] If $\varphi,\psi\in\mathcal S(\mathbb R^n)$, then $\varphi*\psi\in\mathcal S(\mathbb R^n)$ and $p_k(\varphi*\psi)\le C\,p_k(\varphi)\,p_{k+n+1}(\psi)$, where $C$ depends only on $n$.
\item[(d)] Let $Q=[-1,1]^n$. The map
\[
\kappa(x)=\Bigl(\frac{x_1}{(1+x_1^2)^{1/2}},\dots,\frac{x_n}{(1+x_n^2)^{1/2}}\Bigr)
\]
is a diffeomorphism from $\mathbb R^n$ onto the interior of $Q$. For $\varphi\in\mathcal S(\mathbb R^n)$ let $\kappa_*\varphi$ be the function that is $\varphi\circ\kappa^{-1}$ in the interior of $Q$ and $0$ elsewhere. Then $\kappa_*$ is an isomorphism of the topological vector space $\mathcal S(\mathbb R^n)$ onto $C_c^\infty(Q)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $\chi(x)=1$ for $|x|\le c$, and let $R\ge1$. The derivatives of $1-\chi(x/R)$ are bounded by numbers that do not depend on $R$, and they are $0$ for $|x|\le cR$. For $|x|\ge cR$ we have $1\le(1+|x|)/(cR)$. So Leibniz's formula gives $p_k(\varphi-\chi(\,\cdot\,/R)\varphi)\le CR^{-1}p_{k+1}(\varphi)$.

(b) follows from Leibniz's formula, the chain rule and the inequality $1+|x|\le(1+|h|)(1+|x-h|)$.

(c) From the same inequality we get
\[
(1+|x|)^k|\partial^\alpha(\varphi*\psi)(x)|\le\int(1+|x-y|)^k|\partial^\alpha\varphi(x-y)|\,(1+|y|)^k|\psi(y)|\,dy
\]
for $|\alpha|\le k$. The integral is at most $p_k(\varphi)\,p_{k+n+1}(\psi)\int(1+|y|)^{-n-1}dy$.

(d) For $y=\kappa(x)$ we have $1-y_i^2=(1+x_i^2)^{-1}$ and $x_i=y_i(1-y_i^2)^{-1/2}$. So $\kappa$ is a diffeomorphism, and $\partial/\partial y_i=(1+x_i^2)^{3/2}\,\partial/\partial x_i$. Let $d(y)=\min_i(1-|y_i|)$ be the distance from $y$ to the complement of $Q$. Since $1-|y_i|\le1-y_i^2\le2(1-|y_i|)$, we have
\begin{equation}\label{e:boundarydistance}
\tfrac12\,(1+|x|^2)^{-1}\le d(\kappa(x))\le n\,(1+|x|^2)^{-1} .
\end{equation}
Let $\varphi\in\mathcal S(\mathbb R^n)$ and $f=\kappa_*\varphi$. At the point $\kappa(x)$ every derivative $\partial^\alpha f$ is a sum of products of derivatives of $\varphi$ and functions of polynomial growth. By \eqref{e:boundarydistance} there are $C$ and $k$ with $|\partial^\alpha f(y)|\le C\,p_k(\varphi)\,d(y)^2$ in the interior of $Q$. So if we extend $\partial^\alpha f$ by $0$, then we get a continuous function that is differentiable with the derivative $0$ at the boundary points of $Q$. Therefore $f\in C_c^\infty(Q)$, and $\kappa_*$ is continuous.

Conversely, let $f\in C_c^\infty(Q)$ and $\varphi=f\circ\kappa$. All derivatives of $f$ vanish outside the interior of $Q$. By Taylor's formula $|\partial^\beta f(y)|\le C\|f\|_{|\beta|+k}\,d(y)^k$ for all $k$. Since $\partial/\partial x_i=(1-y_i^2)^{3/2}\,\partial/\partial y_i$, the derivative $\partial^\alpha\varphi(x)$ is a sum of products of bounded functions and numbers $\partial^\beta f(\kappa(x))$ with $|\beta|\le|\alpha|$. By \eqref{e:boundarydistance} it is at most $C\|f\|_{|\alpha|+k}(1+|x|^2)^{-k}$ in absolute value. So $\varphi\in\mathcal S(\mathbb R^n)$, and $f\mapsto f\circ\kappa$ is continuous.
\end{proof}

By (d) all statements on the topology of $C_c^\infty(Q)$ are also true for $\mathcal S(\mathbb R^n)$. So it is nuclear by Theorem~\ref{t:nuclearspaces}, its bounded subsets are relatively compact, and by Theorem~\ref{t:sequencespaces} it is isomorphic to the space $s$ of rapidly decreasing sequences.

\subsection*{The Fourier transformation}

\begin{theorem}\label{t:fourierrules}\tagat{0K6I}\nobreak 
\begin{enumerate}
\item[(a)] For $f\in L^1(\mathbb R^n)$ the function $\hat f$ is continuous, and $|\hat f(\xi)|\le\|f\|_{L^1}$. For $\xi\ne0$ and $h=\pi\xi/|\xi|^2$ we have $|\hat f(\xi)|\le\frac12\|f-\tau_hf\|_{L^1}$. In particular, $\hat f(\xi)\to0$ for $|\xi|\to\infty$.
\item[(b)] For $f,g\in L^1(\mathbb R^n)$ we have $\widehat{f*g}=\hat f\,\hat g$ and
\begin{equation}\label{e:transposition}
\int\hat f\,g\,dx=\int f\,\hat g\,dx .
\end{equation}
For $h,\eta\in\mathbb R^n$ the Fourier transforms of $\tau_hf$ and $e^{i\langle x,\eta\rangle}f$ are $e^{-i\langle h,\xi\rangle}\hat f(\xi)$ and $\tau_\eta\hat f$. If $A$ is an invertible real matrix, then the Fourier transform of $f(Ax)$ is $|\det A|^{-1}\hat f({}^tA^{-1}\xi)$.
\item[(c)] For $\varphi\in\mathcal S(\mathbb R^n)$ we have $\hat\varphi\in\mathcal S(\mathbb R^n)$, and $p_k(\hat\varphi)\le C_k\,p_{k+n+1}(\varphi)$ for all $k$. The Fourier transforms of $D^\alpha\varphi$ and $x^\alpha\varphi$ are $\xi^\alpha\hat\varphi$ and $(-D)^\alpha\hat\varphi$.
\item[(d)] For $t>0$ the Fourier transform of $e^{-t|x|^2/2}$ is $(2\pi/t)^{n/2}\,e^{-|\xi|^2/(2t)}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) $\hat f$ is continuous by dominated convergence. For $h=\pi\xi/|\xi|^2$ we have $e^{-i\langle x-h,\xi\rangle}=-e^{-i\langle x,\xi\rangle}$. So
\[
\hat f(\xi)=\int e^{-i\langle x-h,\xi\rangle}f(x-h)\,dx=-\int e^{-i\langle x,\xi\rangle}(\tau_hf)(x)\,dx ,
\]
and therefore $2\hat f(\xi)=\int e^{-i\langle x,\xi\rangle}(f-\tau_hf)\,dx$. Since $h\to0$ for $|\xi|\to\infty$, this tends to $0$.

(b) The first two formulas follow from Fubini's theorem, the others from substitutions.

(c) We can differentiate \eqref{e:fourier} under the integral and integrate by parts. So $D^\alpha\hat\varphi$ is the Fourier transform of $(-x)^\alpha\varphi$, and
\[
\xi^\beta D^\alpha\hat\varphi(\xi)=\int e^{-i\langle x,\xi\rangle}D^\beta\bigl((-x)^\alpha\varphi(x)\bigr)dx .
\]
For $|\alpha|\le k$ and $|\beta|\le k$ the absolute value is at most $C\,p_{k+n+1}(\varphi)$ by \eqref{e:schwartzintegral}. This proves (c), because $(1+|\xi|)^k$ is at most a constant times the sum of the numbers $|\xi^\beta|$ with $|\beta|\le k$.

(d) It is enough to consider $n=1$. The function $g(x)=e^{-tx^2/2}$ satisfies $g'=-txg$. By (c) we get $i\xi\hat g=-it\hat g'$, that is, $\hat g'(\xi)=-(\xi/t)\,\hat g(\xi)$. So $\hat g(\xi)=\hat g(0)\,e^{-\xi^2/(2t)}$, and $\hat g(0)=\int e^{-tx^2/2}dx=(2\pi/t)^{1/2}$.
\end{proof}

\begin{theorem}[Fourier's inversion formula]\label{t:inversion}\tagat{02PG}\index{Fourier's inversion formula}\nobreak 
\begin{enumerate}
\item[(a)] The map $\varphi\mapsto\hat\varphi$ is a homeomorphism of $\mathcal S(\mathbb R^n)$ onto itself, and
\begin{equation}\label{e:inversion}
\varphi(x)=(2\pi)^{-n}\int e^{i\langle x,\xi\rangle}\hat\varphi(\xi)\,d\xi\qquad(\varphi\in\mathcal S(\mathbb R^n),\ x\in\mathbb R^n) .
\end{equation}
\item[(b)] Let $f\in L^1(\mathbb R^n)$. If $\hat f\in L^1(\mathbb R^n)$, then for almost every $x$ the formula \eqref{e:inversion} is true with $f$ in place of $\varphi$. So $f$ is almost everywhere equal to a continuous function. If $\hat f=0$, then $f=0$ almost everywhere.
\end{enumerate}
\end{theorem}

If \eqref{e:inversion} is true, then the Fourier transformation is injective on $\mathcal S(\mathbb R^n)$. It is also surjective, because the formula says that $\varphi$ is the Fourier transform of the function $(2\pi)^{-n}\hat\varphi(-\xi)$. The inverse map is continuous by the same formula. So for (a) it is enough to prove \eqref{e:inversion}.

\begin{proof}[First proof, by regularization]
Let $\gamma_\eps(x)=(2\pi\eps)^{-n/2}e^{-|x|^2/(2\eps)}$ for $\eps>0$. By Theorem~\ref{t:fourierrules}(b), (d) the Fourier transform of $\xi\mapsto(2\pi)^{-n}e^{i\langle x,\xi\rangle}e^{-\eps|\xi|^2/2}$ is the function $y\mapsto\gamma_\eps(x-y)$. So \eqref{e:transposition} gives for $f\in L^1(\mathbb R^n)$
\[
(2\pi)^{-n}\int e^{i\langle x,\xi\rangle}\hat f(\xi)\,e^{-\eps|\xi|^2/2}\,d\xi=\int f(y)\,\gamma_\eps(x-y)\,dy=(f*\gamma_\eps)(x) .
\]
For $\eps\to0$ the right side converges to $f$ in $L^1(\mathbb R^n)$ by Theorem~\ref{t:approximateidentity}(a). If $\hat f$ is integrable, then the left side converges for every $x$ to the integral in \eqref{e:inversion}. This proves (b). For $f=\varphi\in\mathcal S(\mathbb R^n)$ both sides of \eqref{e:inversion} are continuous, so they are equal for every $x$.
\end{proof}

\begin{proof}[Second proof of {\rm(a)}, by commutation]
Let $T:\mathcal S(\mathbb R^n)\to\mathcal S(\mathbb R^n)$ be a linear map with $T(x_j\varphi)=x_jT\varphi$ and $T(D_j\varphi)=D_jT\varphi$ for all $\varphi$ and $j$. We show that $T$ is a multiple of the identity. Let $y\in\mathbb R^n$ and $\varphi(y)=0$. Then $\varphi=\sum_j(x_j-y_j)\varphi_j$ with $\varphi_j\in\mathcal S(\mathbb R^n)$. We get such functions from a function $\chi\in C_c^\infty(\mathbb R^n)$ that is $1$ near $y$, if we set
\begin{multline*}
\varphi_j(x)=\chi(x)\int_0^1\partial_j\varphi(y+t(x-y))\,dt\\
+(1-\chi(x))\,(x_j-y_j)\,|x-y|^{-2}\,\varphi(x) .
\end{multline*}
So $T\varphi=\sum(x_j-y_j)T\varphi_j$ vanishes at $y$. Let $g(x)=e^{-|x|^2/2}$ and $c=(Tg)/g$. For every $\varphi$ the function $\varphi-\varphi(y)g(y)^{-1}g$ vanishes at $y$. Hence $T\varphi=c\varphi$ for all $\varphi$, and $0=D_jT\varphi-TD_j\varphi=(D_jc)\varphi$ for all $j$. So $c$ is constant.

Let $F$ be the Fourier transformation and $R\varphi(x)=\varphi(-x)$. By Theorem~\ref{t:fourierrules}(c) $F^2(x_j\varphi)=-x_jF^2\varphi$ and $F^2(D_j\varphi)=-D_jF^2\varphi$. So $T=RF^2$ commutes with $x_j$ and $D_j$, and it is a multiple of the identity. Since $Fg=(2\pi)^{n/2}g$, we have $RF^2=(2\pi)^n$. This is \eqref{e:inversion}.
\end{proof}

\begin{proof}[Third proof of {\rm(a)}, by Fourier series]
Both sides of \eqref{e:inversion} are continuous functions of $\varphi\in\mathcal S(\mathbb R^n)$ for every $x$. So we may assume that $\varphi\in C_c^\infty(\mathbb R^n)$. Let $L>0$ be so large that $x$ and the support of $\varphi$ are contained in the cube $(-\pi L,\pi L)^n$. In this cube $\varphi$ agrees with a smooth function that has the period $2\pi L$ in every variable. This function is the sum of its Fourier series by Theorem~\ref{t:smoothseries}, whose proof does not use the inversion formula. The coefficients of the series are $(2\pi L)^{-n}\int e^{-i\langle y,\nu\rangle/L}\varphi(y)\,dy$, and so
\[
\varphi(x)=(2\pi L)^{-n}\sum_{\nu\in\mathbb Z^n}\hat\varphi(\nu/L)\,e^{i\langle x,\nu\rangle/L} .
\]
This is $(2\pi)^{-n}\sum_\nu L^{-n}G(\nu/L)$ with $G(\xi)=e^{i\langle x,\xi\rangle}\hat\varphi(\xi)$. These sums are Riemann sums for the integral of $G$. Since $|G(\xi)|+|\nabla G(\xi)|\le C(1+|\xi|)^{-n-1}$, they converge to it for $L\to\infty$.
\end{proof}

In Theorem~\ref{t:hermite} we get a fourth proof from the Hermite functions. The second proof uses no limit, and it does not assume that $T$ is continuous. It also shows that the rules in Theorem~\ref{t:fourierrules}(c) determine the Fourier transformation up to a factor: if $S:\mathcal S(\mathbb R^n)\to\mathcal S(\mathbb R^n)$ is linear with $S(D_j\varphi)=\xi_jS\varphi$ and $S(x_j\varphi)=-D_jS\varphi$ for all $j$, then $F^{-1}S$ commutes with $x_j$ and $D_j$, and so $S\varphi=c\hat\varphi$ with a number $c$.

By Theorems \ref{t:fourierrules}(a) and \ref{t:inversion}(b) the Fourier transformation is an injective map from $L^1(\mathbb R^n)$ to the space $C_0(\mathbb R^n)$ of the continuous functions that tend to $0$ at infinity. The image is dense, because it contains $\mathcal S(\mathbb R^n)$. But it is not the whole space. For otherwise there would be a number $C$ with $\|f\|_{L^1}\le C\sup|\hat f|$ for all $f$, by the open mapping theorem. For $s\in\mathbb R$ let $f_s(x)=e^{-(1+is)|x|^2/2}$. Then $\|f_s\|_{L^1}=(2\pi)^{n/2}$. Both sides of the formula in Theorem~\ref{t:fourierrules}(d) are holomorphic functions of $t$ for $\operatorname{Re}t>0$, so it is also true for $t=1+is$, with the branch of $t^{-n/2}$ that is positive for $t>0$. Hence $\sup|\hat f_s|=(2\pi)^{n/2}(1+s^2)^{-n/4}$, and this tends to $0$ for $s\to\infty$.

\subsection*{Square integrable functions}

\begin{theorem}[Plancherel]\label{t:plancherel}\tagat{0EVC}\index{Plancherel's theorem}\nobreak 
\begin{enumerate}
\item[(a)] For $\varphi,\psi\in\mathcal S(\mathbb R^n)$ we have
\begin{equation}\label{e:parseval}
\int\varphi\,\overline\psi\,dx=(2\pi)^{-n}\int\hat\varphi\,\overline{\hat\psi}\,d\xi,\qquad\widehat{\varphi\psi}=(2\pi)^{-n}\,\hat\varphi*\hat\psi .
\end{equation}
\item[(b)] There is exactly one continuous linear map from $L^2(\mathbb R^n)$ to itself that agrees with the Fourier transformation on $\mathcal S(\mathbb R^n)$. We also denote it by $f\mapsto\hat f$. The map $f\mapsto(2\pi)^{-n/2}\hat f$ is unitary. For $f\in L^1(\mathbb R^n)\cap L^2(\mathbb R^n)$ the function $\hat f$ is given by \eqref{e:fourier}. For all $f\in L^2(\mathbb R^n)$ we have
\begin{gather*}
\hat f(\xi)=\lim_{R\to\infty}\int_{|x|<R}e^{-i\langle x,\xi\rangle}f(x)\,dx,\\
f(x)=\lim_{R\to\infty}(2\pi)^{-n}\int_{|\xi|<R}e^{i\langle x,\xi\rangle}\hat f(\xi)\,d\xi ,
\end{gather*}
where the limits are limits in $L^2(\mathbb R^n)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By \eqref{e:inversion} the Fourier transform of $\overline{\hat\psi}$ is $(2\pi)^n\,\overline\psi$. So the first formula follows from \eqref{e:transposition}. If we apply the Fourier transformation to $\hat\varphi*\hat\psi$, then we get $(2\pi)^{2n}\varphi(-x)\psi(-x)$. This is also the Fourier transform of $(2\pi)^n\,\widehat{\varphi\psi}$, and the Fourier transformation is injective.

(b) By (a) the map $\varphi\mapsto(2\pi)^{-n/2}\hat\varphi$ preserves the norm of $L^2(\mathbb R^n)$. It maps the dense subspace $\mathcal S(\mathbb R^n)$ onto itself. So it has exactly one continuous extension to $L^2(\mathbb R^n)$, and this extension is unitary. For $f\in L^1(\mathbb R^n)\cap L^2(\mathbb R^n)$ there are functions $\varphi_j\in C_c^\infty(\mathbb R^n)$ that converge to $f$ in $L^1(\mathbb R^n)$ and in $L^2(\mathbb R^n)$. Then $\hat\varphi_j$ converges uniformly to the function \eqref{e:fourier}, and in $L^2(\mathbb R^n)$ to the image of $f$ under the extension. So the two are equal almost everywhere. For $f\in L^2(\mathbb R^n)$ we apply this to the functions that are equal to $f$ for $|x|<R$ and $0$ elsewhere. The second limit follows in the same way, because $f(-x)$ is the Fourier transform of $(2\pi)^{-n}\hat f$.
\end{proof}

A function in $L^p(\mathbb R^n)$ with $1\le p\le2$ is the sum of a function in $L^1(\mathbb R^n)$ and a function in $L^2(\mathbb R^n)$. So its Fourier transform is defined as a sum of a function in $C_0(\mathbb R^n)$ and one in $L^2(\mathbb R^n)$. By Theorem~\ref{t:hausdorffyoung} it belongs to $L^{p'}(\mathbb R^n)$.

The Fourier transform is also defined for functions with values in a complex Banach space $B$. Let $\mathcal S(\mathbb R^n;B)$ be the space of the smooth functions $\varphi:\mathbb R^n\to B$ for which all norms $\sup_x(1+|x|)^k\|\partial^\alpha\varphi(x)\|$ are finite. The rules of Theorem~\ref{t:fourierrules}(c) and the inversion formula remain true in this space, as we see if we apply an arbitrary continuous linear form on $B$ to both sides. If $B$ is a Hilbert space, then
\[
\int\|\varphi(x)\|^2dx=(2\pi)^{-n}\int\|\hat\varphi(\xi)\|^2d\xi\qquad(\varphi\in\mathcal S(\mathbb R^n;B)) .
\]
For the values of $\varphi$ lie in a separable closed subspace, and we can add the formulas \eqref{e:parseval} for the components of $\varphi$ with respect to an orthonormal basis of this subspace. So $f\mapsto(2\pi)^{-n/2}\hat f$ is a unitary map of $L^2(\mathbb R^n;B)$ onto itself. For other Banach spaces this can be false. By a theorem of Kwapie\'n the Fourier transformation is bounded for the norm of $L^2(\mathbb R^n;B)$ only if $B$ is isomorphic to a Hilbert space \cite{Kwa72}. For example, let $n=1$ and $B=C_0(\mathbb R)$. The function $\varphi_R(x)=\chi(x/R)\,e^{ix\,\cdot\,}\chi$ with $\chi\in C_c^\infty((-1,1))$, $\chi(0)=1$, has a norm of the size $R^{1/2}$ in $L^2(\mathbb R;B)$. But $\hat\varphi_R(\xi)$ is the function $t\mapsto R\hat\chi(R(\xi-t))\chi(t)$. If $\hat\chi(0)\ne0$, then its norm in $B$ is at least $cR$ for $|\xi|\le c$, and the norm of $\hat\varphi_R$ in $L^2(\mathbb R;B)$ is at least $c'R$.

\begin{theorem}\label{t:fouriersobolev}\tagat{0K6J}\nobreak 
Let $k\ge0$ be an integer. A function $f\in L^2(\mathbb R^n)$ belongs to $W^{k,2}(\mathbb R^n)$ if and only if $|\xi|^k\hat f(\xi)$ is square integrable. Then the Fourier transform of $D^\alpha f$ is $\xi^\alpha\hat f$ for $|\alpha|\le k$. If $k>n/2$, then $\hat f$ is integrable, $f$ is almost everywhere equal to a function in $C_0(\mathbb R^n)$, and
\[
\|f\|_{L^\infty}\le(2\pi)^{-n}\int|\hat f|\,d\xi\le C\Bigl(\sum_{|\alpha|\le k}\|D^\alpha f\|_{L^2}^2\Bigr)^{1/2} ,
\]
where $C$ depends only on $n$ and $k$.
\end{theorem}

\begin{proof}
For $f,g\in L^2(\mathbb R^n)$ we have $D^\alpha f=g$ in the sense of distributions if and only if $\int f\,\overline{D^\alpha\varphi}\,dx=\int g\,\overline\varphi\,dx$ for all $\varphi\in C_c^\infty(\mathbb R^n)$. By \eqref{e:parseval} and Theorem~\ref{t:fourierrules}(c) this means that
\begin{equation}\label{e:weakfourier}
\int\hat f\,\xi^\alpha\,\overline{\hat\varphi}\,d\xi=\int\hat g\,\overline{\hat\varphi}\,d\xi
\end{equation}
for all $\varphi\in C_c^\infty(\mathbb R^n)$. Since $C_c^\infty(\mathbb R^n)$ is dense in $\mathcal S(\mathbb R^n)$, this is then true for all $\varphi\in\mathcal S(\mathbb R^n)$, and $\hat\varphi$ can be any function in $\mathcal S(\mathbb R^n)$. So \eqref{e:weakfourier} is equivalent to $\hat g=\xi^\alpha\hat f$ almost everywhere. Hence $D^\alpha f\in L^2(\mathbb R^n)$ if and only if $\xi^\alpha\hat f\in L^2(\mathbb R^n)$. This proves the first two statements, because there are positive numbers $c$ and $c'$ with
\[
c\,(1+|\xi|^2)^k\le\sum_{|\alpha|\le k}|\xi^\alpha|^2\le c'\,(1+|\xi|^2)^k .
\]
If $k>n/2$, then $(1+|\xi|^2)^{-k}$ is integrable. By the inequality of Cauchy and Schwarz
\[
\int|\hat f|\,d\xi\le\Bigl(\int(1+|\xi|^2)^{-k}d\xi\Bigr)^{1/2}\Bigl(\int(1+|\xi|^2)^k|\hat f|^2d\xi\Bigr)^{1/2} .
\]
By Theorem~\ref{t:plancherel}(b) the function $f$ is almost everywhere equal to the inverse Fourier integral of $\hat f$, which belongs to $C_0(\mathbb R^n)$ by Theorem~\ref{t:fourierrules}(a).
\end{proof}

\begin{theorem}\label{t:l2multipliers}\tagat{0K6K}\nobreak 
Let $m\in L^\infty(\mathbb R^n)$. There is exactly one bounded operator $T$ on $L^2(\mathbb R^n)$ with $\widehat{Tf}=m\hat f$ for all $f\in L^2(\mathbb R^n)$. It commutes with all translations $\tau_h$, and its norm is $\|m\|_{L^\infty}$. Conversely, every bounded operator on $L^2(\mathbb R^n)$ that commutes with all translations has this form, with exactly one $m\in L^\infty(\mathbb R^n)$.
\end{theorem}

\begin{proof}
The multiplication by $m$ on $L^2(\mathbb R^n)$ has the norm $\|m\|_{L^\infty}$, and it commutes with the multiplication by $e^{-i\langle h,\xi\rangle}$. So the first part follows from Theorem~\ref{t:plancherel}(b).

Let $T$ be a bounded operator that commutes with all $\tau_h$, and let $S$ be the operator with $S\hat f=\widehat{Tf}$. It has the norm $\|T\|$, and it commutes with the multiplication by $e^{i\langle h,\xi\rangle}$ for all $h\in\mathbb R^n$. Let $\psi\in\mathcal S(\mathbb R^n)$ and $g\in L^2(\mathbb R^n)$. By \eqref{e:inversion}
\[
\psi g=(2\pi)^{-n}\int\hat\psi(h)\,e^{i\langle h,\,\cdot\,\rangle}g\,dh .
\]
This is an integral of a continuous function of $h$ with values in $L^2(\mathbb R^n)$, and it converges absolutely. We apply $S$ and get $S(\psi g)=\psi\,Sg$. Now let $g(\xi)=e^{-|\xi|^2/2}$ and $m=(Sg)/g$. For $\varphi\in C_c^\infty(\mathbb R^n)$ we take $\psi=\varphi/g$. So $S\varphi=m\varphi$, and
\[
\int(\|T\|^2-|m|^2)\,|\varphi|^2\,d\xi\ge0\qquad(\varphi\in C_c^\infty(\mathbb R^n)) .
\]
Hence $|m|\le\|T\|$ almost everywhere. Since $C_c^\infty(\mathbb R^n)$ is dense in $L^2(\mathbb R^n)$, we have $Sf=mf$ for all $f\in L^2(\mathbb R^n)$. The function $m$ is determined by $T$, because $m=(Sg)/g$.
\end{proof}

For example, $m(\xi)=-i\operatorname{sgn}\xi$ on $\mathbb R$ defines the \emph{Hilbert transformation}\index{Hilbert transformation} $H$. It is unitary, and $H^2=-1$. The operators $\partial_j\partial_k$ on $W^{2,2}(\mathbb R^n)$ can be written as $T\Delta$, where $T$ belongs to $m(\xi)=\xi_j\xi_k/|\xi|^2$. Since $|m|\le1$, we get $\|\partial_j\partial_kf\|_{L^2}\le\|\Delta f\|_{L^2}$ for all $f\in W^{2,2}(\mathbb R^n)$. Here it is enough to assume that $f$ and $\Delta f$ belong to $L^2(\mathbb R^n)$. For then $|\xi|^2\hat f$ is square integrable by the proof of Theorem~\ref{t:fouriersobolev}, and so $f\in W^{2,2}(\mathbb R^n)$.

\subsection*{Notes}

Schwartz introduced the space $\mathcal S(\mathbb R^n)$ in \cite[\S3--4]{Sch48} and showed that the Fourier transformation is an isomorphism of this space. There the inversion formula is taken for granted. If we add a point at infinity to $\mathbb R^n$, then we get a sphere, and the elements of $\mathcal S(\mathbb R^n)$ are the restrictions of the smooth functions on this sphere that vanish to infinite order at the added point. Schwartz uses this sphere to explain the dual space. Proposition~\ref{p:schwartzspace}(d) is a variant of this, which Mityagin \cite[\S7]{Mit61} uses for $n=1$ with $\frac2\pi\arctan x$ in place of $\kappa(x)$. The first proof of Theorem~\ref{t:inversion} is the usual one, and the second one is H\"ormander's \cite[Lemma~7.1.4 and Theorem~7.1.5]{HorI}. The characterization of the exponential functions in the introduction is also taken from his book \cite[pp.~159, 160]{HorI}. Theorem~\ref{t:plancherel} is due to Plancherel \cite{Pla10}.

\section{Tempered distributions}\label{s:tempered}

For integrable functions $f$ and $g$ the integrals of $\hat f\,g$ and of $f\,\hat g$ are equal by Theorem~\ref{t:fourierrules}(b). So the Fourier transform of a distribution $u$ should be the distribution $\varphi\mapsto u(\hat\varphi)$. But if $\varphi$ is a test function different from $0$, then the support of $\hat\varphi$ is not compact. So we need distributions that can be applied to all functions in $\mathcal S(\mathbb R^n)$. They are called tempered. In this section we show that a distribution is tempered if and only if it is a derivative of a continuous function that grows at most like a power of $|x|$. Then we extend the Fourier transformation to these distributions, and we compute the Fourier transforms of polynomials, of the Heaviside function, of the measures on linear subspaces and of the functions $e^{-\langle Ax,x\rangle/2}$. In the last part we determine which functions and distributions can be multiplied or convolved with all tempered distributions. The Fourier transformation exchanges the two classes.

\subsection*{Growth at infinity}

A \emph{tempered distribution}\index{tempered distribution} on $\mathbb R^n$ is a continuous linear form on $\mathcal S(\mathbb R^n)$, that is, a linear form $u$ for which there are numbers $C$ and $k$ with
\begin{equation}\label{e:tempered}
|u(\varphi)|\le C\,p_k(\varphi)\qquad(\varphi\in\mathcal S(\mathbb R^n)) .
\end{equation}
The norms $p_k$ are defined in \hyperref[s:schwartzspace]{Section~5.1}. The restriction of $u$ to $C_c^\infty(\mathbb R^n)$ is a distribution, and it determines $u$ by Proposition~\ref{p:schwartzspace}(a). So the space $\mathcal S'(\mathbb R^n)$ of tempered distributions is a subspace of $\mathcal D'(\mathbb R^n)$. It consists of the distributions that satisfy \eqref{e:tempered} for all $\varphi\in C_c^\infty(\mathbb R^n)$. Let $u_1,u_2,\dots$ be tempered distributions such that $u(\varphi)=\lim u_j(\varphi)$ exists for every $\varphi\in\mathcal S(\mathbb R^n)$. By the theorem of Banach and Steinhaus \eqref{e:tempered} is true for all $u_j$ with the same $C$ and $k$. So $u$ is tempered. We say that $u_j\to u$ in $\mathcal S'(\mathbb R^n)$. The convergence is then uniform on every bounded subset of $\mathcal S(\mathbb R^n)$, because these sets are relatively compact.

Let $\kappa$ be the diffeomorphism from $\mathbb R^n$ onto the interior $Q^\circ$ of the cube $Q=[-1,1]^n$ in Proposition~\ref{p:schwartzspace}(d).

\begin{theorem}\label{t:tempered}\tagat{0K6L}\nobreak 
For a distribution $u$ on $\mathbb R^n$ the following conditions are equivalent.
\begin{enumerate}
\item[(a)] $u$ is tempered.
\item[(b)] The distribution $\psi\mapsto u(\psi\circ\kappa)$ on $Q^\circ$ is the restriction of a distribution on $\mathbb R^n$.
\item[(c)] There are a continuous function $f$ on $\mathbb R^n$, a multi-index $\beta$ and numbers $C$ and $N$ with $u=\partial^\beta f$ and $|f(x)|\le C(1+|x|)^N$.
\item[(d)] For every $\varphi\in C_c^\infty(\mathbb R^n)$ there are $C$ and $N$ with $|(u*\varphi)(x)|\le C(1+|x|)^N$.
\end{enumerate}
\end{theorem}

\begin{proof}
By Theorem~\ref{t:extendible} condition (b) means that there are $C$ and $k$ with $|u(\psi\circ\kappa)|\le C\|\psi\|_k$ for all $\psi\in C_c^\infty(Q^\circ)$. By Proposition~\ref{p:schwartzspace}(d) this is equivalent to \eqref{e:tempered} for $\varphi\in C_c^\infty(\mathbb R^n)$.

Let (a) hold. For $g\in C_c^\infty(\mathbb R^n)$ we have $\sup|g|\le\int|\partial_1\cdots\partial_ng|\,dx$. We apply this to $g=w\,\partial^\alpha\varphi$ with $w(x)=(1+|x|^2)^{k/2}$. All derivatives of $w$ are at most a constant times $w$. So from \eqref{e:tempered} we get
\[
|u(\varphi)|\le C'\sum_{|\alpha|\le k+n}\int w(x)\,|\partial^\alpha\varphi(x)|\,dx\qquad(\varphi\in C_c^\infty(\mathbb R^n)) .
\]
By the theorem of Hahn and Banach and the duality of $L^1$ and $L^\infty$ there are measurable functions $h_\alpha$ with $|h_\alpha|\le C'w$ such that $u$ is the sum of the distributions $\partial^\alpha h_\alpha$ with $|\alpha|\le k+n$. For a function $h$ with $|h(x)|\le C(1+|x|)^N$ let $I_jh(x)$ be the integral of $h$ with respect to the variable $x_j$ from $0$ to $x_j$. Then $\partial_jI_jh=h$ and $|I_jh(x)|\le C(1+|x|)^{N+1}$. The function $I_1\cdots I_nh$ is continuous. Let $\beta=(k+n+1,\dots,k+n+1)$. All components of $\beta-\alpha$ are at least $1$ for $|\alpha|\le k+n$. So $h_\alpha=\partial^{\beta-\alpha}f_\alpha$ with a continuous function $f_\alpha$ of polynomial growth. This proves (c) with $f=\sum f_\alpha$.

If (c) holds, then $(u*\varphi)(x)=\int f(x-y)\,\partial^\beta\varphi(y)\,dy$ satisfies (d).

Let (d) hold. We choose $\chi\in C_c^\infty(\mathbb R^n)$ with $\sum_{\nu\in\mathbb Z^n}\chi(x-\nu)=1$ for all $x$, and we choose a compact set $K$ that contains $-\operatorname{supp}\chi$. The Fr\'echet space $C_c^\infty(K)$ is the union of the closed, convex and symmetric sets
\[
A_N=\{\psi\in C_c^\infty(K):|(u*\psi)(x)|\le N(1+|x|)^N\text{ for all }x\}\qquad(N=1,2,\dots) .
\]
By Baire's theorem some $A_N$ has an interior point. Then $A_N$ contains a neighbourhood of $0$. So there are numbers $C$, $N$ and $k$ with
\begin{equation}\label{e:temperedbaire}
|(u*\psi)(x)|\le C(1+|x|)^N\|\psi\|_k\qquad(\psi\in C_c^\infty(K),\ x\in\mathbb R^n) .
\end{equation}
Let $\varphi\in C_c^\infty(\mathbb R^n)$ and $\psi_\nu(y)=\chi(-y)\varphi(\nu-y)$. Then $\psi_\nu\in C_c^\infty(K)$ and $u(\chi(\,\cdot\,-\nu)\varphi)=(u*\psi_\nu)(\nu)$. On the support of $\chi(\,\cdot\,-\nu)$ the numbers $1+|x|$ and $1+|\nu|$ are comparable. So with $m=k+N+n+1$ we have $\|\psi_\nu\|_k\le C'(1+|\nu|)^{-N-n-1}p_m(\varphi)$, and
\[
|u(\varphi)|\le\sum_\nu|(u*\psi_\nu)(\nu)|\le CC'\sum_\nu(1+|\nu|)^{-n-1}\,p_m(\varphi) . \qedhere
\]
\end{proof}

By (c) all derivatives of tempered distributions are tempered, and so are tensor products of tempered distributions. If $\varphi\in\mathcal S(\mathbb R^n)$ vanishes near the support of a tempered distribution $u$, then $u(\varphi)=0$, even if the support of $\varphi$ is not compact. For $u(\chi(x/R)\varphi)=0$ for all $R$, and we can use Proposition~\ref{p:schwartzspace}(a).

\begin{example}\label{x:temperedgrowth}\tagat{0K6M}\nobreak 
(1) Distributions with compact support and functions in $L^p(\mathbb R^n)$, $1\le p\le\infty$, are tempered. More generally, a measure $\mu$ is tempered if $\int(1+|x|)^{-N}\,d|\mu|$ is finite for some $N$. For positive measures this condition is also necessary. For let $\mu\ge0$ be tempered, and let $\varphi\in C_c^\infty(\mathbb R^n)$ with $\varphi\ge0$ and $\varphi(y)\ge1$ for $|y|\le1$. The measure of the ball with the centre $x$ and the radius $1$ is at most $(\mu*\varphi)(x)$. By Theorem~\ref{t:tempered}(d) this is at most $C(1+|x|)^N$. The ball $|x|\le R$ with $R\ge1$ is covered by at most $C'R^n$ balls of radius $1$ whose centres it contains. So its measure is at most $C''R^{N+n}$, and the integral of $(1+|x|)^{-N-n-1}$ is finite.

(2) For $a\in\mathbb C^n$ the function $e^{\langle x,a\rangle}$ is tempered if and only if $\operatorname{Re}a=0$. For the convolution with $\varphi$ is $e^{\langle x,a\rangle}\int e^{-\langle y,a\rangle}\varphi(y)\,dy$, and we can choose $\varphi$ such that the integral is not $0$.

(3) A tempered function can grow rapidly if it oscillates. For example, $e^x\cos(e^x)$ is the derivative of $\sin(e^x)$. More generally, let $a,b\in\mathbb R$ and $b>0$. The function $f_a(x)=e^{ax}\exp(ie^{bx})$ on $\mathbb R$ is tempered if and only if $a\ge0$. For $a<0$ there is no oscillation for $x\to-\infty$, since $f_a(x)e^{-ax}\to1$, and (d) is not satisfied. Let $\chi$ be a smooth function with $\chi(x)=0$ for $x\le0$ and $\chi(x)=1$ for $x\ge1$. For all $c\in\mathbb R$ we have
\[
ib\,\chi f_c=(\chi f_{c-b})'-\chi'f_{c-b}-(c-b)\,\chi f_{c-b} .
\]
Since $\chi f_c$ is bounded for $c\le0$, it follows that $\chi f_c$ is tempered for all $c$. If $a\ge0$, then $(1-\chi)f_a$ is bounded, and so $f_a$ is tempered.

(4) The function $f(x)=e^{x^2}\exp(ie^x)$ on $\mathbb R$ is not tempered. For let $\psi\in C_c^\infty(\mathbb R)$ be nonnegative and different from $0$, and let $\varphi_t(x)=\psi(x-t)\exp(-ie^x)$. For $t\to\infty$ the norms $p_k(\varphi_t)$ grow at most like $t^ke^{kt}$, but $\int f\varphi_t\,dx=\int e^{(x+t)^2}\psi(x)\,dx$ grows faster than every $e^{kt}$. On the other hand, $e^{x^2}\exp(ie^{x^2})$ is tempered. For it is the derivative of $\exp(ie^{x^2})$ multiplied by $1/(2ix)$, and for $|x|\ge1$ this factor is bounded with all its derivatives.
\end{example}

\subsection*{The Fourier transformation}

For $u\in\mathcal S'(\mathbb R^n)$ we define the Fourier transform $\hat u$ by
\begin{equation}\label{e:temperedfourier}
\hat u(\varphi)=u(\hat\varphi)\qquad(\varphi\in\mathcal S(\mathbb R^n)) .
\end{equation}
Let $\check u(\varphi)=u(\check\varphi)$ with $\check\varphi(x)=\varphi(-x)$. For an invertible real matrix $A$ let $u\circ A$ be the distribution $\varphi\mapsto|\det A|^{-1}u(\varphi\circ A^{-1})$. If $u$ is a function, then this is the function $u(Ax)$.

\begin{theorem}\label{t:temperedfourier}\tagat{02XS}\index{Fourier transform!of a tempered distribution}\nobreak 
\begin{enumerate}
\item[(a)] The map $u\mapsto\hat u$ is an isomorphism of $\mathcal S'(\mathbb R^n)$ onto itself, for the weak and for the strong topology. The Fourier transform of $\hat u$ is $(2\pi)^n\check u$. For $u\in L^1(\mathbb R^n)$ and for $u\in L^2(\mathbb R^n)$ the definition agrees with the one in \hyperref[s:schwartzspace]{Section~5.1}.
\item[(b)] For $u\in\mathcal S'(\mathbb R^n)$ and $h,\eta\in\mathbb R^n$ the Fourier transforms of $D^\alpha u$, $x^\alpha u$, $\tau_hu$ and $e^{i\langle x,\eta\rangle}u$ are $\xi^\alpha\hat u$, $(-D)^\alpha\hat u$, $e^{-i\langle h,\xi\rangle}\hat u$ and $\tau_\eta\hat u$. For an invertible real matrix $A$ the Fourier transform of $u\circ A$ is $|\det A|^{-1}\,\hat u\circ{}^tA^{-1}$. If $v\in\mathcal S'(\mathbb R^m)$, then the Fourier transform of $u\otimes v$ is $\hat u\otimes\hat v$.
\item[(c)] If the support of $u$ is compact, then $\hat u$ is the smooth function $\hat u(\xi)=u(e^{-i\langle\,\cdot\,,\xi\rangle})$. If the order of $u$ is at most $k$, then for every $\alpha$ there is a number $C$ with $|\partial^\alpha\hat u(\xi)|\le C(1+|\xi|)^k$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By Theorem~\ref{t:inversion} the map $\varphi\mapsto\hat\varphi$ is a homeomorphism of $\mathcal S(\mathbb R^n)$. So it maps the bounded sets of this space onto the bounded sets, and its transposed map is an isomorphism for both topologies. The formula for the Fourier transform of $\hat u$ follows from the formula for $\varphi$. For $u\in L^1(\mathbb R^n)$ the definitions agree by Theorem~\ref{t:fourierrules}(b). For $u\in L^2(\mathbb R^n)$ we choose functions $u_j\in\mathcal S(\mathbb R^n)$ that converge to $u$ in $L^2(\mathbb R^n)$. They converge in $\mathcal S'(\mathbb R^n)$ too, and so do their Fourier transforms.

(b) The first statements follow from the rules for $\varphi$ in Theorem~\ref{t:fourierrules}, since all these operations are transposed to operations of the same kind. For example, $\widehat{D^\alpha u}(\varphi)=u((-D)^\alpha\hat\varphi)=u(\widehat{\xi^\alpha\varphi})=(\xi^\alpha\hat u)(\varphi)$. The formula for $u\otimes v$ is true for the products $\varphi\otimes\psi$, and their linear combinations are dense in $C_c^\infty(\mathbb R^{n+m})$ and in $\mathcal S(\mathbb R^{n+m})$.

(c) Let $\varphi,\chi\in C_c^\infty(\mathbb R^n)$, where $\chi=1$ near $\operatorname{supp}u$. By Theorem~\ref{t:tensorproduct}(a), applied to the function $\chi(x)\varphi(\xi)e^{-i\langle x,\xi\rangle}$,
\[
\hat u(\varphi)=u\Bigl(\int\varphi(\xi)\,e^{-i\langle\,\cdot\,,\xi\rangle}d\xi\Bigr)=\int\varphi(\xi)\,u(e^{-i\langle\,\cdot\,,\xi\rangle})\,d\xi .
\]
The function $u(e^{-i\langle\,\cdot\,,\xi\rangle})$ is smooth, and its derivatives are $u((-ix)^\alpha e^{-i\langle x,\xi\rangle})$. So the estimate follows from Theorem~\ref{t:compactsupport}(a).
\end{proof}

We can also apply the Fourier transformation in some of the variables only.

\begin{corollary}\label{c:partialfourier}\tagat{02HU}\nobreak 
For $\varphi\in\mathcal S(\mathbb R^p\times\mathbb R^q)$ let $F_1\varphi(\xi,y)=\int e^{-i\langle x,\xi\rangle}\varphi(x,y)\,dx$.
\begin{enumerate}
\item[(a)] $F_1$ is a homeomorphism of $\mathcal S(\mathbb R^{p+q})$ onto itself. By $(F_1u)(\varphi)=u(F_1\varphi)$ it extends to an isomorphism of $\mathcal S'(\mathbb R^{p+q})$ onto itself, for the weak and for the strong topology.
\item[(b)] On both spaces $F_1D_{x_j}=\xi_jF_1$ and $F_1x_j=-D_{\xi_j}F_1$, and $F_1$ commutes with $y_k$ and $D_{y_k}$. For $u\in\mathcal S'(\mathbb R^p)$ and $v\in\mathcal S'(\mathbb R^q)$ we have $F_1(u\otimes v)=\hat u\otimes v$.
\item[(c)] If $F_2$ is the corresponding transformation in the variable $y$, then $F_1F_2=F_2F_1$ is the Fourier transformation on $\mathbb R^{p+q}$.
\item[(d)] $(2\pi)^{-p/2}F_1$ is a unitary map of $L^2(\mathbb R^{p+q})$ onto itself.
\end{enumerate}
\end{corollary}

\begin{proof}
For $\varphi\in\mathcal S(\mathbb R^{p+q})$ the function $F_1\varphi$ is smooth, and the rules in (b) follow by differentiation under the integral and by integration by parts. So $\xi^\beta y^\gamma D_\xi^{\beta'}D_y^{\gamma'}F_1\varphi$ is $F_1\psi$ with a function $\psi\in\mathcal S(\mathbb R^{p+q})$ that depends continuously on $\varphi$, and $|F_1\psi(\xi,y)|\le\int|\psi(x,y)|\,dx$. This shows that $F_1$ is a continuous map from $\mathcal S(\mathbb R^{p+q})$ to itself. By the inversion formula for fixed $y$ the inverse map has the same form with $i$ in place of $-i$ and with the factor $(2\pi)^{-p}$. So $F_1$ is a homeomorphism, and the transposed map is an isomorphism of $\mathcal S'(\mathbb R^{p+q})$. By Fubini's theorem $\int(F_1\varphi)\psi\,dx\,dy=\int\varphi\,F_1\psi\,dx\,dy$; so the two definitions agree for functions. The rules for distributions follow by transposition, and the formula for $u\otimes v$ is true at the functions $\varphi\otimes\psi$, whose linear combinations are dense. (c) is Fubini's theorem. Finally we integrate Parseval's formula for the functions $\varphi(\,\cdot\,,y)$ with respect to $y$ and get (d) as in Theorem~\ref{t:plancherel}.
\end{proof}

\begin{example}\label{x:transforms}\tagat{0K6N}\nobreak 
(1) The Fourier transform of $D^\alpha\delta$ is $\xi^\alpha$. So the Fourier transform of $x^\alpha$ is $(2\pi)^n(-D)^\alpha\delta$, and that of $e^{i\langle x,\eta\rangle}$ is $(2\pi)^n\delta_\eta$. By Theorem~\ref{t:pointsupport} a tempered distribution $u$ is a polynomial if and only if $\operatorname{supp}\hat u\subseteq\{0\}$.

(2) Let $H$ be the characteristic function of $(0,\infty)$. For $\eps\to0$ the functions $e^{-\eps x}H(x)$ converge to $H$ in $\mathcal S'(\mathbb R)$. Their Fourier transforms are $1/(\eps+i\xi)=-i/(\xi-i\eps)$. By Example~\ref{x:limits}(4) we get
\[
\hat H=\pi\delta-i\,{\rm p.v.}\frac1\xi,\qquad\widehat{\operatorname{sgn}}=-2i\,{\rm p.v.}\frac1\xi ,
\]
where ${\rm p.v.}$ denotes the principal value. By Theorem~\ref{t:temperedfourier}(a) the Fourier transform of the principal value of $1/x$ is $-i\pi\operatorname{sgn}\xi$. So by Theorem~\ref{t:multipliers}(c) the Hilbert transform of $\varphi\in\mathcal S(\mathbb R)$ in \hyperref[s:schwartzspace]{Section~5.1} is the convolution of $\varphi$ with the principal value of $1/(\pi x)$.

(3) Let $V$ be a linear subspace of $\mathbb R^n$, let $V^\perp$ be its orthogonal complement, and let $\lambda_V$ and $\lambda_{V^\perp}$ be the Lebesgue measures on them, considered as measures on $\mathbb R^n$. The Fourier transform of $\lambda_V$ is $(2\pi)^{\dim V}\lambda_{V^\perp}$. For $V=\mathbb R^k\times\{0\}$ we have $\lambda_V=1\otimes\delta$, and the formula follows from (1). The general case follows by an orthogonal transformation.
\end{example}

\begin{proposition}\label{p:liouville}\tagat{0K6O}\index{Liouville's theorem}\nobreak 
Let $P$ be a polynomial on $\mathbb R^n$ with complex coefficients.
\begin{enumerate}
\item[(a)] If $P(\xi)\ne0$ for all $\xi\in\mathbb R^n$, then $u=0$ is the only tempered distribution with $P(D)u=0$.
\item[(b)] If $P(\xi)\ne0$ for all $\xi\in\mathbb R^n\setminus\{0\}$, then every tempered distribution $u$ with $P(D)u=0$ is a polynomial. In particular, every tempered harmonic function is a polynomial, and every bounded harmonic function on $\mathbb R^n$ is constant.
\end{enumerate}
\end{proposition}

\begin{proof}
We have $P(\xi)\hat u=0$. So the support of $\hat u$ is contained in the set of the real zeros of $P$, and (b) follows from Example~\ref{x:transforms}(1).
\end{proof}

If $P$ has a real zero $\eta\ne0$, then $e^{i\langle x,\eta\rangle}$ is a bounded solution that is not a polynomial.

\subsection*{Gaussian functions}

Let $\mathcal A$ be the set of the symmetric complex $n\times n$-matrices $A$ with $\det A\ne0$ for which $\operatorname{Re}A$ is positive semidefinite. If $\operatorname{Re}A$ is positive definite, then $\det A\ne0$, because $\operatorname{Re}\langle Az,\bar z\rangle>0$ for $z\in\mathbb C^n\setminus\{0\}$. These matrices form a convex set $\mathcal A_+$. So there is exactly one continuous function on $\mathcal A_+$ whose square is $1/\det A$ and that is positive for real $A$. It has a continuous extension to $\mathcal A$. For if $A_0\in\mathcal A$, then $\det A\ne0$ in a ball around $A_0$, and the intersection of this ball with $\mathcal A_+$ is convex. We write $(\det A)^{-1/2}$ for this function on $\mathcal A$.

\begin{theorem}\label{t:gaussians}\tagat{03YH}\nobreak 
For $A\in\mathcal A$ the function $e^{-\langle Ax,x\rangle/2}$ is a bounded function on $\mathbb R^n$, and its Fourier transform is
\[
(2\pi)^{n/2}\,(\det A)^{-1/2}\,e^{-\langle A^{-1}\xi,\xi\rangle/2} .
\]
Let $B$ be an invertible real symmetric matrix, and let $\sigma$ be the number of its positive eigenvalues minus the number of its negative ones. Then the Fourier transform of $e^{i\langle Bx,x\rangle/2}$ is
\[
(2\pi)^{n/2}\,|\det B|^{-1/2}\,e^{i\pi\sigma/4}\,e^{-i\langle B^{-1}\xi,\xi\rangle/2} .
\]
\end{theorem}

\begin{proof}
Let $A$ be real and positive definite. We write $A={}^tSS$ and apply Theorem~\ref{t:fourierrules}(b), (d) to $g(Sx)$ with $g(x)=e^{-|x|^2/2}$. This gives the formula, because $|{}^tS^{-1}\xi|^2=\langle A^{-1}\xi,\xi\rangle$. For fixed $\xi$ both sides are holomorphic functions of the entries of $A\in\mathcal A_+$. They agree for real $A$, and $\mathcal A_+$ is open and connected. So they agree on $\mathcal A_+$.

For $A\in\mathcal A$ and $\eps>0$ the matrix $A+\eps$ belongs to $\mathcal A_+$. For $\eps\to0$ the functions $e^{-\langle(A+\eps)x,x\rangle/2}$ converge to $e^{-\langle Ax,x\rangle/2}$, and their absolute values are at most $1$. The Fourier transforms converge locally uniformly. Their exponential factors are bounded by $1$ too. For if $A\in\mathcal A_+$, $\xi\in\mathbb R^n$ and $z=A^{-1}\xi$, then $\langle A^{-1}\xi,\xi\rangle=\langle z,\overline{Az}\rangle$, and the real part of this number is $\operatorname{Re}\langle Az,\bar z\rangle\ge0$. So both sides converge in $\mathcal S'(\mathbb R^n)$, and the formula is true for $A$.

For $A=-iB$ we may assume that $B$ is diagonal with the entries $b_1,\dots,b_n$. The determinant of $\eps-iB$ is the product of the numbers $\eps-ib_j$, and the function $(\det A)^{-1/2}$ is on the set of the diagonal matrices in $\mathcal A_+$ the product of the branches of $(\eps-ib_j)^{-1/2}$ with positive real part. For $\eps\to0$ these numbers converge to $|b_j|^{-1/2}e^{i\pi\operatorname{sgn}(b_j)/4}$.
\end{proof}

\subsection*{Products and convolutions}

\begin{theorem}\label{t:temperedconvolution}\tagat{00PJ}\nobreak 
Let $u$ be a tempered distribution, and let $v$ be a distribution with compact support. Then $u*v$ is tempered, and its Fourier transform is $\hat v\hat u$.
\end{theorem}

\begin{proof}
For $\varphi\in C_c^\infty(\mathbb R^n)$ we have $v*\varphi\in C_c^\infty(\mathbb R^n)$, and by Theorem~\ref{t:tensorproduct}(a)
\[
\widehat{v*\varphi}(\xi)=\int e^{-i\langle x,\xi\rangle}\,v(\varphi(x-\,\cdot\,))\,dx=v\Bigl(\int e^{-i\langle x,\xi\rangle}\varphi(x-\,\cdot\,)\,dx\Bigr)=\hat v(\xi)\,\hat\varphi(\xi) .
\]
So the Fourier transform of $\check v*\varphi$ is $\hat v(-\xi)\hat\varphi(\xi)$. By Theorem~\ref{t:temperedfourier}(c) and Proposition~\ref{p:schwartzspace}(b) the map $\varphi\mapsto\check v*\varphi$ is continuous for the topology of $\mathcal S(\mathbb R^n)$. Since $(u*v)(\varphi)=u(\check v*\varphi)$, the distribution $u*v$ is tempered.

Let $\varphi\in\mathcal S(\mathbb R^n)$ be a function with $\hat\varphi\in C_c^\infty(\mathbb R^n)$. The Fourier transform of $\check v*\hat\varphi$ is $(2\pi)^n\hat v(-\xi)\varphi(-\xi)$. This is also the Fourier transform of $\widehat{\hat v\varphi}$. So $\check v*\hat\varphi=\widehat{\hat v\varphi}$, and
\[
\widehat{u*v}(\varphi)=(u*v)(\hat\varphi)=u(\check v*\hat\varphi)=u(\widehat{\hat v\varphi})=(\hat v\hat u)(\varphi) .
\]
These functions $\varphi$ are dense in $\mathcal S(\mathbb R^n)$ by Theorem~\ref{t:inversion}(a).
\end{proof}

Let $\mathcal O_M(\mathbb R^n)$ be the space of the functions $a\in C^\infty(\mathbb R^n)$ such that for every $\alpha$ there are $C$ and $N$ with $|\partial^\alpha a(x)|\le C(1+|x|)^N$. By Proposition~\ref{p:schwartzspace}(b) they are multipliers: if $\varphi\in\mathcal S(\mathbb R^n)$ and $u\in\mathcal S'(\mathbb R^n)$, then $a\varphi\in\mathcal S(\mathbb R^n)$ and $au\in\mathcal S'(\mathbb R^n)$. A tempered distribution $v$ with $\hat v\in\mathcal O_M(\mathbb R^n)$ is called \emph{rapidly decreasing}\index{rapidly decreasing distribution}. We write $\mathcal O_C'(\mathbb R^n)$ for the space of these distributions. It contains $\mathcal S(\mathbb R^n)$ and all distributions with compact support. But a function in $\mathcal O_C'(\mathbb R^n)$ need not tend to $0$ at infinity: by Theorem~\ref{t:gaussians} the function $e^{i|x|^2/2}$ belongs to this space. For $u\in\mathcal S'(\mathbb R^n)$ and $v\in\mathcal O_C'(\mathbb R^n)$ we define $u*v=v*u$ as the tempered distribution whose Fourier transform is $\hat v\hat u$. By Theorem~\ref{t:temperedconvolution} this agrees with the convolution in \hyperref[s:convolution]{Section~3.1} if the support of $v$ is compact. If $a\in\mathcal O_M(\mathbb R^n)$, then $\hat a\in\mathcal O_C'(\mathbb R^n)$ and
\[
\widehat{au}=(2\pi)^{-n}\,\hat a*\hat u ,
\]
because the Fourier transform of both sides is $(2\pi)^n(au)\check{\ }$.

\begin{theorem}\label{t:multipliers}\tagat{0K6P}\nobreak 
\begin{enumerate}
\item[(a)] Let $a\in C^\infty(\mathbb R^n)$. If $a\varphi\in\mathcal S(\mathbb R^n)$ for all $\varphi\in\mathcal S(\mathbb R^n)$, or if $au\in\mathcal S'(\mathbb R^n)$ for all $u\in\mathcal S'(\mathbb R^n)$, then $a\in\mathcal O_M(\mathbb R^n)$.
\item[(b)] For a distribution $v$ on $\mathbb R^n$ the following conditions are equivalent: {\rm(1)} $v\in\mathcal O_C'(\mathbb R^n)$. {\rm(2)} For every $N$ there are finitely many continuous functions $f_\alpha$ with $v=\sum\partial^\alpha f_\alpha$ for which $(1+|x|)^Nf_\alpha(x)$ is bounded. {\rm(3)} $v*\varphi\in\mathcal S(\mathbb R^n)$ for all $\varphi\in C_c^\infty(\mathbb R^n)$.
\item[(c)] For $u\in\mathcal S'(\mathbb R^n)$ and $\varphi\in\mathcal S(\mathbb R^n)$ we have $(u*\varphi)(x)=u(\varphi(x-\,\cdot\,))$, and $u*\varphi\in\mathcal O_M(\mathbb R^n)$.
\item[(d)] Let $T:\mathcal S(\mathbb R^n)\to\mathcal S'(\mathbb R^n)$ be a continuous linear map with $T\tau_h=\tau_hT$ for all $h\in\mathbb R^n$. There is exactly one $u\in\mathcal S'(\mathbb R^n)$ with $T\varphi=u*\varphi$ for all $\varphi\in\mathcal S(\mathbb R^n)$. If $T$ maps $\mathcal S(\mathbb R^n)$ into itself, then $u\in\mathcal O_C'(\mathbb R^n)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Suppose that $a\notin\mathcal O_M(\mathbb R^n)$. Then there are a multi-index $\alpha$ and points $x_1,x_2,\dots$ with $|x_{j+1}|\ge|x_j|+2$ and $|D^\alpha a(x_j)|\ge(1+|x_j|)^{2j}$. Let $c_j$ be the number of absolute value $1$ with $c_jD^\alpha a(x_j)>0$. We choose $\chi\in C_c^\infty(\mathbb R^n)$ with $\chi=1$ near $0$ and $\chi(x)=0$ for $|x|\ge1$. The function $\varphi(x)=\sum_jc_j(1+|x_j|)^{-j}\chi(x-x_j)$ belongs to $\mathcal S(\mathbb R^n)$, and
\[
D^\alpha(a\varphi)(x_j)=c_j(1+|x_j|)^{-j}D^\alpha a(x_j)\ge(1+|x_j|)^j .
\]
So $a\varphi\notin\mathcal S(\mathbb R^n)$. The formula $u(\psi)=\sum_jD^\alpha\psi(x_j)$ defines a tempered distribution. The partial sums $\varphi_J$ of the series for $\varphi$ converge to $\varphi$ in $\mathcal S(\mathbb R^n)$, but $(au)(\varphi_J)=\sum_{j\le J}D^\alpha(a\varphi)(x_j)$ tends to $\infty$. So $au$ is not tempered.

(b) Let (1) hold and let $2m\ge N$. The Fourier transform of $(1+|x|^2)^mv$ is $b=(1-\Delta)^m\hat v$. There are $C$ and $M$ with $|b(\xi)|\le C(1+|\xi|^2)^M$. So the function $(1+|\xi|^2)^{-M-n}b$ is integrable. It is the Fourier transform of a bounded continuous function $g$, and $v=(1+|x|^2)^{-m}(1-\Delta)^{M+n}g$. For smooth functions $h$ we have
\[
h\,\partial^\alpha g=\sum_{\beta\le\alpha}(-1)^{|\beta|}\binom\alpha\beta\,\partial^{\alpha-\beta}\bigl((\partial^\beta h)g\bigr) .
\]
We use this for $h=(1+|x|^2)^{-m}$. The derivatives of $h$ are at most a constant times $h$. So we get (2).

Let (2) hold. For $\varphi\in C_c^\infty(\mathbb R^n)$ we have $\partial^\gamma(v*\varphi)=\sum f_\alpha*\partial^{\alpha+\gamma}\varphi$, and this is at most a constant times $(1+|x|)^{-N}$. Since $N$ is arbitrary, (3) follows.

Let (3) hold. By Theorem~\ref{t:tempered} $v$ is tempered. Let $K$ be the closed unit ball. The map $\varphi\mapsto v*\varphi$ from $C_c^\infty(K)$ to $\mathcal S(\mathbb R^n)$ is continuous by the closed graph theorem, because $(v*\varphi)(x)$ is a continuous function of $\varphi$ for every $x$. We choose $\varphi\in C_c^\infty(K)$ with $\hat\varphi(0)\ne0$. For $\eta\in\mathbb R^n$ let $\varphi_\eta(x)=e^{i\langle x,\eta\rangle}\varphi(x)$. The Fourier transform of $v*\varphi_\eta$ is $\hat v\,\tau_\eta\hat\varphi$, and it belongs to $\mathcal S(\mathbb R^n)$. So $\hat v$ is smooth near $\eta$. For every $m$ there are $C$ and $k$ with
\[
p_m(\hat v\,\tau_\eta\hat\varphi)\le C\,\|\varphi_\eta\|_k\le C'(1+|\eta|)^k\qquad(\eta\in\mathbb R^n) .
\]
Since $(\tau_\eta\hat\varphi)(\eta)=\hat\varphi(0)$, we get bounds of this form for the derivatives of $\hat v$ at the point $\eta$, first for the order $0$ and then by induction for all orders $\le m$. So (1) holds.

(c) By \eqref{e:tempered} and Proposition~\ref{p:schwartzspace}(b) $w(x)=u(\varphi(x-\,\cdot\,))$ is at most a constant times $(1+|x|)^kp_k(\varphi)$. The difference quotients of $x\mapsto\varphi(x-\,\cdot\,)$ converge in $\mathcal S(\mathbb R^n)$. So $w$ is smooth with $\partial^\alpha w(x)=u((\partial^\alpha\varphi)(x-\,\cdot\,))$, and $w\in\mathcal O_M(\mathbb R^n)$. For $\varphi\in C_c^\infty(\mathbb R^n)$ we have $w=u*\varphi$ by Theorem~\ref{t:functionfactor}. For $\varphi\in\mathcal S(\mathbb R^n)$ we choose $\varphi_j\in C_c^\infty(\mathbb R^n)$ with $\varphi_j\to\varphi$ in $\mathcal S(\mathbb R^n)$. The corresponding functions $w_j$ converge to $w$ in $\mathcal S'(\mathbb R^n)$ by the bound for $w$, and $\hat\varphi_j\hat u\to\hat\varphi\hat u$ in $\mathcal S'(\mathbb R^n)$.

(d) Let $S:\mathcal S(\mathbb R^n)\to\mathcal S'(\mathbb R^n)$ be the continuous linear map with $S\hat\varphi=\widehat{T\varphi}$. It commutes with the multiplication by $e^{i\langle h,\xi\rangle}$ for all $h$. For $\psi,g\in\mathcal S(\mathbb R^n)$ we have $\psi g=(2\pi)^{-n}\int\hat\psi(h)\,e^{i\langle h,\,\cdot\,\rangle}g\,dh$. This integral converges absolutely with respect to all norms $p_k$, because $p_k(e^{i\langle h,\,\cdot\,\rangle}g)\le C(1+|h|)^kp_k(g)$. It follows that $S(\psi g)=\psi\,Sg$. Let $g(\xi)=e^{-|\xi|^2/2}$ and $a=g^{-1}Sg\in\mathcal D'(\mathbb R^n)$. For $\varphi\in C_c^\infty(\mathbb R^n)$ we take $\psi=\varphi/g$ and get $S\varphi=\varphi a$.

We show that $a$ is tempered. The bilinear form $(S\varphi)(\psi)$ is continuous in each variable. So by the theorem of Banach and Steinhaus $|(S\varphi)(\psi)|\le C\,p_k(\varphi)\,p_k(\psi)$ with some $C$ and $k$. Let $\chi\in C_c^\infty(\mathbb R^n)$ with $\sum_{\nu\in\mathbb Z^n}\chi(x-\nu)=1$, let $\chi'\in C_c^\infty(\mathbb R^n)$ be $1$ on $\operatorname{supp}\chi$, and let $\chi_\nu=\tau_\nu\chi$ and $\chi'_\nu=\tau_\nu\chi'$. For $\varphi\in C_c^\infty(\mathbb R^n)$ we have
\[
|a(\varphi)|\le\sum_\nu|a(\chi_\nu\varphi)|=\sum_\nu|(S(\chi_\nu\varphi))(\chi'_\nu)|\le C\sum_\nu p_k(\chi_\nu\varphi)\,p_k(\chi'_\nu) .
\]
Here $p_k(\chi'_\nu)\le C'(1+|\nu|)^k$ and $p_k(\chi_\nu\varphi)\le C'(1+|\nu|)^{-k-n-1}p_{2k+n+1}(\varphi)$. So $a\in\mathcal S'(\mathbb R^n)$. Since $C_c^\infty(\mathbb R^n)$ is dense in $\mathcal S(\mathbb R^n)$, we have $S\varphi=\varphi a$ for all $\varphi\in\mathcal S(\mathbb R^n)$. If $\hat u=a$, then $T\varphi=u*\varphi$. The distribution $a=g^{-1}Sg$ is determined by $T$. If $T$ maps $\mathcal S(\mathbb R^n)$ into itself, then $a$ is smooth, and $a\varphi\in\mathcal S(\mathbb R^n)$ for all $\varphi\in\mathcal S(\mathbb R^n)$. So $a\in\mathcal O_M(\mathbb R^n)$ by (a).
\end{proof}

The kernel theorem has a form for tempered distributions, and here it is particularly simple.

\begin{theorem}\label{t:temperedkernel}\tagat{012L}\nobreak 
\begin{enumerate}
\item[(a)] For every separately continuous bilinear form $B$ on $\mathcal S(\mathbb R^m)\times\mathcal S(\mathbb R^n)$ there is exactly one $K\in\mathcal S'(\mathbb R^{m+n})$ with $B(\varphi,\psi)=K(\varphi\otimes\psi)$. So the continuous linear maps $T:\mathcal S(\mathbb R^n)\to\mathcal S'(\mathbb R^m)$ correspond to the distributions $K\in\mathcal S'(\mathbb R^{m+n})$ by $(T\psi)(\varphi)=K(\varphi\otimes\psi)$.
\item[(b)] For every continuous linear map $T:\mathcal S(\mathbb R^n)\to\mathcal S'(\mathbb R^n)$ there is exactly one $a\in\mathcal S'(\mathbb R^{2n})$ such that for all $\varphi,\psi\in\mathcal S(\mathbb R^n)$
\[
(T\psi)(\varphi)=a(H),\qquad H(x,\xi)=(2\pi)^{-n}\varphi(x)\,e^{i\langle x,\xi\rangle}\,\hat\psi(\xi) .
\]
\end{enumerate}
\end{theorem}

If $a$ is a function in $\mathcal O_M(\mathbb R^{2n})$, then (b) means that
\[
T\psi(x)=(2\pi)^{-n}\int e^{i\langle x,\xi\rangle}a(x,\xi)\,\hat\psi(\xi)\,d\xi .
\]
This is written $T=a(x,D)$. For $a(x,\xi)=\sum a_\alpha(x)\xi^\alpha$ it is the differential operator $\sum a_\alpha D^\alpha$.

\begin{proof}
(a) $K$ is unique, because the linear combinations of the products $\varphi\otimes\psi$ are dense in $\mathcal S(\mathbb R^{m+n})$. The Fr\'echet space $\mathcal S(\mathbb R^m)$ is nuclear. So by Theorem~\ref{t:nuclearforms} we have $B(\varphi,\psi)=\sum\lambda_ja_j(\varphi)b_j(\psi)$ with $\sum\lambda_j<\infty$, $|a_j|\le C\,p_k$ and $|b_j|\le C\,p_k$. By Theorem~\ref{t:tensorproduct}(a), for $H\in C_c^\infty(\mathbb R^{m+n})$,
\[
|(a_j\otimes b_j)(H)|\le C\max_{|\alpha|\le k}\sup_x\,(1+|x|)^k\,|b_j(\partial_x^\alpha H(x,\,\cdot\,))|\le C^2p_{2k}(H) .
\]
So $K=\sum\lambda_j\,a_j\otimes b_j$ is a tempered distribution with $K(\varphi\otimes\psi)=B(\varphi,\psi)$.

(b) For $G\in\mathcal S(\mathbb R^{2n})$ let
\[
G^\sharp(x,\xi)=(2\pi)^{-n}e^{i\langle x,\xi\rangle}\int e^{-i\langle y,\xi\rangle}G(x,y)\,dy .
\]
The map $G\mapsto G^\sharp$ is a homeomorphism of $\mathcal S(\mathbb R^{2n})$. For the partial Fourier transformation is one by Corollary~\ref{c:partialfourier}, and $e^{i\langle x,\xi\rangle}$ and $e^{-i\langle x,\xi\rangle}$ belong to $\mathcal O_M(\mathbb R^{2n})$. So the formula $K(G)=a(G^\sharp)$ is a bijection between the kernels $K$ and the distributions $a$. For $G=\varphi\otimes\psi$ we have $G^\sharp=H$.
\end{proof}

\subsection*{Notes}

Tempered distributions, their Fourier transforms and the first examples are in Schwartz's paper \cite[\S3--5]{Sch48}. They are called spherical there, because they are the distributions on $\mathbb R^n$ that can be extended to the sphere that we get from $\mathbb R^n$ by adding a point at infinity; condition (b) in Theorem~\ref{t:tempered} is a variant of this. Condition (c) is also stated there, as well as the necessary and sufficient condition for positive measures, the remark on multiplication and convolution, the formulas $\widehat{av}=(2\pi)^{-n}\hat a*\hat v$ and $\widehat{u*v}=\hat v\hat u$, and, in \S7, Proposition~\ref{p:liouville} with the examples $\Delta$ and $\Delta-\omega^2$. H\"ormander has Theorem~\ref{t:temperedconvolution} as \cite[Theorem~7.1.15]{HorI}, the formula for $\lambda_V$ as \cite[Theorem~7.1.25]{HorI}, and Theorem~\ref{t:gaussians} as \cite[Theorem~7.6.1]{HorI}.

\section{The theorem of Paley, Wiener and Schwartz}\label{s:paleywiener}

If $u$ is a distribution with compact support, then its Fourier transform can be extended to all complex values of the variables, and this extension is an entire function. In this section we show that the convex hull of the support of $u$ can be read off from the growth of the entire function, and that every entire function of exponential type that is tempered on $\mathbb R^n$ comes from such a distribution. We use this to decide when the equation $P(D)u=f$ has a solution with compact support. There is also a theorem of this kind that uses only the derivatives of a function on $\mathbb R^n$. In the second part we exchange the roles of a distribution and its Fourier transform. We study functions whose Fourier transforms vanish outside a compact set or near $0$, and we prove the inequalities of Bernstein and Bohr with the best constants.

\subsection*{The growth of the Fourier transform}

For $x\in\mathbb R^n$ and $\zeta\in\mathbb C^n$ let $\langle x,\zeta\rangle=\sum x_j\zeta_j$. Let $u$ be a distribution on $\mathbb R^n$ with compact support. The \emph{Fourier--Laplace transform}\index{Fourier--Laplace transform} of $u$ is the function
\begin{equation}\label{e:fourierlaplace}
\hat u(\zeta)=u(e^{-i\langle\,\cdot\,,\zeta\rangle})\qquad(\zeta\in\mathbb C^n) .
\end{equation}
It is an entire function, because we can differentiate with respect to $\zeta$ under $u$. By Theorem~\ref{t:temperedfourier}(c) its restriction to $\mathbb R^n$ is the Fourier transform of $u$. An entire function that vanishes on $\mathbb R^n$ is $0$. So the rules for the Fourier transforms of $D^\alpha u$ and $u*v$ are true on $\mathbb C^n$.

The \emph{supporting function}\index{supporting function} of a compact set $K\ne\varnothing$ is $H_K(\eta)=\max_{x\in K}\langle x,\eta\rangle$, $\eta\in\mathbb R^n$. It depends only on the convex hull of $K$. By the theorem of Hahn and Banach this hull is the set of all $x$ with $\langle x,\eta\rangle\le H_K(\eta)$ for all $\eta\in\mathbb R^n$. For $x\in K$ and $\zeta\in\mathbb C^n$ we have $|e^{-i\langle x,\zeta\rangle}|=e^{\langle x,\operatorname{Im}\zeta\rangle}\le e^{H_K(\operatorname{Im}\zeta)}$.

\begin{theorem}[Paley, Wiener, Schwartz]\label{t:paleywiener}\tagat{0301}\index{Paley-Wiener-Schwartz theorem@Paley–Wiener–Schwartz theorem}\nobreak 
\begin{enumerate}
\item[(a)] Let $u$ be a distribution of order at most $k$ whose support is contained in the convex compact set $K\ne\varnothing$. There is a number $C$ with
\begin{equation}\label{e:pwgrowth}
|\hat u(\zeta)|\le C(1+|\zeta|)^k\,e^{H_K(\operatorname{Im}\zeta)}\qquad(\zeta\in\mathbb C^n) .
\end{equation}
If $u\in C_c^\infty(K)$, then for every $N$ there is a number $C$ with $|\hat u(\zeta)|\le C(1+|\zeta|)^{-N}e^{H_K(\operatorname{Im}\zeta)}$.
\item[(b)] Let $U$ be an entire function on $\mathbb C^n$ with $|U(\zeta)|\le Ce^{B|\zeta|}$ for some numbers $B$ and $C$, and suppose that the restriction of $U$ to $\mathbb R^n$ is tempered. Then $U$ is the Fourier--Laplace transform of exactly one distribution $u$ with compact support. If $U\ne0$, then for all $\eta\in\mathbb R^n$
\begin{equation}\label{e:indicator}
\max_{x\in\operatorname{supp}u}\langle x,\eta\rangle=\sup_{\xi\in\mathbb R^n}\,\limsup_{t\to+\infty}\,\frac1t\log|U(\xi+it\eta)| .
\end{equation}
\item[(c)] In {\rm(b)} the support of $u$ is contained in the convex compact set $K$ if and only if \eqref{e:pwgrowth} is true with $U$ in place of $\hat u$, for some $C$ and $k$. We have $u\in C^\infty(\mathbb R^n)$ if and only if $(1+|\xi|)^NU(\xi)$ is bounded on $\mathbb R^n$ for every $N$, and $u\in L^2(\mathbb R^n)$ if and only if $U$ is square integrable on $\mathbb R^n$.
\end{enumerate}
\end{theorem}

For example, let $U$ be an entire function on $\mathbb C$ that is square integrable on $\mathbb R$ with $|U(\zeta)|\le Ce^{A|\zeta|}$. For $\eta=\pm1$ the right side of \eqref{e:indicator} is at most $A$. So $U$ is the Fourier--Laplace transform of a function in $L^2(\mathbb R)$ that vanishes outside the interval $[-A,A]$. This is the original theorem of Paley and Wiener.

The proof of (b) uses a theorem of Phragm\'en and Lindel\"of.

\begin{lemma}\label{l:phragmen}\tagat{0K7V}\nobreak 
Let $g$ be continuous in the closed half-plane $\operatorname{Im}w\ge0$ and holomorphic in its interior, with $|g(w)|\le Ce^{B|w|}$ for some numbers $B$ and $C$. Suppose that $|g(t)|\le M$ for all $t\in\mathbb R$ and that $\limsup_{s\to+\infty}s^{-1}\log|g(is)|\le a$ with a real number $a$. Then $|g(w)|\le Me^{a\operatorname{Im}w}$ for $\operatorname{Im}w\ge0$.
\end{lemma}

\begin{proof}
Let $\eps>0$ and $G(w)=g(w)e^{i(a+\eps)w}$. Then $|G(w)|=|g(w)|e^{-(a+\eps)\operatorname{Im}w}$. So $|G|\le M$ on the real axis, and $G(is)\to0$ for $s\to+\infty$. Let $M'$ be the maximum of $|G(is)|$ for $s\ge0$. In the quadrant $\operatorname{Re}w\ge0$, $\operatorname{Im}w\ge0$ the real part of $(e^{-i\pi/4}w)^{3/2}$ is at least $|w|^{3/2}\cos(3\pi/8)$. So for $\kappa>0$ the function $G(w)\exp(-\kappa(e^{-i\pi/4}w)^{3/2})$ tends to $0$ at infinity in this quadrant, and by the maximum principle its absolute value is at most $\max(M,M')$. For $\kappa\to0$ we get $|G|\le\max(M,M')$ in the quadrant. The other quadrant is treated in the same way. If $M'>M$, then $|G(is)|=M'$ for some $s>0$, and $G$ is constant by the maximum principle. This is impossible, since $|G(0)|\le M$. So $|G|\le M$ in the half-plane, and the lemma follows for $\eps\to0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:paleywiener}(a)]
The set $K$ is convex, so condition (c) in Theorem~\ref{t:quasiconvex} is satisfied with $Q=1$. Hence there is a number $C$ with
\[
|u(\varphi)|\le C\max_{|\alpha|\le k}\,\sup_K|\partial^\alpha\varphi|\qquad(\varphi\in C^\infty(\mathbb R^n)) .
\]
For $\varphi=e^{-i\langle\,\cdot\,,\zeta\rangle}$ this gives \eqref{e:pwgrowth}. If $u\in C_c^\infty(K)$, then $\zeta^\alpha\hat u(\zeta)$ is the Fourier--Laplace transform of $D^\alpha u$, and its absolute value is at most $\|D^\alpha u\|_{L^1}\,e^{H_K(\operatorname{Im}\zeta)}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:paleywiener}(b), (c)]
There is exactly one tempered distribution $u$ whose Fourier transform is the restriction of $U$ to $\mathbb R^n$. Let $U\ne0$, and let $h(\eta)$ be the right side of \eqref{e:indicator}. We have $h(\eta)\le B|\eta|$. The main point is to show that
\begin{equation}\label{e:halfspace}
\langle x,\eta\rangle\le h(\eta)\qquad(x\in\operatorname{supp}u,\ \eta\in\mathbb R^n) .
\end{equation}

\emph{Step 1.} Suppose that $(1+|\xi|)^NU(\xi)$ is bounded on $\mathbb R^n$ for every $N$. Let $a\ge h(\eta)$ be a real number. We apply Lemma~\ref{l:phragmen} to the functions $w\mapsto(\xi+w\eta)^\alpha\,U(\xi+w\eta)$ with $|\alpha|\le n+1$. It follows that
\[
|U(\xi+it\eta)|\le C(1+|\xi|)^{-n-1}e^{ta}\qquad(\xi\in\mathbb R^n,\ t\ge0) ,
\]
where $C$ does not depend on $\xi$ and $t$. We have $u(x)=(2\pi)^{-n}\int e^{i\langle x,\xi\rangle}U(\xi)\,d\xi$. By the estimate and Cauchy's theorem we can integrate over $\mathbb R^n+it\eta$ in place of $\mathbb R^n$. So
\[
|u(x)|=(2\pi)^{-n}\Bigl|\int e^{i\langle x,\xi+it\eta\rangle}\,U(\xi+it\eta)\,d\xi\Bigr|\le C'e^{t(a-\langle x,\eta\rangle)}\qquad(t\ge0) .
\]
For $t\to\infty$ we get $u(x)=0$ if $\langle x,\eta\rangle>a$. This proves \eqref{e:halfspace}.

\emph{Step 2.} Suppose that $|U(\xi)|\le C(1+|\xi|)^k$ on $\mathbb R^n$. With $\rho_\delta$ as in Theorem~\ref{t:regularization} the Fourier transform of $u*\rho_\delta$ is $U\hat\rho_\delta$. By (a), applied to $\rho_\delta$, the entire function $U\hat\rho_\delta$ satisfies the assumption of step 1, and $h(\eta)+\delta|\eta|$ takes the place of $h(\eta)$. So $\langle x,\eta\rangle\le h(\eta)+\delta|\eta|$ on the support of $u*\rho_\delta$. For $\delta\to0$ we get \eqref{e:halfspace}.

\emph{Step 3.} Now consider the general case. Let $\psi\in C_c^\infty(\mathbb R^n)$, and let $g\in\mathcal S(\mathbb R^n)$ be the function with $\hat g=\psi$. The function $V(\zeta)=\int U(\zeta-y)\psi(y)\,dy$ is entire, and $|V(\zeta)|\le C'e^{B|\zeta|}$. On $\mathbb R^n$ it is the convolution $\hat g*\hat u$. So it has polynomial growth there by Theorem~\ref{t:tempered}(d), and it is $(2\pi)^n$ times the Fourier transform of $gu$. By step 2 the support of $gu$ is contained in the ball $|x|\le B$. For every $x$ there is such a function $g$ with $g(x)\ne0$. So the support of $u$ is contained in the ball $|x|\le B$. Then $U$ is the Fourier--Laplace transform of $u$, and by (a) it has polynomial growth on $\mathbb R^n$. So \eqref{e:halfspace} follows from step 2.

If $K$ is the convex hull of $\operatorname{supp}u$, then (a) gives $h(\eta)\le H_K(\eta)=\max_{\operatorname{supp}u}\langle x,\eta\rangle$. With \eqref{e:halfspace} this proves (b). If \eqref{e:pwgrowth} is true for $U$ and some convex compact set $K$, then $h\le H_K$, and so $\operatorname{supp}u\subseteq K$. The other statements in (c) follow from (a) and from Theorems~\ref{t:inversion} and~\ref{t:plancherel}.
\end{proof}

If $u\ne0$ has compact support, then the Fourier--Laplace transform of $u*u$ is $\hat u^2$, and the right side of \eqref{e:indicator} for $\hat u^2$ is twice the one for $\hat u$. So
\[
\operatorname{ch}\operatorname{supp}(u*u)=2\operatorname{ch}\operatorname{supp}u .
\]
This is a third proof of step 2 in the proof of Theorem~\ref{t:supports}.

\begin{proposition}\label{p:indicatorae}\tagat{0K7W}\nobreak 
Let $u\ne0$ be a distribution on $\mathbb R^n$ with compact support, let $U=\hat u$ and $\eta\in\mathbb R^n$. For almost all $\xi\in\mathbb R^n$ the upper limit in \eqref{e:indicator} is equal to $\max_{x\in\operatorname{supp}u}\langle x,\eta\rangle$. If $n=1$ and $\eta\ne0$, then this is true for all $\xi$.
\end{proposition}

\begin{proof}
If $\eta=0$, then the upper limit is $0$ for all $\xi$ with $U(\xi)\ne0$. If $n=1$ and $\eta\ne0$, then the upper limit does not depend on $\xi$. This follows from Lemma~\ref{l:phragmen}, applied to $U(\xi+w\eta)(w+i)^{-k}$ with a large $k$. So the statement follows from \eqref{e:indicator}.

Let $n\ge2$ and $\eta\ne0$. After a linear change of the coordinates we may assume that $\langle x,\eta\rangle=x_n$. We write $x=(x',x_n)$ and $\xi=(\xi',\xi_n)$. For $\xi'\in\mathbb C^{n-1}$ let $u_{\xi'}$ be the distribution $\varphi\mapsto u(e^{-i\langle x',\xi'\rangle}\varphi(x_n))$ on $\mathbb R$. Its Fourier--Laplace transform is $w\mapsto U(\xi',w)$. By the case $n=1$ the upper limit for $\xi\in\mathbb R^n$ is the maximum of the support of $u_{\xi'}$ if $u_{\xi'}\ne0$. Let $a<\max_{\operatorname{supp}u}x_n$. There are functions $\chi\in C_c^\infty(\mathbb R^{n-1})$ and $\varphi\in C_c^\infty((a,\infty))$ with $u(\chi(x')\varphi(x_n))\ne0$. So the distribution $\chi\mapsto u(\chi(x')\varphi(x_n))$ on $\mathbb R^{n-1}$ is not $0$, and its Fourier--Laplace transform $\xi'\mapsto u_{\xi'}(\varphi)$ is an entire function that is not $0$. The zeros of such a function in $\mathbb R^{n-1}$ form a set of measure $0$. For all other $\xi'\in\mathbb R^{n-1}$ the support of $u_{\xi'}$ is not contained in $(-\infty,a]$, and the upper limit is larger than $a$. This is true for a sequence of numbers $a$ that tends to $\max_{\operatorname{supp}u}x_n$.
\end{proof}

\begin{example}\label{x:indicator}\tagat{0K7X}\nobreak 
For $n\ge2$ we cannot replace the supremum in \eqref{e:indicator} by the value at one point $\xi$ that is chosen before. For let $u=\delta+\partial_1\delta_a$ with $a=(0,1)\in\mathbb R^2$. Then $\hat u(\zeta)=1+i\zeta_1e^{-i\zeta_2}$. For $\eta=(0,1)$ the upper limit is $1$ if $\xi_1\ne0$, but it is $0$ if $\xi_1=0$.
\end{example}

\subsection*{The growth of derivatives}

The next theorem finds the support of $\hat f$ from the size of the derivatives of $f$ on $\mathbb R^n$.

\begin{theorem}\label{t:spectralradius}\tagat{0K7Y}\nobreak 
Let $P$ be a polynomial on $\mathbb R^n$, let $1\le p\le\infty$, and let $f\ne0$ be a tempered distribution on $\mathbb R^n$.
\begin{enumerate}
\item[(a)] If $P(D)^kf\in L^p(\mathbb R^n)$ for all $k\ge0$, then
\[
\liminf_{k\to\infty}\|P(D)^kf\|_{L^p}^{1/k}\ge|P(\xi)|\qquad(\xi\in\operatorname{supp}\hat f) .
\]
\item[(b)] If $f\in L^p(\mathbb R^n)$ and the support of $\hat f$ is compact, then $P(D)^kf\in L^p(\mathbb R^n)$ for all $k\ge0$, and
\[
\lim_{k\to\infty}\|P(D)^kf\|_{L^p}^{1/k}=\max\{|P(\xi)|:\xi\in\operatorname{supp}\hat f\} .
\]
\end{enumerate}
\end{theorem}

\begin{proof}
For $g\in C_c^\infty(\mathbb R^n)$ let $\mathcal F^{-1}g$ be the function in $\mathcal S(\mathbb R^n)$ whose Fourier transform is $g$. Since $(1+|x|)^{n+1}|\mathcal F^{-1}g(x)|$ is at most a constant times the sum of the norms $\|\partial^\alpha g\|_{L^1}$ with $|\alpha|\le n+1$, we have $\|\mathcal F^{-1}g\|_{L^1}\le C\|g\|_{n+1}$, where $C$ depends only on a compact set that contains $\operatorname{supp}g$. Let $r>0$. We claim that there is a $C$ with
\begin{equation}\label{e:multiplierpowers}
\|\mathcal F^{-1}(gP^m)\|_{L^1}\le C(1+|m|)^{n+1}\,r^m
\end{equation}
for all integers $m\ge0$ if $|P|\le r$ on $\operatorname{supp}g$, and for all integers $m\le0$ if $|P|\ge r$ on $\operatorname{supp}g$. By induction with respect to $|\alpha|$ we have
\[
\partial^\alpha(P^m)=\sum_{i=0}^{|\alpha|}m(m-1)\cdots(m-i+1)\,P^{m-i}\,Q_{\alpha,i}
\]
with polynomials $Q_{\alpha,i}$ that do not depend on $m$. If $m\ge0$, then only the terms with $i\le m$ are different from $0$. So $|P^{m-i}|\le r^{m-i}$ in all terms on $\operatorname{supp}g$, and \eqref{e:multiplierpowers} follows.

(a) Let $\xi_0\in\operatorname{supp}\hat f$ and $0<r<|P(\xi_0)|$. There is a function $g\in C_c^\infty(\mathbb R^n)$ with $|P|\ge r$ on $\operatorname{supp}g$ and $g\hat f\ne0$. We have $g\hat f=(gP^{-k})\,P^k\hat f$, and so
\[
\begin{aligned}
0<\|(\mathcal F^{-1}g)*f\|_{L^p}&=\|\mathcal F^{-1}(gP^{-k})*P(D)^kf\|_{L^p}\\
&\le C(1+k)^{n+1}\,r^{-k}\,\|P(D)^kf\|_{L^p} .
\end{aligned}
\]
Hence the lower limit is at least $r$.

(b) Let $r>\max_{\operatorname{supp}\hat f}|P|$. We choose $g\in C_c^\infty(\mathbb R^n)$ with $g=1$ near $\operatorname{supp}\hat f$ and $|P|\le r$ on $\operatorname{supp}g$. Then $P(D)^kf=\mathcal F^{-1}(gP^k)*f$, and the norm of this function is at most $C(1+k)^{n+1}r^k\|f\|_{L^p}$. So the upper limit is at most $r$, and the statement follows from (a).
\end{proof}

If the support of $\hat f$ is compact, then the limits in (b) for all polynomials $P$ determine this set, and not only its convex hull. For if $\xi_0\notin\operatorname{supp}\hat f$ and $P(\xi)=1-c|\xi-\xi_0|^2$ with a small $c>0$, then $|P(\xi_0)|$ is larger than the maximum of $|P|$ on $\operatorname{supp}\hat f$.

Theorem~\ref{t:spectralradius} gives \eqref{e:halfspace} without a change of the domain of integration.

\begin{proof}[Second proof of \eqref{e:halfspace}]
Let $U$ have polynomial growth on $\mathbb R^n$. As in step 2 of the first proof we can replace $U$ by $U\hat\rho_\delta$. So we may assume that $|U|\le M$ on $\mathbb R^n$. Let $\eta\ne0$, and let $a\ge h(\eta)$ and $b\ge h(-\eta)$ be real numbers. By Lemma~\ref{l:phragmen}, applied to the functions $U(\xi+w\eta)$ and $U(\xi-w\eta)$ of $w$,
\[
|U(\xi+w\eta)|\le\begin{cases}Me^{as}&\text{for }s=\operatorname{Im}w\ge0,\\Me^{-bs}&\text{for }s=\operatorname{Im}w\le0 .\end{cases}
\]
We may assume that $a=b$. For we can multiply $U(\zeta)$ by $e^{i\kappa\langle\zeta,\eta\rangle}$ with a real number $\kappa$. Then $u$ is translated by $-\kappa\eta$, and $a$ and $b$ are replaced by $a-\kappa|\eta|^2$ and $b+\kappa|\eta|^2$. Now $|U(\xi+w\eta)|\le Me^{a|\operatorname{Im}w|}$. If $a<0$, then $U=0$ by Liouville's theorem. So $a\ge0$. By Cauchy's inequality for the circle $|w|=R$
\[
\sup_{\mathbb R^n}|\langle\eta,\partial\rangle^kU|\le M\,k!\,R^{-k}e^{aR}\qquad(R>0) .
\]
If $a>0$, then we take $R=k/a$. By Stirling's formula the upper limit of the $k$-th roots of these numbers is at most $a$. If $a=0$, then the derivatives are $0$. So by Theorem~\ref{t:spectralradius}(a) with $p=\infty$ and $P(D)=\langle\eta,D\rangle$ we have $|\langle x,\eta\rangle|\le a$ on the support of the Fourier transform of $U$, and this is $-\operatorname{supp}u$.
\end{proof}

\subsection*{Equations with compact supports}

\begin{theorem}[Malgrange]\label{t:compactsolution}\tagat{0K7Z}\index{Malgrange's theorem on solutions with compact support}\nobreak 
Let $P\ne0$ be a polynomial, and let $f$ be a distribution on $\mathbb R^n$ with compact support. There is a distribution $u$ with compact support and $P(D)u=f$ if and only if $\hat f/P$ is an entire function. Then $u$ is unique, $\hat u=\hat f/P$, and the supports of $u$ and $f$ have the same convex hull. If $f\in C_c^\infty(\mathbb R^n)$, then $u\in C_c^\infty(\mathbb R^n)$.
\end{theorem}

\begin{proof}
If $P(D)u=f$, then $P\hat u=\hat f$ on $\mathbb C^n$. So $\hat f/P$ is the entire function $\hat u$, and $u$ is unique. We may assume that $f\ne0$.

Now suppose that $U=\hat f/P$ is an entire function. Let $h$ be holomorphic in a neighbourhood of the closed unit disc, and let $p$ be a polynomial in one variable with the degree $m$ and the leading coefficient $a$. Then
\begin{equation}\label{e:malgrange}
|a\,h(0)|\le\max_{|z|=1}|p(z)h(z)| .
\end{equation}
For $q(z)=z^m\,\overline{p(1/\bar z)}$ is a polynomial with $q(0)=\bar a$ and $|q(z)|=|p(z)|$ for $|z|=1$, and we can apply the maximum principle to $qh$. Let $m$ be the degree of $P$, let $P_m$ be the sum of its terms of degree $m$, and let $e\in\mathbb R^n$ be a unit vector with $P_m(e)\ne0$. The polynomial $z\mapsto P(\zeta+ze)$ has the leading coefficient $P_m(e)$. So
\[
|P_m(e)\,U(\zeta)|\le\max_{|z|=1}|\hat f(\zeta+ze)|\qquad(\zeta\in\mathbb C^n) .
\]
Let $K$ be the convex hull of $\operatorname{supp}f$. By \eqref{e:pwgrowth} the right side is at most a constant times $(1+|\zeta|)^ke^{H_K(\operatorname{Im}\zeta)}$ for some $k$. By Theorem~\ref{t:paleywiener} there is a distribution $u$ with $\hat u=U$ and $\operatorname{supp}u\subseteq K$, and we have $P(D)u=f$. The support of $f$ is contained in the support of $u$. So the convex hulls are equal. If $f\in C_c^\infty(\mathbb R^n)$, then the estimate shows that $(1+|\xi|)^NU(\xi)$ is bounded on $\mathbb R^n$ for all $N$.
\end{proof}

\begin{example}\label{x:compactlaplace}\tagat{0K80}\nobreak 
(1) Let $n=1$. The function $\hat f/P$ is entire if and only if $f(x^je^{-i\lambda x})=0$ for every zero $\lambda$ of $P$ and every $j$ that is smaller than its multiplicity. For example, a distribution $f$ on $\mathbb R$ with compact support is the derivative of such a distribution if and only if $f(1)=0$.

(2) Let $n\ge2$. A distribution $f$ on $\mathbb R^n$ with compact support has the form $f=\Delta u$, where the support of $u$ is compact, if and only if $f(h)=0$ for every harmonic polynomial $h$. The condition is necessary, since $f(h)=u(\Delta h)$. Conversely, let it be satisfied, and let $Q(\zeta)=\sum\zeta_j^2$. If $Q(\zeta)=0$, then $\langle x,\zeta\rangle^k$ is a harmonic polynomial of $x$ for all $k$. So $\hat f(\zeta)=\sum_k\frac{(-i)^k}{k!}f(\langle\,\cdot\,,\zeta\rangle^k)=0$. At the points $\zeta\ne0$ with $Q(\zeta)=0$ the gradient $2\zeta$ of $Q$ is not $0$. So $\hat f/Q$ is holomorphic in $\mathbb C^n\setminus\{0\}$, and also at $0$ by Hartogs's theorem.
\end{example}

\subsection*{Functions with bounded spectrum}

The support of $\hat f$ is called the \emph{spectrum}\index{spectrum of a function} of the tempered distribution $f$. We apply Theorem~\ref{t:paleywiener} to $\hat f$. It follows that the spectrum of $f$ is contained in the convex compact set $K$ if and only if $f$ is the restriction to $\mathbb R^n$ of an entire function $F$ with $|F(x+iy)|\le C(1+|x+iy|)^ke^{H_K(-y)}$ for some $C$ and $k$.

For a complex measure $\mu$ on $\mathbb R^n$ let $\|\mu\|$ be its total variation. If it is finite, then $\hat\mu$ is the bounded continuous function $\int e^{-i\langle x,\xi\rangle}d\mu(x)$, and the function $\mu*f(x)=\int f(x-y)\,d\mu(y)$ satisfies $\|\mu*f\|_{L^p}\le\|\mu\|\,\|f\|_{L^p}$ for $f\in L^p(\mathbb R^n)$, $1\le p\le\infty$.

\begin{lemma}\label{l:spectralmultiplier}\tagat{0K81}\nobreak 
Let $1\le p\le\infty$ and $f\in L^p(\mathbb R^n)$, and let $\mu$ be a complex measure with finite total variation. The spectrum of $\mu*f$ is contained in the spectrum of $f$. If $\hat\mu$ agrees in a neighbourhood $W$ of the spectrum of $f$ with a function $m\in\mathcal O_M(\mathbb R^n)$, then the Fourier transform of $\mu*f$ is $m\hat f$.
\end{lemma}

\begin{proof}
Let $\varphi\in\mathcal S(\mathbb R^n)$ and $\hat\varphi\in C_c^\infty(\mathbb R^n)$. We have $\varphi*(\mu*f)=\mu*(\varphi*f)$ by Fubini's theorem. If $\hat\varphi=0$ near the spectrum of $f$, then $\varphi*f=0$, because its Fourier transform is $\hat\varphi\hat f=0$. This proves the first statement. For the second statement let $g\in C_c^\infty(W)$ be $1$ near the intersection of $\operatorname{supp}\hat\varphi$ and the spectrum, and let $\psi\in\mathcal S(\mathbb R^n)$ with $\hat\psi=g\hat\varphi$. Then $\varphi*f=\psi*f$, and so $\varphi*(\mu*f)=(\mu*\psi)*f$. The Fourier transform of the function $\mu*\psi\in L^1(\mathbb R^n)$ is $\hat\mu g\hat\varphi=mg\hat\varphi$. So the Fourier transform of $\varphi*(\mu*f)$ is $mg\hat\varphi\hat f=\hat\varphi\,m\hat f$. Since $\hat\varphi$ is arbitrary, the statement follows.
\end{proof}

\begin{theorem}[Bernstein, M. Riesz]\label{t:bernstein}\tagat{0F9U}\index{Bernstein's inequality}\nobreak 
Let $1\le p\le\infty$, $f\in L^p(\mathbb R^n)$, $\theta\in\mathbb R^n$ and $A>0$. Suppose that $|\langle\xi,\theta\rangle|\le A$ for all $\xi$ in the spectrum of $f$. With $h_k=(2k+1)\pi/(2A)$ we have
\begin{equation}\label{e:rieszformula}
\langle\theta,\partial\rangle f(x)=\frac{4A}{\pi^2}\sum_{k\in\mathbb Z}\frac{(-1)^k}{(2k+1)^2}\,f(x+h_k\theta)
\end{equation}
in the sense of distributions, and $\|\langle\theta,\partial\rangle f\|_{L^p}\le A\,\|f\|_{L^p}$. If $n=1$, $\theta=1$, $p=\infty$ and $|f'(x_0)|=A\,\|f\|_{L^\infty}$ for some $x_0$, then there are $\alpha,\beta\in\mathbb C$ with $f(x)=\alpha e^{iAx}+\beta e^{-iAx}$.
\end{theorem}

\begin{proof}
Let $T$ be the continuous function on $\mathbb R$ with the period $4A$ and $T(s)=s$ for $|s|\le A$, $T(s)=2A-s$ for $A\le s\le3A$. Its Fourier series is
\[
T(s)=\frac{8A}{\pi^2}\sum_{j=0}^\infty\frac{(-1)^j}{(2j+1)^2}\sin(h_js),\qquad iT(s)=\frac{4A}{\pi^2}\sum_{k\in\mathbb Z}\frac{(-1)^k}{(2k+1)^2}\,e^{ih_ks} ,
\]
because $h_{-j-1}=-h_j$. So $iT(\langle\xi,\theta\rangle)$ is the Fourier transform of the measure
\[
\mu=\frac{4A}{\pi^2}\sum_{k\in\mathbb Z}\frac{(-1)^k}{(2k+1)^2}\,\delta_{-h_k\theta},\qquad\|\mu\|\le\frac{4A}{\pi^2}\sum_{k\in\mathbb Z}\frac1{(2k+1)^2}=A ,
\]
and $\mu*f$ is the right side of \eqref{e:rieszformula}. If there is an $A'<A$ with $|\langle\xi,\theta\rangle|\le A'$ on the spectrum, then \eqref{e:rieszformula} follows from Lemma~\ref{l:spectralmultiplier} with $m(\xi)=i\langle\xi,\theta\rangle$. In general let $0<r<1$ and $f_r(x)=f(rx)$. The spectrum of $f_r$ is $r$ times the spectrum of $f$. So \eqref{e:rieszformula} is true for $f_r$. For $r\to1$ we have $f_r\to f$ and $\mu*f_r\to\mu*f$ in $\mathcal S'(\mathbb R^n)$.

Now let $n=1$, $\theta=1$, $p=\infty$ and $|f'(x_0)|=A\|f\|_{L^\infty}$. We may assume that $x_0=0$, $\|f\|_{L^\infty}=1$ and $f'(0)=A$. The absolute values of the terms in \eqref{e:rieszformula} for $x=0$ have a sum of at most $A$. So all the numbers $(-1)^kf(h_k)$ are $1$, that is, $f(h_k)=\sin(Ah_k)$ for all $k$. The function $f$ extends to an entire function. By \eqref{e:indicator} and Lemma~\ref{l:phragmen} we have $|f(z)|\le e^{A|\operatorname{Im}z|}$. So $g(z)=f(z)-\sin Az$ is an entire function with $|g(z)|\le2e^{A|\operatorname{Im}z|}$. It vanishes at all zeros of $\cos Az$, and these are simple. So $q(z)=g(z)/\cos Az$ is entire. We have $|\cos Az|=\cosh(A\operatorname{Im}z)$ if $\operatorname{Re}z\in(\pi/A)\mathbb Z$, and $|\cos Az|\ge\sinh(A|\operatorname{Im}z|)$ for all $z$. So on the boundary of the rectangles $|\operatorname{Re}z|\le k\pi/A$, $|\operatorname{Im}z|\le k/A$ with $k=1,2,\dots$ we have $|q|\le5$. By the maximum principle $|q|\le5$ on $\mathbb C$, and $q$ is a constant $b$ by Liouville's theorem. So $f(x)=\sin Ax+b\cos Ax$.
\end{proof}

The constant $A$ is the best one for every $p$. We see this from the functions $e^{i(A-\eps)x}g(\eps x)$ on $\mathbb R$, where $g\in\mathcal S(\mathbb R)$ is a function with spectrum in $[-1,1]$, for $\eps\to0$. The same proof gives a stronger inequality with a phase.

\begin{corollary}\label{c:bernsteinphase}\tagat{02LF}\nobreak 
Let $f$, $\theta$ and $A$ be as in Theorem~\ref{t:bernstein}, and let $\alpha\in\mathbb R$, $\alpha\notin\pi\mathbb Z$. Then
\[
\frac{\sin\alpha}A\,\langle\theta,\partial\rangle f(x)+\cos\alpha\;f(x)=\sum_{k\in\mathbb Z}\frac{(-1)^k\sin^2\alpha}{(\pi k-\alpha)^2}\,f\Bigl(x-\frac{\pi k-\alpha}A\,\theta\Bigr) ,
\]
and the norm of this function in $L^p(\mathbb R^n)$ is at most $\|f\|_{L^p}$. If $n=1$, $\theta=1$ and $f$ is real and bounded, then
\[
f'(x)^2+A^2f(x)^2\le A^2\,\|f\|_{L^\infty}^2\qquad(x\in\mathbb R) .
\]
\end{corollary}

\begin{proof}
The function $T(s)=(\cos\alpha+is\sin\alpha)\,e^{-i\alpha s}$ on $[-1,1]$ has the value $1$ at both end points. So it extends to a continuous function with the period $2$ that is piecewise smooth. Its Fourier series is $\sum c_ke^{-i\pi ks}$ with
\[
c_k=\frac12\int_{-1}^1(\cos\alpha+is\sin\alpha)\,e^{i(\pi k-\alpha)s}\,ds=\frac{(-1)^k\sin^2\alpha}{(\pi k-\alpha)^2} .
\]
The series converges absolutely, and for $s=1$ it gives $\sum|c_k|=\sum(-1)^kc_k=1$. On the set $|\langle\xi,\theta\rangle|\le A$ the function $\frac{\sin\alpha}A\,i\langle\xi,\theta\rangle+\cos\alpha$ is $\sum c_ke^{-i(\pi k-\alpha)\langle\xi,\theta\rangle/A}$. So the first statements follow as in the proof of Theorem~\ref{t:bernstein}. For the last one we choose $\alpha$ for a given $x$ such that $\cos\alpha$ and $\sin\alpha$ are proportional to $f(x)$ and $f'(x)/A$ with a positive factor. If $f'(x)=0$, there is nothing to prove.
\end{proof}

If the spectrum of $f\in L^p(\mathbb R^n)$ is contained in the ball $|\xi|\le A$, then it follows that $\|\partial^\alpha f\|_{L^p}\le A^{|\alpha|}\|f\|_{L^p}$ for all $\alpha$. If in addition $f$ is real and $p=\infty$, then $|\nabla f(x)|\le A\,\|f\|_{L^\infty}$ for all $x$, because we can take $\theta=\nabla f(x)/|\nabla f(x)|$. For a trigonometric polynomial $f(x)=\sum_{|k|\le N}c_ke^{ikx}$ we get $\sup|f'|\le N\sup|f|$. If the spectrum of $f$ is contained in $[a,b]$, then we can apply the theorem to $e^{-i(a+b)x/2}f(x)$.

The next inequalities are often used without the best constants. They are also called Bernstein's inequalities.

\begin{proposition}\label{p:nikolskii}\tagat{0K82}\index{Nikolskii's inequality}\nobreak 
Let $K\subset\mathbb R^n$ be compact, let $\alpha$ be a multi-index, and let $k\ge0$ be an integer. There is a number $C$ such that for all $R>0$, for $1\le p\le q\le\infty$ and for all $f\in L^p(\mathbb R^n)$ whose spectrum is contained in $RK$
\[
\|\partial^\alpha f\|_{L^q}\le C\,R^{|\alpha|+n(1/p-1/q)}\,\|f\|_{L^p} .
\]
If $0\notin K$, then we also have $\|f\|_{L^p}\le C\,R^{-k}\max_{|\beta|=k}\|\partial^\beta f\|_{L^p}$.
\end{proposition}

\begin{proof}
Let $g\in C_c^\infty(\mathbb R^n)$ be $1$ near $K$, and let $\gamma\in\mathcal S(\mathbb R^n)$ with $\hat\gamma=g$. Let $\gamma_R(x)=R^n\gamma(Rx)$. The Fourier transform of $\gamma_R$ is $g(\xi/R)$. So $f=\gamma_R*f$ and $\partial^\alpha f=(\partial^\alpha\gamma_R)*f$. The first statement follows from Young's inequality, because for $1/r=1-1/p+1/q$ the norm of $\partial^\alpha\gamma_R$ in $L^r(\mathbb R^n)$ is $R^{|\alpha|+n(1/p-1/q)}\|\partial^\alpha\gamma\|_{L^r}$. If $0\notin K$, then we choose $g$ with $0\notin\operatorname{supp}g$. Since $|\xi|^{2k}=\sum_{|\beta|=k}\frac{k!}{\beta!}\xi^{2\beta}$, we have
\[
\hat f=\sum_{|\beta|=k}\frac{k!}{\beta!}\,R^{-k}\,g_\beta(\xi/R)\,\xi^\beta\hat f,\qquad g_\beta(\xi)=g(\xi)\,\xi^\beta|\xi|^{-2k}\in C_c^\infty(\mathbb R^n) ,
\]
and the second statement follows in the same way.
\end{proof}

\begin{proposition}[Plancherel, P\'olya]\label{p:plancherelpolya}\tagat{037Y}\nobreak 
Let $1\le p\le\infty$, and let $f\in L^p(\mathbb R^n)$ be a function whose spectrum is contained in the convex compact set $K$. The entire function $f$ satisfies $\|f(\,\cdot\,+iy)\|_{L^p}\le e^{H_K(-y)}\|f\|_{L^p}$ for all $y\in\mathbb R^n$.
\end{proposition}

\begin{proof}
Let $p=\infty$ and $x,y\in\mathbb R^n$. By Theorem~\ref{t:paleywiener} the function $g(w)=f(x+wy)$ satisfies the conditions of Lemma~\ref{l:phragmen} with $M=\|f\|_{L^\infty}$ and $a=H_K(-y)$. For $w=i$ we get $|f(x+iy)|\le e^{H_K(-y)}\|f\|_{L^\infty}$. Now let $p<\infty$. By Proposition~\ref{p:nikolskii} $f$ is bounded. For $v\in C_c(\mathbb R^n)$ with $\|v\|_{L^{p'}}\le1$ let $h(z)=\int f(z+t)\,v(t)\,dt$. This is an entire function, on $\mathbb R^n$ its spectrum is contained in $K$, and $|h|\le\|f\|_{L^p}$ there. So the first part gives $|\int f(t+iy)\,v(t)\,dt|=|h(iy)|\le e^{H_K(-y)}\|f\|_{L^p}$, and the supremum over all $v$ is the norm of $f(\,\cdot\,+iy)$ in $L^p(\mathbb R^n)$.
\end{proof}

\begin{theorem}[Bohr, Levitan]\label{t:bohr}\tagat{03ZN}\index{Bohr's inequality}\nobreak 
Let $1\le p\le\infty$, $f\in L^p(\mathbb R^n)$, $\theta\in\mathbb R^n$ and $A>0$. Suppose that $|\langle\xi,\theta\rangle|\ge A$ for all $\xi$ in the spectrum of $f$. There is exactly one function $F\in L^p(\mathbb R^n)$ whose spectrum has the same property and that satisfies $\langle\theta,\partial\rangle F=f$. We have
\[
\|F\|_{L^p}\le\frac\pi{2A}\,\|f\|_{L^p} .
\]
For $n=1$ and $p=\infty$ the constant is best possible.
\end{theorem}

\begin{proof}
If $F_1$ and $F_2$ are two such functions, then the product of $\langle\xi,\theta\rangle$ and $\hat F_1-\hat F_2$ is $0$. So the support of $\hat F_1-\hat F_2$ is empty, and $F_1=F_2$.

For the existence we look for a function on $\mathbb R$ whose Fourier transform is $1/(i\xi)$ for $|\xi|\ge1$. Let
\[
G(x)=\frac{\sin x}2\int_0^\infty e^{-|x|t}\tanh\frac{\pi t}2\,dt .
\]
Since $\tanh(\pi t/2)\le\min(1,\pi t/2)$, the integral is at most $\min(|x|^{-1},2x^{-2})$, and $G\in L^1(\mathbb R)$. We have
\[
\tanh\frac{\pi t}2=\frac4\pi\sum_{j=0}^\infty\frac t{t^2+(2j+1)^2},\qquad\int_0^\infty\frac{t^2\,dt}{(t^2+a^2)(t^2+b^2)}=\frac\pi{2(a+b)}
\]
for $a,b\ge0$ with $a+b>0$. The function $G$ is odd. So for $\xi\ge1$
\[
\begin{aligned}
\hat G(\xi)&=-2i\int_0^\infty G(x)\sin(\xi x)\,dx\\
&=-\frac i2\int_0^\infty\tanh\frac{\pi t}2\,\Bigl(\frac t{t^2+(\xi-1)^2}-\frac t{t^2+(\xi+1)^2}\Bigr)dt\\
&=-i\sum_{j=0}^\infty\Bigl(\frac1{2j+\xi}-\frac1{2j+2+\xi}\Bigr)=\frac1{i\xi} .
\end{aligned}
\]
Hence $\hat G(\xi)=1/(i\xi)$ for $|\xi|\ge1$. Since $G(x)\sin x\ge0$, we have $|G(x)|=G(x)\operatorname{sgn}(\sin x)$. The partial sums of the Fourier series
\[
\operatorname{sgn}(\sin x)=\frac4\pi\sum_{j=0}^\infty\frac{\sin(2j+1)x}{2j+1}
\]
are bounded, and $\int G(x)\sin(mx)\,dx=i\hat G(m)=1/m$ for $m=1,3,\dots$ So
\[
\|G\|_{L^1}=\frac4\pi\sum_{j=0}^\infty\frac1{(2j+1)^2}=\frac\pi2 .
\]

Let $F(x)=\int G(At)\,f(x-t\theta)\,dt$. This is $\mu*f$, where $\mu$ is the image of the measure $G(At)\,dt$ under the map $t\mapsto t\theta$. We have $\|\mu\|\le\pi/(2A)$, and $\hat\mu(\xi)=A^{-1}\hat G(\langle\xi,\theta\rangle/A)$ is $1/(i\langle\xi,\theta\rangle)$ if $|\langle\xi,\theta\rangle|\ge A$. By Lemma~\ref{l:spectralmultiplier} the spectrum of $F$ is contained in the spectrum of $f$. If there is an $A'>A$ with $|\langle\xi,\theta\rangle|\ge A'$ on the spectrum of $f$, then $\langle\theta,\partial\rangle F=f$ by the same lemma. In general this is true for $f_r(x)=f(rx)$ with $r>1$ and for $\mu*f_r$, and for $r\to1$ it follows for $f$ and $F$.

Let $n=1$, $\theta=1$ and $f(x)=\operatorname{sgn}(\sin Ax)$. The spectrum of $f$ consists of the odd multiples of $A$. The function $F$ is the primitive of $f$ with the period $2\pi/A$ and the mean value $0$, and its maximum is $\pi/(2A)$.
\end{proof}

\subsection*{Notes}

Paley and Wiener proved their theorem for square integrable functions of one variable \cite[Theorem~X]{PW34}. Schwartz stated part (b) of Theorem~\ref{t:paleywiener} without the formula \eqref{e:indicator} and without the proof \cite[p.~18--19]{Sch48}. The formula and Proposition~\ref{p:indicatorae} go back to Plancherel and P\'olya \cite{PP37}, who considered square integrable functions; see \cite[Section~1]{AdJ10}. The first proof is the usual one \cite[Theorem~7.3.1]{HorI}, except that we use the lemma of Phragm\'en and Lindel\"of in order to assume less about $U$. Theorem~\ref{t:spectralradius} is due to Bang \cite{Bang90} for $n=1$ and $P(\xi)=\xi$, and to Andersen and de~Jeu \cite{AdJ10} in general; it is a formula for a local spectral radius. They also derive the theorem of Paley and Wiener from it, as in our second proof, but only for sets with $K=-K$, and they ask whether the general case can be treated in this way \cite[Section~3]{AdJ10}. The factor $e^{i\kappa\langle\zeta,\eta\rangle}$ in our proof reduces it to the symmetric case, for one direction after the other.

Theorem~\ref{t:compactsolution} and an inequality like \eqref{e:malgrange} are in Malgrange's thesis \cite[p.~286, 291]{Mal56}; the short proof of \eqref{e:malgrange} is from \cite[Lemma~7.3.3]{HorI}.

M.~Riesz found the formula \eqref{e:rieszformula} for trigonometric polynomials, where the sum is finite \cite[p.~356]{Rie14}. According to this paper Bernstein proved the inequality in 1912 for sums of cosines and for sums of sines, and Fej\'er noticed that the general case follows. The last inequality of Corollary~\ref{c:bernsteinphase} is due to Duffin and Schaeffer \cite[p.~239]{DuSc38}. For real trigonometric polynomials it is in \cite[p.~324]{CoSc35}, and van der Corput and Schaake noticed later that it follows from an older inequality of Szeg\H o \cite{Sze28,CoSc36}. Proposition~\ref{p:plancherelpolya} is from \cite{PP37}. Bohr proved Theorem~\ref{t:bohr} for almost periodic functions \cite{Boh35}, and Levitan for bounded functions \cite{Lev37}. Favard found the best constants for higher derivatives, and H\"ormander those for one-sided bounds \cite{Hor54}, where the history is described. The function $G$ has the smallest norm among all functions in $L^1(\mathbb R)$ whose Fourier transform is $1/(i\xi)$ for $|\xi|\ge1$, because $\int G(x)\operatorname{sgn}(\sin x)\,dx=\pi/2$ has the same value for all of them. That this minimum is $\pi/2$ goes back to Sz.-Nagy and Strausz \cite{SNS38,SzN53}; see \cite[Remark~2.8]{AMM03}, where it is used for the equation $AX-XB=Y$ with self-adjoint operators.

The best constants in Proposition~\ref{p:nikolskii} are not known in general. Let $C$ be the smallest number with $|f(0)|\le C\,\|f\|_{L^1}$ for all $f\in L^1(\mathbb R)$ whose spectrum is contained in $[-\pi,\pi]$. H\"ormander and Bernhardsson showed in 1993 that $0.5409288219\le C\le0.5409288220$. The extremal function is described in \cite{BORS25}. Littmann proved that $C=2\pi/\tau^2$, where $\tau$ is the smallest positive singularity of the solution of $v''(s)+v'(s)/s=\cosh v(s)$ that is regular at $0$ with $v(0)=0$ \cite{Lit26}. For $L^1(\mathbb R^n)$ and spectra in a ball Gorbachev described the extremal functions by differential equations with finitely many unknown parameters \cite{Gor26}.

\section{Fourier series and Poisson's formula}\label{s:poisson}

A distribution on $\mathbb R^n$ that does not change under the translations of a lattice is a sum of exponentials, and its Fourier transform is a sum of point masses. We prove this first for smooth functions, with an elementary argument that does not use the inversion formula. If we apply the result to the sum of the point masses at the points of a lattice, then we get Poisson's summation formula. We give two proofs of this formula here and a third one in the next section. Then we ask for which functions it is true. If an integrable function has a Fourier transform that is summable over the dual lattice, then the formula is true for almost all translates of the function. But it can be false for the function itself, even if this function and its Fourier transform are continuous and integrable. At the end we treat the convergence of Fourier series of functions that are not smooth.

\subsection*{Smooth periodic functions}

A \emph{lattice}\index{lattice} in $\mathbb R^n$ is a set $\Lambda=M\mathbb Z^n$ with an invertible real matrix $M$. For every $x\in\mathbb R^n$ exactly one of the points $x+\lambda$, $\lambda\in\Lambda$, lies in $Q=M[0,1)^n$. We write $|\Lambda|=|\det M|$ for the volume of $Q$. The \emph{dual lattice}\index{dual lattice} is
\[
\Lambda^*=\{\xi\in\mathbb R^n:\langle\lambda,\xi\rangle\in2\pi\mathbb Z\text{ for all }\lambda\in\Lambda\}=2\pi\,{}^tM^{-1}\mathbb Z^n .
\]
We have $(\Lambda^*)^*=\Lambda$ and $|\Lambda|\,|\Lambda^*|=(2\pi)^n$. For $\Lambda=2\pi\mathbb Z^n$ we get $\Lambda^*=\mathbb Z^n$.

A function or a distribution $u$ is \emph{$\Lambda$-periodic}\index{periodic distribution} if $\tau_\lambda u=u$ for all $\lambda\in\Lambda$. If $g$ is a locally integrable $\Lambda$-periodic function, then its integral over $Q+h$ does not depend on $h\in\mathbb R^n$, and we denote it by $\int_{\mathbb R^n/\Lambda}g\,dx$. The \emph{Fourier coefficients}\index{Fourier coefficients} of such a function $f$ are the numbers
\begin{equation}\label{e:fouriercoefficients}
c_\xi(f)=\frac1{|\Lambda|}\int_{\mathbb R^n/\Lambda}f(x)\,e^{-i\langle x,\xi\rangle}\,dx\qquad(\xi\in\Lambda^*) .
\end{equation}
For $\xi,\eta\in\Lambda^*$ and $f(x)=e^{i\langle x,\eta\rangle}$ we have $c_\eta(f)=1$, and $c_\xi(f)=0$ if $\xi\ne\eta$. For if we translate the function $e^{i\langle x,\eta-\xi\rangle}$ by $-h$, then its integral is multiplied by $e^{i\langle h,\eta-\xi\rangle}$, but it does not change.

\begin{theorem}\label{t:smoothseries}\tagat{02SE}\nobreak 
Let $f\in C^\infty(\mathbb R^n)$ be $\Lambda$-periodic. Then $(1+|\xi|)^Nc_\xi(f)$ is bounded for every $N$, and
\begin{equation}\label{e:fourierseries}
f(x)=\sum_{\xi\in\Lambda^*}c_\xi(f)\,e^{i\langle x,\xi\rangle}\qquad(x\in\mathbb R^n) .
\end{equation}
The series and all its derivatives converge absolutely and uniformly. Conversely, if $(1+|\xi|)^Nc_\xi$ is bounded for every $N$, then $\sum c_\xi e^{i\langle x,\xi\rangle}$ is a smooth $\Lambda$-periodic function with the Fourier coefficients $c_\xi$. All this is also true for functions with values in a Banach space.
\end{theorem}

\begin{proof}
If $g$ is smooth and periodic, then $\int_{\mathbb R^n/\Lambda}\partial_jg\,dx=0$, because the integral of $g(x+h)$ over $Q$ does not depend on $h$. So $\xi^\alpha c_\xi(f)=c_\xi(D^\alpha f)$ for all $\alpha$. This proves the bounds for $c_\xi(f)$. The statements on convergence and the converse follow, because we can integrate a uniformly convergent series term by term.

It remains to prove \eqref{e:fourierseries}. After a linear substitution we may assume that $\Lambda=2\pi\mathbb Z^n$, and after a translation that $x=0$. Let $n=1$. The function $e^{ix}-1$ has simple zeros at the points of $2\pi\mathbb Z$. So $q(x)=(f(x)-f(0))/(e^{ix}-1)$ is a smooth periodic function. From $f(x)=f(0)+e^{ix}q(x)-q(x)$ we get $c_k(f)=c_{k-1}(q)-c_k(q)$ for $k\ne0$ and $c_0(f)=f(0)+c_{-1}(q)-c_0(q)$. So
\[
\sum_{|k|\le N}c_k(f)=f(0)+c_{-N-1}(q)-c_N(q)\to f(0)\qquad(N\to\infty) .
\]
For $n>1$ we apply this to one variable after the other. The Fourier coefficients of $f$ with respect to $x_1$ are smooth periodic functions of $x_2,\dots,x_n$, and their Fourier coefficients are the numbers $c_\xi(f)$. Since the sum of all $|c_\xi(f)|$ is finite, we get $f(0)=\sum c_\xi(f)$ by induction.
\end{proof}

\subsection*{Periodic distributions}

Let $\theta\in C_c^\infty(\mathbb R^n)$ be a function with $\sum_{\lambda\in\Lambda}\tau_\lambda\theta=1$. For example, let $\theta=\chi/\sum_\lambda\tau_\lambda\chi$, where $\chi\in C_c^\infty(\mathbb R^n)$, $\chi\ge0$ and $\chi>0$ on the closure of $Q$. For a $\Lambda$-periodic distribution $u$ let
\begin{equation}\label{e:distributioncoefficients}
c_\xi(u)=\frac1{|\Lambda|}\,u(\theta\,e^{-i\langle\,\cdot\,,\xi\rangle})\qquad(\xi\in\Lambda^*) .
\end{equation}
If $g$ is a locally integrable periodic function, then $\int\theta g\,dx=\int_{\mathbb R^n/\Lambda}g\,dx$. So this definition agrees with \eqref{e:fouriercoefficients} if $u$ is a function.

\begin{theorem}\label{t:periodicdistributions}\tagat{0K6W}\index{Fourier series of distributions}\nobreak 
Let $u$ be a $\Lambda$-periodic distribution on $\mathbb R^n$. Then $u$ is tempered, there are $C$ and $k$ with $|c_\xi(u)|\le C(1+|\xi|)^k$ for all $\xi\in\Lambda^*$, and
\[
u=\sum_{\xi\in\Lambda^*}c_\xi(u)\,e^{i\langle\,\cdot\,,\xi\rangle},\qquad\hat u=(2\pi)^n\sum_{\xi\in\Lambda^*}c_\xi(u)\,\delta_\xi ,
\]
where the series converge in $\mathcal S'(\mathbb R^n)$. If $u$ has order $k$, then the bound is true with this $k$. Conversely, let $c_\xi$, $\xi\in\Lambda^*$, be numbers with $|c_\xi|\le C(1+|\xi|)^k$ for some $C$ and $k$. Then the series $\sum c_\xi e^{i\langle\,\cdot\,,\xi\rangle}$ converges in $\mathcal S'(\mathbb R^n)$ to a $\Lambda$-periodic distribution, and its Fourier coefficients are the numbers $c_\xi$.
\end{theorem}

\begin{proof}
For $\varphi\in C_c^\infty(\mathbb R^n)$ let $\varphi_\Lambda(x)=\sum_{\lambda\in\Lambda}\varphi(x+\lambda)$. This is a smooth periodic function, and $c_\xi(\varphi_\Lambda)=|\Lambda|^{-1}\hat\varphi(\xi)$. Since $u$ is periodic, we have
\[
u(\varphi)=\sum_{\lambda\in\Lambda}u(\varphi\,\tau_\lambda\theta)=\sum_{\lambda\in\Lambda}u(\theta\,\tau_{-\lambda}\varphi)=u(\theta\,\varphi_\Lambda) ,
\]
where only finitely many terms are different from $0$. By Theorem~\ref{t:smoothseries} the Fourier series of $\varphi_\Lambda$ converges with all derivatives. So
\begin{equation}\label{e:periodicpairing}
u(\varphi)=\frac1{|\Lambda|}\sum_{\xi\in\Lambda^*}\hat\varphi(\xi)\,u(\theta\,e^{i\langle\,\cdot\,,\xi\rangle})=\sum_{\xi\in\Lambda^*}c_\xi(u)\int e^{i\langle x,\xi\rangle}\varphi(x)\,dx .
\end{equation}
If $|u(\theta\psi)|\le C\|\theta\psi\|_k$ for all $\psi\in C^\infty(\mathbb R^n)$, then $|c_\xi(u)|\le C'(1+|\xi|)^k$. So the last series in \eqref{e:periodicpairing} converges for all $\varphi\in\mathcal S(\mathbb R^n)$, uniformly on bounded sets, and it is a continuous linear form on this space. Hence $u$ is tempered and is the sum of its Fourier series. The Fourier transform of $e^{i\langle\,\cdot\,,\xi\rangle}$ is $(2\pi)^n\delta_\xi$ by Theorem~\ref{t:temperedfourier}, and this gives $\hat u$.

If numbers $c_\xi$ with $|c_\xi|\le C(1+|\xi|)^k$ are given, then by the same estimate the series converges in $\mathcal S'(\mathbb R^n)$ to a periodic distribution $v$. For $\eta\in\Lambda^*$ we have
\[
c_\eta(v)=\frac1{|\Lambda|}\sum_{\xi\in\Lambda^*}c_\xi\int\theta(x)\,e^{i\langle x,\xi-\eta\rangle}\,dx=c_\eta . \qedhere
\]
\end{proof}

\begin{corollary}\label{c:periodicl2}\tagat{0K6X}\nobreak 
A periodic distribution $u$ is determined by its Fourier coefficients. It is a smooth function if and only if $(1+|\xi|)^Nc_\xi(u)$ is bounded for every $N$. For $r>0$ it extends to a holomorphic function in the tube $|\operatorname{Im}z|<r$ if and only if $e^{s|\xi|}c_\xi(u)$ is bounded for every $s<r$. It is a function in $L^2_{\rm loc}(\mathbb R^n)$ if and only if $\sum|c_\xi(u)|^2<\infty$, and then
\[
\frac1{|\Lambda|}\int_{\mathbb R^n/\Lambda}|u|^2\,dx=\sum_{\xi\in\Lambda^*}|c_\xi(u)|^2 .
\]
\end{corollary}

\begin{proof}
The first two statements follow from the theorems. If $e^{s|\xi|}c_\xi(u)$ is bounded for every $s<r$, then the series $\sum c_\xi(u)e^{i\langle z,\xi\rangle}$ converges uniformly on every tube $|\operatorname{Im}z|\le s'$ with $s'<r$, because $|e^{i\langle z,\xi\rangle}|\le e^{|{\operatorname{Im}z}||\xi|}$. Conversely, let $u$ be holomorphic in the tube $|\operatorname{Im}z|<r$. By Cauchy's theorem and the periodicity
\[
c_\xi(u)=\frac{e^{\langle y,\xi\rangle}}{|\Lambda|}\int_{\mathbb R^n/\Lambda}u(x+iy)\,e^{-i\langle x,\xi\rangle}\,dx\qquad(|y|<r) .
\]
For $\xi\ne0$ and $y=-s\xi/|\xi|$ this gives $|c_\xi(u)|\le e^{-s|\xi|}\sup_{|{\operatorname{Im}z}|=s}|u(z)|$. The functions $e^{i\langle x,\xi\rangle}$, $\xi\in\Lambda^*$, form an orthonormal system in the Hilbert space $L^2(\mathbb R^n/\Lambda)$ with the norm $(|\Lambda|^{-1}\int_{\mathbb R^n/\Lambda}|f|^2dx)^{1/2}$. A function in this space that is orthogonal to all of them is $0$ by the first statement. So they form an orthonormal basis.
\end{proof}

\begin{example}[Greenfield, Wallach]\label{x:smalldenominators}\tagat{0K6Y}\nobreak 
Let $n=2$, $\Lambda=2\pi\mathbb Z^2$, and let $\alpha$ be an irrational number. For a periodic distribution $u$ the Fourier coefficients of $(\partial_1-\alpha\partial_2)u$ are $i(k_1-\alpha k_2)c_k(u)$. So a periodic function $f\in C^\infty(\mathbb R^2)$ with $c_0(f)=0$ has the form $(\partial_1-\alpha\partial_2)u$ with a periodic distribution $u$ if and only if the numbers $c_k(f)/(k_1-\alpha k_2)$, $k\ne0$, are bounded by $C(1+|k|)^N$ for some $C$ and $N$. This is true for all these functions $f$ if and only if there are $c>0$ and $N$ with
\begin{equation}\label{e:liouville}
|k_1-\alpha k_2|\ge c\,|k|^{-N}\qquad(k\in\mathbb Z^2,\ k\ne0) .
\end{equation}
For if \eqref{e:liouville} is false for all $c$ and $N$, then there are different points $k^{(j)}\ne0$ with $0<|k^{(j)}_1-\alpha k^{(j)}_2|\le|k^{(j)}|^{-2j}$, and $f(x)=\sum_j|k^{(j)}|^{-j}e^{i\langle x,k^{(j)}\rangle}$ is a counterexample. Condition \eqref{e:liouville} means that $\alpha$ is not a Liouville number. It is satisfied for all algebraic $\alpha$, but not for $\alpha=\sum_{j\ge1}10^{-j!}$. If it is satisfied, then every periodic distribution $u$ with $(\partial_1-\alpha\partial_2)u\in C^\infty(\mathbb R^2)$ is smooth. Without the word ``periodic'' this is false for every $\alpha$, because we can take $u(x)=h(\alpha x_1+x_2)$ with any distribution $h$ on $\mathbb R$.
\end{example}

\subsection*{Poisson's formula}

\begin{theorem}[Poisson]\label{t:poisson}\tagat{0K6Z}\index{Poisson's summation formula}\nobreak 
Let $D_\Lambda=\sum_{\lambda\in\Lambda}\delta_\lambda$. Then
\begin{equation}\label{e:combtransform}
\hat D_\Lambda=\frac{(2\pi)^n}{|\Lambda|}\,D_{\Lambda^*} .
\end{equation}
For $\varphi\in\mathcal S(\mathbb R^n)$ and $x\in\mathbb R^n$ we have
\begin{equation}\label{e:poisson}
\sum_{\lambda\in\Lambda}\varphi(x+\lambda)=\frac1{|\Lambda|}\sum_{\xi\in\Lambda^*}\hat\varphi(\xi)\,e^{i\langle x,\xi\rangle} .
\end{equation}
\end{theorem}

\begin{proof}
The left side of \eqref{e:poisson} is a smooth periodic function of $x$, and its Fourier coefficients are $|\Lambda|^{-1}\hat\varphi(\xi)$. So \eqref{e:poisson} is a case of Theorem~\ref{t:smoothseries}. For $x=0$ the formula says that $\hat D_{\Lambda^*}=|\Lambda|\,D_\Lambda$. If we apply this to $\Lambda^*$ in place of $\Lambda$, then we get \eqref{e:combtransform}, because $(\Lambda^*)^*=\Lambda$ and $|\Lambda^*|=(2\pi)^n/|\Lambda|$.
\end{proof}

The second proof characterizes $D_\Lambda$ by its symmetries. It does not use Fourier series.

\begin{proposition}\label{p:diraccomb}\tagat{0K70}\nobreak 
Let $u$ be a distribution on $\mathbb R^n$ with $\tau_\lambda u=u$ for all $\lambda\in\Lambda$ and $e^{i\langle\,\cdot\,,\xi\rangle}u=u$ for all $\xi\in\Lambda^*$. Then $u=c\,D_\Lambda$ with a constant $c$.
\end{proposition}

\begin{proof}
Let $\xi_1,\dots,\xi_n$ be a basis of $\Lambda^*$ over $\mathbb Z$. We have $(e^{i\langle x,\xi_j\rangle}-1)u=0$ for all $j$. If $x\notin\Lambda$, then one of these functions is different from $0$ at $x$. So $\operatorname{supp}u\subseteq\Lambda$. Near $0$ the quotient of $e^{i\langle x,\xi_j\rangle}-1$ and $\langle x,\xi_j\rangle$ is a smooth function without zeros. So $\langle x,\xi_j\rangle u=0$ near $0$ for all $j$, and then $x_ju=0$ near $0$ for all $j$. A test function $\varphi$ with $\varphi(0)=0$ and with support near $0$ has the form $\sum x_j\varphi_j$ with smooth functions $\varphi_j$ of the same kind. So $u(\varphi)=0$ for these functions, and $u=c\,\delta$ near $0$. Since $u$ is periodic, we get $u=c\,D_\Lambda$.
\end{proof}

\begin{proof}[Second proof of Theorem~\ref{t:poisson}]
The distribution $D_\Lambda$ does not change under the translations $\tau_\lambda$, $\lambda\in\Lambda$, and under the multiplication by $e^{i\langle\,\cdot\,,\xi\rangle}$, $\xi\in\Lambda^*$. So by Theorem~\ref{t:temperedfourier}(b) the distribution $\hat D_\Lambda$ does not change under the multiplication by $e^{-i\langle\lambda,\,\cdot\,\rangle}$ and under $\tau_\xi$. By Proposition~\ref{p:diraccomb} for the lattice $\Lambda^*$ we have $\hat D_\Lambda=c\,D_{\Lambda^*}$. For the function $e^{-t|\xi|^2/2}$ with $t>0$ this means that
\[
\Bigl(\frac{2\pi}t\Bigr)^{n/2}\sum_{\lambda\in\Lambda}e^{-|\lambda|^2/(2t)}=c\sum_{\xi\in\Lambda^*}e^{-t|\xi|^2/2} .
\]
We multiply by $(t/2\pi)^{n/2}$ and let $t\to0$. The left side tends to $1$. The right side is $c\,|\Lambda^*|^{-1}$ times a Riemann sum for the integral of $(2\pi)^{-n/2}e^{-|\eta|^2/2}$, where $\eta=\sqrt t\,\xi$. So $c=|\Lambda^*|=(2\pi)^n/|\Lambda|$. This proves \eqref{e:combtransform}, and \eqref{e:poisson} follows if we apply $\hat D_{\Lambda^*}=|\Lambda|\,D_\Lambda$ to $\varphi(x+\,\cdot\,)$.
\end{proof}

\begin{example}\label{x:theta}\tagat{0K71}\nobreak 
(1) For $\varphi(x)=e^{-\pi t|x|^2}$, $t>0$, and $\Lambda=\mathbb Z^n$ we get
\[
\sum_{k\in\mathbb Z^n}e^{-\pi t|k|^2}=t^{-n/2}\sum_{k\in\mathbb Z^n}e^{-\pi|k|^2/t} .
\]
For $n=1$ this is Jacobi's transformation formula for the theta function.

(2) The Fourier transform of $(4\pi t)^{-n/2}e^{-|x|^2/(4t)}$ is $e^{-t|\xi|^2}$. So
\[
\frac1{(4\pi t)^{n/2}}\sum_{\lambda\in\Lambda}e^{-|x+\lambda|^2/(4t)}=\frac1{|\Lambda|}\sum_{\xi\in\Lambda^*}e^{-t|\xi|^2+i\langle x,\xi\rangle}\qquad(t>0) .
\]
This function of $(t,x)$ satisfies the equation $\partial_tu=\Delta u$, and for $t\to0$ it converges to $D_\Lambda$. The left side shows how it behaves for small $t$, the right side for large $t$.
\end{example}

\subsection*{For which functions is the formula true?}

\begin{proposition}\label{p:poissonl1}\tagat{02TO}\nobreak 
\begin{enumerate}
\item[(a)] Let $f\in L^1(\mathbb R^n)$. For almost all $x$ the series $f_\Lambda(x)=\sum_{\lambda\in\Lambda}f(x+\lambda)$ converges absolutely. The function $f_\Lambda$ is locally integrable, and its Fourier coefficients are $|\Lambda|^{-1}\hat f(\xi)$, $\xi\in\Lambda^*$. If the sum of all $|\hat f(\xi)|$ with $\xi\in\Lambda^*$ is finite, then \eqref{e:poisson} is true for $f$ and almost all $x$.
\item[(b)] Suppose in addition that $f$ is continuous and that the sum of the numbers $\sup_{x\in Q}|f(x+\lambda)|$, $\lambda\in\Lambda$, is finite. Then \eqref{e:poisson} is true for $f$ and all $x$. For example, this is the case if $f$ is continuous and $|f(x)|+|\hat f(x)|\le C(1+|x|)^{-n-\eps}$ for some $C$ and $\eps>0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The integral of $\sum_\lambda|f(x+\lambda)|$ over $Q$ is $\|f\|_{L^1}$. This proves the first two statements. If $\sum|\hat f(\xi)|<\infty$, then the right side of \eqref{e:poisson} is a continuous periodic function with the same Fourier coefficients as $f_\Lambda$. By Corollary~\ref{c:periodicl2} the two functions agree almost everywhere.

(b) Now $f_\Lambda$ is continuous too. So the functions agree everywhere.
\end{proof}

In (a) we cannot replace ``almost all'' by ``all'', even if $f$ and $\hat f$ are continuous and integrable and both sides are finite sums.

\begin{example}[Katznelson]\label{x:katznelson}\tagat{0K72}\nobreak 
There is a continuous function $f\in L^1(\mathbb R)$ such that $\hat f\in L^1(\mathbb R)$, $\hat f(0)=1$, $f(k)=0$ for all $k\in\mathbb Z$, and $\hat f(2\pi k)=0$ for all $k\in\mathbb Z$ with $k\ne0$. For $x=0$ and $\Lambda=\mathbb Z$ the formula \eqref{e:poisson} would say that $0=1$.
\end{example}

\begin{proof}
Let $\mathcal Fg(y)=\hat g(2\pi y)$. For $g\in\mathcal S(\mathbb R)$ we have $\mathcal F\mathcal Fg(x)=g(-x)$, and by \eqref{e:poisson} $\sum_kg(k)e^{-2\pi iky}=\sum_m\mathcal Fg(y+m)$. Let $\eta\in C_c^\infty((-\frac12,\frac12))$ be an even real function with $\eta(0)=1$. For $0<\eps\le1$ let $h_\eps$ be the image of $\eta(x/\eps)$ under $\mathcal F$, that is, $h_\eps(y)=\eps\,\mathcal F\eta(\eps y)$. For $0<\delta\le\eps\le1$ let
\[
W_{\eps,\delta}(x)=\sum_{k\in\mathbb Z}h_\eps(k)\,\eta\Bigl(\frac{x-k}\delta\Bigr),\qquad\mathcal FW_{\eps,\delta}(y)=h_\delta(y)\sum_{m\in\mathbb Z}\eta\Bigl(\frac{y+m}\eps\Bigr) .
\]
The second formula follows from the formula for $\sum_kg(k)e^{-2\pi iky}$ with $g=h_\eps$. For all $k\in\mathbb Z$ we have
\begin{equation}\label{e:katznelson}
W_{\eps,\delta}(k)=h_\eps(k),\qquad\mathcal FW_{\eps,\delta}(k)=h_\delta(k) .
\end{equation}
The sums $\sum_k\sup\{|h_\eps(y)|:|y-k|\le\frac12\}$ are bounded for $0<\eps\le1$. So there is a number $C$ with $\|W_{\eps,\delta}\|_{L^1}\le C\delta$ and $\|\mathcal FW_{\eps,\delta}\|_{L^1}\le C\eps$ for all $\eps$ and $\delta$. Let $\eps_j=2^{-j}$ and $W_j=W_{\eps_j,\eps_{j+1}}$. The series
\[
f=h_{\eps_1}-W_1+\mathcal FW_2-W_3+\mathcal FW_4-\cdots
\]
and the series of the images under $\mathcal F$ converge in $L^1(\mathbb R)$. Then they also converge uniformly, because $|g|\le\|\mathcal Fg\|_{L^1}$. So $f$ and $\hat f$ are continuous and integrable. By \eqref{e:katznelson} the terms of the series for $f(k)$ are
\[
h_{\eps_1}(k),\ -h_{\eps_1}(k),\ h_{\eps_3}(k),\ -h_{\eps_3}(k),\ h_{\eps_5}(k),\ \dots ,
\]
and so $f(k)=0$. All functions here are even. So the terms of the series for $\mathcal Ff(k)$ are
\[
\eta(k/\eps_1),\ -h_{\eps_2}(k),\ h_{\eps_2}(k),\ -h_{\eps_4}(k),\ h_{\eps_4}(k),\ \dots ,
\]
and we get $\mathcal Ff(k)=\eta(k/\eps_1)$. This is $1$ for $k=0$ and $0$ for $k\ne0$.
\end{proof}

\subsection*{The convergence of Fourier series}

Let $\Lambda=2\pi\mathbb Z$. For a periodic function $f\in L^1_{\rm loc}(\mathbb R)$ and $N\ge0$ let $S_Nf(x)=\sum_{|k|\le N}c_k(f)e^{ikx}$. By Corollary~\ref{c:periodicl2} we have $S_Nf\to f$ in $L^2_{\rm loc}(\mathbb R)$ if $f$ is in this space. The method in the proof of Theorem~\ref{t:smoothseries} also gives a classical criterion for the convergence at a point.

\begin{proposition}\label{p:pointwiseseries}\tagat{0K73}\nobreak 
Let $f\in L^1_{\rm loc}(\mathbb R)$ have the period $2\pi$, and let $x_0\in\mathbb R$.
\begin{enumerate}
\item[(a)] (Dini) If $a\in\mathbb C$ and $\int_0^\pi|f(x_0+t)+f(x_0-t)-2a|\,\frac{dt}t<\infty$, then $S_Nf(x_0)\to a$.
\item[(b)] (Fej\'er) Let $\sigma_Nf=\frac1N(S_0f+\dots+S_{N-1}f)$. If $f$ is continuous, then $\sigma_Nf\to f$ uniformly. If $1\le p<\infty$ and $f\in L^p_{\rm loc}(\mathbb R)$, then $\sigma_Nf\to f$ in $L^p_{\rm loc}(\mathbb R)$.
\item[(c)] (du Bois-Reymond) There is a continuous function $f$ with the period $2\pi$ for which the sequence $S_Nf(0)$ is not bounded.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) We may assume that $x_0=0$. We have $S_Nf(0)=S_Ng(0)$ with $g(x)=\frac12(f(x)+f(-x))$. By the assumption $q(x)=(g(x)-a)/(e^{ix}-1)$ is integrable over $[-\pi,\pi]$. As in the proof of Theorem~\ref{t:smoothseries} we get $S_Ng(0)=a+c_{-N-1}(q)-c_N(q)$. The Fourier coefficients of $q$ tend to $0$, because they are values of the Fourier transform of an integrable function.

(b) We have $\sigma_Nf(x)=\frac1{2\pi}\int_{-\pi}^\pi f(x-t)F_N(t)\,dt$ with
\[
F_N(t)=\sum_{|k|<N}\Bigl(1-\frac{|k|}N\Bigr)e^{ikt}=\frac1N\Bigl(\frac{\sin(Nt/2)}{\sin(t/2)}\Bigr)^2\ge0 .
\]
The mean value of $F_N$ over a period is $1$, and $F_N\to0$ uniformly for $\delta\le|t|\le\pi$ if $\delta>0$. This proves (b), because $\|\tau_tf-f\|\to0$ for $t\to0$ in the norms of the periodic functions in $C$ and $L^p_{\rm loc}$.

(c) We have $S_Nf(0)=\frac1{2\pi}\int_{-\pi}^\pi f(-t)D_N(t)\,dt$ with $D_N(t)=\sin((N+\frac12)t)/\sin\frac t2$. So the norm of the linear form $f\mapsto S_Nf(0)$ on the Banach space of the continuous periodic functions is
\[
\frac1{2\pi}\int_{-\pi}^\pi|D_N(t)|\,dt\ge\frac2\pi\int_0^{(N+\frac12)\pi}\frac{|\sin s|}s\,ds\ge\frac4{\pi^2}\sum_{k=1}^N\frac1k .
\]
This is not bounded, and (c) follows from the theorem of Banach and Steinhaus.
\end{proof}

We mention without proof what is known in general. If $1<p<\infty$ and $f\in L^p_{\rm loc}(\mathbb R)$ has the period $2\pi$, then $S_Nf\to f$ in $L^p_{\rm loc}(\mathbb R)$ (M.~Riesz) and almost everywhere (Carleson for $p=2$, Hunt for all $p>1$). Kolmogorov found a periodic function in $L^1_{\rm loc}(\mathbb R)$ whose Fourier series diverges at every point. The Fourier series of $f$ converges almost everywhere if $|f|\log(1+|f|)$ is locally integrable. This was conjectured for a long time and proved in 2026 \cite{OAIF26}.

\subsection*{Notes}

The proof of \eqref{e:fourierseries} by the function $q$ is from Chernoff \cite{Che80}. In Theorem~\ref{t:poisson} the formula \eqref{e:combtransform} is due to Schwartz \cite[p.~16--17]{Sch48}, who derives it from the Fourier series of the function $\varphi_\Lambda$; the second proof is close to \cite[Theorem~7.2.1]{HorI}. Schwartz notes there that no conditions are known that are both necessary and sufficient for \eqref{e:poisson}. The first functions as in Example~\ref{x:katznelson} were found by Katznelson \cite{Kat67}, with $f$ and $\hat f$ exchanged. Kahane and Lemari\'e-Rieusset simplified his construction \cite[p.~306--307]{KaLe94}. All these proofs take mean values of the translates of a function by integers. This does not change the Fourier transform at the points $2\pi k$, but it makes its norm in $L^1$ small. The functions $W_{\eps,\delta}$ are such mean values, since $\sum_kh_\eps(k)=1$; here the terms of both series have the same form. For $n=1$ Kahane and Lemari\'e-Rieusset \cite{KaLe94} determined, up to limiting cases, for which exponents the conditions $|x|^af\in L^p$ and $|\xi|^b\hat f\in L^q$ imply the formula; Saucedo and Tikhonov \cite{SaTi26} completed this. Example~\ref{x:smalldenominators} is from \cite{GrWa72}. For the theorems on convergence see \cite{Rie28,Car66,Hun68,Kol26}.

\section{Sampling and summation formulas}\label{s:sampling}

This section has two parts, and both start from Poisson's formula. In the first part we consider functions with bounded spectrum. Such a function is determined by its values at the points of a lattice if the lattice is fine enough, and there are formulas that recover the function from these values. In the second part we look for other formulas like Poisson's. We ask for the measures $\mu=\sum m_\lambda\delta_\lambda$ on $\mathbb R$ with positive integers $m_\lambda$ whose Fourier transforms are also sums of point masses, where both sums extend over locally finite sets. These measures correspond to the zeros of exponential polynomials that have only real zeros. For example, the zeros of $\sin\pi z+\frac12\sin z$ give such a formula, which cannot be obtained from Poisson's formula by translations and linear combinations. Poisson's formula itself belongs to the function $\sin$. In this way we get a third proof of it.

We use the notation $\Lambda$, $\Lambda^*$, $|\Lambda|$ of \hyperref[s:poisson]{Section~5.4}. The spectrum of a tempered distribution is the support of its Fourier transform.

\subsection*{Sampling}

\begin{theorem}\label{t:sampling}\tagat{0K74}\nobreak 
Let $K\subset\mathbb R^n$ be compact, and let $\Lambda$ be a lattice with $K\cap(K+\xi)=\varnothing$ for all $\xi\in\Lambda^*$, $\xi\ne0$. There is a function $\gamma\in\mathcal S(\mathbb R^n)$ such that for every tempered distribution $f$ with spectrum in $K$
\begin{equation}\label{e:oversampling}
f(x)=|\Lambda|\sum_{\lambda\in\Lambda}f(\lambda)\,\gamma(x-\lambda)\qquad(x\in\mathbb R^n) .
\end{equation}
The series and all its derivatives converge absolutely, and uniformly on bounded sets. For $1\le p\le\infty$ there is a number $C$ such that
\[
C^{-1}\,\|f\|_{L^p}\le\Bigl(\sum_{\lambda\in\Lambda}|f(\lambda)|^p\Bigr)^{1/p}\le C\,\|f\|_{L^p}
\]
for all $f\in L^p(\mathbb R^n)$ with spectrum in $K$. For $p=\infty$ the middle term is $\sup_\lambda|f(\lambda)|$.
\end{theorem}

\begin{proof}
The sets $K+\xi$, $\xi\in\Lambda^*$, form a locally finite family. So there is a function $g\in C_c^\infty(\mathbb R^n)$ with $g=1$ near $K$ and $g=0$ near $K+\xi$ for all $\xi\in\Lambda^*$ with $\xi\ne0$. Let $\gamma\in\mathcal S(\mathbb R^n)$ be the function with $\hat\gamma=g$. By Theorem~\ref{t:temperedfourier}(c), applied to $\hat f$, the distribution $f$ is a smooth function whose derivatives have polynomial growth. So the function $\varphi(y)=f(y)\,\gamma(x-y)$ belongs to $\mathcal S(\mathbb R^n)$, and Theorem~\ref{t:poisson} gives
\[
|\Lambda|\sum_{\lambda\in\Lambda}f(\lambda)\,\gamma(x-\lambda)=\sum_{\xi\in\Lambda^*}\hat\varphi(\xi) .
\]
Here $\hat\varphi(\xi)=\int f(y)\gamma(x-y)e^{-i\langle y,\xi\rangle}dy$ is the product of $e^{-i\langle x,\xi\rangle}$ and the value at $x$ of the convolution of $f$ and $\gamma\,e^{i\langle\,\cdot\,,\xi\rangle}$. The Fourier transform of this convolution is $\hat f\,g(\,\cdot\,-\xi)$. This is $\hat f$ for $\xi=0$ and $0$ for $\xi\ne0$, because $g(\,\cdot\,-\xi)=0$ near $K$. So the sum is $f(x)$. The statements on convergence follow from the polynomial bounds for $f(\lambda)$.

We have $f=\gamma*f$. The numbers $\sum_{\lambda\in\Lambda}|\gamma(x-\lambda)|$ are bounded for $x\in\mathbb R^n$, and $\gamma\in L^1(\mathbb R^n)$. So the two inequalities follow from \eqref{e:oversampling} and from $f(\lambda)=\int\gamma(\lambda-y)f(y)\,dy$ by H\"older's inequality, as in the proof of Schur's test (Theorem~\ref{t:schur}).
\end{proof}

For functions in $L^2(\mathbb R^n)$ the sets $K$ and $K+\xi$ can have common points, but only a set of measure $0$. This is the limiting case, and then the condition is also necessary.

\begin{theorem}[Whittaker, Kotelnikov, Shannon]\label{t:shannon}\tagat{0K75}\index{sampling theorem (Whittaker, Kotelnikov, Shannon)}\nobreak 
Let $K\subset\mathbb R^n$ be a bounded measurable set, and let $B_K$ be the space of all $f\in L^2(\mathbb R^n)$ with $\hat f=0$ almost everywhere outside $K$. The following conditions are equivalent.
\begin{enumerate}
\item[(a)] For all $\xi\in\Lambda^*$ with $\xi\ne0$ the set $K\cap(K+\xi)$ has measure $0$.
\item[(b)] If $f\in B_K$ and $f(\lambda)=0$ for all $\lambda\in\Lambda$, then $f=0$.
\item[(c)] We have $\|f\|_{L^2}^2=|\Lambda|\sum_{\lambda\in\Lambda}|f(\lambda)|^2$ for all $f\in B_K$.
\end{enumerate}
If they are satisfied, then
\begin{equation}\label{e:cardinalseries}
f(x)=|\Lambda|\sum_{\lambda\in\Lambda}f(\lambda)\,\kappa(x-\lambda),\qquad\kappa(x)=(2\pi)^{-n}\int_Ke^{i\langle x,\xi\rangle}\,d\xi ,
\end{equation}
for all $f\in B_K$, where the series converges in $L^2(\mathbb R^n)$ and uniformly.
\end{theorem}

\begin{proof}
For $f\in B_K$ let $F(\eta)=\sum_{\xi\in\Lambda^*}\hat f(\eta+\xi)$. Since $K$ is bounded, this sum is locally finite. The function $F$ is $\Lambda^*$-periodic and belongs to $L^2_{\rm loc}(\mathbb R^n)$. The dual lattice of $\Lambda^*$ is $\Lambda$. The Fourier coefficients of $F$ are
\[
c_\lambda(F)=\frac1{|\Lambda^*|}\int\hat f(\eta)\,e^{-i\langle\lambda,\eta\rangle}\,d\eta=|\Lambda|\,f(-\lambda)\qquad(\lambda\in\Lambda) ,
\]
and so $|\Lambda^*|^{-1}\int_{\mathbb R^n/\Lambda^*}|F|^2d\eta=|\Lambda|^2\sum|f(\lambda)|^2$ by Corollary~\ref{c:periodicl2}.

Let (a) be satisfied. Then for almost every $\eta$ at most one term in the sum $F(\eta)$ is different from $0$. So $\int_{\mathbb R^n/\Lambda^*}|F|^2d\eta=\|\hat f\|_{L^2}^2=(2\pi)^n\|f\|_{L^2}^2$, and (c) follows from $|\Lambda|\,|\Lambda^*|=(2\pi)^n$. Moreover, $\hat f$ is the product of $F$ and the characteristic function of $K$. The Fourier series $F(\eta)=|\Lambda|\sum_\lambda f(\lambda)e^{-i\langle\lambda,\eta\rangle}$ converges in $L^2(K)$, and therefore also in $L^1(K)$. The inversion formula gives \eqref{e:cardinalseries}.

It is clear that (c) implies (b). Suppose that $K\cap(K+\xi)$ has positive measure for some $\xi\in\Lambda^*$, $\xi\ne0$. Then this set contains a measurable set $E$ with positive measure such that $E\cap(E-\xi)=\varnothing$. Let $\hat f$ be $1$ on $E$, $-1$ on $E-\xi$ and $0$ elsewhere. Then $f\in B_K$, $f\ne0$ and $F=0$. So $f(\lambda)=0$ for all $\lambda\in\Lambda$, and (b) is false.
\end{proof}

Condition (a) implies that the measure of $K$ is at most $|\Lambda^*|=(2\pi)^n/|\Lambda|$. For $n=1$, $K=[-A,A]$ and $\Lambda=(\pi/A)\mathbb Z$ the formula \eqref{e:cardinalseries} is the \emph{cardinal series}\index{cardinal series}
\[
f(x)=\sum_{k\in\mathbb Z}f\Bigl(\frac{k\pi}A\Bigr)\,\frac{\sin(Ax-k\pi)}{Ax-k\pi} .
\]
For bounded functions this is not true. For example, $\sin Ax$ is $0$ at all points $k\pi/A$.

For sets $S\subset\mathbb R^n$ that are not lattices there is still an estimate from above.

\begin{proposition}[Plancherel, P\'olya]\label{p:separatedpoints}\tagat{02YK}\nobreak 
Let $K\subset\mathbb R^n$ be compact, $r>0$ and $1\le p<\infty$. There is a number $C$ such that
\[
\sum_{s\in S}|f(s)|^p\le C\,\|f\|_{L^p}^p
\]
for all $f\in L^p(\mathbb R^n)$ with spectrum in $K$ and for all sets $S\subset\mathbb R^n$ whose points have distances of at least $r$.
\end{proposition}

\begin{proof}
Let $\psi\in\mathcal S(\mathbb R^n)$ be a function with $\hat\psi=1$ near $K$. Then $f=f*\psi$, and H\"older's inequality gives $|f(s)|^p\le\|\psi\|_{L^1}^{p-1}\int|f(y)|^p\,|\psi(s-y)|\,dy$. The balls with the centres $s\in S$ and the radius $r/2$ are disjoint. So $\sum_{s\in S}|\psi(s-y)|\le C_1$ with a number $C_1$ that does not depend on $y$ and $S$, and we can add the inequalities.
\end{proof}

An estimate from below requires many points. Suppose that the distances between the points of $S$ are at least $r$, and that $\|f\|_{L^2}^2\le C\sum_{s\in S}|f(s)|^2$ for all $f\in B_K$. By a theorem of Landau \cite{Lan67} there is for every $\eps>0$ a number $R_0$ such that every cube with sides of length $R\ge R_0$ contains at least $(1-\eps)(2\pi)^{-n}|K|\,R^n$ points of $S$. A short proof for $n=1$ is in \cite{NiOl12}.

\subsection*{Summation formulas on the line}

A set in $\mathbb R$ is \emph{locally finite} if every bounded interval contains only finitely many of its points. An \emph{exponential polynomial}\index{exponential polynomial} is a function $f(z)=\sum_{j=0}^Nc_je^{i\omega_jz}$ on $\mathbb C$ with real numbers $\omega_0<\omega_1<\dots<\omega_N$ and complex numbers $c_j\ne0$.

\begin{theorem}[Olevskii, Ulanovskii, Wei]\label{t:crystalline}\tagat{0K76}\index{Olevskii, Ulanovskii and Wei, theorem of}\nobreak 
Let $\Lambda\subset\mathbb R$ be a locally finite set with $\Lambda\ne\varnothing$, let $m_\lambda$, $\lambda\in\Lambda$, be positive integers, and let $\mu=\sum_{\lambda\in\Lambda}m_\lambda\delta_\lambda$. The following conditions are equivalent.
\begin{enumerate}
\item[(a)] The measure $\mu$ is tempered, and there are a locally finite set $S\subset\mathbb R$ and complex numbers $a_s$, $s\in S$, with $\hat\mu=\sum_{s\in S}a_s\delta_s$.
\item[(b)] There is an exponential polynomial $f$ whose zeros in $\mathbb C$ are the points $\lambda\in\Lambda$, with the multiplicities $m_\lambda$.
\end{enumerate}
\end{theorem}

In (a) the formula for $\hat\mu$ is meant as an equation in $\mathcal D'(\mathbb R)$. It says that
\begin{equation}\label{e:summationformula}
\sum_{\lambda\in\Lambda}m_\lambda\,\varphi(\lambda)=\frac1{2\pi}\sum_{s\in S}a_s\,\hat\varphi(-s)
\end{equation}
for all $\varphi\in\mathcal S(\mathbb R)$ with $\hat\varphi\in C_c^\infty(\mathbb R)$, because every such function has the form $\varphi=\hat\psi$ with $\psi\in C_c^\infty(\mathbb R)$, and then $\hat\varphi(-s)=2\pi\psi(s)$. On the right side only finitely many terms are different from $0$. The proof will also show how $S$ and the numbers $a_s$ are obtained from $f$.

\begin{proof}[Proof that {\rm(b)} implies {\rm(a)}]
We have $N\ge1$, because $f$ has a zero. For $\operatorname{Im}z\ge R$ with a large number $R$ we write
\[
f(z)=c_0e^{i\omega_0z}(1+w(z)),\qquad w(z)=\sum_{j=1}^N\frac{c_j}{c_0}\,e^{i(\omega_j-\omega_0)z} ,
\]
and we choose $R$ such that the sum of the absolute values of the terms of $w$ is at most $\frac12$. Then $f'/f=i\omega_0+w'\sum_{k\ge0}(-w)^k$. If we multiply this out, we get an absolutely convergent series
\begin{equation}\label{e:logderivative}
\frac{f'(z)}{f(z)}=i\omega_0+\sum_{s\in S_+}b_s\,e^{isz}\qquad(\operatorname{Im}z\ge R) ,
\end{equation}
where $S_+\subset(0,\infty)$ is the locally finite set of all sums $\sum_{j\ge1}n_j(\omega_j-\omega_0)$ with integers $n_j\ge0$ that are not all $0$. In the same way we get $f'/f=i\omega_N+\sum_{s\in S_-}b_se^{isz}$ for $\operatorname{Im}z\le-R$, if $R$ is large enough, where $S_-\subset(-\infty,0)$ is the set of all sums $-\sum_{j<N}n_j(\omega_N-\omega_j)$.

\emph{Bounds.} For $t\in\mathbb R$ the function $f(z+t)$ has the form $\sum c_j\zeta_je^{i\omega_jz}$ with $|\zeta_j|=1$. All functions of this form are different from $0$, and they form a compact set for the topology of uniform convergence on compact subsets of $\mathbb C$. For every function $g$ in this set there is an $x\in[0,1]$ such that $g$ has no zeros on the segment $\{x+iy:|y|\le R\}$, and there is a disc that contains $[0,1]$ and has no zeros of $g$ on its boundary. The same $x$ and the same disc can be used for all functions near $g$, and by the theorem of Rouch\'e these functions have the same number of zeros in the disc. Hence there are numbers $c>0$ and $M$ such that for every $k\in\mathbb Z$ there is an $x_k\in[k,k+1]$ with $|f(x_k+iy)|\ge c$ for $|y|\le R$, and $\mu([k,k+1])\le M$. In particular, $\mu$ is tempered.

\emph{The residue theorem.} Let $\varphi$ be a function with $\hat\varphi\in C_c^\infty(\mathbb R)$. By Theorem~\ref{t:paleywiener}(a) it extends to an entire function that is rapidly decreasing in the strip $|\operatorname{Im}z|\le R$. We integrate $\varphi f'/f$ over the boundary of the rectangle with the vertical sides $\operatorname{Re}z=x_{-k}$ and $\operatorname{Re}z=x_k$ and with $|\operatorname{Im}z|\le R$. For $k\to\infty$ the integrals over the vertical sides tend to $0$, and we get
\[
2\pi i\sum_{\lambda\in\Lambda}m_\lambda\,\varphi(\lambda)=\int_{\operatorname{Im}z=-R}\varphi\,\frac{f'}f\,dz-\int_{\operatorname{Im}z=R}\varphi\,\frac{f'}f\,dz .
\]
By Cauchy's theorem the integral of $\varphi(z)e^{isz}$ over the line $\operatorname{Im}z=\pm R$ is $\hat\varphi(-s)$. So the right side is
\[
i(\omega_N-\omega_0)\,\hat\varphi(0)+\sum_{s\in S_-}b_s\,\hat\varphi(-s)-\sum_{s\in S_+}b_s\,\hat\varphi(-s) .
\]
This is \eqref{e:summationformula} with $S=S_-\cup\{0\}\cup S_+$ and
\begin{equation}\label{e:crystalcoefficients}
a_0=\omega_N-\omega_0,\qquad a_s=i\,b_s\ \ (s\in S_+),\qquad a_s=-i\,b_s\ \ (s\in S_-) . \qedhere
\end{equation}
\end{proof}

For the converse we need a lemma on bounded functions. Let $\chi\in\mathcal S(\mathbb R)$ be a function with $\chi(0)=1$ and $\hat\chi\in C_c^\infty((-1,1))$.

\begin{lemma}\label{l:productspectrum}\tagat{0K77}\nobreak 
Let $g_1,g_2\in L^\infty(\mathbb R)$, and let their spectra be contained in $[\alpha,\infty)$ and $[\beta,\infty)$. Then the spectrum of $g_1g_2$ is contained in $[\alpha+\beta,\infty)$.
\end{lemma}

\begin{proof}
For $\eps>0$ the functions $g_1(x)\chi(\eps x)$ and $g_2(x)\chi(\eps x)$ belong to $L^2(\mathbb R)$. Their Fourier transforms vanish on $(-\infty,\alpha-\eps)$ and $(-\infty,\beta-\eps)$. The Fourier transform of their product is the convolution of the two transforms, divided by $2\pi$. So it vanishes on $(-\infty,\alpha+\beta-2\eps)$. For $\eps\to0$ the products converge to $g_1g_2$ in $\mathcal S'(\mathbb R)$.
\end{proof}

\begin{proof}[Proof that {\rm(a)} implies {\rm(b)} in Theorem~\ref{t:crystalline}]
\emph{Bounds.} There is a function $h\in\mathcal S(\mathbb R)$ with $h\ge0$, $h\ge1$ on $[0,1]$ and $\hat h\in C_c^\infty(\mathbb R)$. For example, let $h=C|\hat\eta|^2$ with a test function $\eta\ge0$, $\eta\ne0$, whose support is close to $0$. By \eqref{e:summationformula}
\[
\mu([x,x+1])\le\sum_{\lambda\in\Lambda}m_\lambda\,h(\lambda-x)=\frac1{2\pi}\sum_{s\in S}a_s\,\hat h(-s)\,e^{isx} .
\]
On the right side is a finite sum that does not depend on $x$ except for the factors $e^{isx}$. So $\mu([x,x+1])$ is bounded for $x\in\mathbb R$. It follows that \eqref{e:summationformula} is true for every continuous function $\varphi$ with $|\varphi(x)|\le C(1+x^2)^{-1}$ whose Fourier transform has compact support. For we can apply it to $\varphi(x)\chi(\eps x)$ and let $\eps\to0$. The Fourier transforms of these functions belong to $C_c^\infty(\mathbb R)$, their supports are contained in a fixed compact set, and they converge uniformly to $\hat\varphi$.

\emph{The function $L$.} Because of the bound the series
\[
L(z)=\sum_{\lambda\in\Lambda}m_\lambda\Bigl(\frac1{z-\lambda}+\frac\lambda{1+\lambda^2}\Bigr)
\]
converges absolutely, and uniformly on compact subsets of $\mathbb C\setminus\Lambda$. It defines a meromorphic function with simple poles at the points $\lambda$ and with the residues $m_\lambda$. Since these are positive integers, there is an entire function $\psi$ with $\psi'/\psi=L$. Its zeros are the points $\lambda\in\Lambda$ with the multiplicities $m_\lambda$. We have
\begin{equation}\label{e:poissonpart}
-\operatorname{Im}L(x+iy)=\sum_{\lambda\in\Lambda}\frac{m_\lambda\,y}{(x-\lambda)^2+y^2}\ge0\qquad(y>0) ,
\end{equation}
and this is bounded for $y\ge1$.

\emph{The line $\operatorname{Im}z=1$.} The function $L'(x+i)=-\sum m_\lambda(x+i-\lambda)^{-2}$ is bounded. It is $\mu*k$ with $k(x)=-(x+i)^{-2}$. By the residue theorem $\hat k(\xi)=2\pi\xi e^{-\xi}$ for $\xi>0$ and $\hat k(\xi)=0$ for $\xi\le0$. Let $\hat\varphi\in C_c^\infty(\mathbb R)$. We apply \eqref{e:summationformula} to $\int k(x-\,\cdot\,)\varphi(x)\,dx$, whose Fourier transform is $\hat k(-\xi)\hat\varphi(\xi)$, and get
\[
\int L'(x+i)\,\varphi(x)\,dx=\sum_{s\in S,\,s>0}a_s\,s\,e^{-s}\,\hat\varphi(-s) .
\]
So the Fourier transform of $L'(x+i)$ is $2\pi\sum_{s>0}a_sse^{-s}\delta_s$. Its support is contained in $[s_1,\infty)$ for some $s_1>0$. By Theorem~\ref{t:bohr} there are bounded functions $E_1$ and $E$ whose spectra do not meet $(-s_1,s_1)$, with $E_1'(x)=L'(x+i)$ and $E'=E_1$. Then
\begin{equation}\label{e:spectrumofe}
\hat E=\sum_{s\in S,\,s>0}e_s\,\delta_s,\qquad e_s=-2\pi\,a_s\,s^{-1}e^{-s} .
\end{equation}
There is a constant $\kappa$ with $L(x+i)=\kappa+E_1(x)$, and so $\psi(x+i)=c\,e^{\kappa x+E(x)}$ with a constant $c\ne0$. Let $p(z)=c^{-1}e^{-\kappa z}\psi(z+i)$. This is an entire function, and $p(x)=e^{E(x)}$ for $x\in\mathbb R$. So $p$ is bounded on $\mathbb R$.

\emph{The spectrum of $p$ is bounded.} By \eqref{e:poissonpart} we have $\frac\partial{\partial y}\log|\psi(x+iy)|=\operatorname{Re}(iL(x+iy))=-\operatorname{Im}L(x+iy)\ge0$ for $y>0$, and this is at most a constant $C$ for $y\ge1$. So $|\psi(x+iy)|\le e^{C|y|}|\psi(x+i)|$ for $y>0$. Since $L(\bar z)=\overline{L(z)}$, the function $|\psi(\bar z)|/|\psi(z)|$ is a constant, and it is $1$ because it is $1$ on $\mathbb R\setminus\Lambda$. So the inequality is true for all $y\in\mathbb R$. It follows that $|p(x+iy)|\le C'e^{C'|y|}\,|p(x)|$ for all $x,y\in\mathbb R$. By Theorem~\ref{t:paleywiener} the spectrum of $p$ on $\mathbb R$ is contained in an interval $[-A,A]$.

\emph{The spectrum of $p$ is finite.} Let $T>A$, and let $E_T(x)=\frac1{2\pi}\sum_{0<s<T}e_se^{isx}$. This is a finite sum. The spectrum of the bounded function $E-E_T$ is contained in $[T,\infty)$. We have
\[
e^E-e^{E_T}=e^{E_T}\sum_{k\ge1}\frac1{k!}\,(E-E_T)^k ,
\]
where the series converges uniformly. By Lemma~\ref{l:productspectrum} the spectrum of this function is contained in $[T,\infty)$ too, because the spectrum of $e^{E_T}=\sum_{k\ge0}E_T^k/k!$ is contained in $[0,\infty)$. So on $(-\infty,T)$ the Fourier transforms of $p=e^E$ and of $e^{E_T}$ agree. The spectrum of $E_T^k$ is contained in $[ks_1,\infty)$. So only the finitely many terms with $ks_1<T$ contribute to the transform of $e^{E_T}$ on $(-\infty,T)$, and every $E_T^k$ is a finite sum of exponentials. Hence on $(-\infty,T)$ the Fourier transform of $p$ is a finite linear combination of point masses. Since its support is contained in $[-A,A]$ and $A<T$, we have $p(x)=\sum_jc_je^{i\omega_jx}$ with finitely many real numbers $\omega_j$. The zeros of the exponential polynomial $f(z)=p(z-i)$ are those of $\psi$.
\end{proof}

\begin{example}\label{x:sinezeros}\tagat{0K78}\nobreak 
(1) For $f(z)=e^{iz/2}-e^{-iz/2}$ the zeros are the points of $2\pi\mathbb Z$, and
\[
\frac{f'(z)}{f(z)}=-\frac i2-i\sum_{k=1}^\infty e^{ikz}\qquad(\operatorname{Im}z>0) .
\]
So $a_s=1$ for all $s\in\mathbb Z$ by \eqref{e:crystalcoefficients} and by symmetry. This is Poisson's formula for $\Lambda=2\pi\mathbb Z$.

(2) (Olevskii, Ulanovskii) Let $0<b<1$ and $f(z)=\sin\pi z+b\sin z$. For $\operatorname{Re}z=k+\frac12$ with $k\in\mathbb Z$ and $y=\operatorname{Im}z$ we have $|b\sin z|\le b\cosh y<\cosh\pi y=|\sin\pi z|$. For large $|y|$ we also have $|b\sin z|<|\sin\pi z|$. So by the theorem of Rouch\'e the strip $|\operatorname{Re}z-k|<\frac12$ contains exactly one zero $\lambda_k$ of $f$, and this zero is simple. It is real, because the numbers $f(k-\frac12)$ and $f(k+\frac12)$ are real and have different signs. So Theorem~\ref{t:crystalline} gives a summation formula for the measure $\mu=\sum_{k\in\mathbb Z}\delta_{\lambda_k}$ with $|\lambda_k-k|<\frac12$.

This formula is not a finite linear combination of formulas that we get from Poisson's formula by translations, by changes of the scale and by multiplication by exponentials. In such a combination $\hat\mu$ would be supported in a finite union of arithmetic progressions. But let $X=e^{i(\pi-1)z}$ and $Y=e^{i(\pi+1)z}$. For $\operatorname{Im}z>0$ we have
\[
2i\,f(z)=-e^{-i\pi z}\,(1+bX-bY-XY) .
\]
The coefficient of $X^m$ in $\log(1+bX-bY-XY)$ is
\[
\frac{(-1)^{m-1}}m\,\Bigl(\frac{b-Y}{1-bY}\Bigr)^m\qquad(m\ge1) .
\]
This is a rational function of $Y$ with a pole, because $b\ne1$. So its power series has infinitely many coefficients that are not $0$. The number $\pi$ is irrational, and so the points $s=(\pi-1)m+(\pi+1)n$ with $m,n\ge0$ are all different. By \eqref{e:logderivative} it follows that for every $m\ge1$ there are infinitely many $n$ with $a_s\ne0$ for this point $s$. If two points $(m,n)$ and $(m',n')$ belong to the same arithmetic progression, then all points $(m,n)\in\mathbb Z^2$ that belong to this progression lie on one line. But finitely many lines cannot contain infinitely many points $(m,n)$ for every $m\ge1$.
\end{example}

\subsection*{Notes}

The cardinal series is in Whittaker's paper \cite{Whi15}. Kotelnikov and, independently, Shannon \cite{Sha49} used it in the theory of communication. The inequalities in Theorem~\ref{t:sampling} go back to Plancherel and P\'olya \cite{PP37}.

A tempered measure $\mu=\sum_{\lambda\in\Lambda}m_\lambda\delta_\lambda$ with complex numbers $m_\lambda$ and with $\hat\mu=\sum_{s\in S}a_s\delta_s$, where $\Lambda$ and $S$ are locally finite, is called a \emph{crystalline measure}. Examples that do not come from Poisson's formula were found by Guinand \cite{Gui59} and studied by Meyer \cite{Mey16}. If the distances between different points of $\Lambda$ and between different points of $S$ have a positive lower bound, then $\mu$ is a finite linear combination of the kind described in Example~\ref{x:sinezeros}(2); for positive measures this is also true in $\mathbb R^n$ \cite{LeOl15}. Kurasov and Sarnak \cite{KuSa20} found the first positive crystalline measures that are not such combinations.

Olevskii and Ulanovskii proved that (b) implies (a) \cite{OlUl20}, and that (a) implies (b) if the sum of all $|a_s|$ with $|s|\le r$ is bounded by a power of $r$ \cite{OlUl20b}. The proofs are written for simple zeros; the theorem with multiplicities is stated in \cite[Theorem~8]{OlUl20b}. Example~\ref{x:sinezeros}(2) is theirs. Wei \cite{Wei26} proved that this bound is always satisfied, and described the measures with positive integer masses in $\mathbb R^n$ by algebraic varieties, which take the place of the exponential polynomials. For unit masses and sets $\Lambda$ with such a lower bound this was done independently by Alon and Kummer \cite{AlKu26}. The proof given here for $n=1$ uses the theorem of Bohr and does not need a bound for the numbers $a_s$. For positive measures with any masses Gon\c calves describes all formulas of this kind for which $\sum|a_s|e^{-c|s|}$ is finite for some $c$, by entire functions of the class of Hermite and Biehler \cite[Theorem~3]{Gon26}. For complex masses the measures can be much more irregular; there are crystalline measures that are not almost periodic \cite{Fav24,MRS26}.

There are also formulas of a different kind, in which the points are the numbers $\pm\sqrt k$. An even function $f\in\mathcal S(\mathbb R)$ is determined by the numbers $f(\sqrt k)$ and $\hat f(2\pi\sqrt k)$ with $k=0,1,2,\dots$, and Radchenko and Viazovska \cite{RaVi19} give a formula for $f(x)$ in terms of these numbers.

\section{Hermite functions}\label{s:hermite}

The operator $-\Delta+|x|^2$ is called the \emph{harmonic oscillator}\index{harmonic oscillator}. It does not change if we exchange $x$ and $D$, so it commutes with the Fourier transformation. Its eigenfunctions, the Hermite functions, form an orthonormal basis of $L^2(\mathbb R^n)$. In this basis many objects of this chapter become simple. The Schwartz space is the space of rapidly decreasing sequences, the tempered distributions are the sequences of polynomial growth, the Fourier transformation is a diagonal matrix, and the kernel theorem says that a linear map has a matrix. The main tool is Mehler's formula. It also shows that the Fourier transformation belongs to a group of operators with one parameter. At the end we replace the functions on $\mathbb R^n$ by entire functions on $\mathbb C^n$, and we study the functions $P(x)g(|x|)$ with harmonic polynomials $P$.

We do not use the inversion formula and the theorem of Plancherel before we have proved them again in Theorem~\ref{t:hermite}.

\subsection*{The harmonic oscillator}

On $\mathcal S(\mathbb R^n)$ let $A_j=x_j+\partial_j$ and $A_j^*=x_j-\partial_j$. We write $(\varphi,\psi)=\int\varphi\bar\psi\,dx$. Integration by parts gives $(A_j\varphi,\psi)=(\varphi,A_j^*\psi)$, and we have
\begin{equation}\label{e:ladder}
A_jA_k^*-A_k^*A_j=2\delta_{jk},\qquad H=-\Delta+|x|^2=\sum_jA_j^*A_j+n .
\end{equation}
Let $h_0(x)=\pi^{-n/4}e^{-|x|^2/2}$. Then $A_jh_0=0$ and $\|h_0\|_{L^2}=1$. The \emph{Hermite functions}\index{Hermite functions} are
\[
h_\alpha=(2^{|\alpha|}\alpha!)^{-1/2}\,(A_1^*)^{\alpha_1}\cdots(A_n^*)^{\alpha_n}h_0\qquad(\alpha\in\mathbb N^n) .
\]
They are real functions, and $h_\alpha(x)=h_{\alpha_1}(x_1)\cdots h_{\alpha_n}(x_n)$ with the Hermite functions $h_k$ of one variable. Let $e_j\in\mathbb N^n$ be the multi-index with $1$ at the place $j$ and $0$ elsewhere.

\begin{proposition}\label{p:hermite}\tagat{02FE}\nobreak 
\begin{enumerate}
\item[(a)] We have $A_j^*h_\alpha=(2\alpha_j+2)^{1/2}h_{\alpha+e_j}$ and $A_jh_\alpha=(2\alpha_j)^{1/2}h_{\alpha-e_j}$, where the last expression is $0$ if $\alpha_j=0$. Moreover, $Hh_\alpha=(2|\alpha|+n)h_\alpha$.
\item[(b)] The functions $h_\alpha$ are orthonormal in $L^2(\mathbb R^n)$.
\item[(c)] $\hat h_\alpha=(2\pi)^{n/2}(-i)^{|\alpha|}h_\alpha$.
\item[(d)] For $n=1$ we have $h_k(x)=(2^kk!\sqrt\pi)^{-1/2}\,(-1)^ke^{x^2/2}\,\frac{d^k}{dx^k}e^{-x^2}$. This is the product of $e^{-x^2/2}$ and a polynomial of degree $k$, and $h_k(-x)=(-1)^kh_k(x)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The first formula is the definition. By \eqref{e:ladder} and induction on $\alpha_j$ we get $A_j(A_j^*)^{k}h_0=2k(A_j^*)^{k-1}h_0$, and this gives the second formula. The third one follows from both.

(b) By (a) $h_\alpha$ is an eigenfunction of the symmetric operator $A_j^*A_j$ with the eigenvalue $2\alpha_j$. So $h_\alpha$ and $h_\beta$ are orthogonal for $\alpha\ne\beta$. We have $(2\alpha_j+2)\|h_{\alpha+e_j}\|^2=(A_jA_j^*h_\alpha,h_\alpha)=(2\alpha_j+2)\|h_\alpha\|^2$ in $L^2(\mathbb R^n)$. So all norms are $1$.

(c) By Theorem~\ref{t:fourierrules}(c) the Fourier transform of $A_j^*\varphi$ is $i\partial_j\hat\varphi-i\xi_j\hat\varphi=-iA_j^*\hat\varphi$. By Theorem~\ref{t:fourierrules}(d) $\hat h_0=(2\pi)^{n/2}h_0$.

(d) We have $(x-\frac d{dx})f=-e^{x^2/2}\frac d{dx}(e^{-x^2/2}f)$. If we apply this $k$ times to $h_0$, then we get the formula.
\end{proof}

\begin{theorem}[Mehler]\label{t:mehler}\tagat{0K6Q}\index{Mehler's formula}\nobreak 
Let $r\in\mathbb C$ with $|r|<1$. The series
\[
M_r(x,y)=\sum_{\alpha\in\mathbb N^n}r^{|\alpha|}\,h_\alpha(x)\,h_\alpha(y)
\]
converges absolutely, and locally uniformly for $x,y\in\mathbb R^n$. We have
\begin{equation}\label{e:mehler}
M_r(x,y)=\bigl(\pi(1-r^2)\bigr)^{-n/2}\exp\Bigl(-\frac{(1+r^2)(|x|^2+|y|^2)-4r\langle x,y\rangle}{2(1-r^2)}\Bigr)
\end{equation}
with the branch of the power that is positive for $r=0$. For $\rho=|r|$
\begin{equation}\label{e:mehlerbound}
\sum_\alpha\rho^{|\alpha|}\,|h_\alpha(x)h_\alpha(y)|\le\bigl(\pi(1-\rho^2)\bigr)^{-n/2}\exp\Bigl(-\frac{1-\rho}{2(1+\rho)}\,(|x|^2+|y|^2)\Bigr) .
\end{equation}
\end{theorem}

\begin{proof}
Both sides of \eqref{e:mehler} are products of functions of $(x_j,y_j)$. So we may assume that $n=1$. We use the formula
\begin{equation}\label{e:gaussintegral}
\int_{\mathbb R}e^{-ct^2+2izt}\,dt=(\pi/c)^{1/2}\,e^{-z^2/c}\qquad(\operatorname{Re}c>0,\ z\in\mathbb C) .
\end{equation}
For $c>0$ and $z\in\mathbb R$ it is Theorem~\ref{t:fourierrules}(d), and both sides are holomorphic functions of $c$ and $z$. We differentiate it $k$ times with respect to $z$ for $c=1$. By Proposition~\ref{p:hermite}(d)
\[
h_k(x)=(2^kk!\sqrt\pi)^{-1/2}\,\pi^{-1/2}\,e^{x^2/2}\int(-2it)^ke^{-t^2+2ixt}\,dt .
\]
Hence
\[
M_r(x,y)=\pi^{-3/2}\,e^{(x^2+y^2)/2}\iint\sum_{k\ge0}\frac{(-2rts)^k}{k!}\,e^{-t^2-s^2+2ixt+2iys}\,dt\,ds .
\]
Here we could exchange the sum and the integral, because the sum of the absolute values of the terms is at most $e^{2\rho|ts|-t^2-s^2}\le e^{-(1-\rho)(t^2+s^2)}$. This also proves the statement on convergence. The sum is $e^{-2rts}$. We apply \eqref{e:gaussintegral} first to the integral over $t$, with $z=x+irs$, and then to the integral over $s$, with $c=1-r^2$ and $z=y-rx$. The result is
\[
M_r(x,y)=\bigl(\pi(1-r^2)\bigr)^{-1/2}\exp\Bigl(\frac{y^2-x^2}2-\frac{(y-rx)^2}{1-r^2}\Bigr) ,
\]
and this is \eqref{e:mehler}. By Cauchy's inequality the left side of \eqref{e:mehlerbound} is at most $M_\rho(x,x)^{1/2}M_\rho(y,y)^{1/2}$, which is the right side.
\end{proof}

\subsection*{Expansions in Hermite functions}

Let $s(\mathbb N^n)$ be the space of all families $c=(c_\alpha)_{\alpha\in\mathbb N^n}$ of complex numbers for which the norms $q_N(c)=\sup_\alpha(1+|\alpha|)^N|c_\alpha|$ are finite for $N=0,1,\dots$.

\begin{theorem}\label{t:hermite}\tagat{02FG}\index{Hermite expansion}\nobreak 
\begin{enumerate}
\item[(a)] Let $1\le p<\infty$ and $f\in L^p(\mathbb R^n)$. For $0<r<1$ let $f_r=\sum_\alpha r^{|\alpha|}(f,h_\alpha)\,h_\alpha$. Then $f_r\to f$ in $L^p(\mathbb R^n)$ for $r\to1$. The functions $h_\alpha$ form an orthonormal basis of $L^2(\mathbb R^n)$.
\item[(b)] The map $\varphi\mapsto((\varphi,h_\alpha))_\alpha$ is an isomorphism of the topological vector space $\mathcal S(\mathbb R^n)$ onto $s(\mathbb N^n)$. For $\varphi\in\mathcal S(\mathbb R^n)$ the series $\sum(\varphi,h_\alpha)h_\alpha$ converges to $\varphi$ in $\mathcal S(\mathbb R^n)$.
\item[(c)] For $u\in\mathcal S'(\mathbb R^n)$ there are $C$ and $N$ with $|u(h_\alpha)|\le C(1+|\alpha|)^N$ for all $\alpha$, and $u=\sum_\alpha u(h_\alpha)\,h_\alpha$ in $\mathcal S'(\mathbb R^n)$. Conversely, let $c_\alpha$, $\alpha\in\mathbb N^n$, be numbers with $|c_\alpha|\le C(1+|\alpha|)^N$ for some $C$ and $N$. Then there is exactly one $u\in\mathcal S'(\mathbb R^n)$ with $u(h_\alpha)=c_\alpha$ for all $\alpha$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By \eqref{e:mehlerbound} we have $f_r(x)=\int M_r(x,y)f(y)\,dy$. The exponent in \eqref{e:mehler} is
\begin{equation}\label{e:mehlerexponent}
-\frac{r\,|x-y|^2}{1-r^2}-\frac{(1-r)(|x|^2+|y|^2)}{2(1+r)} .
\end{equation}
So $M_r(x,y)=r^{-n/2}e_r(x)\,G_r(x-y)\,e_r(y)$ with $e_r(x)=e^{-(1-r)|x|^2/(2(1+r))}$ and $G_r(z)=(\pi(1-r^2)/r)^{-n/2}e^{-r|z|^2/(1-r^2)}$. The integral of $G_r$ is $1$, and for $r\to1$ we have $G_r*f\to f$ in $L^p(\mathbb R^n)$ by Theorem~\ref{t:approximateidentity}(a). Moreover, $0<e_r\le1$ and $e_r\to1$. So $e_rf\to f$ and then $f_r=r^{-n/2}e_r\,(G_r*(e_rf))\to f$ in $L^p(\mathbb R^n)$. For $p=2$ the series for $f_r$ converges in $L^2(\mathbb R^n)$. Hence the linear combinations of the $h_\alpha$ are dense in $L^2(\mathbb R^n)$.

(b) Let $N\ge0$. We have $(2|\alpha|+n)^N(\varphi,h_\alpha)=(H^N\varphi,h_\alpha)$, and so
\[
|(\varphi,h_\alpha)|\le(2|\alpha|+n)^{-N}\,\|H^N\varphi\|_{L^2}\le C\,(1+|\alpha|)^{-N}\,p_{2N+n+1}(\varphi) .
\]
This shows that the map is defined and continuous. It is injective by (a). To estimate $h_\alpha$ we take $\rho=1-\frac12(1+|\alpha|)^{-1}$ and $x=y$ in \eqref{e:mehlerbound}. Since $\rho^{|\alpha|}\ge\frac12$, we get $|h_\alpha(x)|\le C(1+|\alpha|)^{n/4}$. By Proposition~\ref{p:hermite}(a) the functions $x_jh_\alpha=\frac12(A_j+A_j^*)h_\alpha$ and $\partial_jh_\alpha=\frac12(A_j-A_j^*)h_\alpha$ are linear combinations of two Hermite functions with coefficients that are at most $(1+|\alpha|)^{1/2}$. We apply this at most $2k$ times and get
\begin{equation}\label{e:hermitebound}
p_k(h_\alpha)\le C_k\,(1+|\alpha|)^{k+n/4} .
\end{equation}
So for $c\in s(\mathbb N^n)$ the series $\sum c_\alpha h_\alpha$ converges absolutely in every norm $p_k$. The sum $\varphi$ belongs to $\mathcal S(\mathbb R^n)$, it depends continuously on $c$, and $(\varphi,h_\alpha)=c_\alpha$. If we start with $c_\alpha=(\varphi,h_\alpha)$, then the sum is $\varphi$, because the map is injective.

(c) The bound follows from \eqref{e:tempered} and \eqref{e:hermitebound}. If we apply $u$ to the series in (b), then we get $u(\varphi)=\sum u(h_\alpha)(\varphi,h_\alpha)$ for $\varphi\in\mathcal S(\mathbb R^n)$. This is the expansion of $u$, and it shows that $u$ is determined by the numbers $u(h_\alpha)$. Conversely, $u(\varphi)=\sum c_\alpha(\varphi,h_\alpha)$ defines a continuous linear form on $\mathcal S(\mathbb R^n)$ by (b).
\end{proof}

\begin{proof}[Fourth proof of Theorem~\ref{t:inversion}{\rm(a)}, and a second proof of Theorem~\ref{t:plancherel}]
Let $\varphi\in\mathcal S(\mathbb R^n)$. The Fourier transformation is continuous on $\mathcal S(\mathbb R^n)$ by Theorem~\ref{t:fourierrules}(c). We apply it twice to the series in (b). By Proposition~\ref{p:hermite}(c), (d) the Fourier transform of $\hat h_\alpha$ is $(2\pi)^n(-1)^{|\alpha|}h_\alpha=(2\pi)^nh_\alpha(-\,\cdot\,)$. So the Fourier transform of $\hat\varphi$ is $(2\pi)^n\varphi(-\,\cdot\,)$. Since the functions $h_\alpha$ and $(2\pi)^{-n/2}\hat h_\alpha$ form orthonormal bases of $L^2(\mathbb R^n)$, we also get $\|\hat\varphi\|_{L^2}^2=(2\pi)^n\|\varphi\|_{L^2}^2$.
\end{proof}

By (b) and (c) the operator $H$ is an isomorphism of $\mathcal S(\mathbb R^n)$ and of $\mathcal S'(\mathbb R^n)$. It multiplies the coefficient with the index $\alpha$ by $2|\alpha|+n$. The norms $\|H^N\varphi\|_{L^2}$ define the topology of $\mathcal S(\mathbb R^n)$. If $|u(h_\alpha)|\le C(1+|\alpha|)^N$ and $M>N+5n/4$, then the numbers $(2|\alpha|+n)^{-M}|u(h_\alpha)|\sup|h_\alpha|$ have a finite sum. So
\begin{equation}\label{e:hermitestructure}
u=(-\Delta+|x|^2)^Mf
\end{equation}
with a bounded continuous function $f$. This is another form of Theorem~\ref{t:tempered}(c). For $0<r<1$ the functions $u_r(x)=u(M_r(x,\,\cdot\,))=\sum r^{|\alpha|}u(h_\alpha)h_\alpha(x)$ belong to $\mathcal S(\mathbb R^n)$, and $u_r\to u$ in $\mathcal S'(\mathbb R^n)$ for $r\to1$.

\begin{proposition}\label{p:hermitematrix}\tagat{012M}\nobreak 
Let $T:\mathcal S(\mathbb R^n)\to\mathcal S'(\mathbb R^m)$ be a linear map and $t_{\alpha\beta}=(Th_\beta)(h_\alpha)$ for $\alpha\in\mathbb N^m$, $\beta\in\mathbb N^n$.
\begin{enumerate}
\item[(a)] If $T$ is continuous, then $|t_{\alpha\beta}|\le C(1+|\alpha|+|\beta|)^N$ for some $C$ and $N$, and $K=\sum t_{\alpha\beta}\,h_\alpha\otimes h_\beta$ is the kernel of $T$. Every matrix with such a bound belongs to a continuous linear map.
\item[(b)] Let $T$ be continuous. It maps $\mathcal S(\mathbb R^n)$ to $\mathcal S(\mathbb R^m)$ if and only if for every $N$ there are $C$ and $M$ with $|t_{\alpha\beta}|\le C(1+|\alpha|)^{-N}(1+|\beta|)^M$.
\item[(c)] Let $T$ be continuous. It extends to a linear map from $\mathcal S'(\mathbb R^n)$ to $\mathcal S(\mathbb R^m)$ that is continuous for the strong topology of $\mathcal S'(\mathbb R^n)$ if and only if its kernel belongs to $\mathcal S(\mathbb R^{m+n})$, and if and only if for every $N$ there is a number $C$ with $|t_{\alpha\beta}|\le C(1+|\alpha|+|\beta|)^{-N}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The bilinear form $(T\psi)(\varphi)$ is separately continuous on a product of two Fr\'echet spaces, so it is bounded by $C\,p_k(\varphi)p_k(\psi)$ for some $C$ and $k$. The bound for $t_{\alpha\beta}$ follows from \eqref{e:hermitebound}. Since the functions $h_\alpha\otimes h_\beta$ are the Hermite functions on $\mathbb R^{m+n}$, the series for $K$ converges in $\mathcal S'(\mathbb R^{m+n})$ by Theorem~\ref{t:hermite}(c), and $K(\varphi\otimes\psi)=\sum t_{\alpha\beta}(\varphi,h_\alpha)(\psi,h_\beta)=(T\psi)(\varphi)$. The converse follows from the same formula.

(b) If the condition holds, then $\sum_\beta t_{\alpha\beta}(\psi,h_\beta)$ is for every $\psi\in\mathcal S(\mathbb R^n)$ a rapidly decreasing family. Conversely, if $T$ maps $\mathcal S(\mathbb R^n)$ to $\mathcal S(\mathbb R^m)$, then this map is continuous by the closed graph theorem. So for every $N$ there are $C$ and $k$ with $\sup_\alpha(1+|\alpha|)^N|(T\psi)(h_\alpha)|\le C\,p_k(\psi)$, and we take $\psi=h_\beta$.

(c) By Theorem~\ref{t:hermite}(b) the last condition means that $K\in\mathcal S(\mathbb R^{m+n})$. Then $(Tu)(x)=u(K(x,\,\cdot\,))$ is an extension of $T$ of the required kind, because for every $k$ the functions $(1+|x|)^k\partial_x^\gamma K(x,\,\cdot\,)$ with $x\in\mathbb R^m$ and $|\gamma|\le k$ form a bounded set in $\mathcal S(\mathbb R^n)$. Conversely, let $T:\mathcal S'(\mathbb R^n)\to\mathcal S(\mathbb R^m)$ be continuous, and let $N\ge0$. The set of all $(1+|\beta|)^Nh_\beta$ is bounded in $\mathcal S'(\mathbb R^n)$. So the set of the functions $(1+|\beta|)^NTh_\beta$ is bounded in $\mathcal S(\mathbb R^m)$, and $(1+|\alpha|)^N(1+|\beta|)^N|t_{\alpha\beta}|$ is bounded.
\end{proof}

The proof of (a) is a second proof of Theorem~\ref{t:temperedkernel}(a). Part (c) has a useful consequence. Let $T$ be an operator on $L^2(\mathbb R^n)$ with a kernel in $\mathcal S(\mathbb R^{2n})$ such that $1+T$ is invertible on $L^2(\mathbb R^n)$. Then $(1+T)^{-1}-1$ also has a kernel in $\mathcal S(\mathbb R^{2n})$. For this operator is equal to $-T+T(1+T)^{-1}T$. In the last term the factor on the right maps $\mathcal S'(\mathbb R^n)$ to $L^2(\mathbb R^n)$, and the factor on the left maps $L^2(\mathbb R^n)$ to $\mathcal S(\mathbb R^n)$.

\begin{example}\label{x:hermiteseries}\tagat{0K6R}\nobreak 
(1) For $y\in\mathbb R^n$ we have $\delta_y=\sum h_\alpha(y)\,h_\alpha$. For $n=1$ the differentiation of the series for $e^{-x^2}$ gives $h_{2j+1}(0)=0$ and
\[
h_{2j}(0)=(-1)^j\,\pi^{-1/4}\,\frac{((2j)!)^{1/2}}{2^jj!} .
\]
By Stirling's formula $|h_{2j}(0)|$ is approximately $\pi^{-1/2}j^{-1/4}$. The Fourier transform of $\delta_0$ is the constant $1=(2\pi)^{n/2}\sum(-i)^{|\alpha|}h_\alpha(0)h_\alpha$.

(2) The number of the multi-indices $\alpha\in\mathbb N^n$ with $|\alpha|=k$ is $\binom{k+n-1}{n-1}$. So the sum of all $(2|\alpha|+n)^{-2s}$ is finite if and only if $2s>n$. Hence the operator $H^{-s}$, which multiplies the coefficients by $(2|\alpha|+n)^{-s}$, has a kernel in $L^2(\mathbb R^{2n})$ if and only if $s>n/2$.
\end{example}

\subsection*{The Fourier transformation as a member of a group}

For $t\in\mathbb C$ with $\operatorname{Re}t\ge0$ and $u\in\mathcal S'(\mathbb R^n)$ let
\[
e^{-tH}u=\sum_\alpha e^{-t(2|\alpha|+n)}\,u(h_\alpha)\,h_\alpha .
\]
By Theorem~\ref{t:hermite} these operators map $\mathcal S'(\mathbb R^n)$ and $\mathcal S(\mathbb R^n)$ continuously into themselves, and their norms on $L^2(\mathbb R^n)$ are at most $1$. We have $e^{-tH}e^{-t'H}=e^{-(t+t')H}$. The function $v(t)=e^{-tH}u$ satisfies the equation $\partial_tv=-Hv$ for $t>0$, and the function $v(s)=e^{-isH}u$ satisfies the Schr\"odinger equation $i\,\partial_sv=Hv$ for $s\in\mathbb R$.

\begin{theorem}\label{t:oscillator}\tagat{0K6S}\nobreak 
\begin{enumerate}
\item[(a)] For $\operatorname{Re}t>0$ the operator $e^{-tH}$ has the kernel
\[
(2\pi\sinh2t)^{-n/2}\exp\Bigl(-\frac{\coth2t}2\,(|x|^2+|y|^2)+\frac{\langle x,y\rangle}{\sinh2t}\Bigr) ,
\]
with the branch of the power that is positive for $t>0$ and continuous in $t$.
\item[(b)] For $0<s<\pi/2$ the operator $e^{-isH}$ has the kernel
\[
e^{-i\pi n/4}\,(2\pi\sin2s)^{-n/2}\exp\Bigl(\frac{i\cot2s}2\,(|x|^2+|y|^2)-\frac{i\langle x,y\rangle}{\sin2s}\Bigr) .
\]
In particular, $\hat u=(2\pi)^{n/2}\,e^{i\pi n/4}\,e^{-i\pi H/4}u$ for all $u\in\mathcal S'(\mathbb R^n)$. We also have $e^{-i\pi H/2}u=e^{-i\pi n/2}\,\check u$.
\item[(c)] For $s\in\mathbb R$ we have
\begin{align*}
e^{isH}x_je^{-isH}&=x_j\cos2s+D_j\sin2s,\\
e^{isH}D_je^{-isH}&=-x_j\sin2s+D_j\cos2s .
\end{align*}
\end{enumerate}
\end{theorem}

\begin{proof}
(a) The kernel is $e^{-tn}M_r(x,y)$ with $r=e^{-2t}$. We have $1-r^2=2e^{-2t}\sinh2t$, $(1+r^2)/(1-r^2)=\coth2t$ and $2r/(1-r^2)=1/\sinh2t$.

(b) Let $t=\eps+is$ and $\eps\to0$. By the definition $e^{-tH}\psi\to e^{-isH}\psi$ in $\mathcal S(\mathbb R^n)$ for $\psi\in\mathcal S(\mathbb R^n)$. For $r=e^{-2t}$ we have
\begin{equation}\label{e:mehlerreal}
\frac{(1+r^2)(|x|^2+|y|^2)-4r\langle x,y\rangle}{1-r^2}=\frac{1-r}{1+r}\,\Bigl|\frac{x+y}{\sqrt2}\Bigr|^2+\frac{1+r}{1-r}\,\Bigl|\frac{x-y}{\sqrt2}\Bigr|^2 .
\end{equation}
The real parts of $(1-r)/(1+r)$ and of its inverse are positive, because $|r|<1$. So by \eqref{e:mehler} the kernels in (a) are bounded by $|2\pi\sinh2t|^{-n/2}$. This is bounded for $\eps\to0$, and the kernels converge locally uniformly. Hence the limit is the kernel of $e^{-isH}$. We have $\sinh2is=i\sin2s$ and $\coth2is=-i\cot2s$. For $\operatorname{Re}t>0$ and $0\le\operatorname{Im}t<\pi/2$ the number $\sinh2t$ is positive or belongs to the upper half-plane. So $(\sinh2t)^{-n/2}\to e^{-i\pi n/4}(\sin2s)^{-n/2}$, and we get the formula. For $s=\pi/4$ the kernel is $e^{-i\pi n/4}(2\pi)^{-n/2}e^{-i\langle x,y\rangle}$. The last statement follows from $e^{-i\pi(2|\alpha|+n)/2}=e^{-i\pi n/2}(-1)^{|\alpha|}$.

(c) The series show that $e^{isH}A_je^{-isH}=e^{-2is}A_j$ and $e^{isH}A_j^*e^{-isH}=e^{2is}A_j^*$. We have $x_j=\frac12(A_j+A_j^*)$ and $D_j=\frac1{2i}(A_j-A_j^*)$.
\end{proof}

By (c) the oscillator rotates the space of the pairs $(x,\xi)$, and the Fourier transformation is the rotation by a right angle. The solution $e^{-isH}\delta_y$ of the Schr\"odinger equation is a smooth function of $x$ for $0<s<\pi/2$, with constant absolute value. For $s=\pi/2$ it is a multiple of $\delta_{-y}$.

\subsection*{Bargmann's transformation}

For $z\in\mathbb C^n$ we write $\langle z,z\rangle=\sum z_j^2$ and $|z|^2=\sum|z_j|^2$. For $u\in\mathcal S'(\mathbb R^n)$ let
\begin{equation}\label{e:bargmann}
Bu(z)=u(b_z),\qquad b_z(x)=\pi^{-n/4}\exp\Bigl(-\frac{|x|^2}2+\sqrt2\,\langle x,z\rangle-\frac{\langle z,z\rangle}2\Bigr) .
\end{equation}
Taylor's formula for $e^{-(x-w)^2}$ and Proposition~\ref{p:hermite}(d) with $w=z/\sqrt2$ give
\begin{equation}\label{e:generating}
b_z=\sum_\alpha\frac{z^\alpha}{(\alpha!)^{1/2}}\,h_\alpha,\qquad Bu(z)=\sum_\alpha u(h_\alpha)\,\frac{z^\alpha}{(\alpha!)^{1/2}} .
\end{equation}
The first series converges in $\mathcal S(\mathbb R^n)$ by \eqref{e:hermitebound}. So $Bu$ is an entire function on $\mathbb C^n$. If $z=a+ib$ with $a,b\in\mathbb R^n$, then
\begin{equation}\label{e:coherent}
b_z(x)=e^{|z|^2/2}\,e^{i(\sqrt2\langle x,b\rangle-\langle a,b\rangle)}\,h_0(x-\sqrt2\,a) .
\end{equation}
So $e^{-|z|^2/2}Bu(z)$ measures the part of $u$ that is concentrated near the point $\sqrt2\,a$ and has frequencies near $-\sqrt2\,b$.

\begin{theorem}[Bargmann]\label{t:bargmann}\tagat{0K6T}\index{Bargmann's transform}\nobreak 
Let $d\gamma(z)=\pi^{-n}e^{-|z|^2}dz$, where $dz$ is the Lebesgue measure on $\mathbb C^n$, and let $\mathcal F_n$ be the space of the entire functions in $L^2(\mathbb C^n,\gamma)$.
\begin{enumerate}
\item[(a)] $\mathcal F_n$ is a Hilbert space, the functions $z^\alpha/(\alpha!)^{1/2}$ are an orthonormal basis of it, and $B$ is a unitary map from $L^2(\mathbb R^n)$ onto $\mathcal F_n$.
\item[(b)] For $u\in\mathcal S'(\mathbb R^n)$ we have $B(A_ju)=\sqrt2\,\partial_{z_j}Bu$, $B(A_j^*u)=\sqrt2\,z_jBu$ and
\[
B(\hat u)(z)=(2\pi)^{n/2}\,(Bu)(-iz) .
\]
\item[(c)] $B$ is a bijection from $\mathcal S'(\mathbb R^n)$ onto the space of the entire functions $F$ for which there are $C$ and $N$ with $|F(z)|\le C(1+|z|)^Ne^{|z|^2/2}$. The image of $\mathcal S(\mathbb R^n)$ consists of the entire functions $F$ such that for every $N$ there is a number $C$ with $|F(z)|\le C(1+|z|)^{-N}e^{|z|^2/2}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $F(z)=\sum a_\alpha z^\alpha$ be an entire function. In polar coordinates $z_j=\sqrt{t_j}\,e^{i\theta_j}$ the measure $\gamma$ is $(2\pi)^{-n}\prod e^{-t_j}dt_jd\theta_j$. For fixed $t$ we integrate over $\theta$ and use the theorem of Parseval, and then we integrate over $t$. This gives $\int|F|^2d\gamma=\sum|a_\alpha|^2\alpha!$. So $F\mapsto((\alpha!)^{1/2}a_\alpha)$ is an isometry of $\mathcal F_n$ onto $\ell^2(\mathbb N^n)$. It is surjective, because for $(c_\alpha)\in\ell^2(\mathbb N^n)$ the power series with the coefficients $(\alpha!)^{-1/2}c_\alpha$ converges everywhere. Now (a) follows from \eqref{e:generating} and Theorem~\ref{t:hermite}(a).

(b) follows from \eqref{e:generating} and Proposition~\ref{p:hermite}(a), (c), because $(A_ju)(h_\alpha)=u(A_j^*h_\alpha)$.

(c) $B$ is injective by \eqref{e:generating} and Theorem~\ref{t:hermite}(c). By \eqref{e:coherent} we have $p_k(b_z)\le C(1+|z|)^{2k}e^{|z|^2/2}$, and this gives the bound for $Bu$ with $u\in\mathcal S'(\mathbb R^n)$. Let $\varphi\in\mathcal S(\mathbb R^n)$ and $N\ge0$. The derivatives of $x\mapsto\varphi(x)\,h_0(x-\sqrt2\,a)$ of order at most $N$ are bounded by $C(1+|a|)^{-N}(1+|x|)^{-n-1}$. We multiply this function by $e^{i\sqrt2\langle x,b\rangle}$, integrate over $x$ and integrate by parts. So the integral is at most $C'(1+|a|)^{-N}(1+|b|)^{-N}$. By \eqref{e:coherent} this is the bound for $B\varphi$.

Conversely, let $F=\sum a_\alpha z^\alpha$ be an entire function with $|F(z)|\le C(1+|z|)^Ne^{|z|^2/2}$, where $N$ is an integer that can be negative. Let $c_\alpha=(\alpha!)^{1/2}a_\alpha$. If we integrate first over $\theta$, as in the proof of (a), then we get
\[
c_\alpha=\int F(z)\,\overline{z^\alpha}\,(\alpha!)^{-1/2}\,d\gamma(z) .
\]
Let $m=N+n+1$. By Cauchy's inequality this integral converges absolutely, and
\[
|c_\alpha|^2\le C'\int(1+|z|)^{2m}\,\frac{|z^\alpha|^2}{\alpha!}\,d\gamma(z)\cdot\int(1+|z|)^{-2n-2}\,dz .
\]
In the coordinates $t_j=|z_j|^2$ the measure $|z^\alpha|^2(\alpha!)^{-1}d\gamma$ is a product of the measures $t_j^{\alpha_j}e^{-t_j}dt_j/\alpha_j!$. So its image under $z\mapsto|z|^2=t_1+\dots+t_n$ is the convolution of these measures. This is the measure $t^{k-1}e^{-t}dt/(k-1)!$ on $(0,\infty)$ with $k=|\alpha|+n$. For $k+m>0$ the integral of $t^m$ is $\Gamma(k+m)/\Gamma(k)\le C''k^m$. The function $(1+|z|)^{2m}$ is at most $|z|^{2m}$ for $m\le0$, and at most a constant times $1+|z|^{2m}$ for $m\ge0$. Hence $|c_\alpha|\le C'''(1+|\alpha|)^{m/2}$ for all $\alpha$. By Theorem~\ref{t:hermite} there is a tempered distribution $u$ with $u(h_\alpha)=c_\alpha$, and $Bu=F$. If the bound for $F$ is true for every negative $N$, then $u\in\mathcal S(\mathbb R^n)$.
\end{proof}

By (a) and \eqref{e:generating} the vector $\bar b_z$ has the norm $e^{|z|^2/2}$ in $L^2(\mathbb R^n)$. So $|F(z)|\le e^{|z|^2/2}\|F\|$ for all $F\in\mathcal F_n$, and we have equality for $F=B\bar b_z$, that is, for $F(w)=e^{\langle w,\bar z\rangle}$. By (b) and \eqref{e:generating} the operator $e^{-tH}$ corresponds to the map $F(z)\mapsto e^{-tn}F(e^{-2t}z)$.

\subsection*{Harmonic polynomials}

Let $\mathcal P_k$ be the space of the homogeneous polynomials of degree $k$ on $\mathbb R^n$ with complex coefficients, and let $\mathcal H_k$ be the space of all $P\in\mathcal P_k$ with $\Delta P=0$.

\begin{lemma}\label{l:harmonicdecomposition}\tagat{0K6U}\nobreak 
Every $P\in\mathcal P_k$ has exactly one representation $P(x)=\sum_{j\le k/2}|x|^{2j}P_j(x)$ with $P_j\in\mathcal H_{k-2j}$.
\end{lemma}

\begin{proof}
We consider $\mathcal P_k$ as a subspace of $\mathcal F_n$. By Theorem~\ref{t:bargmann}(a), (b), or directly for monomials, the multiplication by $z_j$ is the adjoint of $\partial_{z_j}$. So for $P\in\mathcal P_k$ and $Q\in\mathcal P_{k-2}$ the scalar product of $\Delta P$ and $Q$ is equal to that of $P$ and $\langle z,z\rangle Q$. Hence $\mathcal H_k$ is the orthogonal complement of $\langle z,z\rangle\mathcal P_{k-2}$ in $\mathcal P_k$. The lemma follows by induction on $k$, because the multiplication by $\langle z,z\rangle$ is injective.
\end{proof}

If a function $g(|x|)$ on $\mathbb R^N$ is integrable or square integrable, then its Fourier transform is invariant under rotations by Theorem~\ref{t:temperedfourier}(b), and so it has the form $G(|\xi|)$.

\begin{theorem}[Hecke, Bochner]\label{t:heckebochner}\tagat{0K6V}\index{Hecke-Bochner formula@Hecke–Bochner formula}\nobreak 
\begin{enumerate}
\item[(a)] Let $P\in\mathcal H_k$, and let $g$ be a measurable function on $(0,\infty)$ such that $P(x)g(|x|)$ belongs to $L^2(\mathbb R^n)$ and $P\ne0$. Then $y\mapsto g(|y|)$ belongs to $L^2(\mathbb R^{n+2k})$. If $G(|\eta|)$ is the Fourier transform of this function on $\mathbb R^{n+2k}$, then the Fourier transform of $P(x)g(|x|)$ on $\mathbb R^n$ is
\[
(-i)^k(2\pi)^{-k}\,P(\xi)\,G(|\xi|) .
\]
\item[(b)] For every $k$ let $P_{k,1},P_{k,2},\dots$ be a basis of $\mathcal H_k$ that is orthonormal in $L^2(S^{n-1})$. Every $f\in L^2(\mathbb R^n)$ is the sum of an orthogonal series of functions $P_{k,j}(x)g_{k,j}(|x|)$, and this representation is unique.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) In polar coordinates both conditions say that the integral of $|g(\rho)|^2\rho^{n+2k-1}$ over $(0,\infty)$ is finite. First let $g(\rho)=e^{-t\rho^2/2}$ with $t>0$. For $w\in\mathbb C^n$ the function $x\mapsto P(x+w)$ is a harmonic polynomial. So its mean value over every sphere with the centre $0$ is $P(w)$. By a shift of the domain of integration in $\mathbb C^n$ we get
\begin{align*}
\int P(x)\,e^{-t|x|^2/2-i\langle x,\xi\rangle}\,dx&=e^{-|\xi|^2/(2t)}\int P(x-i\xi/t)\,e^{-t|x|^2/2}\,dx\\
&=(2\pi/t)^{n/2}\,P(-i\xi/t)\,e^{-|\xi|^2/(2t)} .
\end{align*}
We have $P(-i\xi/t)=(-i)^kt^{-k}P(\xi)$ and $G(|\eta|)=(2\pi/t)^{n/2+k}e^{-|\eta|^2/(2t)}$. This proves the formula for these functions $g$. By the theorem of Plancherel both sides of the formula depend continuously on $g$ in the Hilbert space $L^2((0,\infty),\rho^{n+2k-1}d\rho)$. The linear combinations of the functions $e^{-t\rho^2/2}$ are dense in this space. For if $\int g(\rho)\,e^{-t\rho^2/2}\rho^{n+2k-1}d\rho=0$ for all $t>0$, then the function $\int_0^\infty g(\sqrt{2s})\,e^{-ts}(2s)^{(n+2k-2)/2}ds$ of $t$ is $0$ for $\operatorname{Re}t>0$, and by the uniqueness of the Fourier transform $g=0$ almost everywhere.

(b) If $P\in\mathcal H_k$ and $Q\in\mathcal H_l$, then Green's formula for the unit ball gives $(k-l)\int_{S^{n-1}}PQ\,d\sigma=0$, because the derivative of $P$ in the direction of the exterior normal is $kP$. So for $k\ne l$ the spaces $\mathcal H_k$ and $\mathcal H_l$ are orthogonal in $L^2(S^{n-1})$. By Lemma~\ref{l:harmonicdecomposition} the restrictions of all polynomials to $S^{n-1}$ are linear combinations of the $P_{k,j}$. By the theorem of Weierstrass they are dense in $C(S^{n-1})$. So the functions $P_{k,j}$ form an orthonormal basis of $L^2(S^{n-1})$. We apply this to $f(\rho\,\cdot\,)$ for almost every $\rho>0$ and get $f(\rho\omega)=\sum f_{k,j}(\rho)P_{k,j}(\omega)$ with $\sum|f_{k,j}(\rho)|^2=\int_{S^{n-1}}|f(\rho\omega)|^2d\sigma(\omega)$. We take $g_{k,j}(\rho)=\rho^{-k}f_{k,j}(\rho)$.
\end{proof}

For example, $P(x)e^{-|x|^2/2}$ with $P\in\mathcal H_k$ is an eigenfunction of the Fourier transformation with the eigenvalue $(2\pi)^{n/2}(-i)^k$. It is also an eigenfunction of $H$ with the eigenvalue $2k+n$. By Lemma~\ref{l:harmonicdecomposition} and Theorem~\ref{t:bargmann} the eigenspace of $H$ with the eigenvalue $2N+n$ is the direct sum of the spaces that $B$ maps to $\langle z,z\rangle^j\mathcal H_{N-2j}$, $j\le N/2$.

The function $G$ in Theorem~\ref{t:heckebochner} can be written as an integral with \emph{Bessel's function}\index{Bessel function} $J_\nu(s)=\sum_{m\ge0}\frac{(-1)^m(s/2)^{\nu+2m}}{m!\,\Gamma(\nu+m+1)}$. Let $f(|x|)\in L^1(\mathbb R^n)$. The Fourier transform of this function is $F_n(|\xi|)$ with
\begin{equation}\label{e:bessel}
F_n(\rho)=(2\pi)^{n/2}\rho^{1-n/2}\int_0^\infty f(r)\,J_{n/2-1}(r\rho)\,r^{n/2}\,dr .
\end{equation}
For we have $\int_{S^{n-1}}\omega_1^{2m}d\sigma=2\pi^{(n-1)/2}\,\Gamma(m+\frac12)/\Gamma(m+\frac n2)$. So we can integrate the exponential series term by term and get
\[
\int_{S^{n-1}}e^{-is\omega_1}d\sigma(\omega)=\sum_{m\ge0}\frac{(-1)^m\,2\pi^{n/2}\,(s/2)^{2m}}{m!\,\Gamma(m+\frac n2)}=(2\pi)^{n/2}s^{1-n/2}J_{n/2-1}(s) .
\]
For $n=1$ formula \eqref{e:bessel} says $F_1(\rho)=2\int_0^\infty f(r)\cos r\rho\,dr$, and for $n=3$ it says $F_3(\rho)=\frac{4\pi}\rho\int_0^\infty rf(r)\sin r\rho\,dr$. The series of Bessel's function shows that the derivative of $s^{-\nu}J_\nu(s)$ is $-s^{-\nu}J_{\nu+1}(s)$. So if $f(|x|)$ is also integrable on $\mathbb R^{n+2}$, then we can differentiate \eqref{e:bessel} under the integral and get
\[
F_{n+2}(\rho)=-\frac{2\pi}\rho\,F_n'(\rho) .
\]

\subsection*{Notes}

Our proofs of Theorems \ref{t:mehler} and \ref{t:hermite}(a) are those of Mehler \cite[p.~172--174]{Meh66}, who used the integral \eqref{e:gaussintegral} and let $r$ tend to $1$ to expand a function. Wiener \cite{Wie33} based the theory of the Fourier transformation on the Hermite functions. For the expansion of tempered distributions Simon \cite[p.~147]{Sim71} refers to Schwartz's book \cite{SchTD}. The formula \eqref{e:hermitestructure} and the short proof of the kernel theorem in Proposition~\ref{p:hermitematrix}(a) are in \cite{Sim71}. It is known that the maximum of $|h_k|$ on $\mathbb R$ is of the order $k^{-1/12}$ \cite[p.~142]{Sim71}, which is much better than the bound in our proof.

Theorem~\ref{t:bargmann} is due to Bargmann \cite{Bar61,Bar67}. Theorem~\ref{t:heckebochner}(a) is due to Bochner \cite[Theorem~2]{Boc51}, with a formula for $G$ that contains a Bessel function. The case of the function $e^{-|x|^2/2}$ gives transformation formulas for theta functions with harmonic polynomials; in \cite{Boc51} these are ascribed to Hecke and Schoeneberg. Hecke \cite[p.~403]{Hec17} proved for $n=3$ that every integral operator on the sphere whose kernel is a function of $\langle x,y\rangle$ multiplies the elements of $\mathcal H_k$ by a constant. Funk had derived the spherical harmonics as the eigenfunctions of these operators shortly before \cite[p.~136--146]{Fun16}.

\section{The Hausdorff-Young inequality}\label{s:hausdorffyoung}

For $1\le p\le2$ the Fourier transformation maps $L^p(\mathbb R^n)$ to $L^{p'}(\mathbb R^n)$, where $1/p+1/p'=1$. We prove this by interpolation between $p=1$ and $p=2$. For $p>2$ the Fourier transform of a function in $L^p(\mathbb R^n)$ is in general not a measure. We determine its order as a distribution. Then we return to $1<p<2$ and prove the inequality again with the best constant. It is attained by Gaussian functions, and only by them.

As in Theorem~\ref{t:bestyoung} let $A_p=(p^{1/p}/p'^{1/p'})^{1/2}$ for $1<p<\infty$.

\subsection*{Interpolation}

An \emph{integrable simple function} on a measure space is a finite linear combination of characteristic functions of sets of finite measure. These functions are dense in $L^p$ for $p<\infty$.

\begin{theorem}[M.~Riesz, Thorin]\label{t:interpolation}\tagat{0K79}\index{Riesz-Thorin theorem@Riesz–Thorin theorem}\nobreak 
Let $(M,\mu)$ and $(N,\nu)$ be $\sigma$-finite measure spaces, let $p_0,p_1,q_0,q_1\in[1,\infty]$ and $0<\theta<1$, and let
\[
\frac1p=\frac{1-\theta}{p_0}+\frac\theta{p_1},\qquad\frac1q=\frac{1-\theta}{q_0}+\frac\theta{q_1} .
\]
Let $T$ be a linear map from the integrable simple functions on $M$ to the measurable functions on $N$ with $\|Tf\|_{L^{q_j}}\le C_j\|f\|_{L^{p_j}}$ for $j=0,1$ and all $f$. Then $\|Tf\|_{L^q}\le C_0^{1-\theta}C_1^\theta\,\|f\|_{L^p}$ for all $f$.
\end{theorem}

\begin{proof}
We may assume that $C_0,C_1>0$. Let $f$ and $g$ be integrable simple functions on $M$ and $N$ with $\|f\|_{L^p}=\|g\|_{L^{q'}}=1$. It is enough to show that $|\int(Tf)\,g\,d\nu|\le C_0^{1-\theta}C_1^\theta$. We write $f=\sum_ka_kc_k1_{E_k}$ with disjoint sets $E_k$, $a_k>0$ and $|c_k|=1$. For $z\in\mathbb C$ let
\[
f_z=\sum_ka_k^{\alpha(z)}c_k1_{E_k},\qquad\alpha(z)=p\,\Bigl(\frac{1-z}{p_0}+\frac z{p_1}\Bigr) ,
\]
and $f_z=f$ if $p=\infty$. We define $g_z$ in the same way with the numbers $q',q_0',q_1'$. Then $f_\theta=f$ and $g_\theta=g$. If $\operatorname{Re}z=j$ with $j\in\{0,1\}$, then $|f_z|=|f|^{p/p_j}$ where $f\ne0$, so $\|f_z\|_{L^{p_j}}\le1$, and in the same way $\|g_z\|_{L^{q_j'}}\le1$. The function $F(z)=\int(Tf_z)\,g_z\,d\nu$ is a finite sum of the numbers $\int(T1_{E_k})1_{G_l}\,d\nu$ multiplied by exponential functions of $z$. So it is entire, it is bounded for $0\le\operatorname{Re}z\le1$, and $|F(z)|\le C_j$ for $\operatorname{Re}z=j$. For $\eps>0$ the function
\[
F(z)\,C_0^{z-1}\,C_1^{-z}\,e^{\eps(z^2-1)}
\]
tends to $0$ for $|\operatorname{Im}z|\to\infty$ in this strip, and it is bounded by $1$ on the boundary. By the maximum principle it is bounded by $1$ in the strip. For $\eps\to0$ we get $|F(\theta)|\le C_0^{1-\theta}C_1^\theta$.
\end{proof}

\begin{theorem}[Young, Hausdorff, Titchmarsh]\label{t:hausdorffyoung}\tagat{0K7A}\index{Hausdorff-Young inequality@Hausdorff–Young inequality}\nobreak 
Let $1\le p\le2$.
\begin{enumerate}
\item[(a)] The Fourier transform of a function $f\in L^p(\mathbb R^n)$ belongs to $L^{p'}(\mathbb R^n)$, and
\[
\|\hat f\|_{L^{p'}}\le(2\pi)^{n/p'}\,\|f\|_{L^p} .
\]
\item[(b)] Let $Q=(-\pi,\pi)^n$ with the measure $(2\pi)^{-n}dx$, and let $c_k(f)$ with $k\in\mathbb Z^n$ be the Fourier coefficients of $f\in L^1(Q)$. If $f\in L^p(Q)$, then the norm of $(c_k(f))$ in $\ell^{p'}(\mathbb Z^n)$ is at most $\|f\|_{L^p(Q)}$. Conversely, for every sequence $(c_k)\in\ell^p(\mathbb Z^n)$ the series $\sum c_ke^{i\langle k,x\rangle}$ converges in $L^{p'}(Q)$, and the norm of the sum is at most the norm of $(c_k)$.
\item[(c)] Let $1\le r,q\le\infty$, and suppose that $\|\hat\varphi\|_{L^q}\le C\,\|\varphi\|_{L^r}$ for all $\varphi\in\mathcal S(\mathbb R^n)$ with a number $C$. Then $r\le2$ and $q=r'$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) For $p=1$ and $p=2$ we know this. For the other $p$ we apply Theorem~\ref{t:interpolation} with $p_0=1$, $q_0=\infty$, $C_0=1$ and $p_1=q_1=2$, $C_1=(2\pi)^{n/2}$. Then $1/p=1-\theta/2$, $1/q=\theta/2=1/p'$ and $C_1^\theta=(2\pi)^{n/p'}$. So the inequality is true for integrable simple functions. If such functions converge to $f$ in $L^p(\mathbb R^n)$, then their Fourier transforms converge in $L^{p'}(\mathbb R^n)$, and in $\mathcal S'(\mathbb R^n)$ they converge to $\hat f$.

(b) In the same way both statements follow from $|c_k(f)|\le\|f\|_{L^1(Q)}$, $|\sum c_ke^{i\langle k,x\rangle}|\le\sum|c_k|$ and the theorem of Parseval.

(c) For $a\in\mathbb C$ with $\operatorname{Re}a>0$ let $g_a(x)=e^{-a|x|^2/2}$. By Theorem~\ref{t:gaussians} we have $|\hat g_a(\xi)|=(2\pi/|a|)^{n/2}e^{-\operatorname{Re}(1/a)|\xi|^2/2}$. For $a=t>0$ the quotient of $\|\hat g_a\|_{L^q}$ and $\|g_a\|_{L^r}$ is a constant times the power of $t$ with the exponent $\frac n2(-1+\frac1q+\frac1r)$. So this exponent is $0$, that is, $q=r'$. For $a=1+is$ with $s\in\mathbb R$ we have $\operatorname{Re}(1/a)=1/(1+s^2)$, and the quotient is a constant times $(1+s^2)^{-n/4+n/(2q)}$. Since this is bounded for $s\to\infty$, we have $q\ge2$.
\end{proof}

\subsection*{Exponents larger than 2}

\begin{theorem}\label{t:largeexponents}\tagat{0K7B}\nobreak 
Let $2<p\le\infty$, and let $k\ge0$ be an integer.
\begin{enumerate}
\item[(a)] If $k>n(\frac12-\frac1p)$, then the Fourier transform of every function in $L^p(\mathbb R^n)$ is a distribution of order at most $k$.
\item[(b)] If $k\le n(\frac12-\frac1p)$, then there is a function $f\in L^p(\mathbb R^n)$ such that on every non-empty open set the order of $\hat f$ is larger than $k$. For $p=\infty$ there is a continuous function $f$ with this property that tends to $0$ at infinity.
\end{enumerate}
\end{theorem}

In particular, for every $p>2$ there is a function $f\in L^p(\mathbb R^n)$ such that $\hat f$ is not a measure on any non-empty open set.

\begin{proof}
Let $s=p'$, so that $1\le s<2$, and let $\kappa=n(\frac12-\frac1p)=n(\frac1s-\frac12)$. For $\varphi\in C_c^\infty(\mathbb R^n)$ let $|\varphi|_k$ be the sum of $\sup|\partial^\alpha\varphi|$ over all $\alpha$ with $|\alpha|\le k$. For $f\in L^p(\mathbb R^n)$ we have $\hat f(\varphi)=\int f\hat\varphi\,dx$.

(a) Let $1/s=1/2+1/t$. Then $t=n/\kappa$ and $kt>n$. For all $\varphi\in C_c^\infty(K)$ with a compact set $K$ we get from H\"older's inequality and the theorem of Plancherel
\[
\|\hat\varphi\|_{L^s}\le\bigl\|(1+|\xi|^2)^{-k/2}\bigr\|_{L^t}\,\bigl\|(1+|\xi|^2)^{k/2}\hat\varphi\bigr\|_{L^2}\le C_K\,|\varphi|_k .
\]
So $|\hat f(\varphi)|\le C_K\|f\|_{L^p}|\varphi|_k$.

(b) \emph{Step 1.} We show that for every ball $B$ and every number $C$ there is a function $\varphi\in C_c^\infty(B)$ with $\|\hat\varphi\|_{L^s}>C\,|\varphi|_k$. Let $\chi\ne0$ be a function in $C_c^\infty(\mathbb R^n)$ with support in the unit ball. For $0<r\le1$, $\lambda\ge r^{-2}$ and $y\in\mathbb R^n$ let
\[
\varphi(x)=(\lambda r)^{-k}\,e^{i\lambda|x-y|^2/2}\,\chi\Bigl(\frac{x-y}r\Bigr) .
\]
In this step $c$ and $C$ denote positive numbers that depend only on $n$, $k$, $s$ and $\chi$, and that need not be the same in different formulas. As a function of $x'=(x-y)/r$ we have $\varphi=(\lambda r)^{-k}e^{i\mu|x'|^2/2}\chi(x')$ with $\mu=\lambda r^2\ge1$. The derivatives of order $j$ with respect to $x'$ are at most $C(\lambda r)^{-k}\mu^j$. So the derivatives of $\varphi$ of order $j\le k$ are at most $C(\lambda r)^{j-k}$. Since $\lambda r\ge1$, we have
\begin{equation}\label{e:chirpbound}
|\varphi|_k\le C .
\end{equation}
By Theorem~\ref{t:gaussians} the Fourier transform of $e^{i\lambda|x|^2/2}$ has the constant absolute value $(2\pi/\lambda)^{n/2}$, and the norm of the Fourier transform of $\chi(x/r)$ in $L^1(\mathbb R^n)$ does not depend on $r$. Hence
\begin{equation}\label{e:chirpsup}
\sup|\hat\varphi|\le C(\lambda r)^{-k}\lambda^{-n/2},\qquad\|\hat\varphi\|_{L^2}^2=c\,(\lambda r)^{-2k}r^n .
\end{equation}
We have $\|\hat\varphi\|_{L^2}^2\le\|\hat\varphi\|_{L^s}^s\,\sup|\hat\varphi|^{2-s}$. So
\begin{equation}\label{e:chirpnorm}
\|\hat\varphi\|_{L^s}^s\ge c\,(\lambda r)^{-ks}\,r^n\lambda^{n(2-s)/2}=c\,r^{ns/2}(\lambda r)^{s(\kappa-k)}\ge c\,r^{ns/2} .
\end{equation}

There is a number $c_B>0$ such that for all small $r$ the ball $B$ contains $N\ge c_Br^{-n}$ disjoint closed balls of radius $r$. Let $y_1,\dots,y_N$ be their centres, let $\varphi_i$ be the function $\varphi$ for $y=y_i$ and $\lambda=\lambda_i$, and let $\varphi=\varphi_1+\dots+\varphi_N$. The supports are disjoint, so \eqref{e:chirpbound} is true for the sum. We choose $\lambda_1,\lambda_2,\dots$ one after the other such that
\[
\|\hat\varphi_1+\dots+\hat\varphi_i\|_{L^s}^s\ge\tfrac12\,i\,c\,r^{ns/2}
\]
with the number $c$ in \eqref{e:chirpnorm}. This is possible. For let $G=\hat\varphi_1+\dots+\hat\varphi_{i-1}$ and $\delta>0$. There is a bounded set $D$ such that the norm of $G$ in $L^s(\mathbb R^n\setminus D)$ is less than $\delta$. For $\lambda_i\to\infty$ the function $\hat\varphi_i$ converges to $0$ uniformly, and then its norm in $L^s(D)$ becomes less than $\delta$. So the norm of $G+\hat\varphi_i$ is at least $\|G\|_{L^s}-2\delta$ in $L^s(D)$ and at least $\|\hat\varphi_i\|_{L^s}-2\delta$ in $L^s(\mathbb R^n\setminus D)$. The sum of the powers with the exponent $s$ of these two numbers is at least $\|G\|_{L^s}^s+\frac12c\,r^{ns/2}$ if $\delta$ is small.

For $i=N$ we get $\|\hat\varphi\|_{L^s}^s\ge\frac12c\,c_B\,r^{ns/2-n}$. Since $s<2$, this tends to $\infty$ for $r\to0$, while $|\varphi|_k$ remains bounded.

\emph{Step 2.} Let $L$ be the space $L^p(\mathbb R^n)$ for $p<\infty$, and the space of the continuous functions that tend to $0$ at infinity for $p=\infty$. In both cases $\|h\|_{L^s}$ is the supremum of $|\int fh\,dx|$ for all $f\in L$ of norm at most $1$. For a ball $B$ and $j\in\mathbb N$ let $L_{B,j}$ be the set of all $f\in L$ with $|\hat f(\varphi)|\le j\,|\varphi|_k$ for all $\varphi\in C_c^\infty(B)$. It is closed and convex, and $-f\in L_{B,j}$ for $f\in L_{B,j}$. If it had an interior point, then it would contain all $f\in L$ with norm at most $\rho$ for a number $\rho>0$, and we would have $\|\hat\varphi\|_{L^s}\le(j/\rho)\,|\varphi|_k$ for all $\varphi\in C_c^\infty(B)$. This contradicts Step~1. So by Baire's theorem there is a function $f\in L$ that belongs to no $L_{B,j}$ for which the centre and the radius of $B$ are rational. If the order of $\hat f$ on a non-empty open set $Y$ were at most $k$, then $f$ would be in $L_{B,j}$ for some $j$ and for every ball $B$ whose closure is a subset of $Y$.
\end{proof}

\subsection*{The best constant}

\begin{lemma}\label{l:tensornorm}\tagat{0K7C}\nobreak 
Let $1<p\le q<\infty$, and let $S:L^p(\mathbb R^m)\to L^q(\mathbb R^m)$ and $T:L^p(\mathbb R^n)\to L^q(\mathbb R^n)$ be bounded linear maps different from $0$.
\begin{enumerate}
\item[(a)] There is exactly one bounded linear map $S\otimes T:L^p(\mathbb R^{m+n})\to L^q(\mathbb R^{m+n})$ with $(S\otimes T)(\varphi\otimes\psi)=S\varphi\otimes T\psi$ for all $\varphi$ and $\psi$. Its norm is $\|S\|\|T\|$. For every $F\in L^p(\mathbb R^{m+n})$ there is a measurable function $K$ on $\mathbb R^{m+n}$ such that $K(\cdot,y)=S(F(\cdot,y))$ for almost all $y$ and $((S\otimes T)F)(\xi,\cdot)=T(K(\xi,\cdot))$ for almost all $\xi$.
\item[(b)] Suppose that $\|(S\otimes T)F\|_{L^q}=\|S\|\,\|T\|\,\|F\|_{L^p}$. Then $\|T(K(\xi,\cdot))\|_{L^q}=\|T\|\,\|K(\xi,\cdot)\|_{L^p}$ for almost all $\xi$. If $p<q$, then there are measurable functions $a$ and $b$ with $|K(\xi,y)|=a(\xi)\,b(y)$ for almost all $(\xi,y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $F=\sum\varphi_j\otimes\psi_j$ be a finite sum. These functions are dense in $L^p(\mathbb R^{m+n})$. Let $K=\sum S\varphi_j\otimes\psi_j$ and $G=\sum S\varphi_j\otimes T\psi_j$. Then $K(\cdot,y)=S(F(\cdot,y))$ and $G(\xi,\cdot)=T(K(\xi,\cdot))$, and we get
\begin{equation}\label{e:tensorchain}
\begin{aligned}
\|G\|_{L^q}^q&\le\|T\|^q\int\Bigl(\int|K(\xi,y)|^p\,dy\Bigr)^{q/p}d\xi\\
&\le\|T\|^q\Bigl(\int\Bigl(\int|K(\xi,y)|^q\,d\xi\Bigr)^{p/q}dy\Bigr)^{q/p}\le\|T\|^q\|S\|^q\|F\|_{L^p}^q .
\end{aligned}
\end{equation}
The second inequality is Minkowski's inequality for the function $|K|^p$ and the exponent $q/p\ge1$. Every $F\in L^p(\mathbb R^{m+n})$ is the sum of a series of functions $F_j$ of this kind such that $\sum\|F_j\|_{L^p}<\infty$. By \eqref{e:tensorchain} the series of the functions $K_j(\cdot,y)$ converges in $L^q(\mathbb R^m)$ for almost all $y$, and the series of the functions $K_j(\xi,\cdot)$ converges in $L^p(\mathbb R^n)$ for almost all $\xi$. So we get a function $K$ for $F$, and \eqref{e:tensorchain} is true for all $F$. The products $F=\varphi\otimes\psi$ show that the norm of $S\otimes T$ is not smaller than $\|S\|\|T\|$.

(b) Now there is equality everywhere in \eqref{e:tensorchain}. In the first inequality this gives the first statement. Let $p<q$, $r=q/p$, $H=|K|^p$ and $M(\xi)=\int H(\xi,y)\,dy$. By H\"older's inequality
\[
\int M^r\,d\xi=\iint H(\xi,y)\,M(\xi)^{r-1}\,d\xi\,dy\le\|M\|_{L^r}^{r-1}\int\|H(\cdot,y)\|_{L^r}\,dy .
\]
This is a proof of Minkowski's inequality. Since there is equality, there is equality in H\"older's inequality for almost all $y$, and therefore $H(\cdot,y)$ is a multiple of $M$ for almost all $y$.
\end{proof}

\begin{theorem}[Babenko, Beckner, Lieb]\label{t:beckner}\tagat{0K7D}\index{Hausdorff-Young inequality with the best constant@Hausdorff–Young inequality with the best constant}\nobreak 
Let $1<p<2$. For all $f\in L^p(\mathbb R^n)$ we have
\begin{equation}\label{e:beckner}
\|\hat f\|_{L^{p'}}\le(2\pi)^{n/p'}A_p^n\,\|f\|_{L^p} .
\end{equation}
There is equality if and only if $f=0$ or $f(x)=e^{-\langle Ax,x\rangle/2+\langle b,x\rangle+c}$ for almost all $x$, with a positive definite real symmetric matrix $A$, $b\in\mathbb C^n$ and $c\in\mathbb C$.
\end{theorem}

If $p'=2k$ with an integer $k\ge2$, then the inequality follows from Theorem~\ref{t:bestyoung}. For $\hat f^k$ is the Fourier transform of the convolution $f*\dots*f$ of $k$ functions, and $k/p=k-1+\frac12$. So
\[
\|\hat f\|_{L^{2k}}^k=\|\hat f^k\|_{L^2}=(2\pi)^{n/2}\|f*\dots*f\|_{L^2}\le(2\pi)^{n/2}A_p^{kn}\,\|f\|_{L^p}^k .
\]
The proof for all $p$ uses the following idea. If $f$ is a function for which there is equality, then $f\otimes f$ is such a function in $2n$ variables. The Fourier transformation commutes with rotations. So the function $f((x+y)/\sqrt2)\,f((x-y)/\sqrt2)$ has the same property, and this gives many functions in $n$ variables with this property. If we repeat this, then we are led to a Gaussian function, as in the central limit theorem.

\begin{proof}
Let $q=p'$. We have $2<q<\infty$.

\emph{Step 1: Gaussian functions.} Let $n=1$ and $g_a(x)=e^{-ax^2/2}$ with $\operatorname{Re}a>0$. By Theorem~\ref{t:gaussians} we have $\hat g_a(\xi)=(2\pi/a)^{1/2}e^{-\xi^2/(2a)}$. The integral of $e^{-tx^2/2}$ is $(2\pi/t)^{1/2}$, and $\operatorname{Re}(1/a)=\operatorname{Re}a/|a|^2$. From this we get
\begin{equation}\label{e:gaussquotient}
\frac{\|\hat g_a\|_{L^q}}{\|g_a\|_{L^p}}=(2\pi)^{1/q}A_p\,\Bigl(\frac{\operatorname{Re}a}{|a|}\Bigr)^{1/2-1/q}\le(2\pi)^{1/q}A_p .
\end{equation}

\emph{Step 2: an operator for which there is equality.} Let $n=1$ and $\eps>0$, and let
\[
Tf(\xi)=e^{-\eps\xi^2}\int e^{-ix\xi-\eps x^2}f(x)\,dx .
\]
By Proposition~\ref{p:compactkernel} this is a compact operator from $L^p(\mathbb R)$ to $L^q(\mathbb R)$. We call $f\in L^p(\mathbb R)$ a \emph{maximizer}\index{maximizer} if $f\ne0$ and $\|Tf\|_{L^q}=\|T\|\|f\|_{L^p}$. Let $\mathcal M$ be the set of the functions $Tf$ for all maximizers $f$, together with $0$. The elements of $\mathcal M$ are smooth functions with $|h(\xi)|\le Ce^{-\eps\xi^2}$.

(i) \emph{Let $f_1,f_2,\dots$ be functions with $\|f_j\|_{L^p}=1$ and $\|Tf_j\|_{L^q}\to\|T\|$. Then a subsequence of the functions $Tf_j$ converges in $L^q(\mathbb R)$ to an element of $\mathcal M$ that is not $0$.} For a subsequence of the $f_j$ converges weakly to a function $f$ with $\|f\|_{L^p}\le1$, and then $Tf_j\to Tf$ in $L^q(\mathbb R)$, because $T$ is compact. Hence $\|Tf\|_{L^q}=\|T\|$, and $f$ is a maximizer. So there are maximizers, and $\mathcal M$ is a closed subset of $L^q(\mathbb R)$.

(ii) \emph{If $h\in\mathcal M$ and $\eta\in\mathbb R$, then the function $\xi\mapsto h((\eta+\xi)/\sqrt2)\,h((\eta-\xi)/\sqrt2)$ belongs to $\mathcal M$.} Let $h=Tf$ with a maximizer $f$, and let
\[
F(x,y)=f\Bigl(\frac{x+y}{\sqrt2}\Bigr)f\Bigl(\frac{x-y}{\sqrt2}\Bigr) .
\]
The kernel of $T\otimes T$ is $e^{-\eps|\zeta|^2-i\langle z,\zeta\rangle-\eps|z|^2}$ with $z,\zeta\in\mathbb R^2$. It does not change if we apply the same orthogonal map to $z$ and $\zeta$. So
\[
((T\otimes T)F)(\eta,\xi)=h\Bigl(\frac{\eta+\xi}{\sqrt2}\Bigr)h\Bigl(\frac{\eta-\xi}{\sqrt2}\Bigr),
\]
and the norm of this function is $\|h\|_{L^q}^2=\|T\|^2\|F\|_{L^p}$. By Lemma~\ref{l:tensornorm}(b) the assertion is true for almost all $\eta$. The function depends continuously on $\eta$ in $L^q(\mathbb R)$, and $\mathcal M$ is closed. So the assertion is true for all $\eta$.

(iii) \emph{There is a number $c\in\mathbb C$ such that $e^{-c\xi^2}$ belongs to $\mathcal M$.} We take $h\in\mathcal M$ and $\eta$ with $h(\eta/\sqrt2)\ne0$. If we divide the function in (ii) by its value at $0$, then we get an even function $h_0\in\mathcal M$ with $h_0(0)=1$. We apply (ii) with $\eta=0$ to $h_0$, then to the result, and so on. So the functions
\[
h_j(\xi)=h_0(2^{-j/2}\xi)^{2^j}
\]
belong to $\mathcal M$. Since $h_0(\xi)=1-c\,\xi^2+O(|\xi|^3)$ for $\xi\to0$ with a number $c$, we have $h_j(\xi)\to e^{-c\xi^2}$ for all $\xi$. By (i) a subsequence of the functions $h_j/\|h_j\|_{L^q}$ converges in $L^q(\mathbb R)$ and almost everywhere to an element of $\mathcal M$ that is not $0$. So for this subsequence the numbers $1/\|h_j\|_{L^q}$ converge, the limit is not $0$, and $e^{-c\xi^2}\in\mathcal M$.

(iv) \emph{We have $\|T\|\le(2\pi)^{1/q}A_p$.} Let $f$ be a maximizer with $Tf(\xi)=e^{-c\xi^2}$. The function $g(x)=e^{-\eps x^2}f(x)$ belongs to $L^1(\mathbb R)$, and $\hat g(\xi)=e^{-(c-\eps)\xi^2}$. This tends to $0$ at infinity. So $\operatorname{Re}(c-\eps)>0$, and $g$ is a multiple of $g_a$ with $a=1/(2(c-\eps))$. Since $|Tf|\le|\hat g|$ and $|g|\le|f|$, we get $\|T\|\le\|\hat g\|_{L^q}/\|g\|_{L^p}$, and the assertion follows from \eqref{e:gaussquotient}.

\emph{Step 3: the inequality.} Let $n=1$ and $f\in L^p(\mathbb R)$. For $\eps\to0$ we have $e^{-\eps x^2}f\to f$ in $L^p(\mathbb R)$, and by Theorem~\ref{t:hausdorffyoung}(a) the functions $Tf$ converge to $\hat f$ in $L^q(\mathbb R)$. So \eqref{e:beckner} follows from (iv). If $S$ and $T$ are the Fourier transformations on $\mathbb R^m$ and $\mathbb R^n$, then $S\otimes T$ is the Fourier transformation on $\mathbb R^{m+n}$. So by Lemma~\ref{l:tensornorm}(a) the inequality is true for all $n$.

\emph{Step 4: equality.} The quotient $\|\hat f\|_{L^q}/\|f\|_{L^p}$ does not change if we translate $f$, multiply it by $e^{i\langle x,\eta\rangle}$ with $\eta\in\mathbb R^n$, or replace it by $f\circ R$ with an invertible real matrix $R$. By these operations and by multiplication with a number every function $f$ in the theorem becomes $g(x)=e^{-|x|^2/2}$. For $g$ there is equality by \eqref{e:gaussquotient}.

Conversely, let $f\ne0$ be a function with equality in \eqref{e:beckner}. For $x,y\in\mathbb R^n$ let $F(x,y)=f((x+y)/\sqrt2)\,g((x-y)/\sqrt2)$. The Fourier transform of $F$ is $\hat f((\xi+\eta)/\sqrt2)\,\hat g((\xi-\eta)/\sqrt2)$. So there is equality for $F$ in $2n$ variables, and we can apply Lemma~\ref{l:tensornorm}(b), where $S=T$ is the Fourier transformation on $\mathbb R^n$. With $x=\sqrt2\,t-y$ we get
\begin{align*}
K(\xi,y)&=\int e^{-i\langle x,\xi\rangle}F(x,y)\,dx=2^{n/2}e^{i\langle y,\xi\rangle}\int e^{-i\sqrt2\langle t,\xi\rangle}f(t)\,e^{-|t-\sqrt2y|^2/2}\,dt\\
&=2^{n/2}e^{i\langle y,\xi\rangle-|y|^2}\,\Phi(\sqrt2(y-i\xi)),\qquad\Phi(z)=\int f(t)\,e^{\langle t,z\rangle-|t|^2/2}\,dt .
\end{align*}
$\Phi$ is an entire function on $\mathbb C^n$. By Lemma~\ref{l:tensornorm}(b) $|\Phi(y-i\xi)|$ is almost everywhere the product of a function of $y$ and a function of $\xi$. Since $\Phi$ is continuous, it follows that
\[
|\Phi(y-i\xi)|\,|\Phi(y'-i\xi')|=|\Phi(y-i\xi')|\,|\Phi(y'-i\xi)|\qquad(y,y',\xi,\xi'\in\mathbb R^n) .
\]
If $\Phi(y-i\xi)=0$ for some $y$ and $\xi$, then $\Phi(y-i\xi')=0$ for all $\xi'$ or $\Phi(y'-i\xi)=0$ for all $y'$. In both cases $\Phi=0$. But $\Phi(-i\xi)$ is the Fourier transform of $fg$, so this is not possible. Hence $\Phi$ has no zeros, and $\log|\Phi(y-i\xi)|=a(y)+b(\xi)$ with smooth functions $a$ and $b$. Locally this is the real part of a holomorphic function of $z=y-i\xi$. So it is annihilated by
\[
4\,\partial_{z_j}\partial_{\bar z_k}=(\partial_{y_j}+i\partial_{\xi_j})(\partial_{y_k}-i\partial_{\xi_k}) ,
\]
that is, $\partial_{y_j}\partial_{y_k}a(y)+\partial_{\xi_j}\partial_{\xi_k}b(\xi)=0$ for all $j$ and $k$. So these derivatives are constant, and there are a real symmetric matrix $H$, $\beta\in\mathbb C^n$ and $\gamma\in\mathbb R$ with
\[
\log|\Phi(z)|=\operatorname{Re}\bigl(\tfrac12\langle Hz,z\rangle+\langle\beta,z\rangle+\gamma\bigr) .
\]
Therefore $\Phi(-i\xi)$ is a multiple of $e^{-\langle H\xi,\xi\rangle/2-i\langle\beta,\xi\rangle}$. As the Fourier transform of an integrable function it tends to $0$ at infinity, so $H$ is positive definite. By the inversion formula and a shift of the domain of integration $f(x)g(x)$ is a multiple of $e^{-\langle H^{-1}(x-\beta),x-\beta\rangle/2}$. So $f$ has the form in the theorem with $A=H^{-1}-1$, and this matrix is positive definite because $f\in L^p(\mathbb R^n)$.
\end{proof}

\subsection*{Notes}

M.~Riesz proved Theorem~\ref{t:interpolation} for matrices and $p_j\le q_j$ \cite{RiM26}. The proof with the theorem on the three lines is due to Thorin \cite{Tho48}. Young proved the inequality of Theorem~\ref{t:hausdorffyoung}(b) for even $p'$, Hausdorff \cite{Hau23} proved it for all $p$, and Titchmarsh \cite{Tit25} transferred it to Fourier integrals.

Theorem~\ref{t:largeexponents}(a) is in \cite[p.~242]{HorI}, and for $k<n(\frac12-\frac1p)$ part (b) is contained in \cite[Theorem~7.6.6]{HorI}, where the functions $e^{i\lambda|x|^2/2}\chi$ are also used. The case $k=n(\frac12-\frac1p)$ is not mentioned there, but it is known. For $p=\infty$ it corresponds to the theorem of Wainger \cite{Wai65} that for even $n$ there are periodic functions in $C^{n/2}$ whose Fourier series do not converge absolutely. Kislyakov proved that for all numbers $c_k$ with $\sum|c_k|^2|k|^{2m}<\infty$ there is a periodic function $f\in C^m$ with $|c_k(f)|\ge|c_k|$ for all $k$, and this gives the case of equality for all $p$. We have taken these two statements from the paper \cite[Theorems 1.1 and 1.6]{SaTi25}, which contains a complete description by moduli of continuity.

Babenko \cite{Bab61} found the best constant for even $p'$, and Beckner \cite{Bec75} for all $p$. Beckner's proof uses Mehler's kernel for imaginary $r$ and approximates the Gaussian measure by the distributions of sums of independent variables with the values $1$ and $-1$. Our proof follows Lieb \cite{Lie90}, who proved that Gaussian functions are the only maximizers for a large class of operators whose kernels are exponential functions of quadratic polynomials. Part (a) of Lemma~\ref{l:tensornorm} is due to Beckner; part (b) and the function $\Phi$ are taken from Lieb's proof. He repeats the rotation for the maximizers themselves and uses that they are analytic; we do it for their images under $T$. For the uniqueness he shows that $\Phi$ has no zeros and uses that its order is $2$; we use that $\log|\Phi|$ is a sum of a function of $y$ and a function of $\xi$. Christ \cite{Chr14} proved a sharper inequality, which contains the distance of $f$ from the set of Gaussian functions.

\section{The uncertainty principle}\label{s:uncertainty}

A function and its Fourier transform cannot both be concentrated on small sets. This principle has several exact forms, and they differ in the way in which the concentration is measured. We first use the entropy and the variance, then the decrease at infinity, and then the measure of the set where the function is not $0$. At the end we describe the sets $E$ such that every square integrable function with bounded spectrum is controlled by its restriction to $E$.

\subsection*{Entropy and variance}

The entropy of a probability density $\varrho$ is $-\int\varrho\log\varrho\,dx$. It is large if $\varrho$ is spread over a large set, and it is close to $-\infty$ if $\varrho$ is concentrated on a small set. If we differentiate the inequality of Theorem~\ref{t:beckner} at $p=2$, where there is equality for all functions, then we get an inequality for the entropies of $|f|^2$ and $|\hat f|^2$. We put $0\log0=0$.

\begin{corollary}[Hirschman, Beckner]\label{c:entropy}\tagat{0K7E}\index{entropic uncertainty}\nobreak 
Let $f\in L^2(\mathbb R^n)$ with $\|f\|_{L^2}=1$, and let $g=(2\pi)^{-n/2}\hat f$, so that $\|g\|_{L^2}=1$. Suppose that $f\in L^r(\mathbb R^n)$ for some $r<2$ and that $|f|^2\log|f|^2$ is integrable. Then
\[
-\int|f|^2\log|f|^2\,dx-\int|g|^2\log|g|^2\,d\xi\ge n(1+\log\pi) .
\]
For $f(x)=\pi^{-n/4}e^{-|x|^2/2}$ there is equality.
\end{corollary}

\begin{proof}
We may assume that $r>1$. For $0\le s\le1/r-1/2$ let $1/p=1/2+s$ and $1/q=1/2-s$. Then $q=p'$, and Theorem~\ref{t:beckner} says that
\[
\log\|g\|_{L^q}-\log\|f\|_{L^p}\le-ns\log(2\pi)+\tfrac n2\bigl(\ell(\tfrac12-s)-\ell(\tfrac12+s)\bigr),\qquad\ell(t)=t\log t .
\]
For $s=0$ both sides are $0$. The derivative of the right side at $s=0$ is $-n\log(2\pi)+n(\log2-1)=-n(1+\log\pi)$.

For $t\ge0$ the difference quotient $(t^p-t^2)/(p-2)$ is the mean value of $t^\sigma\log t$ for $\sigma$ between $p$ and $2$. This is an increasing function of $\sigma$. So for $p\nearrow2$ and for $q\searrow2$ the difference quotients converge monotonically to $t^2\log t$. By the theorem on monotone convergence the derivative of $\int|f|^p\,dx$ at $p=2$ from the left is $\int|f|^2\log|f|\,dx$, and the derivative of $\int|g|^q\,d\xi$ at $q=2$ from the right is $\int|g|^2\log|g|\,d\xi$, which can be $-\infty$. Since $dp/ds=-4$ and $dq/ds=4$ for $s=0$, the derivative of the left side at $s=0$ is
\[
2\int|g|^2\log|g|\,d\xi+2\int|f|^2\log|f|\,dx .
\]
It is not greater than the derivative of the right side. For the function $f(x)=\pi^{-n/4}e^{-|x|^2/2}$ we have $g=f$, and both entropies are $\frac n2(1+\log\pi)$.
\end{proof}

\begin{proposition}[Heisenberg, Kennard, Weyl]\label{p:heisenberg}\tagat{0K7F}\index{Heisenberg's inequality}\nobreak 
For $f\in L^2(\mathbb R^n)$ and $a,b\in\mathbb R^n$ we have
\[
\int|x-a|^2|f|^2\,dx\cdot\int|\xi-b|^2|\hat f|^2\,d\xi\ge\frac{n^2}4\,(2\pi)^n\Bigl(\int|f|^2\,dx\Bigr)^2 .
\]
If both integrals are finite, then there is equality if and only if $f(x)=c\,e^{-t|x-a|^2+i\langle x,b\rangle}$ with $t>0$ and $c\in\mathbb C$.
\end{proposition}

\begin{proof}
We may replace $f(x)$ by $e^{-i\langle x,b\rangle}f(x+a)$, so let $a=b=0$. Let both integrals be finite. Then $x_jf$ and $\partial_jf$ belong to $L^2(\mathbb R^n)$, and the second integral is $(2\pi)^n\int|\nabla f|^2dx$. If $f\in C_c^\infty(\mathbb R^n)$, then
\[
n\int|f|^2\,dx=-\sum_j\int x_j\,\partial_j(f\bar f)\,dx=-2\operatorname{Re}\sum_j\int x_j\bar f\,\partial_jf\,dx .
\]
This is true for all $f$ with $f,x_jf,\partial_jf\in L^2(\mathbb R^n)$. For we can multiply $f$ by $\chi(\eps x)$ with $\chi\in C_c^\infty(\mathbb R^n)$, $\chi=1$ near $0$, and then regularize it, and all integrals converge. Now the inequality follows from the inequality of Cauchy and Schwarz. If there is equality and $f\ne0$, then $\partial_jf=-2tx_jf$ for all $j$ with a number $t>0$. So all derivatives of $e^{t|x|^2}f$ are $0$, and $f(x)=c\,e^{-t|x|^2}$. For these functions there is equality.
\end{proof}

The inequality also follows from Corollary~\ref{c:entropy}. For among all probability densities with $\int|x|^2\varrho\,dx=n\tau$ the Gaussian density has the largest entropy, and this is $\frac n2\log(2\pi e\tau)$.

\subsection*{Rapid decrease}

If $f(x)=e^{-\langle Ax,x\rangle/2}$ with a positive definite matrix $A$, then $f(x)\hat f(\xi)e^{|\langle x,\xi\rangle|}$ is bounded. The next theorem says that $f$ and $\hat f$ cannot be essentially smaller, and that this property is characteristic for Gaussian functions.

\begin{theorem}[Beurling, H\"ormander, Bonami, Demange, Jaming]\label{t:beurling}\tagat{0K7G}\index{Beurling's theorem}\nobreak 
Let $f\in L^2(\mathbb R^n)$ with $f\ne0$, and let $N\ge0$. The integral
\begin{equation}\label{e:beurling}
\iint|f(x)|\,|\hat f(\xi)|\,(1+|x|+|\xi|)^{-N}\,e^{|\langle x,\xi\rangle|}\,dx\,d\xi
\end{equation}
is finite if and only if $f(x)=P(x)\,e^{-\langle Ax,x\rangle/2}$ almost everywhere with a positive definite real symmetric matrix $A$ and a polynomial $P$ of degree less than $(N-n)/2$. So for $N\le n$ it is never finite.
\end{theorem}

\begin{proof}
\emph{Step 1: two entire functions.} Let the integral be finite. For $w\in\mathbb C^n$ let
\[
g(w)=\int\hat f(\eta)\,e^{-|\eta|^2/2+i\langle w,\eta\rangle}\,d\eta .
\]
This is an entire function. By Cauchy's inequality $|g(w)|\le C\,e^{|w|^2}$. For $x\in\mathbb R^n$ the number $g(x)$ is a constant multiple of $\int f(t)\,e^{-|x-t|^2/2}dt$, and for all $\theta\in\mathbb R$ we have $|g(e^{i\theta}x)|\le\int|\hat f(\eta)|e^{-|\eta|^2/2+|\langle x,\eta\rangle|}d\eta$. So
\[
|g(x)\,g(e^{i\theta}x)|\le C\sum_\pm\iint|f(t)|\,|\hat f(\eta)|\,e^{-|x-t|^2/2-|\eta|^2/2\pm\langle x,\eta\rangle}\,dt\,d\eta .
\]
The exponent is $\pm\langle t,\eta\rangle-\frac12|x-t\mp\eta|^2$. Let $v=\pm\eta$. We show that
\[
(1+|t|+|v|)^N\,e^{\langle t,v\rangle-|\langle t,v\rangle|-\frac12|x-t-v|^2}\le C(1+|x|)^N .
\]
If $\langle t,v\rangle\ge0$, then $|t|^2+|v|^2\le|t+v|^2$. Otherwise $|t|^2+|v|^2=|t+v|^2+2|\langle t,v\rangle|$, and the exponential function contains the factor $e^{-2|\langle t,v\rangle|}$. Since $|t+v|\le|x|+|x-t-v|$, this proves the estimate in both cases. So there is a number $C$ with
\begin{equation}\label{e:rotatedbound}
|g(x)\,g(e^{i\theta}x)|\le C(1+|x|)^N\qquad(x\in\mathbb R^n,\ \theta\in\mathbb R) .
\end{equation}

\emph{Step 2: the function $R(w)=g(w)g(iw)$ is a polynomial of degree at most $N$.} Let $x\in\mathbb R^n$ and $0<\alpha<\pi/2$. For $z\in\mathbb C$ let $u(z)=g(e^{-i\alpha}zx)\,g(izx)$. On the two rays $\arg z=\alpha$ and $\arg z=\pi/2$ one of the two arguments is real, and \eqref{e:rotatedbound} gives $|u(z)|\le C(1+|z||x|)^N$. The sector $\Sigma$ between these rays has an angle less than $\pi/2$, and $|u(z)|\le C'e^{2|z|^2|x|^2}$. Let $\omega$ be the unit vector on the bisector of $\Sigma$. For $z\in\Sigma$ we have $\operatorname{Re}(\bar\omega z)\ge0$, so
\[
1+|z|^2|x|^2\le|1+\bar\omega z|x||^2\le(1+|z||x|)^2 .
\]
So the function $u(z)\,(1+\bar\omega z|x|)^{-N}$ is bounded by $2^{N/2}C$ on the boundary of $\Sigma$. By the principle of Phragm\'en and Lindel\"of it is bounded by the same number in $\Sigma$: we multiply it by $e^{-\delta(\bar\omega z)^m}$ with a number $m>2$ such that the angle of $\Sigma$ is less than $\pi/m$, apply the maximum principle, and let $\delta\to0$. Hence $|u(z)|\le2^{N/2}C(1+|z||x|)^N$ for $z\in\Sigma$. We let $\alpha\to0$ and get
\[
|R(zx)|\le2^{N/2}C(1+|z||x|)^N
\]
for all $z$ in the first quadrant. The function $g(izx)\,g(-e^{-i\alpha}zx)$ gives the same bound for $R(izx)$. Since $x$ can be replaced by $-x$, the bound is true for all $z\in\mathbb C$ and $x\in\mathbb R^n$. If $R=\sum R_j$ with homogeneous polynomials $R_j$ of degree $j$, then $R(zx)=\sum z^jR_j(x)$, and Cauchy's inequality shows that $R_j=0$ on $\mathbb R^n$ for $j>N$.

\emph{Step 3: $g(w)=P_0(w)\,e^{a(w)}$ with a polynomial $P_0$ and a quadratic form $a$.} Since $f\ne0$, we have $g\ne0$ and $R\ne0$. Let $d$ be the degree of $R$, and let $\Omega$ be the set of all $w\in\mathbb C^n$ with $R_d(w)\ne0$. For $w\in\Omega$ the function $z\mapsto g(zw)$ has finitely many zeros. So $g(zw)=P_w(z)e^{q_w(z)}$ with a polynomial $P_w$ and an entire function $q_w$. The real part of $q_w$ is at most $C(1+|z|^2)$, so $q_w$ is a polynomial of degree at most $2$. In $P_w(z)P_w(iz)e^{q_w(z)+q_w(iz)}=R(zw)$ the exponent must be constant. So $q_w$ has no linear term, and we can choose $P_w$ such that $q_w(z)=a(w)z^2$. The degree of $P_w$ is $d/2$. Since $|g(zw)|\le Ce^{|z|^2|w|^2}$, we have $|a(w)|\le|w|^2$.

Let $w_0\in\Omega$. There are $\rho>0$ and a neighbourhood of $w_0$ such that $R(zw)\ne0$ for $|z|\ge\rho$ and $w$ in this neighbourhood. Then
\[
2a(w)=\frac1{2\pi i}\int_{|z|=\rho}z^{-2}\,\frac{\partial_zg(zw)}{g(zw)}\,dz ,
\]
because $P_w'(z)/P_w(z)$ is $O(1/|z|)$ for $z\to\infty$. So $a$ is holomorphic in $\Omega$. Since it is locally bounded, it extends to a holomorphic function on $\mathbb C^n$, and $|a(w)|\le|w|^2$. So $a$ is a polynomial. We have $a(\lambda w)=\lambda^2a(w)$, so it is a quadratic form. The function $P_0=g\,e^{-a}$ is entire, and for $w\in\Omega$ the function $P_0(zw)=P_w(z)$ is a polynomial in $z$ of degree at most $N/2$. So all homogeneous terms of $P_0$ of degree larger than $N/2$ vanish on $\Omega$, and $P_0$ is a polynomial.

\emph{Step 4: the function $f$.} We write $a(w)=-\frac12\langle Bw,w\rangle$ with a symmetric complex matrix $B$. By the theorem of Plancherel $g\in L^2(\mathbb R^n)$. So $\operatorname{Re}B$ is positive definite. For otherwise there is a vector $v\ne0$ in $\mathbb R^n$ with $\langle\operatorname{Re}B\,v,v\rangle\le0$. Then $|g(x+tv)|$ is the absolute value of a polynomial in $t$ multiplied by $e^{\alpha t^2+\beta t}$ with real numbers $\alpha\ge0$ and $\beta$. For almost all $x$ the polynomial is not $0$, and then the integral of $|g(x+tv)|^2$ over $t\in\mathbb R$ is infinite. This is a contradiction. By Theorem~\ref{t:gaussians} the Fourier transform of $g$ is a polynomial times $e^{-\langle B^{-1}\eta,\eta\rangle/2}$, and it is a multiple of $\hat f(\eta)e^{-|\eta|^2/2}$. So $\hat f(\eta)$ is a polynomial times $e^{-\langle(B^{-1}-1)\eta,\eta\rangle/2}$. Since $\hat f\in L^2(\mathbb R^n)$, the real part of $B^{-1}-1$ is positive definite by the same argument, and $f(x)=P(x)\,e^{-\langle Ax,x\rangle/2}$ with a polynomial $P$ and $A=(B^{-1}-1)^{-1}$.

\emph{Step 5: the matrix $A$ and the degree of $P$.} Let $f$ be such a function, where the real part of $A$ is positive definite. The integral \eqref{e:beurling} for $f(Sx)$ with an invertible real matrix $S$ is finite if and only if it is finite for $f$. So we may assume that $A=1+iD$ with a real symmetric matrix $D$. The real part of $A^{-1}$ is $(1+D^2)^{-1}$. We have $\hat f(\xi)=Q(\xi)\,e^{-\langle A^{-1}\xi,\xi\rangle/2}$ with a polynomial $Q\ne0$, and the logarithm of the product of the three exponential functions in \eqref{e:beurling} is
\[
-\tfrac12|x|^2-\tfrac12\langle(1+D^2)^{-1}\xi,\xi\rangle+|\langle x,\xi\rangle| .
\]
For $\xi=(1+D^2)x$ this is $\frac12|Dx|^2$. If $D\ne0$, then it is at least $c(|x|^2+|\xi|^2)$ with $c>0$ in an open cone in $\mathbb R^{2n}$, and the integral is infinite. Let $D=0$. Then the exponent is $-\frac12|x-\xi|^2$ or $-\frac12|x+\xi|^2$. Let $l$ be the degree of $P$ and $P_l$ its homogeneous part of degree $l$. The homogeneous part of $Q$ of degree $l$ is $(2\pi)^{n/2}(-i)^lP_l$, and $Q$ has no terms of higher degree. If $2l-N<-n$, then the integral is at most a constant times
\[
\int(1+|x|)^{2l-N}\,dx\cdot\int(1+|y|)^le^{-|y|^2/2}\,dy<\infty .
\]
If $2l-N\ge-n$, then we integrate over the set of all $(x,\xi)$ with $|x-\xi|\le1$ for which $|x|$ is large and $x$ is in a closed cone with non-empty interior on which $|P_l(x)|\ge c|x|^l$. On this set the function in \eqref{e:beurling} is at least $c'|x|^{2l-N}$, and the integral is infinite.
\end{proof}

\begin{corollary}\label{c:hardy}\tagat{0K7H}\index{Hardy's uncertainty principle}\nobreak 
\begin{enumerate}
\item[(a)] \emph{(Hardy)} Let $a>0$ and $m\ge0$, and suppose that
\[
|f(x)|\le C(1+|x|)^m\,e^{-a|x|^2/2},\qquad|\hat f(\xi)|\le C(1+|\xi|)^m\,e^{-|\xi|^2/(2a)} .
\]
Then $f(x)=P(x)e^{-a|x|^2/2}$ with a polynomial $P$ of degree at most $m$. If $|f(x)|\le Ce^{-a|x|^2/2}$ and $|\hat f(\xi)|\le Ce^{-b|\xi|^2/2}$ with $ab>1$, then $f=0$.
\item[(b)] \emph{(Gel'fand, Shilov)} Let $1<p<\infty$ and $\alpha,\beta>0$ with $\alpha\beta\ge1$. If $f\in L^1(\mathbb R^n)$ and
\[
\int|f(x)|\,e^{(\alpha|x|)^p/p}\,dx<\infty,\qquad\int|\hat f(\xi)|\,e^{(\beta|\xi|)^{p'}/p'}\,d\xi<\infty ,
\]
then $f=0$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) We have $|\langle x,\xi\rangle|\le\frac a2|x|^2+\frac1{2a}|\xi|^2-\frac12(\sqrt a|x|-|\xi|/\sqrt a)^2$. So \eqref{e:beurling} is finite for large $N$. If $f\ne0$, then $f(x)=P(x)e^{-\langle Ax,x\rangle/2}$, and the two bounds show that all eigenvalues of $A$ are at least $a$ and at most $a$. So $A=a$, and the first bound gives the degree of $P$. In the second statement the first one with $m=0$ shows that $f$ is a multiple of $e^{-a|x|^2/2}$. Then $\hat f$ is a multiple of $e^{-|\xi|^2/(2a)}$, and this is not $O(e^{-b|\xi|^2/2})$ if $1/a<b$.

(b) The function $\hat f$ is integrable, so $f$ is bounded and $f\in L^2(\mathbb R^n)$. We have $|\langle x,\xi\rangle|\le\alpha|x|\,\beta|\xi|\le(\alpha|x|)^p/p+(\beta|\xi|)^{p'}/p'$. So \eqref{e:beurling} is finite for $N=0$.
\end{proof}

\subsection*{Sets of finite measure}

\begin{theorem}[Benedicks, Amrein, Berthier]\label{t:benedicks}\tagat{0K7I}\index{Benedicks, Amrein and Berthier, theorem of}\nobreak 
Let $E$ and $F$ be measurable subsets of $\mathbb R^n$ with finite measure.
\begin{enumerate}
\item[(a)] If $f\in L^2(\mathbb R^n)$, $f=0$ almost everywhere outside $E$ and $\hat f=0$ almost everywhere outside $F$, then $f=0$.
\item[(b)] There is a number $c<1$ such that for all $f\in L^2(\mathbb R^n)$
\[
(1-c)\,\|f\|_{L^2(\mathbb R^n)}\le\|f\|_{L^2(\mathbb R^n\setminus E)}+(2\pi)^{-n/2}\,\|\hat f\|_{L^2(\mathbb R^n\setminus F)} .
\]
If $|E||F|<(2\pi)^n$, then we can take $c=(2\pi)^{-n/2}(|E||F|)^{1/2}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Since $|E|<\infty$, the function $f$ is integrable and $\hat f$ is continuous. We can replace $f(x)$ by $f(\lambda x)$ with $\lambda>0$. Then $|E|$ is multiplied by $\lambda^{-n}$ and $|F|$ by $\lambda^n$. So we may assume that $|E|<(2\pi)^n$. Let $\eta\in[0,1)^n$. By Proposition~\ref{p:poissonl1}(a), applied to $e^{-i\langle x,\eta\rangle}f(x)$ and the lattice $2\pi\mathbb Z^n$, the function
\[
f_\eta(x)=\sum_{j\in\mathbb Z^n}f(x+2\pi j)\,e^{-i\langle x+2\pi j,\eta\rangle}
\]
is locally integrable and periodic, and its Fourier coefficients are $(2\pi)^{-n}\hat f(\eta+k)$ with $k\in\mathbb Z^n$. The integral over $\eta\in[0,1)^n$ of the number of all $k$ with $\hat f(\eta+k)\ne0$ is the measure of the set where $\hat f\ne0$, and so it is at most $|F|$. Therefore this number is finite for almost all $\eta$, and then $f_\eta$ is equal to a trigonometric polynomial almost everywhere. On the other hand, the set of all $x\in[0,2\pi)^n$ such that $x+2\pi j\in E$ for some $j$ has measure at most $|E|<(2\pi)^n$. So $f_\eta=0$ on a set of positive measure. A trigonometric polynomial is a real analytic function. So $f_\eta=0$ and $\hat f(\eta+k)=0$ for all $k$ and almost all $\eta$, that is, $\hat f=0$.

(b) Let $P$ be the multiplication by the characteristic function of $E$, and let $\widehat{Qf}$ be the product of $\hat f$ and the characteristic function of $F$. These operators are orthogonal projections. The kernel of $PQ$ is $1_E(x)\,k(x-y)$, where the Fourier transform of $k$ is $1_F$. By Theorem~\ref{t:trace}(a) $PQ$ is a Hilbert-Schmidt operator, and the square of its Hilbert-Schmidt norm is $(2\pi)^{-n}|E||F|$. Let $c=\|PQ\|$. Since $PQ$ is compact, there is a function $h$ with $\|h\|=1$ and $\|PQh\|=c$. If $c=1$, then $\|Qh\|=1$, so $Qh=h$, and then $Ph=h$. This contradicts (a). So $c<1$. For all $f\in L^2(\mathbb R^n)$ we have
\[
\|f\|\le\|f-Pf\|+\|P(f-Qf)\|+\|PQf\|\le\|f-Pf\|+\|f-Qf\|+c\,\|f\| .\qedhere
\]
\end{proof}

\subsection*{Relatively dense sets}

For a function with bounded spectrum Theorem~\ref{t:benedicks} says that its norm is controlled by its restriction to the complement of any set of finite measure. The next theorem describes all sets with this property.

\begin{theorem}[Logvinenko, Sereda]\label{t:logvinenko}\tagat{0K7J}\index{Logvinenko and Sereda, theorem of}\nobreak 
Let $E$ be a measurable subset of $\mathbb R^n$, and let $R>0$. The following conditions are equivalent.
\begin{enumerate}
\item[(a)] There are numbers $\rho>0$ and $\gamma>0$ such that $|E\cap B|\ge\gamma$ for every ball $B$ of radius $\rho$.
\item[(b)] There is a number $C$ such that $\|f\|_{L^2(\mathbb R^n)}\le C\,\|f\|_{L^2(E)}$ for all $f\in L^2(\mathbb R^n)$ whose spectrum is contained in the ball $|\xi|\le R$.
\end{enumerate}
\end{theorem}

So if (b) is true for one number $R>0$, then it is true for all $R>0$, with a constant $C$ that depends on $R$.

\begin{proof}
Suppose that (a) is false. Then for every $j\ge1$ there is a point $x_j$ such that the intersection of $E$ and the ball $|x-x_j|\le j$ has measure at most $1/j$. Let $\varphi\ne0$ be a function in $\mathcal S(\mathbb R^n)$ whose spectrum is contained in the ball $|\xi|\le R$, and let $f_j(x)=\varphi(x-x_j)$. Then
\[
\int_E|f_j|^2\,dx\le\frac1j\sup|\varphi|^2+\int_{|x|>j}|\varphi|^2\,dx\to0,\qquad\|f_j\|_{L^2}=\|\varphi\|_{L^2} ,
\]
and (b) is false.

Now let (a) be true. We divide $\mathbb R^n$ into the cubes $Q_k=2\rho k+Q$ with $k\in\mathbb Z^n$ and $Q=[0,2\rho)^n$. Then $|E\cap Q_k|\ge\gamma$. Let $f$ be as in (b), and let $A>1$ be a number with $(1-A^{-2})^{-n}\le3/2$. We call the cube $Q_k$ good if
\[
\|\partial^\alpha f\|_{L^2(Q_k)}\le(AR)^{|\alpha|}\,\|f\|_{L^2(Q_k)}
\]
for all $\alpha$. For every other cube there is an $\alpha\ne0$ for which this is false. By the theorem of Plancherel $\|\partial^\alpha f\|_{L^2}\le R^{|\alpha|}\|f\|_{L^2}$. So the sum of $\|f\|_{L^2(Q_k)}^2$ over all these other cubes is at most
\[
\sum_{\alpha\ne0}(AR)^{-2|\alpha|}\,\|\partial^\alpha f\|_{L^2}^2\le\bigl((1-A^{-2})^{-n}-1\bigr)\,\|f\|_{L^2}^2\le\tfrac12\,\|f\|_{L^2}^2 .
\]
Hence the sum of $\|f\|_{L^2(Q_k)}^2$ over the good cubes is at least $\frac12\|f\|_{L^2}^2$.

Let $\mathcal K$ be the set of all $u\in C^\infty(Q)$ with $\|u\|_{L^2(Q)}=1$ and $\|\partial^\alpha u\|_{L^2(Q)}\le(AR)^{|\alpha|}$ for all $\alpha$. We show that there is a number $c>0$ such that $\int_{E'}|u|^2dx\ge c$ for all $u\in\mathcal K$ and all measurable sets $E'\subseteq Q$ with $|E'|\ge\gamma$. For every good cube we can apply this to a multiple of $f(x+2\rho k)$. So $\|f\|_{L^2(E\cap Q_k)}^2\ge c\,\|f\|_{L^2(Q_k)}^2$, and we get (b) with $C^2=2/c$.

If there is no such number $c$, then there are $u_j\in\mathcal K$ and sets $E_j\subseteq Q$ with $|E_j|\ge\gamma$ and $\int_{E_j}|u_j|^2dx\to0$. For a smooth function $v$ on an interval $I$ the number $|v|$ is at most the mean value of $|v|$ plus $\int_I|v'|\,ds$. If we use this for one variable after the other, then we see that $|\partial^\alpha u|\le C'(AR)^{|\alpha|}$ on $Q$ for all $u\in\mathcal K$ and all $\alpha$, with a number $C'$ that does not depend on $u$ and $\alpha$. So a subsequence of the $u_j$ converges uniformly on $Q$, with all derivatives, to a function $u\in\mathcal K$, and $u$ is real analytic. For a subsequence the characteristic functions of the sets $E_j$ converge weakly in $L^2(Q)$ to a function $h$ with $0\le h\le1$ and $\int h\,dx\ge\gamma$. Then $\int h|u|^2dx=\lim\int_{E_j}|u_j|^2dx=0$. So $u=0$ on a set of positive measure. Hence $u=0$, and this contradicts $\|u\|_{L^2(Q)}=1$.
\end{proof}

\subsection*{Notes}

Corollary~\ref{c:entropy} was conjectured by Hirschman \cite{Hir57}. It was derived from the best constant in the Hausdorff-Young inequality by Beckner \cite{Bec75} and by Bia{\l}ynicki-Birula and Mycielski \cite{BiMy75}. For Proposition~\ref{p:heisenberg} and the older history we refer to the survey \cite{FoSi97}.

Hardy's theorem is in \cite{Har33}. Theorem~\ref{t:beurling} for $n=1$ and $N=0$ is due to Beurling, and H\"ormander \cite{Hor91} published a proof. The general case is in \cite{BDJ03}. The main ideas of our proof are also from \cite{BDJ03}: the function $g$, the principle of Phragm\'en and Lindel\"of for $u$, and Lemma~2.3 there, which corresponds to Step~3. In \cite{BDJ03} the estimate \eqref{e:rotatedbound} appears in an integrated form. For $1<p<2$ the condition $\alpha\beta\ge1$ in Corollary~\ref{c:hardy}(b) can be replaced by $\alpha\beta>|\cos(p\pi/2)|^{1/p}$, and this is the best possible condition \cite[Theorem~1.4]{BDJ03}.

Theorem~\ref{t:benedicks}(a) and its proof are due to Benedicks \cite{Bdk85}, and (b) is due to Amrein and Berthier \cite{AmBe77}. Nazarov \cite{Naz93} proved for $n=1$ that $1/(1-c)$ can be replaced by $Ce^{C|E||F|}$ with an absolute constant $C$, and Jaming \cite{Jam07} studied the case $n>1$. Theorem~\ref{t:logvinenko} is due to Logvinenko and Sereda \cite{LoSe74} and, independently, to Kacnel'son \cite{Kac73}. The question goes back to Panejah; see \cite[Section~1]{EgVe20}. The division into good and other cubes is from Kovrijkine's proof \cite{Kov01}. For $n=1$, functions with spectrum in an interval of length $b$ and sets $E$ with $|E\cap I|\ge\gamma a$ for all intervals $I$ of length $a$ he showed that $C$ can be chosen as $(C_0/\gamma)^{C_0(ab+1)}$ with an absolute constant $C_0$. The theorem is used to control solutions of the heat equation by their values on $E$.

\section{Boundary values of holomorphic functions}\label{s:boundaryvalues}

For $\eps\to0$ the functions $1/(x+i\eps)$ on $\mathbb R$ converge to a distribution, although their pointwise limit $1/x$ is not integrable near $0$. In this section we study such limits of holomorphic functions. We show which holomorphic functions have a distribution as boundary value, and that the boundary value determines the function. If a distribution is the boundary value of two holomorphic functions from opposite sides, then these are parts of one holomorphic function. At the end we write distributions as sums of boundary values.

A \emph{cone} in $\mathbb R^n$ is a set that contains with every $y$ all multiples $ty$ with $t>0$. In this section $\Gamma,\Gamma_1,\Gamma_2,\dots$ are open convex cones in $\mathbb R^n$ that are not empty. We put $\Gamma(r)=\{y\in\Gamma:|y|<r\}$ for $r>0$. A \emph{closed subcone} of $\Gamma$ is a closed cone $\Gamma'$ with $\Gamma'\subseteq\Gamma\cup\{0\}$. Let $X$ be an open subset of $\mathbb R^n$. Then $X+i\Gamma(r)$ is the set of all $x+iy\in\mathbb C^n$ with $x\in X$ and $y\in\Gamma(r)$. For $n=1$ the only cones $\Gamma$ that do not contain $0$ are the half-lines $y>0$ and $y<0$.

\subsection*{Existence and growth}

\begin{theorem}\label{t:boundaryvalues}\tagat{01M2}\index{boundary values of holomorphic functions}\nobreak 
Let $f$ be holomorphic in $X+i\Gamma(r)$. The following conditions are equivalent.
\begin{enumerate}
\item[(a)] For every compact set $K\subset X$ and every closed subcone $\Gamma'$ of $\Gamma$ there are numbers $C$ and $N$ with
\begin{equation}\label{e:temperedgrowth}
|f(x+iy)|\le C|y|^{-N}\qquad(x\in K,\ y\in\Gamma',\ 0<|y|\le r/2) .
\end{equation}
\item[(b)] For every $\varphi\in C_c^\infty(X)$ and every closed subcone $\Gamma'$ of $\Gamma$ the numbers $\int f(x+iy)\varphi(x)\,dx$ with $y\in\Gamma'$ and $0<|y|\le r/2$ are bounded.
\item[(c)] There is a distribution $u$ on $X$ such that, for every closed subcone $\Gamma'$ of $\Gamma$, the functions $f(\,\cdot\,+iy)$ converge to $u$ in $\mathcal D'(X)$ if $y$ tends to $0$ in $\Gamma'$.
\end{enumerate}
Let $Y\in\Gamma(r/4)$ and $N>0$ be such that $|f(x+itY)|\le Ct^{-N}$ for $x\in K$ and $0<t\le2$. Then the order of $u$ in the interior of $K$ is at most $\lfloor N\rfloor+1$.
\end{theorem}

\begin{proof}
If $0\in\Gamma$, then $\Gamma=\mathbb R^n$, the function $f$ is holomorphic in a neighbourhood of $X$, and all statements are clear. So let $0\notin\Gamma$. Let $\Gamma'$ be a closed subcone of $\Gamma$.

(c)$\Rightarrow$(b). For a fixed $\varphi$ the integral in (b) is a continuous function of $y\in\Gamma(r)$, and it has a limit if $y$ tends to $0$ in $\Gamma'$.

(b)$\Rightarrow$(a). The set of all $y\in\Gamma'$ with $|y|=1$ is a compact subset of $\Gamma$. So there are a number $c\in(0,\frac12)$ and a closed subcone $\Gamma''$ of $\Gamma$ such that $y+v\in\Gamma''$ for all $y\in\Gamma'$ and all $v\in\mathbb R^n$ with $|v|\le c|y|$. Let $K'\subset X$ be a compact set that contains all points whose distance from $K$ is at most $\varrho_0>0$. By (b) and Theorem~\ref{t:uniformbound} there are $C$ and $k$ with
\[
\Bigl|\int f(t+i\eta)\varphi(t)\,dt\Bigr|\le C\,\|\varphi\|_k\qquad(\varphi\in C_c^\infty(K'),\ \eta\in\Gamma'',\ 0<|\eta|\le r/2) .
\]
We choose a function $\chi\in C_c^\infty(\mathbb C^n)$ with support in the unit ball such that $\chi(w)$ depends only on $|w|$ and $\int\chi\,d\lambda=1$, where $\lambda$ is the Lebesgue measure on $\mathbb C^n$. If $g$ is holomorphic in a neighbourhood of the closed unit ball, then $\int g\chi\,d\lambda=g(0)$, because $g(0)$ is the mean value of the numbers $g(e^{i\vartheta}w)$ with $0\le\vartheta\le2\pi$. Now let $x\in K$, $y\in\Gamma'$ and $0<|y|\le r/3$, and let $\varrho$ be the smallest of the numbers $c|y|$, $\varrho_0$ and $1$. With $g(w)=f(x+iy+\varrho w)$ we get
\[
f(x+iy)=\int_{|\sigma|\le1}\varrho^{-n}\int f\bigl(t+i(y+\varrho\sigma)\bigr)\,\chi\Bigl(\frac{t-x}\varrho+i\sigma\Bigr)\,dt\,d\sigma .
\]
Here $y+\varrho\sigma\in\Gamma''$ and $0<|y+\varrho\sigma|\le r/2$. As a function of $t$, the factor with $\chi$ is in $C_c^\infty(K')$, and its norm $\|\cdot\|_k$ is at most a constant times $\varrho^{-k}$. So $|f(x+iy)|\le C'\varrho^{-n-k}$. This gives (a) with $N=n+k$, because $f$ is bounded for $x\in K$, $y\in\Gamma'$ and $r/3\le|y|\le r/2$.

(a)$\Rightarrow$(c). Let $Y\in\Gamma(r/4)$, and let $K\subset X$ be compact. The convex hull of $Y/|Y|$ and of all $y\in\Gamma'$ with $|y|=1$ is a compact subset of $\Gamma$. It does not contain $0$. So the multiples $ty$ of its points $y$ with $t\ge0$ form a closed convex subcone $\Gamma''$ of $\Gamma$, and there is $\theta\in\mathbb R^n$ with $\langle y,\theta\rangle\ge|y|$ for all $y\in\Gamma''$. For $y\in\Gamma'$ and $t\ge0$ we have $y+tY\in\Gamma''$ and
\[
|\theta|\,|y+tY|\ge\langle y+tY,\theta\rangle\ge|y|+t|Y| .
\]
So by (a) there are $C$ and $N$ with
\begin{equation}\label{e:segmentgrowth}
|f(x+iy+itY)|\le Ct^{-N}\qquad(x\in K,\ y\in\Gamma',\ |y|\le r/4,\ 0<t\le1) .
\end{equation}
Let $\partial_Y=\sum_jY_j\partial_j$. For fixed $x$ and $y\ne0$ the function $g(t)=f(x+iy+itY)$ on $[0,1]$ has the derivatives $g^{(j)}(t)=i^j(\partial_Y^jf)(x+iy+itY)$, and by Taylor's formula
\[
g(0)=\sum_{j<m}\frac{(-1)^j}{j!}\,g^{(j)}(1)+\frac{(-1)^m}{(m-1)!}\int_0^1t^{m-1}g^{(m)}(t)\,dt .
\]
We multiply this by $\varphi(x)$ with $\varphi\in C_c^\infty(K)$ and integrate with respect to $x$. Integration by parts gives
\begin{equation}\label{e:boundaryformula}
\begin{aligned}
\int f(x+iy)\varphi(x)\,dx={}&\sum_{j<m}\frac{i^j}{j!}\int f(x+iy+iY)\,\partial_Y^j\varphi(x)\,dx\\
&+\frac{i^m}{(m-1)!}\int_0^1t^{m-1}\int f(x+iy+itY)\,\partial_Y^m\varphi(x)\,dx\,dt .
\end{aligned}
\end{equation}
Let $m>N$. By \eqref{e:segmentgrowth} the integrand of the last integral is bounded by an integrable function that does not depend on $y$. So for $y\to0$ in $\Gamma'$ the left side converges to the right side with $y=0$. We call this limit $u(\varphi)$. It does not depend on $\Gamma'$, because the union of two closed subcones is a closed subcone. Since $|u(\varphi)|\le C'\|\varphi\|_m$ for $\varphi\in C_c^\infty(K)$, it is a distribution, and (c) is proved. For the last statement we use \eqref{e:boundaryformula} for $y=\eps Y$ with $\eps\to0$ and $m=\lfloor N\rfloor+1$.
\end{proof}

We call $u$ the \emph{boundary value}\index{boundary value of a holomorphic function} of $f$ on $X$. For $n=1$ we write $u=f(x+i0)$ if $\Gamma$ is the half-line $y>0$, and $u=f(x-i0)$ if $\Gamma$ is the half-line $y<0$. The boundary value of $\partial_jf$ is $\partial_ju$. If $f$ is bounded, then $u\in L^\infty(X)$, because bounded subsets of $L^\infty(X)$ are relatively compact for the weak topology as the dual space of $L^1(X)$. If \eqref{e:temperedgrowth} holds with the same $C$ and $N$ for all $y\in\Gamma(r/2)$, and if $0\notin\Gamma$, then $f(\,\cdot\,+iy)$ converges to $u$ if $y$ tends to $0$ in $\Gamma$, not only in closed subcones. For then $-Y$ is not in the closure of $\Gamma$. So $|y+tY|\ge ct$ for all $y\in\Gamma$ and $t\ge0$ with some $c>0$, and the proof is the same.

\begin{example}\label{x:lacunaryboundary}\tagat{0K3S}\nobreak 
The bound for the order in Theorem~\ref{t:boundaryvalues} is the best one for every $N>0$. Let $f(z)=\sum_{k\ge1}3^{kN}e^{i3^kz}$ for $\operatorname{Im}z>0$. Then
\[
|f(x+iy)|\le y^{-N}\sum_{k\ge1}(3^ky)^Ne^{-3^ky}\le C_Ny^{-N} .
\]
Let $m=\lfloor N\rfloor$. We show that the order of $u=f(x+i0)$ is not at most $m$. Let $\omega\in C_c^\infty(\mathbb R)$ with $\sum_{\nu\in\mathbb Z}\omega(x+2\pi\nu)=1$. For smooth functions $\varphi$ with the period $2\pi$ we have
\[
u(\omega\varphi)=\sum_{k\ge1}3^{kN}\int_0^{2\pi}e^{i3^kx}\varphi(x)\,dx .
\]
If the order of $u$ is at most $m$, then $|u(\omega\varphi)|\le C\,\|\varphi\|_m$ for all these $\varphi$. The function $P_K(x)=\prod_{k=1}^K(1+iK^{-1/2}\cos3^kx)$ satisfies $|P_K|^2\le(1+1/K)^K\le e$. The numbers $\sum_{k=1}^K\eps_k3^k$ with $\eps_k\in\{-1,0,1\}$ are all different. So the Fourier coefficient of $P_K$ for $e^{-i3^kx}$ is $\frac i2K^{-1/2}$ if $1\le k\le K$, and it is $0$ if $k>K$. The mean value of $P_K$ is $1$. Let $\varphi_K$ be the function with period $2\pi$ and mean value $0$ such that $\varphi_K^{(m)}=P_K-1$. The norms $\|\varphi_K\|_m$ are bounded for $K\to\infty$, but
\[
|u(\omega\varphi_K)|=\pi K^{-1/2}\sum_{k=1}^K3^{k(N-m)}\ge\pi K^{1/2} .
\]
\end{example}

\begin{example}\label{x:boundaryvalues}\tagat{0K3T}\nobreak 
(1) Let $\log z$ be the branch of the logarithm in $\mathbb C\setminus(-\infty,0]$ that is real for $z>0$. Its boundary values are $\log(x\pm i0)=\log|x|\pm\pi i\,1_{(-\infty,0)}(x)$, by dominated convergence. Integration by parts shows that the derivative of $\log|x|$ is the principal value $x^{-1}$ of Example~\ref{x:principalvalue}. So we get again the formulas of Example~\ref{x:limits}(4), which are named after Sokhotski and Plemelj:
\begin{equation}\label{e:plemelj}
(x\pm i0)^{-1}=x^{-1}\mp\pi i\,\delta,\qquad (x-i0)^{-1}-(x+i0)^{-1}=2\pi i\,\delta .
\end{equation}

(2) If $\operatorname{Im}z>0$, then $|e^{-i/z}|\le1$. So the function $e^{-i/x}$ is the boundary value of $e^{-i/z}$ from the half-plane $\operatorname{Im}z>0$. The function $e^{i/z}$ has the limit $e^{i/x}$ at every point $x\ne0$, and these limits have the absolute value $1$. But $e^{i/z}$ has no boundary value from this half-plane, because its value at $iy$ is $e^{1/y}$.

(3) Let $n\ge2$, $A(z)=z_1^2-z_2^2-\dots-z_n^2$, and let $\Gamma$ be the cone of all $y\in\mathbb R^n$ with $y_1>0$ and $A(y)>0$. Then $|A(x+iy)|\ge A(y)$ for all $x\in\mathbb R^n$ and $y\in\Gamma$. For a Lorentz transformation, which does not change $A$, takes $y$ to $(s,0,\dots,0)$ with $s^2=A(y)$. So we may assume that $y$ has this form. Then $A(x+iy)$ is the product of the numbers $x_1+is\pm(x_2^2+\dots+x_n^2)^{1/2}$, and their imaginary parts are $s$. In a closed subcone $A(y)\ge c|y|^2$. So $1/A$ has a boundary value on $\mathbb R^n$, and its order is at most $3$. It gives a fundamental solution of the wave operator; see Example~\ref{x:waveoperator}.
\end{example}

\begin{proposition}\label{p:boundaryregular}\tagat{01LP}\nobreak 
Let $f$ be holomorphic in $X+i\Gamma(r)$ with the boundary value $u$.
\begin{enumerate}
\item[(a)] If $X$ is connected and $u=0$ in an open subset of $X$ that is not empty, then $f=0$.
\item[(b)] Let $u\in C^k(X)$, and let $\Gamma'$ be a closed subcone of $\Gamma$. Then the derivatives $\partial^\alpha f$ with $|\alpha|\le k$ extend to continuous functions on the set of all $x+iy$ with $x\in X$, $y\in\Gamma'\cup\{0\}$ and $|y|<r$, and their values for $y=0$ are $\partial^\alpha u(x)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $u=0$ in the open set $X_0$. Let $K\subset X_0$ be compact, $\varphi\in C_c^\infty(K)$ and $y\in\Gamma$. If $\varrho>0$ is small, then
\[
F(w)=\int f(x+wy)\varphi(x)\,dx=\int f(x+ity)\,\varphi(x-sy)\,dx
\]
is holomorphic for $w=s+it$ with $|w|<\varrho$ and $t>0$. The functions $\varphi(\,\cdot\,-sy)$ with $|s|\le\varrho$ form a bounded subset of $C_c^\infty(X_0)$. So by Theorem~\ref{t:limits}(b) $F(s+it)$ converges for $t\to0$ to $u(\varphi(\,\cdot\,-sy))=0$, uniformly in $s$. If we put $F(w)=0$ for $\operatorname{Im}w\le0$, then $F$ is continuous for $|w|<\varrho$, and by Morera's theorem it is holomorphic. So $F=0$. The number $\varrho$ depends only on $K$ and $y$, and it can be chosen in the same way for all $y$ in a compact subset of $\Gamma$. So $f=0$ in an open subset of $X+i\Gamma(r)$ that is not empty. Since this set is connected, $f=0$.

(b) The function $\partial^\alpha f$ has the boundary value $\partial^\alpha u$. So it is enough to consider $k=0$. Let $K\subset X$ be compact, and let $K'\subset X$ be a compact neighbourhood of $K$. We choose $\varrho\in(0,r/2]$ such that $K'$ contains all points whose distance from $K$ is at most $2\varrho$. Let $h$ be a holomorphic function in $X+i\Gamma(r)$ with a continuous boundary value $v$, and suppose that $h(\,\cdot\,+iy)\to v$ uniformly on compact sets if $y$ tends to $0$ in $\Gamma'$. For $N\in\mathbb N$ let $M_N(h)$ be the supremum of $|y|^N|h(x+iy)|$ for $x\in K'$, $y\in\Gamma'$ and $0<|y|\le\varrho$. We show that
\begin{equation}\label{e:boundarymaximum}
|h(x+iy)|\le C\bigl(\sup_{K'}|v|+M_N(h)\bigr)\qquad(x\in K,\ y\in\Gamma',\ 0<|y|\le\varrho/2)
\end{equation}
with a number $C$ that depends only on $N$ and $\varrho$. Let $\eta\in\Gamma'$ with $|\eta|=1$. The function $g(w)=h(x+w\eta)$ is continuous for $|w|\le\varrho$, $\operatorname{Im}w\ge0$, if we put $g(s)=v(x+s\eta)$ for real $s$. On the circle $|w|=\varrho$ we have $w^2-\varrho^2=w(w-\overline w)$, and so $|w^2-\varrho^2|=2\varrho\,|{\operatorname{Im}w}|$. Therefore the absolute value of $(w^2-\varrho^2)^Ng(w)$ is at most $(2\varrho)^NM_N(h)$ on the half-circle and at most $\varrho^{2N}\sup_{K'}|v|$ for real $w$. By the maximum principle one of these numbers is a bound in the whole half-disc. For $|w|\le\varrho/2$ we have $|w^2-\varrho^2|\ge\frac34\varrho^2$, and we get \eqref{e:boundarymaximum}.

Let $(\varphi_j)$ be a nonnegative approximate identity with integral $1$, and let $f_j(x+iy)=\int f(x-t+iy)\varphi_j(t)\,dt$. If we make $X$ a little smaller, then for large $j$ the function $f_j$ is holomorphic in $X+i\Gamma(r)$. By Theorem~\ref{t:limits}(b) $f_j(\,\cdot\,+iy)$ converges to the continuous function $u*\varphi_j$, uniformly on compact sets, if $y$ tends to $0$ in $\Gamma'$. By Theorem~\ref{t:boundaryvalues} and Cauchy's inequalities the first derivatives of $f$ are bounded by $C|y|^{-N}$ for $x$ in a neighbourhood of $K'$ and $y\in\Gamma'$, $0<|y|\le\varrho$, with some $N\in\mathbb N$. Hence $M_N(f_j-f)\to0$. Since $u*\varphi_j\to u$ uniformly on $K'$, the inequality \eqref{e:boundarymaximum} for $h=f_j-f_l$ shows that the functions $f_j$ converge uniformly for $x\in K$, $y\in\Gamma'$, $0<|y|\le\varrho/2$. The limit is $f$. Since the $f_j$ have continuous extensions to $y=0$ with the values $u*\varphi_j$, the function $f$ has a continuous extension with the values $u$.
\end{proof}

If $f_1$ and $f_2$ satisfy condition (a) of Theorem~\ref{t:boundaryvalues}, then $f_1f_2$ satisfies it too. So boundary values from the same cone can be multiplied: the product of the boundary values of $f_1$ and $f_2$ is the boundary value of $f_1f_2$. By Proposition~\ref{p:boundaryregular}(a) this does not depend on the choice of $f_1$ and $f_2$, and if $X$ is connected, then the product of two boundary values different from $0$ is different from $0$. By part (b) of the proposition it is the usual product if one factor is smooth. For example, the product of $(x+i0)^{-1}$ with itself is $(x+i0)^{-2}$, the derivative of $-(x+i0)^{-1}$. For products like $\delta\cdot\delta$ there is nothing of this kind, because $\delta$ is not a boundary value.

\subsection*{The edge of the wedge}

Let $f_1$ and $f_2$ be holomorphic functions on the two sides of an interval with the same continuous boundary value. Then they are parts of one holomorphic function, by Morera's theorem. In several variables a similar theorem says more. For $n\ge2$ the union of $X$, $X+i\Gamma(r)$ and $X-i\Gamma(r)$ is not a neighbourhood of any point of $X$, but the functions extend to such a neighbourhood.

\begin{theorem}[Bogoliubov]\label{t:edgeofthewedge}\tagat{0K3U}\index{edge of the wedge theorem}\nobreak 
Let $\Gamma_1$ and $\Gamma_2$ be open convex cones such that $\Gamma_1\cap(-\Gamma_2)$ is not empty. There is an open set $W\subseteq\mathbb C^n$ with $X\subset W$, which depends only on $X$, $\Gamma_1$, $\Gamma_2$ and $r$, such that the following is true. If $f_1$ and $f_2$ are holomorphic in $X+i\Gamma_1(r)$ and $X+i\Gamma_2(r)$ with the same boundary value $u\in\mathcal D'(X)$, then there is a holomorphic function $f$ in $W$ with $f=u$ on $X$ and with $f=f_j$ on $W\cap(X+i\Gamma_j(r))$ for $j=1,2$. In particular, $u$ is a real analytic function.
\end{theorem}

\begin{proof}
\emph{Step 1.} It is enough to find for every $x_0\in X$ an open ball $B\subset\mathbb C^n$ with the centre $x_0$ and $B\cap\mathbb R^n\subset X$, which does not depend on $f_1$ and $f_2$, and a holomorphic function $F$ in $B$ with $F=u$ on $B\cap\mathbb R^n$. For then the difference $F-f_j$ is holomorphic in the convex set $B\cap(X+i\Gamma_j(r))$ and has the boundary value $0$. By Proposition~\ref{p:boundaryregular}(a) it is $0$ near a part of the edge, and so it is $0$ in the whole set. If two balls $B$ and $B'$ of this kind intersect, then $B\cap B'$ is convex and contains real points, because the real part of a point of $B$ is also in $B$. So the two functions agree on $B\cap B'$. Let $W$ be the union of all these balls.

The set $\Gamma_1\cap(-\Gamma_2)$ is an open convex cone. We choose $n$ linearly independent vectors in it. After a linear transformation of $\mathbb R^n$ they are the unit vectors $e_1,\dots,e_n$. Then $\Gamma_1$ and $-\Gamma_2$ contain all $y\ne0$ with nonnegative coordinates. After a translation and a dilation we have $x_0=0$, and with
\[
Q=\{x\in\mathbb R^n:|x_j|\le6\text{ for all }j\},\qquad V=\{y\in\mathbb R^n:0\le y_j\le6\text{ for all }j\}
\]
the set $X$ contains all points $x+t$ with $x\in Q$ and $|t_j|\le1$, and $V\setminus\{0\}$ is contained in $\Gamma_1(r/2)$ and in $-\Gamma_2(r/2)$.

Let $\varphi\in C_c^\infty(\mathbb R^n)$ with support in $T=\{t\in\mathbb R^n:|t_j|\le1\text{ for all }j\}$. We define a function $g_\varphi$ on $(Q+iV)\cup(Q-iV)$. For real points it is $u*\varphi$, and otherwise
\[
g_\varphi(x+iy)=\int f_j(x-t+iy)\varphi(t)\,dt
\]
with $j=1$ for $y\in V$ and $j=2$ for $y\in-V$. For $y\to0$ these functions converge to $u*\varphi$ uniformly on $Q$, by Theorem~\ref{t:limits}(b). So $g_\varphi$ is continuous, and it is holomorphic in the interior of $Q+iV$ and of $Q-iV$. By Theorem~\ref{t:uniformbound} there are numbers $C$ and $k$, which do not depend on $\varphi$, with $|g_\varphi|\le C\,\|\varphi\|_k$.

\emph{Step 2.} Let $D$ be the set of all $w\in\mathbb C^n$ with $|w_j|<1$ for all $j$. We show that there is a holomorphic function $G_\varphi$ in $D$ with $G_\varphi=u*\varphi$ on $D\cap\mathbb R^n$ and $\sup_D|G_\varphi|\le\sup|g_\varphi|$. Let $c=\sqrt2-1$, and for $w,\lambda\in\mathbb C$ with $|w|<1$ and $|\lambda|\le1$ let
\[
\mu(w,\lambda)=\frac{w+\lambda/c}{1+c\lambda w} .
\]
Then $|\mu(w,\lambda)|\le(1+1/c)/(1-c)<6$, and
\begin{equation}\label{e:rudinmap}
|1+c\lambda w|^2\operatorname{Im}\mu(w,\lambda)=(1-|\lambda|^2)\operatorname{Im}w+c^{-1}(1-c^2|w|^2)\operatorname{Im}\lambda .
\end{equation}
For $w\in D$ let $\mu(w,\lambda)$ be the point with the coordinates $\mu(w_j,\lambda)$. If $|\lambda|=1$, or if $w$ is real, then by \eqref{e:rudinmap} the imaginary parts of all coordinates of $\mu(w,\lambda)$ have the same sign as $\operatorname{Im}\lambda$, and they are $0$ if $\operatorname{Im}\lambda=0$. So $\mu(w,\lambda)$ is in $Q+iV$ or in $Q-iV$. The function
\[
G_\varphi(w)=\frac1{2\pi}\int_0^{2\pi}g_\varphi\bigl(\mu(w,e^{i\vartheta})\bigr)\,d\vartheta\qquad(w\in D)
\]
is holomorphic, because for every $\vartheta\ne0,\pi$ the integrand is a holomorphic function of $w$. If $w$ is real, then $g_\varphi(\mu(w,\lambda))$ is a continuous function of $\lambda$ in the closed unit disc, and it is holomorphic for $|\lambda|<1$, $\operatorname{Im}\lambda\ne0$. By Morera's theorem it is holomorphic for $|\lambda|<1$. So $G_\varphi(w)$ is its value at $\lambda=0$, which is $g_\varphi(w)=(u*\varphi)(w)$.

\emph{Step 3.} We have $|G_\varphi|\le C\,\|\varphi\|_k$ for all $\varphi\in C_c^\infty(\mathbb R^n)$ with support in $T$. Let $\varphi\in C_c^k(\mathbb R^n)$ have its support in the interior of $T$. By regularization we get functions $\varphi_i\in C_c^\infty(\mathbb R^n)$ with support in $T$ and $\|\varphi_i-\varphi\|_k\to0$. The functions $G_{\varphi_i}$ converge uniformly in $D$ to a holomorphic function $G_\varphi$, and $G_\varphi=u*\varphi$ on $D\cap\mathbb R^n$.

Let $m=k+2$ and $E(t)=\chi(t)\,t^{m-1}/(m-1)!$ for $t>0$, $E(t)=0$ for $t\le0$, where $\chi\in C_c^\infty((-1,1))$ is $1$ near $0$. Then $E\in C_c^k(\mathbb R)$ and $E^{(m)}=\delta-\psi$ with $\psi\in C_c^\infty((-1,1))$. We write the distribution $\delta$ on $\mathbb R^n$ as the tensor product of the distributions $E^{(m)}+\psi$ in the variables $x_1,\dots,x_n$ and expand this product. For every set $A\subseteq\{1,\dots,n\}$ let $E_A(x)$ be the product of the numbers $E(x_j)$ with $j\in A$ and $\psi(x_j)$ with $j\notin A$, and let $\partial_A$ be the product of the operators $\partial_j^m$ with $j\in A$. Then $\delta=\sum_A\partial_AE_A$, and $E_A\in C_c^k(\mathbb R^n)$ has its support in the interior of $T$. So $u=\sum_A\partial_A(u*E_A)$ near $0$, and $F=\sum_A\partial_AG_{E_A}$ is a holomorphic function in $D$ with $F=u$ on $D\cap\mathbb R^n$.
\end{proof}

The integral in Step~2 is Rudin's. There is another proof of Step~2, which uses only that $g_\varphi$ is holomorphic in each variable separately. It is based on the following older theorem. The function $\sin$ maps the strip $|\operatorname{Im}t|<\delta$ onto the interior $\mathcal E_\delta$ of the ellipse with the foci $\pm1$ and the half-axes $\cosh\delta$ and $\sinh\delta$.

\begin{proposition}[Bernstein]\label{p:separatelyholomorphic}\tagat{0K3V}\nobreak 
Let $\delta>0$, and let $v$ be a function on $[-1,1]^n$. Suppose that for every $j$ and for all fixed values of the other variables the function $v$ of $x_j\in[-1,1]$ extends to a holomorphic function in $\mathcal E_\delta$ with absolute value at most $M$. Then $v$ extends to a holomorphic function $F$ in the open set
\[
W_\delta=\{(\sin t_1,\dots,\sin t_n):t\in\mathbb C^n,\ |{\operatorname{Im}t_1}|+\dots+|{\operatorname{Im}t_n}|<\delta\},
\]
and $|F|\le M$.
\end{proposition}

\begin{proof}
By Cauchy's inequalities the derivatives of $v$ with respect to each variable are bounded. So $v$ is continuous. The function $V(t)=v(\sin t_1,\dots,\sin t_n)$ on $\mathbb R^n$ has the period $2\pi$ in every variable, and as a function of $t_j$ it extends to a holomorphic function in the strip $|{\operatorname{Im}t_j}|<\delta$ with absolute value at most $M$. Let $c_\nu$ be the Fourier coefficients of $V$. If we move the path of integration for the variable $t_j$ in the strip, then we get $|c_\nu|\le Me^{-\delta|\nu_j|}$. This holds for all $j$. So $|c_\nu|\le Me^{-\delta\max_j|\nu_j|}$, and for $\sum_j|{\operatorname{Im}t_j}|\le\delta'<\delta$ we have
\[
\sum_\nu|c_\nu e^{i\langle\nu,t\rangle}|\le M\sum_\nu e^{-(\delta-\delta')\max_j|\nu_j|}<\infty .
\]
So $V$ extends to a holomorphic function in the set $S$ of all $t\in\mathbb C^n$ with $\sum_j|{\operatorname{Im}t_j}|<\delta$. The extension does not change if one coordinate $t_j$ is replaced by $t_j+2\pi$ or by $\pi-t_j$, because this is true for real $t$. Two numbers $t_j$ and $t_j'$ have the same sine only if such steps lead from $t_j$ to $t_j'$. So $V(t)=F(\sin t_1,\dots,\sin t_n)$ with a function $F$ on $W_\delta$. The map $t\mapsto(\sin t_1,\dots,\sin t_n)$ is open. So $F$ is continuous. At the points with $z_j\ne\pm1$ for all $j$ this map has a holomorphic local inverse, and $F$ is holomorphic there. By Riemann's theorem on removable singularities $F$ is holomorphic in $W_\delta$.

If $F(z)=\zeta$ for some $z\in W_\delta$ and $|\zeta|>M$, then $1/(v-\zeta)$ satisfies the assumptions of the proposition with another $M$. So it extends to a holomorphic function $H$ in $W_\delta$. Since $H\cdot(F-\zeta)=1$ on $[-1,1]^n$, this is true in $W_\delta$. But the left side is $0$ at $z$.
\end{proof}

\begin{proof}[Second proof of Step 2 in Theorem~\ref{t:edgeofthewedge}]
Let $x\in[-1,1]^n$. If we replace the coordinate $x_j$ by a complex number $w$ with $|{\operatorname{Re}w}|\le6$ and $|{\operatorname{Im}w}|\le6$, then we get a point of $Q+iV$ or $Q-iV$. The function $g_\varphi$ is a continuous function of $w$, and for $\operatorname{Im}w\ne0$ it is holomorphic. By Morera's theorem it is holomorphic for all $w$ with $|{\operatorname{Re}w}|<6$ and $|{\operatorname{Im}w}|<6$. This set contains $\mathcal E_\delta$ for $\delta=2.4$, because $\cosh2.4<6$. So by Proposition~\ref{p:separatelyholomorphic} the function $u*\varphi$ extends from $[-1,1]^n$ to a holomorphic function in the neighbourhood $W_\delta$ of $0$ with absolute value at most $\sup|g_\varphi|$. In Step~3 we use $W_\delta$ in place of $D$.
\end{proof}

\begin{corollary}[Reflection principle]\label{c:reflection}\tagat{0K3W}\index{reflection principle}\nobreak 
Let $f$ be holomorphic in $X+i\Gamma(r)$ with the boundary value $u$. If the imaginary part of $u$ is a real analytic function on $X$, for example if $u$ is real, then $u$ is a real analytic function, and $f$ extends to a holomorphic function in a neighbourhood of $X$.
\end{corollary}

\begin{proof}
Every point of $X$ has a neighbourhood in which the imaginary part of $u$ is the restriction of a holomorphic function $a$ of $z$. The function $\overline{f(\overline z)}+2ia(z)$ has the boundary value $\overline u+(u-\overline u)=u$ from the cone $-\Gamma$. So we can apply Theorem~\ref{t:edgeofthewedge} in a neighbourhood of every point.
\end{proof}

\subsection*{Distributions as boundary values}

Let $n=1$, and let $X\subseteq\mathbb R$ and $W\subseteq\mathbb C$ be open sets with $W\cap\mathbb R=X$. Let $f$ be holomorphic in $W\setminus X$. Every point of $X$ has a neighbourhood $I$ in $X$ with $I+i(-r,r)\subset W$ for some $r>0$. If $f$ has boundary values on all these sets $I$ from both sides, then they fit together to distributions $f(x+i0)$ and $f(x-i0)$ on $X$.

\begin{theorem}[K\"othe, Tillmann]\label{t:jump}\tagat{0K3X}\nobreak 
\begin{enumerate}
\item[(a)] Let $u$ be a distribution on $\mathbb R$ with compact support $K$. For $z\in\mathbb C\setminus K$ let $f(z)$ be the value of the distribution $u$ at the function $t\mapsto\frac1{2\pi i}(t-z)^{-1}$. Then $f$ is holomorphic in $\mathbb C\setminus K$, $f(z)\to0$ for $|z|\to\infty$, and
\begin{equation}\label{e:jumpformula}
f(x\pm i0)=\pm\tfrac12u-\tfrac1{2\pi i}\,x^{-1}*u,\qquad u=f(x+i0)-f(x-i0) .
\end{equation}
No other holomorphic function in $\mathbb C\setminus K$ with the limit $0$ at infinity has the jump $f(x+i0)-f(x-i0)=u$.
\item[(b)] Let $X\subseteq\mathbb R$ and $W\subseteq\mathbb C$ be open sets with $W\cap\mathbb R=X$, and let $u\in\mathcal D'(X)$. There is a holomorphic function $f$ in $W\setminus X$ with boundary values on $X$ from both sides such that $u=f(x+i0)-f(x-i0)$. The function $f$ is determined up to the addition of a holomorphic function in $W$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $k$ be the order of $u$. For $0<|{\operatorname{Im}z}|\le1$ we have $|f(z)|\le C|{\operatorname{Im}z}|^{-k-1}$. So the boundary values exist by Theorem~\ref{t:boundaryvalues}. For $\eps\ne0$ we have $f(x+i\eps)=-\frac1{2\pi i}\bigl((\,\cdot\,+i\eps)^{-1}*u\bigr)(x)$. For $\eps\to0$ we get $f(x\pm i0)=-\frac1{2\pi i}(x\pm i0)^{-1}*u$, and \eqref{e:jumpformula} follows from \eqref{e:plemelj}. The difference of two functions with these properties extends by Theorem~\ref{t:edgeofthewedge} to an entire function with the limit $0$ at infinity. So it is $0$.

(b) The second statement follows from Theorem~\ref{t:edgeofthewedge}. For the first we choose compact sets $L_1\subset L_2\subset\cdots$ with the union $W$ such that $L_i$ is contained in the interior of $L_{i+1}$ and every holomorphic function in a neighbourhood of $L_i$ is on $L_i$ a uniform limit of holomorphic functions in $W$. By Runge's theorem there are such sets. With a locally finite partition of unity on $X$ we write $u=u_0+u_1+\cdots$, where every $u_i$ has compact support in $X$, and for $i\ge1$ this support does not intersect $L_i$. Let $f_i$ be the function of (a) for $u_i$. For $i\ge1$ there is a holomorphic function $h_i$ in $W$ with $|f_i-h_i|\le2^{-i}$ on $L_i$. We put
\[
f=f_0+\sum_{i\ge1}(f_i-h_i) .
\]
In the interior of $L_j$ the sum of the terms with $i\ge j$ is holomorphic. So $f$ is holomorphic in $W\setminus X$, and in the interior of $L_j$ it has the jump $u_0+\dots+u_{j-1}$, which is equal to $u$ there.
\end{proof}

So $\mathcal D'(X)$ is isomorphic to a quotient of two spaces of holomorphic functions. We take the functions in $W\setminus X$ that satisfy near $X$ the growth condition of Theorem~\ref{t:boundaryvalues}, modulo the functions that are holomorphic in $W$. If we leave out the growth condition, then we get a larger space, Sato's hyperfunctions on $X$.

For $\operatorname{Im}z>0$ the function in part (a) is $f(z)=\frac1{2\pi}\int_0^\infty\hat u(\xi)\,e^{iz\xi}\,d\xi$. So $f(x+i0)$ is the part of $u$ with the frequencies $\xi>0$, and $-f(x-i0)$ is the part with the frequencies $\xi<0$. The jump is also the source of the function $f$ in the sense of the operator $\partial_{\bar z}=\frac12(\partial_x+i\partial_y)$.

\begin{proposition}\label{p:jumpsource}\tagat{01NO}\nobreak 
Let $W\subseteq\mathbb C$ be open and $X=W\cap\mathbb R$, and let $f$ be holomorphic in $W\setminus X$ with boundary values on $X$ from both sides. For every $\varphi\in C_c^\infty(W)$ the limit
\[
F(\varphi)=\lim_{\eps\to0}\int_{|y|>\eps}f(x+iy)\,\varphi(x,y)\,dx\,dy
\]
exists. $F$ is a distribution on $W$ that is equal to $f$ on $W\setminus X$, and
\[
\partial_{\bar z}F=\frac i2\,\bigl(f(x+i0)-f(x-i0)\bigr)\otimes\delta(y) .
\]
\end{proposition}

\begin{proof}
For $y\ne0$ let $I(y)=\int f(x+iy)\,\varphi(x,y)\,dx$. By Theorem~\ref{t:limits}(b) $I(y)$ converges for $y\to0$, $\pm y>0$, to the value of $f(x\pm i0)$ at $\varphi(\,\cdot\,,0)$. So $I$ is bounded, and the limit exists. By Theorem~\ref{t:limits}(a) $F$ is a distribution. We have $f\,\partial_{\bar z}\varphi=\partial_{\bar z}(f\varphi)$ outside of $X$. The integral of $\partial_x(f\varphi)$ over $|y|>\eps$ is $0$, and that of $\partial_y(f\varphi)$ is $I(-\eps)-I(\eps)$. So $(\partial_{\bar z}F)(\varphi)=-F(\partial_{\bar z}\varphi)=\lim_{\eps\to0}\frac i2\,(I(\eps)-I(-\eps))$.
\end{proof}

If the two boundary values are equal, then $\partial_{\bar z}F=0$, and by Corollary~\ref{c:parametrix} $F$ is a holomorphic function in $W$. This is another proof of Theorem~\ref{t:edgeofthewedge} for $n=1$.

In several variables we use the dual cones $\Gamma_j^\circ=\{\xi\in\mathbb R^n:\langle y,\xi\rangle\ge0\text{ for all }y\in\Gamma_j\}$.

\begin{theorem}\label{t:sumofboundaryvalues}\tagat{0K3Y}\nobreak 
Let $\Gamma_1,\dots,\Gamma_m$ be open convex cones such that $\mathbb R^n$ is the union of the cones $\Gamma_j^\circ$. Every distribution $u$ on $\mathbb R^n$ with compact support is a sum $u=u_1+\dots+u_m$, where $u_j$ is the boundary value of a holomorphic function in $\mathbb R^n+i\Gamma_j$.
\end{theorem}

\begin{proof}
Let $A_j$ be the set of all points of $\Gamma_j^\circ$ that are not in $\Gamma_i^\circ$ for any $i<j$. We put
\[
f_j(z)=(2\pi)^{-n}\int_{A_j}\hat u(\xi)\,e^{i\langle z,\xi\rangle}\,d\xi\qquad(z\in\mathbb R^n+i\Gamma_j) .
\]
Let $\Gamma'$ be a closed subcone of $\Gamma_j$. If $y\in\Gamma'$ and $\xi\in\Gamma_j^\circ$ are different from $0$, then $\langle y,\xi\rangle>0$, because $\langle\,\cdot\,,\xi\rangle\ge0$ in a neighbourhood of $y$. By compactness $\langle y,\xi\rangle\ge c|y||\xi|$ with some $c>0$. We have $|\hat u(\xi)|\le C(1+|\xi|)^k$ with some $C$ and $k$. So the integral converges for $\operatorname{Im}z\in\Gamma'$, the function $f_j$ is holomorphic, and $|f_j(x+iy)|\le C'|y|^{-n-k}$ for $y\in\Gamma'$ with $0<|y|\le1$. For $\varphi\in C_c^\infty(\mathbb R^n)$ we get
\[
\int f_j(x+iy)\varphi(x)\,dx=(2\pi)^{-n}\int_{A_j}e^{-\langle y,\xi\rangle}\,\hat u(\xi)\,\hat\varphi(-\xi)\,d\xi .
\]
If $y$ tends to $0$ in $\Gamma_j$, then the factor $e^{-\langle y,\xi\rangle}\le1$ tends to $1$. The sum of the limits is $(2\pi)^{-n}\int\hat u(\xi)\hat\varphi(-\xi)\,d\xi=u(\varphi)$, because the sets $A_j$ are disjoint and their union is $\mathbb R^n$.
\end{proof}

There are always $n+1$ cones of this kind. Let $\xi_0,\dots,\xi_n\in\mathbb R^n$ be vectors with the sum $0$ such that any $n$ of them are linearly independent, and let $\Gamma_j$ be the set of all $y$ with $\langle y,\xi_i\rangle>0$ for all $i\ne j$. Then $\Gamma_j^\circ$ is the set of all sums $\sum_{i\ne j}a_i\xi_i$ with $a_i\ge0$. For $\xi\in\mathbb R^n$ we have $\xi=\sum_ia_i\xi_i$ with numbers $a_i$, and we can subtract the smallest of them from all others. So $\xi$ is in one of these cones. For the $2^n$ cones that are given by the signs of the coordinates the theorem can also be proved with the function $u_t\bigl(\prod_j(t_j-z_j)^{-1}\bigr)$, as in the case $n=1$. If $u$ is a distribution on an open set $X$ and $X'$ is an open set with compact closure in $X$, then we can apply the theorem to $\chi u$, where $\chi\in C_c^\infty(X)$ is $1$ on $X'$. So on $X'$ every distribution on $X$ is a sum of $n+1$ boundary values.

\subsection*{Notes}

K\"othe studied boundary values on closed analytic curves \cite{Koe52}, and Tillmann those on the line and on products of curves \cite{Til53,Til61}. The conditions for the growth and, for $X=\mathbb R$, Theorem~\ref{t:jump} are in these papers. For cones the implication from (a) to (c) in Theorem~\ref{t:boundaryvalues} and Proposition~\ref{p:boundaryregular}(a) are in \cite[Section~3.1]{HorI}; the converse is proved there for $n=1$. The formula \eqref{e:boundaryformula} is also from there; it is proved in a different way, and the bound for the order is stated for integers $N$. Proposition~\ref{p:jumpsource} is \cite[Theorem~3.1.12]{HorI}. Sokhotski found the formulas \eqref{e:plemelj} in 1873, and Plemelj \cite{Ple08} in 1908. Hyperfunctions were introduced in \cite{Sat59}.

Bogoliubov found Theorem~\ref{t:edgeofthewedge} in 1956, for an application in quantum field theory. According to Browder no complete proof had been published before the papers of Epstein \cite{Eps60} and Browder \cite{Bro63}. Epstein's theorem is more general. If $u$ is the boundary value of two functions from arbitrary cones $\Gamma_1$ and $\Gamma_2$, then locally it is the boundary value of a function from the convex hull of $\Gamma_1\cup\Gamma_2$. For functions in whole tubes this is Corollary~\ref{c:tubeedge}. The integral in our Step~2 is from Rudin's lectures \cite{Rud71}. We know it from \cite[Theorem~2.5]{Hui09}. Proposition~\ref{p:separatelyholomorphic} is in Bernstein's memoir of 1912; see \cite{AkRo73}, where the bound $|F|\le M$ is proved as in our proof and where a case of Theorem~\ref{t:edgeofthewedge} is derived from Bernstein's theorem. Browder used a theorem of this kind. Siciak \cite{Sic69} showed that one can leave out the assumption that the extensions are bounded.

\section{Laplace transforms and supports in cones}\label{s:tubes}

The Fourier transform of a distribution with compact support is an entire function. If a distribution decreases exponentially, or only if its support is contained in a cone, then there is a similar holomorphic function in a set of the form $\mathbb R^n+i\omega$. Such a set is called a \emph{tube}\index{tube}. In this section we study these transforms. A tempered distribution has its support in a cone if and only if its Fourier transform is the boundary value of a holomorphic function in a tube with a certain bound. Then we exchange the roles of a distribution and its Fourier transform and consider square integrable functions and measures whose spectrum is contained in a cone.

\subsection*{The domain of the transform}

For $u\in\mathcal D'(\mathbb R^n)$ let $\Omega_u$ be the set of all $\eta\in\mathbb R^n$ such that $e^{\langle\,\cdot\,,\eta\rangle}u$ is tempered.

\begin{theorem}[Schwartz]\label{t:laplace}\tagat{0K83}\index{Laplace transform of a distribution}\nobreak 
\begin{enumerate}
\item[(a)] The set $\Omega_u$ is convex. If its interior $\omega$ is not empty, then there is a holomorphic function $\hat u$ in $\mathbb R^n+i\omega$ such that $\hat u(\,\cdot\,+i\eta)$ is the Fourier transform of $e^{\langle\,\cdot\,,\eta\rangle}u$ for every $\eta\in\omega$. For every compact set $M\subset\omega$ there are $C$ and $N$ with
\begin{equation}\label{e:tubebound}
|\hat u(\zeta)|\le C(1+|\zeta|)^N\qquad(\operatorname{Im}\zeta\in M) .
\end{equation}
\item[(b)] Let $\omega\subseteq\mathbb R^n$ be open, connected and not empty, and let $U$ be a holomorphic function in $\mathbb R^n+i\omega$ that has a bound like \eqref{e:tubebound} for every compact set $M\subset\omega$. There is exactly one distribution $u$ on $\mathbb R^n$ with $\omega\subseteq\Omega_u$ and $U=\hat u$ in $\mathbb R^n+i\omega$. In particular, $U$ extends to a holomorphic function in the tube over the convex hull of $\omega$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $\eta_1,\eta_2\in\Omega_u$ and $\eta=s\eta_1+(1-s)\eta_2$ with $0<s<1$. Then $e^{\langle x,\eta\rangle}=h(x)(e^{\langle x,\eta_1\rangle}+e^{\langle x,\eta_2\rangle})$ with $h(x)=g(\langle x,\eta_1-\eta_2\rangle)$ and $g(\tau)=e^{s\tau}/(e^\tau+1)$. All derivatives of $g$ are bounded. So $e^{\langle\,\cdot\,,\eta\rangle}u$ is tempered, and $\Omega_u$ is convex.

Let $\eta_0,\dots,\eta_n\in\omega$ be points that do not lie in a hyperplane, and let $\eta$ be in the interior of their convex hull. Let $S(x)=\sum_je^{\langle x,\eta_j\rangle}$. Since $0$ is in the interior of the convex hull of the vectors $\eta_j-\eta$, there is $c>0$ with $\max_j\langle x,\eta_j-\eta\rangle\ge c|x|$ for all $x$. So $e^{\langle x,\eta\rangle}/S(x)\le e^{-c|x|}$. The quotients $\partial^\alpha S/S$ are bounded. Hence for $\zeta\in\mathbb C^n$ with $\operatorname{Im}\zeta=\eta$ the function $\psi_\zeta(x)=e^{-i\langle x,\zeta\rangle}/S(x)$ is in $\mathcal S(\mathbb R^n)$, and its norms $p_k$ are at most a constant times $(1+|\zeta|)^k$, locally uniformly in $\eta$. The distribution $Su=\sum_je^{\langle\,\cdot\,,\eta_j\rangle}u$ is tempered. We put $\hat u(\zeta)=(Su)(\psi_\zeta)$. This is a holomorphic function, because we can differentiate with respect to $\zeta$ under $Su$, and it has a bound like \eqref{e:tubebound} near $\eta$. For $\varphi\in\mathcal S(\mathbb R^n)$ we have $\int\varphi(\xi)\psi_{\xi+i\eta}\,d\xi=\hat\varphi\,e^{\langle\,\cdot\,,\eta\rangle}/S$ with an integral that converges in $\mathcal S(\mathbb R^n)$. So $\int\hat u(\xi+i\eta)\varphi(\xi)\,d\xi$ is the value of $e^{\langle\,\cdot\,,\eta\rangle}u$ at $\hat\varphi$. Therefore $\hat u(\,\cdot\,+i\eta)$ is the Fourier transform of $e^{\langle\,\cdot\,,\eta\rangle}u$, and $\hat u(\zeta)$ does not depend on the choice of the points $\eta_j$.

(b) For $\eta\in\omega$ let $u_\eta\in\mathcal S'(\mathbb R^n)$ be the distribution with the Fourier transform $U(\,\cdot\,+i\eta)$. By Cauchy's inequalities the derivatives of $U$ have bounds of the same kind. So $U(\,\cdot\,+i\eta)$, as a function of $\eta$ with values in $\mathcal S'(\mathbb R^n)$, is differentiable, and its derivative with respect to $\eta_j$ is $i\partial_{\xi_j}U(\,\cdot\,+i\eta)$. This is the Fourier transform of $x_ju_\eta$, by Theorem~\ref{t:temperedfourier}(b). Hence the derivative of $u_\eta$ with respect to $\eta_j$ is $x_ju_\eta$, and the distribution $e^{-\langle\,\cdot\,,\eta\rangle}u_\eta$ does not depend on $\eta\in\omega$. It is the distribution $u$ of the theorem, and there is no other one. By (a) $\Omega_u$ contains the convex hull of $\omega$, which is an open set.
\end{proof}

The function $\hat u$ is called the \emph{Fourier--Laplace transform}\index{Fourier--Laplace transform} of $u$. If the support of $u$ is compact, then it is the function of \hyperref[s:paleywiener]{Section~5.3}. For $P(D)u$ and for the product of $u$ with a polynomial the usual rules are true.

\begin{example}\label{x:laplace}\tagat{0K84}\nobreak 
(1) Let $a\in\mathbb R$, $u(x)=e^{ax}$ for $x>0$ and $u(x)=0$ for $x<0$ on $\mathbb R$. Then $\Omega_u=(-\infty,-a]$ and $\hat u(\zeta)=1/(i\zeta-a)$ for $\operatorname{Im}\zeta<-a$. For $u(x)=e^{-|x|}$ we get $\Omega_u=[-1,1]$ and $\hat u(\zeta)=2/(1+\zeta^2)$.

(2) Let $u(x)=\exp(ie^x)$ on $\mathbb R$. This function is bounded. Its derivatives show that $e^{kx}u$ is tempered for $k=0,1,2,\dots$. For $\eta<0$ the function $e^{\eta x}u$ is not tempered, because it is almost equal to $e^{\eta x}$ for $x\to-\infty$. So $\Omega_u=[0,\infty)$, although $|e^{\eta x}u|$ grows exponentially for $\eta>0$. If we substitute $s=e^x$, then we get
\[
\hat u(\zeta)=\int_0^\infty e^{is}s^{-i\zeta-1}\,ds=e^{\pi\zeta/2}\,\Gamma(-i\zeta)\qquad(\operatorname{Im}\zeta>0) .
\]
The integral is absolutely convergent at $0$, and it is an improper integral at $\infty$ if $\operatorname{Im}\zeta<1$. For the other $\zeta$ the formula follows by analytic continuation.
\end{example}

\subsection*{Supports in cones}

As in \hyperref[s:boundaryvalues]{Section~5.9} let $\Gamma$ be an open convex cone in $\mathbb R^n$ that is not empty and does not contain $0$. For $\eta\in\Gamma$ let $d(\eta)$ be the distance of $\eta$ from the boundary of $\Gamma$. We consider the closed convex cone
\[
C=\{x\in\mathbb R^n:\langle x,\eta\rangle\le0\text{ for all }\eta\in\Gamma\} .
\]
It contains no line. Every closed convex cone that contains no line and is neither empty nor equal to $\{0\}$ has this form. We can take for $\Gamma$ the interior of the set of all $\eta$ with $\langle x,\eta\rangle\le0$ for all $x\in C$. If $x\in C$ and $x\ne0$, then $\eta+d(\eta)x/|x|$ is in the closure of $\Gamma$. So
\begin{equation}\label{e:conedistance}
\langle x,\eta\rangle\le-d(\eta)|x|\qquad(x\in C,\ \eta\in\Gamma) .
\end{equation}

\begin{theorem}\label{t:conesupport}\tagat{039S}\nobreak 
For $u\in\mathcal S'(\mathbb R^n)$ the following conditions are equivalent.
\begin{enumerate}
\item[(a)] $\operatorname{supp}u\subseteq C$.
\item[(b)] $\hat u$ is the boundary value of a holomorphic function $F$ in $\mathbb R^n+i\Gamma$, and there are numbers $A$ and $N$ with
\begin{equation}\label{e:conebound}
|F(\zeta)|\le A(1+|\zeta|)^N\bigl(1+d(\operatorname{Im}\zeta)^{-N}\bigr)\qquad(\operatorname{Im}\zeta\in\Gamma) .
\end{equation}
\end{enumerate}
In this case $\Gamma\subseteq\Omega_u$, $F$ is the Fourier--Laplace transform of $u$, and $F(\,\cdot\,+i\eta)\to\hat u$ in $\mathcal S'(\mathbb R^n)$ if $\eta$ tends to $0$ in $\Gamma$.
\end{theorem}

\begin{proof}
(a)$\Rightarrow$(b). For $0<\eps\le1$ let $C_\eps$ be the set of all points whose distance from $C$ is at most $\eps$. By regularization of the characteristic function of $C_{\eps/2}$ we get a function $\chi_\eps\in C^\infty(\mathbb R^n)$ with support in $C_\eps$ and with $\chi_\eps=1$ in a neighbourhood of $C$ such that $|\partial^\alpha\chi_\eps|\le B_\alpha\eps^{-|\alpha|}$ for all $\alpha$. By \eqref{e:conedistance} $\langle x,\eta\rangle\le-d(\eta)|x|+2\eps|\eta|$ for $x\in C_\eps$ and $\eta\in\Gamma$. So $\chi_\eps e^{-i\langle\,\cdot\,,\zeta\rangle}\in\mathcal S(\mathbb R^n)$ for $\operatorname{Im}\zeta=\eta\in\Gamma$. We put
\[
F(\zeta)=u(\chi_\eps e^{-i\langle\,\cdot\,,\zeta\rangle}) .
\]
This does not depend on $\eps$ and $\chi_\eps$, and it is a holomorphic function in $\mathbb R^n+i\Gamma$. Let $k$ and $A_0$ be numbers with $|u(\varphi)|\le A_0\,p_k(\varphi)$ for all $\varphi\in\mathcal S(\mathbb R^n)$. If we take $\eps=1/(1+|\eta|)$, then
\[
|F(\zeta)|\le A_1(1+|\zeta|)^k\sup_{x\in\mathbb R^n}(1+|x|)^ke^{-d(\eta)|x|},
\]
and this gives \eqref{e:conebound} with $N=k$. The function $F(\,\cdot\,+i\eta)$ is the Fourier transform of $\chi_1e^{\langle\,\cdot\,,\eta\rangle}u=e^{\langle\,\cdot\,,\eta\rangle}u$. If $\eta$ tends to $0$ in $\Gamma$, then the functions $\chi_1e^{\langle\,\cdot\,,\eta\rangle}$ and their derivatives are bounded, and they converge to $\chi_1$ and its derivatives, uniformly on compact sets. So $e^{\langle\,\cdot\,,\eta\rangle}u\to u$ and $F(\,\cdot\,+i\eta)\to\hat u$ in $\mathcal S'(\mathbb R^n)$.

(b)$\Rightarrow$(a). By Theorem~\ref{t:laplace}(b) there is a distribution $v$ with $\Gamma\subseteq\Omega_v$ and $F=\hat v$. We show that $v=u$. Let $\eta\in\Gamma$. By \eqref{e:conebound} we have $|F(\xi+is\eta)|\le A'(1+|\xi|)^Ns^{-N}$ for $0<s\le1$. So we can use the proof of Theorem~\ref{t:boundaryvalues} for functions $\varphi\in\mathcal S(\mathbb R^n)$. It shows that the integrals $\int F(\xi+is\eta)\varphi(\xi)\,d\xi$ converge for $s\to0$ and that the limit is a tempered distribution. This limit is $\hat u$, because $C_c^\infty(\mathbb R^n)$ is dense in $\mathcal S(\mathbb R^n)$. The function $F(\,\cdot\,+is\eta)$ is the Fourier transform of $e^{s\langle\,\cdot\,,\eta\rangle}v$, and this distribution converges to $v$ in $\mathcal D'(\mathbb R^n)$. Hence $v=u$.

Let $x_0\notin C$. Then there is $\eta\in\Gamma$ with $\langle x_0,\eta\rangle>0$. Let $\varphi\in C_c^\infty(\mathbb R^n)$ be a function whose support is contained in the set of all $x$ with $\langle x,\eta\rangle\ge c$ for some $c>0$. For $s>0$ let $\psi_s$ be the function with the Fourier transform $e^{-s\langle\,\cdot\,,\eta\rangle}\varphi$. Then
\[
u(\varphi)=(e^{s\langle\,\cdot\,,\eta\rangle}u)(e^{-s\langle\,\cdot\,,\eta\rangle}\varphi)=\int F(\xi+is\eta)\,\psi_s(\xi)\,d\xi .
\]
For every $m$ there is a number $B$ with $|\psi_s(\xi)|\le B(1+s)^me^{-cs}(1+|\xi|)^{-m}$ for $s\ge1$, by integration by parts. If $m>N+n$, then \eqref{e:conebound} shows that the integral converges to $0$ for $s\to\infty$. So $u(\varphi)=0$. Hence $x_0\notin\operatorname{supp}u$.
\end{proof}

Let $F$ be any holomorphic function in $\mathbb R^n+i\Gamma$ that satisfies \eqref{e:conebound}. By Theorem~\ref{t:boundaryvalues} it has a boundary value on $\mathbb R^n$, and the proof shows that this boundary value is a tempered distribution. So $F$ is the Fourier--Laplace transform of exactly one tempered distribution $u$ with support in $C$.

\begin{corollary}\label{c:conefundamental}\tagat{0K85}\nobreak 
Let $P\ne0$ be a polynomial in $n$ variables. The operator $P(D)$ has a tempered fundamental solution with support in $C$ if and only if $P(\zeta)\ne0$ for all $\zeta\in\mathbb R^n+i\Gamma$.
\end{corollary}

\begin{proof}
If $P(D)E=\delta$ and $E$ is tempered with support in $C$, then $P\hat E=1$ in $\mathbb R^n+i\Gamma$. Conversely, let $P$ have no zeros in this tube. Let $m$ be the degree of $P$ and $P_m$ the homogeneous part of degree $m$, and let $\theta\in\mathbb R^n$ be a unit vector with $P_m(\theta)\ne0$. The polynomial $P(\zeta+\tau\theta)$ in $\tau\in\mathbb C$ has the leading coefficient $P_m(\theta)$. If $|\tau|<d(\operatorname{Im}\zeta)$, then $\zeta+\tau\theta$ is in the tube. So all zeros of this polynomial have at least the absolute value $d(\operatorname{Im}\zeta)$, and
\[
|P(\zeta)|\ge|P_m(\theta)|\,d(\operatorname{Im}\zeta)^m\qquad(\operatorname{Im}\zeta\in\Gamma) .
\]
Hence $1/P$ is the Fourier--Laplace transform of a tempered distribution $E$ with support in $C$, and $P(D)E=\delta$.
\end{proof}

\begin{example}\label{x:waveoperator}\tagat{0K86}\nobreak 
Let $n\ge2$ and $A(\zeta)=\zeta_1^2-\zeta_2^2-\dots-\zeta_n^2$, and let $\Gamma$ be the cone of all $\eta$ with $\eta_1<0$ and $A(\eta)>0$. Then $C$ is the cone of all $x$ with $x_1\ge(x_2^2+\dots+x_n^2)^{1/2}$. By Example~\ref{x:boundaryvalues}(3) and symmetry $A$ has no zeros in $\mathbb R^n+i\Gamma$. The wave operator $\partial_1^2-\partial_2^2-\dots-\partial_n^2$ is $-A(D)$. So it has a fundamental solution whose support is contained in the cone $C$ of the future.
\end{example}

\begin{corollary}\label{c:tubeedge}\tagat{0K87}\nobreak 
\begin{enumerate}
\item[(a)] Let $\Gamma_1$ and $\Gamma_2$ be open convex cones that are not empty and do not contain $0$. Let $u\in\mathcal S'(\mathbb R^n)$, and let $\hat u$ be the boundary value of functions $F_1$ in $\mathbb R^n+i\Gamma_1$ and $F_2$ in $\mathbb R^n+i\Gamma_2$ as in {\rm(b)} of Theorem~\ref{t:conesupport}. Then there is a holomorphic function in the tube over the convex hull of $\Gamma_1\cup\Gamma_2$ that is equal to $F_1$ in $\mathbb R^n+i\Gamma_1$ and to $F_2$ in $\mathbb R^n+i\Gamma_2$. If this convex hull contains $0$, then $\hat u$ is a polynomial.
\item[(b)] Let $u_1,u_2\in\mathcal S'(\mathbb R^n)$ have their supports in $C$, and let $F_1$ and $F_2$ be their Fourier--Laplace transforms. Then $u_1*u_2$ is tempered, and its Fourier--Laplace transform is $F_1F_2$. If $u_1\ne0$ and $u_2\ne0$, then $u_1*u_2\ne0$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) The convex hull $\Gamma$ of $\Gamma_1\cup\Gamma_2$ is an open convex cone. By Theorem~\ref{t:conesupport} $\langle x,\eta\rangle\le0$ for all $x\in\operatorname{supp}u$ and $\eta\in\Gamma_1\cup\Gamma_2$, and so for all $\eta\in\Gamma$. If $0\in\Gamma$, then $\Gamma=\mathbb R^n$. So $\operatorname{supp}u\subseteq\{0\}$, and $\hat u$ is a polynomial. Otherwise we apply the same theorem to $\Gamma$.

(b) The function $F_1F_2$ satisfies \eqref{e:conebound} with other numbers $A$ and $N$. So it is the Fourier--Laplace transform of a tempered distribution $v$ with support in $C$. Let $\chi\in C_c^\infty(\mathbb R^n)$ with $\chi=1$ near $0$, let $\chi_j(x)=\chi(x/j)$ and $\eta\in\Gamma$. The transform of $e^{\langle\,\cdot\,,\eta\rangle}\bigl((\chi_ju_1)*u_2\bigr)=(e^{\langle\,\cdot\,,\eta\rangle}\chi_ju_1)*(e^{\langle\,\cdot\,,\eta\rangle}u_2)$ is the product of the two transforms, by Theorem~\ref{t:temperedconvolution}. For $j\to\infty$ it converges to $F_1(\,\cdot\,+i\eta)F_2(\,\cdot\,+i\eta)$ in $\mathcal S'(\mathbb R^n)$, because the transforms of $e^{\langle\,\cdot\,,\eta\rangle}\chi_ju_1$ converge at every point and have a common bound $B(1+|\xi|)^N$. On every compact set $(\chi_ju_1)*u_2$ is equal to $u_1*u_2$ for large $j$, because the addition is proper on $C\times C$. Hence $u_1*u_2=v$. If $F_1F_2=0$ in the connected set $\mathbb R^n+i\Gamma$, then $F_1=0$ or $F_2=0$.
\end{proof}

Part (a) is a version of the theorem on the edge of the wedge for functions in tubes. The cones are arbitrary, and the extension is defined in the whole tube over the convex hull.

\subsection*{Square integrable functions}

Now we exchange the roles of $u$ and $\hat u$. We use the dual cone $\Gamma^\circ=\{\xi:\langle y,\xi\rangle\ge0\text{ for all }y\in\Gamma\}=-C$. By Theorem~\ref{t:conesupport} the spectrum of a tempered distribution $u$ is contained in $\Gamma^\circ$ if and only if $u$ is the boundary value of a holomorphic function $f$ in $\mathbb R^n+i\Gamma$ with a bound like \eqref{e:conebound}. The function $f$ is the Fourier--Laplace transform of $(2\pi)^{-n}\hat u(-\,\cdot\,)$, or
\[
f(z)=(2\pi)^{-n}\,\hat u(e^{i\langle z,\,\cdot\,\rangle})\qquad(\operatorname{Im}z\in\Gamma) ,
\]
where $e^{i\langle z,\,\cdot\,\rangle}$ is changed outside of a neighbourhood of $\Gamma^\circ$. For square integrable functions the bound has a simple form.

\begin{theorem}[Paley, Wiener, Bochner]\label{t:hardy}\tagat{0F0H}\index{Paley-Wiener theorem for tubes@Paley–Wiener theorem for tubes}\nobreak 
\begin{enumerate}
\item[(a)] Let $u\in L^2(\mathbb R^n)$ with $\hat u=0$ almost everywhere outside $\Gamma^\circ$. The function
\begin{equation}\label{e:hardy}
f(z)=(2\pi)^{-n}\int_{\Gamma^\circ}\hat u(\xi)\,e^{i\langle z,\xi\rangle}\,d\xi
\end{equation}
is holomorphic in $\mathbb R^n+i\Gamma$. We have $\|f(\,\cdot\,+iy)\|_{L^2}\le\|u\|_{L^2}$ for all $y\in\Gamma$, and $f(\,\cdot\,+iy)\to u$ in $L^2(\mathbb R^n)$ if $y$ tends to $0$ in $\Gamma$.
\item[(b)] Let $f$ be holomorphic in $\mathbb R^n+i\Gamma$, and let the norms $\|f(\,\cdot\,+iy)\|_{L^2}$ with $y\in\Gamma$ be bounded. Then there is exactly one function $u$ as in {\rm(a)} such that \eqref{e:hardy} is true.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By \eqref{e:conedistance} $|e^{i\langle z,\xi\rangle}|\le e^{-d(y)|\xi|}$ for $\xi\in\Gamma^\circ$ and $y=\operatorname{Im}z\in\Gamma$. So $f$ is holomorphic. The Fourier transform of $f(\,\cdot\,+iy)$ is $e^{-\langle y,\,\cdot\,\rangle}\hat u$. The rest follows from Plancherel's theorem and dominated convergence.

(b) Let $M$ be a bound for the norms. The value of $|f|^2$ at a point is at most its mean value over a ball in $\mathbb C^n$. So $f$ is bounded for $\operatorname{Im}z$ in a compact subset of $\Gamma$. By Theorem~\ref{t:laplace}(b) there is a distribution $v$ such that $f(\,\cdot\,+iy)$ is the Fourier transform of $e^{\langle\,\cdot\,,y\rangle}v$ for all $y\in\Gamma$. By Plancherel's theorem $v$ is a function and
\[
\int|v(x)|^2e^{2\langle x,y\rangle}\,dx\le(2\pi)^{-n}M^2\qquad(y\in\Gamma) .
\]
For $y\to0$ we get $v\in L^2(\mathbb R^n)$ by Fatou's lemma. For $y=sy_0$ and $s\to\infty$ we see that $v=0$ almost everywhere in the half-space $\langle x,y_0\rangle>0$. We use this for all $y_0$ in a countable dense subset of $\Gamma$. So $v=0$ almost everywhere outside $C$. Let $u=\hat v$. Then $\hat u(\xi)=(2\pi)^nv(-\xi)$, and \eqref{e:hardy} is the formula $f(z)=\int v(x)e^{-i\langle x,z\rangle}dx$. By (a) $u$ is the limit of $f(\,\cdot\,+iy)$, so it is determined by $f$.
\end{proof}

For $n=1$ and $\Gamma=(0,\infty)$ the functions $f$ in (b) form the \emph{Hardy space}\index{Hardy space} $H^2$ of the half-plane $\operatorname{Im}z>0$. The Hilbert transformation $H$ is the multiplication of $\hat u$ by $-i\operatorname{sgn}\xi$. So the spectrum of $u\in L^2(\mathbb R)$ is contained in $[0,\infty)$ if and only if $Hu=-iu$. If $a$ and $b$ are the real part and the imaginary part of $u$, then this means that $b=Ha$ and $a=-Hb$. In physics such equations are called dispersion relations. There $u(\omega)=\int g(t)e^{i\omega t}\,dt$, where $g$ is the response of a system to a signal at the time $0$, so that $g(t)=0$ for $t<0$.

The spectrum of $u$ also restricts the absolute value of $u$. The following theorem describes all functions $|u|$.

\begin{theorem}[Szeg\H o, Paley, Wiener]\label{t:logintegral}\tagat{0K88}\index{Szego, Paley and Wiener, theorem of@Szegő, Paley and Wiener, theorem of}\nobreak 
Let $\varrho\in L^2(\mathbb R)$ with $\varrho\ge0$, and suppose that $\varrho$ is not $0$ almost everywhere. There is a function $u\in L^2(\mathbb R)$ with $|u|=\varrho$ almost everywhere and with $\hat u=0$ on $(-\infty,0)$ if and only if
\begin{equation}\label{e:logintegral}
\int_{-\infty}^\infty\frac{|\log\varrho(x)|}{1+x^2}\,dx<\infty .
\end{equation}
\end{theorem}

\begin{proof}
Let $P_y(x)=\pi^{-1}y/(x^2+y^2)$ be Poisson's kernel. Let $u$ be such a function, let $f$ be the function in Theorem~\ref{t:hardy}(a), and let $z_0=a+ib$ be a point with $b>0$ and $f(z_0)\ne0$. By the inequality of Cauchy and Schwarz $|f(x+iy)|\le\|u\|_{L^2}y^{-1/2}$. Let $\eps>0$ and $\kappa>0$. The function $g(z)=\log\max(|f(z+i\eps)|,\kappa)$ is subharmonic for $\operatorname{Im}z>0$, and it is continuous and bounded for $\operatorname{Im}z\ge0$. The difference of $g$ and the Poisson integral of its boundary values is bounded, subharmonic, and $0$ on the real line. For every $\tau>0$ it is at most $\tau\log|z+i|$ by the maximum principle. So it is at most $0$. For $\kappa\to0$ we get
\[
\log|f(z_0+i\eps)|\le\int P_b(x-a)\,\log|f(x+i\eps)|\,dx .
\]
Let $\log^+t=\max(\log t,0)$ and $\log^-t=\max(-\log t,0)$. We let $\eps\to0$ through a sequence for which $f(x+i\eps)\to u(x)$ almost everywhere. Since $|{\log^+s-\log^+t}|\le|s-t|$, the functions $\log^+|f(\,\cdot\,+i\eps)|$ converge to $\log^+|u|$ in $L^2(\mathbb R)$. By Fatou's lemma
\[
\int P_b(x-a)\log^-|u(x)|\,dx\le\int P_b(x-a)\log^+|u(x)|\,dx-\log|f(z_0)|<\infty .
\]
This proves \eqref{e:logintegral}, because $P_b(x-a)\ge c/(1+x^2)$ for some $c>0$.

Conversely, let \eqref{e:logintegral} be true. The Poisson integral $h(x+iy)=\int P_y(x-t)\log\varrho(t)\,dt$ is a harmonic function for $y>0$, and there is a holomorphic function $f$ in this half-plane with $|f|=e^h$. By Jensen's inequality $|f(x+iy)|^2\le\int P_y(x-t)\varrho(t)^2\,dt$. So $\|f(\,\cdot\,+iy)\|_{L^2}\le\|\varrho\|_{L^2}$. Let $u$ be the function in Theorem~\ref{t:hardy}(b). Then $f(\,\cdot\,+iy)\to u$ in $L^2(\mathbb R)$ for $y\to0$. By Lebesgue's theorem $h(x+iy)\to\log\varrho(x)$ for almost all $x$. Hence $|u|=\varrho$ almost everywhere.
\end{proof}

So a function $u\ne0$ in $L^2(\mathbb R)$ whose spectrum is contained in a half-line is different from $0$ almost everywhere, and it cannot satisfy an inequality $|u(x)|\le Ce^{-c|x|}$ with $c>0$.

\subsection*{Measures}

A measure on $\mathbb R$ whose spectrum is contained in a half-line has a density. This is a theorem of F.~and M.~Riesz. It has a local version for all cones. The sets $X+i\Gamma(r)$ are defined in \hyperref[s:boundaryvalues]{Section~5.9}.

\begin{theorem}[F. and M.~Riesz, Bochner, Brummelhuis]\label{t:fmriesz}\tagat{0K89}\index{Riesz, F. and M., theorem of}\nobreak 
Let $X\subseteq\mathbb R^n$ be open and $r>0$, and let $f$ be a holomorphic function in $X+i\Gamma(r)$ whose boundary value on $X$ is a measure $\mu$. Then $\mu=h\,dx$ with a locally integrable function $h$.
\end{theorem}

\begin{proof}
\emph{Step 1.} Let $Y\in\Gamma$ with $|Y|<r/4$. We choose linear coordinates in $\mathbb R^n$ such that $Y=e_1$. Let $E\subset X$ be a compact set such that $\{s\in\mathbb R:(s,x')\in E\}$ is a null set for every $x'\in\mathbb R^{n-1}$. We show that $\mu(E)=0$.

For $\delta>0$ let $E^\delta$ be the set of all points whose distance from $E$ is at most $\delta$, and let $\ell_\delta(x')$ be the measure of the set of all $s$ with $(s,x')\in E^\delta$. For $\delta\searrow0$ the functions $\ell_\delta$ decrease to $0$ at every point. Since the sets $E^\delta$ are compact, the sets $\{\ell_\delta\ge\eps\}$ with $\eps>0$ are compact too. So $\ell_\delta\to0$ uniformly. Therefore there are numbers $\delta_j\to0$ and functions $g_j\in C_c^\infty(X)$ with $0\le g_j\le1$, with $g_j=1$ in a neighbourhood of $E$, with support in $E^{\delta_j}$ and with $\int g_j(s,x')\,ds\le2^{-j}$ for all $x'$. For $z=x_1+it$ with $t>0$ we put
\[
q_J(z,x')=1+\frac1{\pi i}\int\frac{g_1(s,x')+\dots+g_J(s,x')}{s-z}\,ds,\qquad h_J=\frac{q_J}{1+q_J} .
\]
These functions are holomorphic in $z$. Integration by parts with $\log(s-z)$ shows that $q_J$ and all its derivatives extend continuously to $t=0$. The real part of $q_J$ is $1$ plus the Poisson integral of $g_1+\dots+g_J$. So $\operatorname{Re}q_J\ge1$ and $|h_J|<1$, and for $t=0$ we have $\operatorname{Re}q_J=1+g_1+\dots+g_J$.

We let $J\to\infty$. At the points of $E$ we have $\operatorname{Re}q_J=1+J$, and so $|1-h_J|\le1/J$. At every point with $t>0$, and for $t=0$ at every point $x\in X\setminus E$, the numbers $q_J$ converge. For the integral with $g_j$ is at most $2^{-j}/d$, where $d$ is the smallest value of $|s-z|$ on the support of $g_j(\,\cdot\,,x')$. If $t>0$, then $d\ge t$. If $t=0$ and $x\notin E$, then $d$ is at least half the distance of $x$ from $E$ for all large $j$. So at all these points $h_J$ converges to a number of absolute value less than $1$. Let $H_J=h_J^p$ with $p=\lfloor\sqrt J\rfloor$. Then $|H_J|\le1$, $H_J\to1$ on $E$, and $H_J\to0$ on $X\setminus E$ and at all points with $t>0$.

Let $\varphi\in C_c^\infty(X)$ with $\varphi=1$ on $E$. By Theorem~\ref{t:boundaryvalues} there are $A$ and $N$ with $|f(x+ite_1)|\le At^{-N}$ for $x\in\operatorname{supp}\varphi$ and $0<t\le2$. Let $m>N$. We have
\begin{align*}
\int H_J\varphi\,d\mu={}&\sum_{j<m}\frac{i^j}{j!}\int f(x+ie_1)H_J(x_1+i,x')\partial_1^j\varphi(x)\,dx\\
&+\frac{i^m}{(m-1)!}\int_0^1\!t^{m-1}\!\int f(x+ite_1)H_J(x_1+it,x')\partial_1^m\varphi(x)\,dx\,dt .
\end{align*}
For $0<\eps<1$ let $g(t)=f(x+i(\eps+t)e_1)H_J(x_1+it,x')$. As a function of $t\in[0,1]$ it has the derivatives $i^j\partial_1^jg$. As in the proof of Theorem~\ref{t:boundaryvalues} we use Taylor's formula at $t=1$ for $g(0)$, multiply by $\varphi$ and integrate by parts. This gives the equation with $f(x+i(\eps+t)e_1)$ in place of $f(x+ite_1)$ on the right side, also for $t=1$, and with $\int f(x+i\eps e_1)H_J(x)\varphi(x)\,dx$ on the left side. For $\eps\to0$ we get the equation, because $H_J\varphi$ for $t=0$ is a test function.

For $J\to\infty$ the right side of the equation converges to $0$ and the left side to $\int_E\varphi\,d\mu=\mu(E)$, by dominated convergence. So $\mu(E)=0$.

\emph{Step 2.} Let $E$ be a Borel subset of $X$, and suppose that every line parallel to $e_1$ intersects $E$ in a null set. Then every compact subset of $E$ has this property too. So $|\mu|(E)=0$. The same is true for every other small vector of $\Gamma$ in place of $e_1$. We choose coordinates such that $e_1,\dots,e_n$ are such vectors. Now let $E$ be a Borel subset of $X$ with the Lebesgue measure $0$. Let $N_0=E$, and for $1\le j<n$ let $N_j$ be the set of all $(x_{j+1},\dots,x_n)$ such that the set of all $x_j$ with $(x_j,\dots,x_n)\in N_{j-1}$ is not a null set. By Fubini's theorem $N_j$ is a null set in $\mathbb R^{n-j}$. For $1\le j<n$ let $E_j$ be the set of all $x\in E$ with $(x_j,\dots,x_n)\in N_{j-1}$ and $(x_{j+1},\dots,x_n)\notin N_j$, and let $E_n$ be the set of all $x\in E$ with $x_n\in N_{n-1}$. Then every line parallel to $e_j$ intersects $E_j$ in a null set. So $|\mu|(E_j)=0$. Every $x\in E$ is in one of the sets $E_j$. Hence $|\mu|(E)=0$, and the theorem follows from the theorem of Radon and Nikodym.
\end{proof}

By Theorem~\ref{t:conesupport} every tempered measure on $\mathbb R^n$ whose spectrum is contained in $\Gamma^\circ$ has a density. For example, a measure on $\mathbb R$ with the period $2\pi$ has a density if its Fourier coefficients $c_\nu$ are $0$ for all $\nu<0$. A cone that contains a line is not sufficient. If $h\in\mathcal S(\mathbb R)$ and $\hat h(\xi)=0$ for $\xi<0$, then the Fourier transform of the measure $h(x_1)\,dx_1\otimes\delta(x_2)$ on $\mathbb R^2$ is $0$ for $\xi_1<0$.

\subsection*{Notes}

Theorem~\ref{t:laplace} is due to Schwartz \cite{Sch52}. Our proof is that of \cite[Theorem~7.4.2]{HorI}. There is also a version of Theorem~\ref{t:conesupport} for arbitrary closed convex sets in place of $C$ \cite[Theorem~7.4.3]{HorI}. For functions without a bound the last statement of Theorem~\ref{t:laplace} is true too: every holomorphic function in the tube over a connected open set $\omega$ extends to the tube over the convex hull of $\omega$. This is a theorem of Bochner \cite{Boc38}. Theorem~\ref{t:conesupport} and Corollary~\ref{c:tubeedge} are used in quantum field theory; see \cite{StWi64}. Petersen \cite{Pet72} characterizes the tempered distributions with support in a cone that contains no line by the growth of the Laplace transform at infinity and near the boundary of the tube. Enqvist \cite{Enq76} gives necessary and sufficient conditions for a tempered fundamental solution with support in an arbitrary closed convex cone; Corollary~\ref{c:conefundamental} treats the cones that contain no line. If the fundamental solution need not be tempered, then for such a cone $C$ the condition is that $P(D)$ is hyperbolic with respect to the planes that meet $C$ only at $0$. This belongs to G\aa rding's theory of hyperbolic operators; see \cite[p.~1]{Enq74}.

Paley and Wiener proved Theorem~\ref{t:hardy} for $n=1$ and Theorem~\ref{t:logintegral} \cite[Theorem~XII]{PW34}. The corresponding theorem for the circle is due to Szeg\H o \cite{Sze21}. For cones and for the other spaces $H^p$ see \cite[Chapter~III]{StWe71}.

F.~and M.~Riesz \cite{RiFM16} proved Theorem~\ref{t:fmriesz} for the circle, and Bochner \cite{Boc44} extended it to several variables. Brummelhuis \cite{Bru89} proved that $\mu$ has a density if no covector $(x,\xi)$ and its opposite $(x,-\xi)$ are both in the wave front set of $\mu$. This contains Theorem~\ref{t:fmriesz}. His proof uses a characterization of the Hardy space $H^1$ due to Uchiyama. De~Leeuw and Glicksberg \cite{dLGl63} proved for compact abelian groups that the translations of a one-parameter group do not change the null sets of a measure whose spectrum is contained in the corresponding half-space, and they gave with this theorem a new proof of Bochner's result. Forelli \cite{For67} extended it to other actions of $\mathbb R$. Step~1 of our proof is a local result of this kind. The construction of $h_J$ goes back to Fatou \cite{Fat06}.

\section{Positive definite distributions}\label{s:bochner}

A function $f$ on $\mathbb R^n$ is called \emph{positive definite}\index{positive definite function and distribution} if
\begin{equation}\label{e:positivedefinite}
\sum_{j,k=1}^mf(x_j-x_k)\,c_j\overline{c_k}\ge0
\end{equation}
for all $m\ge1$, $x_1,\dots,x_m\in\mathbb R^n$ and $c_1,\dots,c_m\in\mathbb C$. For example, the functions $e^{i\langle x,\xi\rangle}$ with $\xi\in\mathbb R^n$ are positive definite, because for them the sum is $|\sum_jc_je^{i\langle x_j,\xi\rangle}|^2$. Bochner showed that all continuous positive definite functions are superpositions of these functions with positive weights. Schwartz extended this to distributions: a distribution is positive definite if and only if it is tempered and its Fourier transform is a positive measure. We prove these theorems, and we show that such a distribution is nowhere more singular than at $0$. Then we describe the functions $\psi$ for which $e^{-t\psi}$ is positive definite for all $t>0$. They belong to the semigroups of positive measures and to the maximum principle.

\subsection*{The theorems of Bochner and Schwartz}

Let $f$ be positive definite. The form $\sum_{j,k}f(x_j-x_k)\,c_j\overline{d_k}$ in the vectors $c$ and $d$ is hermitian, and so $f(-x)=\overline{f(x)}$. The inequality of Cauchy and Schwarz for this form gives
\begin{equation}\label{e:pdbounds}
|f(x)|\le f(0),\qquad|f(x)-f(y)|^2\le2f(0)\bigl(f(0)-\operatorname{Re}f(x-y)\bigr) .
\end{equation}
For the second inequality we take the points $x,y,0$ and the vectors $c=(1,-1,0)$ and $d=(0,0,1)$. So $f$ is bounded, and if $f$ is continuous at $0$, then it is uniformly continuous.

For a function $\varphi$ let $\tilde\varphi(x)=\overline{\varphi(-x)}$. If $f$ is continuous and $\varphi\in C_c^\infty(\mathbb R^n)$, then
\begin{equation}\label{e:pdintegral}
\int f(x)\,(\varphi*\tilde\varphi)(x)\,dx=\iint f(x-y)\,\varphi(x)\,\overline{\varphi(y)}\,dx\,dy\ge0,
\end{equation}
because the double integral is a limit of sums as in \eqref{e:positivedefinite}. Conversely, if \eqref{e:pdintegral} is true for all $\varphi$, then $f$ is positive definite, because we can take for $\varphi$ sums of functions that converge to $c_j\delta_{x_j}$. A distribution $u$ on $\mathbb R^n$ is called \emph{positive definite} if $u(\varphi*\tilde\varphi)\ge0$ for all $\varphi\in C_c^\infty(\mathbb R^n)$.

\begin{theorem}[Schwartz]\label{t:bochnerschwartz}\tagat{02UR}\index{Bochner-Schwartz theorem@Bochner–Schwartz theorem}\nobreak 
For a distribution $u$ on $\mathbb R^n$ the following conditions are equivalent.
\begin{enumerate}
\item[(a)] $u$ is positive definite.
\item[(b)] $u$ is tempered, and $\hat u$ is a positive measure.
\item[(c)] There are an integer $k\ge0$ and a continuous positive definite function $f$ with $u=(1-\Delta)^kf$.
\end{enumerate}
In this case, for all $\varphi,\psi\in C_c^\infty(\mathbb R^n)$,
\begin{equation}\label{e:pdform}
u(\varphi*\tilde\psi)=(2\pi)^{-n}\int\hat\varphi(-\xi)\,\overline{\hat\psi(-\xi)}\,d\hat u(\xi) .
\end{equation}
\end{theorem}

\begin{proof}
(a)$\Rightarrow$(b). The form $B(\varphi,\psi)=u(\varphi*\tilde\psi)$ on $C_c^\infty(\mathbb R^n)$ satisfies $B(\varphi,\varphi)\ge0$. So $|B(\varphi,\psi)|^2\le B(\varphi,\varphi)B(\psi,\psi)$. Let $T=[-1,1]^n$. There are $C$ and $k$ with $|u(\theta)|\le C\,\|\theta\|_k$ for all $\theta\in C_c^\infty(\mathbb R^n)$ with support in $[-2,2]^n$. Hence $B(\varphi,\varphi)\le2^nC\,\|\varphi\|_k^2$ if $\operatorname{supp}\varphi\subseteq T$. If we replace $\varphi$ by $\tau_h\varphi$, then $\varphi*\tilde\varphi$ does not change. So
\[
|u(\tau_h(\varphi*\tilde\psi))|=|B(\tau_h\varphi,\psi)|\le2^nC\,\|\varphi\|_k\|\psi\|_k\qquad(h\in\mathbb R^n)
\]
if $\varphi$ and $\psi$ have their supports in $T$. This means that $|u*\varphi*\psi|\le2^nC\,\|\varphi\|_k\|\psi\|_k$ on $\mathbb R^n$ for all $\varphi,\psi\in C_c^\infty(\mathbb R^n)$ with support in $T$. By regularization $u*\varphi*\psi$ is also a bounded continuous function if $\varphi,\psi\in C_c^k(\mathbb R^n)$ have their supports in the interior of $T$. By the proof of Theorem~\ref{t:boundeddistribution} there are a multiindex $\beta$ and such functions $h_\gamma$ with $\delta=\sum_{\gamma\le\beta}\partial^\gamma h_\gamma$. Since $u=u*\delta*\delta$, we get
\[
u=\sum_{\gamma,\gamma'\le\beta}\partial^{\gamma+\gamma'}(u*h_\gamma*h_{\gamma'}) .
\]
So $u$ is a sum of derivatives of bounded functions, and it is tempered.

By continuity $u(\varphi*\tilde\varphi)\ge0$ for all $\varphi\in\mathcal S(\mathbb R^n)$. Let $\varphi\in\mathcal S(\mathbb R^n)$. The Fourier transform of $|\varphi|^2=\varphi\,\overline\varphi$ is $(2\pi)^{-n}\hat\varphi*(\hat\varphi)^\sim$. So $\hat u(|\varphi|^2)=(2\pi)^{-n}u(\hat\varphi*(\hat\varphi)^\sim)\ge0$. By Theorem~\ref{t:positivemeasure}(b) $\hat u$ is a positive measure.

(b)$\Rightarrow$(a). Let $\hat u$ be a measure. For $\theta\in C_c^\infty(\mathbb R^n)$ Fourier's inversion formula gives $u(\theta)=(2\pi)^{-n}\int\hat\theta(-\xi)\,d\hat u(\xi)$. The Fourier transform of $\varphi*\tilde\psi$ is $\hat\varphi\,\overline{\hat\psi}$. So we have \eqref{e:pdform}, and for $\psi=\varphi$ this is not negative.

(b)$\Rightarrow$(c). By Example~\ref{x:temperedgrowth}(1) there is an integer $k\ge0$ with $\int(1+|\xi|^2)^{-k}d\hat u(\xi)<\infty$. The function
\[
f(x)=(2\pi)^{-n}\int e^{i\langle x,\xi\rangle}(1+|\xi|^2)^{-k}\,d\hat u(\xi)
\]
is continuous and positive definite, and $u=(1-\Delta)^kf$.

(c)$\Rightarrow$(b). By \eqref{e:pdintegral} $f$ is a positive definite distribution. So $\hat f$ is a positive measure, and so is $\hat u=(1+|\xi|^2)^k\hat f$.
\end{proof}

\begin{theorem}[Bochner]\label{t:bochner}\tagat{02UF}\index{Bochner's theorem}\nobreak 
A continuous function $f$ on $\mathbb R^n$ is positive definite if and only if there is a finite positive measure $\nu$ on $\mathbb R^n$ with
\begin{equation}\label{e:bochner}
f(x)=\int e^{i\langle x,\xi\rangle}\,d\nu(\xi)\qquad(x\in\mathbb R^n) .
\end{equation}
The measure $\nu$ is determined by $f$, and $\nu(\mathbb R^n)=f(0)$.
\end{theorem}

\begin{proof}[First proof]
If $f$ has the form \eqref{e:bochner}, then it is continuous and positive definite, and $\hat f=(2\pi)^n\nu$. So $\nu$ is determined by $f$. Let $f$ be continuous and positive definite. By Theorem~\ref{t:bochnerschwartz} $\hat f$ is a positive measure. The Fourier transform of $e^{-\eps|\xi|^2/2}$ is $(2\pi/\eps)^{n/2}e^{-|x|^2/(2\eps)}$, and its integral is $(2\pi)^n$. So for $\eps>0$
\begin{equation}\label{e:gaussmean}
\int e^{-\eps|\xi|^2/2}\,d\hat f(\xi)=(2\pi/\eps)^{n/2}\int f(x)\,e^{-|x|^2/(2\eps)}\,dx\le(2\pi)^nf(0) .
\end{equation}
For $\eps\to0$ we see that $\hat f$ is finite. With $\nu=(2\pi)^{-n}\hat f$ both sides of \eqref{e:bochner} are continuous functions with the same Fourier transform.
\end{proof}

\begin{proof}[Second proof]
This proof does not use distributions. Let $f$ be continuous and positive definite, let $R\ge1$, and let $\Delta_R(x)$ be the product of the numbers $\max(1-|x_j|/R,0)$ for $j=1,\dots,n$. Then
\[
g_R(\xi)=\int f(x)\Delta_R(x)e^{-i\langle x,\xi\rangle}\,dx=R^{-n}\int_{[0,R]^{2n}}f(x-y)\,e^{-i\langle x-y,\xi\rangle}\,dx\,dy\ge0 .
\]
As in \eqref{e:gaussmean} we have $\int e^{-\eps|\xi|^2/2}g_R(\xi)\,d\xi\le(2\pi)^nf(0)$. So $g_R$ is integrable. By Fourier's inversion formula $f\Delta_R$ is given by \eqref{e:bochner} with the measure $\nu_R=(2\pi)^{-n}g_R\,d\xi$ in place of $\nu$. Its mass is $f(0)$. For $\eta>0$ and every $j$
\[
\frac1\eta\int_{-\eta}^\eta\bigl(f(0)-(f\Delta_R)(te_j)\bigr)\,dt=2\int\Bigl(1-\frac{\sin\eta\xi_j}{\eta\xi_j}\Bigr)\,d\nu_R(\xi)\ge\nu_R(\{|\xi_j|\ge2/\eta\}) .
\]
If $\eta$ is small, then the left side is small for all $R\ge1$, because $f$ is continuous at $0$. So the mass of $\nu_R$ outside of a large cube is small, uniformly in $R$. By Theorem~\ref{t:limits}(c) there are numbers $R_i\to\infty$ such that $\nu_{R_i}$ converges in $\mathcal D'(\mathbb R^n)$. By Theorem~\ref{t:positivemeasure}(c) the limit is a positive measure $\nu$, and $\int g\,d\nu_{R_i}\to\int g\,d\nu$ for all $g\in C_c(\mathbb R^n)$. Since the masses outside of large cubes are uniformly small, this is also true for all bounded continuous functions $g$. With $g(\xi)=e^{i\langle x,\xi\rangle}$ we get \eqref{e:bochner}.
\end{proof}

With this theorem we can give another proof that positive definite distributions are tempered.

\begin{proof}[Second proof of (a)$\Rightarrow$(b) in Theorem~\ref{t:bochnerschwartz}]
Let $\varphi\in C_c^\infty(\mathbb R^n)$ with $\int\varphi\,dx=1$, let $\varphi_\eps(x)=\eps^{-n}\varphi(x/\eps)$ and $f_\eps=u*\varphi_\eps*\tilde\varphi_\eps$. This function is smooth. It is positive definite, because $\int f_\eps\,(\theta*\tilde\theta)\,dx=u(\theta_1*\tilde\theta_1)$ with $\theta_1(x)=\int\varphi_\eps(y)\theta(x+y)\,dy$. So it is given by a finite positive measure $\nu_\eps$ as in \eqref{e:bochner}, and $\nu_\eps(\mathbb R^n)=f_\eps(0)\le C\eps^{-N}$ for $0<\eps\le1$ with some $C$ and $N$. Since $f_\eps*\varphi_\kappa*\tilde\varphi_\kappa=f_\kappa*\varphi_\eps*\tilde\varphi_\eps$, we have
\[
|\hat\varphi(\kappa\xi)|^2\,\nu_\eps=|\hat\varphi(\eps\xi)|^2\,\nu_\kappa\qquad(\eps,\kappa>0) .
\]
Let $c>0$ with $|\hat\varphi(\xi)|^2\ge\frac12$ for $|\xi|\le c$. The equation shows that there is a positive measure $\mu$ on $\mathbb R^n$ with $\mu=(2\pi)^n|\hat\varphi(\eps\xi)|^{-2}\nu_\eps$ for $|\xi|<c/\eps$ and all $\eps>0$, and that $|\hat\varphi(\eps\xi)|^2\mu=(2\pi)^n\nu_\eps$ on $\mathbb R^n$. The mass $\mu(\{|\xi|<c/\eps\})$ is at most $2(2\pi)^nC\eps^{-N}$. So $\mu$ is tempered. If the order of $u$ near $0$ is at most $k$, then we can take $N=n+k$, and the mass of the ball $|\xi|\le R$ is at most a constant times $R^{n+k}$ for $R\ge1$. Let $v$ be the tempered distribution with $\hat v=\mu$. Then $v*\varphi_\eps*\tilde\varphi_\eps=f_\eps=u*\varphi_\eps*\tilde\varphi_\eps$, and for $\eps\to0$ we get $v=u$.
\end{proof}

The product of two functions of the form \eqref{e:bochner} belongs to the convolution of the measures. So products of continuous positive definite functions are positive definite. Pointwise limits of positive definite functions are positive definite too.

\begin{example}\label{x:positivedefinite}\tagat{0K7K}\nobreak 
(1) If $g\in L^2(\mathbb R^n)$, then $(g*\tilde g)(x)=\int g(x+y)\overline{g(y)}\,dy$ is continuous and positive definite, because the sum in \eqref{e:positivedefinite} is $\int|\sum_jc_jg(x_j+y)|^2dy$. The function $\Delta_R$ in the second proof of Theorem~\ref{t:bochner} has this form.

(2) The function $e^{-t|x|^2}$, $t>0$, is positive definite. If $0<a<n$, then
\[
|x|^{-a}=\frac1{\Gamma(a/2)}\int_0^\infty t^{a/2-1}e^{-t|x|^2}\,dt .
\]
So the locally integrable function $|x|^{-a}$ is a positive definite distribution.

(3) Let $P$ be a polynomial with $P\ge0$ on $\mathbb R^n$. The distribution $P(D)\delta$ is positive definite. If $u$ is positive definite, then so is $P(D)u$.

(4) Let $a$ be a function on $\mathbb Z^n$ that satisfies \eqref{e:positivedefinite} for points $x_j\in\mathbb Z^n$. The distribution $u=\sum_ma(m)\delta_m$ is positive definite, because
\[
u(\varphi*\tilde\varphi)=\int_{[0,1]^n}\sum_{j,k\in\mathbb Z^n}a(j-k)\,\varphi(y+j)\,\overline{\varphi(y+k)}\,dy\ge0 .
\]
So $\hat u=\sum_ma(m)e^{-i\langle m,\xi\rangle}$ is a positive measure with the period $2\pi$ in every variable. By Theorem~\ref{t:periodicdistributions} we get a positive measure $\nu$ on $[0,2\pi)^n$ with $a(m)=\int e^{i\langle m,\xi\rangle}\,d\nu(\xi)$ for all $m\in\mathbb Z^n$. For $n=1$ this is a theorem of Herglotz.

(5) (P\'olya) Let $f$ be a continuous even function on $\mathbb R$ that is convex on $(0,\infty)$ and converges to $0$ for $x\to\infty$. On $(0,\infty)$ the second derivative of $f$ is a positive measure $m$, and $f(x)=\int_{(x,\infty)}(s-x)\,dm(s)$ for $x>0$. So $f(x)=\int_{(0,\infty)}\Delta_s(x)\,s\,dm(s)$ for all $x\in\mathbb R$, and $f$ is positive definite. It follows that two different positive definite functions can be equal near $0$. Examples are $e^{-|x|}$ and the function that is $e^{-|x|}$ for $|x|\le1$ and $e^{-1}\max(2-|x|,0)$ for $|x|\ge1$.
\end{example}

The next corollary describes the nonnegative hermitian forms on $C_c^\infty(\mathbb R^n)$ that are invariant under translations. The covariance of a stationary random distribution is such a form.

\begin{corollary}\label{c:invariantforms}\tagat{0K7L}\nobreak 
Let $B:C_c^\infty(\mathbb R^n)\times C_c^\infty(\mathbb R^n)\to\mathbb C$ be separately continuous, linear in the first and antilinear in the second variable. Suppose that $B(\tau_h\varphi,\tau_h\psi)=B(\varphi,\psi)$ for all $h\in\mathbb R^n$ and $B(\varphi,\varphi)\ge0$. There is exactly one tempered positive measure $\mu$ with
\[
B(\varphi,\psi)=\int\hat\varphi(\xi)\,\overline{\hat\psi(\xi)}\,d\mu(\xi)\qquad(\varphi,\psi\in C_c^\infty(\mathbb R^n)) .
\]
\end{corollary}

\begin{proof}
The map $T:C_c^\infty(\mathbb R^n)\to\mathcal D'(\mathbb R^n)$ with $(T\varphi)(\theta)=B(\varphi,\overline\theta)$ is linear and continuous and commutes with translations. By Theorem~\ref{t:translationinvariant} there is exactly one distribution $v$ with $T\varphi=v*\varphi$. Let $u$ be the image of $v$ under $x\mapsto-x$. Then $B(\varphi,\psi)=(v*\varphi)(\overline\psi)=u(\varphi*\tilde\psi)$. So $u$ is positive definite, and the statement follows from \eqref{e:pdform}, where $\mu$ is the image of $(2\pi)^{-n}\hat u$ under $\xi\mapsto-\xi$.
\end{proof}

\subsection*{Regularity}

\begin{theorem}\label{t:pdregularity}\tagat{0K7M}\nobreak 
Let $u$ be a positive definite distribution on $\mathbb R^n$ and $\mu=\hat u$.
\begin{enumerate}
\item[(a)] If $\operatorname{Re}u\le M$ in a neighbourhood of $0$ with a number $M$, then $\mu(\mathbb R^n)\le(2\pi)^nM$, and $u$ is a continuous function on $\mathbb R^n$ with $|u|\le M$.
\item[(b)] If $u$ is in $C^{2k}$ in a neighbourhood of $0$, then $\int|\xi|^{2k}d\mu<\infty$, and $u$ is in $C^{2k}(\mathbb R^n)$ with bounded derivatives up to the order $2k$.
\item[(c)] If there is a holomorphic function $F$ in the ball $\{z\in\mathbb C^n:|z|<r\}$ with $F=u$ for real $z$, then $F$ extends to a holomorphic function in the tube of all $x+iy\in\mathbb C^n$ with $|y|<r$, and $|F(x+iy)|\le F(iy)$.
\item[(d)] Let $\varphi=\psi*\tilde\psi$ with $\psi\in C_c^\infty(\mathbb R^n)$. For all $x,\xi\in\mathbb R^n$ the Fourier transforms of $(\tau_x\varphi)u$ and $\varphi u$ satisfy $|((\tau_x\varphi)u)^\wedge(\xi)|\le(\varphi u)^\wedge(\xi)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) The assumption means that $M-\operatorname{Re}u$ is a positive measure in a neighbourhood of $0$. Let $\varphi\in C_c^\infty(\mathbb R^n)$ with $\varphi\ge0$ and $\int\varphi\,dx=1$, and let $\varphi_\eps(x)=\eps^{-n}\varphi(x/\eps)$. The function $\varphi_\eps*\tilde\varphi_\eps$ is nonnegative and has the integral $1$. For small $\eps$ we get from \eqref{e:pdform}
\[
(2\pi)^{-n}\int|\hat\varphi(-\eps\xi)|^2\,d\mu(\xi)=u(\varphi_\eps*\tilde\varphi_\eps)\le M .
\]
Since $\hat\varphi(0)=1$, Fatou's lemma gives $\mu(\mathbb R^n)\le(2\pi)^nM$ for $\eps\to0$.

(b) The distribution $(1-\Delta)^ku$ has the Fourier transform $(1+|\xi|^2)^k\mu$. So it is positive definite, and near $0$ it is a continuous function. By (a) $\int(1+|\xi|^2)^kd\mu<\infty$.

(c) By (b) all moments of $\mu$ are finite. Let $y\in\mathbb R^n$ with $|y|<r$. The function $F(ty)$ of $t\in\mathbb C$ is holomorphic for $|ty|<r$. Its derivative of order $2k$ at $t=0$ is $(-1)^k(2\pi)^{-n}\int\langle y,\xi\rangle^{2k}d\mu(\xi)$. So
\[
\frac{F(iy)+F(-iy)}2=\sum_{k\ge0}\frac{(2\pi)^{-n}}{(2k)!}\int\langle y,\xi\rangle^{2k}\,d\mu(\xi)=(2\pi)^{-n}\int\cosh\langle y,\xi\rangle\,d\mu(\xi) .
\]
Hence $\int e^{-\langle y,\xi\rangle}d\mu(\xi)<\infty$ for $|y|<r$. So $F(z)=(2\pi)^{-n}\int e^{i\langle z,\xi\rangle}d\mu(\xi)$ is defined and holomorphic for $|{\operatorname{Im}z}|<r$, and $|F(x+iy)|\le F(iy)$.

(d) The Fourier transform of $\tau_x\varphi$ is $e^{-i\langle x,\cdot\rangle}|\hat\psi|^2$. So
\[
((\tau_x\varphi)u)^\wedge(\xi)=(2\pi)^{-n}\int e^{-i\langle x,\xi-\eta\rangle}|\hat\psi(\xi-\eta)|^2\,d\mu(\eta) .
\]
The absolute value is largest for $x=0$.
\end{proof}

So a positive definite distribution is nowhere more singular than at $0$. Part (d) shows this for every direction $\xi$ separately. In (a) a bound from one side is enough. The next corollary shows that the assumption of continuity in Bochner's theorem is almost unnecessary.

\begin{corollary}[F.~Riesz]\label{c:measurablepd}\tagat{0K7N}\nobreak 
Every measurable positive definite function on $\mathbb R^n$ is equal almost everywhere to a continuous positive definite function.
\end{corollary}

\begin{proof}
Let $f$ be measurable and positive definite. Then $|f|\le f(0)$. Let $\varphi\in C_c^\infty(\mathbb R^n)$, and let $Q$ be a cube with $\operatorname{supp}\varphi\subset Q$. We take $c_j=\varphi(x_j)$ in \eqref{e:positivedefinite} and form the mean value for $x_1,\dots,x_m\in Q$. This gives
\[
m\,\frac{f(0)}{|Q|}\int|\varphi|^2\,dx+\frac{m(m-1)}{|Q|^2}\iint f(x-y)\,\varphi(x)\,\overline{\varphi(y)}\,dx\,dy\ge0 .
\]
We divide by $m^2$ and let $m\to\infty$. So $f$ is a positive definite distribution, and Theorem~\ref{t:pdregularity}(a) applies.
\end{proof}

The characteristic function of $\{0\}$ is positive definite, but it is not continuous.

\subsection*{Semigroups of positive measures}

\begin{theorem}[L\'evy, Khintchine, Schoenberg]\label{t:levykhintchine}\tagat{0K7O}\index{Levy-Khintchine formula@Lévy–Khintchine formula}\nobreak 
Let $\psi$ be a continuous function on $\mathbb R^n$ with $\psi(0)=0$ and $\psi(-x)=\overline{\psi(x)}$, and let $\chi\in C_c^\infty(\mathbb R^n)$ with $0\le\chi\le1$ and $\chi=1$ near $0$. The following conditions are equivalent.
\begin{enumerate}
\item[(a)] The function $e^{-t\psi}$ is positive definite for every $t>0$.
\item[(b)] We have $\sum_{j,k}\psi(x_j-x_k)\,c_j\overline{c_k}\le0$ for all points $x_1,\dots,x_m\in\mathbb R^n$ and all numbers $c_1,\dots,c_m\in\mathbb C$ with $\sum_jc_j=0$.
\item[(c)] There are a quadratic form $Q\ge0$ on $\mathbb R^n$, a vector $b\in\mathbb R^n$ and a positive measure $\lambda$ on $\mathbb R^n\setminus\{0\}$ with $\int\min(1,|\xi|^2)\,d\lambda(\xi)<\infty$ such that
\begin{equation}\label{e:levykhintchine}
\psi(x)=Q(x)-i\langle b,x\rangle+\int\bigl(1-e^{i\langle x,\xi\rangle}+i\chi(\xi)\langle x,\xi\rangle\bigr)\,d\lambda(\xi) .
\end{equation}
\end{enumerate}
In this case $Q$, $b$ and $\lambda$ are determined by $\psi$ and $\chi$.
\end{theorem}

\begin{proof}
(a)$\Rightarrow$(b). If $\sum_jc_j=0$, then $\sum_{j,k}t^{-1}(1-e^{-t\psi(x_j-x_k)})\,c_j\overline{c_k}\le0$ for $t>0$. We let $t\to0$.

(b)$\Rightarrow$(c). For $h\in\mathbb R^n$ let $g_h(x)=\psi(x+h)+\psi(x-h)-2\psi(x)$. If we use (b) for the points $x_j$ and $x_j+h$ and the numbers $c_j$ and $-c_j$, then we see that $g_h$ is positive definite. Let $\nu_h$ be the measure that belongs to $g_h$ by Theorem~\ref{t:bochner}. Its mass is $g_h(0)=2\operatorname{Re}\psi(h)$. By \eqref{e:pdbounds} $|\psi(2h)-2\psi(h)|=|g_h(h)|\le2|\psi(h)|$. So $|\psi(2h)|\le4|\psi(h)|$, and there is a number $A$ with $|\psi(x)|\le A(1+|x|^2)$. In particular, $\psi$ is tempered. The Fourier transform of $g_h$ is
\[
-2\bigl(1-\cos\langle h,\xi\rangle\bigr)\hat\psi=(2\pi)^n\nu_h .
\]
So $-\hat\psi$ is a positive measure in the set where $\cos\langle h,\xi\rangle\ne1$. These sets for all $h$ cover $\mathbb R^n\setminus\{0\}$. Hence there is a positive measure $\lambda$ on $\mathbb R^n\setminus\{0\}$ such that $\hat\psi=-(2\pi)^n\lambda$ and $\nu_h=2(1-\cos\langle h,\xi\rangle)\lambda$ in this set. So $\int(1-\cos\langle h,\xi\rangle)\,d\lambda(\xi)\le\operatorname{Re}\psi(h)$. The mean value of $1-\cos\langle h,\xi\rangle$ for $|h|\le1$ is at least $c\min(1,|\xi|^2)$ with some $c>0$. This gives $\int\min(1,|\xi|^2)\,d\lambda(\xi)<\infty$.

Let $\psi_1(x)$ be the integral in \eqref{e:levykhintchine}. The integrand is at most $C(1+|x|^2)\min(1,|\xi|^2)$. So $\psi_1$ is continuous, and $|\psi_1(x)|\le C'(1+|x|^2)$. If $\theta\in C_c^\infty(\mathbb R^n\setminus\{0\})$, then the integrals of $\hat\theta(x)$ and of $x_j\hat\theta(x)$ are $0$, and the integral of $e^{i\langle x,\xi\rangle}\hat\theta(x)$ is $(2\pi)^n\theta(\xi)$. So $\hat\psi_1(\theta)=\int\psi_1\hat\theta\,dx=-(2\pi)^n\int\theta\,d\lambda$. Hence the Fourier transform of $q=\psi-\psi_1$ has its support in $\{0\}$. So $q$ is a polynomial, and its degree is at most $2$ because of the bounds for $\psi$ and $\psi_1$. Since $q(0)=0$ and $q(-x)=\overline{q(x)}$, we have $q(x)=Q(x)-i\langle b,x\rangle$ with a real quadratic form $Q$ and $b\in\mathbb R^n$. For all $x,h\in\mathbb R^n$
\[
q(x+h)+q(x-h)-2q(x)=g_h(x)-\int2\bigl(1-\cos\langle h,\xi\rangle\bigr)e^{i\langle x,\xi\rangle}\,d\lambda(\xi)=\nu_h(\{0\}) .
\]
The left side is $2Q(h)$. So $Q\ge0$.

(c)$\Rightarrow$(a). The functions $e^{-tQ}$ and $e^{it\langle b,x\rangle}$ are positive definite. For $\xi\in\mathbb R^n$ and $s\ge0$ the function
\[
\exp\bigl(-s(1-e^{i\langle x,\xi\rangle}+i\chi(\xi)\langle x,\xi\rangle)\bigr)=e^{-s}\,e^{-is\chi(\xi)\langle x,\xi\rangle}\sum_{k\ge0}\frac{s^k}{k!}\,e^{ik\langle x,\xi\rangle}
\]
is positive definite. The integral in \eqref{e:levykhintchine} over $1/N\le|\xi|\le N$ is for all $x$ the limit of finite sums $\sum_is_i(1-e^{i\langle x,\xi_i\rangle}+i\chi(\xi_i)\langle x,\xi_i\rangle)$ with $s_i\ge0$ and $\xi_i$ that do not depend on $x$, and for $N\to\infty$ it converges to the whole integral. So $e^{-t\psi}$ is a limit of products of positive definite functions.

If $\psi$ is given by \eqref{e:levykhintchine}, then $\hat\psi=-(2\pi)^n\lambda$ outside of $0$. So $\lambda$ is determined by $\psi$, and then $Q$ and $b$ are determined too.
\end{proof}

\begin{proof}[Second proof of (a)$\Rightarrow$(c)]
By Bochner's theorem there are positive measures $p_t$ of mass $1$ with $\int e^{i\langle x,\xi\rangle}dp_t(\xi)=e^{-t\psi(x)}$. Since (a) implies (b), we have $|\psi(x)|\le A(1+|x|^2)$ as in the first proof. For $\varphi\in C_c^\infty(\mathbb R^n)$ we have $\int\varphi\,dp_t=(2\pi)^{-n}\int\hat\varphi(x)\,e^{-t\psi(x)}\,dx$. So the limit
\[
u(\varphi)=\lim_{t\to0}\frac1t\Bigl(\int\varphi\,dp_t-\varphi(0)\Bigr)=-(2\pi)^{-n}\int\hat\varphi(x)\,\psi(x)\,dx
\]
exists. If $\varphi\ge0$ and $\varphi(0)=0$, then $u(\varphi)\ge0$. So $u$ is given by the formula in Theorem~\ref{t:levy} with a matrix $(a_{ij})$, numbers $b_i$ and $c$ and a measure $\nu$. The numbers $b_i$ are real, because $u(\varphi)$ is real for real $\varphi$. We use the formula for $\varphi(\xi)=\theta(\xi/R)e^{i\langle x,\xi\rangle}$, where $\theta\in C_c^\infty(\mathbb R^n)$ with $0\le\theta\le1$ is $1$ near $0$, and let $R\to\infty$. The left side converges to $-\psi(x)$. For $x=0$ we get $\int(1-\chi)\,d\nu\le-c$ by Fatou's lemma. So we can use dominated convergence, and for all $x$
\[
-\psi(x)=-\tfrac12\sum_{i,j}a_{ij}x_ix_j+i\langle b,x\rangle+c+\int\bigl(e^{i\langle x,\xi\rangle}-\chi(\xi)(1+i\langle x,\xi\rangle)\bigr)\,d\nu(\xi) .
\]
Since $\psi(0)=0$, we have $c=-\int(1-\chi)\,d\nu$. This is \eqref{e:levykhintchine} with $Q(x)=\frac12\sum a_{ij}x_ix_j$ and $\lambda=\nu$.
\end{proof}

\begin{corollary}[L\'evy, Schoenberg]\label{c:stable}\tagat{0K7P}\nobreak 
Let $\alpha>0$ and $t>0$. The function $e^{-t|x|^\alpha}$ on $\mathbb R^n$ is positive definite if and only if $\alpha\le2$.
\end{corollary}

\begin{proof}
For $\alpha=2$ the function is a Gaussian function. Let $0<\alpha<2$. The integral
\[
\int\bigl(1-\cos\langle x,\xi\rangle\bigr)\,|\xi|^{-n-\alpha}\,d\xi
\]
converges. It is invariant under rotations of $x$, and it is homogeneous of degree $\alpha$ in $x$. So it is $c|x|^\alpha$ with $c>0$. This is the formula \eqref{e:levykhintchine} with $Q=0$, $b=0$ and an even function $\chi$, because the terms with $\sin\langle x,\xi\rangle$ and $\chi(\xi)\langle x,\xi\rangle$ cancel for $\xi$ and $-\xi$. Conversely, if $e^{-t|x|^\alpha}$ is positive definite for one $t>0$, then a dilation shows that this is true for all $t>0$. By Theorem~\ref{t:levykhintchine} $|x|^\alpha\le C(1+|x|^2)$, and so $\alpha\le2$.
\end{proof}

Let $\psi$ be a function as in Theorem~\ref{t:levykhintchine}, and let $p_t$, $t>0$, be the positive measures of mass $1$ with $\int e^{i\langle x,\xi\rangle}dp_t(\xi)=e^{-t\psi(x)}$. They form a semigroup, that is, $p_s*p_t=p_{s+t}$, and $p_t\to\delta$ for $t\to0$. Conversely, let $p_t$ be positive measures of mass $1$ with these two properties. The mass of $p_t$ outside of every neighbourhood of $0$ converges to $0$ for $t\to0$. So the functions $f_t(x)=\int e^{i\langle x,\xi\rangle}dp_t(\xi)$ converge to $1$ uniformly on compact sets. Since $f_sf_t=f_{s+t}$, it follows that $f_t=e^{-t\psi}$ with a continuous function $\psi$, and $\psi$ is one of the functions of the theorem.

Let $\psi(D)$ be the multiplication of the Fourier transform by $\psi$. For $\varphi\in\mathcal S(\mathbb R^n)$ let $v(t,x)=\int\varphi(x+y)\,dp_t(y)$. The Fourier transform of $v$ with respect to $x$ is $e^{-t\psi(\xi)}\hat\varphi(\xi)$. So $v$ is a solution of the equation $\partial_tv+\psi(D)v=0$ with $v(0,x)=\varphi(x)$, and $v\ge0$ if $\varphi\ge0$. The formula \eqref{e:levykhintchine} shows that the operators $-\psi(D)$ are the operators in Corollary~\ref{c:maximumprinciple} with $c=0$. So the theorem describes the evolution equations with operators that commute with translations and satisfy the maximum principle. For $\psi(x)=|x|^2$ this is the heat equation. For $\psi(x)=|x|$ and $n=1$ the density of $p_t$ is Poisson's kernel $\pi^{-1}t/(t^2+\xi^2)$.

\subsection*{The atoms of the measure}

\begin{proposition}[Wiener]\label{p:wiener}\tagat{0K7Q}\index{Wiener's theorem on atoms}\nobreak 
Let $\nu$ be a finite complex measure on $\mathbb R^n$ and $f(x)=\int e^{i\langle x,\xi\rangle}d\nu(\xi)$. Then
\[
\lim_{R\to\infty}(2R)^{-n}\int_{[-R,R]^n}|f(x)|^2\,dx=\sum_{\xi\in\mathbb R^n}|\nu(\{\xi\})|^2 .
\]
\end{proposition}

\begin{proof}
The mean value of $e^{i\langle x,\xi-\eta\rangle}$ over the cube $[-R,R]^n$ is the product of the numbers $\sin(R(\xi_j-\eta_j))/(R(\xi_j-\eta_j))$. It is at most $1$ in absolute value, and for $R\to\infty$ it converges to $1$ if $\xi=\eta$ and to $0$ if $\xi\ne\eta$. We integrate it with respect to $\nu\otimes\overline\nu$ and use dominated convergence. The limit is the measure of the diagonal, and by Fubini's theorem this is the sum on the right side.
\end{proof}

So $f$ converges to $0$ in the quadratic mean if and only if $\nu$ has no atoms. If $\nu$ has a density, then $f(x)\to0$ for $|x|\to\infty$. For measures without atoms this can be false. For example, let $\nu$ be the uniform measure on Cantor's set in $[0,1]$. Then $|f(x)|=\prod_{k\ge1}|\cos(3^{-k}x)|$, and $|f(2\pi3^m)|=|f(2\pi)|>0$ for all $m\ge0$.

\subsection*{Notes}

Herglotz \cite{Her11} proved the theorem on sequences in Example~\ref{x:positivedefinite}(4). Bochner proved Theorem~\ref{t:bochner} for $n=1$ in his book of 1932 and for all $n$ in \cite[Satz~19]{Boch33}. He multiplies $f$ by Gaussian functions in place of $\Delta_R$. Theorem~\ref{t:bochnerschwartz} is due to Schwartz \cite[p.~19--21]{Sch48}. He states without proof that positive definite distributions are tempered. Example~\ref{x:positivedefinite}(5) is due to P\'olya \cite{Pol49}.

F.~Riesz proved Corollary~\ref{c:measurablepd} for $n=1$ \cite[p.~187--192]{RiF33}, and we use his proof of the inequality for measurable functions. In the same paper he uses the square root of $\varphi+\eps\chi^2$ as in the proof of Theorem~\ref{t:positivemeasure}(b). If $f$ is measurable and positive definite and $g$ is the continuous function in Corollary~\ref{c:measurablepd}, then $f-g$ is also positive definite. This is a theorem of Crum \cite{Cru56}. Many forms of Theorem~\ref{t:pdregularity} (a)--(c) are known. In \cite{BPO18} such statements are proved for positive definite kernels, and there are references to the older literature. Part (d) shows that $(x,\xi)$ can be in the wave front set of $u$ only if $(0,\xi)$ is. For kernels of positive type this is in \cite[Proposition~2.2]{SVW02}.

The formula \eqref{e:levykhintchine} is due to L\'evy \cite{Levy34}. The history is told in \cite{MaRo06}. Khintchine found another proof in 1937, and an English translation is in the appendix of \cite{MaRo06}. Like our second proof it begins with the limit of $t^{-1}(e^{-t\psi}-1)$ for $t\to0$. In \cite{Khi37} he characterizes the measures $p_1$ in three other ways. The measures $p_t$ are the distributions of processes with independent stationary increments. Schoenberg \cite{Scho38} considered condition (b) for real functions $\psi$. It means that $\mathbb R^n$ with the distance $\psi(x-y)^{1/2}$ can be mapped isometrically into a Hilbert space. So Corollary~\ref{c:stable} shows for which powers of the usual distance this is possible. Proposition~\ref{p:wiener} is due to Wiener \cite{Wie33}.

Let $f$ be a continuous function on an interval $(-a,a)$ that satisfies \eqref{e:positivedefinite} for all points $x_j\in[0,a)$. Then $f$ is the restriction of a positive definite function on $\mathbb R$. This is a theorem of Krein \cite{Kre40}. For cubes in $\mathbb R^n$ with $n\ge2$ the corresponding statement is false \cite{Rud63}.

\chapter{Homogeneous distributions}

The function $|x|^a$ is not integrable near the origin if $a\le-n$, but in most cases there is a natural distribution that belongs to it. There are two ways to find it, the finite part of an integral and the analytic continuation with respect to the exponent, and we show how they are related. We study powers on the line, homogeneous distributions on $\mathbb R^n$ with their orders and Fourier transforms, and powers of quadratic forms, from which M.~Riesz obtained fundamental solutions of the wave operator. For the powers of arbitrary polynomials and analytic functions we give two proofs of the analytic continuation. One of them transforms the function into monomials, and the other one uses Bernstein's functional equation. The chapter ends with a table of Fourier transforms.

\section{Finite parts and powers on the line}\label{s:finitepart}

For $\operatorname{Re}a\le-1$ the function $x^a$ on $(0,\infty)$ is not integrable near $0$. This section gives a meaning to its integral against a test function for every complex number $a$. There are two methods. Hadamard cuts off a neighbourhood of $0$ and drops the terms that tend to infinity; what remains is the finite part of the integral. M.~Riesz continues the integral analytically with respect to $a$. Both methods give the same distributions. With them we find all homogeneous distributions on the line and their Fourier transforms, and we define integrals and derivatives of complex order.

\subsection*{The finite part of an integral}

\begin{lemma}\label{l:finitepart}\tagat{0K2X}\nobreak 
Let $c_{\lambda,m}$ be complex numbers for finitely many pairs $(\lambda,m)$ with $\lambda\in\mathbb C$, $\operatorname{Re}\lambda\ge0$ and $m\in\{0,1,2,\dots\}$. If $\sum c_{\lambda,m}\,\eps^{-\lambda}(\log\eps)^m\to0$ for $\eps\to0$, $\eps>0$, then $c_{\lambda,m}=0$ for all $\lambda$ and $m$.
\end{lemma}

\begin{proof}
For $\eps=e^{-t}$ the sum is $f(t)=\sum_{\lambda\in\Lambda}p_\lambda(t)e^{\lambda t}$ with a finite set $\Lambda$ and polynomials $p_\lambda$. Suppose that $\Lambda$ is not empty and that $p_\lambda\ne0$ for all $\lambda\in\Lambda$. Let $N$ be larger than the degrees of the $p_\lambda$, and let $V$ be the space of all functions $\sum_{\lambda\in\Lambda}q_\lambda(t)e^{\lambda t}$ with polynomials $q_\lambda$ of degree less than $N$. The dimension of $V$ is finite, and $V$ contains the derivatives and the translates of its elements. On $V$ we have the norm $\|g\|=\sup_{[0,1]}|g|$, because the elements of $V$ are analytic. So every polynomial $A$ in $d/dt$ is a bounded operator in $V$. For $f_s(t)=f(t+s)$ we have $\|f_s\|\to0$ for $s\to\infty$, and therefore $\|(Af)_s\|=\|A(f_s)\|\to0$. Let $\lambda\in\Lambda$, let $m$ be the degree of $p_\lambda$, and
\[
A=\Bigl(\frac d{dt}-\lambda\Bigr)^m\prod_{\mu\in\Lambda\setminus\{\lambda\}}\Bigl(\frac d{dt}-\mu\Bigr)^N .
\]
The factor with $\mu$ maps $p_\mu e^{\mu t}$ to $0$ and $p_\lambda e^{\lambda t}$ to $qe^{\lambda t}$, where $q$ has the same degree as $p_\lambda$. So $Af=ce^{\lambda t}$ with $c\ne0$. This contradicts $\|(Af)_s\|\to0$, because $|e^{\lambda t}|\ge1$ for $t\ge0$.
\end{proof}

Let $I(\eps)$ be a function for small $\eps>0$ with
\begin{equation}\label{e:finitepart}
I(\eps)=\sum c_{\lambda,m}\,\eps^{-\lambda}(\log\eps)^m+o(1)\qquad(\eps\to0),
\end{equation}
where the sum is finite and $\operatorname{Re}\lambda\ge0$. By Lemma~\ref{l:finitepart} the numbers $c_{\lambda,m}$ depend only on $I$. We call $c_{0,0}$ the \emph{finite part}\index{finite part} of $I(\eps)$ and write
\[
\operatorname*{f.p.}_{\eps\to0}I(\eps)=c_{0,0} .
\]
If $c_{0,m}=0$ for all $m\ge1$, then $I(s\eps)$ has the same finite part for every $s>0$. Logarithms change this: the finite part of $\log(s\eps)$ is $\log s$.

For $\operatorname{Re}a>-1$ let $x_+^a$ be the function on $\mathbb R$ that is $x^a$ for $x>0$ and $0$ for $x\le0$. For a smooth function $\varphi$ and $k\ge0$ let $T_k\varphi(x)=\sum_{j<k}\varphi^{(j)}(0)\,x^j/j!$ be its Taylor polynomial at $0$ of degree less than $k$.

\begin{theorem}[Hadamard, M.~Riesz]\label{t:powers}\tagat{01E1}\index{powers x+a@powers $x_+^a$}\nobreak 
Let $\varphi\in\mathcal S(\mathbb R)$.
\begin{enumerate}
\item[(a)] There is exactly one family of distributions $x_+^a\in\mathcal S'(\mathbb R)$ for $a\in\mathbb C\setminus\{-1,-2,\dots\}$ that are the functions $x_+^a$ for $\operatorname{Re}a>-1$ and for which $a\mapsto x_+^a(\varphi)$ is always holomorphic. At $a=-k$ with $k=1,2,\dots$ the function $x_+^a(\varphi)$ has at most a simple pole, with the residue $\varphi^{(k-1)}(0)/(k-1)!$.
\item[(b)] Let $k\ge0$, $\operatorname{Re}a>-k-1$ and $a\notin\{-1,\dots,-k\}$. Then
\begin{gather}\label{e:powerparts}
x_+^a(\varphi)=\frac{(-1)^k}{(a+1)(a+2)\cdots(a+k)}\int_0^\infty x^{a+k}\,\varphi^{(k)}(x)\,dx ,\\
\label{e:powertaylor}
x_+^a(\varphi)=\int_0^1\!x^a(\varphi-T_k\varphi)dx+\int_1^\infty\!x^a\varphi\,dx+\sum_{j<k}\frac{\varphi^{(j)}(0)/j!}{a+j+1} .
\end{gather}
If $-k-1<\operatorname{Re}a<-k$, then
\begin{equation}\label{e:powerstrip}
x_+^a(\varphi)=\int_0^\infty x^a(\varphi-T_k\varphi)\,dx .
\end{equation}
\item[(c)] Let $a\in\mathbb C$ and $m\in\{0,1,\dots\}$. The integral $\int_\eps^\infty x^a(\log x)^m\varphi(x)\,dx$ has a finite part for $\eps\to0$. If $a$ is not a negative integer, then the finite part is the value of the $m$-th derivative of $b\mapsto x_+^b(\varphi)$ at $b=a$. If $a=-k$ is a negative integer, then it is $m!$ times the coefficient of $(b+k)^m$ in the Laurent series of $b\mapsto x_+^b(\varphi)$ at $b=-k$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) and (b). For $\operatorname{Re}a>-1$ formula \eqref{e:powertaylor} is true for all $k$, because the integral of $x^{a+j}$ over $(0,1)$ is $1/(a+j+1)$. By Taylor's formula the first integrand in \eqref{e:powertaylor} is at most $x^{\operatorname{Re}a+k}\sup|\varphi^{(k)}|$. So the right-hand side is meromorphic for $\operatorname{Re}a>-k-1$, its poles are the numbers $-j-1$ with $j<k$, at most simple, with the residues $\varphi^{(j)}(0)/j!$, and for the other $a$ it is a tempered distribution as a function of $\varphi$. This proves (a) and \eqref{e:powertaylor}. For $\operatorname{Re}a>-1$ we get \eqref{e:powerparts} if we integrate by parts $k$ times, and both sides are meromorphic for $\operatorname{Re}a>-k-1$. If $\operatorname{Re}a<-k$ and $j<k$, then $1/(a+j+1)$ is $-\int_1^\infty x^{a+j}\,dx$. This gives \eqref{e:powerstrip}.

(c) We choose $k$ with $\operatorname{Re}a>-k-1$. For $b$ near $a$ and $0<\eps<1$ let
\[
R(b,\eps)=\int_\eps^1x^b(\varphi-T_k\varphi)\,dx+\int_1^\infty x^b\varphi\,dx ,\qquad E(s,\eps)=\int_\eps^1x^{s-1}\,dx .
\]
Then $\int_\eps^\infty x^b\varphi\,dx=R(b,\eps)+\sum_{j<k}\frac{\varphi^{(j)}(0)}{j!}E(b+j+1,\eps)$. For $\eps\to0$ the holomorphic functions $R(\cdot,\eps)$ converge uniformly near $a$ to $R(\cdot,0)$. So their derivatives converge too. The $m$-th derivative of $E$ with respect to $s$ is $\int_\eps^1x^{s-1}(\log x)^m\,dx$. For $s\ne0$ we have $E(s,\eps)=1/s-\eps^s/s$, and the $m$-th derivative of $\eps^s/s$ is a combination of the functions $\eps^s(\log\eps)^i$ with $i\le m$. These functions converge to $0$ if $\operatorname{Re}s>0$, and otherwise they are terms of \eqref{e:finitepart} with $\lambda=-s\ne0$. So the finite part of the $m$-th derivative of $E$ is the $m$-th derivative of $1/s$. For $s=0$ the $m$-th derivative of $E$ is $-(\log\eps)^{m+1}/(m+1)$. Its finite part is $0$, and this is the coefficient of $s^m$ in the Laurent series of $1/s$. If we compare the sum of these finite parts with \eqref{e:powertaylor}, then we get (c).
\end{proof}

For $a=-k$ with $k=1,2,\dots$ we define $x_+^{-k}$ by the finite part:
\begin{equation}\label{e:negativepower}
x_+^{-k}(\varphi)=\operatorname*{f.p.}_{\eps\to0}\int_\eps^\infty x^{-k}\varphi(x)\,dx=\lim_{a\to-k}\Bigl(x_+^a(\varphi)-\frac{\varphi^{(k-1)}(0)}{(k-1)!\,(a+k)}\Bigr) .
\end{equation}
For $a=-k+\eta$ and $\eta\to0$ the factor in front of the integral in \eqref{e:powerparts} is $-\frac1{(k-1)!\,\eta}\bigl(1+\eta H_{k-1}+O(\eta^2)\bigr)$ with $H_{k-1}=\sum_{j=1}^{k-1}\frac1j$, and the integral is $-\varphi^{(k-1)}(0)+\eta\int_0^\infty\varphi^{(k)}\log x\,dx+O(\eta^2)$. So
\begin{equation}\label{e:negativelog}
x_+^{-k}(\varphi)=-\frac1{(k-1)!}\int_0^\infty\varphi^{(k)}(x)\log x\,dx+\frac{H_{k-1}}{(k-1)!}\,\varphi^{(k-1)}(0) .
\end{equation}

The subtraction of Taylor polynomials is not restricted to powers. If $f$ is a measurable function on $(0,1)$ for which $\int_0^1x^k|f|\,dx$ is finite, then $\varphi\mapsto\int_0^1f\cdot(\varphi-T_k\varphi)\,dx$ is a distribution of order at most $k$ on $(-\infty,1)$ that is equal to $f$ on $(0,1)$.

\begin{example}\label{x:gamma}\tagat{0K2Y}\nobreak 
The formulas of Theorem~\ref{t:powers} contain only the values of $\varphi$ on $[0,\infty)$. We can take $\varphi(x)=e^{-x}$ for $x\ge0$, because this function has an extension in $\mathcal S(\mathbb R)$. For $\operatorname{Re}a>-1$ we have $x_+^a(\varphi)=\Gamma(a+1)$. So by \eqref{e:powerstrip}
\[
\Gamma(a+1)=\int_0^\infty x^a\Bigl(e^{-x}-\sum_{j<k}\frac{(-x)^j}{j!}\Bigr)dx\qquad(-k-1<\operatorname{Re}a<-k).
\]
For $k\ge1$ we have $\Gamma(-k+1+\eta)=\Gamma(1+\eta)/\bigl(\eta(\eta-1)\cdots(\eta-k+1)\bigr)$. The constant term of the Laurent series at $\eta=0$ gives
\begin{equation}\label{e:gammafinite}
\operatorname*{f.p.}_{\eps\to0}\int_\eps^\infty x^{-k}e^{-x}\,dx=\frac{(-1)^{k-1}}{(k-1)!}\,(H_{k-1}-\gamma) ,
\end{equation}
where $\gamma=-\Gamma'(1)$ is Euler's constant. For $k=1$ this says $\int_\eps^\infty e^{-x}\,\frac{dx}x=-\log\eps-\gamma+o(1)$.
\end{example}

\begin{proposition}\label{p:powerorder}\tagat{01JC}\nobreak 
Let $a\in\mathbb C$, and let $k\ge0$ be the smallest integer with $k>-1-\operatorname{Re}a$. The order of $x_+^a$ is $k$. No distribution on $\mathbb R$ that is equal to $x^a$ on $(0,\infty)$ has a smaller order.
\end{proposition}

\begin{proof}
By \eqref{e:powerparts} and \eqref{e:negativelog} the order of $x_+^a$ is at most $k$. Let $j\ge0$. A distribution on $(0,\infty)$ whose $j$-th derivative is $x^a$ is the sum of a polynomial and a function $cx^{a+j}(\log x)^i$ with $c\ne0$ and $i\in\{0,1\}$. This sum is integrable near $0$ if and only if $\operatorname{Re}a+j>-1$. So by Theorem~\ref{t:endpoint} $x^a$ is the restriction of a distribution of order at most $j$ on $\mathbb R$ only if $j\ge k$.
\end{proof}

\subsection*{Rules}

A distribution $u$ on $\mathbb R^n$ is called \emph{homogeneous}\index{homogeneous distribution} of degree $a\in\mathbb C$ if
\begin{equation}\label{e:homogeneous}
u(\varphi_s)=s^{a+n}\,u(\varphi),\qquad\varphi_s(x)=\varphi(x/s),
\end{equation}
for all $s>0$ and all test functions $\varphi$. For a function $u$ this means that $u(sx)=s^au(x)$ for almost all $x$. The derivative $\partial^\alpha\delta$ is homogeneous of degree $-n-|\alpha|$.

\begin{theorem}\label{t:powerrules}\tagat{01E6}\nobreak 
\begin{enumerate}
\item[(a)] For all $a\in\mathbb C$ we have $x\cdot x_+^a=x_+^{a+1}$. For $a\notin\{0,-1,-2,\dots\}$ we have $(x_+^a)'=ax_+^{a-1}$, and
\[
(x_+^{-k})'=-kx_+^{-k-1}+\frac{(-1)^k}{k!}\,\delta^{(k)}\qquad(k=0,1,2,\dots).
\]
\item[(b)] If $a\notin\{-1,-2,\dots\}$, then $x_+^a$ is homogeneous of degree $a$. For $k=1,2,\dots$ and $s>0$ we have
\[
x_+^{-k}(\varphi_s)=s^{1-k}\Bigl(x_+^{-k}(\varphi)+\frac{\log s}{(k-1)!}\,\varphi^{(k-1)}(0)\Bigr) .
\]
\item[(c)] Let $k\ge1$. No homogeneous distribution of degree $-k$ on $\mathbb R$ is equal to $x^{-k}$ on $(0,\infty)$ and equal to $0$ on $(-\infty,0)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) For large $\operatorname{Re}a$ this is clear, and by analytic continuation it is true if none of the numbers $a$, $a\pm1$ in the formula is a negative integer. For $b$ near $-k$, $k\ge0$, Theorem~\ref{t:powers} gives
\[
x\cdot x_+^b=x_+^{b+1},\qquad(x_+^b)'=-kx_+^{b-1}+(b+k)\,x_+^{b-1}\qquad(b\ne-k).
\]
We compare the constant terms of the Laurent series at $b=-k$. The constant term of $(b+k)x_+^{b-1}$ is the residue of $x_+^{b-1}$, and this is $(-1)^k\delta^{(k)}/k!$.

(b) The first statement is clear for $\operatorname{Re}a>-1$, and the rest follows by analytic continuation. We have $\int_\eps^\infty x^{-k}\varphi_s\,dx=s^{1-k}\int_{\eps/s}^\infty x^{-k}\varphi\,dx$. In the proof of Theorem~\ref{t:powers}(c) the only logarithm in the last integral is $-\log(\eps/s)\,\varphi^{(k-1)}(0)/(k-1)!$. Its finite part is $\log s\,\varphi^{(k-1)}(0)/(k-1)!$, and the finite parts of the other terms do not change if we replace $\eps$ by $\eps/s$.

(c) If $u$ is such a distribution, then $u=x_+^{-k}+\sum_jc_j\delta^{(j)}$ with a finite sum, by Theorem~\ref{t:pointsupport}. Let $\varphi$ be a test function with $\varphi^{(k-1)}(0)=1$ and $\varphi^{(j)}(0)=0$ for all other $j$ in this sum. Then $u(\varphi_s)-s^{1-k}u(\varphi)=s^{1-k}\log s/(k-1)!\ne0$ for $s\ne1$, because $\delta^{(k-1)}$ is homogeneous of degree $-k$.
\end{proof}

In the same way we can describe what happens under an arbitrary change of the coordinate.

\begin{proposition}\label{p:coordinates}\tagat{0K2Z}\nobreak 
Let $h\in C^\infty([0,\infty))$ be positive and $\kappa(x)=xh(x)$ with $\kappa'>0$ and $\kappa(x)\to\infty$ for $x\to\infty$. Let $\varphi\in C_c^\infty(\mathbb R)$ and $\psi(x)=\kappa'(x)\,\varphi(\kappa(x))$ for $x\ge0$. Then
\[
x_+^a(\varphi)=x_+^a(h^a\psi)\qquad(a\notin\{-1,-2,\dots\}),
\]
\[
x_+^{-k}(\varphi)=x_+^{-k}(h^{-k}\psi)+\frac1{(k-1)!}\,\Bigl(\frac d{dx}\Bigr)^{k-1}\bigl(h^{-k}\psi\log h\bigr)(0)\qquad(k=1,2,\dots).
\]
\end{proposition}

\begin{proof}
For $\operatorname{Re}a>-1$ the first formula is the substitution $x\mapsto\kappa(x)$ in the integral. The function $h^a\psi$ and its derivatives are holomorphic in $a$. So by \eqref{e:powertaylor} both sides are meromorphic in $a$, and the first formula follows by analytic continuation. For $a\to-k$ we have $h^a\psi=h^{-k}\psi+(a+k)\,h^{-k}\psi\log h+O((a+k)^2)$, and the second formula follows if we compare the constant terms of the Laurent series.
\end{proof}

So for $a\notin\{-1,-2,\dots\}$ the finite part of $\int y^a\varphi(y)\,dy$ can be computed in every coordinate $x$ with $y=\kappa(x)$. For $a=-k$ this is false.

\subsection*{Homogeneous distributions on the line}

Let $x_-^a(\varphi)=x_+^a(\check\varphi)$ with $\check\varphi(x)=\varphi(-x)$. We put
\[
|x|^a=x_+^a+x_-^a,\qquad|x|^a\operatorname{sgn}x=x_+^a-x_-^a,\qquad x^{-k}=x_+^{-k}+(-1)^kx_-^{-k} ,
\]
with $k=1,2,\dots$ in the last formula. Then $x^{-k}(\varphi)$ is the finite part of the integral of $x^{-k}\varphi$ over the set $|x|>\eps$, and $x^{-1}$ is the principal value of $1/x$. By Theorem~\ref{t:powerrules} the logarithms and the point masses cancel: $x^{-k}$ is homogeneous of degree $-k$, and
\begin{equation}\label{e:integerpowers}
x\cdot x^{-k}=x^{1-k},\quad(x^{-k})'=-kx^{-k-1},\quad x^{-k}=\frac{(-1)^{k-1}}{(k-1)!}\,(\log|x|)^{(k)} .
\end{equation}
If $\kappa(x)=xh(x)$ is a diffeomorphism of $\mathbb R$ with $h>0$, then the additional terms of Proposition~\ref{p:coordinates} for the two half-lines cancel, and $x^{-k}(\varphi)=x^{-k}(h^{-k}\psi)$ with $\psi=\kappa'\cdot(\varphi\circ\kappa)$ \cite[Theorem~3.1]{Sid21}.

The residues of $x_-^a$ at $a=-k$ are $\delta^{(k-1)}/(k-1)!$. So $|x|^a$ has poles only at $-1,-3,\dots$, and its value at $-2j$ is $x^{-2j}$. The odd derivatives of $\psi=\varphi+\check\varphi$ vanish at $0$. Hence
\[
|x|^a(\varphi)=\int_0^\infty x^a(\psi-T_{2j}\psi)\,dx\qquad(-2j-1<\operatorname{Re}a<-2j+1),
\]
for example $x^{-2}(\varphi)=\int_0^\infty(\varphi(x)+\varphi(-x)-2\varphi(0))\,x^{-2}\,dx$.

\begin{theorem}\label{t:homogeneousline}\tagat{0K30}\nobreak 
For $\operatorname{Re}a>-1$ let
\[
E_a=\frac{|x|^a}{\Gamma\bigl(\frac{a+1}2\bigr)},\qquad O_a=\frac{|x|^a\operatorname{sgn}x}{\Gamma\bigl(\frac a2+1\bigr)} .
\]
\begin{enumerate}
\item[(a)] $E_a$ and $O_a$ extend to entire functions of $a$ with values in $\mathcal S'(\mathbb R)$. For $j=0,1,2,\dots$
\[
E_{-1-2j}=\frac{(-1)^jj!}{(2j)!}\,\delta^{(2j)},\qquad O_{-2-2j}=\frac{(-1)^{j+1}j!}{(2j+1)!}\,\delta^{(2j+1)} .
\]
\item[(b)] For every $a\in\mathbb C$ the distributions $E_a$ and $O_a$ form a basis of the space of the homogeneous distributions of degree $a$ on $\mathbb R$.
\item[(c)] For every $a\in\mathbb C$ the Fourier transforms are
\[
\hat E_a=\sqrt\pi\,2^{a+1}\,E_{-1-a},\qquad\hat O_a=-i\sqrt\pi\,2^{a+1}\,O_{-1-a} .
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(a) The residues of $|x|^a$ at $-1-2j$ and of $|x|^a\operatorname{sgn}x$ at $-2-2j$ are $2\delta^{(2j)}/(2j)!$ and $-2\delta^{(2j+1)}/(2j+1)!$, and there are no other poles. The two factors $\Gamma$ have simple poles exactly at these points, with the residue $2(-1)^j/j!$ with respect to $a$, and they have no zeros.

For $\operatorname{Re}a>-1$ the substitution $t=x^2/2$ gives
\begin{equation}\label{e:gaussvalues}
E_a(e^{-x^2/2})=2^{(a+1)/2},\qquad O_a(xe^{-x^2/2})=2^{a/2+1} ,
\end{equation}
and this is true for all $a\in\mathbb C$ by analytic continuation. In particular $E_a\ne0$ and $O_a\ne0$.

(b) $E_a$ is homogeneous of degree $a$ and even, and $O_a$ is homogeneous of degree $a$ and odd. So they are linearly independent. Let $u$ be homogeneous of degree $a$. We differentiate \eqref{e:homogeneous} with respect to $s$ at $s=1$, by Theorem~\ref{t:parameters}, and get $-u(x\varphi')=(a+1)u(\varphi)$, that is, $xu'=au$. For $x>0$ this gives $(x^{-a}u)'=0$, and $u=c_+x^a$ with a constant $c_+$. For $x<0$ we get $u=c_-|x|^a$. The support of $v=u-c_+x_+^a-c_-x_-^a$ is contained in $\{0\}$. If $a$ is not a negative integer, then $v$ is homogeneous of degree $a$. So $v=0$, because no derivative of $\delta$ has this degree. Let $a=-k$. Then $v=\sum_jc_j\delta^{(j)}$ with a finite sum. As in the proof of Theorem~\ref{t:powerrules}(c) we take a test function $\varphi$ with $\varphi^{(k-1)}(0)=1$ and $\varphi^{(j)}(0)=0$ for the other $j$. Theorem~\ref{t:powerrules}(b) gives
\[
0=u(\varphi_s)-s^{1-k}u(\varphi)=\frac{s^{1-k}\log s}{(k-1)!}\,\bigl(c_++(-1)^{k-1}c_-\bigr) .
\]
So $c_-=(-1)^kc_+$ and $u=c_+x^{-k}+v$. Now $v$ is homogeneous of degree $-k$, and hence $v=c_{k-1}\delta^{(k-1)}$. In all cases the dimension of the space is at most $2$.

(c) If $u$ is homogeneous of degree $a$, then $\hat u$ is homogeneous of degree $-1-a$, by Theorem~\ref{t:temperedfourier}(b). The Fourier transform of an even or odd distribution is even or odd. By (b) there are numbers $c$ and $c'$ with $\hat E_a=cE_{-1-a}$ and $\hat O_a=c'O_{-1-a}$. The Fourier transforms of $e^{-x^2/2}$ and $xe^{-x^2/2}$ are $\sqrt{2\pi}\,e^{-\xi^2/2}$ and $-i\sqrt{2\pi}\,\xi e^{-\xi^2/2}$. So \eqref{e:gaussvalues} gives $\sqrt{2\pi}\,2^{(a+1)/2}=c\,2^{-a/2}$ and $-i\sqrt{2\pi}\,2^{a/2+1}=c'\,2^{(1-a)/2}$.
\end{proof}

For example, the Fourier transform of $|x|^a$ is
\begin{equation}\label{e:abspowertransform}
\sqrt\pi\,2^{a+1}\,\frac{\Gamma\bigl(\frac{a+1}2\bigr)}{\Gamma\bigl(-\frac a2\bigr)}\,|\xi|^{-1-a}\qquad(a\ne-1,-3,\dots\text{ and }a\ne0,2,4,\dots) .
\end{equation}
Together with \eqref{e:integerpowers} and $\widehat{x^{-1}}=-i\pi\operatorname{sgn}\xi$ we get
\begin{equation}\label{e:integertransforms}
\widehat{x^{-k}}=-\frac{i\pi}{(k-1)!}\,(-i\xi)^{k-1}\operatorname{sgn}\xi\qquad(k=1,2,\dots) .
\end{equation}

\begin{example}[The functional equation of Riemann's zeta function]\label{x:zeta}\tagat{0K31}\index{zeta function!functional equation}\nobreak 
Let $\varphi\in\mathcal S(\mathbb R)$ be even, $\varphi^\circ(x)=\hat\varphi(2\pi x)$, and
\[
\Phi(t)=\sum_{m\ne0}\varphi(mt),\qquad\Phi^\circ(t)=\sum_{m\ne0}\varphi^\circ(mt)\qquad(t>0),
\]
where $m$ runs through the integers. Fourier's inversion formula gives $(\varphi^\circ)^\circ=\varphi$, and Theorem~\ref{t:poisson} gives $\varphi(0)+\Phi(t)=t^{-1}\bigl(\varphi^\circ(0)+\Phi^\circ(1/t)\bigr)$. For $\operatorname{Re}s>1$ let $\zeta(s)=\sum_{m\ge1}m^{-s}$. Then $\zeta(s)\,|x|^{s-1}(\varphi)$ is the integral of $\Phi(t)\,t^{s-1}$ over $(0,\infty)$. For $t<1$ we use Poisson's formula and substitute $1/t$. This gives
\[
\zeta(s)\,|x|^{s-1}(\varphi)=\int_1^\infty\bigl(\Phi(t)\,t^{s-1}+\Phi^\circ(t)\,t^{-s}\bigr)dt+\frac{\varphi^\circ(0)}{s-1}-\frac{\varphi(0)}s .
\]
The right-hand side is a meromorphic function of $s\in\mathbb C$, and it does not change if we replace $\varphi$ and $s$ by $\varphi^\circ$ and $1-s$. So $\zeta$ extends to a meromorphic function on $\mathbb C$, and
\[
\zeta(s)\,|x|^{s-1}(\varphi)=\zeta(1-s)\,|x|^{-s}(\varphi^\circ) .
\]
For $\varphi(x)=e^{-\pi x^2}$ we have $\varphi^\circ=\varphi$, and this is Riemann's functional equation
\[
\pi^{-s/2}\,\Gamma\bigl(\tfrac s2\bigr)\,\zeta(s)=\pi^{-(1-s)/2}\,\Gamma\bigl(\tfrac{1-s}2\bigr)\,\zeta(1-s) .
\]
The distribution $|x|^{s-1}$ has poles at $s=0,-2,-4,\dots$, but the only poles of $\zeta(s)|x|^{s-1}(\varphi)$ are $1$ and $0$. So $\zeta(-2j)=0$ for $j=1,2,\dots$, and the residues at $s=0$ give $\zeta(0)=-\frac12$.
\end{example}

\subsection*{Boundary values and Fourier transforms}

For $z\in\mathbb C\setminus(-\infty,0]$ let $z^a=e^{a\log z}$, where $\log z$ is real for $z>0$. For $\operatorname{Re}a>-1$ let $\chi_\pm^a=x_\pm^a/\Gamma(a+1)$.

\begin{theorem}\label{t:boundarypowers}\tagat{0K32}\nobreak 
\begin{enumerate}
\item[(a)] For every $a\in\mathbb C$ the limits $(x\pm i0)^a=\lim_{\eps\to0}(x\pm i\eps)^a$, $\eps>0$, exist in $\mathcal S'(\mathbb R)$. They are entire functions of $a$. We have
\begin{gather*}
(x\pm i0)^a=x_+^a+e^{\pm i\pi a}x_-^a\qquad(a\notin\{-1,-2,\dots\}),\\
(x\pm i0)^{-k}=x^{-k}\mp i\pi\,\frac{(-1)^{k-1}}{(k-1)!}\,\delta^{(k-1)}\qquad(k=1,2,\dots).
\end{gather*}
\item[(b)] $\chi_+^a$ and $\chi_-^a$ extend to entire functions of $a$, and $\chi_\pm^{-k}=(\pm1)^{k-1}\delta^{(k-1)}$ for $k=1,2,\dots$. For all $a\in\mathbb C$ we have $(\chi_+^a)'=\chi_+^{a-1}$.
\item[(c)] For all $a\in\mathbb C$ the Fourier transforms are
\[
\widehat{\chi_\pm^a}=e^{\mp i\pi(a+1)/2}\,(\xi\mp i0)^{-a-1},\qquad\widehat{(x\pm i0)^a}=2\pi e^{\pm i\pi a/2}\,\chi_\pm^{-a-1} .
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(a) If $\operatorname{Re}a>-1$, then the functions $(x\pm i\eps)^a$ converge to $x_+^a+e^{\pm i\pi a}x_-^a$ in $\mathcal S'(\mathbb R)$ for $\eps\to0$, uniformly for $a$ in a compact set, by dominated convergence. The derivative of $(x\pm i\eps)^a$ is $a(x\pm i\eps)^{a-1}$. So the limit exists for all $a\in\mathbb C\setminus\{-1,-2,\dots\}$, uniformly on compact subsets of this set. For fixed $\varphi$ the functions $a\mapsto\int(x\pm i\eps)^a\varphi\,dx$ are entire. By the maximum principle they converge uniformly on the disc $|a+k|\le\frac12$ too, because they converge uniformly on its boundary. So the limits are entire functions of $a$. The first formula follows by analytic continuation. The residues of $x_+^a$ and $x_-^a$ at $-k$ are $(-1)^{k-1}\delta^{(k-1)}/(k-1)!$ and $\delta^{(k-1)}/(k-1)!$, and $e^{\pm i\pi a}=(-1)^k\bigl(1\pm i\pi(a+k)+\cdots\bigr)$. So the constant term of $x_+^a+e^{\pm i\pi a}x_-^a$ at $a=-k$ is $x_+^{-k}+(-1)^kx_-^{-k}\pm i\pi(-1)^k\delta^{(k-1)}/(k-1)!$.

(b) $\Gamma(a+1)$ has simple poles at $a=-k$ with the residue $(-1)^{k-1}/(k-1)!$ and no zeros. So the first statement follows from Theorem~\ref{t:powers}(a). For $\operatorname{Re}a>0$ the last formula is the equation $\Gamma(a+1)=a\Gamma(a)$, and both sides are entire.

(c) Let $\operatorname{Re}a>-1$ and $\eps>0$. For real $\zeta>0$ we have $\int_0^\infty x^ae^{-\zeta x}\,dx=\Gamma(a+1)\zeta^{-a-1}$, and by analytic continuation this is true for $\operatorname{Re}\zeta>0$. For $\zeta=\eps+i\xi=i(\xi-i\eps)$ we get the Fourier transform of $e^{-\eps x}\chi_+^a$. It is $e^{-i\pi(a+1)/2}(\xi-i\eps)^{-a-1}$. For $\eps\to0$ this proves the formula for $\chi_+^a$, and by analytic continuation it is true for all $a$. The reflection $\xi\mapsto-\xi$ gives the formula for $\chi_-^a$, because $(-\zeta)^b=e^{-i\pi b}\zeta^b$ for $\operatorname{Im}\zeta>0$. The other formulas follow from these, since the Fourier transform of $\hat u$ is $2\pi\check u$.
\end{proof}

\begin{corollary}\label{c:finiteparttransforms}\tagat{0K33}\nobreak 
For $k=1,2,\dots$ the Fourier transform of $x_+^{-k}$ is
\[
\frac{(-i\xi)^{k-1}}{(k-1)!}\Bigl(H_{k-1}-\gamma-\log|\xi|-\frac{i\pi}2\operatorname{sgn}\xi\Bigr) .
\]
The Fourier transform of $\log|x|$ is $-\pi|\xi|^{-1}-2\pi\gamma\,\delta$, where $|\xi|^{-1}=\xi_+^{-1}+\xi_-^{-1}$.
\end{corollary}

\begin{proof}
The Fourier transform of $x_+^a$ is $\Gamma(a+1)\zeta^{-a-1}$ with $\zeta=i(\xi-i0)$ and $\log\zeta=\log|\xi|+\frac{i\pi}2\operatorname{sgn}\xi$. For $a=-k+\eta$ and $\eta\to0$ we have $\zeta^{k-1-\eta}=(i\xi)^{k-1}(1-\eta\log\zeta+\cdots)$, and by Example~\ref{x:gamma}
\[
\Gamma(-k+1+\eta)=\frac{(-1)^{k-1}}{(k-1)!}\Bigl(\frac1\eta+H_{k-1}-\gamma+\cdots\Bigr) .
\]
The first statement is the constant term of the product. For $k=1$ we add the reflected formula and find that the Fourier transform of $|x|^{-1}$ is $-2\gamma-2\log|\xi|$. We apply the Fourier transformation once more and get $2\pi|x|^{-1}=-4\pi\gamma\,\delta-2\,\widehat{\log|\xi|}$.
\end{proof}

\begin{example}\label{x:mergingpoles}\tagat{0K34}\nobreak 
Let $s_1,\dots,s_k$ be different real numbers. The function $1/((x-s_1)\cdots(x-s_k))$ is the sum of the functions $c_j/(x-s_j)$ with $c_j=\prod_{i\ne j}(s_j-s_i)^{-1}$. Let $u=\sum_jc_j\,\tau_{s_j}x^{-1}$ be the corresponding sum of principal values. \emph{If all $s_j$ converge to $0$, then $u$ converges to $x^{-k}$.} For a test function $\varphi$ let $g(s)=(\tau_sx^{-1})(\varphi)$. This is a smooth function on $\mathbb R$, and $u(\varphi)$ is its divided difference at the points $s_1,\dots,s_k$. By a formula of Hermite it is the integral of $g^{(k-1)}(t_1s_1+\dots+t_ks_k)$ over the simplex $t_1+\dots+t_k=1$, $t_i\ge0$, whose volume is $1/(k-1)!$. So $u(\varphi)$ converges to $g^{(k-1)}(0)/(k-1)!=(-1)^{k-1}(x^{-1})^{(k-1)}(\varphi)/(k-1)!$, and this is $x^{-k}(\varphi)$ by \eqref{e:integerpowers}. The principal value is important here. For example, the functions $1/(x^2+s^2)$ do not converge for $s\to0$. They converge if we subtract multiples of point masses. Let $k\ge1$. For $w\to0$ in $\mathbb C\setminus(-\infty,0]$ we have
\begin{equation}\label{e:polecorrection}
\frac1{x^{2k}+w}-\sum_{j=0}^{k-1}\frac{\pi\,w^{(2j+1)/(2k)-1}}{k\,(2j)!\,\sin\frac{(2j+1)\pi}{2k}}\,\delta^{(2j)}\to x^{-2k} ,
\end{equation}
with an error $O(|w|^{1/(2k)})$. For the proof let $\varphi$ be an even test function; this is enough, because all distributions here are even. Let $p$ be the sum of the terms of degree less than $2k$ in its Taylor series at $0$, and let $h=x^{-2k}(\varphi-p)$. The coefficients in \eqref{e:polecorrection} are the integrals of $x^{2j}/((2j)!\,(x^{2k}+w))$ over $\mathbb R$. So the value of the left side at $\varphi$ is the integral of $(\varphi-p)/(x^{2k}+w)=h-wh/(x^{2k}+w)$. The function $h$ is smooth and integrable, and $h$ and $h'$ are bounded. With $x=|w|^{1/(2k)}t$ we see that the integral of the last term is $O(|w|^{1/(2k)})$, uniformly for $\arg w\to\pm\pi$, because near the poles $t=\pm1$ we can subtract the value of $h$ at the pole. The integral of $h$ is $x^{-2k}(\varphi)$, because the finite parts of the integrals of $x^{2j-2k}$ over $\mathbb R$ are $0$ for $j<k$. So the statement is also true for the boundary values at $w=-s^{2k}\pm i0$, $s\to0$.
\end{example}

\subsection*{Integrals of complex order}

Let $\mathcal D'_+$ be the space of the distributions on $\mathbb R$ whose support is bounded from below. Two such distributions have a convolution, and the convolution is associative and commutative in $\mathcal D'_+$; see Example~\ref{x:convolvable}(1) and Theorem~\ref{t:associative}.

\begin{theorem}\label{t:fractional}\tagat{01F3}\index{fractional integration}\nobreak 
\begin{enumerate}
\item[(a)] For all $a,b\in\mathbb C$ we have $\chi_+^a*\chi_+^b=\chi_+^{a+b+1}$.
\item[(b)] For $s\in\mathbb C$ and $u\in\mathcal D'_+$ let $I^su=\chi_+^{s-1}*u$. Then
\[
I^0u=u,\qquad I^sI^tu=I^{s+t}u,\qquad I^{-k}u=u^{(k)}\quad(k=1,2,\dots),
\]
$I^1u$ is the primitive of $u$ in $\mathcal D'_+$, and $s\mapsto(I^su)(\varphi)$ is an entire function for every test function $\varphi$. If $\operatorname{Re}s>0$ and $u$ is a locally integrable function that vanishes for $x<c$, then $I^su$ is the function
\[
I^su(x)=\frac1{\Gamma(s)}\int_c^x(x-y)^{s-1}u(y)\,dy\qquad(\text{for almost all }x>c).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(a) First let $\operatorname{Re}a>-1$ and $\operatorname{Re}b>-1$. For $x>0$ the substitution $y=xt$ gives
\[
(\chi_+^a*\chi_+^b)(x)=\int_0^x\chi_+^a(x-y)\,\chi_+^b(y)\,dy=Bx^{a+b+1}
\]
with a number $B$. We multiply by $e^{-x}$ and integrate over $(0,\infty)$. The left side gives the product of $\int\chi_+^ae^{-x}dx=1$ and $\int\chi_+^be^{-x}dx=1$. So $B\,\Gamma(a+b+2)=1$. Now let $a$ and $b$ be arbitrary, and let $k$ be so large that $\operatorname{Re}a+k>-1$ and $\operatorname{Re}b+k>-1$. By Theorem~\ref{t:boundarypowers}(b)
\[
\chi_+^a*\chi_+^b=(\chi_+^{a+k})^{(k)}*(\chi_+^{b+k})^{(k)}=(\chi_+^{a+b+2k+1})^{(2k)}=\chi_+^{a+b+1} .
\]

(b) The formulas follow from (a), because $\chi_+^{-1}=\delta$, $\chi_+^{-k-1}=\delta^{(k)}$ and $\chi_+^0=H$, the characteristic function of $(0,\infty)$. The value $(I^su)(\varphi)$ is the value of $\chi_+^{s-1}$ at a test function that does not depend on $s$, namely at $\eta\cdot(\check u*\varphi)$, where $\eta\in C^\infty(\mathbb R)$ is $1$ on a neighbourhood of $[0,\infty)$ and $0$ for $x<-1$. So it is an entire function of $s$. The last statement is Fubini's theorem.
\end{proof}

The proof contains Euler's formula $\int_0^1t^b(1-t)^a\,dt=\Gamma(a+1)\Gamma(b+1)/\Gamma(a+b+2)$ for $\operatorname{Re}a>-1$ and $\operatorname{Re}b>-1$. For $s\ne0,-1,-2,\dots$ the support of $\chi_+^{s-1}$ is $[0,\infty)$, and $I^su$ at $x$ depends on the values of $u$ on the whole half-line on the left of $x$. For $s=0,-1,-2,\dots$ only the values near $x$ count. The derivative of $I^su$ with respect to $s$ at $s=0$ is $(x_+^{-1}+\gamma\,\delta)*u$, because $1/\Gamma(s)=s+\gamma s^2+\cdots$.

\begin{example}[Abel's integral equation]\label{x:abel}\tagat{0K35}\nobreak 
Let $0<\alpha<1$, and let $f$ be a distribution with support in $[0,\infty)$. We look for a distribution $u$ with support in $[0,\infty)$ and
\[
\int_0^x\frac{u(y)}{(x-y)^\alpha}\,dy=f(x),\qquad\text{that is,}\qquad\Gamma(1-\alpha)\,I^{1-\alpha}u=f .
\]
There is exactly one, namely $u=\Gamma(1-\alpha)^{-1}I^{\alpha-1}f$. We have $I^{\alpha-1}f=(I^\alpha f)'$ and $\Gamma(\alpha)\Gamma(1-\alpha)=\pi/\sin\pi\alpha$. So if $f$ is a locally integrable function, then
\[
u=\frac{\sin\pi\alpha}\pi\,\frac d{dx}\int_0^x\frac{f(y)}{(x-y)^{1-\alpha}}\,dy
\]
with the derivative in the sense of distributions.
\end{example}

\subsection*{Euler's equation on the line}

Let $\theta=x\,\frac d{dx}$. If $u\in\mathcal D'(\mathbb R)$ is homogeneous of degree $a$, then $\theta u=au$, as we have seen in the proof of Theorem~\ref{t:homogeneousline}. Conversely, if $\theta u=au$, then the derivative of $s^{-a-1}u(\varphi_s)$ with respect to $s$ is $0$ for all $s>0$, and so $u$ is homogeneous of degree $a$.

\begin{theorem}\label{t:eulerline}\tagat{01G6}\nobreak 
Let $p$ be a polynomial of degree $N\ge1$ with complex coefficients. For every $f\in\mathcal D'(\mathbb R)$ the equation $p(\theta)u=f$ has a solution $u\in\mathcal D'(\mathbb R)$. The dimension of the space of all $u\in\mathcal D'(\mathbb R)$ with $p(\theta)u=0$ is $2N$.
\end{theorem}

\begin{proof}
If $A$ and $B$ are surjective linear maps of a vector space into itself whose kernels have the finite dimensions $\alpha$ and $\beta$, then $AB$ is surjective, and the dimension of its kernel is $\alpha+\beta$. So it is enough to consider $p(\theta)=\theta-a$. The dimension of the kernel is $2$ by Theorem~\ref{t:homogeneousline}. We show that $\theta-a$ is surjective.

First we solve the equation on $(-2,2)$. By Theorem~\ref{t:continuousstructure}(a) there are a function $g\in C_c(\mathbb R)$ and a number $k$ with $f=g^{(k)}$ on $(-2,2)$, and we can choose $k$ so large that the real part of $b=a+k$ is positive. The function $w(x)=-\int_1^\infty g(tx)\,t^{-b-1}\,dt$ is continuous on $\mathbb R$. For $x\ne0$ it is $-|x|^b\int_{|x|}^\infty g(r\operatorname{sgn}x)\,r^{-b-1}\,dr$. So $xw'=bw+g$ for $x\ne0$. The continuous function $xw$ has the derivative $w+bw+g$ for $x\ne0$, and this function is continuous on $\mathbb R$. Hence $(xw)'=w+bw+g$ on $\mathbb R$, and $(\theta-b)w=g$. From $\partial\theta=(\theta+1)\partial$ we get $\partial^k(\theta-b)=(\theta+k-b)\partial^k=(\theta-a)\partial^k$. So $u_0=w^{(k)}$ satisfies $(\theta-a)u_0=g^{(k)}=f$ on $(-2,2)$.

By Corollary~\ref{c:ode} there is a distribution $u_1$ on $(0,\infty)$ with $(\theta-a)u_1=f$. On $(0,2)$ we have $(\theta-a)(u_1-u_0)=0$. So $u_1-u_0=cx^a$ there, and we may replace $u_1$ by $u_1-cx^a$. In the same way we get a solution $u_2$ on $(-\infty,0)$ with $u_2=u_0$ on $(-2,0)$. The three distributions $u_0$, $u_1$, $u_2$ are the restrictions of a distribution $u$ on $\mathbb R$, and $(\theta-a)u=f$.
\end{proof}

For example, $x^N\partial^N=\theta(\theta-1)\cdots(\theta-N+1)$. So every equation $x^Nu^{(N)}+c_1x^{N-1}u^{(N-1)}+\dots+c_Nu=f$ with constants $c_i$ has a solution on $\mathbb R$, and there are $2N$ linearly independent solutions if $f=0$. An equation with a zero of higher order in front of the highest derivative can have fewer solutions, as Example~\ref{x:singularode} shows. If $a$ is a zero of $p$ of the multiplicity $m$ and not a negative integer, then the solutions of $p(\theta)u=0$ contain the functions $x_\pm^a(\log|x|)^i$ with $i<m$, understood as finite parts. For $a=-k$ there are $m-1$ finite parts of $x_+^{-k}(\log x)^i$ and as many on the other half-line, with $i\le m-2$, and in addition $\delta^{(k-1)}$ and the finite part of $x^{-k}(\log|x|)^{m-1}$. This follows from $(\theta-b)x_\pm^b=0$ if we compare the coefficients of the Laurent series at $b=-k$.

\subsection*{Notes}

Hadamard introduced the finite part of an integral for the powers $-p-\frac12$, and also for $-p-\mu$ with $0<\mu<1$, in order to solve hyperbolic equations with an odd number of independent variables \cite[\S\,79--84]{Had23}. He also had the formula with Taylor polynomials, and he represented the finite part by an integral over a path in the complex plane that goes around the singular point. This corresponds to the representation of $x_+^a$ by boundary values of $z^a$. He noted that the result does not depend on the coordinate \cite[\S\,85]{Had23}, but that it does for integer exponents \cite[\S\,83]{Had23}; Proposition~\ref{p:coordinates} makes this precise. He also noted that the finite part for the power $-p-\frac12$ is continuous of order $p$ and not of order $0$ \cite[\S\,86]{Had23}; Proposition~\ref{p:powerorder} gives the exact order for all powers; it is contained in \cite[Exercises~2.1 and~3.2.2]{HorI}. The method of analytic continuation is due to M.~Riesz \cite{RiM39,RiM49}, who studied the integrals $I^s$, their analogues for the Laplace operator and those for the wave operator, which are the subject of \hyperref[s:quadratic]{Section~6.3}. The integrals of Theorem~\ref{t:fractional} for functions go back to Liouville and Riemann. Abel \cite{Abe26} solved the equation of Example~\ref{x:abel}; for distributions see \cite[Exercise~4.2.7]{HorI}. For equations of Fuchs's type with analytic coefficients Meth\'ee proved that the solutions in $\mathcal D'(\mathbb R)$ of the homogeneous equation depend on $2N$ constants \cite{Met59}. This contains the statement on the dimension in Theorem~\ref{t:eulerline}; see also \cite[Exercise~3.2.3]{HorI}.

Schwartz took finite parts into the theory of distributions \cite[Chapter~II]{SchTD}. The normalized families $\chi_\pm^a$, $E_a$ and $O_a$ were studied systematically by Gel'fand and Shilov \cite{GeSh58}. Our presentation of Theorems~\ref{t:powers}, \ref{t:powerrules} and \ref{t:boundarypowers} follows \cite[Section~3.2 and Example~7.1.17]{HorI}, where Lemma~\ref{l:finitepart} is proved without logarithms. The formula \eqref{e:polecorrection} is in \cite[Exercise~2.12]{HorI} for $k=2$ and $\operatorname{Re}w>0$, and in \cite[Exercise~6.1.7]{HorI} for all $k$ and $w=-s^{2k}+i0$, without the coefficients. The uniqueness in Theorem~\ref{t:homogeneousline}(b) and the computation of the constants with Gaussian functions are contained in Weil's lecture \cite{Wei66}, which treats local fields and the zeta functions of number fields in the same way. It is a new form of the proof of Iwasawa and Tate for the functional equation. The proof in Example~\ref{x:zeta} is Riemann's second proof, with an arbitrary function $\varphi$ in place of the Gaussian function.

\section{Homogeneous distributions on $\mathbb R^n$}\label{s:homogeneous}

A homogeneous function on $\mathbb R^n\setminus\{0\}$ is determined by its values on the unit sphere. For a homogeneous distribution a distribution on the sphere takes the place of these values. We use this to extend homogeneous distributions from $\mathbb R^n\setminus\{0\}$ to $\mathbb R^n$ and to compute their orders and their Fourier transforms. Examples are the kernels of singular integrals and the powers $|x|^a$, also with harmonic polynomials as factors.

We write $\dot{\mathbb R}^n=\mathbb R^n\setminus\{0\}$, $S=\{\omega\in\mathbb R^n:|\omega|=1\}$ and $\theta=\sum_jx_j\partial_j$. Let $\sigma$ be the surface measure on $S$; for $n=1$ it counts the points of $S=\{1,-1\}$.

\subsection*{The angular part}

Let $C^\infty(S)$ be the space of the functions $\psi$ on $S$ for which $\psi(x/|x|)$ is smooth on $\dot{\mathbb R}^n$, and let $\|\psi\|_k$ be the maximum of $|\partial^\alpha(\psi(x/|x|))|$ for $|x|=1$ and $|\alpha|\le k$. A distribution on $S$ is a linear form $g$ on $C^\infty(S)$ with $|g(\psi)|\le C\|\psi\|_k$ for some numbers $C$ and $k$. The smallest possible $k$ is the order of $g$. A function $f\in L^1(S)$ defines the distribution $\psi\mapsto\int_Sf\psi\,d\sigma$. For $\varphi\in C_c^\infty(\dot{\mathbb R}^n)$ and $a\in\mathbb C$ let
\begin{equation}\label{e:radialintegral}
M_a\varphi(\omega)=\int_0^\infty r^{a+n-1}\varphi(r\omega)\,dr\qquad(\omega\in S).
\end{equation}

\begin{theorem}\label{t:angularpart}\tagat{01H3}\nobreak 
Let $u\in\mathcal D'(\dot{\mathbb R}^n)$ and $a\in\mathbb C$. The following conditions are equivalent.
\begin{enumerate}
\item[(a)] $u$ is homogeneous of degree $a$, that is, $u(\varphi_s)=s^{a+n}u(\varphi)$ for $s>0$, $\varphi\in C_c^\infty(\dot{\mathbb R}^n)$ and $\varphi_s(x)=\varphi(x/s)$.
\item[(b)] $\theta u=au$.
\item[(c)] There is a distribution $g$ on $S$ with $u(\varphi)=g(M_a\varphi)$ for all $\varphi\in C_c^\infty(\dot{\mathbb R}^n)$.
\end{enumerate}
The distribution $g$ is unique, and its order is the order of $u$.
\end{theorem}

\begin{proof}
The derivative of $\varphi_s$ with respect to $s$ is $-s^{-1}(\theta\varphi)_s$, and $(\theta u)(\varphi)=-u((\theta+n)\varphi)$. So by Theorem~\ref{t:parameters}
\begin{equation}\label{e:eulerderivative}
\frac d{ds}\,\bigl(s^{-a-n}u(\varphi_s)\bigr)=s^{-a-n-1}\,(\theta u-au)(\varphi_s) .
\end{equation}
This shows that (a) and (b) are equivalent. The substitution $r\mapsto sr$ gives $M_a(\varphi_s)=s^{a+n}M_a\varphi$. So (a) follows from (c).

Let (b) be satisfied. We choose $\rho\in C_c^\infty((0,\infty))$ with $\int\rho(r)\,r^{n-1}dr=1$. For $\psi\in C^\infty(S)$ let $\psi^*(x)=|x|^{-a}\rho(|x|)\,\psi(x/|x|)$. Then $M_a\psi^*=\psi$. So $g$ must be given by $g(\psi)=u(\psi^*)$, and this defines a distribution on $S$ whose order is at most the order of $u$. For $\varphi\in C_c^\infty(\dot{\mathbb R}^n)$ let $\varphi_1=\varphi-(M_a\varphi)^*$. Then $M_a\varphi_1=0$. Hence the function
\[
\chi(x)=\int_0^1t^{a+n-1}\varphi_1(tx)\,dt
\]
on $\dot{\mathbb R}^n$ vanishes not only for small $|x|$, but also for large $|x|$. We have $(\theta+n+a)\chi(x)=\int_0^1\frac d{dt}\bigl(t^{a+n}\varphi_1(tx)\bigr)dt=\varphi_1(x)$, and by (b) $u(\varphi_1)=-(\theta u-au)(\chi)=0$. So $u(\varphi)=g(M_a\varphi)$. The norm $\|M_a\varphi\|_k$ is bounded by the maximum of the derivatives of $\varphi$ of order at most $k$, if the support of $\varphi$ is in a fixed compact subset of $\dot{\mathbb R}^n$. So the order of $u$ is at most the order of $g$.
\end{proof}

We call $g$ the \emph{angular part}\index{angular part of a homogeneous distribution} of $u$. If $u$ is a locally integrable function, then $g$ is its restriction to $S$. If $h\in C^\infty(\dot{\mathbb R}^n)$ is homogeneous of degree $b$, then $hu$ is homogeneous of degree $a+b$ and has the angular part $hg$. The derivative $\partial_iu$ is homogeneous of degree $a-1$. To find its angular part $g_i$ we take $\varphi(x)=|x|^{1-a}\rho(|x|)\Psi(x)$ with $\Psi(x)=\psi(x/|x|)$. Then $M_{a-1}\varphi=\psi$. An integration by parts gives $M_a(\partial_i\varphi)(\omega)=-(a+n-1)\,\omega_i\psi(\omega)+\partial_i\Psi(\omega)$, and hence
\begin{equation}\label{e:angularderivative}
g_i(\psi)=(a+n-1)\,g(\omega_i\psi)-g(\partial_i\Psi) .
\end{equation}
For $a=1-n$ we get $g_i(1)=0$.

\subsection*{Extension to $\mathbb R^n$}

For $\varphi\in\mathcal S(\mathbb R^n)$ and $a\in\mathbb C$ we define $M_a\varphi(\omega)$ as the value of the distribution $x_+^{a+n-1}$ of \hyperref[s:finitepart]{Section~6.1} at the function $r\mapsto\varphi(r\omega)$. For $\operatorname{Re}a>-n$ this is \eqref{e:radialintegral}, and in general it is the finite part of this integral.

\begin{theorem}\label{t:homogeneousextension}\tagat{01GE}\index{homogeneous distribution!extension}\nobreak 
Let $u\in\mathcal D'(\dot{\mathbb R}^n)$ be homogeneous of degree $a$ with the angular part $g$. For $\varphi\in\mathcal S(\mathbb R^n)$ let $\dot u(\varphi)=g(M_a\varphi)$.
\begin{enumerate}
\item[(a)] $\dot u$ is a tempered distribution on $\mathbb R^n$ whose restriction to $\dot{\mathbb R}^n$ is $u$. If $P$ is a homogeneous polynomial, then $P\dot u=(Pu)^{\textstyle\cdot}$.
\item[(b)] If $a\notin\{-n,-n-1,\dots\}$, then $\dot u$ is the only homogeneous distribution of degree $a$ on $\mathbb R^n$ whose restriction to $\dot{\mathbb R}^n$ is $u$.
\item[(c)] Let $a=-n-j$ with $j\in\{0,1,\dots\}$. Then
\begin{equation}\label{e:logdefect}
\dot u(\varphi_s)=s^{-j}\Bigl(\dot u(\varphi)+\log s\sum_{|\alpha|=j}\frac{\partial^\alpha\varphi(0)}{\alpha!}\,g(\omega^\alpha)\Bigr)\qquad(s>0).
\end{equation}
There is a homogeneous distribution of degree $a$ on $\mathbb R^n$ whose restriction to $\dot{\mathbb R}^n$ is $u$ if and only if $g(\omega^\alpha)=0$ for all $\alpha$ with $|\alpha|=j$. In this case these distributions are $\dot u+\sum_{|\alpha|=j}c_\alpha\partial^\alpha\delta$ with arbitrary numbers $c_\alpha$.
\item[(d)] If $a\notin\{1-n,-n,-n-1,\dots\}$, then $\partial_i\dot u=(\partial_iu)^{\textstyle\cdot}$. If $a=1-n-j$ with $j\in\{0,1,\dots\}$, then
\[
\partial_i\dot u=(\partial_iu)^{\textstyle\cdot}+(-1)^j\sum_{|\alpha|=j}\frac{g(\omega_i\omega^\alpha)}{\alpha!}\,\partial^\alpha\delta .
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $k\ge0$ be an integer with $k>-n-\operatorname{Re}a$, let $T_k\varphi$ be the Taylor polynomial of $\varphi$ at $0$ of degree less than $k$, and let $b=a+n-1$. By Theorem~\ref{t:powers}(b) $M_a\varphi$ is the restriction to $S$ of the function
\begin{equation}\label{e:radialtaylor}
\int_0^1\!r^b(\varphi-T_k\varphi)(rx)\,dr+\int_1^\infty\!r^b\varphi(rx)\,dr+\sum_{|\alpha|<k}\frac{\partial^\alpha\varphi(0)}{\alpha!}\,\frac{x^\alpha}{b+1+|\alpha|}
\end{equation}
on $\dot{\mathbb R}^n$. For $a=-n-j$ the terms with $|\alpha|=j$ in the sum are omitted. The derivative $\partial_x^\beta$ of $(\varphi-T_k\varphi)(rx)$ is $r^{|\beta|}(\partial^\beta\varphi-T_{k-|\beta|}\partial^\beta\varphi)(rx)$ with $T_i=0$ for $i\le0$. For $0<r<1$ and $|x|\le2$ it is at most $C_\beta r^k$, where $C_\beta$ is a constant times a norm of $\varphi$ in $\mathcal S(\mathbb R^n)$. So we may differentiate under the integral signs. We see that $M_a$ is a continuous map from $\mathcal S(\mathbb R^n)$ to $C^\infty(S)$, and $\dot u$ is a tempered distribution. If $P$ is homogeneous of degree $m$, then $M_a(P\varphi)=P\,M_{a+m}\varphi$ by Theorem~\ref{t:powerrules}(a). This gives $P\dot u=(Pu)^{\textstyle\cdot}$.

(b) and (c). Theorem~\ref{t:powerrules}(b) gives $M_a(\varphi_s)=s^{a+n}M_a\varphi$ if $a\notin\{-n,-n-1,\dots\}$. For $a=-n-j$ it gives \eqref{e:logdefect}, because the derivative of order $j$ of $r\mapsto\varphi(r\omega)$ at $0$ is $j!\sum_{|\alpha|=j}\partial^\alpha\varphi(0)\,\omega^\alpha/\alpha!$. Two extensions of $u$ differ by a finite sum $\sum c_\alpha\partial^\alpha\delta$, by Theorem~\ref{t:pointsupport}, and $\partial^\alpha\delta$ is homogeneous of degree $-n-|\alpha|$. If the sum is homogeneous of degree $a$, then $c_\alpha=0$ for $|\alpha|\ne-n-a$. This proves (b). Let $a=-n-j$. If all $g(\omega^\alpha)$ with $|\alpha|=j$ are $0$, then $\dot u$ is homogeneous, and the other homogeneous extensions are as stated. Conversely, let $v=\dot u+\sum c_\alpha\partial^\alpha\delta$ be homogeneous. Let $\varphi$ be a test function that is equal to $x^\beta$ near $0$, with $|\beta|=j$. Then $\partial^\alpha\varphi(0)=0$ for $|\alpha|\ne j$. So \eqref{e:logdefect} gives $0=v(\varphi_s)-s^{-j}v(\varphi)=s^{-j}\log s\;g(\omega^\beta)$.

(d) For $b\in\mathbb C$ let $u_b$ be the distribution on $\dot{\mathbb R}^n$ that is homogeneous of degree $b$ with the angular part $g$. By \eqref{e:radialtaylor} $\dot u_b(\varphi)$ is a meromorphic function of $b$. It has at most simple poles at the points $-n-j$, with the residues $\sum_{|\alpha|=j}\partial^\alpha\varphi(0)\,g(\omega^\alpha)/\alpha!$, and the constant term of the Laurent series at $b=-n-j$ is $\dot u_{-n-j}(\varphi)$. By \eqref{e:angularderivative} the angular part of $\partial_iu_b$ is $g_i+(b-a)\,\omega_ig$, where $g_i$ is the angular part of $\partial_iu$. For large $\operatorname{Re}b$ this gives
\[
(\partial_i\dot u_b)(\varphi)=g_i(M_{b-1}\varphi)+(b-a)\,g(\omega_iM_{b-1}\varphi) ,
\]
because both sides are homogeneous. By analytic continuation the formula is true for $b$ near $a$, $b\ne a$. We compare the constant terms of the Laurent series at $b=a$. The last term contributes the residue of $g(\omega_iM_c\varphi)$ at $c=a-1$, and this is $0$ or, for $a-1=-n-j$, equal to $\sum_{|\alpha|=j}\partial^\alpha\varphi(0)\,g(\omega_i\omega^\alpha)/\alpha!$.
\end{proof}

The map $u\mapsto\dot u$ is linear, and it is continuous on the space of all homogeneous distributions of degree $a$ on $\dot{\mathbb R}^n$: if $u_\nu\to u$ in $\mathcal D'(\dot{\mathbb R}^n)$, then the angular parts converge, and $\dot u_\nu\to\dot u$ in $\mathcal S'(\mathbb R^n)$.

Suppose that $a=-n-j$ and that $u$ has the parity $u(\check\varphi)=(-1)^{j+1}u(\varphi)$ with $\check\varphi(x)=\varphi(-x)$. Then $g(\omega^\alpha)=0$ for $|\alpha|=j$, and $\dot u$ is the only homogeneous extension of $u$ that has the degree $a$ and the same parity, because the derivatives of $\delta$ of order $j$ have the opposite parity.

The case $a=1-n$ of (d) is especially important.

\begin{corollary}\label{c:pointsource}\tagat{01HI}\nobreak 
Let $u_1,\dots,u_n\in\mathcal D'(\dot{\mathbb R}^n)$ be homogeneous of degree $1-n$ with the angular parts $g_1,\dots,g_n$, and suppose that $\sum_i\partial_iu_i=0$. Then
\[
\sum_i\partial_i\dot u_i=c\,\delta,\qquad c=\sum_ig_i(\omega_i) .
\]
If the $u_i$ are continuous functions, then $c=\int_S\sum_i\omega_iu_i\,d\sigma$ is the flux of the field $(u_1,\dots,u_n)$ through the sphere. If they are in $C^1(\dot{\mathbb R}^n)$, then it is also the flux through the boundary of every bounded open set with a $C^1$ boundary that contains $0$.
\end{corollary}

\begin{proof}
The formula is the sum of the formulas for $\partial_i\dot u_i$ in Theorem~\ref{t:homogeneousextension}(d) with $j=0$, because $\sum_i(\partial_iu_i)^{\textstyle\cdot}=0$. If $u_i$ is a continuous function, then $g_i$ is its restriction to $S$, multiplied by $\sigma$. Now let the $u_i$ be in $C^1(\dot{\mathbb R}^n)$, and let $\Omega$ be such a set. For small $\eps>0$ it contains the ball $|x|\le\eps$. By Gauss's theorem for the set of the other points of $\Omega$ the flux through $\partial\Omega$ is equal to the flux through the sphere $|x|=\eps$. This is $c$, because the $u_i$ are homogeneous of degree $1-n$.
\end{proof}

\begin{example}\label{x:pointsources}\tagat{01LH}\nobreak 
(1) Let $E(x)=\frac{|x|^{2-n}}{(2-n)\,\sigma(S)}$ for $n\ge3$ and $E(x)=\frac1{2\pi}\log|x|$ for $n=2$. The derivatives of $E$ are the locally integrable functions $\partial_iE=\frac{x_i}{\sigma(S)\,|x|^n}$. For $n\ge3$ this follows from Theorem~\ref{t:homogeneousextension}(d); for $n=2$ we differentiate the equation $\partial_i|x|^b=b\,x_i|x|^{b-2}$ with respect to $b$ at $b=0$. The integral of $\omega_i\omega_j$ over $S$ is $\sigma(S)/n$ for $i=j$ and $0$ otherwise. So
\[
\partial_i\partial_jE=\frac1{\sigma(S)}\Bigl(\frac{\delta_{ij}}{|x|^n}-\frac{n\,x_ix_j}{|x|^{n+2}}\Bigr)^{\textstyle\cdot}+\frac{\delta_{ij}}n\,\delta ,\qquad\Delta E=\delta .
\]
For a homogeneous function $f$ of degree $-n$ whose integral over $S$ is $0$, $\dot f(\varphi)$ is the \emph{principal value}\index{principal value}, the limit of the integral of $f\varphi$ over the set $|x|>\eps$ for $\eps\to0$. Without the last term in the formula for $\partial_i\partial_jE$ we would get $\Delta E=0$.

(2) Let $n=2$, $z=x_1+ix_2$, and let $N\ge1$. The angular part of $z^{-N}$ is $\omega\mapsto\omega^{-N}$ if we consider $\omega\in S$ as a complex number. It is orthogonal to all polynomials of degree less than $N$. So $(z^{-N})^{\textstyle\cdot}$ is homogeneous, and it is the limit of the integrals over $|z|>\eps$. The operator $\partial_{\bar z}=\frac12(\partial_1+i\partial_2)$ gives $0$ on $\dot{\mathbb R}^2$. The term of degree $N-1$ in Taylor's formula is $\sum_{p+q=N-1}\partial_z^p\partial_{\bar z}^q\varphi(0)\,z^p\bar z^q/(p!\,q!)$. Therefore Theorem~\ref{t:homogeneousextension}(d) with $j=N-1$ gives
\[
\partial_{\bar z}(z^{-N})^{\textstyle\cdot}=\frac{(-1)^{N-1}\pi}{(N-1)!}\,\partial_z^{N-1}\delta ,\qquad\partial_z(z^{-N})^{\textstyle\cdot}=-N(z^{-N-1})^{\textstyle\cdot} .
\]
The first formula with $N=1$ says that $1/(\pi z)$ is a fundamental solution of $\partial_{\bar z}$.
\end{example}

\begin{proposition}\label{p:homogeneousorder}\tagat{01J7}\nobreak 
Let $u\ne0$ be a homogeneous distribution of degree $a$ and order $m$ on $\dot{\mathbb R}^n$, and let $k\ge0$ be the smallest integer with $k>-n-\operatorname{Re}a$. The order of $\dot u$ is $\max(k,m)$. No distribution on $\mathbb R^n$ whose restriction to $\dot{\mathbb R}^n$ is $u$ has a smaller order.
\end{proposition}

\begin{proof}
By Theorem~\ref{t:angularpart} the order of $g$ is $m$. We estimate the derivatives with respect to $x$ of the function \eqref{e:radialtaylor}, whose value at $x$ is $x_+^{a+n-1}(r\mapsto\varphi(rx))$. For $|\beta|\le m$ the derivative $\partial_x^\beta$ is, by Theorem~\ref{t:powerrules}(a), the value of $x_+^{a+n-1+|\beta|}$ at $r\mapsto(\partial^\beta\varphi)(rx)$. The order of this distribution is $\max(0,k-|\beta|)$, by Proposition~\ref{p:powerorder}. So only derivatives of $\varphi$ of an order at most $\max(|\beta|,k)$ are needed, and the order of $\dot u$ is at most $\max(k,m)$.

Let $v$ be a distribution on $\mathbb R^n$ with the restriction $u$. Its order is at least $m$. Suppose that $|v(\varphi)|\le C\|\varphi\|_j$ for all $\varphi$ with support in the unit ball. Because $u\ne0$ is homogeneous, there are $q\in\mathbb N$ and a test function $\varphi_0$ with support in $\{2^{-q}<|x|<1\}$ and $u(\varphi_0)=1$. The functions $\varphi_i(x)=\varphi_0(2^{qi}x)$, $i=0,1,\dots$, have disjoint supports, and $u(\varphi_i)=2^{-qi(a+n)}$. We choose $c_i$ with $|c_i|=2^{-qij}$ and $c_iu(\varphi_i)>0$. The norm $\|\cdot\|_j$ of $\sum_{i<N}c_i\varphi_i$ is at most $\|\varphi_0\|_j$ for all $N$. So the sums $\sum_{i<N}2^{-qi(j+n+\operatorname{Re}a)}$ are bounded, and therefore $j+n+\operatorname{Re}a>0$, that is, $j\ge k$.
\end{proof}

The equation $\theta u=au+f$ and more general equations of Euler's type can be solved on $\mathbb R^n$ as on the line.

\begin{theorem}\label{t:euler}\tagat{0K36}\nobreak 
Let $p\ne0$ be a polynomial in one variable with complex coefficients. For every $f\in\mathcal D'(\mathbb R^n)$ there is a distribution $u\in\mathcal D'(\mathbb R^n)$ with $p(\theta)u=f$.
\end{theorem}

\begin{proof}
It is enough to solve $(\theta-a)u=f$ for $a\in\mathbb C$. By Theorem~\ref{t:continuousstructure}(a) there are $g\in C_c(\mathbb R^n)$ and $\beta$ with $f=\partial^\beta g$ for $|x|<2$, and we can choose $\beta$ so that $b=a+|\beta|$ has a positive real part. The function $w(x)=-\int_1^\infty g(tx)\,t^{-b-1}dt$ is continuous. For $\varphi\in C_c^\infty(\mathbb R^n)$ the substitution $y=tx$ gives
\[
((\theta-b)w)(\varphi)=\int g(y)\int_1^\infty t^{-b-n-1}\bigl((\theta+n+b)\varphi\bigr)(y/t)\,dt\,dy=\int g\varphi\,dy ,
\]
because the inner integrand is $-\frac d{dt}\bigl(t^{-b-n}\varphi(y/t)\bigr)$. From $\theta\partial^\beta=\partial^\beta(\theta-|\beta|)$ we see that $u_0=\partial^\beta w$ satisfies $(\theta-a)u_0=\partial^\beta(\theta-b)w=f$ for $|x|<2$.

On $\dot{\mathbb R}^n$ we write $f=f_1+f_2$, where $f_1$ vanishes for $|x|<1$ and $f_2$ vanishes for $|x|>2$. For $\varphi\in C_c^\infty(\dot{\mathbb R}^n)$ let
\[
A_1\varphi(x)=\int_1^\infty t^{a+n-1}\varphi(tx)\,dt,\qquad A_2\varphi(x)=-\int_0^1t^{a+n-1}\varphi(tx)\,dt .
\]
These functions are smooth on $\dot{\mathbb R}^n$; $A_1\varphi$ vanishes for large $|x|$, and $A_2\varphi$ vanishes for small $|x|$. So $u_1(\varphi)=f_1(A_1\varphi)+f_2(A_2\varphi)$ defines a distribution on $\dot{\mathbb R}^n$. We have $A_i(\theta+n+a)\varphi=-\varphi$. Hence $(\theta-a)u_1=f$ on $\dot{\mathbb R}^n$.

For $0<|x|<2$ the distribution $v=u_1-u_0$ satisfies $\theta v=av$. By \eqref{e:eulerderivative} $s^{-a-n}v(\varphi_s)$ does not depend on $s$ as long as the support of $\varphi_s$ is contained in this set. So $v$ is the restriction of a homogeneous distribution on $\dot{\mathbb R}^n$. We subtract this distribution from $u_1$. Then $u_1=u_0$ for $0<|x|<2$, and $u_0$ and $u_1$ are the restrictions of a distribution $u$ on $\mathbb R^n$ with $(\theta-a)u=f$.
\end{proof}

The homogeneous equation with a multiple zero leads to logarithms. Let $M_a^{(i)}$ be the $i$-th derivative of $M_a$ with respect to $a$, that is, the operator \eqref{e:radialintegral} with the additional factor $(\log r)^i$. We differentiate $(\theta-a)(g\circ M_a)=0$ with respect to $a$ and get $(\theta-a)(g\circ M_a^{(i)})=i\,g\circ M_a^{(i-1)}$. By induction on $N$ it follows that the solutions of $(\theta-a)^Nu=0$ on $\dot{\mathbb R}^n$ are the distributions $\sum_{i<N}g_i\circ M_a^{(i)}$ with arbitrary distributions $g_i$ on $S$.

\subsection*{Fourier transforms}

For $\varphi\in\mathcal S(\mathbb R^n)$, $\omega\in S$ and $t\in\mathbb R$ let $R\varphi(\omega,t)$ be the integral of $\varphi$ over the hyperplane $\langle\omega,x\rangle=t$ with respect to the Lebesgue measure of the hyperplane. This is the \emph{Radon transform}\index{Radon transform} of $\varphi$. By Fubini's theorem
\begin{equation}\label{e:radonslice}
\hat\varphi(r\omega)=\int e^{-irt}\,R\varphi(\omega,t)\,dt .
\end{equation}
So $R\varphi(\omega,\cdot)$ is in $\mathcal S(\mathbb R)$ and depends smoothly on $\omega$. For $f\in\mathcal S'(\mathbb R)$ let $f(\langle\omega,\xi\rangle)$ be the distribution $\varphi\mapsto f(R\varphi(\omega,\cdot))$; if $f$ is a function, then this is the function that the notation suggests. If $g$ is a distribution on $S$, then $\int g(\omega)f(\langle\omega,\xi\rangle)\,d\omega$ denotes the tempered distribution whose value at $\varphi$ is the value of $g$ at the function $\omega\mapsto f(R\varphi(\omega,\cdot))$.

\begin{theorem}\label{t:homogeneoustransform}\tagat{01HS}\index{homogeneous distribution!Fourier transform}\nobreak 
\begin{enumerate}
\item[(a)] Every homogeneous distribution $u$ of degree $a$ on $\mathbb R^n$ is tempered, and $\hat u$ is homogeneous of degree $-n-a$. If $u$ is a smooth function on $\dot{\mathbb R}^n$, then so is $\hat u$.
\item[(b)] Let $u\in\mathcal D'(\dot{\mathbb R}^n)$ be homogeneous of degree $a\notin\{-n,-n-1,\dots\}$ with the angular part $g$. The Fourier transform of $\dot u$ is
\[
\Gamma(a+n)\,e^{-i\pi(a+n)/2}\int g(\omega)\,(\langle\omega,\xi\rangle-i0)^{-a-n}\,d\omega .
\]
\item[(c)] Let $u\in\mathcal D'(\dot{\mathbb R}^n)$ be homogeneous of degree $-n-j$, $j\in\{0,1,\dots\}$, with the angular part $g$. The Fourier transform of $\dot u$ is
\[
\frac{(-i)^j}{j!}\int g(\omega)\,\langle\omega,\xi\rangle^j\Bigl(H_j-\gamma-\log|\langle\omega,\xi\rangle|-\frac{i\pi}2\operatorname{sgn}\langle\omega,\xi\rangle\Bigr)d\omega
\]
with $H_j=\sum_{i=1}^j\frac1i$ and Euler's constant $\gamma$. It is $h(\xi)-Q(\xi)\log|\xi|$, where $h$ is homogeneous of degree $j$ and $Q(\xi)=\frac{(-i)^j}{j!}\int g(\omega)\langle\omega,\xi\rangle^j\,d\omega$. If $u$ is smooth, then $h$ is smooth on $\dot{\mathbb R}^n$. If $\dot u$ is homogeneous, then $Q=0$, and the constant $H_j-\gamma$ can be omitted.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By Theorem~\ref{t:homogeneousextension} $u$ is tempered. The Fourier transform of $\varphi_s$ is $s^n\hat\varphi(s\,\cdot\,)$. So $\hat u(\varphi_s)=s^nu(\hat\varphi(s\,\cdot\,))=s^{n-a-n}u(\hat\varphi)=s^{-a}\hat u(\varphi)$, and this is the condition for the degree $-n-a$. For the second statement we only use that $u$ is a tempered distribution whose restriction to $\dot{\mathbb R}^n$ is smooth and homogeneous of degree $a$. Let $\chi\in C_c^\infty(\mathbb R^n)$ be $1$ near $0$. The Fourier transform of $\chi u$ is smooth. The function $v=(1-\chi)u$ is smooth, and $|\partial^\alpha v(x)|\le C_\alpha(1+|x|)^{\operatorname{Re}a-|\alpha|}$. So $x^\beta\partial^\alpha v$ is integrable for $|\alpha|>\operatorname{Re}a+n+|\beta|$. Hence $\partial^\beta(\xi^\alpha\hat v)$ is continuous for all these $\alpha$. We add these functions for the monomials $\xi^\alpha$ of the polynomial $|\xi|^{2N}$ and see that $|\xi|^{2N}\hat v$ is of class $C^l$ if $2N>\operatorname{Re}a+n+l$. So $\hat v$ is smooth on $\dot{\mathbb R}^n$.

(b) and (c). The value of the Fourier transform of $\dot u$ at $\varphi$ is $g(M_a\hat\varphi)$. By \eqref{e:radonslice} $M_a\hat\varphi(\omega)$ is the value of the Fourier transform of $x_+^{a+n-1}$ at $R\varphi(\omega,\cdot)$. If $a\notin\{-n,-n-1,\dots\}$, then this Fourier transform is $\Gamma(a+n)\,e^{-i\pi(a+n)/2}(t-i0)^{-a-n}$ by Theorem~\ref{t:boundarypowers}(c). For $a=-n-j$ it is $\frac{(-it)^j}{j!}\bigl(H_j-\gamma-\log|t|-\frac{i\pi}2\operatorname{sgn}t\bigr)$ by Corollary~\ref{c:finiteparttransforms}. This gives the two formulas. If we replace $\xi$ by $s\xi$ in the second one, then we get the factor $s^j$ and the additional term $-s^jQ(\xi)\log s$. So the sum of the Fourier transform and $Q(\xi)\log|\xi|$ is homogeneous of degree $j$. If $u$ is smooth, then the Fourier transform is smooth on $\dot{\mathbb R}^n$ by the proof of (a). If $\dot u$ is homogeneous, then $g(\omega^\alpha)=0$ for $|\alpha|=j$ by Theorem~\ref{t:homogeneousextension}(c), and $Q=0$.
\end{proof}

If $a$ is an integer and $u$ has the parity $u(\check\varphi)=(-1)^{a+n-1}u(\varphi)$, then we may replace the distribution $x_+^{a+n-1}$ in $M_a$ by $\frac12x^{a+n-1}$, which has the same parity. This gives simpler formulas. For $l=a+n-1\ge0$ and for $a=-n-j\le-n$ the Fourier transform of $\dot u$ is
\begin{equation}\label{e:paritytransform}
\pi\,i^{\,l}\int g(\omega)\,\delta^{(l)}(\langle\omega,\xi\rangle)\,d\omega\quad\text{and}\quad\frac{\pi\,(-i)^{j+1}}{2\,j!}\int g(\omega)\,\langle\omega,\xi\rangle^j\operatorname{sgn}\langle\omega,\xi\rangle\,d\omega .
\end{equation}

\begin{example}\label{x:quarterturn}\tagat{0EN0}\nobreak 
Let $n=2$, and let $u$ be homogeneous of degree $-1$ and even. Then $l=0$, and $\hat u$ is $\pi$ times the integral of $g(\omega)\,\delta(\langle\omega,\xi\rangle)$. The value of $\delta(\langle\omega,\cdot\rangle)$ at $\varphi$ is the integral of $\varphi$ over the line $\mathbb RJ\omega$, where $J$ is the rotation by the angle $\frac\pi2$. This is $M_{-1}\varphi(J\omega)+M_{-1}\varphi(-J\omega)$. So
\[
\hat u=2\pi\,u\circ J .
\]
For example, the Fourier transform of $|x_1|/|x|^2$ is $2\pi|\xi_2|/|\xi|^2$, and the function $(x_1^4+x_2^4)^{-1/4}$ is an eigenfunction of the Fourier transformation with the eigenvalue $2\pi$.
\end{example}

\begin{example}[Plane waves and Radon's inversion formula]\label{x:planewaves}\tagat{0K37}\index{Radon's inversion formula}\nobreak 
The constant function $u=1$ is homogeneous of degree $0$ with the angular part $1$, and $\hat u=(2\pi)^n\delta$. So Theorem~\ref{t:homogeneoustransform}(b) gives a decomposition of the point mass into plane waves:
\begin{equation}\label{e:planewaves}
\delta(x)=\frac{(n-1)!}{(2\pi i)^n}\int_S(\langle\omega,x\rangle-i0)^{-n}\,d\sigma(\omega) .
\end{equation}
By Theorem~\ref{t:boundarypowers}(a) $(t-i0)^{-n}$ is $t^{-n}+i\pi\,\frac{(-1)^{n-1}}{(n-1)!}\,\delta^{(n-1)}(t)$. The odd one of these two distributions contributes nothing to the integral over $S$. We apply the formula to $y\mapsto\varphi(x+y)$ and get for $\varphi\in\mathcal S(\mathbb R^n)$
\begin{gather*}
\varphi(x)=\frac{(-1)^{(n-1)/2}}{2\,(2\pi)^{n-1}}\int_S(\partial_t^{n-1}R\varphi)(\omega,\langle\omega,x\rangle)\,d\sigma(\omega)\qquad(n\text{ odd}),\\
\varphi(x)=\frac{(-1)^{n/2}(n-1)!}{(2\pi)^n}\int_S\operatorname*{f.p.}_{\eps\to0}\int_{|t|>\eps}\frac{R\varphi(\omega,t+\langle\omega,x\rangle)}{t^n}\,dt\,d\sigma(\omega)\quad(n\text{ even}).
\end{gather*}
So $\varphi$ is determined by its integrals over all hyperplanes. If $n$ is odd, then $\varphi(x)$ depends only on the integrals over the hyperplanes near $x$.
\end{example}

\subsection*{Degree $-n$ and degree $0$}

\begin{theorem}\label{t:degreezero}\tagat{0K38}\index{Calderon and Zygmund, theorem of@Calderón and Zygmund, theorem of}\nobreak 
\begin{enumerate}
\item[(a)] Let $\Omega\in L^1(S)$ with $\int_S\Omega\,d\sigma=0$, and let $K=(\Omega(x/|x|)\,|x|^{-n})^{\textstyle\cdot}$ be the principal value. If $\Omega$ is odd or $\Omega\in L^q(S)$ for some $q>1$, then $\hat K$ is the bounded function
\[
m(\xi)=-\int_S\Omega(\omega)\Bigl(\log|\langle\omega,\xi\rangle|+\frac{i\pi}2\operatorname{sgn}\langle\omega,\xi\rangle\Bigr)d\sigma(\omega)\qquad(\xi\ne0),
\]
and $\|K*\varphi\|_{L^2}\le\sup|m|\,\|\varphi\|_{L^2}$ for all $\varphi\in\mathcal S(\mathbb R^n)$.
\item[(b)] The Fourier transforms of the distributions $c\,\delta+K$ with $c\in\mathbb C$, $\Omega\in C^\infty(S)$ and $\int_S\Omega\,d\sigma=0$ are exactly the functions that are homogeneous of degree $0$ and smooth on $\dot{\mathbb R}^n$. The number $c$ is the mean value of this function on $S$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) For $|\xi|=1$ the integral of $|\log|\langle\omega,\xi\rangle||^{q'}$ over $S$ is finite and does not depend on $\xi$. So for $\Omega\in L^q(S)$ the integral converges absolutely and is bounded. It does not change if we multiply $\xi$ by a positive number, because the integral of $\Omega$ is $0$. For odd $\Omega\in L^1(S)$ the integral with the logarithm converges absolutely for almost all $\xi$ and is $0$, and $|m|\le\frac\pi2\|\Omega\|_{L^1}$. By Fubini's theorem $m$ is the function in Theorem~\ref{t:homogeneoustransform}(c). The Fourier transform of $K*\varphi$ is $m\hat\varphi$; for $\varphi\in\mathcal S(\mathbb R^n)$ this follows from $(K*\varphi)(x)=K(\varphi(x-\,\cdot\,))=(2\pi)^{-n}\int e^{i\langle x,\xi\rangle}m(\xi)\hat\varphi(\xi)\,d\xi$. So the last statement follows from Plancherel's theorem.

(b) By Theorem~\ref{t:homogeneoustransform} the Fourier transform of $c\,\delta+K$ is homogeneous of degree $0$ and smooth on $\dot{\mathbb R}^n$. It is a function, because a distribution with support $\{0\}$ is not homogeneous of degree $0$. Conversely, let $h$ be homogeneous of degree $0$ and smooth on $\dot{\mathbb R}^n$. Its inverse Fourier transform is homogeneous of degree $-n$ and smooth on $\dot{\mathbb R}^n$, and by Theorem~\ref{t:homogeneousextension}(c) it is $c\,\delta+K$. The integral of $m$ over $S$ is $-\int_S\Omega(\omega)\,C\,d\sigma(\omega)=0$, where $C$ is the integral of $\log|\langle\omega,\xi\rangle|+\frac{i\pi}2\operatorname{sgn}\langle\omega,\xi\rangle$ over $\xi\in S$, which does not depend on $\omega$.
\end{proof}

For even $\Omega\in L^1(S)$ the function $m$ can be unbounded. Theorem~\ref{t:degreezero} is the case $p=2$ of the theory of singular integrals.

\subsection*{Powers of $|x|$ and harmonic polynomials}

Let $\mathcal H_k$ be the space of the harmonic polynomials on $\mathbb R^n$ that are homogeneous of degree $k$.

\begin{theorem}\label{t:harmonicpowers}\tagat{02Q8}\nobreak 
Let $P\in\mathcal H_k$. For $\operatorname{Re}a>-n-k$ let
\[
K_a^P(x)=\frac{P(x)\,|x|^a}{\Gamma\bigl(\frac{a+n}2+k\bigr)} .
\]
These distributions extend to an entire function of $a$ with values in $\mathcal S'(\mathbb R^n)$. For all $a\in\mathbb C$ and $j=0,1,2,\dots$ we have
\begin{gather}\label{e:harmonicpowers}
\widehat{K_a^P}=(-i)^k\,\pi^{n/2}\,2^{a+n+k}\,K^P_{-n-2k-a} ,\\
\label{e:harmonicpoles}
K^P_{-n-2k-2j}=\frac{(-1)^{j+k}\,\pi^{n/2}}{2^{k+2j}\,\Gamma\bigl(j+k+\frac n2\bigr)}\,P(\partial)\Delta^j\delta .
\end{gather}
\end{theorem}

\begin{proof}
The function $P(x)|x|^a$ is homogeneous of degree $a+k$, and its angular part is $P$. By the proof of Theorem~\ref{t:homogeneousextension}(d) its analytic continuation has at most simple poles, where $a+k=-n-i$ with $i=0,1,\dots$, and the residues contain only the integrals of $P(\omega)\omega^\alpha$ over $S$ with $|\alpha|=i$. By Lemma~\ref{l:harmonicdecomposition} the polynomial $\omega^\alpha$ is on $S$ a sum of harmonic polynomials of the degrees $i,i-2,\dots$, and polynomials in $\mathcal H_k$ and $\mathcal H_l$ with $k\ne l$ are orthogonal in $L^2(S)$. So there are poles only for $i=k+2j$ with $j=0,1,\dots$, that is, for $a=-n-2k-2j$. The factor $\Gamma\bigl(\frac{a+n}2+k\bigr)$ has simple poles at these points and no zeros. So the quotient is an entire function.

By analytic continuation it is enough to prove \eqref{e:harmonicpowers} for $-n-k<\operatorname{Re}a<-k$. In this strip
\[
\Gamma\bigl(-\tfrac a2\bigr)\,P(x)\,|x|^a=\int_0^\infty t^{-a/2-1}\,P(x)\,e^{-t|x|^2}\,dt .
\]
The Fourier transform of $P(x)\,e^{-t|x|^2}$ is $(-i)^k(\pi/t)^{n/2}(2t)^{-k}P(\xi)\,e^{-|\xi|^2/(4t)}$, by the proof of Theorem~\ref{t:heckebochner}. So the Fourier transform of the left-hand side is
\begin{align*}
(-i)^k\,\pi^{n/2}\,2^{-k}&\,P(\xi)\int_0^\infty t^{-(a+n)/2-k-1}\,e^{-|\xi|^2/(4t)}\,dt\\
&=(-i)^k\,\pi^{n/2}\,2^{a+n+k}\,\Gamma\bigl(\tfrac{a+n}2+k\bigr)\,P(\xi)\,|\xi|^{-n-2k-a} .
\end{align*}
Both integrals converge absolutely when we multiply by a function in $\mathcal S(\mathbb R^n)$ and integrate, because $P(x)|x|^a$ and $P(\xi)|\xi|^{-n-2k-a}$ are locally integrable. This is \eqref{e:harmonicpowers}, because $\frac{b+n}2+k=-\frac a2$ for $b=-n-2k-a$. For $a=-n-2k-2j$ the right-hand side of \eqref{e:harmonicpowers} is
\[
(-i)^k\,\pi^{n/2}\,2^{-k-2j}\,\frac{P(\xi)\,|\xi|^{2j}}{\Gamma\bigl(j+k+\frac n2\bigr)} ,
\]
and the Fourier transform of $P(\partial)\Delta^j\delta$ is $i^k(-1)^jP(\xi)|\xi|^{2j}$.
\end{proof}

For $P=1$ the theorem says that the Fourier transform of $|x|^a$ is
\begin{equation}\label{e:radialtransform}
\pi^{n/2}\,2^{a+n}\,\frac{\Gamma\bigl(\frac{a+n}2\bigr)}{\Gamma\bigl(-\frac a2\bigr)}\,|\xi|^{-n-a}\qquad(a\ne-n-2j,\ a\ne2j,\ j=0,1,\dots).
\end{equation}

\begin{example}\label{x:riesztransforms}\tagat{0EPV}\nobreak 
(1) Let $P(x)=x_i$ and $a=-n-1$, and let $c_n$ be the number $\Gamma\bigl(\frac{n+1}2\bigr)\,\pi^{-(n+1)/2}$. Theorem~\ref{t:harmonicpowers} says that the Fourier transform of the principal value of $c_n\,x_i/|x|^{n+1}$ is $-i\xi_i/|\xi|$. The convolution with this principal value is called a \emph{Riesz transformation}\index{Riesz transformations}. For $n=1$ it is the Hilbert transformation, the convolution with the principal value of $1/(\pi x)$. Let $\mathcal R_i$ be the operator on $L^2(\mathbb R^n)$ with the multiplier $-i\xi_i/|\xi|$. Then $\partial_i\partial_j\varphi=-\mathcal R_i\mathcal R_j\Delta\varphi$ for $\varphi\in\mathcal S(\mathbb R^n)$, and hence $\|\partial_i\partial_j\varphi\|_{L^2}\le\|\Delta\varphi\|_{L^2}$.

(2) For $n=2$, $P=\bar z^N$ and $a=-2N$ we get the Fourier transform of $(z^{-N})^{\textstyle\cdot}$ in Example~\ref{x:pointsources}(2). With $\zeta=\xi_1+i\xi_2$ it is
\[
\frac{(-i)^N\,2^{2-N}\,\pi}{(N-1)!}\,\frac{\bar\zeta^{N-1}}\zeta .
\]
\end{example}

\begin{corollary}\label{c:rotationinvariant}\tagat{0K39}\nobreak 
Let $n\ge2$. A homogeneous distribution of degree $a$ on $\mathbb R^n$ that is invariant under all rotations is a multiple of $K_a^1$.
\end{corollary}

\begin{proof}
The angular part $g$ is invariant under rotations. So $g(\psi)$ does not change if we replace $\psi$ by its mean value over all rotations, which is the mean value of $\psi$ on $S$. Hence $g=c\sigma$. If $a\notin\{-n,-n-1,\dots\}$, then $u=c\,|x|^a$. Let $a=-n-j$. If $j$ is odd, then $u=c\,(|x|^a)^{\textstyle\cdot}+Q(\partial)\delta$ with a homogeneous polynomial $Q$ of degree $j$ that is invariant under rotations. It is constant on $S$ and odd, and hence $Q=0$. If $j$ is even, then $c=0$ by Theorem~\ref{t:homogeneousextension}(c), because $\int_S|\omega|^jd\sigma\ne0$. So $u=Q(\partial)\delta$, where $Q$ is constant on $S$. Hence $Q(x)=c'|x|^j$, and $u=c'\Delta^{j/2}\delta$. By \eqref{e:harmonicpoles} this is a multiple of $K_a^1$.
\end{proof}

\begin{example}\label{x:fokkerplanck}\tagat{0403}\nobreak 
We look for the tempered solutions of the equation $\Delta u+\sum_j\partial_j(x_ju)=0$. The Fourier transform of $\partial_j(x_ju)$ is $-\xi_j\partial_j\hat u$. So the equation says $\theta\hat u=-|\xi|^2\hat u$, that is, $\theta\bigl(e^{|\xi|^2/2}\hat u\bigr)=0$. Therefore the solutions are the distributions with $\hat u=e^{-|\xi|^2/2}h$, where $h$ is homogeneous of degree $0$. If $g$ is the angular part of $h$, then
\[
u(x)=(2\pi)^{-n}\int g(\omega)\,F(\langle\omega,x\rangle)\,d\omega,\qquad F(s)=\int_0^\infty r^{n-1}e^{-r^2/2+irs}\,dr .
\]
So all tempered solutions are smooth functions, and they correspond to the distributions on $S$. If $u$ is integrable, then $\hat u$ is continuous. Then $h$ is continuous at $0$ and hence constant, and $u$ is a multiple of $e^{-|x|^2/2}$.
\end{example}

\subsection*{Notes}

Theorem~\ref{t:homogeneousextension}(a)--(c), the remark on the parity and Corollary~\ref{c:pointsource} are in \cite[Theorems~3.2.3--3.2.5]{HorI}. Theorem~\ref{t:homogeneoustransform}(a) and the terms $h$ and $Q$ in Theorem~\ref{t:homogeneoustransform}(c) are in \cite[Section~7.1]{HorI}. There a function on $\dot{\mathbb R}^n$ takes the place of the angular part, and the point masses in Theorem~\ref{t:homogeneousextension}(d) are computed only for $a=1-n$. The proof of Theorem~\ref{t:angularpart} is taken from the same place. With distributions on the sphere as angular parts all homogeneous distributions on $\mathbb R^n$ are described in \cite[Theorem~3.1.1]{Lem72}. For smooth $u$ and integers $a$ Theorem~\ref{t:homogeneousextension}(d) is \cite[Proposition~3.4]{YaEs14}. That every extension in Proposition~\ref{p:homogeneousorder} has at least the order $k$ is \cite[Exercise~3.2.4]{HorI}. Vogt \cite{Vog18} proved that every polynomial $P\ne0$ in the operators $x_1\partial_1,\dots,x_n\partial_n$ maps $\mathcal S'(\mathbb R^n)$ onto itself; for tempered $f$ this contains Theorem~\ref{t:euler}. The Fourier transforms of $|x|^a$ and many related distributions are in \cite{SchTD} and \cite{GeSh58}, and homogeneous distributions with their angular parts are studied in \cite{GeSh58}. The decomposition \eqref{e:planewaves} is the starting point of the method of plane waves for differential equations with constant coefficients \cite{Joh55}. Radon \cite{Rad17} found the inversion formula for $n=2$. For $n\ge3$ he reduced the problem to an integral equation of Abel's type \cite[\S\,7]{Rad17}, and Mader \cite{Mad27} gave formulas like those in Example~\ref{x:planewaves} for all $n$. The tempered solutions in Example~\ref{x:fokkerplanck} are described in \cite[Exercise~7.1.26]{HorI}. Solutions of the form $\hat u=|\xi|^be^{-|\xi|^2/2}$ of the equations $\Delta u+\sum_j\partial_j(x_ju)=\lambda u$ are used in \cite[Appendix~A]{GaWa02}. For the kernels $K$ in Theorem~\ref{t:degreezero} Calder\'on and Zygmund \cite{CaZy52,CaZy56} proved that the convolution with $K$ is bounded in $L^p$ for $1<p<\infty$. For Theorem~\ref{t:harmonicpowers} see also \cite{Boc51}.

\section{Quadratic forms and the wave operator}\label{s:quadratic}

If $Q$ is a real quadratic form, then the powers $Q^a$ are not only singular at the origin, but on the whole cone $Q=0$. We define them as limits of powers of complex quadratic forms, for which the origin is the only singular point. This gives their poles, their Fourier transforms and fundamental solutions for all operators $\sum b_{ij}\partial_i\partial_j$ with a real invertible matrix. For the wave operator we then study the powers with support in the cone of the future, the distributions of M.~Riesz. They contain the fundamental solution that describes the propagation of waves, and they show in which dimensions waves propagate sharply.

\subsection*{Complex quadratic forms}

As in \hyperref[s:tempered]{Section~5.2} let $\mathcal A$ be the set of the symmetric complex $n\times n$-matrices $A$ with $\det A\ne0$ for which $\operatorname{Re}A$ is positive semidefinite, and $\mathcal A_+$ the subset where $\operatorname{Re}A$ is positive definite. If $A\in\mathcal A$, then $A^{-1}\in\mathcal A$. For $z\ne0$ with $\operatorname{Re}z\ge0$ let $z^a=e^{a\log z}$ with $|\operatorname{Im}\log z|\le\frac\pi2$. For a symmetric matrix $B=(b_{ij})$ let $B(\partial)=\sum b_{ij}\partial_i\partial_j$.

\begin{theorem}\label{t:quadraticpowers}\tagat{02Q6}\nobreak 
For $A\in\mathcal A_+$ and $\operatorname{Re}a>-\frac n2$ let
\[
K_a^A(x)=\frac{\langle Ax,x\rangle^a}{\Gamma\bigl(a+\frac n2\bigr)} .
\]
\begin{enumerate}
\item[(a)] There are unique distributions $K_a^A\in\mathcal S'(\mathbb R^n)$ for all $a\in\mathbb C$ and $A\in\mathcal A$ that extend this definition and for which $K_a^A(\varphi)$ is an entire function of $a$ and a continuous function of $(a,A)\in\mathbb C\times\mathcal A$ for every $\varphi\in\mathcal S(\mathbb R^n)$. For $\operatorname{Re}a>0$ and $A\in\mathcal A$ they are the functions given by the same formula, with $0^a=0$. For $A\in\mathcal A_+$ the number $K_a^A(\varphi)$ is also a holomorphic function of the entries of $A$.
\item[(b)] $\langle Ax,x\rangle K_a^A=(a+\frac n2)\,K_{a+1}^A$ and $A^{-1}(\partial)K_{a+1}^A=4(a+1)\,K_a^A$.
\item[(c)] The Fourier transform of $K_a^A$ is $\pi^{n/2}\,2^{2a+n}\,(\det A)^{-1/2}\,K^{A^{-1}}_{-a-n/2}$, with the root in Theorem~\ref{t:gaussians}.
\item[(d)] For $j=0,1,2,\dots$ we have
\[
K^A_{-n/2-j}=\frac{(-1)^j\,\pi^{n/2}}{4^j\,\Gamma\bigl(j+\frac n2\bigr)}\,(\det A)^{-1/2}\,A^{-1}(\partial)^j\,\delta .
\]
\end{enumerate}
\end{theorem}

\begin{proof}
First let $A\in\mathcal A_+$. The function $\langle Ax,x\rangle^a$ is smooth on $\mathbb R^n\setminus\{0\}$, even and homogeneous of degree $2a$, and its angular part is a holomorphic function of $a$. So the proof of Theorem~\ref{t:homogeneousextension}(d) shows that its analytic continuation has at most simple poles, where $2a=-n-i$ with $i=0,1,\dots$, and that for odd $i$ the residue is $0$, because the function is even. The factor $\Gamma(a+\frac n2)$ has poles at the other points and no zeros. So $K_a^A$ extends to an entire function of $a$. The first formula in (b) is clear. For $q(x)=\langle Ax,x\rangle$ we have $\partial_jq=2(Ax)_j$ and
\begin{equation}\label{e:dualoperator}
A^{-1}(\partial)\,q^{a+1}=2(a+1)\sum_i\partial_i(x_iq^a)=4(a+1)\bigl(a+\tfrac n2\bigr)\,q^a .
\end{equation}
For large $\operatorname{Re}a$ this is true on $\mathbb R^n$, and the second formula in (b) follows by analytic continuation.

Let $k\in\mathbb N$ and $\operatorname{Re}a>-k$, $a\notin\{-1,\dots,-k\}$. By (b)
\begin{equation}\label{e:quadraticcontinuation}
K_a^A(\varphi)=\frac{K_{a+k}^A\bigl(A^{-1}(\partial)^k\varphi\bigr)}{4^k(a+1)(a+2)\cdots(a+k)} .
\end{equation}
For $\operatorname{Re}b>0$ the function $z^b$ is continuous on the closed half-plane $\operatorname{Re}z\ge0$ and bounded by a constant times $(1+|z|)^{\operatorname{Re}b}$. So the formula for $K_b^A(\varphi)$ defines a continuous function of $(b,A)$ for $\operatorname{Re}b>0$ and $A\in\mathcal A$, by dominated convergence. Therefore the right-hand side of \eqref{e:quadraticcontinuation} is defined and continuous for all $A\in\mathcal A$. If $A\in\mathcal A_+$ converges to $A_0\in\mathcal A$, then the functions $a\mapsto K_a^A(\varphi)$ converge uniformly on every compact set that contains none of the points $-1,-2,\dots$. By the maximum principle they also converge uniformly on small discs around these points. The limits are entire functions of $a$, and they are at most a norm of $\varphi$ in $\mathcal S(\mathbb R^n)$. Now the same argument with $A\in\mathcal A$ in the place of $A\in\mathcal A_+$ shows that $K_a^A(\varphi)$ is continuous on $\mathbb C\times\mathcal A$. This proves the existence in (a), and (b) follows for all $A\in\mathcal A$. The distributions are unique, because $\mathcal A_+$ is dense in $\mathcal A$. The last statement in (a) is clear for $\operatorname{Re}a>-\frac n2$. By \eqref{e:quadraticcontinuation} it is true for all $a\notin\{-1,-2,\dots\}$, and by Cauchy's integral formula for the variable $a$ also at these points.

By analytic continuation and continuity it is enough to prove (c) for $A\in\mathcal A_+$ and $-\frac n2<\operatorname{Re}a<0$. Then
\[
\Gamma(-a)\,\langle Ax,x\rangle^a=\int_0^\infty t^{-a-1}\,e^{-t\langle Ax,x\rangle}\,dt .
\]
Let $w=\langle A^{-1}\xi,\xi\rangle$. By Theorem~\ref{t:gaussians} the Fourier transform of the function $e^{-t\langle Ax,x\rangle}$ is $(\pi/t)^{n/2}(\det A)^{-1/2}e^{-w/(4t)}$, and
\[
\int_0^\infty t^{-a-1-n/2}\,e^{-w/(4t)}\,dt=\Gamma\bigl(a+\tfrac n2\bigr)\,\Bigl(\frac w4\Bigr)^{-a-n/2} .
\]
This gives (c), because all integrals converge absolutely after multiplication by a function in $\mathcal S(\mathbb R^n)$. For $a=-\frac n2-j$ the transform is
\[
\pi^{n/2}\,4^{-j}\,(\det A)^{-1/2}\,\frac{\langle A^{-1}\xi,\xi\rangle^j}{\Gamma\bigl(j+\frac n2\bigr)} .
\]
The Fourier transform of $A^{-1}(\partial)^j\delta$ is $(-1)^j\langle A^{-1}\xi,\xi\rangle^j$. This proves (d).
\end{proof}

\subsection*{Real quadratic forms}

Now let $A$ be a real symmetric matrix with $\det A\ne0$. Let $p$ be the number of its positive and $q$ the number of its negative eigenvalues, and let
\[
Q(x)=\langle Ax,x\rangle,\qquad Q^*(\xi)=\langle A^{-1}\xi,\xi\rangle,\qquad D=|\det A| .
\]
For $\eps>0$ the numbers $Q(x)\pm i\eps|x|^2$ with $x\ne0$ are not real. We define their powers with arguments in $(-\pi,\pi)$. These are smooth homogeneous functions for $x\ne0$, and for $\operatorname{Re}a\le-\frac n2$ we extend them to $\mathbb R^n$ by analytic continuation in $a$.

\begin{theorem}\label{t:realquadratic}\tagat{02VD}\nobreak 
Let $a\in\mathbb C\setminus\{-\frac n2,-\frac n2-1,\dots\}$. The limits
\[
(Q\pm i0)^a=\lim_{\eps\to0}\,(Q(x)\pm i\eps|x|^2)^a\qquad(\eps>0)
\]
exist in $\mathcal S'(\mathbb R^n)$. They are homogeneous of degree $2a$ and holomorphic functions of $a$.
\begin{enumerate}
\item[(a)] We have $Q\cdot(Q\pm i0)^a=(Q\pm i0)^{a+1}$ and
\[
Q^*(\partial)\,(Q\pm i0)^{a+1}=4(a+1)\bigl(a+\tfrac n2\bigr)\,(Q\pm i0)^a .
\]
\item[(b)] If in addition $a\notin\{0,1,2,\dots\}$, then $(Q\pm i0)^a$ has the Fourier transform
\[
\pi^{n/2}\,2^{2a+n}\,e^{\mp i\pi q/2}\,D^{-1/2}\,\frac{\Gamma\bigl(a+\frac n2\bigr)}{\Gamma(-a)}\,(Q^*\mp i0)^{-a-n/2} .
\]
\item[(c)] The poles at $a=-\frac n2-j$, $j=0,1,\dots$, are simple, with the residues
\[
\frac{\pi^{n/2}\,e^{\mp i\pi q/2}}{4^j\,j!\,\Gamma\bigl(j+\frac n2\bigr)}\,D^{-1/2}\,Q^*(\partial)^j\,\delta .
\]
\end{enumerate}
\end{theorem}

\begin{proof}
For $A_\eps=\eps\mp iA$ we have $Q(x)\pm i\eps|x|^2=\pm i\langle A_\eps x,x\rangle$, and hence $(Q\pm i\eps|x|^2)^a=e^{\pm i\pi a/2}\langle A_\eps x,x\rangle^a$. So by Theorem~\ref{t:quadraticpowers} the limit exists and is
\begin{equation}\label{e:boundaryquadratic}
(Q\pm i0)^a=e^{\pm i\pi a/2}\,\Gamma\bigl(a+\tfrac n2\bigr)\,K_a^{\mp iA} .
\end{equation}
This gives (a). Theorem~\ref{t:gaussians} says that $(\det(\mp iA))^{-1/2}=D^{-1/2}e^{\pm i\pi(n-2q)/4}$. The inverse matrix of $\mp iA$ is $\pm iA^{-1}$, and \eqref{e:boundaryquadratic} for $Q^*$ is $K_b^{\pm iA^{-1}}=e^{\pm i\pi b/2}(Q^*\mp i0)^b/\Gamma(b+\frac n2)$. For $b=-a-\frac n2$ the product of the three phases is $e^{\mp i\pi q/2}$. So (b) follows from Theorem~\ref{t:quadraticpowers}(c). For (c) we use Theorem~\ref{t:quadraticpowers}(d) and the residue $(-1)^j/j!$ of $\Gamma(a+\frac n2)$. The operator $(\pm iA^{-1})(\partial)^j$ is $(\pm i)^jQ^*(\partial)^j$, and for $a=-\frac n2-j$ the product of $(\pm i)^j$ with the other two phases is again $e^{\mp i\pi q/2}$.
\end{proof}

\begin{corollary}\label{c:quadraticfundamental}\tagat{0K3A}\nobreak 
For $n\ge3$ the distributions
\[
E_\pm=-\frac{\Gamma\bigl(\frac n2-1\bigr)}{4\pi^{n/2}}\,e^{\pm i\pi q/2}\,D^{1/2}\,(Q\pm i0)^{1-n/2}
\]
are fundamental solutions of $Q^*(\partial)$. For $n=2$ this is true for $E_\pm=\frac1{4\pi}\,e^{\pm i\pi q/2}D^{1/2}\log(Q\pm i0)$, where $\log(Q\pm i0)$ is the function $\log|Q|$ for $Q>0$ and $\log|Q|\pm i\pi$ for $Q<0$.
\end{corollary}

\begin{proof}
Let $a\to-\frac n2$ in the second formula of Theorem~\ref{t:realquadratic}(a). For $n\ge3$ the limit of the right-hand side is $4(1-\frac n2)$ times the residue at $-\frac n2$. For $n=2$ we differentiate the formula with respect to $a$ at $a=-1$. On the left-hand side we get $Q^*(\partial)\log(Q\pm i0)$. The derivative of $4(a+1)^2(Q\pm i0)^a$ at this point is $4$ times the residue.
\end{proof}

\subsection*{One-sided powers and the cone}

For $\operatorname{Re}a>0$ let $\chi_+^a(Q)$ be the function that is $Q^a/\Gamma(a+1)$ for $Q>0$ and $0$ elsewhere, and let $\chi_-^a(Q)=\chi_+^a(-Q)$. Then
\begin{equation}\label{e:onesidedsum}
(Q\pm i0)^a=\Gamma(a+1)\bigl(\chi_+^a(Q)+e^{\pm i\pi a}\chi_-^a(Q)\bigr) .
\end{equation}
Since $\Gamma(a+1)\Gamma(-a)=-\pi/\sin\pi a$, it follows that
\begin{equation}\label{e:onesided}
\begin{aligned}
\chi_+^a(Q)&=\tfrac i{2\pi}\,\Gamma(-a)\bigl(e^{i\pi a}(Q-i0)^a-e^{-i\pi a}(Q+i0)^a\bigr),\\
\chi_-^a(Q)&=\tfrac i{2\pi}\,\Gamma(-a)\bigl((Q+i0)^a-(Q-i0)^a\bigr) .
\end{aligned}
\end{equation}
So $\chi_\pm^a(Q)$ extends to a holomorphic function of $a\in\mathbb C\setminus\{-\frac n2,-\frac n2-1,\dots\}$. The poles of $\Gamma(-a)$ at $0,1,2,\dots$ do not matter, because the differences are $0$ there. If $k$ is a positive integer with $k<\frac n2$, then $\chi_+^{-k}(Q)=(-1)^{k-1}\chi_-^{-k}(Q)$. As on the line we write
\begin{equation}\label{e:conedelta}
\delta^{(k-1)}(Q)=\chi_+^{-k}(Q),\qquad Q^{-k}=\tfrac12\bigl((Q+i0)^{-k}+(Q-i0)^{-k}\bigr) .
\end{equation}

\begin{proposition}\label{p:onesidedpowers}\tagat{0K3B}\nobreak 
The distributions $\chi_\pm^a(Q)$ have the following properties.
\begin{enumerate}
\item[(a)] We have $Q^*(\partial)\chi_\pm^{a+1}(Q)=\pm4(a+\frac n2)\,\chi_\pm^a(Q)$ and
\[
\begin{aligned}
Q^*(\partial)\,\chi_+^{1-n/2}(Q)&=4\pi^{n/2-1}\sin\tfrac{\pi p}2\;D^{-1/2}\,\delta,\\
Q^*(\partial)\,\chi_-^{1-n/2}(Q)&=-4\pi^{n/2-1}\sin\tfrac{\pi q}2\;D^{-1/2}\,\delta .
\end{aligned}
\]
\item[(b)] Let $a\notin\{0,1,2,\dots\}$, $a+\frac n2\notin\mathbb Z$ and $b=-a-\frac n2$. The Fourier transform of $\chi_+^a(Q)$ is
\[
\frac{\pi^{n/2}\,2^{2a+n}\,D^{-1/2}}{\sin\pi(a+\frac n2)}\Bigl(\sin\frac{\pi p}2\;\chi_-^b(Q^*)-\sin\pi\bigl(a+\tfrac q2\bigr)\;\chi_+^b(Q^*)\Bigr) .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The first formula follows from \eqref{e:dualoperator} by analytic continuation. We let $a$ tend to $-\frac n2$ and get $\pm4$ times the residue of $\chi_\pm^a(Q)$. By Theorem~\ref{t:realquadratic}(c) the residue of $\chi_+^a(Q)$ is
\[
\frac i{2\pi}\,\pi^{n/2}\bigl(e^{-i\pi p/2}-e^{i\pi p/2}\bigr)D^{-1/2}\,\delta=\pi^{n/2-1}\sin\tfrac{\pi p}2\;D^{-1/2}\,\delta .
\]
For $\chi_-^a(Q)=\chi_+^a(-Q)$ the numbers $p$ and $q$ are exchanged.

(b) Let $c=\pi^{n/2}2^{2a+n}D^{-1/2}$. By Theorem~\ref{t:realquadratic}(b) we get
\[
\frac{ic}{2\pi}\,\Gamma\bigl(a+\tfrac n2\bigr)\Bigl(e^{i\pi(a+q/2)}(Q^*+i0)^b-e^{-i\pi(a+q/2)}(Q^*-i0)^b\Bigr) .
\]
We insert \eqref{e:onesidedsum} for $Q^*$ and $b$, and we use $\Gamma(a+\frac n2)\,\Gamma(b+1)=\pi/\sin\pi(a+\frac n2)$. The coefficient of $\chi_+^b(Q^*)$ is $-c\sin\pi(a+\frac q2)/\sin\pi(a+\frac n2)$. The coefficient of $\chi_-^b(Q^*)$ has $a+b+\frac q2=-\frac p2$ in the place of $a+\frac q2$.
\end{proof}

If $p$ is odd, then a multiple of $\chi_+^{1-n/2}(Q)$ is a fundamental solution of $Q^*(\partial)$. For odd $n$ its support is the set $Q\ge0$. For even $n\ge4$ its support is only the cone $Q=0$, because $\chi_+^{1-n/2}(Q)=\delta^{(n/2-2)}(Q)$. If $p$ and $q$ are even and $n\ge4$, then the distributions $\chi_\pm^{1-n/2}(Q)$ are solutions of the equation $Q^*(\partial)u=0$. The fundamental solution $\frac12(E_++E_-)$ of Corollary~\ref{c:quadraticfundamental} is then a multiple of $Q^{1-n/2}$, and its support is $\mathbb R^n$.

\begin{proposition}\label{p:conemeasure}\tagat{02VF}\nobreak 
Let $n\ge3$.
\begin{enumerate}
\item[(a)] $\delta(Q)$ is a positive measure, namely the surface measure of $\{x\ne0:Q(x)=0\}$ divided by $|\nabla Q|$.
\item[(b)] Let $n$ be even and $l=\frac n2-1$. The Fourier transform of $\delta(Q)$ is
\[
2^{n-2}\,\pi^l\,D^{-1/2}\Bigl((l-1)!\,\sin\frac{\pi q}2\;(Q^*)^{-l}+(-1)^l\,\pi\cos\frac{\pi q}2\;\delta^{(l-1)}(Q^*)\Bigr) .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By \eqref{e:onesided} $\delta(Q)$ is the limit of the positive functions
\[
\frac i{2\pi}\Bigl(\frac1{Q+i\eps|x|^2}-\frac1{Q-i\eps|x|^2}\Bigr)=\frac1\pi\,\frac{\eps|x|^2}{Q^2+\eps^2|x|^4} .
\]
Near a point $x\ne0$ with $Q(x)=0$ we have $\nabla Q\ne0$, and we can use $t=Q(x)$ as a coordinate. The integral of $\frac1\pi\,\eps w\,(t^2+\eps^2w^2)^{-1}$ over $t\in\mathbb R$ is $1$ for every $w>0$. So the limit is on $\mathbb R^n\setminus\{0\}$ the integral over the surface $t=0$, with the density $1/|\nabla Q|$ with respect to the surface measure. This measure is homogeneous of degree $-2$. Since $n\ge3$, the mass of the unit ball is finite, and by Theorem~\ref{t:homogeneousextension}(b) the measure is the only homogeneous extension.

(b) By Theorem~\ref{t:realquadratic}(b) with $a=-1$ the Fourier transform is
\[
\frac i{2\pi}\,\pi^{n/2}\,2^{n-2}\,D^{-1/2}\,\Gamma\bigl(\tfrac n2-1\bigr)\Bigl(e^{-i\pi q/2}(Q^*-i0)^{-l}-e^{i\pi q/2}(Q^*+i0)^{-l}\Bigr) .
\]
By \eqref{e:onesided} and \eqref{e:conedelta}
\[
(Q^*\mp i0)^{-l}=(Q^*)^{-l}\pm i\pi\,\frac{(-1)^{l-1}}{(l-1)!}\,\delta^{(l-1)}(Q^*) .
\]
This gives the formula.
\end{proof}

So for even $n$ the Fourier transform of $\delta(Q)$ has its support in the cone $Q^*=0$ if $q$ is even, and it is a multiple of $(Q^*)^{-l}$ if $q$ is odd. For example, let $n=4$ and $D=1$. For $q=2$ the Fourier transform of $\delta(Q)$ is $4\pi^2\delta(Q^*)$. For $Q(x)=x_1^2-x_2^2-x_3^2-x_4^2$ it is $-4\pi/Q^*$. If $n$ is odd, then we can use Proposition~\ref{p:onesidedpowers}(b) with $a=-1$. For $p=2$ and $q=1$ the Fourier transform of $\delta(Q)$ is the function that is $2\pi(DQ^*)^{-1/2}$ for $Q^*>0$ and $0$ for $Q^*<0$.

\subsection*{The distributions of M. Riesz}

Let $n\ge2$. We write $x=(x_1,x')$ and
\[
L(x)=x_1^2-|x'|^2,\quad\Box=L(\partial)=\partial_1^2-\partial_2^2-\dots-\partial_n^2,\quad C=\{x:x_1\ge|x'|\} .
\]
As in Example~\ref{x:waveoperator} let $\Gamma=\{\eta:-\eta_1>|\eta'|\}$. This is the interior of the set of all $\eta$ with $\langle x,\eta\rangle\le0$ for all $x\in C$. The distance of $\eta\in\Gamma$ from the boundary of $\Gamma$ is $d(\eta)=(|\eta_1|-|\eta'|)/\sqrt2$. If $\zeta\in\mathbb C^n$ and $\eta=\operatorname{Im}\zeta\in\Gamma$, then
\begin{equation}\label{e:lorentzbound}
-L(\zeta)\notin(-\infty,0],\qquad|L(\zeta)|\ge L(\eta)\ge2d(\eta)^2 .
\end{equation}
The last inequality is clear. For the others we apply a linear map that preserves $L$ and $\Gamma$. So we may assume that $\eta=(-c,0,\dots,0)$. For $\zeta=\xi+i\eta$ we have
\[
-L(\zeta)=|\xi'|^2-(\xi_1-ic)^2=(|\xi'|-\xi_1+ic)(|\xi'|+\xi_1-ic) .
\]
The imaginary part of each factor has the absolute value $c$, and the imaginary part of the product is $2c\xi_1$. If this is $0$, then the product is $|\xi'|^2+c^2$. So we can define $(-L(\zeta))^{-s/2}$ for $s\in\mathbb C$ by the branch of the logarithm on $\mathbb C\setminus(-\infty,0]$ that is real on $(0,\infty)$. This is a holomorphic function of $\zeta$, and
\begin{equation}\label{e:lorentzgrowth}
|(-L(\zeta))^{-s/2}|\le e^{\pi|\operatorname{Im}s|/2}\,\max\bigl(|\zeta|^2,\tfrac12d(\eta)^{-2}\bigr)^{|\operatorname{Re}s|/2} .
\end{equation}

\begin{theorem}[M. Riesz]\label{t:rieszdistributions}\tagat{01F1}\index{Riesz distributions}\nobreak 
For $\operatorname{Re}s>n-2$ let $R_s$ be the function that is $L(x)^{(s-n)/2}/H_n(s)$ in the interior of $C$ and $0$ elsewhere, where
\[
H_n(s)=\pi^{(n-2)/2}\,2^{s-1}\,\Gamma\Bigl(\frac s2\Bigr)\,\Gamma\Bigl(\frac{s+2-n}2\Bigr) .
\]
\begin{enumerate}
\item[(a)] $R_s$ extends to an entire function of $s\in\mathbb C$ with values in $\mathcal S'(\mathbb R^n)$. The support of every $R_s$ is contained in $C$, and its Fourier--Laplace transform is $(-L(\zeta))^{-s/2}$ for $\operatorname{Im}\zeta\in\Gamma$.
\item[(b)] For all $s,s'\in\mathbb C$ and $k=0,1,2,\dots$ we have
\[
R_s*R_{s'}=R_{s+s'},\qquad\Box R_{s+2}=R_s,\qquad R_0=\delta,\qquad R_{-2k}=\Box^k\delta .
\]
\item[(c)] $R_s$ is homogeneous of degree $s-n$. If $\operatorname{Re}s>n+2k$ with an integer $k\ge0$, then $R_s\in C^k(\mathbb R^n)$. If the support of $\varphi\in C_c^\infty(\mathbb R^n)$ is contained in the half-space $x_1>0$, then
\[
R_s(\varphi)=\frac{\pi^{1-n/2}\,2^{1-s}}{\Gamma(\frac s2)}\,\chi_+^{(s-n)/2}(\Phi),\quad\Phi(\lambda)=\int\frac{\varphi\bigl(\sqrt{\lambda+|x'|^2},x'\bigr)}{2\sqrt{\lambda+|x'|^2}}\,dx' .
\]
\item[(d)] The support of $R_s$ is $\{0\}$ for $s\in\{0,-2,-4,\dots\}$, the boundary of $C$ for all other $s\in\{n-2,n-4,\dots\}$, and $C$ in all other cases.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $\operatorname{Re}s>n-2$. The integral of $L(x)^{(s-n)/2}$ over $|x'|<x_1$ with respect to $x'$ is
\[
x_1^{s-1}\,\sigma(S^{n-2})\int_0^1(1-r^2)^{(s-n)/2}r^{n-2}\,dr=x_1^{s-1}\,\pi^{(n-1)/2}\,\frac{\Gamma\bigl(\frac{s+2-n}2\bigr)}{\Gamma\bigl(\frac{s+1}2\bigr)} .
\]
So $R_s$ is locally integrable and tempered. We multiply by $e^{-cx_1}$ with $c>0$ and integrate over $x_1$. Since $\Gamma(s)=2^{s-1}\pi^{-1/2}\,\Gamma(\frac s2)\,\Gamma(\frac{s+1}2)$, the result is $H_n(s)\,c^{-s}$. Hence
\[
\int R_s(x)\,e^{\langle x,\eta\rangle}dx=L(\eta)^{-s/2}
\]
for $\eta=(-c,0,\dots,0)$. This is true for all $\eta\in\Gamma$, because there is a linear map with determinant $1$ that preserves $L$ and $C$ and whose transposed map takes $\eta$ to $(-L(\eta)^{1/2},0,\dots,0)$. The Fourier--Laplace transform of $R_s$ and $(-L(\zeta))^{-s/2}$ are holomorphic for $\operatorname{Im}\zeta\in\Gamma$, and they agree for $\zeta=i\eta$. So they are equal.

Now let $s\in\mathbb C$ be arbitrary. By \eqref{e:lorentzgrowth} and Theorem~\ref{t:conesupport} there is exactly one tempered distribution $R_s$ with support in $C$ whose Fourier--Laplace transform is $(-L(\zeta))^{-s/2}$. The Fourier--Laplace transform of $\Box u$ is $-L(\zeta)$ times that of $u$. So $\Box R_{s+2}=R_s$ for all $s$. Hence $R_s(\varphi)=R_{s+2k}(\Box^k\varphi)$, and the right-hand side is a holomorphic function of $s$ for $\operatorname{Re}s>n-2-2k$.

(b) The Fourier--Laplace transform of $\delta$ is $1$. So $R_0=\delta$ and $R_{-2k}=\Box^k\delta$. For $\operatorname{Re}s>n-2$ and $\operatorname{Re}s'>n-2$ the convolution $R_s*R_{s'}$ is a locally integrable function with support in $C$, and by Fubini's theorem its Fourier--Laplace transform is the product of the two transforms. So it is $R_{s+s'}$. For arbitrary $s$ and $s'$ we choose a large $k$. Then
\[
R_s*R_{s'}=\Box^kR_{s+2k}*\Box^kR_{s'+2k}=\Box^{2k}R_{s+s'+4k}=R_{s+s'} .
\]

(c) The degree is clear for $\operatorname{Re}s>n-2$ and follows for all $s$. If $\operatorname{Re}s>n+2k$, then $R_s$ is on $\dot{\mathbb R}^n$ a function in $C^k$, because $\lambda_+^{(s-n)/2}$ is in $C^k(\mathbb R)$. Its derivatives of order at most $k$ are homogeneous, and the real parts of their degrees are greater than $k$. So they converge to $0$ at the origin. For $\operatorname{Re}s>n-2$ the formula is the substitution $\lambda=x_1^2-|x'|^2$ in the integral, because $\Gamma(\frac{s+2-n}2)\,\chi_+^{(s-n)/2}$ is the function $\lambda_+^{(s-n)/2}$. The function $\Phi$ is in $C_c^\infty(\mathbb R)$, because $\varphi=0$ for $x_1$ near $0$. So both sides are entire functions of $s$, and the formula is true for all $s$.

(d) For $s=-2k$ we have $R_s=\Box^k\delta$. Let $s\notin\{0,-2,-4,\dots\}$. In the half-space $x_1>0$ we can use $\lambda=L(x)$ and $x'$ as coordinates. By (c) $R_s$ is there the product of $\chi_+^{(s-n)/2}(\lambda)$ with a smooth function that has no zeros. So its support is the set of all $x$ for which $L(x)$ is in the support of $\chi_+^{(s-n)/2}$. This support is $\{0\}$ if $\frac{s-n}2$ is a negative integer, and otherwise it is $[0,\infty)$. The point $0$ belongs to the support of $R_s$ in both cases, because the support is closed.
\end{proof}

The formula $R_0=\delta$ can also be proved without Theorem~\ref{t:conesupport}. For large $\operatorname{Re}s$ the equation $\Box R_{s+2}=R_s$ follows from \eqref{e:dualoperator}, because $H_n(s+2)=s(s+2-n)H_n(s)$. This gives the analytic continuation of $R_s$ and the formula in (c). Since $1/\Gamma(0)=0$, the support of $R_0$ is $\{0\}$. So $R_0=\gamma\,\delta$ with a number $\gamma$, because $R_0$ is homogeneous of degree $-n$. The value of $R_s$ at $e^{-x_1}$ is $1$ for $\operatorname{Re}s>n-2$, and hence for all $s$. So $\gamma=1$.

For $n=1$ the same definitions give $H_1(s)=\Gamma(s)$ and $R_s=\chi_+^{s-1}$. So the convolution with $R_s$ is for functions of several variables what the integration of order $s$ in Theorem~\ref{t:fractional} is for functions of one variable. If we integrate $R_s$ over the variable $x_n$, then we get the distribution $R_s$ for $n-1$ variables, because its Fourier--Laplace transform is $(-L(\zeta))^{-s/2}$ for $\zeta_n=0$. This is Hadamard's \emph{method of descent}\index{method of descent}.

The distribution $R_{2k}$ is a fundamental solution of $\Box^k$ for $k=1,2,\dots$. No other fundamental solution $E$ of $\Box^k$ has its support in the half-space $x_1\ge0$. For if $u=E-R_{2k}$, then $u=R_0*u=\Box^kR_{2k}*u=R_{2k}*\Box^ku=0$. These convolutions are defined, because the sum of $x\in C$ and $y$ with $y_1\ge0$ is bounded only if $x$ and $y$ are bounded.

By (d) the support of $R_2$ is the boundary of $C$ if $n$ is even and $n\ge4$. A signal that is sent from the origin at the time $x_1=0$ then arrives at $x'$ exactly at the time $|x'|$, and nothing follows it. This is \emph{Huygens' principle}\index{Huygens' principle}. For $n=2$ and for odd $n$ the support is all of $C$, and the signal has a tail. The order of $R_2$ is $0$ for $n\le4$, and in general it is the smallest integer $k\ge0$ with $k\ge\frac n2-2$. This is the order of $\chi_+^{1-n/2}$, and by Proposition~\ref{p:homogeneousorder} the origin does not increase the order.

\begin{example}\label{x:wavefundamental}\tagat{0K3C}\nobreak 
In the interior of $C$ we have $R_2=\frac12$ for $n=2$ and $R_2=\frac1{2\pi}L(x)^{-1/2}$ for $n=3$. For $n=4$ Theorem~\ref{t:rieszdistributions}(c) with $\chi_+^{-1}=\delta$ gives
\begin{equation}\label{e:retarded}
R_2(\varphi)=\int_{\mathbb R^3}\frac{\varphi(|y|,y)}{4\pi|y|}\,dy ,
\end{equation}
first if the support of $\varphi$ does not contain $0$, and then for all $\varphi\in C_c^\infty(\mathbb R^4)$, because both sides are homogeneous of degree $-2$. By Proposition~\ref{p:conemeasure}(a) this is $\frac1{2\pi}$ times the part of the measure $\delta(L)$ with $x_1>0$. For all even $n\ge4$ and $l=\frac n2-1$ part (c) gives $R_2(\varphi)=\frac{(-1)^{l-1}}{2\pi^l}\,\Phi^{(l-1)}(0)$ if the support of $\varphi$ is contained in the half-space $x_1>0$.
\end{example}

By Theorem~\ref{t:conesupport} the Fourier transform of $R_s$ is the limit of $(-L(\xi+i\eta))^{-s/2}$ for $\eta\to0$ in $\Gamma$. For $\eta=(-c,0,\dots,0)$ the imaginary part of $-L(\xi+i\eta)$ has the sign of $\xi_1$. So $\widehat{R_s}$ is equal to $(-L(\xi)+i0)^{-s/2}$ for $\xi_1>0$ and equal to $(-L(\xi)-i0)^{-s/2}$ for $\xi_1<0$.
The fundamental solutions $E_\pm$ of $\Box$ in Corollary~\ref{c:quadraticfundamental} have the Fourier transforms $-(L(\xi)\mp i0)^{-1}$ if $n\ge3$. There the sign of $i0$ is the same for $\xi_1>0$ and for $\xi_1<0$, and the support of $E_\pm$ is $\mathbb R^n$. Let $\check R_2$ be the image of $R_2$ under $x\mapsto-x$. For $n\ge3$ we have $E_++E_-=R_2+\check R_2$, because the Fourier transforms of both sides are homogeneous of degree $-2$ and agree outside of the origin. For $n=2$ we have $E_++E_-=R_2+\check R_2-\frac12$. In physics $R_2$ is called the \emph{retarded}\index{fundamental solution!retarded} and $\check R_2$ the \emph{advanced}\index{fundamental solution!advanced} fundamental solution, and $E_\pm$ are named after Feynman.

\begin{example}[The equation of Klein and Gordon]\label{x:kleingordon}\tagat{0K3D}\nobreak 
Let $m\in\mathbb C\setminus\{0\}$. The series
\begin{equation}\label{e:kleingordon}
E=\sum_{k=0}^\infty(-m^2)^k\,R_{2k+2}
\end{equation}
converges in $\mathcal D'(\mathbb R^n)$, because the terms with $2k>n-2$ are continuous functions and $H_n(2k+2)$ grows like $4^k(k!)^2$ up to powers of $k$. By $\Box R_{2k+2}=R_{2k}$ we get $(\Box+m^2)E=R_0=\delta$. So $E$ is a fundamental solution of $\Box+m^2$ with support in $C$. For $L(x)>0$, $x_1>0$ we compare the series with the one of Bessel's function and get
\[
E(x)=\frac1{2\pi^\nu}\Bigl(\frac m{2\sqrt{L(x)}}\Bigr)^{\nu}J_{-\nu}\bigl(m\sqrt{L(x)}\bigr),\qquad\nu=\frac n2-1 .
\]
For $n=4$ this is $-\frac m{4\pi\sqrt{L(x)}}\,J_1\bigl(m\sqrt{L(x)}\bigr)$. So Huygens' principle is not true for the operator $\Box+m^2$ in any dimension.
\end{example}

\subsection*{Notes}

M.~Riesz introduced the integrals $R_s*f$ with the factor $H_n(s)$ in \cite[p.~156]{RiM39}, stated the formulas in Theorem~\ref{t:rieszdistributions}(b), and used them to solve Cauchy's problem for the wave equation. He remarks that the formula $R_0=\delta$ is of great importance and not at all evident. The complete theory, also for Riemannian spaces, is in \cite{RiM49}. The supports in Theorem~\ref{t:rieszdistributions}(d) and the proof of $R_0=\delta$ with the function $e^{-x_1}$ are in \cite[pp.~276--280]{KoVa91}. For odd $n$ the exponent $1-\frac n2$ of $L$ in the fundamental solution $R_2$ is one of the numbers $-p-\frac12$ for which Hadamard \cite{Had23} introduced the finite part. For $n=4$ formula \eqref{e:retarded} is contained in the solutions of the wave equation by Poisson and Kirchhoff; see \cite[\S\S\,28, 34]{Had23}. In \cite[\S\,33]{Had23} Hadamard distinguishes several meanings of Huygens' principle.

Corollary~\ref{c:quadraticfundamental} and the statements on $R_2$ are in \cite[Section~6.2]{HorI}, and we follow the proofs there in passing from complex to real quadratic forms. The fundamental solutions in Proposition~\ref{p:onesidedpowers} are due to de Rham \cite[p.~340]{Rha58}, who distinguishes the parities of $p$ and $q$ as we did. The Fourier transforms of the powers of quadratic forms are treated in \cite{GeSh58}, and those of all distributions that are invariant under the group of a quadratic form in \cite[Section~7]{Ten60}. The series in Example~\ref{x:kleingordon} is in \cite[Exercise~6.2.2]{HorI}, and for odd $n$ it is in \cite[p.~266]{Met54}, where Meth\'ee determines all solutions of $\Box u+ku=0$ and $\Box u+ku=\delta$ that are invariant under the proper Lorentz group. Cauchy's problem for the wave equation is the subject of \hyperref[s:wave]{Section~7.6}.

\section{Complex powers of analytic functions}\label{s:powers}

Let $f$ be a polynomial with $f\ge0$. For $\operatorname{Re}s>0$ the function $f^s$ is continuous. I.~M.~Gel'fand asked in 1954 whether the distribution $f^s$ can be continued analytically to all $s\in\mathbb C$ as a meromorphic function. In the preceding sections we have done this for $|x|^2$ and for quadratic forms. In this section we give two proofs for the general case. The first one transforms $f$ into monomials. It is valid for analytic functions, and it shows that the poles are rational numbers. The second one is due to Bernstein and uses a differential equation for $f^s$. We get solutions of the equation $fu=1$, and we show that every differential operator $P(D)\ne0$ with constant coefficients has a tempered fundamental solution.

Let $X\subseteq\mathbb R^n$ be open. \emph{Analytic} means real analytic.

\subsection*{The meromorphic continuation}

Let $Z\subseteq\mathbb R^n$ be open. A \emph{meromorphic function}\index{meromorphic function with values in D'@meromorphic function with values in $\mathcal D'$} of $s\in\mathbb C$ with values in $\mathcal D'(Z)$ consists of a set $\Pi\subset\mathbb C$ without accumulation points, the set of the poles, and distributions $u_s\in\mathcal D'(Z)$ for all $s\in\mathbb C\setminus\Pi$ with the following property. For every $s_0\in\mathbb C$ there is a number $k\ge0$ such that for all $\varphi\in C_c^\infty(Z)$ the function $(s-s_0)^ku_s(\varphi)$ is holomorphic near $s_0$; the neighbourhood of $s_0$ does not depend on $\varphi$. The smallest $k$ is the order of the pole. Then there is a Laurent series
\[
u_s=\sum_{j\ge-k}(s-s_0)^jv_j,\qquad v_j(\varphi)=\frac1{2\pi i}\int_{|s-s_0|=r}\frac{u_s(\varphi)}{(s-s_0)^{j+1}}\,ds,
\]
with a small number $r$. The coefficients $v_j$ are distributions by Theorem~\ref{t:limits}, because the integral is a limit of finite sums of distributions. For the space $\mathcal S'(\mathbb R^n)$ the definition is the same.

For a real function $f$ and $\operatorname{Re}s>0$ let $f_+^s(x)=f(x)^s$ if $f(x)>0$ and $f_+^s(x)=0$ if $f(x)\le0$.

\begin{theorem}[Atiyah, Bernstein, Gel'fand]\label{t:complexpowers}\tagat{0K3E}\index{Atiyah, Bernstein and Gel'fand, theorem of}\nobreak 
Let $f$ be a real analytic function on $X$ with real values that does not vanish identically on any component of $X$, and let $Z$ be an open set whose closure is a compact subset of $X$.
\begin{enumerate}
\item[(a)] $f_+^s$ extends to a meromorphic function of $s\in\mathbb C$ with values in $\mathcal D'(Z)$. There are finitely many pairs of integers $\beta_i\ge0$ and $\gamma_i\ge1$ such that every pole is one of the numbers $-(\beta_i+k)/\gamma_i$ with $k=1,2,\dots$. The order of a pole is at most $n$.
\item[(b)] We have $f\cdot f_+^s=f_+^{s+1}$ and $\partial_i(f_+^{s+1})=(s+1)\,(\partial_if)\,f_+^s$.
\item[(c)] The coefficients of the negative powers in the Laurent series have their supports in the set $f=0$. The point $s=0$ is no pole, and $f_+^0$ is the characteristic function of the set $f>0$.
\item[(d)] The function $|f|^s=f_+^s+(-f)_+^s$ has only poles of the form $-(\beta_i+k)/\gamma_i$ with $k=1,3,5,\dots$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a), (d) By a partition of unity we can replace $C_c^\infty(Z)$ by $C_c^\infty(U)$, where $U$ is a neighbourhood of a point as in Theorem~\ref{t:monomialization}. Let $\pi_j$, $\beta_j$, $\gamma_j$, $g_j$ and $\theta_j$ be as in that theorem. For $\eps\in\{1,-1\}^n$ let $O_\eps$ be the set of all $y\in(-2,2)^n$ with $\eps_iy_i>0$ for all $i$. On $O_\eps$ the function $f\circ\pi_j=y^{\gamma_j}g_j$ has a constant sign. So for $\psi\in C_c^\infty(U)$ and $\operatorname{Re}s>0$ the number $f_+^s(\psi)$ is the sum of the integrals
\begin{equation}\label{e:monomialpowers}
\int_{O_\eps}\prod_{i=1}^n|y_i|^{a_i}\;\Psi_{j,s}(y)\,dy,\qquad a_i=\gamma_{j,i}s+\beta_{j,i},
\end{equation}
over all pairs $(j,\eps)$ for which $f\circ\pi_j>0$ on $O_\eps$. Here $\Psi_{j,s}=|g_j|^s\,\theta_j\cdot(\psi\circ\pi_j)$. These are functions in $C_c^\infty((-1,1)^n)$ that depend holomorphically on $s\in\mathbb C$. The integral \eqref{e:monomialpowers} is the product of the numbers $\Gamma(a_i+1)$ and the value of a tensor product of distributions $\chi_\pm^{a_i}$ at $\Psi_{j,s}$. This value is an entire function of $s$, as we see from $(\chi_\pm^a)'=\pm\chi_\pm^{a-1}$ by integrations by parts, and it depends continuously on $\psi$. If $\gamma_{j,i}=0$, then $\Gamma(a_i+1)$ is a constant. If $\gamma_{j,i}\ge1$, then it has simple poles where $\gamma_{j,i}s+\beta_{j,i}=-k$ with $k=1,2,\dots$. This proves (a). For $|f|^s$ we have the sum over all pairs $(j,\eps)$, and for every $j$ it is an integral over the whole cube. By Theorem~\ref{t:powers}(a) the function $|x|^a=x_+^a+x_-^a$ has poles only at $a=-1,-3,-5,\dots$.

(b) is clear for $\operatorname{Re}s>0$ and follows for all $s$. On the open set $f\ne0$ the function $f_+^s$ is an entire function of $s$, and this gives the first statement in (c). By (a) the poles are negative numbers. For $s\to0$, $s>0$ the functions $f_+^s$ converge to the characteristic function of the set $f>0$, and they are bounded on $Z$.
\end{proof}

For example, let $f(x)=x_1x_2\cdots x_n$. Then $|f|^s$ is the tensor product of the distributions $|x_i|^s$. At $s=-1$ it has a pole of the order $n$, and the leading term of the Laurent series is $2^n(s+1)^{-n}\,\delta$. If $\nabla f\ne0$ at all points with $f=0$, then we can use $f$ as a coordinate. Then $f_+^s/\Gamma(s+1)$ is an entire function of $s$, and its value at $s=-1$ is the surface measure of the set $f=0$ divided by $|\nabla f|$.

The same proof shows that $(f_1)_+^{s_1}\cdots(f_r)_+^{s_r}$ extends to a meromorphic function of $(s_1,\dots,s_r)\in\mathbb C^r$. We apply Theorem~\ref{t:monomialization} to the product $f_1\cdots f_r$. Then every $f_i\circ\pi_j$ is the product of a monomial and a function without zeros.

\begin{corollary}\label{c:integrability}\tagat{0K3F}\nobreak 
Let $f$ be an analytic function near $a\in\mathbb R^n$ with complex values, $f(a)=0$, that does not vanish identically near $a$. There is a rational number $\lambda$ with $0<\lambda\le n$ such that for $c\in\mathbb R$ the function $|f|^{-c}$ is integrable in a neighbourhood of $a$ if and only if $c<\lambda$.
\end{corollary}

\begin{proof}
Let $U$ be a small neighbourhood of $a$ with $|f|\le1$ on $U$, and let $\psi\in C_c^\infty(U)$ be nonnegative with $\psi(a)>0$. For $\operatorname{Re}s>0$ let $F(s)=\int|f|^s\psi\,dx$. We apply Theorem~\ref{t:complexpowers} to $|f|^2$. So $F$ is a meromorphic function on $\mathbb C$, and its poles are rational numbers in a discrete set that depends only on $U$. Let $\lambda_\psi$ be the supremum of all $c$ for which $\int|f|^{-c}\psi\,dx$ is finite. We have $|f(x)|\le C|x-a|$, and $|x-a|^{-n}$ is not integrable near $a$. So $\lambda_\psi\le n$. We show that $-\lambda_\psi$ is a pole. If this is false, then $F$ is holomorphic for $\operatorname{Re}s>-\lambda_\psi$ and near $-\lambda_\psi$. Hence the Taylor series of $F$ at the point $1$ converges at some number $s<-\lambda_\psi$. Its value there is
\[
\sum_{k=0}^\infty\frac{(1-s)^k}{k!}\int|f|\,\Bigl(\log\frac1{|f|}\Bigr)^k\psi\,dx=\int|f|^s\psi\,dx,
\]
because all terms are nonnegative. So this integral is finite, a contradiction. If the integral were finite for $c=\lambda_\psi$, then $F(s)$ would be bounded for real $s>-\lambda_\psi$. So it is finite exactly for $c<\lambda_\psi$.

Since the numbers $-\lambda_\psi$ are poles, we have $\lambda_\psi>0$. If the support of $\psi$ becomes smaller, then $\lambda_\psi$ does not decrease. The numbers $\lambda_\psi$ belong to a finite set, and $\lambda$ is their maximum.
\end{proof}

\begin{corollary}\label{c:reciprocal}\tagat{0K3G}\nobreak 
Let $f$ be an analytic function on $X$ with complex values that does not vanish identically on any component of $X$. Let $T$ be the constant term in the Laurent series of $\bar f\,|f|^{2s}$ at $s=-1$. Then $T$ is a distribution on $X$, and $fT=1$.
\end{corollary}

\begin{proof}
The function $|f|^{2s}$ is $(f\bar f)_+^s$. The constant terms on two open sets $Z$ as in Theorem~\ref{t:complexpowers} agree on their intersection. So they define a distribution $T$ on $X$. By part (b) of that theorem $f\bar f\,|f|^{2s}=|f|^{2(s+1)}$. By part (c) of it this function is holomorphic near $s=-1$ and has the value $1$ there, because the set $f=0$ has measure $0$. The constant term of $f\bar f\,|f|^{2s}$ is $fT$.
\end{proof}

\subsection*{Polynomials}

\begin{theorem}\label{t:polynomialpowers}\tagat{0EPU}\nobreak 
\begin{enumerate}
\item[(a)] Let $P\ne0$ be a polynomial on $\mathbb R^n$ with real coefficients. Then $P_+^s$ extends to a meromorphic function of $s\in\mathbb C$ with values in $\mathcal S'(\mathbb R^n)$. The poles are contained in finitely many sequences as in Theorem~\ref{t:complexpowers}(a), and their orders are at most $n$.
\item[(b)] Let $P\ne0$ be a polynomial on $\mathbb R^n$ with complex coefficients, and let $T$ be the constant term in the Laurent series of $\overline P\,|P|^{2s}$ at $s=-1$. Then $T\in\mathcal S'(\mathbb R^n)$ and $PT=1$. The distribution $E\in\mathcal S'(\mathbb R^n)$ with $\hat E=T$ is a fundamental solution of the operator $P(D)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $m$ be the degree of $P$. The function $Q(y)=|y|^{2m}P(y/|y|^2)$ is a polynomial, because it is $y^\alpha|y|^{2m-2|\alpha|}$ for $P(x)=x^\alpha$. Let $\chi\in C_c^\infty(\mathbb R^n)$ be equal to $1$ for $|x|\le1$. For $\varphi\in\mathcal S(\mathbb R^n)$ and $\operatorname{Re}s>0$ we use the substitution $x=y/|y|^2$ for large $|x|$. The absolute value of its determinant is $|y|^{-2n}$. We get
\[
\int P_+^s\,\varphi\,dx=\int P_+^s\,\chi\varphi\,dx+\int Q_+^s\,\psi_s\,dy
\]
with $\psi_s(y)=|y|^{-2ms-2n}(\varphi-\chi\varphi)(y/|y|^2)$. We have $\psi_s(y)=0$ for $|y|\ge1$. All derivatives of $\varphi(y/|y|^2)$ converge to $0$ for $y\to0$ faster than every power of $|y|$. So $\psi_s\in C_c^\infty(\mathbb R^n)$ for all $s\in\mathbb C$ if we put $\psi_s(0)=0$, and $\psi_s$ depends holomorphically on $s$ and continuously on $\varphi$. Now the statement follows from Theorem~\ref{t:complexpowers} for $P$ and $Q$ on a ball.

(b) By (a) for the polynomial $P\overline P$ the constant term is a tempered distribution. We get $PT=1$ as in the proof of Corollary~\ref{c:reciprocal}. The Fourier transform of $P(D)E$ is $PT=1$. So $P(D)E=\delta$.
\end{proof}

\subsection*{Bernstein's functional equation}

Let $K$ be a field of characteristic $0$, and let $W$ be the algebra of all differential operators $a=\sum a_{\alpha\beta}\,x^\alpha\partial^\beta$ in $n$ variables with $a_{\alpha\beta}\in K$ (finite sums). For $k\ge0$ let $W_k$ be the subspace of all $a$ that contain only terms with $|\alpha|+|\beta|\le k$. Then $W_jW_k\subseteq W_{j+k}$ and
\begin{equation}\label{e:weyldimension}
\dim W_k=\binom{2n+k}{2n}\ge\frac{k^{2n}}{(2n)!} .
\end{equation}

\begin{lemma}[Joseph]\label{l:joseph}\tagat{0K3H}\nobreak 
Let $M$ be a $W$-module, and let $V\ne0$ be a subspace of finite dimension. Then $\dim(W_kV)\cdot\dim(W_{2k}V)\ge\dim W_k$ for all $k\ge0$.
\end{lemma}

\begin{proof}
An element $a\in W_k$ defines a linear map $W_kV\to W_{2k}V$, $v\mapsto av$. We show by induction on $k$ that this map is not $0$ if $a\ne0$. This is clear if $a\in K$. Otherwise $k\ge1$, and one of the variables $x_i$ or one of the $\partial_i$ occurs in $a$. If it is $x_i$, then the commutator $b=\partial_ia-a\partial_i$ is not $0$, because it is the derivative of $a$ with respect to $x_i$. If it is $\partial_i$, then $b=ax_i-x_ia\ne0$ for the same reason. We have $b\in W_{k-1}$. If $a$ were $0$ on $W_kV$, then $b$ would be $0$ on $W_{k-1}V$. This contradicts the statement for $k-1$.
\end{proof}

\begin{proposition}[Bernstein]\label{p:finitelength}\tagat{0FR5}\nobreak 
Let $M$ be a $W$-module that is the union of subspaces $M_0\subseteq M_1\subseteq\cdots$ with $W_jM_k\subseteq M_{j+k}$ and $\dim M_k\le Ck^n$ for $k\ge1$. If $0=N_0\subset N_1\subset\dots\subset N_r=M$ are submodules, all different from each other, then $r\le 2^{n/2}\sqrt{(2n)!}\;C$.
\end{proposition}

\begin{proof}
We choose $v_i\in N_i\setminus N_{i-1}$ and a number $m$ with $v_1,\dots,v_r\in M_m$. Let $V_i$ be the line in $N_i/N_{i-1}$ that is spanned by the class of $v_i$, and let $d_i(k)=\dim(W_kV_i)$. The space $W_kV_i$ is contained in the image of $N_i\cap M_{k+m}$ in $N_i/N_{i-1}$. So $\sum_id_i(k)\le\dim M_{k+m}\le C(k+m)^n$. By Lemma~\ref{l:joseph}, \eqref{e:weyldimension} and the inequality of Cauchy and Schwarz
\begin{align*}
\frac{r\,k^n}{\sqrt{(2n)!}}&\le\sum_{i=1}^r\sqrt{d_i(k)\,d_i(2k)}\le\Bigl(\sum_{i=1}^rd_i(k)\Bigr)^{1/2}\Bigl(\sum_{i=1}^rd_i(2k)\Bigr)^{1/2}\\
&\le C\,(k+m)^{n/2}\,(2k+m)^{n/2} .
\end{align*}
We divide by $k^n$ and let $k$ tend to infinity.
\end{proof}

\begin{theorem}[Bernstein]\label{t:bernsteinequation}\tagat{0FR8}\nobreak 
Let $f\ne0$ be a polynomial in $n$ variables with complex coefficients. There are a polynomial $b\ne0$ in one variable and a differential operator $B(s)=\sum_{\alpha,j}p_{\alpha,j}(x)\,s^j\,\partial^\alpha$ with polynomials $p_{\alpha,j}$ such that
\begin{equation}\label{e:bernstein}
B(s)\,f^{s+1}=b(s)\,f^s
\end{equation}
for all $s\in\mathbb C$, near every point with $f\ne0$ and for every branch of $\log f$.
\end{theorem}

\begin{proof}
Let $K$ be the field of the rational functions of $s$. Let $M$ be the set of all expressions $gf^{-k}f^s$ with $k\ge0$ and polynomials $g$ in $x$ with coefficients in $K$. These are functions of $x$ and $s$ near every point with $f(x)\ne0$, except for finitely many $s$. We have
\[
\partial_i\bigl(gf^{-k}f^s\bigr)=\bigl(f\,\partial_ig+(s-k)\,g\,\partial_if\bigr)f^{-k-1}f^s .
\]
So $M$ is a $W$-module. Let $m$ be the degree of $f$, and let $M_k$ be the set of all $gf^{-k}f^s$ with $\deg g\le k(m+1)$. Multiplication by $x_i=x_if/f$ and by $\partial_i$ maps $M_k$ to $M_{k+1}$, because the degree of the numerator increases by at most $m+1$. If we multiply $g$ and $f^k$ by a high power of $f$, then we see that $M$ is the union of the spaces $M_k$. The dimension of $M_k$ is $\binom{n+k(m+1)}n$, and for $k\ge1$ this is at most $Ck^n$ with a number $C$. By Proposition~\ref{p:finitelength} the submodules
\[
Wf^s\supseteq Wf\,f^s\supseteq Wf^2f^s\supseteq\cdots
\]
cannot all be different. So there are a number $k\ge0$ and an operator $a(s)\in W$ with $f^kf^s=a(s)f^{k+1}f^s$. We replace $s$ by $s-k$ and get $f^s=a(s-k)f^{s+1}$. Now we multiply by a common denominator $b(s)$ of the coefficients.
\end{proof}

All polynomials $b$ for which there is an operator $B(s)$ with \eqref{e:bernstein} form an ideal. The generator $b_f$ with the leading coefficient $1$ is called the \emph{Bernstein polynomial}\index{Bernstein polynomial} of $f$. If $f$ is not constant, then $b_f(-1)=0$. For $B(-1)f^0$ is a polynomial, and it is equal to $b_f(-1)/f$.

This gives a second proof of Theorem~\ref{t:polynomialpowers}(a) without the statement that the poles are rational. Let $f$ be a polynomial with real coefficients. If $\operatorname{Re}s$ is greater than the order of $B(s)$, then the derivatives of $f_+^{s+1}$ up to this order are continuous functions that vanish for $f\le0$. So
\begin{equation}\label{e:bernsteincontinuation}
f_+^s=\frac1{b(s)}\,B(s)\,f_+^{s+1}
\end{equation}
as tempered distributions, and by repeated use of this formula we get the meromorphic continuation. The poles are contained in the set of all numbers $\mu-j$ with $b(\mu)=0$ and $j=0,1,2,\dots$.

\begin{example}\label{x:bernsteinpolynomials}\tagat{0K3I}\nobreak 
(1) For $f(x)=|x|^2$ we have $\Delta|x|^{2s+2}=4(s+1)(s+\frac n2)\,|x|^{2s}$. For an arbitrary quadratic form with $\det A\ne0$ the corresponding formula is in \hyperref[s:quadratic]{Section~6.3}.

(2) For $n=1$ and $f(x)=x^m$ we have
\[
\Bigl(\frac d{dx}\Bigr)^mx^{m(s+1)}=m^m\prod_{j=1}^m\Bigl(s+\frac jm\Bigr)\;x^{ms} .
\]

(3) For $n=2$ and $f(x,y)=x^2+y^3$ we have
\[
\Bigl(\frac{\partial_y^3}{27}+\frac{y\,\partial_x^2\partial_y}6+\frac{x\,\partial_x^3}8+\frac{3\,\partial_x^2}8\Bigr)f^{s+1}=\Bigl(s+\frac56\Bigr)(s+1)\Bigl(s+\frac76\Bigr)f^s .
\]
Since $f(t^3x,t^2y)=t^6f(x,y)$, the integral of $|f|^{-c}$ over the points with $t^6<|x|^2+|y|^3<1$ is a constant times $\int_t^1\tau^{4-6c}d\tau$ for $c<1$. So the number $\lambda$ in Corollary~\ref{c:integrability} is $\frac56$ at the origin, and $|f|^s$ has a pole at $-\frac56$. At the other points with $f=0$ we have $\lambda=1$.
\end{example}

\begin{example}[Cayley]\label{x:cayley}\tagat{0K3J}\nobreak 
Let $x=(x_{ij})$ be a real $m\times m$ matrix and $\det(\partial)$ the determinant of the matrix of the operators $\partial/\partial x_{ij}$. Then
\begin{equation}\label{e:cayley}
\det(\partial)\,(\det x)^{s+1}=(s+1)(s+2)\cdots(s+m)\,(\det x)^s .
\end{equation}
Let $F(x)=|\det x|^{s+1}\operatorname{sgn}(\det x)$. If $g$ is a constant matrix with $\det g\ne0$, then $\det(\partial)$ applied to the function $F(gx)$ is $\det g$ times the value of $\det(\partial)F$ at $gx$. Since $F(gx)=|\det g|^{s+1}\operatorname{sgn}(\det g)\,F(x)$, we get $\det(\partial)F=b(s)\,|\det x|^s$ with a number $b(s)$, and $b$ is a polynomial. To compute it we use the integral
\[
G(s)=\int|\det x|^s\,e^{-|x|^2/2}\,dx=(2\pi)^{m^2/2}\prod_{j=1}^m2^{s/2}\,\frac{\Gamma\bigl(\frac{s+j}2\bigr)}{\Gamma\bigl(\frac j2\bigr)}
\]
with $|x|^2=\sum x_{ij}^2$. This formula is true, because $|\det x|$ is the product of the distances of every column from the space that is spanned by the preceding ones. Every product in $\det(\partial)$ contains $m$ different variables. So $\det(\partial)e^{-|x|^2/2}=(-1)^m(\det x)\,e^{-|x|^2/2}$. For large $\operatorname{Re}s$ we integrate by parts and get $b(s)\,G(s)=G(s+2)$. Hence $b(s)=(s+1)\cdots(s+m)$.

The formula for $G$ shows that $|\det x|^s$ has poles at $s=-1,-2,\dots,-m$. At $s=-k$ with $k\le m$ the order is at least the number of all $j\le k$ for which $k-j$ is even.
\end{example}

\subsection*{Notes}

Gel'fand asked the question at the International Congress in Amsterdam in 1954. Bernstein and S.~I.~Gel'fand \cite{BeGe69} and Atiyah \cite{Ati70} answered it with Hironaka's theorem on the resolution of singularities. The first proof follows \cite{BeGe69}, with Theorem~\ref{t:monomialization} in the place of Hironaka's theorem. Greenblatt \cite{Gre07} gave a proof with a similar elementary theorem. The number $\lambda$ in Corollary~\ref{c:integrability} is called the \emph{real log canonical threshold} of $f$ at $a$; see \cite{Sai07}. Division of distributions by polynomials and by analytic functions, and tempered fundamental solutions, were known before from the work of H\"ormander \cite{Hor58} and \L ojasiewicz \cite{Loj59}.

Theorem~\ref{t:bernsteinequation} is from \cite[\S\,1, 2 and 5]{Ber72}. Bernstein remarks that his method is the one that M.~Riesz had used for quadratic polynomials; see \hyperref[s:quadratic]{Section~6.3}. In his proof the length of $M$ is estimated by means of Hilbert polynomials, and this gives the better bound $n!\,C$. Lemma~\ref{l:joseph} is Joseph's short proof of the inequality on which the estimate depends; see \cite[p.~2]{AHJ23}. The proof of Proposition~\ref{p:finitelength} is similar to the one of \cite[Theorem~3.8]{AHJ23}, which holds for a larger class of algebras and gives a bound that is quadratic in $C$; the inequality of Cauchy and Schwarz makes it linear. The bound $n!\,C$ for fields of every characteristic is in \cite[Theorem~3.5]{Lyu11}. Sato introduced the polynomials $b_f$ for determinants and similar functions and conjectured that they exist for all analytic functions and that their roots are rational. Bj\"ork proved the existence, and Kashiwara proved that all roots are negative rational numbers; see \cite[p.~33, 34]{Kas76}. The identity \eqref{e:cayley} is usually ascribed to Cayley, but its first known proof for all $m$ is from a paper of Vivanti of 1890; see \cite[p.~18]{CSS13}.

\section{A table of Fourier transforms}\label{s:fouriertable}

In this section we collect the Fourier transforms that are used most often. The Fourier transform of $u\in\mathcal S'(\mathbb R^n)$ is $\hat u(\xi)=\int e^{-i\langle x,\xi\rangle}u(x)\,dx$ if $u$ is an integrable function. If one uses the kernel $e^{-2\pi i\langle x,\xi\rangle}$, then one gets $\hat u(2\pi\xi)$, and with the kernel $(2\pi)^{-n/2}e^{i\langle x,\xi\rangle}$ one gets $(2\pi)^{-n/2}\,\hat u(-\xi)$.

By Theorems~\ref{t:temperedfourier} and~\ref{t:temperedconvolution} we have the following rules for $u\in\mathcal S'(\mathbb R^n)$. Here $h,\eta\in\mathbb R^n$, and $A$ is an invertible real matrix. In $u*v$ the factor $v$ is a distribution with compact support, and in $uv$ it is a function for which $\hat v$ has compact support.
\[
\begin{array}{l|l@{\qquad\qquad}l|l}
u&\hat u&u&\hat u\\[2pt]
\hline
u(-x)&\hat u(-\xi)\rule{0pt}{14pt}&\overline u&\overline{\hat u(-\xi)}\\[4pt]
\hat u(x)&(2\pi)^n\,u(-\xi)&u(Ax)&|\det A|^{-1}\,\hat u({}^tA^{-1}\xi)\\[4pt]
u(x-h)&e^{-i\langle h,\xi\rangle}\,\hat u(\xi)&e^{i\langle x,\eta\rangle}\,u&\hat u(\xi-\eta)\\[4pt]
\partial^\alpha u&(i\xi)^\alpha\,\hat u&x^\alpha u&(i\partial)^\alpha\,\hat u\\[4pt]
u*v&\hat u\,\hat v&uv&(2\pi)^{-n}\,\hat u*\hat v
\end{array}
\]

\subsection*{Functions on the line}

In the following tables $a>0$, if nothing else is said. Let $H$ be the characteristic function of $(0,\infty)$, let $t_+=\max(t,0)$, and let $x^{-1}$ be the principal value. The distributions $e^{-a|\xi|}\xi^{-1}$, $1/\sinh ax$ and $(a^2-\xi^2)^{-1}$ are also principal values, and $e^{-a|\xi|}|\xi|^{-1}$ is the finite part
\[
\varphi\mapsto\lim_{\eps\to0}\Bigl(\int_{|\xi|>\eps}\frac{e^{-a|\xi|}\varphi(\xi)}{|\xi|}\,d\xi+2\varphi(0)\log\eps\Bigr) .
\]
The number $\gamma=-\Gamma'(1)$ is Euler's constant.

\begin{proposition}\label{p:linetable}\tagat{0K7R}\index{table of Fourier transforms}\nobreak 
The following functions and distributions on $\mathbb R$ have these Fourier transforms. In (5) and (6) $s,z\in\mathbb C$ and $\operatorname{Re}z>0$.
\[
\begin{array}{r@{\ \ \,}l|l}
&u(x)&\hat u(\xi)\\[2pt]
\hline
(1)&1_{[-a,a]}(x)&2\,\xi^{-1}\sin a\xi\rule{0pt}{15pt}\\[5pt]
(2)&x^{-1}\sin ax&\pi\,1_{[-a,a]}(\xi)\\[5pt]
(3)&(1-|x|/a)_+&2\,a^{-1}\xi^{-2}\,(1-\cos a\xi)\\[5pt]
(4)&x^{-2}\sin^2ax&\frac\pi2\,(2a-|\xi|)_+\\[5pt]
(5)&\chi_+^{s-1}(x)\,e^{-zx}&(z+i\xi)^{-s}\\[5pt]
(6)&(z+ix)^{-s}&2\pi\,\chi_-^{s-1}(\xi)\,e^{z\xi}\\[5pt]
(7)&e^{-a|x|}&2a/(a^2+\xi^2)\\[5pt]
(8)&1/(x^2+a^2)&\frac\pi a\,e^{-a|\xi|}\\[5pt]
(9)&x/(x^2+a^2)&-\pi i\,\operatorname{sgn}(\xi)\,e^{-a|\xi|}\\[5pt]
(10)&1/(x^2+a^2)^2&\frac\pi{2a^3}\,(1+a|\xi|)\,e^{-a|\xi|}\\[5pt]
(11)&1/(x^4+4a^4)&\frac\pi{4a^3}\,(\cos a\xi+\sin a|\xi|)\,e^{-a|\xi|}\\[5pt]
(12)&1/(x^2-a^2\pm i0)&\mp\frac{\pi i}a\,e^{\mp ia|\xi|}\\[5pt]
(13)&\sin a|x|&2a\,(a^2-\xi^2)^{-1}\\[5pt]
(14)&\arctan(x/a)&-\pi i\,e^{-a|\xi|}\,\xi^{-1}\\[5pt]
(15)&\log(x^2+a^2)&-2\pi\,e^{-a|\xi|}\,|\xi|^{-1}-4\pi\gamma\,\delta\\[5pt]
(16)&1/\cosh ax&\frac{\pi}{a\cosh(\pi\xi/2a)}\\[7pt]
(17)&1/\sinh ax&-\frac{\pi i}a\,\tanh(\pi\xi/2a)\\[5pt]
(18)&\tanh ax&-\frac{\pi i}{a\sinh(\pi\xi/2a)}\\[7pt]
(19)&J_0(ax)&2\,(a^2-\xi^2)^{-1/2}\,1_{[-a,a]}(\xi)\\[5pt]
(20)&\operatorname{Ai}(x)&e^{i\xi^3/3}
\end{array}
\]
\end{proposition}

\begin{proof}
(1) is an integral, and (2) follows with the rule for $\hat u(x)$. The second derivative of the function in (3) is $\frac1a(\delta_a-2\delta+\delta_{-a})$, and this gives (3). Then (4) follows as before. For $\operatorname{Re}s>0$ the formula (5) is Euler's integral. Both sides are entire functions of $s$. (6) follows from (5). For $s=1$ we get (7) as a sum of two functions of the form (5), and then (8). Now (9) follows with the rule for $xu$, and (10) by differentiation of (8) with respect to $a$. The formula (8) is true for all complex $a$ with $\operatorname{Re}a>0$. The function in (11) is the sum of the two functions $\pm\frac i{4a^2}(x^2\pm2ia^2)^{-1}$, and $\pm2ia^2$ is the square of $(1\pm i)a$. For $a\to\pm ia_0$ with $a_0>0$ we get from (8) the formula (12) for $a_0$ in the place of $a$. The mean value of the two formulas (12) says that the Fourier transform of the principal value $(x^2-a^2)^{-1}$ is $-\frac\pi a\sin a|\xi|$. This gives (13).

(14) The derivative $a/(x^2+a^2)$ has the Fourier transform $\pi e^{-a|\xi|}$. So $\hat u$ is the sum of $-\pi ie^{-a|\xi|}\xi^{-1}$ and a multiple of $\delta$. Since $u$ is odd, this multiple is $0$. (15) The derivatives of both sides with respect to $a$ are $2a/(x^2+a^2)$ and $2\pi e^{-a|\xi|}$. For $a\to0$ the left side converges to $2\log|x|$, and we can use Corollary~\ref{c:finiteparttransforms}.

(16) and (17) Let $f(z)$ be $e^{-iz\xi}/\cosh az$ or $e^{-iz\xi}/\sinh az$. Then $f(z+\frac{\pi i}a)=-e^{\pi\xi/a}f(z)$. So the integral of $f$ along the boundary of the strip $0<\operatorname{Im}z<\frac\pi a$ is $(1+e^{\pi\xi/a})\,\hat u(\xi)$. In (16) the only pole is $\frac{\pi i}{2a}$, and the integral is $\frac{2\pi}ae^{\pi\xi/(2a)}$. In (17) the poles $0$ and $\frac{\pi i}a$ are on the boundary, and each of them contributes with half of its residue. So the integral is $\frac{\pi i}a(1-e^{\pi\xi/a})$. (18) follows from (17). (19) By the formula for the sphere in \hyperref[s:hermite]{Section~5.6} with $n=2$ we have $J_0(s)=\frac1\pi\int_{-1}^1e^{-ist}(1-t^2)^{-1/2}dt$. (20) is the definition of Airy's function $\operatorname{Ai}$.
\end{proof}

With (5) we can also read off the inverse Fourier transform of a rational function $r$ without real poles. For $\operatorname{Im}\lambda>0$ the function $(\xi-\lambda)^{-k}$ is the Fourier transform of $i^kx_+^{k-1}e^{i\lambda x}/(k-1)!$; this is (5) for $s=k$ and $z=-i\lambda$. For $\operatorname{Im}\lambda<0$ it is the Fourier transform of a function that vanishes for $x>0$, and polynomials are Fourier transforms of distributions with the support $\{0\}$. So for $x>0$ the distribution $u$ with $\hat u=r$ is the function
\[
u(x)=i\sum_{\operatorname{Im}\lambda>0}\operatorname{Res}_{\xi=\lambda}\bigl(e^{ix\xi}\,r(\xi)\bigr) .
\]

\subsection*{Powers on the line}

We use the distributions of \hyperref[s:finitepart]{Section~6.1}, where $x_\pm^{-k}$ are finite parts and $|x|^{-1}=x_+^{-1}+x_-^{-1}$.

\begin{proposition}\label{p:powertable}\tagat{0K7S}\nobreak 
Let $j=0,1,\dots$, $k=1,2,\dots$ and $h_k=1+\frac12+\dots+\frac1{k-1}$. The following distributions on $\mathbb R$ have these Fourier transforms for $a\in\mathbb C$, where in (7) $a$ is not an odd negative number and not an even number $\ge0$, and in (8) $a$ is not an even negative number and not an odd number $\ge1$.
\[
\begin{array}{r@{\ \ \,}l|l}
&u(x)&\hat u(\xi)\\[2pt]
\hline
(1)&\delta^{(j)}&(i\xi)^j\rule{0pt}{15pt}\\[5pt]
(2)&x^j&2\pi\,i^j\,\delta^{(j)}\\[5pt]
(3)&H(x)&\pi\delta-i\,\xi^{-1}\\[5pt]
(4)&\operatorname{sgn}x&-2i\,\xi^{-1}\\[5pt]
(5)&\chi_\pm^a&e^{\mp i\pi(a+1)/2}\,(\xi\mp i0)^{-a-1}\\[5pt]
(6)&(x\pm i0)^a&2\pi\,e^{\pm i\pi a/2}\,\chi_\pm^{-a-1}\\[5pt]
(7)&|x|^a&\sqrt\pi\,2^{a+1}\,\frac{\Gamma((a+1)/2)}{\Gamma(-a/2)}\,|\xi|^{-1-a}\\[7pt]
(8)&|x|^a\operatorname{sgn}x&-i\sqrt\pi\,2^{a+1}\,\frac{\Gamma(a/2+1)}{\Gamma((1-a)/2)}\,|\xi|^{-1-a}\operatorname{sgn}\xi\\[7pt]
(9)&x^{-k}&-\frac{\pi i}{(k-1)!}\,(-i\xi)^{k-1}\operatorname{sgn}\xi\\[6pt]
(10)&x_\pm^{-k}&\frac{(\mp i\xi)^{k-1}}{(k-1)!}\,\bigl(h_k-\gamma-\log|\xi|\mp\frac{\pi i}2\operatorname{sgn}\xi\bigr)\\[6pt]
(11)&|x|^{-1}&-2\gamma-2\log|\xi|\\[5pt]
(12)&\log|x|&-\pi\,|\xi|^{-1}-2\pi\gamma\,\delta
\end{array}
\]
\end{proposition}

\begin{proof}
(1) to (4) are in Example~\ref{x:transforms}, (5) and (6) in Theorem~\ref{t:boundarypowers}. (7) and (8) follow from Theorem~\ref{t:homogeneousline}(c), and (9) is a formula of \hyperref[s:finitepart]{Section~6.1}. (10) and (12) are in Corollary~\ref{c:finiteparttransforms}, and (11) is the sum of the two formulas (10) for $k=1$.
\end{proof}

The difference between $x_+^{-1}$ and the function that is $1/x$ for $x>1$ and $0$ for $x<1$ is the distribution $\varphi\mapsto\int_0^1\frac{\varphi(x)-\varphi(0)}xdx$. Its Fourier transform is the entire function $\sum_{k\ge1}(-i\xi)^k/(k\cdot k!)$.

\subsection*{Several variables}

Let $\varrho=|\xi|$, let $\sigma$ be the surface measure on the unit sphere $S$ in $\mathbb R^n$ and $\sigma(S)=2\pi^{n/2}/\Gamma(\frac n2)$. Let $(|x|^{-n})^{\textstyle\cdot}$ be the finite part
\[
\varphi\mapsto\int_{|x|<1}\frac{\varphi(x)-\varphi(0)}{|x|^n}\,dx+\int_{|x|>1}\frac{\varphi(x)}{|x|^n}\,dx ,
\]
and let $\kappa=\log2+\frac12\psi(1)+\frac12\psi(\frac n2)$ with $\psi=\Gamma'/\Gamma$. The function $K_\nu$ is defined by
\begin{equation}\label{e:macdonald}
2\Bigl(\frac\varrho{2a}\Bigr)^\nu K_\nu(a\varrho)=\int_0^\infty t^{\nu-1}\,e^{-ta^2-\varrho^2/(4t)}\,dt\qquad(\nu\in\mathbb C,\ a,\varrho>0).
\end{equation}

\begin{proposition}\label{p:spacetable}\tagat{0K7T}\nobreak 
The following functions and distributions on $\mathbb R^n$ have these Fourier transforms. In (1) $a$ is complex, $\operatorname{Re}a\ge0$ and $a\ne0$. In (4) $\operatorname{Re}s>0$, in (6) $\operatorname{Re}s>-1$. In (8) $P$ is a homogeneous harmonic polynomial of degree $k$. In (7) and (8) $s$ is not one of the numbers $0,2,4,\dots$ and not one of the numbers $-n-2k-2j$, $j=0,1,\dots$, with $k=0$ in (7).
\[
\begin{array}{r@{\ \ \,}l|l}
&u(x)&\hat u(\xi)\\[2pt]
\hline
(1)&e^{-a|x|^2/2}&(2\pi/a)^{n/2}\,e^{-\varrho^2/(2a)}\rule{0pt}{15pt}\\[5pt]
(2)&e^{-a|x|}&2^n\pi^{(n-1)/2}\,\Gamma(\frac{n+1}2)\,a\,(a^2+\varrho^2)^{-(n+1)/2}\\[5pt]
(3)&a\,(a^2+|x|^2)^{-(n+1)/2}&\pi^{(n+1)/2}\,\Gamma(\frac{n+1}2)^{-1}\,e^{-a\varrho}\\[5pt]
(4)&(a^2+|x|^2)^{-s}&2\pi^{n/2}\,\Gamma(s)^{-1}\,(\varrho/2a)^{s-n/2}\,K_{s-n/2}(a\varrho)\\[5pt]
(5)&\text{area on }|x|=a&(2\pi)^{n/2}\,a^{n-1}\,(a\varrho)^{1-n/2}\,J_{n/2-1}(a\varrho)\\[5pt]
(6)&(a^2-|x|^2)_+^s&(2\pi)^{n/2}\,2^s\,\Gamma(s+1)\,(a/\varrho)^{s+n/2}\,J_{s+n/2}(a\varrho)\\[5pt]
(7)&|x|^s&\pi^{n/2}\,2^{s+n}\,\frac{\Gamma((s+n)/2)}{\Gamma(-s/2)}\,\varrho^{-n-s}\\[7pt]
(8)&P(x)\,|x|^s&(-i)^k\,\pi^{n/2}\,2^{s+n+k}\,\frac{\Gamma(k+(s+n)/2)}{\Gamma(-s/2)}P(\xi)\,\varrho^{-n-2k-s}\\[7pt]
(9)&(|x|^{-n})^{\textstyle\cdot}&\sigma(S)\,(\kappa-\log\varrho)\\[5pt]
(10)&\log|x|&(2\pi)^n\,\bigl(\kappa\,\delta-\sigma(S)^{-1}(\varrho^{-n})^{\textstyle\cdot}\bigr)
\end{array}
\]
\end{proposition}

\begin{proof}
(1) is contained in Theorem~\ref{t:gaussians}. The root of $(2\pi/a)^n$ is the power with the principal branch. (2) By Proposition~\ref{p:linetable}(8) $e^{-s}$ is for $s\ge0$ the integral of $\frac1\pi e^{is\tau}/(1+\tau^2)$ over $\tau\in\mathbb R$. We put $1/(1+\tau^2)=\int_0^\infty e^{-t(1+\tau^2)}dt$ and integrate first over $\tau$. For $s=a|x|$ this gives
\[
e^{-a|x|}=\pi^{-1/2}\int_0^\infty t^{-1/2}\,e^{-t-a^2|x|^2/(4t)}\,dt .
\]
Now we apply (1) under the integral. (3) follows from (2). (4) We multiply $\Gamma(s)(a^2+|x|^2)^{-s}=\int_0^\infty t^{s-1}e^{-t(a^2+|x|^2)}dt$ by a test function and use (1) and \eqref{e:macdonald}. (5) is the formula for the sphere in \hyperref[s:hermite]{Section~5.6}. (6) We integrate (5) with the factor $(a^2-r^2)^s$ over the radius $r$, term by term in the series of $J_{n/2-1}$. (7) and (8) are Theorem~\ref{t:harmonicpowers}. (9) The two sides of (7) have simple poles at $s=-n$, and the constant terms of their Laurent series are the two sides of (9), because $\Gamma(\frac\eps2)=\frac2\eps+\psi(1)+O(\eps)$. (10) follows from (9).
\end{proof}

For $n=1$ (9) and (10) are the formulas (11) and (12) of Proposition~\ref{p:powertable}, because $\psi(1)=-\gamma$ and $\psi(\frac12)=-\gamma-2\log2$. By (1) with $n=1$ the integral of $e^{-i(s\xi+s^2\eta)}$ over $s\in\mathbb R$ is the function $(\pi/|\eta|)^{1/2}\,e^{-\pi i\operatorname{sgn}(\eta)/4}\,e^{i\xi^2/(4\eta)}$. It is locally integrable on $\mathbb R^2$, and it is the Fourier transform of the measure $\varphi\mapsto\int\varphi(s,s^2)\,ds$ on a parabola. For if we put the factor $e^{-\eps s^2/2}$ into the measure, then (1) with $a=\eps+2i\eta$ gives a function whose absolute value is at most $(\pi/|\eta|)^{1/2}$, and we can let $\eps$ tend to $0$. The principal value of $x_j/|x|^{n+1}$ has by (8) the Fourier transform $-i\pi^{(n+1)/2}\,\Gamma(\frac{n+1}2)^{-1}\,\xi_j/|\xi|$. For general quadratic forms see Theorems~\ref{t:gaussians} and~\ref{t:realquadratic}, for the wave operator Theorem~\ref{t:rieszdistributions}. The Fourier transforms of the kernels of the heat equation, of Schr\"odinger's equation and of the wave equation are in \hyperref[s:heat]{Section~7.5} and \hyperref[s:wave]{Section~7.6}.

\subsection*{Periodic distributions}

\begin{proposition}\label{p:periodictable}\tagat{0K7U}\nobreak 
The following distributions on $\mathbb R$ have these Fourier transforms. In (4) to (10) $u$ has the period $2\pi$, and $u(x)$ is given for $0<x<2\pi$. In (5) $m\ge1$, and $B_m$ is Bernoulli's polynomial. In (8) $0<c<\pi$, in (9) $|r|<1$, and in (10) $a\in\mathbb C\setminus i\mathbb Z$. The sums are over all $k\in\mathbb Z$ or all $k\in\mathbb Z\setminus\{0\}$.
\[
\begin{array}{r@{\ \ \,}l|l}
&u(x)&\hat u(\xi)\\[2pt]
\hline
(1)&\cos ax&\pi\,(\delta_a+\delta_{-a})\rule{0pt}{15pt}\\[5pt]
(2)&\sin ax&-\pi i\,(\delta_a-\delta_{-a})\\[5pt]
(3)&\sum_k\delta_{ak}&\frac{2\pi}a\,\sum_k\delta_{2\pi k/a}\\[6pt]
(4)&\frac12(\pi-x)&-\pi i\,\sum_{k\ne0}k^{-1}\,\delta_k\\[6pt]
(5)&B_m(x/2\pi)&-2\pi\,m!\,(2\pi i)^{-m}\,\sum_{k\ne0}k^{-m}\,\delta_k\\[6pt]
(6)&-\log(2\sin\frac x2)&\pi\,\sum_{k\ne0}|k|^{-1}\,\delta_k\\[6pt]
(7)&\pi-|x-\pi|&\pi^2\,\delta-4\,\sum_{k\text{ odd}}k^{-2}\,\delta_k\\[6pt]
(8)&1_{[0,c]}(x)+1_{[2\pi-c,2\pi]}(x)&2c\,\delta+2\,\sum_{k\ne0}k^{-1}\sin(ck)\,\delta_k\\[6pt]
(9)&(1-r^2)/(1-2r\cos x+r^2)&2\pi\,\sum_kr^{|k|}\,\delta_k\\[6pt]
(10)&\frac{\cosh a(\pi-x)}{2a\sinh\pi a}&\sum_k(a^2+k^2)^{-1}\,\delta_k\\[7pt]
(11)&\cot(x\pm i0)&\mp2\pi i\,\bigl(\delta+2\sum_{k\ge1}\delta_{\pm2k}\bigr)\\[6pt]
(12)&\tan(x\pm i0)&\pm2\pi i\,\bigl(\delta+2\sum_{k\ge1}(-1)^k\,\delta_{\pm2k}\bigr)
\end{array}
\]
\end{proposition}

\begin{proof}
(1) and (2) follow from Example~\ref{x:transforms}(1), and (3) is Theorem~\ref{t:poisson}. If a distribution $u$ with the period $2\pi$ has the Fourier coefficients $c_k$, then $\hat u=2\pi\sum c_k\delta_k$ by Theorem~\ref{t:periodicdistributions}. For $0<x<2\pi$ we have $-\log(1-e^{ix})=\sum_{k\ge1}\frac1ke^{ikx}$. The imaginary part is $\frac12(\pi-x)$, and the real part is $-\log(2\sin\frac x2)$. This proves (4) and (6). Bernoulli's polynomials are given by $B_1(x)=x-\frac12$, $B_m'=mB_{m-1}$ and $\int_0^1B_m\,dx=0$. So $B_m(0)=B_m(1)$ for $m\ge2$, and (5) follows from (4) by integration. The derivatives of the functions in (7) and (8) are sums of functions and distributions that we know from (3) and (4), and $c_0$ is the mean value. (9) is a sum of two geometric series. The function $u$ in (10) satisfies $a^2u-u''=\sum_k\delta_{2\pi k}$, and we use (3). For $\operatorname{Im}z>0$ we have $\cot z=-i(1+2\sum_{k\ge1}e^{2ikz})$, and this gives (11). (12) follows with $\tan z=-\cot(z+\frac\pi2)$.
\end{proof}

\subsection*{Notes}

Much larger tables are in \cite{Erd54}. Tables for distributions are in \cite{GeSh58}. Many of the formulas are exercises with answers in \cite{HorI}. Exercises~7.1.20 and~7.1.23 contain (2), (8), (9) and (12) to (14) of Proposition~\ref{p:linetable}, most of them for $a=1$. Exercise~7.1.35 is (7) of Proposition~\ref{p:spacetable} for $-n<\operatorname{Re}s<0$. The Fourier transforms of $\tan(x+i0)$ and of the measure on the parabola are Exercises~7.2.4 and~7.6.3.

\chapter{Fundamental solutions}

A fundamental solution of a differential operator $P(\partial)$ with constant coefficients is a distribution $E$ with $P(\partial)E=\delta$. The convolution with $E$ solves the equation $P(\partial)u=f$, and the singularities of $E$ show how smooth the solutions are. We calculate the fundamental solutions of the classical operators and prove the main theorems on their equations: regularity, uniqueness, the behaviour at infinity, and boundary values. We treat the Laplace operator and potentials, elliptic operators, the equation of Helmholtz, the equations of heat and of Schr\"odinger, and the wave equation. Then we give four proofs of the theorem of Malgrange and Ehrenpreis that every operator $P(\partial)\ne0$ with constant coefficients has a fundamental solution. The chapter ends with a table of fundamental solutions.

\section{The Laplace operator}\label{s:laplace}

A fundamental solution of a differential operator $P(\partial)$ with constant coefficients on $\mathbb R^n$ is a distribution $E$ with $P(\partial)E=\delta$. The convolution with $E$ solves the equation $P(\partial)u=f$, and the singularities of $E$ show which singularities the solutions can have. We begin with the Laplace operator. We expand the harmonic functions in a shell into a series, and we get theorems on their singularities and their growth that need a bound from one side only. The series also gives the largest complex domain to which all harmonic functions in a ball extend. The next section is about the solutions of $\Delta u=f$ and about boundary values.

Let $n\ge2$; on the line the harmonic functions are the affine functions. Let $S$ be the unit sphere in $\mathbb R^n$, $d\omega$ its surface measure and $c_n$ its area. As in \hyperref[s:subharmonic]{Section~2.6} let $E(x)=e(|x|)$ with $e(t)=\frac1{2\pi}\log t$ for $n=2$ and $e(t)=-\frac1{(n-2)c_n}t^{2-n}$ for $n\ge3$. By Lemma~\ref{l:newton} $E$ is a fundamental solution of $\Delta$, and $\partial_iE(x)=x_i/(c_n|x|^n)$. Let $M_u(x,r)$ be the mean value of $u$ over the sphere with the centre $x$ and the radius $r$.

\subsection*{The use of fundamental solutions}

\begin{proposition}\label{p:fundamentalsolution}\tagat{0K46}\nobreak 
Let $n\ge1$, let $P$ be a polynomial in $n$ variables that is not constant, and let $E$ be a fundamental solution of $P(\partial)$.
\begin{enumerate}
\item[(a)] For all $u,f\in\mathcal E'(\mathbb R^n)$ we have $E*P(\partial)u=u$ and $P(\partial)(E*f)=f$. The support of $E$ is not compact.
\item[(b)] Let $E$ be smooth on $\mathbb R^n\setminus\{0\}$, and let $V$ be a neighbourhood of $0$. There are $E_V\in\mathcal E'(\mathbb R^n)$ and $\omega_V\in C_c^\infty(\mathbb R^n)$ with supports in $V$ such that for every open set $X\subseteq\mathbb R^n$ and every $u\in\mathcal D'(X)$
\begin{equation}\label{e:localparametrix}
u=\omega_V*u+E_V*P(\partial)u\quad\text{near every $x$ with $x-V\subseteq X$.}
\end{equation}
\item[(c)] Let $E$ be smooth on $\mathbb R^n\setminus\{0\}$. Let $u_1,u_2,\dots$ converge to $u$ in $\mathcal D'(X)$, and let the distributions $P(\partial)u_j$ be smooth functions that converge in $C^\infty(X)$. Then $u$ and all $u_j$ are smooth functions, and $u_j\to u$ in $C^\infty(X)$.
\item[(d)] Let $P$ be homogeneous, and let $E$ be smooth on $\mathbb R^n\setminus\{0\}$. For every $\alpha$ there is a number $C_\alpha$ such that
\begin{equation}\label{e:interior}
|\partial^\alpha u(x_0)|\le C_\alpha\,r^{-n-|\alpha|}\int_{|x-x_0|<r}|u(x)|\,dx
\end{equation}
for all $x_0\in\mathbb R^n$ and $r>0$ and all solutions $u$ of $P(\partial)u=0$ on the ball $|x-x_0|<r$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Both equations follow from $P(\partial)(E*f)=(P(\partial)E)*f=E*P(\partial)f$. If the support of $E$ were compact, then $P(i\zeta)\hat E(\zeta)=1$ for all $\zeta\in\mathbb C^n$ with an entire function $\hat E$. Then $P$ would have no zeros in $\mathbb C^n$, and $P$ would be constant.

(b) Let $\chi$ be a function in $C_c^\infty(\mathbb R^n)$ with support in $V$ that is $1$ near $0$. Let $E_V=\chi E$ and $\omega_V=\delta-P(\partial)E_V$. Near $0$ we have $P(\partial)E_V=\delta$. So $\omega_V$ vanishes near $0$, and it is a smooth function because $E_V$ is smooth outside $0$. The supports of $E_V$ and $\omega_V$ are compact subsets of $V$. So both convolutions with $u$ are defined near every $x$ with $x-V\subseteq X$, and there $u-\omega_V*u=(P(\partial)E_V)*u=E_V*P(\partial)u$.

(c) For a compact set $K\subset X$ we choose $V$ so small that $x-V\subseteq X$ for all $x$ in a neighbourhood of $K$. By Theorem~\ref{t:convolutionlimits} both terms on the right side of \eqref{e:localparametrix} for $u_j$ converge in $C^\infty$ near $K$.

(d) For $x_0=0$ and $r=1$ this is \eqref{e:localparametrix} with the unit ball $V$. The general case follows by the substitution $x=x_0+ry$.
\end{proof}

\subsection*{Harmonic functions in a shell}

Let $\mathcal H_k$ be the space of the harmonic polynomials on $\mathbb R^n$ that are homogeneous of degree $k$. We also consider them as functions on $S$. By the proof of Theorem~\ref{t:heckebochner}(b) $L^2(S)$ is the orthogonal sum of the spaces $\mathcal H_0,\mathcal H_1,\dots$. Let $d_k$ be the dimension of $\mathcal H_k$. By Lemma~\ref{l:harmonicdecomposition} it is $\binom{n+k-1}{n-1}-\binom{n+k-3}{n-1}$ for $k\ge2$, and $d_0=1$, $d_1=n$. So $d_k\le C(1+k)^{n-2}$. If $Y_1,\dots,Y_{d_k}$ is an orthonormal basis of $\mathcal H_k$ in $L^2(S)$, then $Z_k(\omega,\eta)=\sum_jY_j(\omega)\overline{Y_j(\eta)}$ is the kernel of the orthogonal projection of $L^2(S)$ onto $\mathcal H_k$. It does not depend on the basis. So it is real and invariant under rotations, and $Z_k(\omega,\omega)=d_k/c_n$.

\begin{lemma}\label{l:sphericalharmonics}\tagat{0K47}\nobreak 
Let $Y\in\mathcal H_k$, and let $\|\cdot\|$ be the norm of $L^2(S)$.
\begin{enumerate}
\item[(a)] With a number $C$ that depends only on $n$ we have
\begin{equation}\label{e:supnorm}
\sup_S|Y|\le(d_k/c_n)^{1/2}\,\|Y\|\le C(1+k)^{(n-2)/2}\,\|Y\| .
\end{equation}
\item[(b)] If $h$ is a smooth function on an open interval in $(0,\infty)$, then
\begin{equation}\label{e:radiallaplace}
\Delta\bigl(h(|x|)\,Y(x/|x|)\bigr)=\Bigl(h''+\frac{n-1}rh'-\frac{k(k+n-2)}{r^2}h\Bigr)(|x|)\;Y(x/|x|) .
\end{equation}
\item[(c)] If $k\ge1$, then for $x\ne0$
\begin{equation}\label{e:kelvinharmonic}
Y(\partial)E(x)=(-1)^{k-1}\,2^{k-2}\,\pi^{-n/2}\,\Gamma\bigl(\tfrac n2+k-1\bigr)\,Y(x)\,|x|^{2-n-2k} .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) follows from the inequality of Cauchy and Schwarz, because $Y(\omega)=\int_SZ_k(\omega,\eta)Y(\eta)\,d\eta$ and $\int_S|Z_k(\omega,\eta)|^2d\eta=Z_k(\omega,\omega)$. For $h(r)=r^kg(r)$ the function in (b) is $g(|x|)Y(x)$, and \eqref{e:radiallaplace} follows from $\sum_ix_i\partial_iY=kY$.

(c) This is the case $f(s)=s^{1-n/2}$, or $f(s)=\log s$ for $n=2$, of the formula $Y(\partial)f(|x|^2)=2^kf^{(k)}(|x|^2)\,Y(x)$ for smooth functions $f$ on $(0,\infty)$. To prove it we expand $f(|x|^2+2\langle x,y\rangle+|y|^2)$ in powers of $y$, apply $Y(\partial_y)$ and set $y=0$. A term $|y|^2R(y)$ gives $R(\partial)(\Delta Y)(0)=0$ if $R$ is homogeneous of degree $k-2$. Only $2^k\langle x,y\rangle^kf^{(k)}(|x|^2)/k!$ is left, and $Y(\partial_y)\langle x,y\rangle^k=k!\,Y(x)$.
\end{proof}

\begin{theorem}[Laurent series]\label{t:laurent}\tagat{0K48}\index{Laurent series of harmonic functions}\nobreak 
Let $0\le r_1<r_2\le\infty$, and let $u$ be a harmonic function for $r_1<|x|<r_2$. There are unique polynomials $P_k,Q_k\in\mathcal H_k$ for $k=0,1,2,\dots$ with
\begin{equation}\label{e:laurent}
u=\sum_{k\ge0}P_k+\sum_{k\ge0}Q_k(\partial)E .
\end{equation}
The first series converges for $|x|<r_2$ and the second one for $|x|>r_1$, uniformly on compact sets together with all derivatives. If $u$ is harmonic for $|x|<r_2$, then $Q_k=0$ for all $k$.
\end{theorem}

\begin{proof}
Let $Y\in\mathcal H_k$ and $f(r)=\int_Su(r\omega)\,\overline{Y(\omega)}\,d\omega$. For $h\in C_c^\infty((r_1,r_2))$ the integral of $u\,\Delta(h(|x|)\overline Y(x/|x|))$ is $0$. By \eqref{e:radiallaplace} and integration by parts with respect to $r$ this means that $f''+\frac{n-1}rf'-\frac{k(k+n-2)}{r^2}f=0$. The solutions of this equation are the functions $ar^k+br^{2-n-k}$, and $a+b\log r$ for $n=2$ and $k=0$. So
\[
u(r\omega)=\sum_{k\ge0}F_k(r,\omega),\qquad F_k(r,\omega)=r^kY_k(\omega)+r^{2-n-k}Y_k'(\omega),
\]
in $L^2(S)$ for every $r$, with $Y_k,Y_k'\in\mathcal H_k$ that do not depend on $r$. For $n=2$ and $k=0$ the second term is $Y_0'\log r$.

Let $r_1<r<s<r_2$, and let $M$ be the larger one of the norms of $u(r\,\cdot\,)$ and $u(s\,\cdot\,)$ in $L^2(S)$. Then $F_k(r,\cdot)$ and $F_k(s,\cdot)$ have at most the norm $M$. Let $\nu=n-2+2k$, and let $k\ge1$ if $n=2$, so that $\nu>0$. From
\begin{align*}
(s^\nu-r^\nu)\,Y_k&=s^{\nu-k}F_k(s,\cdot)-r^{\nu-k}F_k(r,\cdot),\\
(r^{-\nu}-s^{-\nu})\,Y_k'&=r^{-k}F_k(r,\cdot)-s^{-k}F_k(s,\cdot)
\end{align*}
we get $\|Y_k\|\le CMs^{-k}$ and $\|Y_k'\|\le CMr^{\nu-k}$, where $C$ depends only on $r/s$. We consider $Y_k$ and $Y_k'$ as polynomials. By \eqref{e:supnorm} the series $\sum Y_k$ converges uniformly for $|x|\le s'$ if $s'<s$, and the series $\sum|x|^{-\nu}Y_k'$ converges uniformly for $|x|\ge r'$ if $r'>r$. All terms are harmonic. By Proposition~\ref{p:fundamentalsolution}(c) the series converge with all derivatives. Since $r$ and $s$ are arbitrary, this holds for $|x|<r_2$ and for $|x|>r_1$. The sum of the two series is a continuous function with the same expansion on every sphere as $u$. So it is $u$. By \eqref{e:kelvinharmonic} the terms of the second series have the form $Q_k(\partial)E$; for $n=2$ and $k=0$ we take $Q_0=2\pi Y_0'$.

The coefficients $a$ and $b$ of $f(r)=ar^k+br^{2-n-k}$ are determined by $f$. This gives the uniqueness. If $u$ is harmonic for $|x|<r_2$, then $f$ is bounded for $r\to0$, and $b=0$.
\end{proof}

\begin{theorem}\label{t:onesidedgrowth}\tagat{0K49}\nobreak 
Let $u$ be a real harmonic function with the series \eqref{e:laurent}, and let $m\ge0$ be a real number.
\begin{enumerate}
\item[(a)] Let $r_2=\infty$. If there is a number $C$ with $u(x)\le C|x|^m$ for all large $|x|$, then $P_k=0$ for all $k>m$.
\item[(b)] Let $r_1=0$. If there is a number $C$ with $u(x)\ge-C|x|^{2-n-m}$ for all small $|x|$, then $Q_k=0$ for all $k>m$.
\item[(c)] \textup{(B\^ocher)} If $r_1=0$ and $u\ge0$, then $u=h+cE$ with a number $c\le0$ and a harmonic function $h$ in the ball $|x|<r_2$.
\item[(d)] \textup{(Liouville)} If $u$ is harmonic on $\mathbb R^n$ and $u(x)\le C(1+|x|)^m$, then $u$ is a polynomial of degree at most $m$.
\end{enumerate}
\end{theorem}

\begin{proof}
By Theorem~\ref{t:laurent} $M_u(0,r)=a+b\,e(r)$ with constants $a$ and $b$. In (a) we use $|u|=2\max(u,0)-u$. For large $r$ this gives $\int_S|u(r\omega)|\,d\omega\le C'r^m(1+\log r)$. If $Y\in\mathcal H_k$, then the function $\int_Su(r\omega)\overline{Y(\omega)}\,d\omega$ has the same bound with another constant. It is a linear combination of $r^k$ and $r^{2-n-k}$. So the coefficient of $r^k$ is $0$ if $k>m$. In (b) we use $|u|=u+2\max(-u,0)$ in the same way. For small $r$ we get the bound $C'r^{2-n-m}(1+|\log r|)$, and the coefficient of $r^{2-n-k}$ is $0$ if $k>m$. In (c) we have $Q_k=0$ for $k>0$ by (b), and $u=h+Q_0E$. Since $h$ is bounded near $0$ and $E(x)\to-\infty$ for $x\to0$, we get $Q_0\le0$. Finally (d) follows from (a), because $u=\sum P_k$.
\end{proof}

The proof shows more. Let $m>0$. If in (a) the upper limit of $|x|^{-m}u(x)$ for $|x|\to\infty$ is at most $0$, then the integrals of $|u(r\omega)|$ over $S$ are $o(r^m)$, and $P_k=0$ for all $k\ge m$. If in (b) the lower limit of $|x|^{n-2+m}u(x)$ for $x\to0$ is at least $0$, then in the same way $Q_k=0$ for all $k\ge m$.

For example, let $u$ be harmonic for $0<|x|<R$ and $u(x)/E(x)\to0$ for $x\to0$. Then (b) for the real and the imaginary part gives $Q_k=0$ for $k>0$, and also $Q_0=0$. So $u$ extends to a harmonic function in the ball. A nonnegative harmonic function on $\mathbb R^n\setminus\{0\}$ has the form $a+cE$ by (a) for $-u$ and by (b), and it is constant if $n=2$.

In the plane Liouville's theorem for $m=0$ is also true for subharmonic functions: a subharmonic function $v$ on $\mathbb R^2$ that is bounded above is constant. For let $\mu=\Delta v$ and $v(x)>-\infty$. By Theorem~\ref{t:subharmonic}(c) $M_v(x,r)-v(x)=\int_0^r\frac{\mu(B(x,t))}{2\pi t}\,dt$. If $\mu\ne0$, then the right side converges to $\infty$ for $r\to\infty$, but the left side is bounded above. So $v$ is harmonic, and (d) applies. For $n\ge3$ the function $\max(E,-1)$ is subharmonic and bounded.

Let $u$ be harmonic for $0<|x|<R$. It is the restriction of a distribution $\tilde u$ on the ball $|x|<R$ if and only if only finitely many of the $Q_k$ are different from $0$. For if $\tilde u$ is given, then $\Delta\tilde u=T(\partial)\delta$ near $0$ with a polynomial $T$, by Theorem~\ref{t:pointsupport}, and $\tilde u-T(\partial)E$ is harmonic near $0$. By Lemma~\ref{l:harmonicdecomposition} $T$ is a sum of polynomials $|\xi|^{2j}Q(\xi)$ with harmonic homogeneous $Q$, and $\Delta^jQ(\partial)E=0$ for $x\ne0$ and $j\ge1$. If $u$ is real, then by (b) this condition is also equivalent to an estimate $u(x)\ge-C|x|^{-N}$ for all small $|x|$.

The Taylor series of a harmonic function shows more than its analyticity. We write $z\cdot w=\sum z_jw_j$ for $z,w\in\mathbb C^n$.

\begin{theorem}\label{t:lieball}\tagat{0K4A}\nobreak 
For $z\in\mathbb C^n$ let $L(z)=\bigl(|z|^2+(|z|^4-|z\cdot z|^2)^{1/2}\bigr)^{1/2}$.
\begin{enumerate}
\item[(a)] If $P$ is a homogeneous polynomial of degree $k$ with complex coefficients, then $|P(z)|\le L(z)^k\max_S|P|$ for all $z\in\mathbb C^n$.
\item[(b)] Every harmonic function in the ball $\{x\in\mathbb R^n:|x|<R\}$ extends to a holomorphic function in the set $\{z\in\mathbb C^n:L(z)<R\}$. If $L(\zeta)=R$, then there is an $\omega\in S$ for which the extension of the function $E(x-R\omega)$ is unbounded near $\zeta$.
\end{enumerate}
\end{theorem}

\begin{proof}
We can write $z=e^{i\theta}(x+iy)$ with $x,y\in\mathbb R^n$ and $\theta\in\mathbb R$ such that $(x+iy)\cdot(x+iy)=|z\cdot z|$. Then $\langle x,y\rangle=0$, $|x|\ge|y|$ and $L(z)=|x|+|y|$.

(a) We may assume that $\theta=0$. So $z=ae_1+ibe_2$ with orthonormal vectors $e_1,e_2\in\mathbb R^n$ and $a\ge b\ge0$, and by continuity we may assume that $a>b$. Let $\rho=(a^2-b^2)^{1/2}$ and $a=\rho\cosh\tau$, $b=\rho\sinh\tau$. The function $p(t)=P(e_1\cos t+e_2\sin t)$ has the form $\sum_{|j|\le k}c_je^{ijt}$, and $|p(t)|\le M=\max_S|P|$ for real $t$. The polynomial $q(w)=\sum_{|j|\le k}c_jw^{k+j}$ satisfies $|q(w)|\le M$ for $|w|=1$, and hence for $|w|\le1$. For $w=e^{-\tau}$ this gives $|p(i\tau)|=|w^{-k}q(w)|\le e^{k\tau}M$. Since $\cos i\tau=\cosh\tau$ and $\sin i\tau=i\sinh\tau$, we have $P(z)=\rho^kp(i\tau)$, and $\rho e^\tau=a+b=L(z)$.

(b) Let $u=\sum P_k$ be the series in Theorem~\ref{t:laurent}. By its proof there is for every $s<R$ a number $C$ with $\max_S|P_k|\le C(1+k)^{(n-2)/2}s^{-k}$. By (a) the series converges uniformly for $L(z)\le s'$ if $s'<s$. The sum is holomorphic for $L(z)<R$.

Let $L(\zeta)=R$. We write $\zeta=e^{i\theta}(x+iy)$ as before, so that $|x|+|y|=R$. Let $\omega=\frac x{|x|}\cos\theta-\frac y{|y|}\sin\theta$, where for $y=0$ we replace $y/|y|$ by a unit vector that is orthogonal to $x$. Then
\begin{align*}
&(\zeta-R\omega)\cdot(\zeta-R\omega)=e^{2i\theta}(|x|^2-|y|^2)-2Re^{i\theta}(|x|\cos\theta-i|y|\sin\theta)+R^2\\
&\quad=Re^{i\theta}\bigl(e^{i\theta}(|x|-|y|)+e^{-i\theta}(|x|+|y|)-2|x|\cos\theta+2i|y|\sin\theta\bigr)=0 .
\end{align*}
Let $F$ be the holomorphic extension of $E(x-R\omega)$ and $q(z)=(z-R\omega)\cdot(z-R\omega)$. The function $q^{n-2}F^2$ for $n\ge3$ and the function $e^{-4\pi F}q$ for $n=2$ are constants different from $0$ for real $z$, and hence for $L(z)<R$. Since $q(t\zeta)\to0$ for $t\to1$, $F(t\zeta)$ is not bounded for $t<1$.
\end{proof}

\subsection*{Notes}

Proposition~\ref{p:fundamentalsolution} is in \cite[Theorems~4.4.1 and~4.4.2]{HorI}. Theorem~\ref{t:laurent} for $n\ge3$ is in the book of Axler, Bourdon and Ramey \cite[10.1]{ABR01}. The formula for $Y(\partial)f(|x|^2)$ is due to Hobson \cite{Hob92}. B\^ocher's theorem with two other proofs and Liouville's theorem with a bound from one side are there too \cite[3.9, 9.10, 9.11]{ABR01}; the last two are the case $m=1$ of the remark after Theorem~\ref{t:onesidedgrowth}. Futamura, Kishi and Mizuta proved a theorem of this kind for polyharmonic functions, after Armitage \cite{FKM01}. Kiselman determined for every convex open set $X\subseteq\mathbb R^n$ the largest convex open set in $\mathbb C^n$ to which all harmonic functions in $X$ extend \cite[p.~354]{Kis69}. For the ball it is the set in Theorem~\ref{t:lieball}(b). Siciak proved Theorem~\ref{t:lieball}(b) with the same functions $E(x-R\omega)$ \cite[Theorem~D]{Sic74}. He derives the extension from a theorem of Hua that contains (a), and he finds one harmonic function in the ball that has no holomorphic extension to a larger domain.

\section{Potentials and Poisson's formula}\label{s:potentials}

We solve the equation $\Delta u=f$ on $\mathbb R^n$ by the potential $E*f$, and we study this potential at infinity and its second derivatives. Then we turn to boundary values. The harmonic functions with polynomial growth in the unit ball are the Poisson integrals of the distributions on the sphere. For the half-space we solve the boundary value problem for bounded continuous functions, and we determine all nonnegative harmonic functions and all subharmonic functions $v$ with a bound $v(x)\le C_0+C_1x_n$.

As in \hyperref[s:laplace]{Section~7.1} let $n\ge2$, let $S$ be the unit sphere in $\mathbb R^n$, $d\omega$ its surface measure and $c_n$ its area, and let $E(x)=e(|x|)$ be the fundamental solution of $\Delta$ with $e'(t)=t^{1-n}/c_n$. Let $\mathcal H_k$ be the space of the homogeneous harmonic polynomials of degree $k$, $d_k$ its dimension, and $Z_k(\omega,\eta)$ the kernel of the orthogonal projection of $L^2(S)$ onto $\mathcal H_k$. We have $|Z_k|\le d_k/c_n\le C(1+k)^{n-2}$.

\subsection*{Potentials}

Let $f\in\mathcal E'(\mathbb R^n)$. The distribution $E*f$ is a solution of $\Delta u=f$. If $f$ is a measure that is invariant under rotations, then $E*f(x)=\int e(\max(|x|,|y|))\,df(y)$ by Lemma~\ref{l:newton}(b). So a homogeneous spherical shell acts at the points outside like a point mass in its centre, and it does not act inside. In general the harmonic moments of $f$ determine $E*f$ outside of a ball that contains the support of $f$.

\begin{theorem}\label{t:multipole}\tagat{0K4B}\index{multipole expansion}\nobreak 
Let $f\in\mathcal E'(\mathbb R^n)$, and let the support of $f$ be contained in the ball $|x|\le R$.
\begin{enumerate}
\item[(a)] For $|x|>R$ we have $E*f=\sum_{k\ge0}Q_k(\partial)E$, where $Q_k\in\mathcal H_k$ is the polynomial with $Q_k(\partial)P=(-1)^kf(P)$ for all $P\in\mathcal H_k$.
\item[(b)] If $n\ge3$, then $E*f$ is the only distribution $u$ on $\mathbb R^n$ with $\Delta u=f$ and $u(x)\to0$ for $|x|\to\infty$. If $n=2$, then $E*f$ is the only one with $\Delta u=f$ and $u(x)-\frac{f(1)}{2\pi}\log|x|\to0$ for $|x|\to\infty$.
\item[(c)] Let $m\ge1$. We have $E*f(x)=O(|x|^{2-n-m})$ for $|x|\to\infty$ if and only if $f(P)=0$ for all harmonic polynomials $P$ of a degree less than $m$. The support of $E*f$ is compact if and only if $f(P)=0$ for all harmonic polynomials $P$.
\end{enumerate}
\end{theorem}

\begin{proof}
For $|x|>R$ the function $E*f(x)-f(1)E(x)$ is the value of $f$ at the function $y\mapsto E(x-y)-E(x)$. For $|x|\to\infty$ this function and its derivatives with respect to $y$ converge to $0$ uniformly for $|y|\le R+1$. So $E*f-f(1)E$ converges to $0$. In the series of Theorem~\ref{t:laurent} for $u=E*f$ and $|x|>R$ all $P_k$ are $0$, because otherwise $\int_Su(r\omega)\overline{P_k(\omega)}\,d\omega$ would contain the term $r^k\|P_k\|^2$. Let $P\in\mathcal H_k$, and let $\chi\in C_c^\infty(\mathbb R^n)$ be $1$ near the ball $|x|\le R$. Then $f(P)=u(\Delta(\chi P))$, and $\Delta(\chi P)$ vanishes near this ball. So we can insert the series $\sum_jQ_j(\partial)E$ for $u$. We have
\[
(Q_j(\partial)E)(\Delta(\chi P))=(Q_j(\partial)\delta)(\chi P)=(-1)^j(Q_j(\partial)P)(0) .
\]
This is $0$ for $j\ne k$, and we get $f(P)=(-1)^kQ_k(\partial)P$. This condition determines $Q_k$ in $\mathcal H_k$, because $\overline Q(\partial)Q>0$ for $Q\ne0$, where $\overline Q$ has the conjugate coefficients.

(b) The difference of two such solutions is a harmonic function on $\mathbb R^n$ that converges to $0$ for $|x|\to\infty$. It is $0$ by Theorem~\ref{t:onesidedgrowth}(d).

(c) If $u=O(|x|^{2-n-m})$, then the integrals $\int_Su(r\omega)\overline{Y(\omega)}\,d\omega$ show that $Q_k=0$ for $k<m$. Conversely let $Q_k=0$ for $k<m$, and let $r>R$. By the proof of Theorem~\ref{t:laurent} $|Q_k(\partial)E(x)|\le C(1+k)^{(n-2)/2}(r/|x|)^{n-2+k}$. The sum over $k\ge m$ is $O(|x|^{2-n-m})$. By (a) $Q_k=0$ is equivalent to $f(P)=0$ for all $P\in\mathcal H_k$. If all $Q_k$ are $0$, then $E*f=0$ for $|x|>R$; and if the support of $E*f$ is compact, then all $Q_k$ are $0$.
\end{proof}

\begin{corollary}\label{c:harmonicdecomposition}\tagat{0K4C}\nobreak 
Let $X\subseteq\mathbb R^n$ be open, $K\subset X$ compact, and $u$ a harmonic function in $X\setminus K$. There are unique harmonic functions $v$ in $X$ and $w$ in $\mathbb R^n\setminus K$ with $u=v+w$ in $X\setminus K$ and $w(x)\to0$ for $|x|\to\infty$; if $n=2$, then the last condition is replaced by $w(x)-c\log|x|\to0$ with some number $c$.
\end{corollary}

\begin{proof}
Let $\chi\in C_c^\infty(X)$ be $1$ near $K$. The function $(1-\chi)u$, which we define to be $0$ on $K$, is smooth in $X$. The function $g=\Delta((1-\chi)u)$ vanishes near $K$ and outside the support of $\chi$. So $g\in C_c^\infty(X\setminus K)$, and we take $v=(1-\chi)u-E*g$ and $w=\chi u+E*g$. If $v'$ and $w'$ have the same properties, then $v-v'$ and $w'-w$ define a harmonic function on $\mathbb R^n$. By Theorem~\ref{t:onesidedgrowth}(d) it is constant, and hence it is $0$.
\end{proof}

\begin{theorem}\label{t:potentials}\tagat{0K4D}\nobreak 
Let $f$ be a bounded measurable function on $\mathbb R^n$ with compact support, and let $u=E*f$.
\begin{enumerate}
\item[(a)] $u\in C^1(\mathbb R^n)$ and $\partial_iu=(\partial_iE)*f$. There is a number $C$ with $|\partial_iu(x)-\partial_iu(y)|\le C|x-y|\log\frac1{|x-y|}$ if $|x-y|\le\frac12$.
\item[(b)] Let $0<\gamma<1$ and $|f(x)-f(y)|\le H|x-y|^\gamma$ for all $x,y\in\mathbb R^n$. Then $u\in C^2(\mathbb R^n)$, and
\begin{gather*}
\partial_i\partial_ju(x)=\frac{\delta_{ij}}n\,f(x)+\lim_{\eps\to0}\int_{|x-y|>\eps}K_{ij}(x-y)f(y)\,dy,\\
|\partial_i\partial_ju(x)-\partial_i\partial_ju(y)|\le\frac{C_n}{\gamma(1-\gamma)}\,H\,|x-y|^\gamma
\end{gather*}
with $K_{ij}(x)=\frac1{c_n}\bigl(\delta_{ij}|x|^{-n}-n\,x_ix_j\,|x|^{-n-2}\bigr)$ and a number $C_n$ that depends only on $n$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) The functions $E$ and $\partial_iE$ are locally integrable. So $u$ and $(\partial_iE)*f=\partial_iu$ are continuous. Let $t=|x-y|$, let the support of $f$ be contained in the ball $|z|\le R$, and let $x$ be in the ball $|x|\le R+1$. The part of the integral of $|\partial_iE(x-z)-\partial_iE(y-z)|$ over $|x-z|<2t$ is at most $Ct$. For $|x-z|\ge2t$ the integrand is at most $Ct|x-z|^{-n}$, and the integral over $2t\le|x-z|\le2R+1$ is at most $Ct(1+\log\frac1t)$. On the set $|z|>R+\frac12$ the derivatives of $\partial_iu$ are bounded. This gives the estimate if $|x|$ and $|y|$ are both larger than $R+1$.

(b) By Example~\ref{x:pointsources}(1) $\partial_i\partial_jE$ is the sum of $\frac{\delta_{ij}}n\delta$ and the principal value of $K=K_{ij}$. This function is homogeneous of degree $-n$, and its integral over $S$ is $0$. So the integral of $K$ over every shell with the centre $0$ is $0$. Let $g_\eps(x)$ be the integral of $K(x-y)f(y)$ over $|x-y|>\eps$. For $\eps<\eps'$ we have
\[
|g_\eps(x)-g_{\eps'}(x)|=\Bigl|\int_{\eps<|x-y|\le\eps'}K(x-y)\bigl(f(y)-f(x)\bigr)\,dy\Bigr|\le CH\,\frac{\eps'^\gamma}\gamma .
\]
So $g_\eps$ converges uniformly to a continuous function $g$, and $\partial_i\partial_ju=\frac{\delta_{ij}}nf+g$.

Let $t=|x-x'|>0$. For large $N$ the function $f$ vanishes at all $y$ with $|x-y|>N-t$, and
\begin{align*}
g(x)&=\int_{|x-y|<N}K(x-y)\bigl(f(y)-f(x)\bigr)\,dy,\\
g(x')&=\int_{|x-y|<N}K(x'-y)\bigl(f(y)-f(x')\bigr)\,dy+o(1)
\end{align*}
for $N\to\infty$, because the balls with the centres $x$ and $x'$ and the radius $N$ differ only by a set on which the integral of $|K(x'-y)|$ is at most $Ct/N$. The parts of the two integrals over $|x-y|<3t$ are at most $CHt^\gamma/\gamma$. On $D=\{y:3t\le|x-y|<N\}$ the difference of the integrands is
\[
\bigl(K(x-y)-K(x'-y)\bigr)\bigl(f(y)-f(x)\bigr)+\bigl(f(x')-f(x)\bigr)K(x'-y) .
\]
Here $|K(x-y)-K(x'-y)|\le Ct|x-y|^{-n-1}$. So the integral of the first term is at most $CHt\int_{3t}^\infty\rho^{\gamma-2}d\rho\le CHt^\gamma/(1-\gamma)$. The set $D$ differs from the shell $4t\le|x'-y|<N-t$, on which the integral of $K(x'-y)$ is $0$, only by points with $2t\le|x'-y|<4t$ or $N-t\le|x'-y|\le N+t$. So the integral of $K(x'-y)$ over $D$ is bounded, and the integral of the second term is at most $CHt^\gamma$.
\end{proof}

Let $u$ be a distribution on an open set $X$ for which $f=\Delta u$ is locally H\"older continuous with an exponent $\gamma\in(0,1)$. Then $u\in C^2(X)$, and the second derivatives of $u$ are locally H\"older continuous with the same exponent. For if $\chi\in C_c^\infty(X)$, then $u-E*(\chi f)$ is harmonic where $\chi=1$.

\begin{example}\label{x:notctwo}\tagat{0K4E}\nobreak 
For continuous $f$ the potential $E*f$ does not always belong to $C^2$. Let $g(r)=\log\log\frac1r$ and $v(x)=x_1x_2\,g(|x|)$ for $0<|x|<\frac12$, and $v(0)=0$. Since $x_1x_2\in\mathcal H_2$, we have
\[
\Delta v=x_1x_2\Bigl(g''+\frac{n+3}rg'\Bigr)(|x|)=\frac{x_1x_2}{|x|^2}\Bigl(\frac{n+2}{\log|x|}-\frac1{(\log|x|)^2}\Bigr)
\]
for $x\ne0$. The function $v$ belongs to $C^1$, and its second derivatives for $x\ne0$ are locally integrable near $0$. So this formula is also true for the distribution $\Delta v$, which is a continuous function with the value $0$ at $0$. But $\partial_1\partial_2v-g(|x|)$ is bounded, and $g(|x|)\to\infty$ for $x\to0$. With $\chi\in C_c^\infty$, $\chi=1$ near $0$ and a small support, $f=\Delta(\chi v)$ is continuous with compact support, and $E*f=\chi v$ is not in $C^2$.
\end{example}

The factor $1/(\gamma(1-\gamma))$ in Theorem~\ref{t:potentials}(b) has the right order for $\gamma\to0$ and for $\gamma\to1$. Let $k=2$ in the first case and $k=3$ in the second case, let $Y\in\mathcal H_k$, $Y\ne0$, $a=\gamma+2-k$, and let $v=\chi\,Y\,(|x|^a-1)/a$ with $\chi$ as in Example~\ref{x:notctwo}. Near $0$ the function $f=\Delta v=(n+k+\gamma)\,|x|^{\gamma-k}\,Y$ is homogeneous of degree $\gamma$. So it satisfies the condition in (b) with a number $H$ that does not depend on $\gamma$, and $v=E*f$. But for $\omega\in S$ and $t\to0$ the quotient of $\partial_i\partial_jv(t\omega)-\partial_i\partial_jv(0)$ and $t^\gamma$ converges to $\frac1a\,\partial_i\partial_j(|x|^aY)(\omega)$. Here $|a|$ is $\gamma$ or $1-\gamma$, and the derivatives converge to those of $Y$ for $a\to0$.

\subsection*{Harmonic functions in the ball}

We first describe the distributions on the sphere. For $\varphi\in C^\infty(S)$ and $f\in\mathcal D'(S)$ let
\[
\varphi_k(\omega)=\int_SZ_k(\omega,\eta)\,\varphi(\eta)\,d\eta,\qquad f_k(\omega)=f(Z_k(\omega,\,\cdot\,)) .
\]
These functions belong to $\mathcal H_k$, and $\varphi=\sum\varphi_k$ in $L^2(S)$.

\begin{proposition}\label{p:sphericalseries}\tagat{0K4F}\nobreak 
\begin{enumerate}
\item[(a)] If $\varphi\in C^\infty(S)$, then the norms $\|\varphi_k\|_{L^2(S)}$ decrease faster than every power of $k$, and $\sum\varphi_k$ converges to $\varphi$ in $C^\infty(S)$.
\item[(b)] If $f\in\mathcal D'(S)$, then there are numbers $C$ and $N$ with $\|f_k\|_{L^2(S)}\le C(1+k)^N$ for all $k$, and $f=\sum f_k$ in $\mathcal D'(S)$. Conversely, every sequence of functions $f_k\in\mathcal H_k$ with such a bound comes from exactly one $f\in\mathcal D'(S)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\Delta_S\varphi$ be the restriction of $\Delta(\varphi(x/|x|))$ to $S$. Then
\[
\Delta\bigl(h(|x|)\varphi(x/|x|)\bigr)=\Bigl(h''+\frac{n-1}rh'\Bigr)(|x|)\,\varphi(x/|x|)+\frac{h(|x|)}{|x|^2}\,(\Delta_S\varphi)(x/|x|) .
\]
We multiply this by $h_1(|x|)Y(x/|x|)$ with $h,h_1\in C_c^\infty((0,\infty))$ and $Y\in\mathcal H_k$, and integrate over $\mathbb R^n$. Since $\Delta$ and the operator $h''+\frac{n-1}rh'$ with respect to the measure $r^{n-1}dr$ are symmetric, we get $\int_SY\Delta_S\varphi\,d\omega=\int_S\varphi\,\Delta_SY\,d\omega$. By Lemma~\ref{l:sphericalharmonics}(b) $\Delta_SY=-k(k+n-2)Y$. So the component of $\Delta_S^j\varphi$ in $\mathcal H_k$ is $(-k(k+n-2))^j\varphi_k$, and $\|\varphi_k\|\le(k(k+n-2))^{-j}\|\Delta_S^j\varphi\|$ for $k\ge1$. For the polynomials $Y\in\mathcal H_k$ and $\omega\in S$ Proposition~\ref{p:fundamentalsolution}(d) with $r=1/(k+1)$ gives
\begin{equation}\label{e:sphericalderivatives}
|\partial^\alpha Y(\omega)|\le C_\alpha(k+1)^{|\alpha|}\sup_{|x|\le1+1/(k+1)}|Y(x)|\le C_\alpha\,e\,(k+1)^{|\alpha|}\sup_S|Y| .
\end{equation}
With Lemma~\ref{l:sphericalharmonics}(a) it follows that $\sum\varphi_k$ converges in $C^\infty(S)$. This proves (a).

For $f\in\mathcal D'(S)$ there are $C$ and $m$ such that $|f(Y)|\le C\sum_{|\alpha|\le m}\sup_S|\partial^\alpha Y|$ for all polynomials $Y$. So \eqref{e:sphericalderivatives} for $Z_k(\omega,\cdot)$ gives the bound for $f_k$, because $|Z_k|\le d_k/c_n$. For $\varphi\in C^\infty(S)$ we have $f(\varphi)=\sum f(\varphi_k)$ by (a), and $f(\varphi_k)=\int_Sf_k\varphi\,d\omega$. Conversely, if the $f_k$ satisfy such a bound, then $\sum\int_Sf_k\varphi\,d\omega=\sum\int_Sf_k\varphi_k\,d\omega$ converges by (a) for all $\varphi$ and defines a distribution, by Theorem~\ref{t:limits}. Its components are the $f_k$.
\end{proof}

For $|x|<1$ and $\omega\in S$ let
\[
\Pi(x,\omega)=\frac{1-|x|^2}{c_n\,|x-\omega|^n} .
\]
This is \emph{Poisson's kernel}\index{Poisson's kernel}. The \emph{Poisson integral}\index{Poisson integral} of a distribution $f$ on $S$ is the function $x\mapsto f(\Pi(x,\,\cdot\,))$ in the unit ball.

\begin{theorem}\label{t:poissonintegral}\tagat{0K4G}\index{Poisson's formula for the ball}\nobreak 
\begin{enumerate}
\item[(a)] Let $f\in\mathcal D'(S)$, and let $u$ be its Poisson integral. Then $u$ is harmonic, there are numbers $C$ and $N$ with $|u(x)|\le C(1-|x|)^{-N}$, and $u(r\,\cdot\,)\to f$ in $\mathcal D'(S)$ for $r\to1$.
\item[(b)] Let $u$ be a harmonic function in the unit ball with $|u(x)|\le C(1-|x|)^{-N}$, or a real harmonic function with $u(x)\ge-C(1-|x|)^{-N}$. Then $u$ is the Poisson integral of exactly one distribution $f$ on $S$.
\item[(c)] In this case $f$ is a positive measure if and only if $u\ge0$, and $f$ is a continuous function if and only if $u$ extends to a continuous function on the closed ball. The extension is then equal to $f$ on $S$.
\end{enumerate}
\end{theorem}

\begin{proof}
From $1-|x|^2=-|x-\omega|^2-2\langle x-\omega,\omega\rangle$ we see that $\Pi(\,\cdot\,,\omega)$ is a linear combination of $|x-\omega|^{2-n}$ and of derivatives of $E(x-\omega)$. So it is harmonic. The integral of $\Pi(x,\omega)$ over $S$ is a harmonic function of $x$ that is invariant under rotations. By Theorem~\ref{t:laurent} it is constant, and its value at $0$ is $1$. Moreover $\Pi>0$, and $\Pi(x,\omega)\to0$ for $|x|\to1$ uniformly for $|x-\omega|\ge\eta$, for every $\eta>0$. Hence the Poisson integral of a continuous function $f$ has a continuous extension to the closed ball that is equal to $f$ on $S$.

For $Y\in\mathcal H_k$ the Poisson integral is $Y(x)$, because both functions are harmonic with the same boundary values, and the maximum principle holds by Theorem~\ref{t:weyl}. So for $x=r\eta$ with $\eta\in S$ and $0\le r<1$ we have
\[
\Pi(r\eta,\,\cdot\,)=\sum_{k\ge0}r^kZ_k(\eta,\,\cdot\,)
\]
in $L^2(S)$, and by \eqref{e:sphericalderivatives} also in $C^\infty(S)$. Therefore $u(r\eta)=\sum r^kf_k(\eta)$ for $f\in\mathcal D'(S)$. By Proposition~\ref{p:sphericalseries} and Lemma~\ref{l:sphericalharmonics}(a) there is an $N$ with $|u(r\eta)|\le C\sum(1+k)^{N-1}r^k\le C'(1-r)^{-N}$, and the series converges uniformly for $r\le r_0<1$. So $u$ is harmonic. For $\varphi\in C^\infty(S)$ the integral of $u(r\eta)\varphi(\eta)$ is $\sum r^k\int_Sf_k\varphi_k\,d\omega$, and it converges to $\sum\int_Sf_k\varphi_k\,d\omega=f(\varphi)$ for $r\to1$. This proves (a).

(b) By Theorem~\ref{t:laurent} $u(r\omega)=\sum r^kP_k(\omega)$ with $P_k\in\mathcal H_k$. Let $k\ge0$ and $r=1-\frac1{k+2}$. Then $r^{-k}\le e$. In the first case $r^k\|P_k\|_{L^2(S)}\le\|u(r\,\cdot\,)\|_{L^2(S)}\le C'(k+2)^N$. In the second case
\[
\int_S|u(r\omega)|\,d\omega=c_nu(0)+2\int_S\max(-u(r\omega),0)\,d\omega\le C'(k+2)^N ,
\]
and with Lemma~\ref{l:sphericalharmonics}(a)
\begin{align*}
r^k\|P_k\|_{L^2(S)}^2&=\int_Su(r\omega)\,\overline{P_k(\omega)}\,d\omega\le C'(k+2)^N\sup_S|P_k|\\
&\le C''(k+2)^{N+(n-2)/2}\,\|P_k\|_{L^2(S)} .
\end{align*}
In both cases Proposition~\ref{p:sphericalseries}(b) gives a distribution $f$ with $f_k=P_k$, and $u$ is its Poisson integral. By (a) $f$ is the limit of $u(r\,\cdot\,)$, and so it is unique.

(c) If $f$ is a positive measure, then $u\ge0$, because $\Pi>0$. If $u\ge0$, then $f$ is a limit of nonnegative functions, and it is a positive measure by Theorem~\ref{t:positivemeasure}. If $u$ has a continuous extension to the closed ball, then $u(r\,\cdot\,)$ converges uniformly on $S$, and the limit is $f$. The converse has been shown at the beginning of the proof.
\end{proof}

\begin{corollary}[Harnack]\label{c:harnack}\tagat{0K4H}\index{Harnack's inequality}\nobreak 
\begin{enumerate}
\item[(a)] Let $u\ge0$ be harmonic for $|x|<R$. For $|x|=r<R$ we have
\[
\frac{R^{n-2}(R-r)}{(R+r)^{n-1}}\,u(0)\le u(x)\le\frac{R^{n-2}(R+r)}{(R-r)^{n-1}}\,u(0) ,
\]
and these factors are the best possible ones.
\item[(b)] Let $X$ be a connected open set and $x_0\in X$. Every sequence of nonnegative harmonic functions $u_j$ on $X$ for which the numbers $u_j(x_0)$ are bounded has a subsequence that converges in $C^\infty(X)$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) We may assume that $R=1$. Then $\frac{1-r^2}{(1+r)^n}\le c_n\Pi(x,\omega)\le\frac{1-r^2}{(1-r)^n}$, and we integrate over $\omega$ with respect to the measure $f$ in Theorem~\ref{t:poissonintegral}(c), which satisfies $f(1)=c_nu(0)$. For $u=\Pi(\,\cdot\,,\omega)$ there is equality on one side at $x=r\omega$, and on the other side at $x=-r\omega$.

(b) By (a) the set of all $x\in X$ near which the functions $u_j$ are uniformly bounded is open and closed in $X$, and it contains $x_0$. So the $u_j$ are uniformly bounded on every compact subset of $X$. By Proposition~\ref{p:fundamentalsolution}(d) the same is true for all derivatives, and the theorem of Arzel\`a and Ascoli applies.
\end{proof}

Let $x^*=x/|x|^2$ for $x\ne0$. \emph{Kelvin's transformation}\index{Kelvin's transformation} maps a function $u$ to $v(x)=|x|^{2-n}u(x^*)$. If $u\in C^2$, then
\begin{equation}\label{e:kelvin}
\Delta v(x)=|x|^{-n-2}(\Delta u)(x^*) .
\end{equation}
For $u(x)=|x|^aY(x/|x|)$ with $Y\in\mathcal H_k$ this follows from Lemma~\ref{l:sphericalharmonics}(b), and the linear combinations of these functions are dense in $C^2(\mathbb R^n\setminus\{0\})$. So the transformation maps harmonic functions to harmonic functions, and it exchanges the two parts of a Laurent series. For $n=2$ this is true for the terms with $k\ge1$, and $a+b\log|x|$ is mapped to $a-b\log|x|$. It also gives \emph{Green's function}\index{Green's function} of the unit ball: for $|x|\le1$ and $0<|y|<1$ let
\[
G(x,y)=e(|x-y|)-e(|y|\,|x-y^*|),\qquad G(x,0)=e(|x|)-e(1) .
\]
For $|x|=1$ we have $|y|\,|x-y^*|=|x-y|$. So $G(\,\cdot\,,y)$ vanishes on $S$, and $\Delta G(\,\cdot\,,y)=\delta_y$ in the open ball. If $f\in C(S)$ and $g$ is a continuous function with compact support in the open ball, then
\[
u(x)=\int_S\Pi(x,\omega)f(\omega)\,d\omega+\int G(x,y)\,g(y)\,dy
\]
is the continuous function on the closed ball with $\Delta u=g$ in the open ball and $u=f$ on $S$.

\subsection*{Harmonic functions in the half-space}

Let $H=\{x\in\mathbb R^n:x_n>0\}$. We write $x=(x',x_n)$ with $x'\in\mathbb R^{n-1}$, and $\tilde x=(x',-x_n)$. For $t>0$ let
\[
\Pi_t(x')=\frac{2t}{c_n(|x'|^2+t^2)^{n/2}}=2\,\partial_nE(x',t) .
\]
This is \emph{Poisson's kernel} of the half-space, and $G(x,y)=E(x-y)-E(x-\tilde y)$ is its \emph{Green's function}.

\begin{theorem}\label{t:halfspace}\tagat{0K4I}\index{Poisson's formula for the half-space}\nobreak 
\begin{enumerate}
\item[(a)] The functions $\Pi_t$ are positive, and $\hat\Pi_t(\xi')=e^{-t|\xi'|}$. So $\int\Pi_t\,dx'=1$ and $\Pi_s*\Pi_t=\Pi_{s+t}$.
\item[(b)] Let $f$ be a bounded continuous function on $\mathbb R^{n-1}$, and $g$ a continuous function on $H$ with compact support. The function
\[
u(x)=\int\Pi_{x_n}(x'-y')f(y')\,dy'+\int_HG(x,y)\,g(y)\,dy
\]
on $H$ has a continuous extension to $\overline H$ with $u(x',0)=f(x')$, and $\Delta u=g$ in $H$. It is the only function with these properties and with $u(x)/|x|\to0$ for $|x|\to\infty$.
\item[(c)] Let $u\ge0$ be a harmonic function in $H$. There are exactly one number $c\ge0$ and exactly one positive measure $\mu$ on $\mathbb R^{n-1}$ with
\begin{equation}\label{e:halfspacemeasure}
u(x)=c\,x_n+\int\Pi_{x_n}(x'-y')\,d\mu(y') .
\end{equation}
We have $\int(1+|y'|)^{-n}d\mu(y')<\infty$, and $u(\,\cdot\,,t)\to\mu$ in $\mathcal D'(\mathbb R^{n-1})$ for $t\to0$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) The Fourier transform is given by Proposition~\ref{p:spacetable}(3) for $\mathbb R^{n-1}$, because $c_n=2\pi^{n/2}/\Gamma(\frac n2)$. Its value at $0$ is the integral.

(b) The function $\Pi_{x_n}(x'-y')$ is a derivative of $E$, so it is harmonic with respect to $x\in H$. Its derivatives with respect to $x$ are at most $C(1+|y'|)^{-n}$, uniformly for $x$ in a compact subset of $H$. So the first term of $u$ is harmonic in $H$. Its difference from $f(x')$ is at most
\[
\sup_{|y'-x'|<\eta}|f(y')-f(x')|+2\sup|f|\int_{|z'|>\eta/x_n}\Pi_1(z')\,dz'
\]
for every $\eta>0$, because $\Pi_t(y')=t^{1-n}\,\Pi_1(y'/t)$. So the first term has the continuous boundary values $f$. We extend $g$ to $\mathbb R^n$ by $g(\tilde y)=-g(y)$ and $g(y',0)=0$. Then the second term of $u$ is the restriction of $E*g$ to $H$. This function is continuous on $\mathbb R^n$, $\Delta(E*g)=g$, and $E*g(\tilde x)=-E*g(x)$, so that $E*g=0$ for $x_n=0$. We have $|x-\tilde y|^2-|x-y|^2=4x_ny_n$ and hence
\begin{equation}\label{e:greenbounds}
\begin{gathered}
-G(x,y)=\frac1{2c_n}\int_{|x-y|^2}^{|x-\tilde y|^2}s^{-n/2}\,ds,\\
\frac{2x_ny_n}{c_n|x-\tilde y|^n}\le-G(x,y)\le\frac{2x_ny_n}{c_n|x-y|^n}.
\end{gathered}
\end{equation}
So the second term is $O(|x|^{1-n})$ for $|x|\to\infty$, and the first term is bounded.

Let $w$ be the difference of two functions with these properties. It is harmonic in $H$ and continuous on $\overline H$, and $w=0$ for $x_n=0$. We extend it to $\mathbb R^n$ by $w(\tilde x)=-w(x)$. The extension is harmonic. For let $B$ be a ball with its centre in the plane $x_n=0$, and let $h$ be the harmonic function in $B$ with the boundary values $w$. Then $h(\tilde x)=-h(x)$, and so $h=0$ for $x_n=0$. By the maximum principle $h=w$ in $B\cap H$, and so $h=w$ in $B$. This is the \emph{reflection principle}\index{reflection principle}. By Theorem~\ref{t:onesidedgrowth}(d) $w$ is a polynomial of degree at most $1$. Since $w(x)/|x|\to0$ and $w=0$ for $x_n=0$, we get $w=0$.

(c) Let $s>0$ and $f_s(x')=u(x',s)$. Let $\chi$ be a continuous function on $\mathbb R^{n-1}$ with compact support and $0\le\chi\le1$. The integral of $\Pi_{x_n}(x'-y')\chi(y')f_s(y')$ converges to $0$ for $|x|\to\infty$, and it has the boundary values $\chi f_s\le f_s$. By the maximum principle it is at most $u(x',x_n+s)$. It follows that
\[
w(x)=u(x',x_n+s)-\int\Pi_{x_n}(x'-y')f_s(y')\,dy'\ge0 .
\]
For $|x'|\le R$, $x_n\le1$ the integral over the set $|y'|>2R+1$ is at most $C_R\,x_n\int\Pi_1f_s\,dy'$. So the integral has the continuous boundary values $f_s$, and $w$ is harmonic in $H$ and extends to a harmonic function on $\mathbb R^n$ with $w(\tilde x)=-w(x)$ as in (b). Let $w=\sum P_k$ be the series in Theorem~\ref{t:laurent}. The $P_k$ are real and $P_k(\tilde x)=-P_k(x)$. So $P_k$ is divisible by $x_n$, and $|P_k(\omega)|\le C_k|\omega_n|$ on $S$. We have $w(r\omega)\,\omega_n\ge0$, and the function $\omega_n$ belongs to $\mathcal H_1$. So
\begin{align*}
r^k\int_SP_k^2\,d\omega&=\int_Sw(r\omega)\,P_k(\omega)\,d\omega\\
&\le C_k\int_Sw(r\omega)\,\omega_n\,d\omega=C_k\,r\int_SP_1(\omega)\,\omega_n\,d\omega .
\end{align*}
For $r\to\infty$ we get $P_k=0$ for $k\ge2$. Hence $w(x)=c_sx_n$ with a number $c_s\ge0$, and
\[
u(x',x_n+s)=c_sx_n+\int\Pi_{x_n}(x'-y')f_s(y')\,dy' .
\]
For $x=(0,1)$ this shows that $c_s$ and $\int\Pi_1f_s\,dy'$ are at most $u(0,1+s)$. So there is a sequence $s_j\to0$ for which the numbers $c_{s_j}$ converge to a number $c'$ and the measures $\Pi_1f_{s_j}dy'$ converge weakly to a positive measure $\lambda$ on the compact space $\mathbb R^{n-1}\cup\{\infty\}$. For fixed $x\in H$ the function $\Pi_{x_n}(x'-y')/\Pi_1(y')$ of $y'$ is continuous on this space, and it has the value $x_n$ at $\infty$. This gives \eqref{e:halfspacemeasure} with $c=c'+\lambda(\{\infty\})$ and with $\mu=\lambda/\Pi_1$ on $\mathbb R^{n-1}$, and $\int\Pi_1\,d\mu<\infty$.

For $\varphi\in C_c^\infty(\mathbb R^{n-1})$ the integral of $u(x',t)\varphi(x')$ is $ct\int\varphi\,dx'+\int\Pi_t*\varphi\,d\mu$. The functions $\Pi_t*\varphi$ converge to $\varphi$ uniformly for $t\to0$, and $|\Pi_t*\varphi|\le C\,\Pi_1$ for $t\le1$. So $u(\,\cdot\,,t)\to\mu$. Hence $\mu$ is unique, and then $c$ is unique.
\end{proof}

By \eqref{e:greenbounds} $\Pi_{x_n}(x'-y')$ is the derivative of $G(x,y)$ with respect to $y$ in the direction of the exterior normal at the point $(y',0)$. The function $x_n$ shows that the condition $u(x)/|x|\to0$ in (b) cannot be replaced by a weaker bound $O(|x|)$. Conversely, \eqref{e:halfspacemeasure} is a nonnegative harmonic function for every $c\ge0$ and every positive measure $\mu$ for which $\int(1+|y'|)^{-n}d\mu(y')<\infty$.

\begin{theorem}\label{t:subharmonichalfspace}\tagat{01P8}\index{subharmonic functions in the half-space}\nobreak 
Let $v$ be a subharmonic function on $H$ with $v(x)\le C_0+C_1x_n$ for all $x\in H$, where $C_0$ and $C_1$ are real numbers, and let $\mu=\Delta v$.
\begin{enumerate}
\item[(a)] There are exactly one real number $\gamma$ and exactly one real measure $\sigma$ on $\mathbb R^{n-1}$ with $\int(1+|y'|)^{-n}d|\sigma|(y')<\infty$ such that
\begin{equation}\label{e:subharmonichalfspace}
v(x)=\gamma\,x_n+\int\Pi_{x_n}(x'-y')\,d\sigma(y')+\int_HG(x,y)\,d\mu(y)
\end{equation}
for all $x\in H$. The last integral can be $-\infty$.
\item[(b)] We have $\int_Hy_n(1+|y|)^{-n}d\mu(y)<\infty$ and $\sigma\le C_0\,dy'$.
\item[(c)] We have $v(\,\cdot\,,t)\to\sigma$ in $\mathcal D'(\mathbb R^{n-1})$ for $t\to0$, and $\frac1t\sup_{x'}v(x',t)\to\gamma$ for $t\to\infty$.
\end{enumerate}
\end{theorem}

\begin{proof}
The function $s\mapsto E(x',s)$ is even, and its derivative is $\frac12\Pi_s(x')$ for $s>0$. So for $x,y\in H$, $x\ne y$, we have
\begin{equation}\label{e:greenpoisson}
-G(x,y)=\frac12\int_{|x_n-y_n|}^{x_n+y_n}\Pi_s(x'-y')\,ds .
\end{equation}

\emph{Removal of $\mu$.} Let $w(x)=v(x)-C_0-C_1x_n$. Then $w\le0$ and $\Delta w=\mu$. For $j\ge2$ let $K_j$ be the set of all $x$ with $|x|\le j$ and $x_n\ge\frac1j$, and let $V_j(x)=\int_{K_j}G(x,y)\,d\mu(y)$. The Laplacian of the distribution $w-V_j$ is the restriction of $\mu$ to $H\setminus K_j$. So $w-V_j$ is given by a subharmonic function $w_j$, by Theorem~\ref{t:subharmonic}(a). Outside $K_j$ the function $V_j$ is harmonic, and so $w_j=w-V_j\le-V_j$ there. By \eqref{e:greenbounds} $V_j(x)$ converges to $0$ for $x_n\to0$ and for $|x|\to\infty$. So for every $\eta>0$ we have $w_j\le\eta$ outside a compact subset of $H$, and by the maximum principle in Proposition~\ref{p:localsubmean}(c) this is true in $H$. Hence $w_j\le0$. By Theorem~\ref{t:subharmonic}(d) there is a harmonic function $h_j$ in the interior of $K_j$ with $w=h_j+V_j$, and we have $h_j=w_j\le0$ there.

For $j\to\infty$ the functions $V_j$ decrease to $V(x)=\int_HG(x,y)\,d\mu(y)$. If $i\ge j$, then $h_i=h_j-\int_{K_i\setminus K_j}G(\,\cdot\,,y)\,d\mu(y)$ in the interior of $K_j$. For this is true where $V_i$ is finite, so almost everywhere, and both sides are harmonic. Since $G\le0$, the functions $h_i$ increase with $i$, and they are at most $0$. By Corollary~\ref{c:harnack}(b) their limit $h$ is harmonic in $H$. We get $w=h+V$ and $h\le0$ in $H$.

By Theorem~\ref{t:halfspace}(c) for the function $-h$ there are a number $c\ge0$ and a positive measure $\varrho$ on $\mathbb R^{n-1}$ with $\int(1+|y'|)^{-n}d\varrho(y')<\infty$ and $-h(x)=c\,x_n+\int\Pi_{x_n}(x'-y')\,d\varrho(y')$. Since $\int\Pi_t\,dy'=1$, we get \eqref{e:subharmonichalfspace} with $\gamma=C_1-c$ and $\sigma=C_0\,dy'-\varrho$. There is an $x\in H$ with $w(x)>-\infty$. Then $V(x)\ge w(x)>-\infty$. We have $|x-\tilde y|\le(1+|x|)(1+|y|)$, and so the lower bound in \eqref{e:greenbounds} shows that $y_n(1+|y|)^{-n}$ is integrable with respect to $\mu$. This proves (b) and the existence in (a).

\emph{Boundary values.} Now let $\gamma$ and $\sigma$ be any number and any measure as in (a). By Theorem~\ref{t:halfspace}(c) for the positive and the negative part of $\sigma$ the second term on the right side of \eqref{e:subharmonichalfspace} converges to $\sigma$ for $x_n\to0$. We show that $V(\,\cdot\,,t)\to0$. Let $\varphi\in C_c^\infty(\mathbb R^{n-1})$. By \eqref{e:greenpoisson} and Theorem~\ref{t:halfspace}(a)
\begin{equation}\label{e:greenmean}
-\int_{\mathbb R^{n-1}}G\bigl((x',t),y\bigr)\,dx'=\min(t,y_n) .
\end{equation}
So $\int|G((x',t),y)\,\varphi(x')|\,dx'\le\sup|\varphi|\,\min(t,y_n)$. For $t\le1$ this integral is also at most $C\,y_n(1+|y|)^{-n}$: for bounded $y$ this is clear, and for large $|y|$ it follows from the upper bound in \eqref{e:greenbounds}. We integrate over $y$ with respect to $\mu$. By Fubini's theorem $V(\,\cdot\,,t)$ is locally integrable, and by dominated convergence $\int V(x',t)\varphi(x')\,dx'\to0$. This proves the first statement in (c). Hence $\sigma$ is unique, and then $\gamma$ is unique.

\emph{The number $\gamma$.} Let $M(t)=\sup_{x'}v(x',t)$. Since $G\le0$ and $\sigma\le C_0\,dy'$, we have $M(t)\le\gamma t+C_0$. On the other hand, $M(t)$ is at least the integral of $v(x',t)\,\Pi_t(x')$ over $x'$. By \eqref{e:greenpoisson} and $\Pi_s*\Pi_t=\Pi_{s+t}$ we get
\[
M(t)\ge\gamma t+\int\Pi_{2t}\,d\sigma-\int_H\Bigl(\frac12\int_{|t-y_n|}^{t+y_n}\Pi_{s+t}(y')\,ds\Bigr)d\mu(y) .
\]
Let $t\ge1$ and $m=\max(t,y_n)$. In the last integral $m\le s+t\le3m$, and the length of the interval is $2\min(t,y_n)=2ty_n/m$. So the integral in the brackets is at most $6\,t\,y_n/(c_n(|y'|^2+m^2)^{n/2})$. If we divide it by $t$, then it is at most $C\,y_n(1+|y|)^{-n}$, and it converges to $0$ for $t\to\infty$, because $m\ge t$. In the same way $\frac1t\Pi_{2t}(y')\le C(1+|y'|)^{-n}$, and this converges to $0$. So by dominated convergence the lower limit of $M(t)/t$ is at least $\gamma$.
\end{proof}

Since $G\le0$ and $\sigma\le C_0\,dy'$, we have $v(x)\le C_0+\gamma\,x_n$ for all $x\in H$, and by (c) $\gamma$ is the smallest possible number $C_1$. Conversely, let $\gamma$, $\sigma$ and a positive measure $\mu$ on $H$ have the properties in (a) and (b). Then \eqref{e:subharmonichalfspace} defines a subharmonic function $v$ with $\Delta v=\mu$ and $v(x)\le C_0+\gamma\,x_n$. For by \eqref{e:greenbounds} the integral of $G(x,y)$ over $y\in H\setminus K_j$, with the sets $K_j$ of the proof, converges uniformly on the compact subsets of the interior of $K_j$, and so it is harmonic there. For harmonic $v$ and $C_0=C_1=0$ the theorem is Theorem~\ref{t:halfspace}(c) for the function $-v$. Let $n=2$, $z=x_1+ix_2$, and let $f\ne0$ be a holomorphic function in the upper half-plane with $|f(z)|\le e^{C_0+C_1\operatorname{Im}z}$. Then the theorem applies to $v=\log|f|$. By Example~\ref{x:logf} $\mu=2\pi\sum\delta_{z_j}$, where $z_j$ are the zeros of $f$, repeated according to their multiplicity. So (b) is \emph{Blaschke's condition}\index{Blaschke's condition} $\sum\operatorname{Im}z_j/(1+|z_j|)^2<\infty$, and the last term in \eqref{e:subharmonichalfspace} is the logarithm of the absolute value of the \emph{Blaschke product}\index{Blaschke product} with the factors $(z-z_j)/(z-\bar z_j)$, up to constant factors of absolute value $1$.

\subsection*{Integral formulas}

\begin{example}\label{x:representation}\tagat{0K4J}\nobreak 
Let $\Omega\subset\mathbb R^n$ be a bounded open set with a $C^1$ boundary, $dS$ the surface measure and $\nu$ the exterior normal on $\partial\Omega$, and let $u_\Omega$ be equal to $u$ in $\Omega$ and to $0$ outside $\Omega$. The equation $u_\Omega=E*P(\partial)u_\Omega$ gives integral formulas for $u$.

(1) Let $u\in C^2(\overline\Omega)$. By Green's formula $\Delta u_\Omega$ is the distribution $\varphi\mapsto\int_\Omega\varphi\,\Delta u\,dx+\int_{\partial\Omega}(u\,\partial_\nu\varphi-\varphi\,\partial_\nu u)\,dS$. So
\[
\int_\Omega E(x-y)\,\Delta u(y)\,dy+\int_{\partial\Omega}\Bigl(u(y)\,\frac{\partial E(x-y)}{\partial\nu(y)}-E(x-y)\,\partial_\nu u(y)\Bigr)dS(y)
\]
is $u(x)$ for $x\in\Omega$ and $0$ for $x\notin\overline\Omega$.

(2) Let $n=2$, $z=x_1+ix_2$ and $u\in C^1(\overline\Omega)$. By Example~\ref{x:pointsources}(2) $1/(\pi z)$ is a fundamental solution of $\partial_{\bar z}$. Since $\int_{\partial\Omega}w\,dz=2i\int_\Omega\partial_{\bar z}w\,dx$ for $w\in C^1(\overline\Omega)$, we get
\[
\frac1{2\pi i}\int_{\partial\Omega}\frac{u(\zeta)}{\zeta-z}\,d\zeta-\frac1\pi\int_\Omega\frac{\partial_{\bar z}u(\zeta)}{\zeta-z}\,d\zeta_1d\zeta_2=\begin{cases}u(z)&\text{for }z\in\Omega,\\0&\text{for }z\notin\overline\Omega.\end{cases}
\]
For holomorphic $u$ this is Cauchy's integral formula.
\end{example}

\subsection*{Notes}

The decomposition in Corollary~\ref{c:harmonicdecomposition} is in \cite[9.6, 9.7]{ABR01}. Axler, Bourdon and Ramey prove it with a fundamental solution, as we do, and they get Theorem~\ref{t:laurent} from it. The statements on potentials in Theorem~\ref{t:potentials} are classical; see \cite[Lemmas 4.1, 4.2 and 4.4]{GiTr}. An estimate with the factor $1/(\gamma(1-\gamma))$ is in \cite[Theorem~1]{Wan06}. There is another example of a continuous function $f$ for which $\Delta u=f$ has no solution in $C^2$ in \cite[Problem~4.9]{GiTr}. Straube proved the first statement of Theorem~\ref{t:poissonintegral}(b), also with bounds from one side, for all bounded open sets with a smooth boundary \cite[Theorem~1.1]{Str84}. Estrada and Kanwal had treated the unit ball before \cite{EsKa82}. For the unit disc the representation of the nonnegative harmonic functions by measures is due to Herglotz \cite{Her11}, and for the half-plane it goes back to Nevanlinna \cite{Nev22}. Theorem~\ref{t:halfspace}(b) for $g=0$ and bounded functions $u$ and Theorem~\ref{t:halfspace}(c) are \cite[7.3, 7.5 and 7.26]{ABR01}. There (c) is derived from the theorem for the ball with Kelvin's transformation. For nonnegative superharmonic functions on $H$ the representation in Theorem~\ref{t:subharmonichalfspace}(a) is classical; see \cite[Theorem~1.2]{DAMi25}, where the book of Armitage and Gardiner on potential theory is cited for it. The uniqueness, the boundary values and the meaning of $\gamma$ are in \cite[Theorem~3.1, Corollary~3.2 and Remark~3.3]{DAMi25}. An older paper on subharmonic functions in a half-space is \cite{Hub56}; we have not seen it.

\section{Elliptic operators}\label{s:elliptic}

The operators $\Delta$ and $\partial_{\bar z}$ have fundamental solutions that are real analytic outside the origin. We show for operators with constant coefficients that this property is equivalent to ellipticity, a condition on the terms of the highest order, and also to the analyticity of all solutions of the homogeneous equation. We describe the singularity of the fundamental solution at the origin. Then we prove Runge's theorem for elliptic operators, and we get from it that the equation $P(D)u=f$ can be solved in every open set.

Let $D=-i\partial$, and let $P$ be a polynomial of degree $m\ge1$ in $n$ variables with complex coefficients. Let $P_m$ be the sum of its terms of degree $m$. The polynomial $P$ and the operator $P(D)$ are called \emph{elliptic}\index{elliptic operator} if $P_m(\xi)\ne0$ for all $\xi\in\mathbb R^n\setminus\{0\}$. A function on an open set $X\subseteq\mathbb R^n$ is real analytic if it extends to a holomorphic function in a neighbourhood of $X$ in $\mathbb C^n$. Let $S$ be the unit sphere in $\mathbb R^n$ and $d\omega$ its surface measure.

\subsection*{Analyticity}

\begin{theorem}\label{t:elliptic}\tagat{0K4K}\index{analyticity of solutions of elliptic equations}\nobreak 
The following conditions are equivalent.
\begin{enumerate}
\item[(a)] $P$ is elliptic.
\item[(b)] There is a number $C$ with $|\zeta|\le C(1+|\operatorname{Im}\zeta|)$ for all $\zeta\in\mathbb C^n$ with $P(\zeta)=0$.
\item[(c)] $P(D)$ has a fundamental solution that is real analytic on $\mathbb R^n\setminus\{0\}$.
\item[(d)] If $X\subseteq\mathbb R^n$ is open, $u\in\mathcal D'(X)$ and $P(D)u=0$, then $u$ is a real analytic function.
\end{enumerate}
In this case there is a number $\eps>0$ such that for every open set $X$ every solution $u\in\mathcal D'(X)$ of $P(D)u=0$ extends to a holomorphic function in the set of all $x+iy$ with $x\in X$, $y\in\mathbb R^n$ and $|y|<\eps|x-t|$ for all $t\in\mathbb R^n\setminus X$. In particular, the solutions on $\mathbb R^n$ extend to entire functions on $\mathbb C^n$.
\end{theorem}

\begin{proof}
Let (a) be satisfied. By homogeneity and compactness there are positive numbers $c$, $R$ and $\eps$ with
\begin{equation}\label{e:ellipticbound}
|P(\xi+i\eta)|\ge c|\xi|^m\qquad(\xi,\eta\in\mathbb R^n,\ |\xi|\ge R,\ |\eta|\le2\eps|\xi|).
\end{equation}
Let $F$ be the tempered distribution for which $\hat F(\xi)$ is $1/P(\xi)$ for $|\xi|>R$ and $0$ for $|\xi|\le R$. Then $P(D)F=\delta-w$ with $w(x)=(2\pi)^{-n}\int_{|\xi|<R}e^{i\langle x,\xi\rangle}d\xi$. Let $\theta\in\mathbb R^n$ be a vector with $P_m(\theta)\ne0$. The polynomial $P(\xi+\tau\theta)$ in $\tau\in\mathbb C$ has the leading coefficient $P_m(\theta)$. So there is a $\rho>0$ with $P(\xi+\tau\theta)\ne0$ for $|\xi|\le R$ and $|\tau|=\rho$. The function
\begin{equation}\label{e:entirecorrection}
h(x)=\frac1{(2\pi)^n}\int_{|\xi|<R}\frac1{2\pi i}\int_{|\tau|=\rho}\frac{e^{i\langle x,\xi+\tau\theta\rangle}}{P(\xi+\tau\theta)}\,\frac{d\tau}\tau\,d\xi
\end{equation}
extends to an entire function on $\mathbb C^n$, and $P(D)h=w$ by Cauchy's integral formula. So $E=F+h$ is a fundamental solution.

We show that $F$ is real analytic outside the origin. Let $e\in S$ and $U=\{x:\langle x,e\rangle>\frac12|x|\}$. After a rotation we may assume that $e$ is the first unit vector. Let $\kappa$ be a smooth function on $\mathbb R^n$ with bounded first derivatives, with $0\le\kappa(\xi)\le2\eps|\xi|$ for all $\xi$, with $\kappa(\xi)=0$ for $|\xi|\le2R$ and $\kappa(\xi)=2\eps|\xi|$ for $|\xi|\ge3R$. For $\varphi\in C_c^\infty(U)$ we have $F(\varphi)=(2\pi)^{-n}\int_{|\xi|>R}G(\xi)\,d\xi$ with
\[
G(\zeta)=\frac1{P(\zeta)}\int\varphi(x)\,e^{i\langle x,\zeta\rangle}dx .
\]
For $\zeta=\xi+ise$ with $s\ge0$ the integral is $O(|\zeta|^{-N})$ for every $N$, uniformly in $s$, because $x_1>0$ on the support of $\varphi$. For fixed $\xi_2,\dots,\xi_n$ we move the path of integration with respect to $\xi_1$ from the points $\xi$ to the points $\xi+i\kappa(\xi)e$. By \eqref{e:ellipticbound} and Cauchy's theorem
\[
F(\varphi)=\frac1{(2\pi)^n}\int_{|\xi|>R}G(\xi+i\kappa(\xi)e)\,(1+i\partial_1\kappa(\xi))\,d\xi .
\]
For $x\in U$, $y\in\mathbb R^n$ and $|\xi|\ge3R$ the absolute value of $e^{i\langle x+iy,\xi+i\kappa(\xi)e\rangle}$ is at most $e^{-\eps|\xi||x|+|y||\xi|}$. So we can interchange the integrations over $x$ and $\xi$. On $U$ the distribution $F$ is the function
\begin{equation}\label{e:deformed}
F(x)=\frac1{(2\pi)^n}\int_{|\xi|>R}\frac{e^{i\langle x,\xi+i\kappa(\xi)e\rangle}}{P(\xi+i\kappa(\xi)e)}\,(1+i\partial_1\kappa(\xi))\,d\xi ,
\end{equation}
and it extends to a holomorphic function for $x\in U$, $|y|<\eps|x|$. The cones $U$ for the different vectors $e$ and their intersections are convex. So these extensions agree. Hence $E$ extends to a holomorphic function in the set of all $x+iy$ with $|y|<\eps|x|$, and (c) is proved.

Let $E$ be a fundamental solution as in (c). By Proposition~\ref{p:fundamentalsolution}(c) a solution $u\in\mathcal D'(X)$ of $P(D)u=0$ is smooth. Let $Y$ be an open set whose closure is a compact subset of $X$, let $\chi\in C_c^\infty(X)$ be $1$ near $\overline Y$, and let $f=P(D)(\chi u)$. Then $f\in C_c^\infty(X\setminus\overline Y)$, and
\begin{equation}\label{e:cutoffrepresentation}
u(x)=\int E(x-t)f(t)\,dt\qquad(x\in Y).
\end{equation}
So $u$ is real analytic on $Y$. Let $E$ be the fundamental solution that we have constructed, and let $Y$ be a ball with the centre $x$ and the radius $r$. Then $|t-x|\ge r$ on the support of $f$. So $u$ extends to a holomorphic function in the set of all $x'+iy$ with $|y|+\eps|x'-x|<\eps r$. This set is convex. If two such sets have a common point $x'+iy$, then they have the real point $x'$ in common, and so these extensions agree. This proves (d) and the last statement of the theorem.

Let (d) be satisfied. Let $B$ be the closed unit ball in $\mathbb R^n$ and $N$ the space of all $u\in C(B)$ with $P(D)u=0$ in the interior of $B$. It is a closed subspace of $C(B)$. By (d) and the closed graph theorem the linear forms $u\mapsto\partial^\alpha u(0)$ on $N$ are continuous. So for $j=1,2,\dots$ the set $N_j$ of all $u\in N$ with $|\partial^\alpha u(0)|\le j^{|\alpha|+1}\alpha!$ for all $\alpha$ is closed, and it is convex and symmetric. By (d) $N$ is the union of the sets $N_j$. By Baire's theorem one of them contains a ball, and hence also a ball with the centre $0$ and a radius $r>0$. So $|\partial^\alpha u(0)|\le r^{-1}j^{|\alpha|+1}\alpha!\,\|u\|$ for all $u\in N$. We apply this to $u(x)=e^{i\langle x,\zeta\rangle}$ with $P(\zeta)=0$ and to $\partial^\alpha=\partial_l^k$ and get $|\zeta_l|^k\le r^{-1}j^{k+1}k!\,e^{|\operatorname{Im}\zeta|}$. We divide by $(2j)^kk!$ and sum over $k$. The result is $e^{|\zeta_l|/(2j)}\le2jr^{-1}e^{|\operatorname{Im}\zeta|}$ for $l=1,\dots,n$. This gives (b).

Let (b) be satisfied, and suppose that $P_m(\xi)=0$ for some $\xi\in\mathbb R^n\setminus\{0\}$. Let $\theta\in\mathbb R^n$ with $P_m(\theta)\ne0$. For $t\to\infty$ the polynomials $t^{-m}P(t(\xi+\sigma\theta))$ in $\sigma\in\mathbb C$ converge to $P_m(\xi+\sigma\theta)$. This polynomial is $0$ for $\sigma=0$, and it is not identically $0$. By Hurwitz's theorem there are zeros $\sigma_t$ of $P(t(\xi+\sigma\theta))$ with $\sigma_t\to0$. The points $\zeta_t=t(\xi+\sigma_t\theta)$ satisfy $P(\zeta_t)=0$, $|\zeta_t|/t\to|\xi|$ and $|\operatorname{Im}\zeta_t|/t\to0$. This contradicts (b).
\end{proof}

The proof also gives the best number $\eps$. Let $n\ge2$, and let $\sigma$ be the minimum of $|\eta|$ over all $\xi,\eta\in\mathbb R^n$ with $P_m(\xi+i\eta)=0$ and $|\xi|=1$. If $P_m(\zeta)=0$, then $P_m(i\zeta)=0$. So $0<\sigma\le1$. The last statement of Theorem~\ref{t:elliptic} is true with $\eps=\sigma$. For we can replace $2\eps$ in \eqref{e:ellipticbound} by every number less than $\sigma$, and $\frac12$ in the definition of $U$ by every number less than $1$; and if we change $R$, then $F$ changes by an entire function. If $P$ is homogeneous, then no larger number is possible. To see this let $P(\xi+i\eta)=0$, $|\xi|=1$ and $|\eta|=\sigma$. The quotient of the lengths of the imaginary part and the real part of $e^{is}(\xi+i\eta)$ is minimal for $s=0$, and this gives $\langle\xi,\eta\rangle=0$. The function $u(x)=1/\langle x,\xi+i\eta\rangle$ is a solution of $P(D)u=0$ on the set $X$ of all $x$ with $\langle x,\xi\rangle\ne0$ or $\langle x,\eta\rangle\ne0$. The distance of $x=\eta/\sigma$ from $\mathbb R^n\setminus X$ is $1$, and for $y=-\sigma\xi$ we have $\langle x+iy,\xi+i\eta\rangle=0$. For the Laplace operator $\sigma=1$, in agreement with Theorem~\ref{t:lieball}.

If $P$ is elliptic, $u\in\mathcal D'(X)$ and $P(D)u=f$ is a real analytic function, then $u$ is real analytic. For by the theorem of Cauchy and Kovalevskaya the equation $P(D)v=f$ has real analytic solutions $v$ near every point of $X$, and $u-v$ is real analytic by Theorem~\ref{t:elliptic}. If $P$ is not elliptic, then the condition $P(D)u=0$ can still be strong enough to make all solutions smooth. The heat operator is an example.

\subsection*{The singularity of the fundamental solution}

Let $P$ be elliptic. There are functions $A_0,A_1,\dots$ on $\mathbb R^n\setminus\{0\}$ with
\begin{equation}\label{e:reciprocalexpansion}
\frac1{P(\xi)}=\sum_{k<N}A_k(\xi)+O(|\xi|^{-m-N})\qquad(|\xi|\to\infty,\ N=1,2,\dots),
\end{equation}
where $A_k$ is the quotient of a homogeneous polynomial and a power of $P_m$, and homogeneous of degree $-m-k$. We get them from the formula $\frac1P=\sum_{j<N}(P_m-P)^jP_m^{-j-1}+(P_m-P)^NP_m^{-N}P^{-1}$. Here we expand the powers of $P_m-P$ and order the terms by their degree. In particular $A_0=1/P_m$.

\begin{theorem}\label{t:ellipticsingularity}\tagat{0K4L}\nobreak 
Let $P$ be elliptic. There are for $k=0,1,2,\dots$ homogeneous functions $E_k$ of degree $m-n+k$ on $\mathbb R^n\setminus\{0\}$ that are real analytic, and homogeneous polynomials $Q_k$ of degree $m-n+k$ with the following properties.
\begin{enumerate}
\item[(a)] For every fundamental solution $E$ of $P(D)$ and every $N$ with $m-n+N\ge1$ the difference $E-\sum_{k<N}(E_k-Q_k\log|x|)$ is a function in $C^{m-n+N-1}(\mathbb R^n)$.
\item[(b)] If $j=m-n+k\ge0$, then
\[
Q_k(x)=\frac{i^j}{(2\pi)^n\,j!}\int_S\langle x,\omega\rangle^j\,A_k(\omega)\,d\omega ,
\]
and $Q_k=0$ for $m-n+k<0$. If $n$ is odd, then all $Q_k$ are $0$.
\item[(c)] If $P$ is homogeneous, then $E_0-Q_0\log|x|$ is a fundamental solution of $P(D)$.
\end{enumerate}
The functions $E_k$ are locally integrable, because their degrees are greater than $-n$.
\end{theorem}

\begin{proof}
Let $\dot A_k\in\mathcal S'(\mathbb R^n)$ be the extension of $A_k$ in Theorem~\ref{t:homogeneousextension}, and let $G_k$ be the distribution with $\hat G_k=\dot A_k$. Then $(2\pi)^nG_k(-x)$ is the Fourier transform of $\dot A_k$. If $m-n+k<0$, then by Theorem~\ref{t:homogeneoustransform} $G_k$ is a homogeneous function $E_k$. Otherwise it has the form $E_k-Q_k\log|x|$ with the polynomial $Q_k$ in (b). The function $E_k$ is real analytic, because the proof of \eqref{e:deformed} can be repeated for $A_k$ in the place of $1/P$. For $|\xi|>R$ the difference of $1/P(\xi)$ and $\sum_{k<N}A_k(\xi)$ is at most $C|\xi|^{-m-N}$. So with the distribution $F$ in the proof of Theorem~\ref{t:elliptic} the Fourier transform of $F-\sum_{k<N}G_k$ is the sum of a distribution with compact support and a function that is integrable together with its product with $|\xi|^{m-n+N-1}$. Hence $F-\sum_{k<N}G_k$ is in $C^{m-n+N-1}(\mathbb R^n)$. Every fundamental solution $E$ differs from $F$ by the sum of an entire function and a solution of $P(D)v=0$, which is real analytic. This proves (a).

The functions $A_k$ are quotients of homogeneous polynomials. So they have the parity $A_k(-\omega)=(-1)^{m+k}A_k(\omega)$, and the integrand in (b) is multiplied by $(-1)^{j+m+k}=(-1)^n$ if we replace $\omega$ by $-\omega$. For odd $n$ the integral is $0$. If $P=P_m$, then $P\dot A_0=1$ by Theorem~\ref{t:homogeneousextension}(a), and $P(D)G_0=\delta$. This proves (c).
\end{proof}

\begin{example}\label{x:polyharmonic}\tagat{0K4M}\nobreak 
For $k=1,2,\dots$ let
\[
E(x)=\begin{cases}\displaystyle\frac{(-1)^k\,\Gamma(\frac n2-k)}{4^k\,\pi^{n/2}\,(k-1)!}\,|x|^{2k-n}&\text{if $n$ is odd or $2k<n$,}\\[10pt]\displaystyle\frac{(-1)^{n/2-1}\,2}{4^k\,\pi^{n/2}\,(k-1)!\,(k-\frac n2)!}\,|x|^{2k-n}\log|x|&\text{if $n$ is even and $2k\ge n$.}\end{cases}
\]
This is a fundamental solution of $\Delta^k$. In the first case it follows from Theorem~\ref{t:harmonicpowers} with $P=1$ and $a=-2k$. In the second case we take the polynomial $Q_0$ for $(-\Delta)^k$. We have $\int_S\langle x,\omega\rangle^jd\omega=2\pi^{(n-1)/2}\,\Gamma(\frac{j+1}2)\,|x|^j/\Gamma(\frac{j+n}2)$ for even $j$, and with $j=2k-n$ this gives the coefficient of $\log|x|$. The function $E_0$ is invariant under rotations, because $1/|\xi|^{2k}$ is. So it is a multiple of $|x|^{2k-n}$, and $\Delta^k|x|^{2k-n}=0$. For example, $\frac1{8\pi}|x|^2\log|x|$ is a fundamental solution of $\Delta^2$ on $\mathbb R^2$, $-\frac1{8\pi}|x|$ on $\mathbb R^3$, and $-\frac1{8\pi^2}\log|x|$ on $\mathbb R^4$.
\end{example}

\subsection*{Approximation and existence}

For an open set $X$ let $\mathcal N(X)$ be the space of all $u\in C^\infty(X)$ with $P(D)u=0$.

\begin{theorem}[Malgrange]\label{t:runge}\tagat{0K4N}\index{Runge's theorem}\nobreak 
Let $P$ be elliptic, and let $Y\subseteq X$ be open sets in $\mathbb R^n$. The following conditions are equivalent.
\begin{enumerate}
\item[(a)] Every $u\in\mathcal N(Y)$ is the limit in $C^\infty(Y)$ of a sequence of functions in $\mathcal N(X)$.
\item[(b)] $X\setminus Y$ is not the union of a non-empty compact set $K$ and a set $F$ that is closed in $X$ with $K\cap F=\emptyset$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $E$ be a fundamental solution of $P(D)$ that is real analytic on $\mathbb R^n\setminus\{0\}$.

(b)$\Rightarrow$(a). By the theorem of Hahn and Banach it is enough to prove: if $w\in\mathcal E'(Y)$ vanishes on $\mathcal N(X)$, then it vanishes on $\mathcal N(Y)$. Let $\check E(x)=E(-x)$ and $v=\check E*w$. Then $P(-D)v=w$. Let $M$ be the support of $w$. On $\mathbb R^n\setminus M$ the distribution $v$ is a real analytic function, and up to a sign $\partial^\alpha v(x)$ is the value of $w$ at the function $y\mapsto(\partial^\alpha E)(y-x)$. If $x\notin X$, then this function belongs to $\mathcal N(X)$. So all derivatives of $v$ vanish at $x$. Hence $v=0$ on every component of $\mathbb R^n\setminus M$ that is not contained in $X$.

Let $O$ be a bounded component of $\mathbb R^n\setminus M$ that is contained in $X$. The boundary of $O$ is contained in $M\subset Y$. So $K=O\setminus Y=\overline O\setminus Y$ is compact, and $(X\setminus Y)\setminus K=(X\setminus Y)\setminus O$ is closed in $X$. By (b) $K=\emptyset$, that is, $O\subseteq Y$.

Suppose that $v$ also vanishes on the unbounded components. Then the support of $v$ is contained in the union of $M$ and of the bounded components $O\subseteq Y$. It is a compact subset of $Y$. For $u\in\mathcal N(Y)$ we get $w(u)=(P(-D)v)(u)=v(P(D)u)=0$.

If $X$ is bounded, then $v$ vanishes on the unbounded components, because they are not contained in $X$. So (a) is true in this case, for example for two concentric balls. It follows that every solution in an open ball $B$ is the limit in $C^\infty(B)$ of solutions on $\mathbb R^n$. For let $B=B_1\subset B_2\subset\cdots$ be concentric balls whose union is $\mathbb R^n$, let $u=u_1\in\mathcal N(B_1)$, and let $L_1\subset L_2\subset\cdots$ be compact sets with $L_i\subset B_i$ whose interiors cover $\mathbb R^n$. We choose $u_{i+1}\in\mathcal N(B_{i+1})$ such that the derivatives of $u_{i+1}-u_i$ of order at most $i+i_0$ are at most $2^{-i-i_0}$ on $L_i$. The limit of the $u_i$ belongs to $\mathcal N(\mathbb R^n)$. If $L_1$ and $i_0$ are large, then it is close to $u$ in $C^\infty(B)$.

Now let $X$ be arbitrary, and let $r$ be a number with $|y|<r$ for all $y\in M$. If $|x|\ge r$, then the function $y\mapsto E(y-x)$ is a solution in the ball $|y|<r$, and it is a limit of solutions on $\mathbb R^n$. Since $w$ vanishes on these solutions, $v(x)=0$. So $v$ vanishes on all unbounded components of $\mathbb R^n\setminus M$.

(a)$\Rightarrow$(b). Let $X\setminus Y$ be such a union $K\cup F$, and let $x_0\in K$. Suppose that the function $u(y)=E(y-x_0)$ in $\mathcal N(Y)$ is the limit in $C^\infty(Y)$ of functions $u_j\in\mathcal N(X)$. The set $Y\cup K=X\setminus F$ is open. Let $\chi\in C_c^\infty(Y\cup K)$ be $1$ in a neighbourhood $W$ of $K$. The functions $f_j=P(D)(\chi u_j)$ vanish in $W$, and their supports are contained in the support of $\chi$. So they converge in $C_c^\infty(\mathbb R^n)$, and $\chi u_j=E*f_j$ converges in $C^\infty(\mathbb R^n)$ to a function $U$. We have $P(D)U=0$ in $W$ and $U=u$ in $W\setminus K$. Hence $E(\,\cdot\,-x_0)-U$ vanishes in $W\setminus K$. It defines a distribution $T$ on $\mathbb R^n$ with support in $K$, and $P(D)T=\delta_{x_0}$. A translation of $T$ is a fundamental solution with compact support. This contradicts Proposition~\ref{p:fundamentalsolution}(a).
\end{proof}

If $X$ is an open set in the plane and $P(D)=2\partial_{\bar z}$, this is Runge's theorem on the approximation of holomorphic functions. Condition (b) says that $X\setminus Y$ has no compact component. For every compact component of a locally compact space is contained in a set that is compact and open in this space. If $X=\mathbb R^n$, then under this condition every solution in $Y$ is a limit of entire functions.

\begin{theorem}\label{t:ellipticexistence}\tagat{0K4O}\nobreak 
Let $P$ be elliptic, and let $X\subseteq\mathbb R^n$ be open. For every $f\in\mathcal D'(X)$ there is a $u\in\mathcal D'(X)$ with $P(D)u=f$. If $f\in C^\infty(X)$, then $u\in C^\infty(X)$.
\end{theorem}

\begin{proof}
The last statement follows from Corollary~\ref{c:parametrix}. Let $X_j$ be the set of all $x\in X$ with $|x|<j$ whose distance from $\mathbb R^n\setminus X$ is greater than $1/j$. The closure of $X_j$ is a compact subset of $X_{j+1}$, and $X$ is the union of these sets. We verify condition (b) of Theorem~\ref{t:runge} for $Y=X_j$. Let $X\setminus X_j=K\cup F$ be a union as in this condition, and let $x\in K$. If $|x|\ge j$, then let $\gamma$ be the ray of the points $tx$ with $t\ge1$. If the distance of $x$ from $\mathbb R^n\setminus X$ is at most $1/j$, then let $\gamma$ be the segment from $x$ to a closest point outside $X$. The points on $\gamma$ do not belong to $X_j$. Let $\gamma'$ be the largest connected part of $\gamma\cap X$ that contains $x$. It is contained in $K\cup F$, and hence in $K$. But it is unbounded, or it has a limit point outside $X$. So it is not contained in a compact subset of $X$. This is a contradiction.

Let $E$ be a fundamental solution, let $\chi_j\in C_c^\infty(X)$ be $1$ on $X_j$, and let $v_j=E*(\chi_jf)$. Then $P(D)v_j=f$ on $X_j$. So $v_{j+1}-v_j\in\mathcal N(X_j)$, and by Theorem~\ref{t:runge} there are functions $w_j\in\mathcal N(X)$ with $|v_{j+1}-v_j-w_j|\le2^{-j}$ on $X_{j-1}$. On $X_k$ we have for $j>k$
\[
v_j-\sum_{i<j}w_i=v_{k+1}-\sum_{i\le k}w_i+\sum_{i=k+1}^{j-1}(v_{i+1}-v_i-w_i) .
\]
The last sum converges uniformly on $X_k$ for $j\to\infty$. So the left side converges in $\mathcal D'(X)$ to a distribution $u$ with $P(D)u=f$.
\end{proof}

\begin{example}[Mittag-Leffler]\label{x:mittagleffler}\tagat{0K4P}\nobreak 
Let $X\subseteq\mathbb C$ be open, and let $A$ be a subset of $X$ without a limit point in $X$. For every $a\in A$ let $p_a(z)=\sum_{k=1}^{k_a}c_{a,k}(z-a)^{-k}$. There is a meromorphic function on $X$ with poles in $A$ whose principal part at every $a\in A$ is $p_a$. For the proof let $\dot p_a$ be the distribution on $\mathbb C$ that we get from $p_a$ by the extension of Example~\ref{x:pointsources}(2). The support of $\partial_{\bar z}\dot p_a$ is contained in $\{a\}$. So the sum of these distributions over all $a\in A$ is a distribution on $X$, and there is a $u\in\mathcal D'(X)$ with $\partial_{\bar z}u=\sum_a\partial_{\bar z}\dot p_a$. Then $u-\dot p_a$ is holomorphic near $a$, and $u$ is holomorphic outside $A$.
\end{example}

\subsection*{Notes}

Petrowsky proved that the solutions of elliptic systems with analytic coefficients are analytic, also for nonlinear systems, and he proved a converse for linear systems with constant coefficients \cite[p.~5--6]{Pet39}. For one equation with constant coefficients the equivalence of (a) and (d) in Theorem~\ref{t:elliptic} is \cite[Corollary~11.4.13]{HorII}, and that of (c) and (d) is \cite[Proposition~6]{Mal56}. For convex $X$ Kiselman found the largest convex open set in $\mathbb C^n$ to which all solutions extend \cite[Corollaire~5.2, Th\'eor\`eme~5.8]{Kis69}. It depends only on the zeros of $P_m$, and it contains all $x+iy$ with $x\in X$ and $|y|<\sigma|x-t|$ for all $t\in\mathbb R^n\setminus X$. The fundamental solution $E_0-Q_0\log|x|$ of a homogeneous elliptic operator is in \cite[Theorem~7.1.20]{HorI}. Theorem~\ref{t:elliptic} contains the remark after Theorem~7.1.22 there, that the fundamental solution extends analytically to a conic neighbourhood. The correction \eqref{e:entirecorrection} by an entire function is an application of an idea that gives fundamental solutions for all operators with constant coefficients; see \hyperref[s:malgrange]{Section~7.7}. Malgrange proved Theorems \ref{t:runge} and \ref{t:ellipticexistence} \cite[p.~336]{Mal56}, and also corresponding theorems on manifolds for elliptic operators with analytic coefficients. Lax proved an approximation theorem of this kind independently \cite{Lax56}. Our proofs are those of \cite[Theorems 4.4.5 and 4.4.6]{HorI}.

\section{The equation of Helmholtz}\label{s:helmholtz}

The equation $-\Delta u-k^2u=f$ with $k>0$ describes waves that oscillate in time with a single frequency. For $n\ge2$ the condition $u(x)\to0$ for $|x|\to\infty$ does not determine the solution, because the homogeneous equation also has solutions with this property. We compute fundamental solutions of $-\Delta+\kappa^2$ for complex numbers $\kappa$, and we get the outgoing waves for $\kappa=-ik$ as a limit. We prove Rellich's theorem that a solution of $\Delta u+k^2u=0$ for large $|x|$ cannot decay faster than $|x|^{(1-n)/2}$, and we show that Sommerfeld's radiation condition determines the solution. At the end we describe the solutions of $\Delta u+k^2u=0$ on the whole space.

Let $S$ be the unit sphere in $\mathbb R^n$, $d\omega$ its surface measure and $c_n$ its area. We write $r=|x|$ and $\omega=x/|x|$. Let $\mathcal H_l$ be the space of the harmonic polynomials that are homogeneous of degree $l$, considered as functions on $S$.

\subsection*{Fundamental solutions}

For $\kappa\in\mathbb C\setminus(-\infty,0]$ and $x\in\mathbb R^n\setminus\{0\}$ let $E_\kappa(x)=\frac1{2\kappa}e^{-\kappa r}$ if $n=1$, and
\begin{equation}\label{e:helmholtzkernel}
E_\kappa(x)=\frac1{2\kappa}\Bigl(\frac\kappa{2\pi r}\Bigr)^{\frac{n-1}2}\frac{e^{-\kappa r}}{\Gamma(\frac{n-1}2)}\int_0^\infty e^{-s}s^{\frac{n-3}2}\Bigl(1+\frac s{2\kappa r}\Bigr)^{\frac{n-3}2}ds
\end{equation}
if $n\ge2$. The powers of $\kappa$ and of $1+\frac s{2\kappa r}$ are the branches in $\mathbb C\setminus(-\infty,0]$ that are positive for $\kappa>0$. For odd $n$ the integral is a polynomial in $1/(\kappa r)$. For example, $E_\kappa(x)=\frac1{4\pi r}e^{-\kappa r}$ if $n=3$.

\begin{theorem}\label{t:helmholtzkernel}\tagat{0K4Q}\nobreak 
\begin{enumerate}
\item[(a)] For every $\kappa\in\mathbb C\setminus(-\infty,0]$ the function $E_\kappa$ is locally integrable, and it is a fundamental solution of $-\Delta+\kappa^2$. For $\varphi\in C_c^\infty(\mathbb R^n)$ the number $E_\kappa(\varphi)$ is a holomorphic function of $\kappa$.
\item[(b)] Let $0<\theta<\pi$. There is a number $C$ such that for $|\arg\kappa|\le\theta$ and $|\kappa|r\ge1$
\[
|E_\kappa(x)|\le C\,|\kappa|^{(n-3)/2}\,r^{(1-n)/2}\,e^{-r\operatorname{Re}\kappa} .
\]
For $|\kappa|r\le1$ we have $|E_\kappa(x)|\le Cr^{2-n}$ if $n\ge3$, $|E_\kappa(x)|\le C\bigl(1+\log\frac1{|\kappa|r}\bigr)$ if $n=2$, and $|E_\kappa(x)|\le C/|\kappa|$ if $n=1$.
\item[(c)] If $\operatorname{Re}\kappa>0$, then $E_\kappa$ is integrable, $\hat E_\kappa(\xi)=(|\xi|^2+\kappa^2)^{-1}$, and $E_\kappa$ is the only tempered fundamental solution of $-\Delta+\kappa^2$.
\item[(d)] For $k>0$ let $G_k=E_{-ik}$ and $G_{-k}=E_{ik}$. In $\mathcal S'(\mathbb R^n)$ we have
\[
\hat G_{\pm k}(\xi)=\lim_{\eps\to0,\,\eps>0}\bigl(|\xi|^2-k^2\mp i\eps\bigr)^{-1} ,
\]
and
\begin{equation}\label{e:spectralsphere}
G_k(x)-G_{-k}(x)=\frac{i\,k^{n-2}}{2(2\pi)^{n-1}}\int_Se^{ik\langle x,\omega\rangle}\,d\omega .
\end{equation}
\item[(e)] If $E_\kappa$ on $\mathbb R^n$ is the function $F_n(r)$, then $F_{n+2}(r)=-\frac1{2\pi r}F_n'(r)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $n\ge2$ and $\kappa>0$. The substitution $s=\kappa r(t-1)$ gives $E_\kappa(x)=a_n\kappa^{n-2}f(r)$ with
\[
f(r)=\int_1^\infty e^{-\kappa rt}(t^2-1)^{\frac{n-3}2}dt,\qquad a_n=\frac{2^{1-n}\pi^{(1-n)/2}}{\Gamma(\frac{n-1}2)} .
\]
We have
\[
f''+\frac{n-1}rf'-\kappa^2f=-\frac\kappa r\int_1^\infty\frac d{dt}\Bigl(e^{-\kappa rt}(t^2-1)^{\frac{n-1}2}\Bigr)dt=0 .
\]
So $(-\Delta+\kappa^2)E_\kappa=0$ for $x\ne0$. With $s=\kappa rt$ we get for $r\to0$
\[
-r^{n-1}f'(r)=\kappa^{2-n}\int_{\kappa r}^\infty s\,e^{-s}(s^2-\kappa^2r^2)^{\frac{n-3}2}ds\to\kappa^{2-n}\,\Gamma(n-1) .
\]
By the duplication formula $a_n\,\Gamma(n-1)\,c_n=1$. So $r^{n-1}\partial_rE_\kappa\to-1/c_n$. Moreover $r^{n-1}E_\kappa\to0$ for $r\to0$. For $\varphi\in C_c^\infty(\mathbb R^n)$ Green's formula gives
\[
\int_{|x|>\eps}E_\kappa\,(-\Delta\varphi+\kappa^2\varphi)\,dx=\int_{|x|=\eps}(E_\kappa\,\partial_r\varphi-\varphi\,\partial_rE_\kappa)\,dS\to\varphi(0)\qquad(\eps\to0).
\]
So $E_\kappa$ is a fundamental solution for $\kappa>0$. For $n=1$ this is clear.

(b) Let $z=\kappa r$ and $|\arg z|\le\theta$. There is a $c>0$ with $|2z+s|\ge c(|z|+s)$ for $s\ge0$. So the integral in \eqref{e:helmholtzkernel} is bounded for $|z|\ge1$. For $|z|\le1$ it is at most $C|z|^{(3-n)/2}$ if $n\ge3$. If $n=2$, then it is at most
\begin{align*}
C|z|^{1/2}\int_0^\infty\frac{e^{-s}\,ds}{s^{1/2}(|z|+s)^{1/2}}&\le C|z|^{1/2}\Bigl(\int_0^{|z|}\frac{ds}{(s|z|)^{1/2}}+\int_{|z|}^\infty\frac{e^{-s}}s\,ds\Bigr)\\
&\le C'|z|^{1/2}\Bigl(1+\log\frac1{|z|}\Bigr) .
\end{align*}
This gives (b). So $E_\kappa$ is locally integrable, and $E_\kappa(\varphi)$ is holomorphic in $\kappa$. By analytic continuation $E_\kappa(-\Delta\varphi+\kappa^2\varphi)=\varphi(0)$ for all $\kappa\in\mathbb C\setminus(-\infty,0]$. This proves (a).

(c) By (b) $E_\kappa$ is integrable. Hence $(|\xi|^2+\kappa^2)\hat E_\kappa=1$. Since $\kappa^2\notin(-\infty,0]$, the factor has no zeros in $\mathbb R^n$. The uniqueness is contained in Proposition~\ref{p:liouville}(a).

(d) For $\eps>0$ let $\kappa_\eps$ be the number with $\kappa_\eps^2=-k^2-i\eps$ and $\operatorname{Re}\kappa_\eps>0$. Then $\kappa_\eps\to-ik$. By (b) and dominated convergence $E_{\kappa_\eps}\to G_k$ in $\mathcal S'(\mathbb R^n)$, and with (c) we get the formula for $\hat G_k$. The formula for $\hat G_{-k}$ follows by complex conjugation. The difference of the two functions before the limit is $2i\eps((|\xi|^2-k^2)^2+\eps^2)^{-1}$. In polar coordinates with $t=|\xi|^2$ we see that it converges to the distribution $\varphi\mapsto\pi i\,k^{n-2}\int_S\varphi(k\omega)\,d\omega$, and its inverse Fourier transform is the right side of \eqref{e:spectralsphere}.

(e) It is enough to prove this for $\kappa>0$. For $n=1$ it is a direct calculation. For $n\ge2$ we integrate by parts:
\[
-f'(r)=\kappa\int_1^\infty t\,e^{-\kappa rt}(t^2-1)^{\frac{n-3}2}dt=\frac{\kappa^2r}{n-1}\int_1^\infty e^{-\kappa rt}(t^2-1)^{\frac{n-1}2}dt ,
\]
and $a_{n+2}=a_n/(2\pi(n-1))$.
\end{proof}

The function $f$ in the proof is one of the integrals for Macdonald's functions $K_\nu$. With $\nu=\frac n2-1$ and Hankel's function $H_\nu^{(1)}$ we have
\[
E_\kappa(x)=(2\pi)^{-n/2}\Bigl(\frac\kappa r\Bigr)^\nu K_\nu(\kappa r),\qquad G_k(x)=\frac i4\Bigl(\frac k{2\pi r}\Bigr)^\nu H_\nu^{(1)}(kr) .
\]
For $n=2$ this is $E_\kappa(x)=\frac1{2\pi}K_0(\kappa r)$ with $K_0(z)=\int_0^\infty e^{-z\cosh v}dv$ for $\operatorname{Re}z>0$. For $n\ge3$ and $\kappa\to0$ in a sector $|\arg\kappa|\le\theta<\pi$ the functions $E_\kappa$ converge to the Newton kernel $\frac1{(n-2)c_n}r^{2-n}$. This follows from \eqref{e:helmholtzkernel} by dominated convergence, if we write $1+\frac s{2\kappa r}=\frac{2\kappa r+s}{2\kappa r}$. When we differentiate the equation $(-\Delta+\kappa^2)E_\kappa=\delta$ with respect to $\kappa$, we see that $-\frac1{2\kappa}\frac\partial{\partial\kappa}E_\kappa$ is a fundamental solution of $(-\Delta+\kappa^2)^2$. For $n=3$ it is $\frac1{8\pi\kappa}e^{-\kappa r}$. On the line the fundamental solutions of $-\partial^2-k^2$ are the functions $\frac i{2k}e^{ik|x|}+ae^{ikx}+be^{-ikx}$ with $a,b\in\mathbb C$.

If $-\Delta u-k^2u=f$, then $(\partial_t^2-\Delta)(e^{-ikt}u)=e^{-ikt}f$. For large $r$ the function $e^{-ikt}G_k(x)$ is close to a multiple of $r^{(1-n)/2}e^{ik(r-t)}$. This is a wave that moves away from the origin. So $G_k$ is called the \emph{outgoing}\index{outgoing solution} fundamental solution, and $G_{-k}$ the \emph{incoming}\index{incoming solution} one. The functions $E_\kappa$ are smooth outside of the origin. By Proposition~\ref{p:fundamentalsolution}(c) all distributions $u$ with $-\Delta u+\kappa^2u=0$ on an open set are smooth functions. We use this without mention.

Let $u$ be a solution of $\Delta u+k^2u=0$ near the closed ball with the centre $x_0$ and the radius $r$. The mean value of $u$ over the sphere $|x-x_0|=r$ is $j(kr)\,u(x_0)$, where $j(|x|)$ is the mean value of $e^{i\langle x,\omega\rangle}$ over $S$. For the means define a solution that is invariant under rotations about $x_0$, and such a solution is determined by its value at $x_0$, because the other solutions of the ordinary differential equation for $r$ are singular at $r=0$. For $n=3$ we have $j(r)=\frac{\sin r}r$.

\subsection*{The behaviour at infinity}

\begin{lemma}\label{l:radialwaves}\tagat{0K4R}\nobreak 
Let $k>0$ and $\lambda\in\mathbb R$, and let $w\ne0$ be a solution of $w''+(k^2-\lambda r^{-2})w=0$ on an interval $(r_0,\infty)$ with $r_0>0$. There are $\alpha,\beta\in\mathbb C$, not both $0$, such that for $r\to\infty$
\[
w(r)=\alpha e^{ikr}+\beta e^{-ikr}+O(\tfrac1r),\qquad w'(r)=ik\,(\alpha e^{ikr}-\beta e^{-ikr})+O(\tfrac1r) .
\]
In particular $|w'|^2+k^2|w|^2\to2k^2(|\alpha|^2+|\beta|^2)>0$.
\end{lemma}

\begin{proof}
Let $p=(w'+ikw)e^{-ikr}$ and $q=(w'-ikw)e^{ikr}$. Then $p'=\lambda r^{-2}we^{-ikr}$ and $q'=\lambda r^{-2}we^{ikr}$, and $2ikw=pe^{ikr}-qe^{-ikr}$. So $N=|p|^2+|q|^2$ satisfies $|N'|\le Cr^{-2}N$, and $N$ has no zeros because $w\ne0$. Hence $\log N$ has a finite limit for $r\to\infty$. Therefore $p$ and $q$ are bounded, and they converge with an error $O(\frac1r)$. Their limits $2ik\alpha$ and $-2ik\beta$ are not both $0$.
\end{proof}

Let $u$ be a solution of $\Delta u+k^2u=0$ for $|x|>R$, and let $Y\in\mathcal H_l$ with $\|Y\|_{L^2(S)}=1$. We write
\begin{equation}\label{e:radialcomponent}
w_Y(r)=r^{\frac{n-1}2}\int_Su(r\omega)\,\overline{Y(\omega)}\,d\omega\qquad(r>R).
\end{equation}
As in the proof of Theorem~\ref{t:laurent} the integral $f(r)$ satisfies $f''+\frac{n-1}rf'+\bigl(k^2-\frac{l(l+n-2)}{r^2}\bigr)f=0$. So $w_Y$ is a solution of the equation in Lemma~\ref{l:radialwaves} with $\lambda=l(l+n-2)+\frac14(n-1)(n-3)$. If $u\ne0$, then $w_Y\ne0$ for some $Y$, because $L^2(S)$ is the orthogonal sum of the spaces $\mathcal H_l$.

\begin{theorem}[Rellich]\label{t:rellich}\tagat{0K4S}\index{Rellich's theorem}\nobreak 
Let $k>0$, and let $u\ne0$ be a distribution on the set $\{x\in\mathbb R^n:|x|>R\}$ with $\Delta u+k^2u=0$. For every $R_0>R$ there is a number $p>0$ with
\[
\int_{R_0<|x|<\rho}|u|^2\,dx\ge p\,\rho
\]
for all sufficiently large $\rho$. In particular, a solution with $u(x)=o(|x|^{(1-n)/2})$ for $|x|\to\infty$ is $0$.
\end{theorem}

\begin{proof}
We choose $Y$ with $w_Y\ne0$. The integral of $|u|^2$ is at least $\int_{R_0}^\rho|w_Y(r)|^2dr$. By Lemma~\ref{l:radialwaves} this integral divided by $\rho$ converges to $|\alpha|^2+|\beta|^2>0$ for $\rho\to\infty$.
\end{proof}

\begin{theorem}\label{t:radiation}\tagat{0K4T}\index{Sommerfeld's radiation condition}\nobreak 
Let $k>0$ and $f\in\mathcal E'(\mathbb R^n)$. The distribution $u=G_k*f$ is the only solution of $-\Delta u-k^2u=f$ on $\mathbb R^n$ with
\begin{equation}\label{e:radiation}
\liminf_{\rho\to\infty}\int_{|x|=\rho}\Bigl|\frac{\partial u}{\partial r}-iku\Bigr|^2dS=0 .
\end{equation}
For $r=|x|\to\infty$ we have uniformly in $\omega=x/|x|$
\begin{equation}\label{e:farfield}
u(x)=\frac i{2k}\Bigl(\frac k{2\pi ir}\Bigr)^{\frac{n-1}2}e^{ikr}\bigl(\hat f(k\omega)+O(\tfrac1r)\bigr),\qquad\frac{\partial u}{\partial r}-iku=O\bigl(r^{-\frac{n+1}2}\bigr) .
\end{equation}
\end{theorem}

\begin{proof}
By \eqref{e:helmholtzkernel} $G_k(x)=\frac i{2k}\bigl(\frac k{2\pi ir}\bigr)^{(n-1)/2}e^{ikr}a(r)$ with $a(r)=1+O(\frac1r)$, and the derivatives of $a$ are $O(r^{-2})$. Let the support of $f$ be contained in the ball $|y|<R$. For $x=r\omega$ and $|y|<R$ we have $|x-y|=r-\langle\omega,y\rangle+O(\frac1r)$. So
\[
G_k(x-y)=\frac i{2k}\Bigl(\frac k{2\pi ir}\Bigr)^{\frac{n-1}2}e^{ikr}\bigl(e^{-ik\langle\omega,y\rangle}+O(\tfrac1r)\bigr) ,
\]
and this is also true for the derivatives with respect to $y$. We apply $f$ to these functions of $y$ and get the first formula in \eqref{e:farfield}, because $f(e^{-ik\langle\omega,\cdot\rangle})=\hat f(k\omega)$. Since $\partial_r|x-y|=1+O(r^{-2})$ and $(\partial_r-ik)G_k=O(r^{-(n+1)/2})$, we get the second one in the same way. So the integral in \eqref{e:radiation} is $O(\rho^{-2})$ for $u=G_k*f$.

Let $v$ be the difference of $G_k*f$ and another solution with \eqref{e:radiation}. Then $\Delta v+k^2v=0$ on $\mathbb R^n$, and $v$ satisfies \eqref{e:radiation}. By Green's formula the integral of $\overline v\,\partial_rv$ over the sphere $|x|=\rho$ is real. So
\[
\int_{|x|=\rho}|\partial_rv-ikv|^2\,dS=\int_{|x|=\rho}\bigl(|\partial_rv|^2+k^2|v|^2\bigr)dS ,
\]
and there are $\rho_j\to\infty$ for which the right side converges to $0$. For $Y\in\mathcal H_l$ with $\|Y\|_{L^2(S)}=1$ let $w=w_Y$ be the function \eqref{e:radialcomponent} for $v$. Then $|w(\rho)|^2\le\int_{|x|=\rho}|v|^2dS$, and $|w'(\rho)-\frac{n-1}{2\rho}w(\rho)|^2\le\int_{|x|=\rho}|\partial_rv|^2dS$. So $|w'|^2+k^2|w|^2$ converges to $0$ for the sequence $\rho_j$. By Lemma~\ref{l:radialwaves} $w=0$. This is true for all $Y$, and so $v=0$.
\end{proof}

Let $u$ be a solution of $\Delta u+k^2u=0$ for $|x|>R$ with \eqref{e:radiation}, for example a wave that is scattered by an obstacle in the ball $|x|\le R$. Let $\chi\in C_c^\infty(\mathbb R^n)$ be $1$ near this ball, $u_1=(1-\chi)u$ and $f=-\Delta u_1-k^2u_1$. Then $f\in C_c^\infty(\mathbb R^n)$, and $u_1=G_k*f$ by Theorem~\ref{t:radiation}. So $u$ has the form \eqref{e:farfield} for large $|x|$. The function $\hat f(k\omega)$ on $S$ is the \emph{far field}\index{far field} of $u$. By Theorem~\ref{t:rellich} it determines $u$ for $|x|>R$.

Every solution $u$ of $\Delta u+k^2u=0$ for $|x|>R$ is in exactly one way the sum of a solution on $\mathbb R^n$ and a solution for $|x|>R$ with \eqref{e:radiation}. For let $u_1$ and $f$ be defined as before. Then $v=u_1-G_k*f$ is a solution on $\mathbb R^n$, and $u-v=G_k*f$ for large $|x|$. The decomposition is unique, because a solution on $\mathbb R^n$ with \eqref{e:radiation} is $0$ by Theorem~\ref{t:radiation}.

\subsection*{Waves on the whole space}

\begin{theorem}[Hartman and Wilcox]\label{t:herglotzwaves}\tagat{0K4U}\index{Hartman and Wilcox, theorem of}\nobreak 
Let $n\ge2$ and $k>0$.
\begin{enumerate}
\item[(a)] For $g\in\mathcal D'(S)$ let $u(x)$ be the value of $g$ at the function $\omega\mapsto e^{ik\langle x,\omega\rangle}$. Then $u$ is a tempered solution of $\Delta u+k^2u=0$ on $\mathbb R^n$. Every tempered solution has this form with exactly one $g\in\mathcal D'(S)$.
\item[(b)] Let $u$ be a solution of $\Delta u+k^2u=0$ on $\mathbb R^n$. The numbers $\frac1\rho\int_{|x|<\rho}|u|^2dx$, $\rho\ge1$, are bounded if and only if $u$ has this form with a function $g\in L^2(S)$. In this case
\[
\lim_{\rho\to\infty}\frac1\rho\int_{|x|<\rho}|u|^2\,dx=2\Bigl(\frac{2\pi}k\Bigr)^{n-1}\int_S|g|^2\,d\omega .
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(a) If $m$ is the order of $g$, then $|u(x)|\le C(1+|x|)^m$. The equation $\Delta u+k^2u=0$ holds because it holds for $e^{ik\langle x,\omega\rangle}$, and $\hat u(\varphi)=(2\pi)^ng(\varphi(k\,\cdot\,))$ for $\varphi\in\mathcal S(\mathbb R^n)$. So $g$ is determined by $u$.

Let $u$ be a tempered solution. Then $(|\xi|^2-k^2)\hat u=0$. Let $\chi\in C_c^\infty((0,\infty))$ be $1$ near $k$, and let $g(\psi)=(2\pi)^{-n}\hat u(\chi(|\xi|)\psi(\xi/|\xi|))$ for $\psi\in C^\infty(S)$. For $\varphi\in\mathcal S(\mathbb R^n)$ the function $\varphi(\xi)-\chi(|\xi|)\varphi(k\xi/|\xi|)$ vanishes for $|\xi|=k$. So it is the product of $|\xi|^2-k^2$ and a function in $\mathcal S(\mathbb R^n)$. Hence $\hat u(\varphi)=(2\pi)^ng(\varphi(k\,\cdot\,))$. The support of $\hat u$ is compact, and $u(x)=(2\pi)^{-n}\hat u(e^{i\langle x,\cdot\rangle})$ is the value of $g$ at $\omega\mapsto e^{ik\langle x,\omega\rangle}$.

(b) Let $g\in L^2(S)$. We show that
\begin{equation}\label{e:restriction}
\int_{|x|<\rho}|u|^2\,dx\le C\rho\,\|g\|_{L^2(S)}^2\qquad(\rho>0).
\end{equation}
The sphere is covered by the $2n$ sets on which $\omega_j>\frac1{2\sqrt n}$ or $-\omega_j>\frac1{2\sqrt n}$ for some $j$. So we may assume that $g=0$ where $\omega_n\le\frac1{2\sqrt n}$. We write $x=(x',x_n)$ and use $\omega'$ as coordinates. Then $d\omega=\omega_n^{-1}d\omega'$, and for fixed $x_n$ the function $u(\,\cdot\,,x_n)$ is the inverse Fourier transform of a function on $\mathbb R^{n-1}$. By Plancherel's theorem
\[
\int|u(x',x_n)|^2dx'=\Bigl(\frac{2\pi}k\Bigr)^{n-1}\int\frac{|g|^2}{\omega_n^2}\,d\omega'\le2\sqrt n\,\Bigl(\frac{2\pi}k\Bigr)^{n-1}\|g\|_{L^2(S)}^2 .
\]
We integrate over $|x_n|<\rho$ and get \eqref{e:restriction}.

Because of \eqref{e:restriction} it is enough to prove the formula for the limit for all $g$ in a dense subset of $L^2(S)$. We take the functions $g(\omega)=\hat f(k\omega)$ with $f\in C_c^\infty(\mathbb R^n)$. By the uniqueness in (a) no function $h\ne0$ in $L^2(S)$ satisfies $\int_Sgh\,d\omega=0$ for all these $g$. So they are dense. By \eqref{e:spectralsphere} $(G_k-G_{-k})*f=\frac i2(2\pi)^{1-n}k^{n-2}u$. The asymptotic formula for $G_{-k}*f$ is the complex conjugate of \eqref{e:farfield} for $\overline f$. So
\[
u(x)=\Bigl(\frac{2\pi}{kr}\Bigr)^{\frac{n-1}2}\bigl(i^{-\frac{n-1}2}e^{ikr}g(\omega)+i^{\frac{n-1}2}e^{-ikr}g(-\omega)+O(\tfrac1r)\bigr) .
\]
The products of the first two terms contain the factors $e^{\pm2ikr}$ and do not contribute to the limit. This proves the formula.

Now let $\int_{|x|<\rho}|u|^2dx\le M^2\rho$ for $\rho\ge1$. Then $u$ is tempered, and (a) gives a distribution $g$. Let $\eta\in\mathcal S(\mathbb R^n)$ be a function with $\eta(0)=1$ for which $\hat\eta$ vanishes outside the unit ball, and let $u_\rho(x)=\eta(x/\rho)u(x)$. We have $|\eta(x/\rho)|\le C2^{-j}$ for $2^{j-1}\rho\le|x|<2^j\rho$, $j=1,2,\dots$, and hence $\int|u_\rho|^2dx\le C'M^2\rho$. The Fourier transform of $u_\rho$ vanishes at all $\xi$ with $||\xi|-k|>\frac1\rho$. For $\varphi\in C_c^\infty(\mathbb R^n)$ we have
\[
|\hat u_\rho(\varphi)|^2\le(2\pi)^nC'M^2\,\rho\int_{||\xi|-k|\le1/\rho}|\varphi(\xi)|^2d\xi .
\]
For $\rho\to\infty$ we get $|\hat u(\varphi)|^2\le C''M^2\int_S|\varphi(k\omega)|^2d\omega$. So $|g(\psi)|\le C'''M\|\psi\|_{L^2(S)}$ for all $\psi\in C^\infty(S)$, and $g\in L^2(S)$.
\end{proof}

\subsection*{Notes}

Sommerfeld introduced the radiation condition for $n\le3$, together with a condition of boundedness for $r^{(n-1)/2}u$, and he derived the uniqueness from them under the assumption that Green's function exists \cite[p.~327--333]{Som12}. Magnus gave a proof without this assumption \cite{Mag42}. Rellich proved Theorem~\ref{t:rellich}, and he showed that the second condition is superfluous \cite[p.~57--61]{Rel43}. Our proof of the theorem is his. He takes the asymptotic behaviour of the solutions in Lemma~\ref{l:radialwaves}, which are Bessel functions, as known. Wilcox proved that it is enough to have the radiation condition in the mean over the spheres; see \cite[p.~234]{HaWi61}. The decomposition of the solutions for $|x|>R$ is due to John; it is \cite[Theorem~3]{HaWi61}. Theorem~\ref{t:herglotzwaves}(b) is \cite[Theorem~4 and Corollary~4.1]{HaWi61}. The solutions in (b) are called \emph{Herglotz wave functions}; Hartman and Wilcox also treat the solutions in exterior domains with the condition in (b). Theorem~\ref{t:herglotzwaves}(a) is in another form \cite[Corollary~1.11]{BFLPV21}. The two estimates for $L^2(S)$ in our proof are \cite[Theorems 7.1.26 and 7.1.27]{HorI} for the sphere, and the formula for the limit is a special case of \cite[Theorem~7.1.28]{HorI}.

\section{The equations of heat and of Schrödinger}\label{s:heat}

The heat operator $\partial_t-\Delta$ and the operator $\partial_t-i\Delta$ of Schr\"odinger's equation belong to one family of operators. The Fourier transform with respect to $x$ gives the solution of Cauchy's problem for all of them in the space of tempered distributions. We begin with this. The solutions of the heat equation are smooth, but in general they are not analytic in $t$, and without a bound at infinity they are not determined by their initial values. We prove Tikhonov's uniqueness theorem, Widder's theorem on nonnegative solutions and a theorem on distributions as initial values. The solutions of Schr\"odinger's equation behave in another way. We describe them by the Fourier transform of a modified initial value.

The points of $\mathbb R^{1+n}=\mathbb R\times\mathbb R^n$ are $(t,x)$, and $\Delta$ acts on $x$. If $u$ is a function on a subset of $\mathbb R^{1+n}$, then $u(t)$ is the function $x\mapsto u(t,x)$.

\subsection*{Cauchy's problem for tempered distributions}

Let $A$ be a symmetric complex $n\times n$-matrix whose real part is positive semidefinite, $A(\partial)=\sum A_{jk}\partial_j\partial_k$ and $L=\partial_t-A(\partial)$. For $t\ge0$ let $K_t\in\mathcal S'(\mathbb R^n)$ be the distribution with
\begin{equation}\label{e:gaussmultiplier}
\hat K_t(\xi)=e^{-t\langle A\xi,\xi\rangle} .
\end{equation}
The derivatives of this function have at most polynomial growth. So $K_t*v$ is defined for all $v\in\mathcal S'(\mathbb R^n)$, and it has the Fourier transform $\hat K_t\hat v$. If $\det A\ne0$ and $t>0$, then by Theorem~\ref{t:gaussians}
\begin{equation}\label{e:gausskernel}
K_t(x)=(4\pi t)^{-n/2}(\det A)^{-1/2}\,e^{-\langle A^{-1}x,x\rangle/(4t)} .
\end{equation}

\begin{theorem}\label{t:temperedcauchy}\tagat{0K4V}\nobreak 
\begin{enumerate}
\item[(a)] Let $f\in\mathcal S'(\mathbb R^{1+n})$ have its support in the half-space $t\ge0$. There is exactly one $u\in\mathcal S'(\mathbb R^{1+n})$ with support in this half-space and $Lu=f$.
\item[(b)] Let $v\in\mathcal S'(\mathbb R^n)$. The distribution $K_t*v$ is a continuous function of $t\in[0,\infty)$ with values in $\mathcal S'(\mathbb R^n)$, and $K_0*v=v$. For $f=\delta(t)\otimes v$ the solution in (a) is
\[
u(\varphi)=\int_0^\infty(K_t*v)(\varphi(t))\,dt\qquad(\varphi\in\mathcal S(\mathbb R^{1+n})).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Let $\varphi\in\mathcal S(\mathbb R^{1+n})$, let $\hat\varphi(t,\xi)$ be its Fourier transform with respect to $x$, and let $\psi(t,x)$ be the function with
\begin{equation}\label{e:backwards}
\hat\psi(t,\xi)=\int_0^\infty e^{-s\langle A\xi,\xi\rangle}\,\hat\varphi(t+s,\xi)\,ds .
\end{equation}
The derivatives of the first factor with respect to $\xi$ are bounded by powers of $1+s$ and $1+|\xi|$. So for $t>-1$ all derivatives of $\psi$ are rapidly decreasing. We have $\partial_t\hat\psi=\langle A\xi,\xi\rangle\hat\psi-\hat\varphi$. This means that ${}^tL\psi=\varphi$ with the transposed operator ${}^tL=-\partial_t-A(\partial)$. If $\varphi={}^tL\varphi_1$ with $\varphi_1\in\mathcal S(\mathbb R^{1+n})$, then an integration by parts gives $\psi=\varphi_1$.

Let $\chi\in C^\infty(\mathbb R)$ be $1$ for $t>-\frac13$ and $0$ for $t<-\frac23$. Then $\chi(t)\psi\in\mathcal S(\mathbb R^{1+n})$, and this function depends continuously on $\varphi$. If $u$ is a solution as in (a), then $u(\varphi)=u({}^tL(\chi\psi))=f(\chi\psi)$, because ${}^tL(\chi\psi)=\varphi$ for $t>-\frac13$. So $u$ is determined by $f$. Conversely we define $u(\varphi)=f(\chi\psi)$. This is a tempered distribution. If $\varphi$ vanishes for $t>-\eps$, then so does $\psi$. So the support of $u$ is contained in the half-space $t\ge0$. For $\varphi={}^tL\varphi_1$ we get $(Lu)(\varphi_1)=u(\varphi)=f(\chi\varphi_1)=f(\varphi_1)$. This proves (a).

(b) For $\varphi\in\mathcal S(\mathbb R^n)$ the function $K_t*\varphi$ is a continuous function of $t\ge0$ with values in $\mathcal S(\mathbb R^n)$, because its Fourier transform is $e^{-t\langle A\xi,\xi\rangle}\hat\varphi$. Since $K_t$ is even, $(K_t*v)(\varphi)=v(K_t*\varphi)$. This gives the first statement. By \eqref{e:backwards} $\psi(0)=\int_0^\infty K_s*\varphi(s)\,ds$. So $f(\chi\psi)=v(\psi(0))$ is the integral in (b).
\end{proof}

In particular
\begin{equation}\label{e:causalgauss}
E(\varphi)=\int_0^\infty K_t(\varphi(t))\,dt
\end{equation}
is a fundamental solution of $L$, and it is the only tempered one with support in the half-space $t\ge0$. Its order is at most $\lfloor\frac n2\rfloor+1$. For $|K_t(\psi)|\le(2\pi)^{-n}\|\hat\psi\|_{L^1}$, and by Theorem~\ref{t:fouriersobolev} the last norm is bounded by the $L^2$ norms of the derivatives of $\psi$ of order at most $\lfloor\frac n2\rfloor+1$. If $\operatorname{Re}A$ is positive definite, then $|K_t(x)|\le Ct^{-n/2}e^{-c|x|^2/t}$ with $c>0$, and there are similar bounds for the derivatives. In this case $E$ is a locally integrable function that is smooth on $\mathbb R^{1+n}\setminus\{0\}$, and by Proposition~\ref{p:fundamentalsolution}(c) all solutions of $Lu=0$ are smooth functions. If $A=iB$ with a real matrix $B$ and $\det B\ne0$, then $|K_t(x)|$ is a multiple of $t^{-n/2}$. For $n\ge2$ this is not locally integrable on $\mathbb R^{1+n}$. In this case \eqref{e:causalgauss} is not an absolutely convergent integral over $t$ and $x$, and $E$ is not smooth at any point $(0,x)$.

\subsection*{The heat equation: regularity}

Now let $A=1$. So $K_t(x)=(4\pi t)^{-n/2}e^{-|x|^2/(4t)}$ for $t>0$, and $E(t,x)$ is $K_t(x)$ for $t>0$ and $0$ for $t\le0$. A solution of the heat equation in an open set $X\subseteq\mathbb R^{1+n}$ is a distribution $u$ on $X$ with $\partial_tu=\Delta u$.

\begin{theorem}\label{t:caloricregularity}\tagat{0K4W}\nobreak 
Let $u$ be a solution of the heat equation in $X$. For every compact set $K\subset X$ there are positive numbers $C$ and $\eps$ with the following properties.
\begin{enumerate}
\item[(a)] For every $(t,x)\in K$ the function $u(t)$ extends to a holomorphic function in the ball $\{\zeta\in\mathbb C^n:|\zeta-x|<\eps\}$, and the absolute value of this function is at most $C$.
\item[(b)] For $(t,x)\in K$ and all $k$ and $\alpha$ we have $|\partial_t^k\partial_x^\alpha u(t,x)|\le C\,\eps^{-2k-|\alpha|}\,(2k+|\alpha|)!$.
\end{enumerate}
In (b) the number $(2k+|\alpha|)!$ cannot be replaced by $\Gamma(\lambda k+|\alpha|+1)$ with $\lambda<2$.
\end{theorem}

\begin{proof}
For $t>0$ the function $K_t$ extends to an entire function, and $|K_t(\zeta)|=(4\pi t)^{-n/2}e^{(|\operatorname{Im}\zeta|^2-|\operatorname{Re}\zeta|^2)/(4t)}$. Let $\gamma>0$. If $|\operatorname{Re}\zeta|\ge\gamma$ and $|\operatorname{Im}\zeta|\le\frac12\gamma$, then $|K_t(\zeta)|\le(4\pi t)^{-n/2}e^{-3\gamma^2/(16t)}$. If $t\ge\gamma$ and $|\operatorname{Im}\zeta|\le\gamma$, then $|K_t(\zeta)|\le(4\pi\gamma)^{-n/2}e^{\gamma/4}$. So there is a number $C_\gamma$ such that for all $(t,x)$ with $t\le0$ or $t\ge\gamma$ or $|x|\ge2\gamma$ the function $E(t,\,\cdot\,)$ extends to a holomorphic function in the ball $|\zeta-x|<\frac12\gamma$ whose absolute value is at most $C_\gamma$.

The function $u$ is smooth. Let $\chi\in C_c^\infty(X)$ be $1$ near $K$, and let $f=(\partial_t-\Delta)(\chi u)$. The support of $f$ is a compact set that does not meet $K$, and
\[
u(t,x)=\int E(t-s,x-y)\,f(s,y)\,ds\,dy\qquad((t,x)\in K).
\]
If $\gamma$ is small, then this formula also holds at the points $(t,x')$ with $|x'-x|<\gamma$, and $s\ge t$ or $t-s\ge\gamma$ or $|x-y|\ge2\gamma$ for all $(t,x)\in K$ and all $(s,y)$ in the support of $f$. This gives (a) with every $\eps\le\frac12\gamma$. By Cauchy's inequalities the derivatives $\partial_x^\beta u$ are at most $C(2\sqrt n/\gamma)^{|\beta|}|\beta|!$ on $K$. Since $\partial_t^ku=\Delta^ku$ is a sum of $n^k$ derivatives of order $2k$, we get (b) for $\eps\le\frac\gamma{2n}$.

Let $u=E$, $x\ne0$ and $\lambda<2$, and suppose that $|\partial_t^kE(t,x)|\le C^{k+1}\Gamma(\lambda k+1)$ for $|t|\le1$ and all $k$. All derivatives of $E(t,x)$ with respect to $t$ are $0$ at $t=0$. So by Taylor's formula $E(t,x)\le C(Ct)^k\,\Gamma(\lambda k+1)/k!$ for $0<t<1$ and all $k$. We may assume that $\lambda>1$. If $k$ is the integral part of $ct^{-1/(\lambda-1)}$ with a small number $c$, then the right side is at most $C'e^{-c't^{-1/(\lambda-1)}}$ with $c'>0$. Since $1/(\lambda-1)>1$, this contradicts $E(t,x)=(4\pi t)^{-n/2}e^{-|x|^2/(4t)}$ for $t\to0$.
\end{proof}

\subsection*{Uniqueness}

Let $u$ be a solution of the heat equation in $(0,T)\times\mathbb R^n$ that is bounded on $(0,T')\times K$ for all $T'<T$ and all compact sets $K$, and let $u(t)\to v$ in $\mathcal D'(\mathbb R^n)$ for $t\to0$. Let $u^0$ be the function that is $u$ for $t>0$ and $0$ for $t\le0$. Then
\begin{equation}\label{e:zeroextension}
(\partial_t-\Delta)u^0=\delta(t)\otimes v\quad\text{on }(-\infty,T)\times\mathbb R^n .
\end{equation}
For if $\varphi\in C_c^\infty((-\infty,T)\times\mathbb R^n)$, then
\[
-\int_\eta^T\!\!\int u\,(\partial_t\varphi+\Delta\varphi)\,dx\,dt=\int u(\eta,x)\,\varphi(\eta,x)\,dx\qquad(0<\eta<T),
\]
and for $\eta\to0$ the right side converges to $v(\varphi(0))$ by the theorem of Banach and Steinhaus.

\begin{theorem}[Tikhonov]\label{t:tikhonov}\tagat{0K4X}\index{Tikhonov's uniqueness theorem}\nobreak 
Let $u$ be a solution of the heat equation in $(0,T)\times\mathbb R^n$ with $|u(t,x)|\le Ce^{a|x|^2}$ for some numbers $C$ and $a$. If $u(t)\to0$ in $\mathcal D'(\mathbb R^n)$ for $t\to0$, then $u=0$.
\end{theorem}

\begin{proof}
We may assume that $a>0$. Let $0<T_1\le T$ and $4aT_1<1$. We show that $u=0$ for $t<T_1$. We can repeat this with the initial value $0$ at a time slightly before $T_1$, and after a finite number of steps we get $u=0$.

Let $\varphi\in C_c^\infty((-\infty,T_1)\times\mathbb R^n)$, and let $\psi$ be the function \eqref{e:backwards}, that is, $\psi(t)=\int_t^{T_1}K_{s-t}*\varphi(s)\,ds$. Then $-\partial_t\psi-\Delta\psi=\varphi$. We choose $\eta>0$ and $b>a$ with $4b(T_1+\eta)<1$. For $-\eta\le t<T_1$ only the kernels $K_r$ with $0<r<T_1+\eta$ occur in this formula, and hence
\[
|\psi(t,x)|+|\nabla\psi(t,x)|\le C'e^{-b|x|^2} .
\]
Let $\chi\in C^\infty(\mathbb R)$ be $1$ for $t>-\frac\eta3$ and $0$ for $t<-\frac{2\eta}3$, and let $\rho_R(x)=\rho(x/R)$ with $\rho\in C_c^\infty(\mathbb R^n)$, $\rho=1$ near $0$. The function $u^0$ in \eqref{e:zeroextension} is a solution of the heat equation, and it vanishes for $t<0$. We apply it to $(-\partial_t-\Delta)(\chi\rho_R\psi)$ and get
\[
\int u^0\rho_R\,\varphi\,dx\,dt=\int_{t>0}u\,(2\langle\nabla\rho_R,\nabla\psi\rangle+\psi\,\Delta\rho_R)\,dx\,dt .
\]
For $R\to\infty$ the right side converges to $0$, because $b>a$. So $\int u^0\varphi\,dx\,dt=0$ for all these functions $\varphi$.
\end{proof}

If $u$ is continuous on $[0,T)\times\mathbb R^n$, then there is a shorter proof with the maximum principle. We may assume that $u$ is real. Let $4aT_2<1$ and $0<T_1<\min(T,T_2)$. For $\eta>0$ the function
\[
w(t,x)=\eta\,(T_2-t)^{-n/2}\,e^{|x|^2/(4(T_2-t))}
\]
is a solution of the heat equation for $t<T_2$. Since $\frac1{4(T_2-t)}\ge\frac1{4T_2}>a$ for $0\le t\le T_1$, we have $|u(t,x)|\le w(t,x)$ for $|x|=R$, $0\le t\le T_1$ if $R$ is large. For $t=0$ this is also true, because $u(0)=0$. By the maximum principle, which is proved as in Step~1 of the next proof, $|u|\le w$ for $|x|\le R$ and $0\le t\le T_1$. We let $R\to\infty$ and then $\eta\to0$, and get $u=0$ for $t\le T_1$. A finite number of such steps gives $u(t)=0$ for every $t<T$.

If $v$ is a measurable function with $|v(x)|\le Ce^{a|x|^2}$, $a>0$, then $u(t)=K_t*v$ is a solution for $0<t<\frac1{4a}$, and $u(t)\to v$ in $\mathcal D'(\mathbb R^n)$. On $(0,T)$ with $T<\frac1{4a}$ it is the only solution with this initial value and a bound as in Theorem~\ref{t:tikhonov}. The exponent $2$ in this bound cannot be replaced by a greater number.

The integral $(K_t*v)(x)$ also converges for complex $t$ with $\operatorname{Re}\frac1t>4a$, and it is a holomorphic function of $t$. Let $u$ be a solution on $(0,T)\times\mathbb R^n$ with a bound as in Theorem~\ref{t:tikhonov}, with arbitrary initial values. For $0<s<T$ and small $t>0$ we have $u(s+t)=K_t*u(s)$. So $u$ is an analytic function of $t\in(0,T)$. By Theorem~\ref{t:caloricregularity} this is not true for solutions on arbitrary open sets.

\begin{example}[Tikhonov]\label{x:tikhonov}\tagat{0K4Y}\nobreak 
For every $\eps>0$ there is a solution $u\ne0$ of $\partial_tu=\partial_x^2u$ in $C^\infty(\mathbb R^2)$ with $u=0$ for $t\le0$ and $|u(t,x)|\le e^{C(1+|x|)^{2+\eps}}$. To construct it let $\alpha>1$, let $g(t)=e^{-t^{-\alpha}}$ for $t>0$ and $g(t)=0$ for $t\le0$, and let
\begin{equation}\label{e:tikhonovseries}
u(t,x)=\sum_{k=0}^\infty g^{(k)}(t)\,\frac{x^{2k}}{(2k)!} .
\end{equation}
There is a $\theta\in(0,1)$ with $\operatorname{Re}z^{-\alpha}\ge\frac12t^{-\alpha}$ for $t>0$ and $|z-t|\le\theta t$. By Cauchy's inequalities $|g^{(k)}(t)|\le k!\,(\theta t)^{-k}e^{-t^{-\alpha}/2}$. So the series and all its derivatives converge locally uniformly, and $u$ is a solution with $u(t,0)=g(t)$. Since $(k!)^2\le(2k)!$, we have for $t>0$
\[
|u(t,x)|\le\exp\Bigl(\frac{x^2}{\theta t}-\frac1{2t^\alpha}\Bigr)\le\exp\bigl(C|x|^{2\alpha/(\alpha-1)}\bigr) .
\]
The last exponent is at most $2+\eps$ if $\alpha$ is large.
\end{example}

\subsection*{Nonnegative solutions}

\begin{theorem}[Widder]\label{t:widder}\tagat{0K4Z}\index{Widder's theorem}\nobreak 
Let $0<T\le\infty$, and let $u\ge0$ be a solution of the heat equation in $(0,T)\times\mathbb R^n$. There is exactly one positive measure $\mu$ on $\mathbb R^n$ with
\begin{equation}\label{e:widder}
u(t,x)=\int K_t(x-y)\,d\mu(y)\qquad(0<t<T,\ x\in\mathbb R^n).
\end{equation}
It is the limit of $u(t)$ in $\mathcal D'(\mathbb R^n)$ for $t\to0$. In particular $u=0$ if this limit is $0$.
\end{theorem}

\begin{proof}
We may assume that $T<\infty$.

\emph{Step 1.} Let $w\ge0$ be a solution in $(0,T)\times\mathbb R^n$. We show that
\begin{equation}\label{e:minimalsolution}
\int K_t(x-y)\,w(s,y)\,dy\le w(s+t,x)\qquad(s,t>0,\ s+t<T).
\end{equation}
Let $g\in C_c(\mathbb R^n)$ with $0\le g\le w(s)$, let $0<T'<T-s$ and $\eta>0$. The function $h(t,x)=w(s+t,x)-(K_t*g)(x)+\eta(1+t)$ is continuous on $[0,T']\times\mathbb R^n$ and positive for $t=0$. It is also positive for large $|x|$, because $K_t*g$ converges to $0$ for $|x|\to\infty$ uniformly in $t\in[0,T']$. If $h$ had a value $\le0$, then it would have a minimum $\le0$ at a point with $t>0$, and there $\partial_th\le0$ and $\Delta h\ge0$. But $(\partial_t-\Delta)h=\eta>0$. So $h>0$. For $\eta\to0$ we get $K_t*g\le w(s+t)$, and we take the supremum over all $g$.

\emph{Step 2.} Let $0<s<T$ and
\[
w(t,x)=u(s+t,x)-\int K_t(x-y)\,u(s,y)\,dy\qquad(0<t<T-s).
\]
We show that $w=0$. By Step~1 $w\ge0$, and the integral is a solution, because it is the limit of an increasing sequence of solutions that are at most $u(s+t,x)$. It converges to $u(s,x)$ for $t\to0$, uniformly for $|x|\le R$. For let $t_1<T-s$. If $|x|\le R$, $|y|\ge2R$ and $t\le t_1/8$, then $|x-y|\ge\frac12|y|$ and hence
\begin{equation}\label{e:gausstail}
K_t(x-y)\le(4\pi t)^{-n/2}e^{-|y|^2/(16t)}\le\Bigl(\frac{t_1}t\Bigr)^{n/2}e^{-R^2/(8t)}\,K_{t_1}(y) ,
\end{equation}
and the integral of $K_{t_1}(y)u(s,y)$ is finite. So $w(t)\to0$ locally uniformly for $t\to0$.

The function $W(t,x)=\int_0^tw(r,x)\,dr$, extended by $0$ to $t\le0$, is continuous, and $\partial_tW$ is the extension of $w$ by $0$, which is a solution by \eqref{e:zeroextension}. So the derivative of $(\partial_t-\Delta)W$ with respect to $t$ is $0$. Since $W=0$ for $t<0$, $W$ is a solution. Then $\Delta W=w\ge0$ for $t>0$, and $W(t)$ is subharmonic. So $W(t,x)$ is at most the mean value of $W(t)$ over the ball $|y-x|<1$.

Let $\gamma>0$ and $0<t<T-s-2\gamma$. For $0<r\le t$ Step~1 for $w$ gives $\int K_\gamma(y)w(r,y)\,dy\le w(r+\gamma,0)$. Hence
\[
\int_{|y-x|<1}w(r,y)\,dy\le(4\pi\gamma)^{n/2}e^{(|x|+1)^2/(4\gamma)}\,w(r+\gamma,0) .
\]
We integrate over $r$ and get $W(t,x)\le C_\gamma e^{|x|^2/(2\gamma)}$. By Theorem~\ref{t:tikhonov} $W=0$ for $t<T-s-2\gamma$. This is true for all $\gamma$. So $W=0$ and $w=0$.

\emph{Step 3.} We have proved that $u(t)=K_{t-s}*u(s)$ for $0<s<t<T$. Let $0<\tau<T$. For $0<s<\frac12\tau$ the integral of $K_{\tau-s}(y)u(s,y)$ is $u(\tau,0)$. So the integrals of $u(s)$ over a compact set are bounded for $s\to0$. Hence there are a sequence $s_j\to0$ and a positive measure $\mu$ with $u(s_j)\to\mu$ in $\mathcal D'(\mathbb R^n)$.

Let $x\in\mathbb R^n$ and $0<t<T$. We choose $\tau$ with $t<\tau<T$. For $|y|\to\infty$ the quotient $K_{t-s}(x-y)/K_{\tau-s}(y)$ converges to $0$ uniformly for $0<s<\frac12t$. So we can go to the limit in $u(t,x)=\int K_{t-s_j}(x-y)u(s_j,y)\,dy$, and we get \eqref{e:widder}.

Let $\varphi\in C_c(\mathbb R^n)$. Then $\int u(t,x)\varphi(x)\,dx=\int K_t*\varphi\,d\mu$. For $t\to0$ the functions $K_t*\varphi$ converge uniformly to $\varphi$, and by \eqref{e:gausstail} we have $|K_t*\varphi|\le c(t)K_{t_1}$ outside a compact set, with $t_1<T$ and $c(t)\to0$. So the integral converges to $\int\varphi\,d\mu$. Hence $u(t)\to\mu$, and $\mu$ is unique.
\end{proof}

\subsection*{Distributions as initial values}

\begin{theorem}\label{t:caloricboundary}\tagat{0K50}\nobreak 
Let $0<T<\infty$. The formula $u(t)=K_t*v$ defines a bijection from $\mathcal S'(\mathbb R^n)$ onto the space of all solutions $u$ of the heat equation in $(0,T)\times\mathbb R^n$ for which there are numbers $C$ and $N$ with
\begin{equation}\label{e:slowgrowth}
|u(t,x)|\le C\,t^{-N}(1+|x|)^N .
\end{equation}
We have $u(t)\to v$ in $\mathcal S'(\mathbb R^n)$ for $t\to0$.
\end{theorem}

\begin{proof}
Let $v\in\mathcal S'(\mathbb R^n)$. The value of $K_t*v$ at $x$ is the value of $v$ at the function $y\mapsto K_t(x-y)$, and a continuous seminorm of $\mathcal S(\mathbb R^n)$ has at this function at most the value $Ct^{-N}(1+|x|)^N$ for some $N$. This gives \eqref{e:slowgrowth}. By Theorem~\ref{t:temperedcauchy}(b) $K_t*v\to v$.

Let $u$ be a solution with \eqref{e:slowgrowth}. For $\varphi\in\mathcal S(\mathbb R^n)$ let $U(t)=\int u(t,x)\varphi(x)\,dx$. We have $U'(t)=\int u(t,x)\Delta\varphi(x)\,dx$. For test functions $\varphi$ this is clear, and in general we approximate $\varphi$ by $\rho(x/R)\varphi(x)$ with $\rho\in C_c^\infty(\mathbb R^n)$, $\rho=1$ near $0$. So $|U^{(m)}(t)|\le Ct^{-N}p(\varphi)$ for every $m$ with a continuous seminorm $p$ of $\mathcal S(\mathbb R^n)$. Let $m>N$ and $t_1=\frac T2$. By Taylor's formula
\[
U(t)=\sum_{j<m}\frac{(t-t_1)^j}{j!}\,U^{(j)}(t_1)+\int_{t_1}^t\frac{(t-s)^{m-1}}{(m-1)!}\,U^{(m)}(s)\,ds .
\]
For $0<t<s<t_1$ the integrand is at most $Cs^{m-1-N}p(\varphi)$. So $U(t)$ converges for $t\to0$, and the limit is at most $C'p_1(\varphi)$ with a continuous seminorm $p_1$. Hence there is a $v\in\mathcal S'(\mathbb R^n)$ with $u(t)\to v$ in $\mathcal S'(\mathbb R^n)$.

The function $u_1(t)=u(t)-K_t*v$ is a solution with a bound \eqref{e:slowgrowth}, and $u_1(t)\to0$. By Theorem~\ref{t:tikhonov} $u_1(t)=K_{t-s}*u_1(s)$ for $0<s<t<T$. For $\varphi\in\mathcal S(\mathbb R^n)$ the functions $K_{t-s}*\varphi$ converge in $\mathcal S(\mathbb R^n)$ to $K_t*\varphi$ for $s\to0$. So by the theorem of Banach and Steinhaus $\int u_1(t)\varphi\,dx=\int u_1(s)(K_{t-s}*\varphi)\,dx\to0$, and $u_1=0$. The uniqueness of $v$ is clear.
\end{proof}

If $v\in\mathcal S'(\mathbb R^n)$ and $K_t*v=v$ for one $t>0$, then $v$ is a harmonic polynomial. For $(e^{-t|\xi|^2}-1)\hat v=0$, and $e^{-t|\xi|^2}-1$ is the product of $|\xi|^2$ and a smooth function without zeros. So $|\xi|^2\hat v=0$, and Proposition~\ref{p:liouville}(b) applies to $\Delta v=0$.

\subsection*{Schrödinger's equation}

Now let $A=i$ and
\begin{equation}\label{e:schroedingerkernel}
K_t(x)=(4\pi it)^{-n/2}\,e^{i|x|^2/(4t)}\quad(t\in\mathbb R\setminus\{0\}),\qquad\hat K_t(\xi)=e^{-it|\xi|^2} .
\end{equation}
Here $(it)^{-n/2}$ is $|t|^{-n/2}e^{-i\pi n/4}$ for $t>0$ and $|t|^{-n/2}e^{i\pi n/4}$ for $t<0$. For $v\in\mathcal S'(\mathbb R^n)$ the function $u(t)=K_t*v$ of $t\in\mathbb R$ with values in $\mathcal S'(\mathbb R^n)$ is the solution of $\partial_tu=i\Delta u$ with $u(0)=v$. For example, if $\operatorname{Re}b>0$, then
\begin{equation}\label{e:wavepacket}
v(x)=e^{-b|x|^2}\quad\text{gives}\quad u(t,x)=(1+4ibt)^{-n/2}\exp\Bigl(-\frac{b|x|^2}{1+4ibt}\Bigr)
\end{equation}
with the continuous branch of the power that is $1$ for $t=0$. For $b>0$ we have $|u(t,x)|=(1+16b^2t^2)^{-n/4}\exp\bigl(-b|x|^2/(1+16b^2t^2)\bigr)$. If $u$ is a solution and $\xi_0\in\mathbb R^n$, then $e^{i\langle x,\xi_0\rangle-it|\xi_0|^2}u(t,x-2t\xi_0)$ is also a solution. So a wave with the frequency $\xi_0$ moves with the velocity $2\xi_0$.

\begin{theorem}\label{t:schroedinger}\tagat{0K51}\nobreak 
Let $v\in\mathcal S'(\mathbb R^n)$ and $u(t)=K_t*v$. For $t\ne0$ let $v_t(y)=e^{i|y|^2/(4t)}\,v(y)$.
\begin{enumerate}
\item[(a)] For $t\ne0$ we have
\begin{equation}\label{e:factorization}
u(t,x)=(4\pi it)^{-n/2}\,e^{i|x|^2/(4t)}\,\hat v_t\Bigl(\frac x{2t}\Bigr) .
\end{equation}
If $v\in L^1(\mathbb R^n)$, then $|u(t,x)|\le(4\pi|t|)^{-n/2}\|v\|_{L^1}$. If $v\in L^2(\mathbb R^n)$, then $\|u(t)\|_{L^2}=\|v\|_{L^2}$.
\item[(b)] Let $v\in L^2(\mathbb R^n)$. For $t\to\pm\infty$ the function
\[
u(t,x)-(4\pi it)^{-n/2}\,e^{i|x|^2/(4t)}\,\hat v\Bigl(\frac x{2t}\Bigr)
\]
converges to $0$ in $L^2(\mathbb R^n)$. For every measurable set $M\subseteq\mathbb R^n$ we have
\[
\int_{2tM}|u(t,x)|^2\,dx\to(2\pi)^{-n}\int_M|\hat v(\xi)|^2\,d\xi .
\]
\item[(c)] Let $T,\alpha,\beta>0$, and let $|v(x)|\le Ce^{-\alpha|x|^2}$ and $|u(T,x)|\le Ce^{-\beta|x|^2}$. Then $v=0$ if $16\,\alpha\beta T^2>1$. In the case $16\,\alpha\beta T^2=1$ the function $v$ is a multiple of $e^{-(\alpha+i/(4T))|x|^2}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) For $v\in\mathcal S(\mathbb R^n)$ the formula follows from $|x-y|^2=|x|^2-2\langle x,y\rangle+|y|^2$. Both sides are continuous in $v\in\mathcal S'(\mathbb R^n)$. So the formula is true in general. The first bound is a consequence of it, and the equality for the norms follows from Plancherel's theorem.

(b) By \eqref{e:factorization} the square of the norm of the difference is
\[
(4\pi|t|)^{-n}\int\Bigl|(\hat v_t-\hat v)\Bigl(\frac x{2t}\Bigr)\Bigr|^2dx=(2\pi)^{-n}\|\hat v_t-\hat v\|_{L^2}^2=\|v_t-v\|_{L^2}^2 ,
\]
and this converges to $0$ by dominated convergence. The integral of the square of the second function over $2tM$ is $(2\pi)^{-n}\int_M|\hat v|^2d\xi$.

(c) We have $|v_T(y)|\le Ce^{-\alpha|y|^2}$ and by \eqref{e:factorization} $|\hat v_T(\xi)|\le C'e^{-4\beta T^2|\xi|^2}$. So the statement follows from Hardy's theorem, that is, Corollary~\ref{c:hardy}(a).
\end{proof}

The smooth bounded function $v(x)=e^{-i|x|^2/(4T)}$ with $T>0$ has $v_T=1$. So $u(T)=(4\pi T)^{n/2}e^{-i\pi n/4}\,\delta$ by \eqref{e:factorization}. Since the point mass comes from the behaviour of $v$ at infinity, the singularities of $u(t)$ for $t\ne0$ are not determined by the singularities of $v$.

\subsection*{Complex powers of the heat operator}

\begin{example}\label{x:heatpowers}\tagat{0K52}\nobreak 
Let $K_t(x)=(4\pi t)^{-n/2}e^{-|x|^2/(4t)}$ again be the heat kernel. Let $\varphi\in\mathcal S(\mathbb R^{1+n})$. The function $h(t)=\int K_t(x)\varphi(t,x)\,dx$ is smooth on $[0,\infty)$ up to $t=0$, and $h^{(j)}(0)=((\partial_t+\Delta)^j\varphi)(0)$. All derivatives of $h$ are rapidly decreasing, and $h$ extends to a function in $\mathcal S(\mathbb R)$. We use the distributions $\chi_+^a$ of \hyperref[s:finitepart]{Section~6.1}; for $\operatorname{Re}a>-1$ this is the function $t_+^a/\Gamma(a+1)$. Their supports are contained in $[0,\infty)$. So the value $\chi_+^a(h)$ does not depend on the extension of $h$, and we can define
\[
E_\alpha(\varphi)=\chi_+^{\alpha-1}(h)\qquad(\alpha\in\mathbb C).
\]
For fixed $\varphi$ this is an entire function of $\alpha$. For $\operatorname{Re}\alpha>0$ the distribution $E_\alpha$ is the locally integrable function that is $t^{\alpha-1}K_t(x)/\Gamma(\alpha)$ for $t>0$ and $0$ for $t<0$. In particular $E_1=E$. From the properties of $\chi_+^a$ we get
\[
(\partial_t-\Delta)E_\alpha=E_{\alpha-1},\qquad E_{-k}=(\partial_t-\Delta)^k\delta\quad(k=0,1,2,\dots) .
\]
For $\operatorname{Re}\alpha>0$ and $\operatorname{Re}\beta>0$ we have $E_\alpha*E_\beta=E_{\alpha+\beta}$, because $K_s*K_t=K_{s+t}$. So $E_k$ is a fundamental solution of $(\partial_t-\Delta)^k$ for $k=1,2,\dots$, and the family $E_\alpha$ has the same role for the heat operator as the family of M.~Riesz in \hyperref[s:quadratic]{Section~6.3} for the wave operator. For $\eps>0$ the distribution $e^{-\eps t}E_\alpha$ has the Fourier transform $(\eps+i\tau+|\xi|^2)^{-\alpha}$. So
\begin{equation}\label{e:parabolicpowers}
\hat E_\alpha(\tau,\xi)=\lim_{\eps\to0,\,\eps>0}(\eps+i\tau+|\xi|^2)^{-\alpha}\quad\text{in }\mathcal S'(\mathbb R^{1+n}).
\end{equation}
\end{example}

\subsection*{Notes}

H\"ormander has the fundamental solutions as \cite[Theorems 3.3.3 and 3.3.5]{HorI}. For $n=1$ the estimates in Theorem~\ref{t:caloricregularity}(b) are in Gevrey's paper \cite[p.~130, 166, 167]{Gev18}, where he defines the classes of functions that now have his name. He ascribes the statement on the derivatives with respect to $t$ to Holmgren. Tikhonov proved Theorem~\ref{t:tikhonov} for $n=1$ and gave Example~\ref{x:tikhonov} with functions $g$ from the theory of quasi-analytic functions \cite[p.~200, 206--209]{Tik35}. He uses the maximum principle and remarks that the theorem can also be proved with Green's function; our first proof is of this kind. Before him E.~E. Levi had a uniqueness theorem for solutions with polynomial bounds, as Tikhonov writes. T\"acklind found the exact condition: if $p$ is a positive, continuous and increasing function on $[1,\infty)$, then the solutions with $|u(t,x)|\le Ce^{|x|p(|x|)}$ for $|x|\ge1$ are determined by their initial values if and only if $\int_1^\infty\frac{dr}{p(r)}=\infty$; see \cite[Theorem~4.2]{FlGa19}. The bound may also grow for $t\to0$: for continuous $u$ the number $C$ in Theorem~\ref{t:tikhonov} can be replaced by $Ce^{(a/t)^\alpha}$ with $0<\alpha<1$, but not with $\alpha=1$ \cite{Chu99}. That solutions with this growth are analytic in $t$ is true also on complete Riemannian manifolds with a lower bound for the Ricci curvature \cite[Theorem~2.1]{DoZh20}. The existence of the measure in Theorem~\ref{t:widder} is due to Widder for $n=1$ \cite{Wid44}. Aronson proved the theorem for the weak solutions of a general class of parabolic equations of the second order, together with the uniqueness of the measure \cite[Theorem~12, p.~685]{Aro68}. Matsuzawa characterized the distributions with compact support, and also the analytic functionals, by the growth of the solutions of the heat equation with these initial values \cite[p.~55, 60]{Mat87}; Theorem~\ref{t:caloricboundary} is his corresponding theorem for tempered distributions \cite{Mat90}; see \cite[Theorem~3.1]{SuYo04}. The formula \eqref{e:factorization} and the translation of Hardy's theorem in Theorem~\ref{t:schroedinger}(c) are in \cite[p.~1]{EKPV08}. The limit in Theorem~\ref{t:schroedinger}(b), with a continuous function in the place of the characteristic function of $M$, is a special case of \cite[Theorem~7.1.29]{HorI}. The convolutions with the functions $E_\alpha$ in Example~\ref{x:heatpowers} are called \emph{parabolic potentials}. They were introduced by Jones and Sampson; see \cite[p.~449]{UGA06}.

\section{The wave equation}\label{s:wave}

The fundamental solution of the wave operator with support in the forward cone is one of the distributions of M.~Riesz in \hyperref[s:quadratic]{Section~6.3}. We use it to solve Cauchy's problem for arbitrary distributions as initial values, and we write the solution with spherical means. Then we study the energy of the solution and its behaviour for large times. We prove \'Asgeirsson's mean value theorem, and at the end we treat operators with terms of lower order.

The points of $\mathbb R^{1+n}=\mathbb R\times\mathbb R^n$ are $(t,x)$, $\Delta$ acts on $x$, and $\Box=\partial_t^2-\Delta$. We use $C^\infty$ families $(u(t))$ of distributions on $\mathbb R^n$ as in \hyperref[s:tensor]{Section~4.1}, and $u'(t)$ is the derivative with respect to $t$. Let $S$ be the unit sphere in $\mathbb R^n$, $d\omega$ its surface measure and $c_n$ its area. The distributions $\chi_+^a$ on $\mathbb R$ are those of \hyperref[s:finitepart]{Section~6.1}.

\subsection*{The kernels}

The functions $\cos(t|\xi|)$ and $\sin(t|\xi|)/|\xi|$ are power series in $|\xi|^2$. So they extend to entire functions on $\mathbb C^n$. For $t\in\mathbb R$ let $C_t$ and $S_t$ be the tempered distributions on $\mathbb R^n$ with
\begin{equation}\label{e:wavekernels}
\hat C_t(\xi)=\cos(t|\xi|),\qquad\hat S_t(\xi)=\frac{\sin(t|\xi|)}{|\xi|} .
\end{equation}

\begin{theorem}\label{t:wavekernels}\tagat{0K53}\index{wave equation!kernels}\nobreak 
\begin{enumerate}
\item[(a)] $(C_t)$ and $(S_t)$ are $C^\infty$ families of distributions, and their supports are contained in the ball $|x|\le|t|$. We have $S_t'=C_t$, $C_t'=\Delta S_t$, $S_0=0$, $C_0=\delta$, $S_{-t}=-S_t$ and $C_{-t}=C_t$.
\item[(b)] The distribution $E(\varphi)=\int_0^\infty S_t(\varphi(t))\,dt$ on $\mathbb R^{1+n}$ is the only fundamental solution of $\Box$ with support in the half-space $t\ge0$. It is the distribution $R_2$ of Theorem~\ref{t:rieszdistributions} for $n+1$ variables.
\item[(c)] Let $t>0$, $\psi\in C^\infty(\mathbb R^n)$, and let $M_\psi(t)$ be the mean value of $\psi$ over the sphere $|x|=t$. Then
\[
S_t(\psi)=\begin{cases}\displaystyle\frac12\int_{-t}^t\psi(x)\,dx&\text{if }n=1,\\[10pt]\displaystyle\frac1{1\cdot3\cdots(n-2)}\Bigl(\frac1t\frac\partial{\partial t}\Bigr)^{\frac{n-3}2}\bigl(t^{n-2}M_\psi(t)\bigr)&\text{if $n\ge3$ is odd,}\\[10pt]\displaystyle\frac1{(2\pi)^{n/2}}\Bigl(\frac1t\frac\partial{\partial t}\Bigr)^{\frac{n-2}2}\int_{|x|<t}\frac{\psi(x)\,dx}{\sqrt{t^2-|x|^2}}&\text{if $n$ is even.}\end{cases}
\]
The support of $S_t$ is the sphere $|x|=t$ if $n\ge3$ is odd, and the ball $|x|\le t$ in all other cases.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $\zeta=\xi+i\eta\in\mathbb C^n$, and let $w=\alpha+i\beta$ be a complex number with $w^2=\langle\zeta,\zeta\rangle$. Then
\begin{equation}\label{e:imaginaryroot}
|\operatorname{Im}w|\le|\operatorname{Im}\zeta| .
\end{equation}
For suppose that $\beta^2>|\eta|^2$. We have $\alpha^2-\beta^2=|\xi|^2-|\eta|^2$ and $\alpha\beta=\langle\xi,\eta\rangle$. So $\alpha^2>|\xi|^2$, and $\langle\xi,\eta\rangle^2=\alpha^2\beta^2>|\xi|^2|\eta|^2$. This is a contradiction. Hence $|\cos tw|\le e^{|t||\eta|}$ and $|w^{-1}\sin tw|=|\int_0^t\cos sw\,ds|\le|t|e^{|t||\eta|}$. By Theorem~\ref{t:paleywiener} the supports of $C_t$ and $S_t$ are contained in the ball $|x|\le|t|$. The other statements follow directly from \eqref{e:wavekernels}.

(b) For $\varphi\in C_c^\infty(\mathbb R^{1+n})$ two integrations by parts give
\[
E(\Box\varphi)=\int_0^\infty S_t(\varphi''(t)-\Delta\varphi(t))\,dt=S_0'(\varphi(0))-S_0(\varphi'(0))=\varphi(0,0) ,
\]
because $S_t''=\Delta S_t$. The support of $E$ is contained in the cone $t\ge|x|$. In \hyperref[s:quadratic]{Section~6.3} we have seen that $R_2$ is the only fundamental solution of $\Box$ with support in the half-space $t\ge0$.

(c) For $\operatorname{Re}a>-1$ and $t>0$ let
\begin{equation}\label{e:wavefamily}
S_t^a(\psi)=\int_{|x|<t}\chi_+^a(t^2-|x|^2)\,\psi(x)\,dx .
\end{equation}
This is a holomorphic function of $a$, and the substitution $x=ty$ shows that it is a smooth function of $t$. If $\operatorname{Re}a>0$, then $\frac1{2t}\partial_tS_t^a=S_t^{a-1}$, because $(\chi_+^a)'=\chi_+^{a-1}$. So $S_t^a$ extends to a family for all $a\in\mathbb C$ with this property, which depends holomorphically on $a$. Let $\rho\in C_c^\infty((0,\infty))$. For $\operatorname{Re}a>-1$ the integral of $\rho(t)S_t^a(\psi)$ is the value of $\chi_+^a$ at the function
\[
\Phi(\lambda)=\int\frac{\rho\bigl(\sqrt{\lambda+|x|^2}\bigr)}{2\sqrt{\lambda+|x|^2}}\,\psi(x)\,dx ,
\]
and by analytic continuation this is true for all $a$. We compare this with (b) and with Theorem~\ref{t:rieszdistributions}(c) for $n+1$ variables and $s=2$, and get
\begin{equation}\label{e:wavekernel}
S_t=\tfrac12\pi^{(1-n)/2}\,S_t^{(1-n)/2}\qquad(t>0).
\end{equation}
For $n=1$ this is the first formula. For even $n$ the second factor is obtained from $S_t^{-1/2}$ if we apply $\frac1{2t}\partial_t$ $\frac{n-2}2$ times, and $\chi_+^{-1/2}(\lambda)=(\pi\lambda)^{-1/2}$ for $\lambda>0$. For odd $n\ge3$ it is obtained in $\frac{n-3}2$ steps from
\[
S_t^{-1}(\psi)=\frac1{2t}\,\partial_t\int_{|x|<t}\psi(x)\,dx=\tfrac12\,c_n\,t^{n-2}M_\psi(t) ,
\]
and $\frac12\pi^{(1-n)/2}\cdot2^{(3-n)/2}\cdot\frac12c_n$ is the reciprocal of $1\cdot3\cdots(n-2)$.

For odd $n\ge3$ the support of $S_t$ is contained in the sphere $|x|=t$. It is invariant under rotations and not empty. So it is the sphere. For even $n$ the distribution $S_t$ is in the open ball $|x|<t$ a non-zero multiple of the function $(t^2-|x|^2)^{(1-n)/2}$.
\end{proof}

By \eqref{e:wavekernel} $S_t$ is $\frac12\pi^{(1-n)/2}\chi_+^{(1-n)/2}(t^2-|x|^2)$, where the last factor is defined by \eqref{e:wavefamily}. For $n\le3$ it is a positive measure. We also have $E_-(\varphi)=-\int_{-\infty}^0S_t(\varphi(t))\,dt$ for the fundamental solution $E_-$ with support in the backward cone. So $\varphi\mapsto\int_{-\infty}^\infty S_t(\varphi(t))\,dt$ is the solution $E-E_-$ of the equation $\Box u=0$.

\subsection*{Cauchy's problem}

Let $I$ be an open interval. By Theorem~\ref{t:evolution} every distribution $u$ on $I\times\mathbb R^n$ with $\Box u=0$ is defined by a $C^\infty$ family $(u(t))_{t\in I}$ of distributions on $\mathbb R^n$. So it has initial values $u(t_0)$ and $u'(t_0)$ for every $t_0\in I$. The same is true for solutions in an open set $X\subseteq\mathbb R^{1+n}$ if we restrict them to products $J\times Y\subseteq X$.

\begin{theorem}\label{t:wavecauchy}\tagat{0K54}\index{wave equation!Cauchy's problem}\nobreak 
Let $I$ be an open interval with $0\in I$, and let $v_0,v_1\in\mathcal D'(\mathbb R^n)$.
\begin{enumerate}
\item[(a)] There is exactly one distribution $u$ on $I\times\mathbb R^n$ with $\Box u=0$, $u(0)=v_0$ and $u'(0)=v_1$. It is
\begin{equation}\label{e:wavesolution}
u(t)=C_t*v_0+S_t*v_1 .
\end{equation}
\item[(b)] Let $(f(t))_{t\in I}$ be a $C^0$ family of distributions on $\mathbb R^n$. The only solution of $\Box u=f$ on $I\times\mathbb R^n$ with $u(0)=u'(0)=0$ is $u(t)=\int_0^tS_{t-s}*f(s)\,ds$.
\item[(c)] Let $V$ be the union of the supports of $v_0$ and $v_1$. Every point $x$ in the support of the distribution \eqref{e:wavesolution} has a distance of at most $|t|$ from $V$. If $n\ge3$ is odd, then there is a $y\in V$ with $|x-y|=|t|$.
\item[(d)] Let $u$ be a solution of $\Box u=0$ in the double cone $D=\{(t,x):|t|+|x|<R\}$. If $u(0)=u'(0)=0$ for $|x|<R$, then $u=0$.
\end{enumerate}
\end{theorem}

\begin{proof}
By Theorem~\ref{t:wavekernels}(a) the distribution \eqref{e:wavesolution} is a solution with the initial values $v_0$ and $v_1$. In (b) we have $u'(t)=\int_0^tC_{t-s}*f(s)\,ds$ and $u''(t)=f(t)+\Delta u(t)$.

It remains to show in (a) and (b) that a solution $u$ of $\Box u=0$ on $D=I\times\mathbb R^n$ with $u(0)=u'(0)=0$ is $0$. We prove this together with (d). Because of the symmetry $t\mapsto-t$ it is enough to show that $u=0$ for $t>0$. Let $u^0$ be equal to $u$ for $t>0$ and equal to $0$ for $t\le0$. Since the initial values are $0$, $u^0$ is a distribution on $D$ with $\Box u^0=0$. Let $\varphi\in C_c^\infty(D)$ with support in $t>0$, and let $\psi=\check E*\varphi$, where $\check E$ is the image of $E$ under $(t,x)\mapsto(-t,-x)$. Then $\Box\psi=\varphi$, and the support of $\psi$ is contained in the union of the backward cones $\{(s,y):|x-y|\le t-s\}$ with $(t,x)$ in the support of $\varphi$. So there is an $\eps>0$ such that the part of the support of $\psi$ with $t\ge-\eps$ is a compact subset of $D$. Let $\chi\in C^\infty(\mathbb R)$ be $1$ for $t>-\frac\eps3$ and $0$ for $t<-\frac{2\eps}3$. Then $u^0(\varphi)=u^0(\Box(\chi\psi))=0$.

(c) The support of $S_t$ is described in Theorem~\ref{t:wavekernels}(c). If $S_s=0$ in a neighbourhood of a point for all $s$ near $t$, then also $C_t=S_t'=0$ there. So the support of $C_t$ is contained in the ball $|x|\le|t|$, and for odd $n\ge3$ in the sphere $|x|=|t|$.
\end{proof}

Let $v_0$ and $v_1$ be smooth functions, and let $M_v(t,x)$ be the mean value of $v$ over the sphere with the centre $x$ and the radius $t$. For $n=1$, $2$ and $3$ the solution for $t>0$ is given by the formulas of d'Alembert, Poisson and Kirchhoff:
\begin{equation}\label{e:kirchhoff}
\begin{aligned}
u(t,x)&=\frac{v_0(x+t)+v_0(x-t)}2+\frac12\int_{x-t}^{x+t}v_1(y)\,dy&&(n=1),\\
u(t,x)&=\frac\partial{\partial t}\int_{|y|<t}\frac{v_0(x-y)\,dy}{2\pi\sqrt{t^2-|y|^2}}+\int_{|y|<t}\frac{v_1(x-y)\,dy}{2\pi\sqrt{t^2-|y|^2}}&&(n=2),\\
u(t,x)&=\frac\partial{\partial t}\bigl(t\,M_{v_0}(t,x)\bigr)+t\,M_{v_1}(t,x)&&(n=3).
\end{aligned}
\end{equation}
For $n=3$, $v_1=0$ and $v_0(x)=g(|x|)$ we get $u(t,0)=g(t)+tg'(t)$. So the solution can have one derivative less than the initial values, because waves from all points of a sphere arrive at its centre at the same time.

\subsection*{Energy}

\begin{proposition}\label{p:equipartition}\tagat{0K55}\nobreak 
Let $v_0\in\mathcal S'(\mathbb R^n)$, $\nabla v_0\in L^2(\mathbb R^n)$ and $v_1\in L^2(\mathbb R^n)$. For the solution \eqref{e:wavesolution} let $K(t)=\int|u'(t)|^2dx$ and $P(t)=\int|\nabla u(t)|^2dx$.
\begin{enumerate}
\item[(a)] $K(t)+P(t)$ does not depend on $t$.
\item[(b)] $K(t)-P(t)\to0$ for $t\to\pm\infty$.
\item[(c)] Let $n$ be odd, and let the supports of $v_0$ and $v_1$ be contained in the ball $|x|\le R$. Then $K(t)=P(t)$ for $|t|\ge R$.
\end{enumerate}
\end{proposition}

\begin{proof}
Outside of the origin $\hat v_0$ is a function, and $g=|\xi|\hat v_0$ and $b=\hat v_1$ belong to $L^2(\mathbb R^n)$. With $\rho=|\xi|$ the functions $\widehat{u'(t)}$ and $|\xi|\,\widehat{u(t)}$ are $b\cos t\rho-g\sin t\rho$ and $g\cos t\rho+b\sin t\rho$. The sum of the squares of their absolute values is $|g|^2+|b|^2$, and the difference is
\[
(|b|^2-|g|^2)\cos2t\rho-2\operatorname{Re}(g\bar b)\sin2t\rho .
\]
With Plancherel's theorem we get (a), and (b) follows from the lemma of Riemann and Lebesgue for functions of $\rho$. In the case (c) we have $(2\pi)^n(K(t)-P(t))=\int_0^\infty(A(\rho)\cos2t\rho+B(\rho)\sin2t\rho)\,d\rho$ with
\[
A(\rho)=\rho^{n-1}\int_S\bigl(|\hat v_1|^2-\rho^2|\hat v_0|^2\bigr)(\rho\omega)\,d\omega,\quad B(\rho)=-2\rho^n\operatorname{Re}\int_S\bigl(\hat v_0\overline{\hat v_1}\bigr)(\rho\omega)\,d\omega .
\]
Since $n$ is odd, these formulas define an even function $A$ and an odd function $B$ on $\mathbb R$. So the integral is $\frac12\int_{-\infty}^\infty(A-iB)(\rho)\,e^{2it\rho}d\rho$. The function $A-iB$ is integrable on $\mathbb R$. It extends to an entire function on $\mathbb C$ with the bound $C(1+|\rho|)^Ne^{2R|\operatorname{Im}\rho|}$, because $\hat v_0$ and $\hat v_1$ have such extensions with $R$ in the place of $2R$. By Theorem~\ref{t:paleywiener} its Fourier transform is $0$ outside the interval $[-2R,2R]$. The Fourier transform is a continuous function, so it is also $0$ at the points $\pm2R$.
\end{proof}

\subsection*{The behaviour for large times}

Let $n\ge2$. For $v\in C_c^\infty(\mathbb R^n)$, $\omega\in S$ and $p\in\mathbb R$ let $Rv(\omega,p)$ be the integral of $v$ over the hyperplane $\langle\omega,y\rangle=p$, and let
\begin{equation}\label{e:radiationfield}
\mathcal R_v(s,\omega)=\tfrac12(2\pi)^{(1-n)/2}\,\chi_+^{(1-n)/2}\bigl(Rv(\omega,\,\cdot\,-s)\bigr)\qquad(s\in\mathbb R).
\end{equation}
For $n=3$ this is $\frac1{4\pi}Rv(\omega,-s)$.

\begin{theorem}[Friedlander]\label{t:radiationfield}\tagat{0K56}\index{Friedlander's radiation field}\nobreak 
Let $n\ge2$, let $v_0,v_1\in C_c^\infty(\mathbb R^n)$ have their supports in the ball $|x|\le R$, and let $u$ be the solution \eqref{e:wavesolution}. Let $F=\mathcal R_{v_1}+\partial_s\mathcal R_{v_0}$.
\begin{enumerate}
\item[(a)] For $r\to\infty$ we have
\[
r^{(n-1)/2}\,u(r+s,r\omega)\to F(s,\omega)
\]
uniformly for $\omega\in S$ and $s$ in a compact set, also after any number of derivatives with respect to $s$.
\item[(b)] There is a number $C$ with $|u(t,x)|\le C(1+|t|)^{(1-n)/2}$ for all $t$ and $x$.
\item[(c)] $F(s,\omega)=0$ for $s<-R$. If $n$ is odd, then also $F(s,\omega)=0$ for $s>R$.
\item[(d)] We have
\[
\int_{\mathbb R}\int_S|\partial_sF(s,\omega)|^2\,d\omega\,ds=\frac12\int\bigl(|v_1|^2+|\nabla v_0|^2\bigr)\,dx .
\]
The map $(v_0,v_1)\mapsto\partial_sF$ extends to a bijection from the completion of $C_c^\infty(\mathbb R^n)\times C_c^\infty(\mathbb R^n)$ with respect to the norm that is defined by the right side onto $L^2(\mathbb R\times S)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Since $\chi_+^a$ is homogeneous of degree $a$, \eqref{e:wavekernel} gives for $t>0$ and $x\ne0$
\begin{equation}\label{e:nearcone}
S_t(x)=\tfrac12\pi^{(1-n)/2}\,(t+|x|)^{(1-n)/2}\,\chi_+^{(1-n)/2}(t-|x|) .
\end{equation}
Let $t=r+s$ and $x=r\omega$. For $|y|\le R$ and $r\to\infty$ the function $r-|r\omega-y|$ of $y$ converges with all derivatives to $\langle\omega,y\rangle$, uniformly in $\omega$. So for large $r$ we can use $\lambda=t-|x-y|$ and the component of $y$ that is orthogonal to $\omega$ as coordinates. Hence
\[
r^{(n-1)/2}\,(S_t*v_1)(x)=\tfrac12\pi^{(1-n)/2}\,\chi_+^{(1-n)/2}(\Phi_{r,s,\omega}) ,
\]
and the functions $\Phi_{r,s,\omega}\in C_c^\infty(\mathbb R)$ converge with all derivatives with respect to $\lambda$ and $s$ to $2^{(1-n)/2}\,Rv_1(\omega,\lambda-s)$. Since $C_t*v_0=\partial_t(S_t*v_0)$, this proves (a).

For large $r$ and $0<t\le2r$ the derivatives of $\Phi_{r,s,\omega}$ with respect to $\lambda$ and $s$ are bounded uniformly in $s=t-r$ and $\omega$, and the support of this function is contained in the interval $|\lambda-s|\le R$. For $\lambda\ge1$ the function $\chi_+^{(1-n)/2}(\lambda)$ is bounded by a multiple of $\lambda^{(1-n)/2}$. So $r^{(n-1)/2}|u(t,x)|$ is bounded for $r=|x|\ge\frac t2$ and large $t$. For $|x|<\frac t2$ and $t>4R$ the point $(t,x-y)$ with $|y|\le R$ is in the interior of the cone. There $E$ is a smooth function, homogeneous of degree $1-n$. So $|u(t,x)|\le Ct^{1-n}$. For bounded $t$ the function $u$ is bounded, because it is continuous and $u(t,x)=0$ for $|x|>R+|t|$. This proves (b) for $t\ge0$, and by symmetry for all $t$.

(c) follows from \eqref{e:radiationfield}, because $Rv(\omega,p)=0$ for $|p|>R$, and because for odd $n$ the support of $\chi_+^{(1-n)/2}$ is $\{0\}$.

(d) The Fourier transform of $Rv(\omega,\,\cdot\,)$ at $k\in\mathbb R$ is $\hat v(k\omega)$. The Fourier transform of $\chi_+^{(1-n)/2}$ at $-k$ is $\gamma_k|k|^{(n-3)/2}$ with $\gamma_k=i^{(3-n)/2}$ for $k>0$ and $\gamma_k=(-i)^{(3-n)/2}$ for $k<0$. So by \eqref{e:radiationfield} the Fourier transform of $F$ with respect to $s$ at the point $-k$ is
\begin{equation}\label{e:radiationfourier}
\int F(s,\omega)\,e^{iks}\,ds=\frac{\gamma_k}2\,(2\pi)^{(1-n)/2}\,|k|^{(n-3)/2}\,\bigl(\hat v_1(k\omega)-ik\,\hat v_0(k\omega)\bigr) .
\end{equation}
Let $b=\hat v_1$ and $g=|\xi|\hat v_0$. We put $\xi=k\omega$ for $k>0$ and for $k<0$. By Plancherel's theorem the left side of (d) is
\[
\frac1{4(2\pi)^n}\int\bigl(|b-ig|^2+|b+ig|^2\bigr)\,d\xi=\frac1{2(2\pi)^n}\int\bigl(|b|^2+|g|^2\bigr)\,d\xi .
\]
This proves the equation. The map $(g,b)\mapsto(b-ig,b+ig)$ is a bijection of $L^2(\mathbb R^n)^2$ onto itself, and the functions $|\xi|\hat v_0$ with $v_0\in C_c^\infty(\mathbb R^n)$ are dense in $L^2(\mathbb R^n)$: if $h\in L^2(\mathbb R^n)$ is orthogonal to them, then $|\xi|h=0$. So the last statement is true.
\end{proof}

The function $F$ is called the \emph{radiation field}\index{radiation field} of $u$. For $v_0=0$ and $k>0$ the right side of \eqref{e:radiationfourier} is the coefficient in the asymptotic formula of Theorem~\ref{t:radiation} for the solution $G_k*v_1$ of Helmholtz's equation.

The map in Theorem~\ref{t:radiationfield}(d) is also defined for initial values with finite energy. For if $v_0\in\mathcal S'(\mathbb R^n)$, $\nabla v_0\in L^2(\mathbb R^n)$ and $v_1\in L^2(\mathbb R^n)$, then $|\xi|\hat v_0$ is a function in $L^2(\mathbb R^n)$ as in the proof of Proposition~\ref{p:equipartition}. So $(v_0,v_1)$ defines an element of the completion.

\begin{corollary}\label{c:energycone}\tagat{0K57}\nobreak 
Let $n\ge2$, $v_0\in\mathcal S'(\mathbb R^n)$, $\nabla v_0\in L^2(\mathbb R^n)$ and $v_1\in L^2(\mathbb R^n)$, and let $\Psi\in L^2(\mathbb R\times S)$ be the image of $(v_0,v_1)$ under the map in Theorem~\ref{t:radiationfield}(d). Let $u$ be the solution \eqref{e:wavesolution}, and let $G(t,x)=r^{(1-n)/2}\,\Psi(t-r,\omega)$ for $x=r\omega$, $r>0$, $\omega\in S$. Then for $t\to+\infty$
\[
\int|u'(t)-G(t,x)|^2\,dx\to0,\qquad\int|\nabla u(t)+\omega\,G(t,x)|^2\,dx\to0 .
\]
\end{corollary}

\begin{proof}
Let $I$ be the integral of $|\Psi|^2$ over $\mathbb R\times S$, and let $\delta(A)$ be the integral over the set $|s|>A$. We have $\int|G(t,x)|^2dx=\int_{-\infty}^t\int_S|\Psi|^2d\omega\,ds\le I$. By Proposition~\ref{p:equipartition}(a) and Theorem~\ref{t:radiationfield}(d) also $\int(|u'(t)|^2+|\nabla u(t)|^2)\,dx=2I$. So it is enough to prove the statement for $v_0,v_1\in C_c^\infty(\mathbb R^n)$. Then $\Psi=\partial_sF$. The solution $\partial_ju$ has the initial values $\partial_jv_0$ and $\partial_jv_1$. Since $R(\partial_jv)(\omega,p)=\omega_j\,\partial_pRv(\omega,p)$, its radiation field is $-\omega_j\,\partial_sF=-\omega_j\Psi$.

Let $A>0$. By Theorem~\ref{t:radiationfield}(a) for $u$ and $\partial_ju$ the integrals of $|u'(t)-G|^2$ and $|\nabla u(t)+\omega G|^2$ over the set $|t-|x||\le A$ converge to $0$. So the integrals of $|u'(t)|^2$ and $|\nabla u(t)|^2$ over this set converge to $I-\delta(A)$. By Proposition~\ref{p:equipartition} the integrals over $\mathbb R^n$ converge to $I$. Hence the integrals over the set $|t-|x||>A$ converge to $\delta(A)$, and the integral of $|G|^2$ over this set is at most $\delta(A)$. Since $\delta(A)\to0$ for $A\to\infty$, this proves the statement.
\end{proof}

So for large $t$ the energy of every such solution is near the cone $|x|=t$: the part in the set $|t-|x||>A$ converges to $2\delta(A)$.

\subsection*{Mean values}

\begin{theorem}[\'Asgeirsson]\label{t:asgeirsson}\tagat{0K58}\index{Asgeirsson's theorem@Ásgeirsson's theorem}\nobreak 
Let $R>0$, and let $u$ be a continuous function in a neighbourhood of the set $\{(x,y)\in\mathbb R^n\times\mathbb R^n:|x|+|y|\le R\}$ with $\Delta_xu=\Delta_yu$. Then the mean value of $u(x,0)$ over the sphere $|x|=R$ is equal to the mean value of $u(0,y)$ over the sphere $|y|=R$. If $n\ge3$ is odd, then it is enough that $u$ is a continuous solution of this equation in a neighbourhood of the set $|x|+|y|=R$.
\end{theorem}

\begin{proof}
Let $f(u)$ be the difference of the two mean values. This is a distribution $f$ on $\mathbb R^{2n}$ with compact support, and the convex hull of its support is the set $B$ of all $(x,y)$ with $|x|+|y|\le R$. The mean value of $e^{-izx_1}$ over the sphere $|x|=R$ is an even entire function of $z\in\mathbb C$. So it is $G(z^2)$ with an entire function $G$, and
\[
\hat f(\xi,\eta)=G(\langle\xi,\xi\rangle)-G(\langle\eta,\eta\rangle) .
\]
The quotient $(G(z)-G(w))/(z-w)$ is an entire function of $(z,w)$. So the quotient of $\hat f$ and $\langle\xi,\xi\rangle-\langle\eta,\eta\rangle$ is entire. By Theorem~\ref{t:compactsolution} there is a distribution $\mu$ with support in $B$ and $(\Delta_y-\Delta_x)\mu=f$. If $u$ is smooth, then $f(u)=\mu((\Delta_y-\Delta_x)u)=0$. If $u$ is only continuous, then we apply this to regularizations of $u$.

Let $n\ge3$ be odd. By \hyperref[s:quadratic]{Section~6.3} a multiple of $\chi_+^{1-n}(Q)$ with $Q=|x|^2-|y|^2$ is a fundamental solution $E$ of $\Delta_y-\Delta_x$ on $\mathbb R^{2n}$, and its support is the set $|x|=|y|$. We have $\mu=E*f$. So every point in the support of $\mu$ has the form $(x+x',y)$ or $(x,y+y')$ with $|x|=|y|$ and $|x'|=|y'|=R$. By the triangle inequality $|x+x'|+|y|\ge R$ and $|x|+|y+y'|\ge R$. So the support of $\mu$ is contained in the set $|x|+|y|=R$.
\end{proof}

If $u$ does not depend on $y$, then this is the mean value property of the harmonic functions. If $u(x,y)=w(y_1,x)$ with a solution $w$ of the wave equation and $n=3$, then the mean value over $|y|=R$ is $\frac1{2R}\int_{-R}^Rw(t,0)\,dt$, and the theorem gives Kirchhoff's formula again. For even $n$ the last statement of the theorem is false \cite[p.~184]{HorI}. Then by \hyperref[s:quadratic]{Section~6.3} there is a fundamental solution $E$ of $\Delta_x-\Delta_y$ that is $\kappa\,(|x|^2-|y|^2)^{1-n}$ for $|x|\ne|y|$, with a number $\kappa\ne0$. A regularization $u$ of $E$ is a smooth function and a solution outside of a small ball with the centre $0$. The mean values of $u(x,0)$ and $u(0,y)$ are near the numbers $\kappa R^{2-2n}$ and $-\kappa R^{2-2n}$. The statement is also false for $n=1$. Let $H\in C^\infty(\mathbb R)$ with $H(p)=0$ for $p<-\frac R2$ and $H(p)=1$ for $p>\frac R2$, and let $u(x,y)=H(x+y)H(x-y)$. For $|x|+|y|=R$ one of the numbers $|x+y|$ and $|x-y|$ is $R$. So near such a point one of the factors is constant, and $u$ is a solution. The two mean values are $\frac12$ and $0$.

\subsection*{Terms of lower order}

\begin{theorem}\label{t:massivewave}\tagat{0K59}\nobreak 
Let $c\in\mathbb C$, and let $S_{c,t}$ be the distribution on $\mathbb R^n$ with the Fourier transform $\sin(t\sqrt{|\xi|^2+c})/\sqrt{|\xi|^2+c}$, which does not depend on the choice of the root.
\begin{enumerate}
\item[(a)] $(S_{c,t})$ is a $C^\infty$ family of distributions with supports in the ball $|x|\le|t|$. The only fundamental solution of $\Box+c$ with support in the half-space $t\ge0$ is $E_c(\varphi)=\int_0^\infty S_{c,t}(\varphi(t))\,dt$. For $t>0$ we have
\begin{equation}\label{e:massivekernel}
S_{c,t}=\frac{\pi^{(1-n)/2}}2\sum_{k=0}^\infty\frac1{k!}\Bigl(-\frac c4\Bigr)^k\,S_t^{k+(1-n)/2}
\end{equation}
with the distributions $S_t^a$ in \eqref{e:wavefamily}.
\item[(b)] If $c\ne0$ and $t\ne0$, then the support of $S_{c,t}$ is the ball $|x|\le|t|$ for every $n$.
\item[(c)] Theorem~\ref{t:wavecauchy}(a), (b) and (d) are true for the operator $\Box+c$ in the place of $\Box$, with $S_{c,t}$ and $S_{c,t}'$ in the place of $S_t$ and $C_t$.
\end{enumerate}
\end{theorem}

\begin{proof}
We choose $\gamma$ with $\gamma^2=c$ and apply \eqref{e:imaginaryroot} to $(\zeta,\gamma)\in\mathbb C^{n+1}$. This gives $|\operatorname{Im}w|\le|\operatorname{Im}\zeta|+|\gamma|$ for $w^2=\langle\zeta,\zeta\rangle+c$. So we get the first statement in (a) as before, and the proof of Theorem~\ref{t:wavekernels}(b) shows that $E_c$ is a fundamental solution. If $E'$ is another one with support in $t\ge0$, then $E'=E_c*(\Box+c)E'=E_c$. In Example~\ref{x:kleingordon} we have seen that $\sum_k(-c)^kR_{2k+2}$ is also a fundamental solution with this support. So \eqref{e:massivekernel} follows from Theorem~\ref{t:rieszdistributions}(c) for $n+1$ variables and $s=2k+2$. In the open ball $|x|<t$ the sum in \eqref{e:massivekernel} is the function
\[
\sum_{k=0}^\infty\Bigl(-\frac c4\Bigr)^k\frac{\lambda^{k+(1-n)/2}}{k!\,\Gamma(k+\frac{3-n}2)},\qquad\lambda=t^2-|x|^2 .
\]
For $c\ne0$ infinitely many of the coefficients are not $0$. So the zeros of this function of $\lambda>0$ are isolated, and (b) is proved. The proof of Theorem~\ref{t:wavecauchy} can be repeated for $\Box+c$, because it uses only the support of the fundamental solution and the equation for the kernels.
\end{proof}

For $n=1$ the sum is $J_0\bigl(\sqrt{c(t^2-x^2)}\bigr)$ for $|x|<t$. Terms of the first order can be removed. For $b_0,c'\in\mathbb C$ and $b\in\mathbb C^n$ we have
\begin{equation}\label{e:firstorder}
\Box+b_0\partial_t+\langle b,\nabla\rangle+c'=e^{-g}\,(\Box+c)\,e^g
\end{equation}
with $g=\frac12(b_0t-\langle b,x\rangle)$ and $c=c'-\frac14(b_0^2-\langle b,b\rangle)$.
For example, the telegraph equation $\partial_t^2u-\partial_x^2u+b_0\partial_tu=0$ has the fundamental solution $\frac12e^{-b_0t/2}\,I_0\bigl(\frac12b_0\sqrt{t^2-x^2}\bigr)$ for $|x|<t$ with $I_0(z)=J_0(iz)$.

By \eqref{e:firstorder} the distribution $e^{-g}E_c$ is the only fundamental solution of the operator on the left side with support in the half-space $t\ge0$. By Theorem~\ref{t:wavekernels}(c) and Theorem~\ref{t:massivewave}(b) its support is the boundary of the cone $|x|\le t$ if and only if $n\ge3$ is odd and $c=0$. So among all operators $\Box+b_0\partial_t+\langle b,\nabla\rangle+c'$ Huygens' principle is true only for the operators $e^{-g}\,\Box\,e^g$ with odd $n\ge3$. \emph{Hadamard's problem}\index{Hadamard's problem} is the same question for coefficients that are functions of $(t,x)$. For $n=3$ and real coefficients Mathisson proved that all these operators come from $\Box$ by a change of the coordinates and by multiplications with functions. Stellmacher found the first other examples in higher dimensions; see \cite[p.~2]{BeLo97}.

\subsection*{Notes}

M.~Riesz solved Cauchy's problem for the wave equation by analytic continuation of his integrals \cite{RiM39}; the formula \eqref{e:wavekernel} is a version of this. The formulas \eqref{e:kirchhoff} are much older; see \cite{Had23} and the notes of \hyperref[s:quadratic]{Section~6.3}. Part (b) of Proposition~\ref{p:equipartition} is due to Brodsky \cite{Bro67}. For $n=3$ part (c) was proved by Duffin \cite{Duf70}, also with the theorem of Paley and Wiener, and for all odd $n\ge3$ it is in \cite[p.~36]{BoCa73}. The fundamental solutions of $\Box+c$ for all $c\in\mathbb C$ and those of the operators in \eqref{e:firstorder} are in \cite[Exercises~6.2.2 and~6.2.3]{HorI}. Friedlander introduced the radiation field \cite{Fri62}. Part (d) of Theorem~\ref{t:radiationfield} is in \cite{Fri80}. It is a form of the translation representation in the scattering theory of Lax and Phillips, because $F(s+t_0,\omega)$ is the radiation field of $u(t+t_0)$. Corollary~\ref{c:energycone} is in \cite[Theorem~1.1]{CoLa24}, where $\Psi$ is defined by its Fourier transform as in \eqref{e:radiationfourier}; see also \cite[Theorem~1.1]{LSW24} and the references there. Theorem~\ref{t:asgeirsson} is the theorem with which \'Asgeirsson begins \cite{Asg37}, for functions in $C^2$. Our proof and the statement for odd $n$ are from \cite[Theorem~7.3.4]{HorI}.

\section{Operators with constant coefficients}\label{s:malgrange}

In the preceding sections we calculated fundamental solutions of special operators. Now we show that every operator $P(D)\ne0$ with constant coefficients has a fundamental solution. We give four proofs, and each of them gives additional information: an estimate with exponential weights, an explicit formula, an estimate with a Gaussian weight, or a tempered solution. Then we approximate the solutions of $P(D)u=0$ in convex sets by exponential solutions, and we solve the equation $P(D)u=f$ in convex sets.

In this section $P(\xi)=\sum_{|\alpha|\le m}c_\alpha\xi^\alpha$ is a polynomial in $n$ variables with complex coefficients and the degree $m$, $P\ne0$, and $P_m$ is the sum of its terms of degree $m$. For $\zeta\in\mathbb C^n$ and every distribution $v$ we have
\begin{equation}\label{e:shiftoperator}
P(D)\bigl(e^{i\langle x,\zeta\rangle}v\bigr)=e^{i\langle x,\zeta\rangle}\,P(D+\zeta)v .
\end{equation}

\begin{example}\label{x:simpleoperators}\tagat{0K5A}\nobreak 
(1) Let $n=1$ and $m\ge1$, let $\Gamma$ be a circle around all zeros of $P$, and let
\[
v(x)=\frac1{2\pi}\int_\Gamma\frac{e^{ix\zeta}}{P(\zeta)}\,d\zeta=i\sum_{P(\lambda)=0}\operatorname{Res}_{\zeta=\lambda}\frac{e^{ix\zeta}}{P(\zeta)} .
\]
Then $P(D)v=0$, $D^jv(0)=0$ for $j<m-1$, and $D^{m-1}v(0)=i/c_m$. So the function that is $v$ for $x>0$ and $0$ for $x<0$ is a fundamental solution. The others differ from it by linear combinations of the functions $x^je^{i\lambda x}$, where $\lambda$ is a zero of $P$ and $j$ is smaller than its multiplicity.

(2) Let $v\in\mathbb R^n\setminus\{0\}$ and $c\in\mathbb C$. The operator $\langle v,\partial\rangle+c$ has the fundamental solutions
\[
\varphi\mapsto\int_0^\infty e^{-cs}\varphi(sv)\,ds\quad\text{and}\quad\varphi\mapsto-\int_{-\infty}^0e^{-cs}\varphi(sv)\,ds .
\]

(3) If $E_1$ and $E_2$ are fundamental solutions of $P_1(D)$ on $\mathbb R^p$ and $P_2(D)$ on $\mathbb R^q$, then $E_1\otimes E_2$ is a fundamental solution of the product of these operators on $\mathbb R^{p+q}$. For example, the product of the distributions $\chi_+^{\beta_j-1}(x_j)$ of \hyperref[s:finitepart]{Section~6.1} is a fundamental solution of $\partial^\beta$ for every multi-index $\beta$. Here $\chi_+^{-1}=\delta$.
\end{example}

\subsection*{Existence}

\begin{theorem}[Ehrenpreis, Malgrange]\label{t:malgrangeehrenpreis}\tagat{0K5B}\index{Malgrange and Ehrenpreis, theorem of}\nobreak 
Every operator $P(D)\ne0$ with constant coefficients has a fundamental solution. More exactly:
\begin{enumerate}
\item[(a)] There are a fundamental solution $E$ of order at most $\lfloor\frac n2\rfloor+1$ and a number $C$ such that for all $f\in L^2(\mathbb R^n)$ with compact support
\begin{equation}\label{e:exponentialweight}
\int e^{-2|x|}\,|E*f|^2\,dx\le C^2\int e^{2|x|}\,|f|^2\,dx .
\end{equation}
\item[(b)] There is a tempered fundamental solution.
\end{enumerate}
\end{theorem}

\begin{proof}
(b) is Theorem~\ref{t:polynomialpowers}(b).

(a) We may assume that $m\ge1$. Let $e\in\mathbb R^n$ be a unit vector with $P_m(e)\ne0$, and let $\xi\in\mathbb R^n$. The polynomial $z\mapsto P(\xi+ze)$ has the leading coefficient $P_m(e)$ and $m$ zeros $z_1,\dots,z_m$. Every number $|z_j|$ has a distance of less than $\frac1{2m}$ from at most one of the $m+1$ numbers $0,\frac1m,\dots,\frac mm$. So there is a $k$ such that $\bigl||z_j|-\frac km\bigr|\ge\frac1{2m}$ for all $j$. Then
\begin{equation}\label{e:goodcircles}
|P(\xi+ze)|\ge c=\frac{|P_m(e)|}{(2m)^m}\qquad\bigl(|z|=\tfrac km\bigr) .
\end{equation}
Hence $\mathbb R^n$ is the union of disjoint Borel sets $B_0,\dots,B_m$ such that \eqref{e:goodcircles} is true for all $\xi\in B_k$. Let $z_k(\tau)=\frac kme^{i\tau}$, and let
\[
E(\varphi)=\frac1{(2\pi)^{n+1}}\sum_{k=0}^m\int_{B_k}\int_0^{2\pi}\frac{\hat\varphi(-\xi-z_k(\tau)e)}{P(\xi+z_k(\tau)e)}\,d\tau\,d\xi\qquad(\varphi\in C_c^\infty(\mathbb R^n)) .
\]
The Fourier transform of $P(-D)\varphi$ at the point $-\zeta$ is $P(\zeta)\hat\varphi(-\zeta)$. The function $z\mapsto\hat\varphi(-\xi-ze)$ is holomorphic, and its mean value over the circle $|z|=\frac km$ is $\hat\varphi(-\xi)$. So
\[
E(P(-D)\varphi)=\frac1{(2\pi)^n}\int\hat\varphi(-\xi)\,d\xi=\varphi(0) .
\]

We fix $k$ and $\tau$. Let $z=z_k(\tau)$, and let $G$ be the tempered distribution for which $\hat G(\xi)$ is $1/P(\xi+ze)$ on $B_k$ and $0$ outside $B_k$. Then $|\hat G|\le\frac1c$, and
\[
\frac1{(2\pi)^n}\int_{B_k}\frac{\hat\varphi(-\xi-ze)}{P(\xi+ze)}\,d\xi=G\bigl(e^{iz\langle x,e\rangle}\varphi\bigr) .
\]
So $E$ is the sum over $k$ of mean values over $\tau$ of such distributions $e^{iz\langle x,e\rangle}G$. We have $|e^{\pm iz\langle x,e\rangle}|\le e^{|x|}$. The convolution of $e^{iz\langle x,e\rangle}G$ and $f$ is the product of $e^{iz\langle x,e\rangle}$ and $G*(e^{-iz\langle x,e\rangle}f)$. With Plancherel's theorem we get \eqref{e:exponentialweight} with $C=\frac{m+1}c$. The order of these distributions is at most $k_0=\lfloor\frac n2\rfloor+1$, with bounds that do not depend on $\tau$, because $\|\hat\psi\|_{L^1}\le C'\sum_{|\alpha|\le k_0}\|\partial^\alpha\psi\|_{L^2}$ for $\psi\in C_c^\infty(\mathbb R^n)$.
\end{proof}

If $f\in\mathcal E'(\mathbb R^n)$, then $u=E*f$ is a solution of $P(D)u=f$. By \eqref{e:exponentialweight} it is locally in $L^2$ if $f$ is in $L^2$. If $f\in C_c^\infty(\mathbb R^n)$, then $u$ is a smooth function.

The second proof is a formula. It uses only the inverse Fourier transforms of $m+1$ functions with the absolute value $1$.

\begin{theorem}[K\"onig, Wagner]\label{t:explicitsolution}\tagat{0K5C}\nobreak 
Let $\eta\in\mathbb R^n$ with $P_m(\eta)\ne0$, let $\lambda_0,\dots,\lambda_m$ be different real numbers, and let $a_j$ be the product of the numbers $(\lambda_j-\lambda_k)^{-1}$ for all $k\ne j$. Let $G_j\in\mathcal S'(\mathbb R^n)$ be the distribution with
\[
\hat G_j(\xi)=\frac{\overline{P(\xi+i\lambda_j\eta)}}{P(\xi+i\lambda_j\eta)} .
\]
Then
\begin{equation}\label{e:explicitsolution}
E=\frac1{\overline{P_m(2i\eta)}}\sum_{j=0}^ma_j\,e^{-\lambda_j\langle x,\eta\rangle}\,G_j
\end{equation}
is a fundamental solution of $P(D)$. For fixed $\eta$ and $\lambda_0,\dots,\lambda_m$ it depends continuously on the coefficients of $P$.
\end{theorem}

\begin{proof}
The zeros of $\xi\mapsto P(\xi+i\lambda_j\eta)$ are a null set in $\mathbb R^n$. So $\hat G_j$ is defined almost everywhere. Let $\overline P$ be the polynomial with the coefficients $\overline{c_\alpha}$. The Fourier transform of $P(D+i\lambda_j\eta)G_j$ is $\overline{P(\xi+i\lambda_j\eta)}=\overline P(\xi-i\lambda_j\eta)$. We use \eqref{e:shiftoperator} twice and get
\[
P(D)\bigl(e^{-\lambda_j\langle x,\eta\rangle}G_j\bigr)=e^{-\lambda_j\langle x,\eta\rangle}\,\overline P(D-i\lambda_j\eta)\delta=\overline P(D-2i\lambda_j\eta)\delta ,
\]
because $e^{-\lambda_j\langle x,\eta\rangle}\delta=\delta$. The right side is a polynomial in $\lambda_j$ of degree $m$ with the leading coefficient $\overline{P_m(2i\eta)}\,\delta$. By Lagrange's interpolation formula $\sum_ja_jq(\lambda_j)$ is the coefficient of $\lambda^m$ in $q$ for every polynomial $q$ of degree at most $m$. So $P(D)E=\delta$. If the coefficients of polynomials $P^{(\nu)}$ converge to those of $P$, then their functions $\hat G_j$ converge almost everywhere. Their absolute value is $1$. So their fundamental solutions \eqref{e:explicitsolution} converge in $\mathcal D'(\mathbb R^n)$ to $E$.
\end{proof}

For $P(D)=D$ on $\mathbb R$, $\eta=1$ and $\{\lambda_0,\lambda_1\}=\{1,-1\}$ the formula gives $E(x)=\frac i2\operatorname{sign}x$.

The third proof uses the Hilbert space with the weight $e^{|x|^2}$. Let $P^{(\alpha)}=\partial^\alpha P$.

\begin{theorem}[Tr\`eves]\label{t:trevesidentity}\tagat{0K5D}\nobreak 
\begin{enumerate}
\item[(a)] For all $u\in C_c^\infty(\mathbb R^n)$ we have
\begin{equation}\label{e:trevesidentity}
\int|P(D)u|^2\,e^{|x|^2}dx=\sum_\alpha\frac{2^{|\alpha|}}{\alpha!}\int\bigl|\overline{P^{(\alpha)}}(D)(e^{|x|^2}u)\bigr|^2e^{-|x|^2}dx .
\end{equation}
\item[(b)] Let $C^{-1}=2^m\sum_{|\alpha|=m}\alpha!\,|c_\alpha|^2$. For every measurable function $f$ for which $|f|^2e^{-|x|^2}$ is integrable there is a function $u$ with $P(D)u=f$ and
\[
\int|u|^2\,e^{-|x|^2}dx\le C\int|f|^2\,e^{-|x|^2}dx .
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $(u,v)=\int u\bar v\,e^{|x|^2}dx$ and $A_ju=e^{-|x|^2}D_j(e^{|x|^2}u)=(D_j-2ix_j)u$. Then $(D_ju,v)=(u,A_jv)$. The operators $A_1,\dots,A_n$ commute, and $A_jD_k-D_kA_j$ is $2$ for $j=k$ and $0$ for $j\ne k$. Hence $A_jP(D)=P(D)A_j+2(\partial_jP)(D)$. By induction on the degree of $Q$ we get for all polynomials $Q$
\[
Q(A)\,P(D)=\sum_\alpha\frac{2^{|\alpha|}}{\alpha!}\,P^{(\alpha)}(D)\,Q^{(\alpha)}(A) .
\]
The adjoint of $P^{(\alpha)}(D)$ is $\overline{P^{(\alpha)}}(A)$. For $Q=\overline P$ this gives
\[
(P(D)u,P(D)u)=(\overline P(A)P(D)u,u)=\sum_\alpha\frac{2^{|\alpha|}}{\alpha!}\,\bigl(\overline{P^{(\alpha)}}(A)u,\overline{P^{(\alpha)}}(A)u\bigr) .
\]
This is \eqref{e:trevesidentity}, because $\overline{P^{(\alpha)}}(A)u=e^{-|x|^2}\,\overline{P^{(\alpha)}}(D)(e^{|x|^2}u)$.

(b) For $|\alpha|=m$ the polynomial $P^{(\alpha)}$ is the constant $\alpha!\,c_\alpha$. So we have $(\varphi,\varphi)\le C\,(P(-D)\varphi,P(-D)\varphi)$ by (a) for the polynomial $P(-\xi)$. Let $M^2=\int|f|^2e^{-|x|^2}dx$. Then
\[
\Bigl|\int f\varphi\,dx\Bigr|\le M\,(\varphi,\varphi)^{1/2}\le C^{1/2}M\,\bigl(P(-D)\varphi,P(-D)\varphi\bigr)^{1/2} .
\]
By the representation theorem of Riesz there is a function $g$ with $(g,g)\le CM^2$ and $\int f\varphi\,dx=(P(-D)\varphi,g)$ for all $\varphi\in C_c^\infty(\mathbb R^n)$. The function $u=e^{|x|^2}\bar g$ has the required properties.
\end{proof}

If $P$ is homogeneous, then $C$ is the smallest possible constant in (b). For the proof let $f=1$ and $\psi(x)=e^{-|x|^2}$. If we multiply $\psi$ by $\chi(x/R)$ with a cutoff $\chi$ and let $R$ tend to infinity, then we see that \eqref{e:trevesidentity} is also true for $\psi$. For $P(-\xi)$ the terms with $|\alpha|<m$ are $0$, because $\overline{P^{(\alpha)}}(D)$ maps the constant function $e^{|x|^2}\psi$ to $0$. So $\int|P(-D)\psi|^2e^{|x|^2}dx=C^{-1}\int\psi\,dx$. If $P(D)u=1$ and $|u|^2e^{-|x|^2}$ is integrable, then
\[
\int\psi\,dx=\int u\,P(-D)\psi\,dx\le\Bigl(\int|u|^2\,e^{-|x|^2}dx\Bigr)^{1/2}\Bigl(C^{-1}\int\psi\,dx\Bigr)^{1/2} ,
\]
and so the integral of $|u|^2e^{-|x|^2}$ is at least $C\int e^{-|x|^2}dx$. For a homogeneous $P$ we also have $C^{-1}=2^m\,\overline P(\partial)P$, because $\partial^\alpha x^\alpha=\alpha!$. For the operator $\Delta^k$ this is $4^k\,\Delta^k|x|^{2k}$. Since $\Delta|x|^{2j}=2j\,(n+2j-2)\,|x|^{2j-2}$, the constant is given by $C^{-1}=8^k\,k!\,n(n+2)\cdots(n+2k-2)$.

Theorem~\ref{t:trevesidentity}(b) gives a fundamental solution again. For every integer $N>\frac n4$ the function $g$ with $\hat g(\xi)=(1+|\xi|^2)^{-N}$ belongs to $L^2(\mathbb R^n)$, and $(1-\Delta)^Ng=\delta$. If $P(D)v=g$, then $(1-\Delta)^Nv$ is a fundamental solution of $P(D)$.

Malgrange \cite{Mal59} proved the identity in another way and for all convolution operators. Let $\mu,u\in C_c^\infty(\mathbb R^n)$ and $v=e^{|x|^2}u$. We write $|\mu*u|^2$ as an integral over $y$ and $z$ and put $x=w+y+z$. Since $|x|^2-|x-y|^2-|x-z|^2=2\langle y,z\rangle-|w|^2$, we get
\begin{align*}
\int|\mu*u|^2\,e^{|x|^2}dx&=\iiint e^{2\langle y,z\rangle}\,\mu(y)\,\overline{\mu(z)}\;v(w+z)\,\overline{v(w+y)}\;e^{-|w|^2}\,dw\,dy\,dz\\
&=\sum_\alpha\frac{2^{|\alpha|}}{\alpha!}\int\Bigl|\int z^\alpha\,\overline{\mu(z)}\,v(w+z)\,dz\Bigr|^2e^{-|w|^2}\,dw .
\end{align*}
By regularization this is true for all $\mu\in\mathcal E'(\mathbb R^n)$. For $\mu=P(D)\delta$ it is \eqref{e:trevesidentity}.

\subsection*{Exponential solutions}

\begin{proposition}\label{p:polynomialsolutions}\tagat{0K5E}\nobreak 
Let $\zeta\in\mathbb C^n$, let $k$ be the smallest degree of the terms in the Taylor series of $P$ at $\zeta$, and let $f$ be a polynomial of degree $d$. There is a polynomial $q$ of degree at most $d+k$ with $P(D)(e^{i\langle x,\zeta\rangle}q)=e^{i\langle x,\zeta\rangle}f$. If $P(\zeta)\ne0$, then $q$ is unique.
\end{proposition}

\begin{proof}
By \eqref{e:shiftoperator} we may assume that $\zeta=0$. For polynomials $p$ and $q$ with the coefficients $p_\alpha$ and $q_\alpha$ let $(p,q)=\sum\alpha!\,p_\alpha\overline{q_\alpha}$. This is a scalar product. If $Q$ is a polynomial, then $(\overline Qp,q)=(p,Q(\partial)q)$. Let $Q\ne0$ be homogeneous of degree $k$. The multiplication by $\overline Q$ is an injective map from the homogeneous polynomials of degree $i$ to those of degree $i+k$. So its adjoint $Q(\partial)$ maps the homogeneous polynomials of degree $i+k$ onto those of degree $i$. We apply this to the sum $Q$ of the terms of degree $k$ in $P(-i\xi)$. There is a homogeneous polynomial $q_0$ of degree $d+k$ such that $f-P(D)q_0$ has a degree of less than $d$. By induction we get $q$.

If $P(0)\ne0$ and $q\ne0$, then $P(D)q-P(0)q$ has a smaller degree than $q$. So $P(D)q\ne0$.
\end{proof}

With the scalar product in this proof there is also an identity like \eqref{e:trevesidentity} for polynomials. The adjoint of the multiplication by a polynomial $P$ is $\overline P(\partial)$, and by Leibniz's formula $\overline P(\partial)(Pq)$ is the sum of the polynomials $\frac1{\alpha!}\,P^{(\alpha)}\,\overline{P^{(\alpha)}}(\partial)q$. So
\[
(Pq,Pq)=\sum_\alpha\frac1{\alpha!}\,\bigl(\overline{P^{(\alpha)}}(\partial)q,\overline{P^{(\alpha)}}(\partial)q\bigr) .
\]
If $P$ is homogeneous of degree $m$, then the sum of the terms with $|\alpha|=m$ is $(P,P)\,(q,q)$. This proves \emph{Bombieri's inequality}\index{Bombieri's inequality} $(Pq,Pq)\ge(P,P)\,(q,q)$.

\begin{theorem}[Malgrange]\label{t:exponentialsolutions}\tagat{0K5F}\index{Malgrange's approximation theorem}\nobreak 
Let $X\subseteq\mathbb R^n$ be open, convex and not empty, let $u\in\mathcal D'(X)$ and $P(D)u=0$. Let $\theta\in\mathbb R^n$ with $P_m(\theta)\ne0$.
\begin{enumerate}
\item[(a)] $u$ is the limit in $\mathcal D'(X)$ of a sequence of linear combinations of functions
\begin{equation}\label{e:exponentialsolutions}
\langle x,\theta\rangle^j\,e^{i\langle x,\zeta\rangle}\qquad(\zeta\in\mathbb C^n,\ j\ge0),
\end{equation}
for which $z\mapsto P(\zeta+z\theta)$ has a zero of an order greater than $j$ at $z=0$. These functions are solutions on $\mathbb R^n$.
\item[(b)] The functions $e^{i\langle x,\zeta\rangle}$ with $P(\zeta)=0$ are enough for every $u$ if and only if $P$ is not divisible by the square of a polynomial that is not constant.
\item[(c)] The polynomials $p$ with $P(D)p=0$ are enough for every $u$ if and only if all irreducible factors of $P$ vanish at $0$.
\end{enumerate}
If $u\in C^\infty(X)$ or $u\in L^2_{\mathrm{loc}}(X)$, then there are such sequences that converge to $u$ in this space.
\end{theorem}

\begin{proof}
For the functions \eqref{e:exponentialsolutions} $P(D)$ gives the value of $(-i\partial_z)^j\bigl(P(\zeta+z\theta)e^{i\langle x,\zeta+z\theta\rangle}\bigr)$ at $z=0$, and this is $0$. It is enough to prove the approximation for smooth functions $u$. For other $u$ we apply it to regularizations $u*\rho_\eps$ on the convex set of all $x$ whose distance from $\mathbb R^n\setminus X$ is greater than $\eps$.

(a) By the theorem of Hahn and Banach it is enough to prove: if $w\in\mathcal E'(X)$ vanishes on these functions, then $w(u)=0$ for all $u\in C^\infty(X)$ with $P(D)u=0$. The function $F(\zeta)=w(e^{i\langle\,\cdot\,,\zeta\rangle})$ is entire, and
\[
(-i\partial_z)^jF(\zeta+z\theta)\big|_{z=0}=w\bigl(\langle\,\cdot\,,\theta\rangle^je^{i\langle\,\cdot\,,\zeta\rangle}\bigr) .
\]
So for every $\zeta\in\mathbb C^n$ the function $z\mapsto F(\zeta+z\theta)/P(\zeta+z\theta)$ is entire. Let $\zeta_0\in\mathbb C^n$, and let $r>0$ be a number with $P(\zeta_0+z\theta)\ne0$ for $|z|=r$. For $\zeta$ near $\zeta_0$ let
\begin{equation}\label{e:quotient}
G(\zeta)=\frac1{2\pi i}\int_{|z|=r}\frac{F(\zeta+z\theta)}{P(\zeta+z\theta)}\,\frac{dz}z .
\end{equation}
This function is holomorphic, and by Cauchy's formula $F=PG$. So $F/P$ is an entire function. Since $\hat w(\zeta)=F(-\zeta)$, there is by Theorem~\ref{t:compactsolution} a distribution $v$ with $P(-D)v=w$ whose support is contained in the convex hull of $\operatorname{supp}w$. This is a compact subset of $X$. So $w(u)=v(P(D)u)=0$.

(b) Let $P$ have no multiple factor, and let $w$ vanish on the functions $e^{i\langle x,\zeta\rangle}$ with $P(\zeta)=0$. The discriminant of the polynomial $z\mapsto P(\zeta+z\theta)$ is a polynomial in $\zeta$. If it were identically $0$, then by Gauss's lemma $P$ and its derivative in the direction $\theta$ would have a common irreducible factor $R$ whose derivative in this direction is not $0$. This derivative has a smaller degree than $R$, and so $R^2$ would divide $P$. If the discriminant is not $0$ at $\zeta$, then all zeros of $z\mapsto P(\zeta+z\theta)$ are simple, and $F(\zeta+z\theta)/P(\zeta+z\theta)$ is an entire function of $z$. So for the function \eqref{e:quotient} we have $F=PG$ on a dense set, and by continuity everywhere near $\zeta_0$. Now the proof ends as in (a).

Conversely let $P=R^2S$ with a polynomial $R$ that is not constant. If $P(\zeta)=0$, then $R(\zeta)S(\zeta)=0$. So $R(D)S(D)v=0$ for all limits $v$ of linear combinations of the functions $e^{i\langle x,\zeta\rangle}$ with $P(\zeta)=0$. Let $R(\zeta)=0$ and $g(x)=e^{i\langle x,\zeta\rangle}$. By Proposition~\ref{p:polynomialsolutions} there is a polynomial $q$ with $R(D)S(D)(gq)=g$. Then $u=gq$ is a solution of $P(D)u=R(D)g=0$, and $u$ is not such a limit.

(c) Let all irreducible factors of $P$ vanish at $0$, and let $w$ vanish on the polynomials $p$ with $P(D)p=0$. For a polynomial $Q$ let $p(x)=Q(ix)$. This is $Q(\partial_\zeta)e^{i\langle x,\zeta\rangle}$ at $\zeta=0$. So
\[
P(D)p(x)=Q(\partial_\zeta)\bigl(P(\zeta)e^{i\langle x,\zeta\rangle}\bigr)\big|_{\zeta=0},\qquad w(p)=(Q(\partial)F)(0) .
\]
Hence $Q(\partial)F(0)=0$ for every $Q$ with $Q(\partial)(PG)(0)=0$ for all polynomials $G$. By linear algebra in the space of Taylor polynomials of degree at most $N$ there is for every $N$ a polynomial $G_N$ such that all derivatives of $F-PG_N$ of order at most $N$ are $0$ at $0$. By Krull's intersection theorem for the ring of germs of holomorphic functions at $0$ the function $F/P$ is holomorphic near $0$.

Let $P=\prod P_i^{k_i}$ with irreducible polynomials $P_i$ of which no two are proportional. Let $Z_i$ be the set of all $\zeta$ with $P_i(\zeta)=0$, $dP_i(\zeta)\ne0$ and $P_l(\zeta)\ne0$ for $l\ne i$. Since $P_i$ is irreducible, this is a connected complex manifold, and $0$ belongs to its closure. The set of all points in $Z_i$ near which $F/P_i^{k_i}$ is holomorphic is open in $Z_i$ and not empty, and by the identity theorem it is closed in $Z_i$. So it is $Z_i$. Hence $F/P$ is holomorphic outside an algebraic set of codimension at least $2$, and therefore on $\mathbb C^n$. Again the proof ends as in (a).

Conversely let $P=P_1Q$ with an irreducible polynomial $P_1$ and $P_1(0)\ne0$. Let $P_1(\zeta)=0$ and $g(x)=e^{i\langle x,\zeta\rangle}$. By Proposition~\ref{p:polynomialsolutions} there is a polynomial $q$ with $Q(D)(gq)=g$. Then $u=gq$ is a solution of $P(D)u=0$. If $p$ is a polynomial with $P(D)p=0$, then $P_1(D)Q(D)p=0$, and by Proposition~\ref{p:polynomialsolutions} $Q(D)p=0$. So $Q(D)v=0$ for all limits $v$ of such polynomials, and $u$ is not such a limit.
\end{proof}

By (c) the harmonic functions in a convex set are limits of harmonic polynomials. The same is true for the heat operator, for the operator of Schr\"odinger's equation and for the wave operator. The solutions of $\Delta u+k^2u=0$ with $k\ne0$ are limits of linear combinations of the functions $e^{ik\langle x,\omega\rangle}$ with $\omega\in\mathbb C^n$ and $\langle\omega,\omega\rangle=1$. The polynomial $k^2-|\xi|^2$ does not vanish at $0$, and this equation has no polynomial solution $u\ne0$. For sets $X$ that are not convex the theorem can be false: the function $1/z$ on $\mathbb C\setminus\{0\}$ is not a limit of solutions of $\partial_{\bar z}u=0$ on $\mathbb C$.

\subsection*{The equation $P(D)u=f$ in convex sets}

\begin{theorem}[Malgrange]\label{t:convexexistence}\tagat{0K5G}\index{existence of solutions in convex sets}\nobreak 
Let $X\subseteq\mathbb R^n$ be open and convex, and let $f$ be a distribution on $X$. The equation $P(D)u=f$ has a solution $u\in C^\infty(X)$ if $f\in C^\infty(X)$, a solution $u\in L^2_{\mathrm{loc}}(X)$ if $f\in L^2_{\mathrm{loc}}(X)$, and a solution of finite order if the order of $f$ is finite.
\end{theorem}

\begin{proof}
Let $X_j$ be the set of all $x\in X$ with $|x|<j$ whose distance from $\mathbb R^n\setminus X$ is greater than $1/j$. It is convex, its closure is a compact subset of $X_{j+1}$, and $X$ is the union of these sets. Let $\chi_j\in C_c^\infty(X)$ be $1$ on $X_j$, let $E$ be the fundamental solution in Theorem~\ref{t:malgrangeehrenpreis}(a), and let $v_j=E*(\chi_jf)$.

Let $f\in C^\infty(X)$. Then $v_j$ is smooth, and $v_{j+1}-v_j$ is a solution of the equation $P(D)u=0$ on $X_j$. By Theorem~\ref{t:exponentialsolutions} there is a solution $w_j\in C^\infty(\mathbb R^n)$ of this equation such that all derivatives of $v_{j+1}-v_j-w_j$ of order at most $j$ have absolute values of at most $2^{-j}$ on $X_{j-1}$. As in the proof of Theorem~\ref{t:ellipticexistence} the functions $v_j-\sum_{i<j}w_i$ converge in $C^\infty(X)$ to a solution $u$. If $f\in L^2_{\mathrm{loc}}(X)$, then $v_j\in L^2_{\mathrm{loc}}(\mathbb R^n)$ by \eqref{e:exponentialweight}, and we can use the norm of $L^2(X_{j-1})$ in the same way. If $f$ has finite order, then by Theorem~\ref{t:continuousstructure}(b) it is a finite sum of distributions $\partial^\alpha f_\alpha$ with $f_\alpha\in C(X)$. If $P(D)u_\alpha=f_\alpha$ with $u_\alpha\in L^2_{\mathrm{loc}}(X)$, then we take $u=\sum\partial^\alpha u_\alpha$.
\end{proof}

\begin{example}\label{x:nonconvexset}\tagat{0K5H}\nobreak 
Let $X=\mathbb R^2\setminus\{0\}$ and $f(x)=e^{1/|x|}$. There is no distribution $u$ on $X$ with $\partial_1u=f$. For the proof let $\psi\in C_c^\infty((1,2))$ be a function with $\psi\ge0$ and integral $1$, and let $\Psi(s)=\int_{-\infty}^s(\psi(-r)-\psi(r))\,dr$. Then $0\le\Psi\le1$, and $\Psi=1$ on $[-1,1]$. If $u$ is a solution, then
\[
T(\vartheta)=u\bigl((\psi(x_1)-\psi(-x_1))\vartheta(x_2)\bigr)
\]
is a distribution on $\mathbb R$, and $T(\vartheta)=\int f(x)\Psi(x_1)\vartheta(x_2)\,dx$ if $\vartheta=0$ near $0$. Let $\vartheta\in C_c^\infty((1,2))$, $\vartheta\ge0$, $\vartheta\ne0$ and $\vartheta_\eps(s)=\vartheta(s/\eps)$. For $\eps\to0$ there is an upper bound $C\eps^{-k}$ for $T(\vartheta_\eps)$. But the integral over the part $|x_1|<\eps$ is at least $2\eps^2e^{1/(3\eps)}\int\vartheta\,ds$.
\end{example}

\subsection*{Notes}

Ehrenpreis \cite{Ehr54} and Malgrange \cite{Mal56} proved independently that every operator $P(D)\ne0$ has a fundamental solution. They used an estimate for $P(-D)\varphi$ and the theorem of Hahn and Banach. In \cite[pp.~288--290]{Mal56} the solution also has the property that $E*f$ is locally in $L^2$ if $f\in L^2(\mathbb R^n)$ has compact support. Malgrange derives from this that $E$ is locally a sum of derivatives of order at most $\lfloor\frac n2\rfloor+1$ of functions in $L^2$. The proof of Theorem~\ref{t:malgrangeehrenpreis}(a) is a simple form of the proof of \cite[Theorem~7.3.10]{HorI}. K\"onig \cite{Kon94} found an explicit formula. The formula \eqref{e:explicitsolution} is due to Wagner \cite{Wag09}. The identity \eqref{e:trevesidentity} is due to Tr\`eves \cite[Chapter~4, Lemma~4]{Tre59}. Our proof is the second one of the three proofs in \cite[pp.~65--71]{Tre66}, where he has an arbitrary real quadratic form in the place of $|x|^2$. Other proofs are in \cite{Mal59} and \cite{Ros73}. The corresponding identity for polynomials is called Reznick's identity in \cite{Zei94}, where Bombieri's inequality is derived from it; Aldaz and Render \cite[p.~7]{AlRe24} say that it is contained in a theorem of Newman and Shapiro of 1966. An estimate as in Theorem~\ref{t:trevesidentity}(b) for polynomials of the Laplace operator is in \cite{DLP21}, with the constant $(8n)^{-k}$ for the order $2k$. Estimates in $L^2$ for general operators begin with \cite{Hor55}. For tempered solutions see the notes of \hyperref[s:powers]{Section~6.4}. For every $f\in\mathcal S'(\mathbb R^n)$ the equation $P(D)u=f$ has a solution in $\mathcal S'(\mathbb R^n)$ \cite{Hor58,Loj59}.

Theorems~\ref{t:exponentialsolutions}(a), (c) and~\ref{t:convexexistence} are from \cite[pp.~292--294]{Mal56}. The proof of (a) is the one of \cite[Lemma~7.3.7]{HorI}, which uses only one direction $\theta$. Part (b) is in \cite[p.~39]{HorII}. For homogeneous $P$ and $X=\mathbb R^n$ part (c) has a short proof with the Taylor series of the exponential solutions; see \cite[Exercise~7.3.5]{HorI}. For convex $X$ there is a solution $u\in\mathcal D'(X)$ for every $f\in\mathcal D'(X)$ \cite[Corollary~10.7.10]{HorII}. The open sets $X$ for which the equation has a solution for all $f\in C^\infty(X)$ are described in \cite[Section~10.6]{HorII}. If $P(D)$ is not elliptic, then there are always open sets that do not have this property \cite[Corollary~10.8.2]{HorII}. For $n=2$ a connected open set $X$ has it if and only if every characteristic line meets $X$ in an interval \cite[Theorem~10.8.3]{HorII}. In Example~\ref{x:nonconvexset} this is false for the line $x_2=0$. Ehrenpreis and Palamodov proved that every solution of $P(D)u=0$ in a convex set is an integral of exponential solutions; see \cite{Pal70}. For operators with variable coefficients there are no such theorems: Lewy \cite{Lew57} found a function $f\in C^\infty(\mathbb R^3)$ for which the equation $\partial_1u+i\partial_2u-2i(x_1+ix_2)\partial_3u=f$ has in no non-empty open set a solution whose first derivatives are H\"older continuous. H\"ormander showed that for some $f\in C^\infty(\mathbb R^3)$ there is not even a solution that is a distribution on a non-empty open set \cite[Theorem~3.2]{Hor60P}.

\section{A table of fundamental solutions}\label{s:fundtable}

In this section we collect the fundamental solutions of Chapter~6 and Chapter~7 and some others that are often used. The operators are written as polynomials in $\partial=(\partial_1,\dots,\partial_n)$, and $E$ is a fundamental solution of $P(\partial)$ if $P(\partial)E=\delta$. Two fundamental solutions of the same operator differ by a solution of the equation $P(\partial)u=0$.

We write $r=|x|$, and $\langle a,x\rangle=\sum_ja_jx_j$ also for $a\in\mathbb C^n$. Let $c_n$ be the area of the unit sphere in $\mathbb R^n$, and let $H$ be the characteristic function of $(0,\infty)$. The functions $J_\nu$, $K_\nu$ and $H_\nu^{(1)}$ are those of Bessel, Macdonald and Hankel, and $I_0(z)=J_0(iz)=\sum_k(z/2)^{2k}/(k!)^2$.

\subsection*{Rules}

\begin{proposition}\label{p:fundamentalrules}\tagat{0K5I}\nobreak 
Let $P$ and $Q$ be polynomials, $P(\partial)E=\delta$ and $Q(\partial)F=\delta$. The operators on the left side have the fundamental solutions on the right side.
\[
\begin{array}{r@{\ \ \,}l|l}
(1)&c\,P(\partial)&c^{-1}E\\[4pt]
(2)&P(-\partial)&E(-x)\\[4pt]
(3)&P({}^tB\partial)&|\det B|^{-1}\,E(B^{-1}x)\\[4pt]
(4)&P(\partial-a)&e^{\langle a,x\rangle}E\\[4pt]
(5)&P(\partial)\,Q(\partial)&E*F\\[4pt]
(6)&P(\partial_x)\,Q(\partial_y)&E\otimes F\\[4pt]
(7)&P(\partial)\,(P(\partial)+c)&c^{-1}(E-F)\\[4pt]
(8)&P(\partial)&Q(\partial)G\\[4pt]
(9)&(P(\partial)-\lambda)^k&\frac1{(k-1)!}\bigl(\frac d{d\lambda}\bigr)^{k-1}E_\lambda\\[6pt]
(10)&P(\partial_x,0)&\int E(x,y)\,dy
\end{array}
\]
Here $c\in\mathbb C\setminus\{0\}$, $B$ is an invertible real matrix, $a\in\mathbb C^n$ and $k=1,2,\dots$. In (5) $E$ and $F$ can be convolved over $\mathbb R^n$, in (7) $Q=P+c$, and in (8) $G$ is a fundamental solution of $P(\partial)Q(\partial)$. In (9) the distributions $E_\lambda$ are fundamental solutions of $P(\partial)-\lambda$ for all $\lambda$ in an open subset of $\mathbb C$, and $E_\lambda(\varphi)$ is a holomorphic function of $\lambda$ for every test function $\varphi$. In (10) $E$ is a fundamental solution of $P(\partial_x,\partial_y)$ on $\mathbb R^p\times\mathbb R^q$, and for every compact set $K\subset\mathbb R^p$ the set $\operatorname{supp}E\cap(K\times\mathbb R^q)$ is compact or $E$ is an integrable function on $K\times\mathbb R^q$.
\end{proposition}

\begin{proof}
(1), (2), (6) and (8) are clear, and (5) is Theorem~\ref{t:convolution}(b). (3) If $u(x)=E(B^{-1}x)$, then the components of ${}^tB\partial u$ are the distributions $(\partial_jE)(B^{-1}x)$. So $P({}^tB\partial)u$ is the image of $\delta$, and this is $|\det B|\,\delta$. (4) We have $(\partial_j-a_j)(e^{\langle a,x\rangle}u)=e^{\langle a,x\rangle}\partial_ju$. (7) $P(\partial)(P(\partial)+c)(E-F)=(P(\partial)+c)\delta-P(\partial)\delta=c\,\delta$. (9) The derivatives $E_\lambda^{(j)}$ with respect to $\lambda$ are distributions by Theorem~\ref{t:limits}. We differentiate the equation $(P(\partial)-\lambda)E_\lambda=\delta$ and get $(P(\partial)-\lambda)E_\lambda^{(j)}=jE_\lambda^{(j-1)}$ for $j\ge1$.

(10) Let $\varphi\in C_c^\infty(\mathbb R^p)$, let $\chi\in C_c^\infty(\mathbb R^q)$ be $1$ near $0$, and let $\chi_R(y)=\chi(y/R)$. Then $E\bigl(P(-\partial)(\varphi\otimes\chi_R)\bigr)=\varphi(0)$. In the first case the integral in (10) means $\varphi\mapsto E(\varphi\otimes1)$, and for large $R$ we can write $1$ in the place of $\chi_R$. In the second case the derivatives of $\chi_R$ of positive order are at most a constant times $1/R$. By dominated convergence the left side converges for $R\to\infty$ to $\iint E(x,y)\,(P(-\partial_x,0)\varphi)(x)\,dx\,dy$.
\end{proof}

If we know fundamental solutions of $(P(\partial)-\lambda)^k$ for all $\lambda$ and $k$, then we get one for every operator $q(P(\partial))$ with a polynomial $q$ of positive degree in one variable. For if $1/q(s)$ is the sum of the partial fractions $a_{jk}(s-\lambda_j)^{-k}$, then we can take the same linear combination of the fundamental solutions of the operators $(P(\partial)-\lambda_j)^k$.

\subsection*{Operators on the line}

\begin{proposition}\label{p:fundline}\tagat{0K5J}\nobreak 
Let $a\in\mathbb C\setminus\{0\}$, $m=1,2,\dots$ and $r=|x|$. The operators in the first column have the fundamental solution $H(x)v(x)$ with the function $v$ in the second column, and also the one in the third column.
\[
\begin{array}{r@{\ \ \,}l|l|l}
&\text{operator}&v(x)&\text{another one}\\[2pt]
\hline
(1)&\partial^m&\frac1{(m-1)!}\,x^{m-1}\rule{0pt}{16pt}&\frac1{2(m-1)!}\operatorname{sgn}(x)\,x^{m-1}\\[7pt]
(2)&(\partial-a)^m&\frac1{(m-1)!}\,x^{m-1}e^{ax}&\frac{-1}{(m-1)!}\,H(-x)\,x^{m-1}e^{ax}\\[7pt]
(3)&\partial^2+a^2&\frac1a\sin ax&\frac1{2a}\sin ar\\[7pt]
(4)&\partial^2-a^2&\frac1a\sinh ax&-\frac1{2a}\,e^{-ar}\\[7pt]
(5)&(\partial^2+a^2)^2&\frac1{2a^3}(\sin ax-ax\cos ax)&\frac1{4a^3}(\sin ar-ar\cos ar)\\[7pt]
(6)&(\partial^2-a^2)^2&\frac1{2a^3}(ax\cosh ax-\sinh ax)&\frac1{4a^3}(1+ar)\,e^{-ar}\\[7pt]
(7)&\partial^4-a^4&\frac1{2a^3}(\sinh ax-\sin ax)&-\frac1{4a^3}(e^{-ar}+\sin ar)\\[7pt]
(8)&\partial^4+4a^4&\frac1{8a^3}\bigl(h(x)\,e^{ax}-h(-x)\,e^{-ax}\bigr)&\frac1{8a^3}(\cos ar+\sin ar)\,e^{-ar}
\end{array}
\]
Here $h(x)=\sin ax-\cos ax$. If $\operatorname{Re}a>0$, then the distributions in the third column of (2), (4) and (6) are the only tempered fundamental solutions. For $|\arg a|<\frac\pi4$ this is also true for (8).
\end{proposition}

\begin{proof}
Let $N$ be the order of the operator $P(\partial)$. We have $P(\partial)v=0$ and $v(x)=\frac1{(N-1)!}x^{N-1}+O(x^N)$ for $x\to0$. So $H(x)v(x)$ is the fundamental solution in Example~\ref{x:simpleoperators}(1). In each row the difference of the two fundamental solutions is the same solution of $P(\partial)u=0$ for $x>0$ and for $x<0$. For example, it is $\frac1{4a^3}(ax-1)e^{ax}$ in (6), $\frac1{4a^3}(e^{ax}-\sin ax)$ in (7), and $\frac1{8a^3}\,h(x)e^{ax}$ in (8). In the last statement the zeros of $P$ have real parts different from $0$, and so no solution of $P(\partial)u=0$ except $0$ is tempered.
\end{proof}

\subsection*{Elliptic operators}

\begin{proposition}\label{p:fundelliptic}\tagat{0K5K}\index{table of fundamental solutions}\nobreak 
Let $k>0$, $\kappa\in\mathbb C\setminus(-\infty,0]$, $m=1,2,\dots$ and $b\in\mathbb C^n$. The following operators on $\mathbb R^n$ have these fundamental solutions for $n=1$, $2$ and $3$.
\[
\begin{array}{r@{\ \ \,}l|l|l|l}
&&n=1&n=2&n=3\\[2pt]
\hline
(1)&\Delta&\frac12\,r\rule{0pt}{16pt}&\frac1{2\pi}\log r&-\frac1{4\pi r}\\[7pt]
(2)&\Delta^2&\frac1{12}\,r^3&\frac1{8\pi}\,r^2\log r&-\frac1{8\pi}\,r\\[7pt]
(3)&-\Delta+\kappa^2&\frac1{2\kappa}\,e^{-\kappa r}&\frac1{2\pi}K_0(\kappa r)&\frac1{4\pi r}\,e^{-\kappa r}\\[7pt]
(4)&(-\Delta+\kappa^2)^2&\frac1{4\kappa^3}(1+\kappa r)\,e^{-\kappa r}&\frac r{4\pi\kappa}K_1(\kappa r)&\frac1{8\pi\kappa}\,e^{-\kappa r}\\[7pt]
(5)&-\Delta-k^2&\frac i{2k}\,e^{ikr}&\frac i4H_0^{(1)}(kr)&\frac1{4\pi r}\,e^{ikr}
\end{array}
\]
The following fundamental solutions are for $n\ge3$ in (6) and (10), for $n\ge5$ in (7), and for all $n$ in the other rows.
\[
\begin{array}{r@{\ \ \,}l|l}
(6)&\Delta&-\frac1{(n-2)\,c_n}\,r^{2-n}\\[7pt]
(7)&\Delta^2&\frac1{2(n-2)(n-4)\,c_n}\,r^{4-n}\\[7pt]
(8)&(-\Delta+\kappa^2)^m&\frac{2^{1-m}}{(2\pi)^{n/2}(m-1)!}\,\bigl(\frac\kappa r\bigr)^{n/2-m}K_{n/2-m}(\kappa r)\\[7pt]
(9)&-\Delta-k^2&\frac i4\bigl(\frac k{2\pi r}\bigr)^{n/2-1}H^{(1)}_{n/2-1}(kr)\\[7pt]
(10)&\sum_{i,j}b_{ij}\,\partial_i\partial_j&-\frac{\Gamma(\frac n2-1)}{4\pi^{n/2}}\,(\det B)^{-1/2}\,\langle B^{-1}x,x\rangle^{1-n/2}\\[7pt]
(11)&\Delta^2-k^4&\frac1{2k^2}\bigl(G_k(x)-E_k(x)\bigr)\\[7pt]
(12)&\Delta+2\langle b,\partial\rangle+\langle b,b\rangle-\kappa^2&-e^{-\langle b,x\rangle}\,E_\kappa(x)
\end{array}
\]
In (10) $B=(b_{ij})$ is a complex symmetric matrix with positive definite real part, and the roots are the continuous ones that are positive if $B$ is real. For $n=2$ this operator has the fundamental solution $\frac1{4\pi}(\det B)^{-1/2}\log\langle B^{-1}x,x\rangle$. In (11) and (12) $E_\kappa$ is the function in (8) for $m=1$, and $G_k$ is the function in (9). On $\mathbb R^2$ with $z=x_1+ix_2$ and $c\in\mathbb C$ we have
\[
\begin{array}{r@{\ \ \,}l|l}
(13)&\partial_{\bar z}^m&\frac1{\pi\,(m-1)!}\,\bar z^{m-1}z^{-1}\\[7pt]
(14)&\partial_{\bar z}+c&\frac1{\pi z}\,e^{\bar cz-c\bar z}
\end{array}
\]
\end{proposition}

\begin{proof}
(1), (2) and (6) are in Proposition~\ref{p:fundline}(1), Lemma~\ref{l:newton} and Example~\ref{x:polyharmonic}, and (7) follows from $\Delta r^{4-n}=2(4-n)\,r^{2-n}$. (3), (5) and (9) are in \hyperref[s:helmholtz]{Section~7.4}. The formula for $E_\kappa$ in that section is (8) for $m=1$. For $m>1$ we use Proposition~\ref{p:fundamentalrules}(9) with $P(\partial)=-\Delta$ and $\lambda=-\kappa^2$. Since $\frac d{d\lambda}=-\frac1{2\kappa}\frac d{d\kappa}$ and $(z^\nu K_\nu)'=-z^\nu K_{\nu-1}$, each step lowers the index by $1$ and gives the factor $\frac12$. (4) is the case $m=2$. (11) is Proposition~\ref{p:fundamentalrules}(7) with $P(\partial)=-\Delta-k^2$ and $c=2k^2$.

(10) We use Theorem~\ref{t:quadraticpowers} for $A=B^{-1}$; the real part of $A$ is also positive definite. For $n\ge3$ its part (b) with $a=-\frac n2$ and its part (d) with $j=0$ give
\[
A^{-1}(\partial)\langle Ax,x\rangle^{1-n/2}=4\bigl(1-\tfrac n2\bigr)\,\frac{\pi^{n/2}}{\Gamma(\frac n2)}\,(\det A)^{-1/2}\,\delta .
\]
For $n=2$ we have $A^{-1}(\partial)\langle Ax,x\rangle^s=4s\,\Gamma(s+1)K^A_{s-1}$ for $\operatorname{Re}s>0$, and we take the derivative for $s\to0$. (12) is Proposition~\ref{p:fundamentalrules}(4). (13) By Example~\ref{x:pointsources}(2) $1/(\pi z)$ is a fundamental solution of $\partial_{\bar z}$, and $\partial_{\bar z}(\bar z^{m-1}z^{-1})=(m-1)\,\bar z^{m-2}z^{-1}$ for $m\ge2$. (14) By the rule (4) $e^{-c\bar z}/(\pi z)$ is a fundamental solution, and $\partial_{\bar z}+c$ commutes with the multiplication by the holomorphic function $e^{\bar cz}$, which is $1$ for $z=0$.
\end{proof}

The absolute value of the function in (14) is $1/(\pi|z|)$, because $\bar cz-c\bar z$ is imaginary. The fundamental solutions of $\Delta^k$ for all $k$ and $n$ are in Example~\ref{x:polyharmonic}. For $n=2$ the function in (11) is $\frac i{8k^2}\bigl(H_0^{(1)}(kr)-H_0^{(1)}(ikr)\bigr)$, because $K_0(z)=\frac{\pi i}2H_0^{(1)}(iz)$. The functions in (5) and (9) are the outgoing ones; their complex conjugates are the incoming ones. By Theorem~\ref{t:helmholtzkernel}(d) they are, up to the factor $(2\pi)^n$, the Fourier transforms of the distributions $(|x|^2-k^2\mp i0)^{-1}$.

\subsection*{Evolution equations}

Let $K_t(x)=(4\pi t)^{-n/2}e^{-r^2/(4t)}$ for $t>0$. If $S_t$ is a distribution on $\mathbb R^n$ for $t>0$, then we write $S_t$ also for the distribution $\varphi\mapsto\int_0^\infty S_t(\varphi(t,\,\cdot\,))\,dt$ on $\mathbb R^{1+n}$.

\begin{proposition}\label{p:fundevolution}\tagat{0K5L}\nobreak 
Let $p$ be a polynomial on $\mathbb R^n$, and let $k=1,2,\dots$, $c\in\mathbb C$, $v\in\mathbb R^n$ and $b\in\mathbb C^n$. The following operators on $\mathbb R^{1+n}$ have these fundamental solutions with support in the half-space $t\ge0$. In (1) the real part of $p$ is bounded from below, and in (2) $p$ is real and bounded from below. In (7) $n=1$, and in (8) $n=2$.
\[
\begin{array}{r@{\ \ \,}l|l}
(1)&\partial_t+p(D)&S_t\text{ with }\hat S_t(\xi)=e^{-tp(\xi)}\\[7pt]
(2)&\partial_t^2+p(D)&S_t\text{ with }\hat S_t(\xi)=p(\xi)^{-1/2}\sin\bigl(t\,p(\xi)^{1/2}\bigr)\\[7pt]
(3)&\partial_t+\langle v,\partial_x\rangle+c&e^{-ct}\,\delta(x-tv)\\[7pt]
(4)&\partial_t-\Delta+\langle b,\partial_x\rangle+c&e^{-ct}\,K_t(x-tb)\\[7pt]
(5)&(\partial_t-\Delta)^k&\frac1{(k-1)!}\,t^{k-1}K_t(x)\\[7pt]
(6)&i\partial_t+\Delta&-i\,(4\pi it)^{-n/2}\,e^{ir^2/(4t)}\\[7pt]
(7)&\partial_t+\partial_x^3&(3t)^{-1/3}\operatorname{Ai}\bigl((3t)^{-1/3}x\bigr)\\[7pt]
(8)&\partial_t^2+\Delta^2&\frac1{4\pi}\int_{r^2/(4t)}^\infty\frac{\sin s}s\,ds
\end{array}
\]
In (4) $K_t(y)$ means $(4\pi t)^{-n/2}e^{-\langle y,y\rangle/(4t)}$ also for $y\in\mathbb C^n$. In (6) $i^{-n/2}=e^{-i\pi n/4}$. The fundamental solutions of $\partial_t-\sum a_{jk}\partial_j\partial_k$ are in \eqref{e:causalgauss}.
\end{proposition}

\begin{proof}
(1) and (2) Let $m(t,\xi)=\hat S_t(\xi)$. For $0\le t\le T$ it is bounded by a constant times $1+|\xi|^N$ with some $N$, and the same is true for $\partial_tm$ and $\partial_t^2m$. Let $\varphi\in C_c^\infty(\mathbb R^{1+n})$, and let $g(t,\xi)$ be the value of the Fourier transform of $\varphi(t,\,\cdot\,)$ at $-\xi$. Then $S(\varphi)=(2\pi)^{-n}\int_0^\infty\int m\,g\,d\xi\,dt$. For (1) we have $\partial_tm+pm=0$ and $m(0,\xi)=1$. If we write $(-\partial_t+p(-D))\varphi$ in the place of $\varphi$, then $g$ is replaced by $-\partial_tg+pg$, and an integration by parts gives
\[
(2\pi)^{-n}\int\int_0^\infty m\,(-\partial_tg+pg)\,dt\,d\xi=(2\pi)^{-n}\int g(0,\xi)\,d\xi=\varphi(0,0) .
\]
For (2) we have $\partial_t^2m+pm=0$, $m(0,\xi)=0$ and $\partial_tm(0,\xi)=1$, and two integrations by parts give the same result.

(3), (4) and (6) are cases of (1): the functions $e^{-tp(\xi)}$ are $e^{-ct-it\langle v,\xi\rangle}$, $e^{-ct-it\langle b,\xi\rangle-t|\xi|^2}$ and, for the operator $\partial_t-i\Delta$, $e^{-it|\xi|^2}$. \hyperref[s:heat]{Section~7.5} contains (5) and the kernel in (6). (7) Here $e^{-tp(\xi)}=e^{it\xi^3}$, and $\operatorname{Ai}$ has the Fourier transform $e^{i\xi^3/3}$. (8) By (2) $\hat S_t(\xi)$ is the integral of $\cos s|\xi|^2$ over $0<s<t$. The function with the Fourier transform $\cos s|\xi|^2$ is the real part of $(4\pi is)^{-1}e^{ir^2/(4s)}$, that is $\frac1{4\pi s}\sin\frac{r^2}{4s}$. The integral of this function over $\eps<s<t$ is $\frac1{4\pi}$ times the integral of $\frac{\sin s}s$ from $r^2/(4t)$ to $r^2/(4\eps)$. It is bounded uniformly in $\eps$ and $x$, and we can let $\eps$ tend to $0$.
\end{proof}

\subsection*{The wave equation and other real quadratic forms}

\begin{proposition}\label{p:fundwave}\tagat{0K5M}\nobreak 
Let $\Box=\partial_t^2-\Delta$ on $\mathbb R^{1+n}$, $\sigma=\sqrt{t^2-r^2}$ for $t>r$, and $\mu\in\mathbb C\setminus\{0\}$. For $n=1$, $2$ and $3$ the following operators have fundamental solutions with support in the cone $t\ge r$ that are given there by
\[
\begin{array}{r@{\ \ \,}l|l|l|l}
&&n=1&n=2&n=3\\[2pt]
\hline
(1)&\Box&\frac12\rule{0pt}{16pt}&\frac1{2\pi\sigma}&\frac1{4\pi r}\,\delta(t-r)\\[7pt]
(2)&\Box+\mu^2&\frac12\,J_0(\mu\sigma)&\frac1{2\pi\sigma}\cos\mu\sigma&\frac1{4\pi r}\,\delta(t-r)-\frac\mu{4\pi\sigma}\,J_1(\mu\sigma)\\[7pt]
(3)&\Box^2&\frac18\,\sigma^2&\frac1{4\pi}\,\sigma&\frac1{8\pi}
\end{array}
\]
Here $\frac1{4\pi r}\delta(t-r)$ is the measure $\varphi\mapsto\int\varphi(|x|,x)\,\frac{dx}{4\pi|x|}$. Let $n$ be arbitrary. If $E$ is a fundamental solution of $\Box$, then we have the following ones for $c>0$ and for a real invertible matrix $B$. Let $a\in\mathbb C^n$, $b,d\in\mathbb C$, and let $E'$ be a fundamental solution of $\Box+d-b^2+\langle a,a\rangle$.
\[
\begin{array}{r@{\ \ \,}l|l}
(4)&c^{-2}\partial_t^2-\Delta&c\,E(ct,x)\\[7pt]
(5)&\partial_t^2-\sum_{i,j}(B\,{}^tB)_{ij}\,\partial_i\partial_j&|\det B|^{-1}E(t,B^{-1}x)\\[7pt]
(6)&\Box+2b\,\partial_t+2\langle a,\partial_x\rangle+d&e^{\langle a,x\rangle-bt}\,E'
\end{array}
\]
On $\mathbb R^2$ with the variables $x,y$ and with $a,b,c,d\in\mathbb C$ we have
\[
\begin{array}{r@{\ \ \,}l|l}
(7)&\partial_x\partial_y-c&H(x)H(y)\,I_0(2\sqrt{cxy})\\[7pt]
(8)&\partial_x\partial_y-a\,\partial_x-b\,\partial_y+d&H(x)H(y)\,e^{bx+ay}\,I_0\bigl(2\sqrt{(ab-d)xy}\bigr)
\end{array}
\]
On $\mathbb R^4$ let $Q=x_1^2-x_2^2-x_3^2-x_4^2$ and $Q'=x_1^2+x_2^2-x_3^2-x_4^2$. Then we have
\[
\begin{array}{r@{\ \ \,}l|l}
(9)&\partial_1^2-\partial_2^2-\partial_3^2-\partial_4^2&\pm\frac i{4\pi^2}\,(Q\pm i0)^{-1}\\[7pt]
(10)&\partial_1^2+\partial_2^2-\partial_3^2-\partial_4^2&\frac1{4\pi^2}\,(Q'\pm i0)^{-1}
\end{array}
\]
\end{proposition}

\begin{proof}
(1) and (3) are the distributions $R_2$ and $R_4$ of Theorem~\ref{t:rieszdistributions} for $n+1$ variables, by Example~\ref{x:wavefundamental} and because $H_{n+1}(4)$ is $8$, $4\pi$ and $8\pi$. (2) is \eqref{e:massivekernel}. For $n=2$ we use $k!\,\Gamma(k+\frac12)=4^{-k}\sqrt\pi\,(2k)!$. For $n=3$ the term with $k=0$ is $\frac1{4\pi r}\delta(t-r)$, and the others are the series of the function $J_1$. (4) and (5) follow from Proposition~\ref{p:fundamentalrules}(3), and (6) is \eqref{e:firstorder}.

(7) The function on the right side is the sum of the series $\sum_kc^k\,\chi_+^k(x)\,\chi_+^k(y)$ with $\chi_+^k(x)=H(x)\,x^k/k!$. The operator $\partial_x\partial_y$ maps the term with $k=0$ to $\delta$ and the term with $k\ge1$ to $c$ times the preceding one. (8) The operator is $(\partial_x-b)(\partial_y-a)-(ab-d)$, and so (8) follows from (7) by the rule (4). (9) and (10) are Corollary~\ref{c:quadraticfundamental} with $D=1$; the factor $e^{\pm i\pi q/2}$ is $\mp i$ for $q=3$ and $-1$ for $q=2$.
\end{proof}

Corollary~\ref{c:quadraticfundamental} contains the fundamental solutions for all real quadratic forms that are not degenerate. By a change of the coordinates a degenerate form depends only on some of the variables. Then the tensor product of a fundamental solution in these variables with the point measure $\delta$ in the others is a fundamental solution. The powers $\Box^k$ have the fundamental solutions $R_{2k}$ in Theorem~\ref{t:rieszdistributions}.

\subsection*{Systems}

Let $P$ be an $N\times N$ matrix whose entries are polynomials in $n$ variables. A \emph{fundamental matrix}\index{fundamental matrix} of the system $P(\partial)$ is an $N\times N$ matrix $E$ of distributions on $\mathbb R^n$ such that $P(\partial)E=\delta\,1$, where $1$ is the unit matrix. If $f$ is a column of $N$ distributions with compact support, then $u=E*f$ solves the system $P(\partial)u=f$.

\begin{proposition}\label{p:fundsystems}\tagat{0K5N}\nobreak 
A system $P(\partial)$ has a fundamental matrix if and only if the polynomial $\det P$ is not $0$. Let $\tilde P$ be the matrix with $P\tilde P=\det P\cdot1$ whose entries are the minors of $P$ with signs, and let $e$ be a fundamental solution of the operator $(\det P)(\partial)$. Then $\tilde P(\partial)e$ is a fundamental matrix of $P(\partial)$.
\end{proposition}

\begin{proof}
If $\det P\ne0$, then $e$ exists by Theorem~\ref{t:malgrangeehrenpreis}, and $P(\partial)\tilde P(\partial)e=\delta\,1$. If $\det P=0$, then there is a row $q\ne0$ of polynomials with $qP=0$. For a fundamental matrix $E$ we would have $q(\partial)\delta=q(\partial)P(\partial)E=0$, and so $q=0$.
\end{proof}

\begin{example}\label{x:fundsystems}\tagat{0K5O}\nobreak 
(1) Let $\gamma_1,\dots,\gamma_n$ be matrices with $\gamma_j\gamma_k+\gamma_k\gamma_j=2\delta_{jk}$, let $\mu\in\mathbb C$, and let $e$ be a fundamental solution of $\Delta-\mu^2$. \emph{Dirac's operator}\index{Dirac's operator} $\sum_j\gamma_j\partial_j+\mu$ has the fundamental matrix $\sum_j\gamma_j\partial_je-\mu e$, because the product of $\sum_j\gamma_j\partial_j+\mu$ and $\sum_j\gamma_j\partial_j-\mu$ is $\Delta-\mu^2$. For $\mu=0$ this is the matrix $\frac1{c_n}r^{-n}\sum_j\gamma_jx_j$.

(2) \emph{Elasticity.} Let $\lambda,\mu\in\mathbb C$ with $\mu\ne0$ and $\lambda+2\mu\ne0$. The operator $u\mapsto\mu\Delta u+(\lambda+\mu)\nabla\operatorname{div}u$ on $\mathbb R^3$ has the fundamental matrix
\[
E_{jk}=-\frac1{8\pi\mu(\lambda+2\mu)}\Bigl((\lambda+3\mu)\,\frac{\delta_{jk}}r+(\lambda+\mu)\,\frac{x_jx_k}{r^3}\Bigr) .
\]
For the proof let $\Pi=(\partial_j\partial_k)$. Then $\Pi^2=\Delta\,\Pi$, and so
\[
\bigl(\mu\Delta+(\lambda+\mu)\Pi\bigr)\Bigl(\Delta-\frac{\lambda+\mu}{\lambda+2\mu}\,\Pi\Bigr)=\mu\,\Delta^2 .
\]
We apply the second factor to $-\frac r{8\pi\mu}$, which is a fundamental solution of $\mu\Delta^2$, and we use the formulas $\Delta r=\frac2r$ and $\partial_j\partial_kr=\frac{\delta_{jk}}r-\frac{x_jx_k}{r^3}$.

(3) \emph{Viscous fluids.} \emph{Stokes' system}\index{Stokes' system} $(u,p)\mapsto(-\Delta u+\nabla p,\operatorname{div}u)$ on $\mathbb R^3$ has the fundamental matrix
\[
\begin{pmatrix}\displaystyle\frac1{8\pi}\Bigl(\frac{\delta_{jk}}r+\frac{x_jx_k}{r^3}\Bigr)&\displaystyle\frac{x_j}{4\pi r^3}\\[10pt]\displaystyle\frac{x_k}{4\pi r^3}&\delta\end{pmatrix} .
\]
The first three columns are $u_j=(\Pi_{jk}-\delta_{jk}\Delta)e$ and $p=\partial_k\Delta e$ with $e=-\frac r{8\pi}$. In the last column $u=\nabla(-\frac1{4\pi r})$ and $p=\Delta(-\frac1{4\pi r})$.

(4) \emph{Electromagnetic waves.} Let $k>0$. The operator $u\mapsto\operatorname{rot}\operatorname{rot}u-k^2u$ on $\mathbb R^3$ is $-\Delta+\Pi-k^2$. It has the fundamental matrix
\[
\bigl(\delta_{jk}+k^{-2}\,\partial_j\partial_k\bigr)\,\frac{e^{ikr}}{4\pi r},
\]
because $(-\Delta-k^2+\Pi)(1+k^{-2}\Pi)=-\Delta-k^2$.

(5) \emph{Elastic waves.} Let $\alpha,\beta>0$. The operator $u\mapsto\partial_t^2u-\beta^2\Delta u-(\alpha^2-\beta^2)\nabla\operatorname{div}u$ on $\mathbb R^{1+3}$ has the fundamental matrix
\[
E_{jk}=\delta_{jk}\,\frac{\delta(t-r/\beta)}{4\pi\beta^2r}+\partial_j\partial_kw,\qquad w=\frac{(t-r/\alpha)_+-(t-r/\beta)_+}{4\pi r}
\]
with support in the set $t\ge0$. The two velocities are $\alpha$ for waves with $\operatorname{rot}u=0$ and $\beta$ for waves with $\operatorname{div}u=0$. For the proof let $e_\alpha=\delta(t-r/\alpha)/(4\pi\alpha^2r)$ be the fundamental solution of $\partial_t^2-\alpha^2\Delta$ in Proposition~\ref{p:fundwave}(4). From $\partial_r^2(t-r/\alpha)_+=\alpha^{-2}\delta(t-r/\alpha)$ we get
\[
\Delta w=e_\alpha-e_\beta,\qquad\partial_t^2w=\frac{\delta(t-r/\alpha)-\delta(t-r/\beta)}{4\pi r}=\alpha^2e_\alpha-\beta^2e_\beta .
\]
Near the points with $t>0$ and $r=0$ the function $w$ is constant. So the two sides of these equations can differ only at the origin. They do not differ there, because they are homogeneous of degree $-2$, and the distributions with support $\{0\}$ in $\mathbb R^{1+3}$ have no part of this degree. So $(\partial_t^2-\alpha^2\Delta)w=(\alpha^2-\beta^2)e_\beta$. If we apply the operator to $e_\beta+\Pi w$, then we get $\delta-(\alpha^2-\beta^2)\Pi e_\beta+\Pi\,(\partial_t^2-\alpha^2\Delta)w=\delta$.
\end{example}

\subsection*{Potentials}

\begin{example}\label{x:fundpotentials}\tagat{0K5P}\nobreak 
Let $E$ be the fundamental solution of $\Delta$ on $\mathbb R^n$ with $E(x)=e(r)$ as in \hyperref[s:laplace]{Section~7.1}. The following probability measures $\mu$ have the potentials $E*\mu$.
\[
\begin{array}{r@{\ \ \,}l|l|l}
&n&\mu&E*\mu\\[2pt]
\hline
(1)&n\ge2&\text{uniform on the sphere }r=a&e(\max(r,a))\rule{0pt}{15pt}\\[6pt]
(2)&n\ge2&\text{uniform on the ball }r\le a&e(a)+\frac1{2c_na^n}(r^2-a^2)\\[7pt]
(3)&n=2&K_t(x)\,dx&\frac1{2\pi}\log r+\frac1{4\pi}\int_{r^2/(4t)}^\infty e^{-s}\,\frac{ds}s\\[7pt]
(4)&n=3&K_t(x)\,dx&-\frac1{2\pi^{3/2}r}\int_0^{r/(2\sqrt t)}e^{-s^2}ds\\[7pt]
(5)&n=2&\pi^{-1}(1-s^2)^{-1/2}ds\text{ on }[-1,1]&\frac1{2\pi}\log\bigl(\frac12\bigl|z+\sqrt{z^2-1}\bigr|\bigr)\\[7pt]
(6)&n=3&\text{uniform on a segment}&-\frac1{4\pi l}\log\frac{r_1+r_2+l}{r_1+r_2-l}
\end{array}
\]
In (2) this is the value for $r\le a$; for $r\ge a$ it is $e(r)$. In (5) we take the value of the root for which $|z+\sqrt{z^2-1}|\ge1$. In (6) $l$ is the length of the segment, and $r_1$ and $r_2$ are the distances of $x$ from its ends.

(1) is Lemma~\ref{l:newton}(b). In (2) both sides are in $C^1(\mathbb R^n)$, they are equal for $r\ge a$, and they have the same Laplacian. In (3) and (4) the derivatives of both sides with respect to $t$ are $K_t$, and both sides converge to $E$ for $t\to0$. (5) If $z=\frac12(w+w^{-1})$ with $|w|\ge1$, then $|z-\cos\theta|=\frac1{2|w|}\,|w-e^{i\theta}|\,|w-e^{-i\theta}|$. By (1) the mean value of $\log|w-e^{i\theta}|$ over $\theta$ is $\log|w|$. So the mean value of $\log|z-\cos\theta|$ is $\log\frac{|w|}2$, and $w=z+\sqrt{z^2-1}$. (6) If the segment is $0\le x_1\le l$, $x_2=x_3=0$, then
\[
\int_0^l\frac{ds}{|x-(s,0,0)|}=\log\frac{r_2+l-x_1}{r_1-x_1},\qquad x_1=\frac{r_1^2-r_2^2+l^2}{2l} .
\]
So the numerator is $(r_2+l-r_1)(r_1+r_2+l)/(2l)$, and the denominator is $(r_2+l-r_1)(r_1+r_2-l)/(2l)$.
\end{example}

\subsection*{Notes}

The book \cite{OrWa15} of Ortner and Wagner is about the construction of fundamental solutions. Its appendix is a table of operators and systems with references. The rule (10) in Proposition~\ref{p:fundamentalrules} is Hadamard's \emph{method of descent} \cite[\S\,29]{Had23}. The matrix in Example~\ref{x:fundsystems}(2) is due to Kelvin \cite{Kel48}. We computed the formulas with the rules and theorems that are named in the proofs, and we compared all rows of the tables and all matrices with numerical integrals.

\chapter{Distributions on manifolds}

Functions can be pulled back by a map, and measures can be pushed forward. We ask for which smooth maps this is possible with distributions. A submersion allows the pull-back of all distributions, and we show that no other map does. The pull-back gives the delta functions of a map, which are measures on its level sets, and it gives the change of variables. So we can define distributions on manifolds, as generalized functions or as generalized densities, also with values in vector bundles. Differential forms whose coefficients are distributions are called currents. Smooth forms and oriented submanifolds are both examples, and this leads to a short proof of de Rham's theorem. In the last section we study distributions on a set with a smooth boundary, jump formulas for differential operators, and the boundary values of solutions.

\section{Pull-back and push-forward}\label{s:pullback}

Let $X\subseteq\mathbb R^n$ and $Y\subseteq\mathbb R^m$ be open sets, and let $f:X\to Y$ be a smooth map. For a function $u$ on $Y$ we have the function $u\circ f$ on $X$. In this section we define $u\circ f$ for distributions. This is possible for all $u\in\mathcal D'(Y)$ if $f$ is a \emph{submersion}\index{submersion}, that is, if the derivative $f'(x):\mathbb R^n\to\mathbb R^m$ is surjective for every $x\in X$. For the definition we integrate the test functions on $X$ over the \emph{fibres} $f^{-1}(y)$. Then we show that this condition on $f$ is necessary. The dual operation, the push-forward of a distribution on $X$, is possible for all smooth maps, but it needs a condition on the support.

\subsection*{Integration over the fibres}

Let $f:X\to Y$ be a submersion. Then $m\le n$. Let
\[
J_f(x)=\bigl(\det f'(x)\,{}^t\!f'(x)\bigr)^{1/2} .
\]
This is a positive smooth function. For $m=1$ it is $|\nabla f(x)|$, and for $m=n$ it is $|\det f'(x)|$. The fibre $f^{-1}(y)$ is empty or a closed submanifold of $X$ of dimension $n-m$. Let $\sigma_y$ be its surface measure, and for $m=n$ the counting measure.

\begin{theorem}\label{t:fibreintegral}\tagat{0K2J}\nobreak 
Let $f:X\to Y$ be a submersion. For $\varphi\in C_c(X)$ let
\begin{equation}\label{e:fibreintegral}
f_*\varphi(y)=\int_{f^{-1}(y)}\frac\varphi{J_f}\,d\sigma_y\qquad(y\in Y) .
\end{equation}
\begin{enumerate}
\item[(a)] $f_*\varphi$ is a continuous function on $Y$ that vanishes outside $f(\operatorname{supp}\varphi)$. If $u$ is a locally integrable function on $Y$, then $u\circ f$ is locally integrable on $X$, and
\begin{equation}\label{e:coarea}
\int_X(u\circ f)\,\varphi\,dx=\int_Yu\,f_*\varphi\,dy .
\end{equation}
\item[(b)] If $\varphi\in C_c^\infty(X)$, then $f_*\varphi\in C_c^\infty(Y)$. For every compact set $K\subset X$ and every $k$ there is a number $C$ with $\|f_*\varphi\|_k\le C\,\|\varphi\|_k$ for $\varphi\in C_c^\infty(K)$.
\item[(c)] There is a function $\chi\in C^\infty(X)$, $\chi\ge0$, such that $\operatorname{supp}\chi\cap f^{-1}(L)$ is compact for every compact set $L\subset f(X)$ and $f_*\bigl(\chi\cdot(\psi\circ f)\bigr)=\psi$ for all $\psi\in C_c^\infty(f(X))$. In particular, $f_*$ maps $C_c^\infty(X)$ onto $C_c^\infty(f(X))$.
\item[(d)] Let $L$ and $M$ be smooth vector fields on $X$ and $Y$ with $L(a\circ f)=(Ma)\circ f$ for all $a\in C^\infty(Y)$. Then $f_*({}^tL\varphi)={}^tMf_*\varphi$ for $\varphi\in C_c^\infty(X)$. For every $M$ there is such a field $L$. For $M=\partial_k$ one is
\begin{equation}\label{e:liftedfield}
L_k=\sum_{i=1}^np_{ik}\,\partial_i,\qquad(p_{ik})={}^t\!f'\,\bigl(f'\,{}^t\!f'\bigr)^{-1} .
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Let $x_0\in X$. We choose a linear map $g:\mathbb R^n\to\mathbb R^{n-m}$ whose restriction to the kernel of $f'(x_0)$ is bijective. By the theorem on inverse functions the map $x\mapsto(f(x),g(x))$ is a diffeomorphism from an open neighbourhood $W$ of $x_0$ onto a product $V\times B$ of two open balls. Let $h:V\times B\to W$ be the inverse map. For $y\in V$ the map $z\mapsto h(y,z)$ is a parametrization of $f^{-1}(y)\cap W$. If we differentiate the equation $f(h(y,z))=y$, we get $f'h_y=1$ and $f'h_z=0$ for the two parts of the matrix $h'=(h_y,h_z)$. The columns of $p={}^t\!f'(f'\,{}^t\!f')^{-1}$ are orthogonal to the kernel of $f'$, and $f'p=1$. So the columns of $h_y-p$ belong to the kernel, which is spanned by the columns of $h_z$. Therefore $\det h'=\det(p,h_z)$ and
\[
(\det h')^2=\det({}^tp\,p)\,\det({}^th_z\,h_z)=J_f^{-2}\,\det({}^th_z\,h_z) .
\]
Since $\sigma_y$ has the density $\det({}^th_z\,h_z)^{1/2}$ with respect to $dz$, we have for $\varphi\in C_c(W)$
\begin{equation}\label{e:localfibreintegral}
f_*\varphi(y)=\int_B\varphi(h(y,z))\,|\det h'(y,z)|\,dz\quad(y\in V),\qquad f_*\varphi(y)=0\quad(y\notin V).
\end{equation}

(a) For functions $\varphi\in C_c(W)$ the statements follow from \eqref{e:localfibreintegral} with the substitution $x=h(y,z)$ and Fubini's theorem. By a partition of unity every $\varphi\in C_c(X)$ is a finite sum of such functions.

(b) We may assume again that $\varphi\in C_c^\infty(W)$. Then we can differentiate under the integral in \eqref{e:localfibreintegral}, and the derivatives of $\varphi\circ h$ of order at most $k$ are bounded by a constant times $\|\varphi\|_k$.

(c) The set $f(X)$ is open by \eqref{e:localfibreintegral}. We choose a partition of unity on $f(X)$ that consists of functions $a_i\in C_c^\infty(f(X))$, and for every $i$ a function $b_i\in C_c^\infty(X)$, $b_i\ge0$, with $f_*b_i>0$ on $\operatorname{supp}a_i$. The function $\chi=\sum_ib_i\cdot\bigl(\frac{a_i}{f_*b_i}\circ f\bigr)$ has the properties in (c), because $f_*(b\cdot(a\circ f))=a\,f_*b$, and because a compact subset of $f(X)$ meets only finitely many of the sets $\operatorname{supp}a_i$.

(d) For $a\in C_c^\infty(Y)$ we have by \eqref{e:coarea}
\[
\int a\,f_*({}^tL\varphi)\,dy=\int L(a\circ f)\,\varphi\,dx=\int(Ma)\,f_*\varphi\,dy=\int a\,{}^tMf_*\varphi\,dy .
\]
By the chain rule $L_k(a\circ f)=\sum_{i,l}p_{ik}\,\partial_if_l\cdot(\partial_la)\circ f=(\partial_ka)\circ f$, because $f'p=1$. For $M=\sum b_k\partial_k$ we take $L=\sum(b_k\circ f)L_k$.
\end{proof}

By (d) the derivatives of $f_*\varphi$ are again integrals over the fibres, namely
\begin{equation}\label{e:fibrederivative}
\partial_kf_*\varphi=f_*\Bigl(\sum_i\partial_i(p_{ik}\,\varphi)\Bigr) .
\end{equation}

\subsection*{The pull-back of distributions}

\begin{theorem}\label{t:pullback}\tagat{01DL}\index{pull-back of a distribution}\nobreak 
Let $f:X\to Y$ be a submersion.
\begin{enumerate}
\item[(a)] There is exactly one sequentially continuous map $f^*:\mathcal D'(Y)\to\mathcal D'(X)$ with $f^*u=u\circ f$ for all $u\in C_c^\infty(Y)$. It is
\begin{equation}\label{e:pullback}
(f^*u)(\varphi)=u(f_*\varphi)\qquad(\varphi\in C_c^\infty(X)) ,
\end{equation}
and it is continuous for the weak and for the strong topologies. If $u$ is a locally integrable function, then $f^*u=u\circ f$.
\item[(b)] We have $\operatorname{supp}f^*u=f^{-1}(\operatorname{supp}u)$ and $\operatorname{sing\,supp}f^*u=f^{-1}(\operatorname{sing\,supp}u)$. The order of $f^*u$ is the order of the restriction of $u$ to $f(X)$. If $f$ is surjective, then $f^*$ is injective.
\item[(c)] For $u\in\mathcal D'(Y)$, $a\in C^\infty(Y)$ and every submersion $g$ from $Y$ to an open subset of $\mathbb R^l$ we have
\[
\partial_j(f^*u)=\sum_{k=1}^m\partial_jf_k\,f^*(\partial_ku),\quad f^*(au)=(a\circ f)\,f^*u,\quad(g\circ f)^*=f^*g^* .
\]
If $f_1$ and $f_2$ are submersions, then $(f_1\times f_2)^*(u_1\otimes u_2)=f_1^*u_1\otimes f_2^*u_2$.
\item[(d)] Let $f_1,f_2,\dots$ be submersions from $X$ to $Y$ that converge to $f$ in $C^\infty(X)^m$, and let $u_j\to u$ in $\mathcal D'(Y)$. Then $f_j^*u_j\to f^*u$ in $\mathcal D'(X)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By Theorem~\ref{t:fibreintegral}(b) the formula \eqref{e:pullback} defines a distribution. If $u_j\to u$, then $f^*u_j\to f^*u$. The map $f_*:C_c^\infty(X)\to C_c^\infty(Y)$ maps bounded sets to bounded sets. So $f^*$ is continuous for both topologies. By \eqref{e:coarea} $f^*u=u\circ f$ for locally integrable functions. The uniqueness follows from Theorem~\ref{t:testdense}.

(c) For test functions these are the usual rules. Both sides are sequentially continuous functions of $u$. So the rules are true for all distributions, by Theorem~\ref{t:testdense} and, for the tensor product, by Theorem~\ref{t:tensorcontinuity}(b).

(b) If $u=0$ in a neighbourhood of $f(x)$, then $f^*u=0$ in a neighbourhood of $x$. If $f(x)\in\operatorname{supp}u$ and $W$ is a neighbourhood of $x$, then there is $\psi\in C_c^\infty(f(W))$ with $u(\psi)\ne0$. By Theorem~\ref{t:fibreintegral}(c) for the restriction of $f$ to $W$ there is $\varphi\in C_c^\infty(W)$ with $f_*\varphi=\psi$. Hence $(f^*u)(\varphi)\ne0$, and $x\in\operatorname{supp}f^*u$. If $f^*u$ is a smooth function $F$ near $x$, then the derivatives of $F$ along the fibres are $0$ by (c), so in the coordinates of \eqref{e:localfibreintegral} $F(h(y,z))=b(y)$ with a smooth function $b$ near $f(x)$. Then $f^*(u-b)=0$ near $x$, and $u=b$ near $f(x)$. This proves the statement on the singular supports. The order of $f^*u$ is not larger than that of the restriction of $u$ to $f(X)$, by Theorem~\ref{t:fibreintegral}(b), because the functions $f_*\varphi$ belong to $C_c^\infty(f(X))$. Conversely, $u(\psi)=(f^*u)(\chi\cdot(\psi\circ f))$ for $\psi\in C_c^\infty(f(X))$ with the function $\chi$ of Theorem~\ref{t:fibreintegral}(c), and $\|\chi\cdot(\psi\circ f)\|_k\le C\|\psi\|_k$ if the support of $\psi$ is contained in a fixed compact set.

(d) Let $\varphi\in C_c^\infty(X)$. By Theorem~\ref{t:limits}(b) it is enough to show that $f_{j*}\varphi\to f_*\varphi$ in $C_c^\infty(Y)$. The supports of these functions are contained in a compact set. By \eqref{e:fibrederivative} for $f_j$ we have $\partial^\alpha f_{j*}\varphi=f_{j*}\varphi_{j,\alpha}$, where the functions $\varphi_{j,\alpha}$ are bounded in $C_c^\infty(X)$ for every $\alpha$. By \eqref{e:coarea} the integral of $|f_{j*}\varphi_{j,\alpha}|$ is at most the integral of $|\varphi_{j,\alpha}|$. The maximum of a test function $\psi$ on $\mathbb R^m$ is at most the integral of $|\partial_1\cdots\partial_m\psi|$. So the functions $f_{j*}\varphi$ form a bounded set in $C_c^\infty(Y)$, and this set is relatively compact. Since $\int\psi\,f_{j*}\varphi\,dy=\int(\psi\circ f_j)\varphi\,dx$ converges to $\int\psi\,f_*\varphi\,dy$ for all $\psi\in C_c(Y)$, the only possible limit is $f_*\varphi$.
\end{proof}

We also write $u\circ f$ or $u(f(x))$ for $f^*u$. Smooth functions can be composed with all smooth maps. So $u\circ f$ is also defined if $f'(x)$ is surjective for all $x$ with $f(x)\in\operatorname{sing\,supp}u$. If $f$ is only a map of the class $C^{k+1}$ whose derivative is surjective everywhere, then the same proof defines $f^*u$ for all $u$ of order at most $k$, because $J_f$ belongs to $C^k$.

\begin{example}\label{x:pullbacks}\tagat{0K2K}\nobreak 
(1) Let $f$ be a diffeomorphism and $h=f^{-1}$. Then $f_*\varphi=|\det h'|\cdot(\varphi\circ h)$. For example, $\delta_y\circ f=|\det f'(x)|^{-1}\,\delta_x$ with $x=h(y)$. For an invertible matrix $A$ we get $u\circ A(\varphi)=|\det A|^{-1}\,u(\varphi\circ A^{-1})$.

(2) For $f(x,y)=x$ we have $u\circ f=u\otimes1$, and for $f(x,y)=x-y$ the distribution $u(x-y)$ on $\mathbb R^{2n}$ is the kernel of the operator $\varphi\mapsto u*\varphi$. If $\omega\in\mathbb R^n$ is a unit vector, then the \emph{plane wave}\index{plane wave} $u(\langle x,\omega\rangle)$ is constant in all directions that are orthogonal to $\omega$.

(3) Let $f(x)=|x|$ on $\mathbb R^n\setminus\{0\}$. Then $f_*\varphi(r)=r^{n-1}\int_S\varphi(r\omega)\,d\sigma(\omega)$ for $r>0$, where $\sigma$ is the surface measure on the unit sphere $S$. By the chain rule $\Delta(u(|x|))=v(|x|)$ with $v=u''+\frac{n-1}r\,u'$ for all $u\in\mathcal D'((0,\infty))$.
\end{example}

\subsection*{Distributions that are constant on the fibres}

By the chain rule $L(f^*u)=0$ for every vector field $L$ with $Lf_k=0$ for $k=1,\dots,m$. These are the fields that are tangent to the fibres.

\begin{theorem}\label{t:fibreconstant}\tagat{0K2L}\nobreak 
Let $f:X\to Y$ be a surjective submersion whose fibres are connected, and let $w\in\mathcal D'(X)$. If $Lw=0$ for all smooth vector fields $L$ on $X$ with $Lf_k=0$ for $k=1,\dots,m$, then there is exactly one $u\in\mathcal D'(Y)$ with $w=f^*u$.
\end{theorem}

\begin{proof}
Every $x\in X$ has a neighbourhood $W$ with coordinates $(y,z)\in V\times B$ as in \eqref{e:localfibreintegral}. In these coordinates the fields $\partial_{z_i}$ are tangent to the fibres. If we multiply them by cutoffs, we get fields on $X$. So $\partial_{z_i}w=0$ on $W$, and by Proposition~\ref{p:finitefibre}(b) there is exactly one $u_W\in\mathcal D'(V)$ with $w=f^*u_W$ on $W$. For another such set $W'$ with $W\cap W'\ne\varnothing$ we have $f^*u_W=f^*u_{W'}$ on $W\cap W'$, so $u_W=u_{W'}$ on the open set $f(W\cap W')$.

Let $W$ and $W'$ be arbitrary sets of this kind and $y\in f(W)\cap f(W')$. The fibre $f^{-1}(y)$ is a connected manifold. So a path in it leads from a point in $W$ to a point in $W'$, and it is covered by finitely many sets $W=W_0,W_1,\dots,W_r=W'$ such that $W_{i-1}\cap W_i$ contains a point of the fibre. So $u_W=u_{W'}$ in a neighbourhood of $y$. This is true for all $y\in f(W)\cap f(W')$. By Theorem~\ref{t:gluing} there is $u\in\mathcal D'(Y)$ whose restriction to every $f(W)$ is $u_W$. So $w=f^*u$. Since $f$ is surjective, $u$ is unique by Theorem~\ref{t:pullback}(b).
\end{proof}

If the fibres are not connected, this is false. For $f(x)=x^2$ on $\mathbb R\setminus\{0\}$ the function $\operatorname{sgn}x$ is constant on the components of the fibres.

\subsection*{Which maps allow a pull-back of all distributions?}

Now let $f:X\to Y$ be an arbitrary smooth map.

\begin{theorem}\label{t:allpullbacks}\tagat{0K2M}\index{submersion!and pull-back}\nobreak 
Suppose that $u_j\circ f\to0$ in $\mathcal D'(X)$ for every sequence of functions $u_j\in C_c^\infty(Y)$ with $u_j\to0$ in $\mathcal D'(Y)$.
\begin{enumerate}
\item[(a)] For every $\varphi\in C_c^\infty(X)$ there is a function $f_*\varphi\in C_c^\infty(Y)$ with \eqref{e:coarea} for all continuous functions $u$. The formula \eqref{e:pullback} extends the map $u\mapsto u\circ f$ to a continuous map $f^*:\mathcal D'(Y)\to\mathcal D'(X)$.
\item[(b)] The map $f$ is a submersion.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) The formula $T(u)=\int(u\circ f)\varphi\,dx$ defines a measure $T$ on $Y$ with support in $f(\operatorname{supp}\varphi)$. Let $\rho_\eps$ be the functions of Theorem~\ref{t:regularization}. For $y\in Y$, $y_j\to y$, $\eps_j\to0$ and a multi-index $\alpha$ the functions $v_j(y')=(\partial^\alpha\rho_{\eps_j})(y_j-y')$ converge in $\mathcal D'(Y)$, and the limit depends only on $y$. So for two such sequences the differences converge to $0$. By the hypothesis the numbers $T(v_j)=\partial^\alpha(T*\rho_{\eps_j})(y_j)$ have a limit $T_\alpha(y)$ that does not depend on the sequences. It follows that $\partial^\alpha(T*\rho_\eps)\to T_\alpha$ uniformly on compact subsets of $Y$, and the functions $T_\alpha$ are continuous. Therefore $T$ is a smooth function. This is $f_*\varphi$. By the closed graph theorem $f_*:C_c^\infty(K)\to C_c^\infty(f(K))$ is continuous for every compact set $K\subset X$. So \eqref{e:pullback} defines a distribution, and the map $f^*$ is continuous.

(b) Suppose that $f'(x_0)$ is not surjective. Let $\eta$ be a unit vector that is orthogonal to the range of $f'(x_0)$, and let $g=\langle\eta,f\rangle$. Then $\nabla g(x_0)=0$. By (a) $\int e^{i\tau g}\varphi\,dx=\int e^{i\tau\langle\eta,y\rangle}f_*\varphi(y)\,dy$ is rapidly decreasing for $\tau\to\infty$, for every $\varphi\in C_c^\infty(X)$. This contradicts Theorem~\ref{t:criticalphase}.
\end{proof}

\begin{theorem}\label{t:criticalphase}\tagat{0K2N}\index{oscillating integral}\nobreak 
Let $X\subseteq\mathbb R^n$ be open, let $g\in C^\infty(X)$ be real, let $\nabla g(x_0)=0$, and let $N>n$. In every neighbourhood of $x_0$ there is a test function $\varphi$ such that $\tau^N\int e^{i\tau g}\varphi\,dx$ is not bounded for $\tau\to\infty$.
\end{theorem}

\begin{proof}
We may assume that $x_0=0$, $g(0)=0$ and $\delta=N-n\le1$. Suppose that there is a closed ball $K\subset X$ with the centre $0$ such that the numbers $\tau^N\int e^{i\tau g}\varphi\,dx$, $\tau\ge1$, are bounded for every $\varphi\in C_c^\infty(K)$. By the theorem of Banach and Steinhaus there are $s$ and $C$ such that their absolute values are at most $C\|\varphi\|_s$ for all $\varphi\in C_c^\infty(K)$. We derive a contradiction. In the proof $C$ and $c>0$ are numbers that do not depend on $\tau$; they may change from line to line. For $w,w'\in\mathbb C^n$ let $\langle w,w'\rangle=\sum w_jw_j'$.

\emph{Polynomials.} Let $B$ be the open unit ball in $\mathbb R^n$ and $r=\tau^{-\delta/(4n+4s)}$. We apply the estimate to $\varphi(x)=\psi(x/r)$ with $\psi\in C_c^\infty(B)$. Let $P$ be the Taylor polynomial of degree $l$ of the function $x\mapsto g(rx)$ at $0$. Its coefficients are bounded for $\tau\ge1$, and $|g(rx)-P(x)|\le Cr^{l+1}$ for $x\in B$ and large $\tau$. We choose $l$ so large that $\tau r^{l+1}\le\tau^{-N}$. Then
\begin{equation}\label{e:criticalbound}
\Bigl|\int e^{i\tau P}\psi\,dx\Bigr|\le C\,\tau^{-n-3\delta/4}\,\|\psi\|_s\qquad(\psi\in C_c^\infty(B),\ \tau\text{ large}) .
\end{equation}

\emph{A chain in $\mathbb C^n$.} Let $\lambda=\tau^{\delta/(2s+2)}$, $p(w)=P(w)+i\lambda\tau^{-1}\langle w,w\rangle$ and $H=\operatorname{Im}p$. The polynomial $P$ is real on $\mathbb R^n$. So $H(x)=\lambda|x|^2/\tau$ for $x\in\mathbb R^n$. Let $D$ be the closed unit ball in $\mathbb C^n$, $R=D\cap\mathbb R^n$ and $A=\{w\in D:H(w)\ge1/\tau\}$. The boundary of $R$ is contained in $A$. No multiple $kR$, $k\ne0$, is homologous to $0$ relative to $A$. For otherwise there is a chain $R'$ in $A$ such that $kR-R'$ is the boundary of a chain in $D$. The form $e^{iTp}\,dw_1\wedge\dots\wedge dw_n$ is holomorphic of the highest degree, so it is closed, and by Stokes' theorem its integral over $kR$ is its integral over $R'$. This is $O(e^{-T/\tau})$ for $T\to\infty$ and fixed $\tau$. But if we substitute $x=T^{-1/2}y$, then we get by dominated convergence
\[
T^{n/2}\int_Re^{iTp(x)}dx\;\to\;\int_{\mathbb R^n}e^{i\langle p''(0)y,y\rangle/2}\,dy\ne0\qquad(T\to\infty),
\]
because $|e^{iTp(x)}|=e^{-\lambda|y|^2/\tau}$. The limit is not $0$ by Theorem~\ref{t:gaussians}, since the real part of $-ip''(0)$ is the matrix $2\lambda/\tau$. The pair $(D,A)$ can be triangulated, because both sets are semialgebraic. So the group $H_n(D,A)$ is finitely generated, and there is a homomorphism from it to $\mathbb Z$ that is not $0$ on the class of $R$. Since $D$ is contractible, $H_n(D,A)$ is the reduced homology group of $A$ of degree $n-1$. By the duality theorem of Alexander and Lefschetz \cite[p.~255]{Hat02} the homomorphism is given by the intersection numbers with an $n$-dimensional cycle in $\mathbb C^n\setminus A$. The part of this cycle in $D$ is a chain $\Gamma$ in $D\setminus A$ with boundary in $\partial D$ whose intersection number with $R$ is an integer $q\ne0$.

\emph{The volume of the chain.} The sets $R$, $A$ and $\partial D$ are semialgebraic, and they depend semialgebraically on the coefficients of $P$, on $\lambda/\tau$ and on $1/\tau$. These parameters are bounded. By Hardt's theorem (\cite{Har80}; see \cite[Theorem~4.1]{Cos02}) the space of the parameters is a finite union of semialgebraic sets $\Lambda_i$ with the following property. If $\kappa_0,\kappa\in\Lambda_i$, then there is a homeomorphism of $D$ that maps $R$, $A$ and $\partial D$ for the parameter $\kappa_0$ onto these sets for $\kappa$, and it depends semialgebraically on $\kappa$. So for every $\Lambda_i$ we choose a semialgebraic chain $\Gamma$ for only one of the values of $\tau$ that lead to $\Lambda_i$, and for the other ones we take its images. The number $|q|$ does not change. Then the volumes of $\Gamma$ and of $\partial\Gamma$ are at most $C$. For at every regular point of a $d$-dimensional set in $\mathbb R^{2n}$ one of the projections to $d$ of the $2n$ coordinates has a Jacobian that is at least $c$, and in a semialgebraic family the number of points in the finite fibres of these projections is bounded, again by Hardt's theorem.

Now we replace $\Gamma$ by $\Gamma+z$ with a small $z\in\mathbb C^n$. By Sard's theorem we can choose $z$ such that $\Gamma$ intersects $\mathbb R^n$ transversally in finitely many regular points $x$. We still have $H<1/\tau$ on $\Gamma$, so these points satisfy $\lambda|x|^2<1$, and we may assume that $|w|\ge\frac78$ on $\partial\Gamma$. If $w=x+iy\in\Gamma$, $|x|\ge\frac12$ and $|y|\le\frac14$, then $\operatorname{Im}P(w)<(1-\lambda|x|^2+\lambda|y|^2)/\tau<-1/\tau$ for large $\tau$. Since $|\operatorname{Im}P(w)|\le C|y|$, it follows that
\begin{equation}\label{e:chaindistance}
|\operatorname{Im}w|\ge c/\tau\qquad(w\in\Gamma,\ |\operatorname{Re}w|\ge\tfrac12) .
\end{equation}

\emph{The kernel.} For $x\in\mathbb R^n$ and $w\in\Gamma$ let $v=x-w$ and $a=\int_0^1\nabla p(w+\theta v)\,d\theta$, so that $p(x)-p(w)=\langle v,a\rangle$. Let $E=e^{i\tau\langle v,a\rangle}$. On $\mathbb R^n\times\Gamma$ the form $\omega=dv_1\wedge da_1\wedge\dots\wedge dv_n\wedge da_n$ is, up to the sign, $\det\bigl(\int_0^1p''(w+\theta v)\,d\theta\bigr)\,dx_1\wedge\dots\wedge dx_n\wedge dw_1\wedge\dots\wedge dw_n$. Let $b=\bar v/|v|^2$ for $v\ne0$. Then $\langle v,b\rangle=1$. The form $e^{i\tau\langle v,a\rangle}\,dv_1\wedge da_1\wedge\dots\wedge dv_n\wedge da_n$ on $\mathbb C^{2n}$ is closed. So its pull-back under $(x,w,\mu)\mapsto(v,a+i\mu b)$ is closed too, and it contains the factor $E\,e^{-\tau\mu}$. We integrate it with respect to $\mu$ from $0$ to $\infty$. This gives on the set $v\ne0$
\begin{gather*}
E\,\omega=d(E\beta),\\
\beta=\sum_{k=0}^{n-1}\frac{c_k}{\tau^{k+1}}\,\sum_jb_j\,dv_j\wedge\Bigl(\sum_jdv_j\wedge db_j\Bigr)^k\wedge\Bigl(\sum_jdv_j\wedge da_j\Bigr)^{n-1-k}
\end{gather*}
with numbers $c_k$, where $|c_{n-1}|=1$. The coefficients of the term with $k$ are $O(|v|^{-2k-1})$. The term with $k=n-1$ depends only on $v$; up to a constant it is the kernel of Bochner and Martinelli. So for $\eps\to0$ the integral of $E\beta$ over the sphere $|v|=\eps$ in $\mathbb C^n$ converges to a number with the absolute value $(2\pi/\tau)^n$.

\emph{The contradiction.} Let $\chi\in C_c^\infty(B)$ be $1$ for $|x|\le\frac34$, and let $\vartheta\in C_c^\infty(\mathbb C^n)$ be $1$ for $|v|\le\frac18$ and $0$ for $|v|\ge\frac14$. We integrate the form $d(\chi(x)\,\vartheta(v)E\beta)$ over $\mathbb R^n\times\Gamma$ without small neighbourhoods of the points with $v=0$. These are the pairs $(x,x)$ with $x\in\Gamma\cap\mathbb R^n$. There $\chi\vartheta=1$, and $(x,w)\mapsto v$ is a diffeomorphism near them. So Stokes' theorem, which is true for semialgebraic chains \cite[Theorem~II.B.2.1]{Her66}, gives
\[
\Bigl(\frac{2\pi}\tau\Bigr)^n|q|\le\Bigl|\int\limits_{\mathbb R^n\times\Gamma}\chi\vartheta E\,\omega\Bigr|+\Bigl|\int\limits_{\mathbb R^n\times\Gamma}E\,d(\chi\vartheta)\wedge\beta\Bigr|+\Bigl|\int\limits_{\mathbb R^n\times\partial\Gamma}\chi\vartheta E\beta\Bigr| .
\]
We have $|E|=e^{\tau H(w)-\lambda|x|^2}\le e^{1-\lambda|x|^2}$. In the terms with $d\chi$ and in the last integral $|x|\ge\frac12$ and $|\operatorname{Re}w|\ge\frac12$, so by \eqref{e:chaindistance} $|v|\ge c/\tau$, and these terms are $O(e^{-\lambda/4}\tau^{2n})$. In the first integral and in the term with $d\vartheta$ the function that is integrated with respect to $x$ for fixed $w$ is the product of $e^{i\tau P(x)}$ and a function $\psi\in C_c^\infty(B)$. We have $\|\psi\|_s\le C\lambda^{s/2}$, because $|v|\ge\frac18$ on the support of $d\vartheta$, and the only factor in $\psi$ whose derivatives are not bounded is $e^{-\lambda|x|^2}$. So by \eqref{e:criticalbound} these terms are $O(\lambda^{s/2}\tau^{-n-3\delta/4})=O(\tau^{-n-\delta/2})$. For large $\tau$ this is a contradiction.
\end{proof}

\begin{proposition}\label{p:criticalexponent}\tagat{0K2O}\nobreak 
In the following cases Theorem~\ref{t:criticalphase} is true for all $N>\frac n2$.
\begin{enumerate}
\item[(a)] The function $g$ has a local minimum or a local maximum at $x_0$.
\item[(b)] The dimension $n$ is $1$ or $2$.
\item[(c)] The point $x_0$ is an isolated zero of $\nabla g$, and the index of $\nabla g$ at $x_0$ is not~$0$.
\item[(d)] The rank of the matrix $g''(x_0)$ is at least $n-2$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $x_0=0$ and $g(0)=0$, and let $K\subset X$ be a closed ball with the centre $0$ such that $I_\varphi(\tau)=\int e^{i\tau g}\varphi\,dx$ is $O(\tau^{-N})$ for $\tau\to\infty$, for every $\varphi\in C_c^\infty(K)$. We show that $N\le\frac n2$. If $\varphi$ is real, then $I_\varphi(-\tau)$ is the complex conjugate of $I_\varphi(\tau)$, and so $|I_\varphi(\tau)|\le C|\tau|^{-N}$ for all real $\tau\ne0$.

(a) We prove that $N\le\frac n2$ if $g$ has a local extremum at some point $x_1$ in the interior of $K$. We may assume that it is a minimum and that $g(x_1)=0$. Let $\varphi\in C_c^\infty(K)$, $\varphi\ge0$, with $\varphi=1$ near $x_1$ and $g\ge0$ on $\operatorname{supp}\varphi$. There is a real function $\chi\in C_c^\infty(\mathbb R)$ with $\chi\ge0$ on $[0,\infty)$, $\chi\ge1$ on $[0,1]$ and $\int t^j\chi(t)\,dt=0$ for all integers $j$ with $0\le j\le N$, because $\chi$ is arbitrary on $(-\infty,0)$. So $\hat\chi(s)=O(|s|^N)$ for $s\to0$, and by Fourier's inversion formula
\[
\int\chi(g/\eps)\,\varphi\,dx=\frac1{2\pi}\int\hat\chi(s)\,I_\varphi(s/\eps)\,ds=O(\eps^N)\qquad(\eps\to0) .
\]
Near $x_1$ we have $0\le g\le C|x-x_1|^2$. So the left-hand side is at least a constant times $\eps^{n/2}$, and hence $N\le\frac n2$.

(b) Let $\varphi\in C_c^\infty(K)$, $\varphi\ge0$, with $\varphi=1$ for $|x|\le r_0$, $r_0>0$. Let $n=1$, and suppose that $N>\frac12$. Then the image of the measure $\varphi\,dx$ under $g$ has a Fourier transform in $L^2$. So it is a function $h\in L^2(\mathbb R)$. By Sard's theorem $g$ maps the set $Z=\{g'=0\}$ onto a set of measure $0$. Therefore the integral of $\varphi$ over $Z$ is $0$. For almost all other points $x$ with $|x|<r_0$ we have $h(g(x))\ge1/|g'(x)|$. So $\int h^2dt=\int h(g(x))\,\varphi(x)\,dx$ is at least the integral of $1/|g'(x)|$ over $|x|<r_0$. This integral is infinite, because $|g'(x)|\le C|x|$.

Let $n=2$, and suppose that $N>1$. Then the image of the measure $\varphi\,dx$ under $g$ has an integrable Fourier transform. So it is a continuous function $h$. By (a) $g$ has no local extremum in the interior of $K$. Hence for $0<r\le r_0$ the minimum of $g$ on the disc $|x|\le r$ is attained only on the circle $|x|=r$, and it is negative because $g(0)=0$. In the same way we see that $g$ has positive values on this circle. Let $0<r_1<r_0$. There is a number $\eps>0$ such that $g$ takes every value $t$ with $|t|<\eps$ on each of the circles $|x|=r$, $r_1\le r\le r_0$. By Sard's theorem almost all of these $t$ are not critical values, and then by Theorem~\ref{t:fibreintegral} $h(t)$ is the integral of $\varphi/|\nabla g|$ over the curves $g=t$. These curves meet all circles, and $|\nabla g|\le C|x|$. So
\[
h(t)\ge\frac1C\int_{r_1}^{r_0}\frac{dr}r=\frac1C\log\frac{r_0}{r_1} .
\]
Since $h$ is continuous, this is true for $t=0$ too, for every $r_1>0$. This is impossible.

(c) We may assume that $\nabla g\ne0$ on $K\setminus\{0\}$. Let $d$ be the index, that is, the degree of the map $\nabla g/|\nabla g|$ from $\partial K$ to the unit sphere. For $x$ and $y$ in the interior $K^\circ$ of $K$ let $v=x-y$ and $a=\int_0^1\nabla g(y+\theta v)\,d\theta$, so that $g(x)-g(y)=\langle v,a\rangle$. Let $J$ be the Jacobian determinant of the map $(x,y)\mapsto(v,a)$. If $\rho>0$ is small, then the points with $|v|\le\rho$ and $|a|\le\rho$ form a compact subset of $K^\circ\times K^\circ$, because $\nabla g\ne0$ on $\partial K$. So the map is proper over the set $W$ where $|v|<\rho$ and $|a|<\rho$. Its degree there is $d$. For if $a$ is a small regular value of $\nabla g$, then $(0,a)$ is the image of the points $(y,y)$ with $\nabla g(y)=a$, and at these points $J=\det g''(y)$. Let $\zeta\in C_c^\infty(W)$ with $\zeta(0,0)=1$. Then
\begin{align*}
\iint e^{i\tau(g(x)-g(y))}\,\zeta(v,a)\,J\,dx\,dy&=d\iint e^{i\tau\langle v,a\rangle}\,\zeta(v,a)\,dv\,da\\
&=d\,(2\pi/\tau)^n\,\bigl(1+O(\tau^{-1})\bigr) .
\end{align*}
On the other hand, $\zeta(v,a)\,J$ is a test function on $K^\circ\times K^\circ$. By Theorem~\ref{t:productexpansion}(b) it is a sum $\sum\lambda_j\,\varphi_j(x)\,\psi_j(y)$ with $\sum|\lambda_j|<\infty$ and with functions $\varphi_j$, $\psi_j$ in a bounded subset of $C_c^\infty(K)$. By the theorem of Banach and Steinhaus the integrals of these functions are at most $C\tau^{-N}$ with the same $C$. So the left-hand side is $O(\tau^{-2N})$, and $2N\le n$.

(d) Let $\rho$ be the rank. There are local coordinates $(y,z)\in\mathbb R^\rho\times\mathbb R^{n-\rho}$ near the point $0$ in which $g=\frac12\langle By,y\rangle+h(z)$ with an invertible matrix $B$ and $\nabla h(0)=0$. This is Morse's lemma with parameters \cite[Lemma~C.6.1]{HorIII}. We take functions $\varphi$ with $\varphi\,dx=\varphi_1(y)\,\varphi_2(z)\,dy\,dz$ and $\varphi_1(0)\ne0$. Then $I_\varphi$ is the product of two integrals. The first one, $\int e^{i\tau\langle By,y\rangle/2}\varphi_1\,dy$, is $\tau^{-\rho/2}$ times a function with a limit $\ne0$. So $\int e^{i\tau h}\varphi_2\,dz=O(\tau^{\rho/2-N})$ for all test functions $\varphi_2$ with support near $0$, and (b) for the function $h$ gives $N-\frac\rho2\le\frac{n-\rho}2$. If $\rho=n$, then there is no variable $z$, and $N\le\frac n2$ is clear.
\end{proof}

At a nondegenerate critical point the integrals are $O(\tau^{-n/2})$. So the condition $N>\frac n2$ cannot be weakened. If we use Theorem~\ref{t:criticalphase} for the function $h$ in the proof of (d), then we see that every $N>n-\frac\rho2$ is allowed, where $\rho$ is the rank of $g''(x_0)$. Proposition~\ref{p:isolatedcritical} says that every $N>\frac n2$ is allowed if $g$ is real analytic, or if $|\nabla g(x)|\ge c\,|x-x_0|^L$ near $x_0$ with some numbers $c>0$ and $L$. In fact this is true for all smooth functions $g$, and there is even a $\varphi$ for which $\tau^{n/2}\int e^{i\tau g}\varphi\,dx$ does not converge to $0$ \cite{ClaOsc26}. The proof of this is longer.

Theorem~\ref{t:criticalphase} also shows that $f$ is a submersion if all functions $f_*\varphi$ have continuous derivatives of order $n+1$. By the result just mentioned the order $k$ is enough if $k\ge\frac n2$. For $m=n$ there is an elementary proof of Theorem~\ref{t:allpullbacks}(b). Let $l=\operatorname{rank}f'(x_0)$. In the $l$ directions of the range of $f'(x_0)$ we have $f(x)-f(x_0)=O(|x-x_0|)$, and in the $m-l$ directions that are orthogonal to it $f(x)-f(x_0)=O(|x-x_0|^2)$. So the ball $|x-x_0|<r$ is mapped into a set $A_r$ with the measure $|A_r|\le Cr^{2m-l}$. Let $\varphi\ge0$ be a test function with $\varphi=1$ near $x_0$. The function $f_*\varphi$ is bounded, and its integral over $A_r$ is at least a constant times $r^n$. For $r\to0$ we get $n\ge2m-l$, and for $m=n$ this means that $l=m$.

The simplest example is $f(x)=x^3$ on $\mathbb R$. The functions $u_j(y)=j^{1/3}\rho(jy)$ with $\rho\in C_c^\infty(\mathbb R)$, $\rho\ge0$, $\rho(0)>0$, converge to $0$ in $\mathcal D'(\mathbb R)$, but $u_j(x^3)$ converges to $\int\rho(x^3)\,dx\cdot\delta$. In \hyperref[s:deltamaps]{Section~8.2} we shall see which distributions can be pulled back near a critical point.

\subsection*{Push-forward}

Let $f:X\to Y$ be a smooth map, and let $F\subseteq X$ be a closed set such that $F\cap f^{-1}(L)$ is compact for every compact set $L\subset Y$. We say that $f$ is \emph{proper on}\index{proper map} $F$. Let $u\in\mathcal D'(X)$ with $\operatorname{supp}u\subseteq F$. For $\psi\in C_c^\infty(Y)$ the number $u(\psi\circ f)$ is defined by Theorem~\ref{t:pairing}, and
\[
(f_*u)(\psi)=u(\psi\circ f)
\]
is called the \emph{push-forward}\index{push-forward} of $u$ under $f$. If $u$ is a function $\varphi\in C_c(X)$ and $f$ is a submersion, then this agrees with \eqref{e:fibreintegral}, by \eqref{e:coarea}.

\begin{theorem}\label{t:pushforward}\tagat{0K2P}\nobreak 
Let $f$ be proper on $F$ and $u\in\mathcal D'(X)$ with $\operatorname{supp}u\subseteq F$.
\begin{enumerate}
\item[(a)] $f_*u$ is a distribution on $Y$ with $\operatorname{supp}f_*u\subseteq f(\operatorname{supp}u)$. If the order of $u$ is at most $k$, then the same is true for $f_*u$. If $u_j\to u$ in $\mathcal D'(X)$ and the supports of all $u_j$ are contained in $F$, then $f_*u_j\to f_*u$.
\item[(b)] For $a\in C^\infty(Y)$ we have $f_*((a\circ f)u)=a\,f_*u$. If $L$ and $M$ are vector fields as in Theorem~\ref{t:fibreintegral}(d), then $f_*({}^tLu)={}^tMf_*u$. If $g:Y\to Z$ is another smooth map and $g\circ f$ is proper on $F$, then $(g\circ f)_*u=g_*f_*u$.
\item[(c)] Let $f$ be a submersion. If $\varphi\in C^\infty(X)$ with $\operatorname{supp}\varphi\subseteq F$, then $f_*\varphi\in C^\infty(Y)$ and $f_*(\varphi\,f^*v)=(f_*\varphi)\,v$ for all $v\in\mathcal D'(Y)$. The singular support of $f_*u$ is contained in $f(\operatorname{sing\,supp}u)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) For a compact set $L\subset Y$ let $\chi\in C_c^\infty(X)$ be $1$ in a neighbourhood of $F\cap f^{-1}(L)$. Then $(f_*u)(\psi)=u(\chi\cdot(\psi\circ f))$ for $\psi\in C_c^\infty(L)$, and $\|\chi\cdot(\psi\circ f)\|_k\le C\|\psi\|_k$. This proves the statements on the order and on limits. The set $f(\operatorname{supp}u)$ is closed, because $f$ is proper on $\operatorname{supp}u$. If $\operatorname{supp}\psi$ does not meet it, then $\psi\circ f=0$ near $\operatorname{supp}u$.

(b) The first two formulas follow from the definition, since $\psi\circ f$ is multiplied by $a\circ f$ and $L(\psi\circ f)=(M\psi)\circ f$. If $L'\subset Z$ is compact, then $f(F)\cap g^{-1}(L')$ is the image of $F\cap(g\circ f)^{-1}(L')$. So $g$ is proper on $f(F)$, and the last formula is $u((\psi\circ g)\circ f)=u(\psi\circ(g\circ f))$.

(c) For $\psi\in C_c^\infty(Y)$ and $\chi$ as in (a) we have $(\varphi\,f^*v)(\chi\cdot(\psi\circ f))=v(f_*(\chi\varphi\cdot(\psi\circ f)))=v(\psi\,f_*(\chi\varphi))$, and near $\operatorname{supp}\psi$ the function $f_*(\chi\varphi)$ is $f_*\varphi$. If $y\in Y$ does not belong to the closed set $f(\operatorname{sing\,supp}u)$, then $u$ is a smooth function on $f^{-1}(V)$ for a neighbourhood $V$ of $y$. So $f_*u$ is smooth in $V$.
\end{proof}

\begin{example}\label{x:pushforward}\tagat{0K2Q}\nobreak 
(1) For $f(x,y)=x+y$ on $\mathbb R^{2n}$ the push-forward of $u\otimes v$ is the convolution $u*v$, if $f$ is proper on $\operatorname{supp}u\times\operatorname{supp}v$. If $K$ and $K'$ are smooth kernels, then the kernel of the product of the operators in \hyperref[s:kerneloperators]{Section~4.5} is the push-forward of $K(x,y)K'(y,z)$ under $(x,y,z)\mapsto(x,z)$.

(2) Let $f(x)=x^2$ on $\mathbb R$. For $\varphi\in C_c^\infty(\mathbb R)$ the push-forward is the function $\frac1{2\sqrt t}\bigl(\varphi(\sqrt t)+\varphi(-\sqrt t)\bigr)$ for $t>0$ and $0$ for $t<0$. It is integrable, but it is not bounded if $\varphi(0)\ne0$. So $u_j(x^2)$ has no limit that is the same for all sequences with $u_j\to\delta$. For if $u_j(t)=j\rho(jt)$ with a test function $\rho$ and $\int\rho\,dt=1$, then $u_j(x^2)=0$ for all $j$ if $\operatorname{supp}\rho\subset(-1,0)$, and $u_j(x^2)(\varphi)\to\infty$ if $\rho\ge0$, $\rho(0)>0$ and $\varphi(0)>0$. From $\psi(x^2)=\psi(0)+\psi'(0)x^2+\cdots$ we get $f_*\delta'=0$ and $f_*\delta''=-2\delta'$.

(3) Let $n\ge2$ and $f(x)=|x|^2$ on $\mathbb R^n$. This map is proper. A distribution $u$ on $\mathbb R^n$ that is invariant under rotations is determined by $f_*u$. For $\varphi\in C_c^\infty(\mathbb R^n)$ let $\tilde\varphi$ be the mean value of $\varphi\circ T$ over the group of all rotations $T$. Then $u(\varphi)=u(\tilde\varphi)$. We have $\tilde\varphi(x)=b(|x|)$ with an even function $b\in C_c^\infty(\mathbb R)$. There is a function $a\in C^\infty([0,\infty))$ with $b(r)=a(r^2)$. For $a'(t)=b_1(\sqrt t)$, where $b_1(r)=b'(r)/(2r)=\frac12\int_0^1b''(sr)\,ds$ is again smooth and even, and we can repeat this. We extend $a$ to a test function on $\mathbb R$ by Theorem~\ref{t:borel}. Then $u(\varphi)=(f_*u)(a)$. In this way the rotation invariant distributions on $\mathbb R^n$ correspond to the distributions on $\mathbb R$ with support in $[0,\infty)$. For if $w$ is such a distribution, then $w(a)$ depends only on the values of $a$ on $[0,\infty)$, by Theorem~\ref{t:vanishing}, and $u(\varphi)=w(a)$ defines an invariant linear form with $f_*u=w$. It is a distribution by Theorem~\ref{t:limits}(a). For let $\rho_\eps$ be the functions of Theorem~\ref{t:regularization} on $\mathbb R$ with $\operatorname{supp}\rho\subset(0,1)$. The smooth functions $w_\eps=w*\rho_\eps$ vanish on $(-\infty,0)$, and $\int w_\eps a\,dt$ converges to $w(a)$ for $\eps\to0$. With the area $\sigma(S)$ of the unit sphere we have $\int w_\eps a\,dt=\frac2{\sigma(S)}\int w_\eps(|x|^2)\,|x|^{2-n}\,\varphi(x)\,dx$.
\end{example}

\subsection*{Notes}

Theorem~\ref{t:pullback} is in \cite[Theorem~6.1.2]{HorI}, with a local definition of $f^*$. There it is also proved that under the hypothesis of Theorem~\ref{t:allpullbacks} the map $f$ is open and $f'(x)$ is surjective for all $x$ in a dense open set \cite[Theorem~6.1.1 and p.~134]{HorI}. For smooth maps and functions we do not know a source for Theorem~\ref{t:allpullbacks}(b), for Theorem~\ref{t:criticalphase} and for Proposition~\ref{p:criticalexponent}. For real analytic functions $g$ part (b) of this proposition is in \cite[p.~195]{AGV88}. Palamodov conjectured that at a critical point of a real analytic function $g$ that is not constant the integrals in Theorem~\ref{t:criticalphase} are not all rapidly decreasing \cite[p.~235]{Pal86}, and Jeddi proved this \cite{Jed02}. For real analytic maps Theorem~\ref{t:allpullbacks}(b) follows from it. (We know the paper of Jeddi only from its abstract and from \cite{Bar03}.) For isolated critical points of analytic functions Barlet \cite{Bar03} described all terms in the expansions of the integrals by a cycle that belongs to $\mathbb R^n$. The proof of Theorem~\ref{t:criticalphase} compares the integral over $\mathbb R^n$ with an integral of $e^{-i\tau p}$ over a cycle that is dual to $\mathbb R^n$, as in Riemann's bilinear relations for periods. For analytic functions $g$ with a critical point that is isolated in the complex domain, Malgrange studied the integrals over such cycles \cite[Section~7]{Mal74}, and Pham proved a bilinear relation for them \cite[p.~37]{Pha85}. In this case Theorem~\ref{t:criticalphase} can be derived from their results. The formula \eqref{e:coarea} with \eqref{e:fibreintegral} is the coarea formula of Federer \cite{Fed59} for smooth maps; we return to it in \hyperref[s:deltamaps]{Section~8.2}.

\section{Delta functions of a map}\label{s:deltamaps}

Let $X\subseteq\mathbb R^n$ be open. By \hyperref[s:pullback]{Section~8.1} the distribution $\delta(f)=\delta\circ f$ is defined for a smooth map $f:X\to\mathbb R^m$ if $f'(x)$ is surjective at all zeros $x$ of $f$. In this section we describe this distribution and its derivatives as integrals over the zero set. We calculate the products of such distributions for transversal surfaces, and the limits of functions like $(g+i\eps)^{-1}$ for $\eps\to0$. At the end we ask what is left of these results if $g$ has a nondegenerate critical point.

\subsection*{Level sets}

As in \hyperref[s:pullback]{Section~8.1} let $J_f=(\det f'\,{}^t\!f')^{1/2}$, and let $\sigma_y$ be the surface measure of $f^{-1}(y)$, where it is a manifold of dimension $n-m$.

\begin{theorem}\label{t:levelsets}\tagat{01DB}\index{delta function of a map}\nobreak 
Let $f:X\to\mathbb R^m$ be a smooth map.
\begin{enumerate}
\item[(a)] Let $y\in\mathbb R^m$, and let $f'(x)$ be surjective for all $x\in f^{-1}(y)$. Then $\delta(f-y)=\delta_y\circ f$ is the measure
\begin{equation}\label{e:deltameasure}
\delta(f-y)(\varphi)=\int_{f^{-1}(y)}\frac\varphi{J_f}\,d\sigma_y .
\end{equation}
\item[(b)] Let $f'(x)$ be surjective for all $x\in f^{-1}(0)$, and let $a(x)$ be an invertible real $m\times m$-matrix that is a smooth function of $x\in X$. Then $\delta(af)=|\det a|^{-1}\,\delta(f)$.
\item[(c)] Let $m\le n$. For almost all $y\in\mathbb R^m$ the condition in (a) is satisfied, and for all measurable functions $\varphi\ge0$ on $X$ we have
\begin{equation}\label{e:generalcoarea}
\int_X\varphi\,J_f\,dx=\int_{\mathbb R^m}\Bigl(\int_{f^{-1}(y)}\varphi\,d\sigma_y\Bigr)dy .
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(a) $f$ is a submersion in a neighbourhood of $f^{-1}(y)$, and $\delta(f-y)(\varphi)=f_*\varphi(y)$. So this is the definition of $f_*\varphi$ in Theorem~\ref{t:fibreintegral}. (b) The two maps have the same zeros, and at these points $(af)'=af'$. So $J_{af}=|\det a|\,J_f$ there.

(c) The first statement is Sard's theorem. Let $X_0$ be the open set where $J_f>0$. On $X_0$ the map $f$ is a submersion, and for $\varphi\in C_c(X_0)$ the formula \eqref{e:generalcoarea} is Theorem~\ref{t:fibreintegral}(a) for the function $\varphi J_f$. So it is true for all measurable functions $\varphi\ge0$ on $X_0$. For a function that vanishes on $X_0$ both sides are $0$, because $f^{-1}(y)\subseteq X_0$ for almost all $y$.
\end{proof}

The formula \eqref{e:generalcoarea} is the \emph{coarea formula}\index{coarea formula}. For $m=1$ and $\varphi=1$ it says that the integral of $|\nabla f|$ is the integral of the areas of the level sets; compare Theorem~\ref{t:coarea}.

If $f$ is a submersion, then $y\mapsto\delta(f-y)$ is a $C^\infty$ family of distributions, because the functions $f_*\varphi$ are smooth. For the derivatives we get
\begin{equation}\label{e:levelderivative}
\bigl(\partial^\alpha\delta\bigr)(f-y)=(-1)^{|\alpha|}\,\partial_y^\alpha\,\delta(f-y) .
\end{equation}

\begin{example}\label{x:deltafunctions}\tagat{0K2R}\nobreak 
(1) For $m=n$ we have $\delta(f)=\sum_x|\det f'(x)|^{-1}\,\delta_x$, where $x$ runs through the zeros of $f$. For example, $\delta(\sin x)=\sum_{k\in\mathbb Z}\delta_{\pi k}$ and $\delta(x^2-a^2)=(\delta_a+\delta_{-a})/(2a)$ for $a>0$ on $\mathbb R$.

(2) Let $\sigma$ be the surface measure on the unit sphere $S$ and $\sigma_a$ the surface measure on $|x|=a$. For $a>0$ we have $\delta(|x|^2-a^2)=\frac1{2a}\,\sigma_a$, and by \eqref{e:levelderivative}
\[
\delta^{(k)}(|x|^2-a^2)(\varphi)=\Bigl(-\frac d{dt}\Bigr)^k\Bigl(\frac{t^{n/2-1}}2\int_S\varphi(\sqrt t\,\omega)\,d\sigma(\omega)\Bigr)\Big|_{t=a^2} .
\]
Let $\nu=\frac n2-1$ and $\varrho=|\xi|$. By Proposition~\ref{p:spacetable}(5) the Fourier transform of $\delta(|x|^2-a^2)$ is $\frac12(2\pi)^{n/2}(a/\varrho)^\nu J_\nu(a\varrho)$. The derivative of $(a/\varrho)^\nu J_\nu(a\varrho)$ with respect to $a^2$ is $\frac12(a/\varrho)^{\nu-1}J_{\nu-1}(a\varrho)$. So $\delta^{(k)}(|x|^2-a^2)$ has the Fourier transform
\[
(-1)^k\,2^{-k-1}\,(2\pi)^{n/2}\,(a/\varrho)^{\nu-k}\,J_{\nu-k}(a\varrho) .
\]
For $n=3$ and $k=0,1,2$ this is $\frac{2\pi}\varrho\sin a\varrho$, $-\frac\pi a\cos a\varrho$ and $-\frac\pi{2a^3}(\cos a\varrho+a\varrho\sin a\varrho)$.

(3) Let $(t,x)$ be the variables in $\mathbb R\times\mathbb R^n$ and $c>0$. If we use $x$ as a parameter on the two parts of the hyperboloid $t^2=|x|^2+c^2$, then we get with $\omega(x)=(|x|^2+c^2)^{1/2}$
\[
\delta(t^2-|x|^2-c^2)(\varphi)=\int\frac{\varphi(\omega(x),x)+\varphi(-\omega(x),x)}{2\,\omega(x)}\,dx .
\]
This measure is invariant under all Lorentz transformations, because the function $t^2-|x|^2$ is invariant and the determinant of these transformations is $\pm1$.

(4) If $h:\mathbb R^p\to\mathbb R^q$ is smooth, then $\delta(y-h(x))$ is the measure $\varphi\mapsto\int\varphi(x,h(x))\,dx$ on the graph of $h$.
\end{example}

\subsection*{Layers on a hypersurface}

Let $g:X\to\mathbb R$ be a smooth function with $\nabla g\ne0$ on $Z=\{x\in X:g(x)=0\}$. The distributions $a\,\delta(g)$ with smooth functions $a$ are called \emph{simple layers}\index{simple layers} on $Z$, and the distributions $a\,\delta^{(k)}(g)$, $k\ge1$, \emph{multiple layers}\index{multiple layers}. By the chain rule
\begin{equation}\label{e:layerrules}
\partial_j\,\delta^{(k)}(g)=\partial_jg\;\delta^{(k+1)}(g),\qquad g\,\delta^{(k)}(g)=-k\,\delta^{(k-1)}(g) .
\end{equation}
If $N$ is a vector field with $Ng=1$ near $Z$, then $\delta^{(k)}(g)=N^k\delta(g)$, that is,
\begin{equation}\label{e:layerintegral}
\delta^{(k)}(g)(\varphi)=\int_Z({}^tN)^k\varphi\;\frac{d\sigma}{|\nabla g|} .
\end{equation}
We can take $N=|\nabla g|^{-2}\sum_j\partial_jg\,\partial_j$ near $Z$. Then ${}^tN\varphi=-\operatorname{div}\bigl(|\nabla g|^{-2}\varphi\nabla g\bigr)$.

\begin{theorem}\label{t:layers}\tagat{01CL}\nobreak 
Let $g:X\to\mathbb R$ be a submersion. Let $P=\sum_{|\alpha|\le m}a_\alpha\partial^\alpha$ be a differential operator with $a_\alpha\in C^\infty(X)$, let $P^{(0)}=P$ and $P^{(k+1)}=P^{(k)}g-gP^{(k)}$, where $g$ stands for the multiplication by $g$. Then $P^{(k)}$ is a differential operator of order at most $m-k$, $P^{(m)}$ is the multiplication by $m!\sum_{|\alpha|=m}a_\alpha(\nabla g)^\alpha$, and for all $v\in\mathcal D'(\mathbb R)$ and $u\in C^\infty(X)$ we have
\begin{equation}\label{e:layerformula}
P\bigl(u\,v(g)\bigr)=\sum_{k=0}^m\frac1{k!}\,(P^{(k)}u)\,v^{(k)}(g) .
\end{equation}
\end{theorem}

\begin{proof}
First let $v(t)=e^{i\tau t}$ with $\tau\in\mathbb R$. The operator $P_\tau=e^{-i\tau g}Pe^{i\tau g}$ is a polynomial in $\tau$ of degree at most $m$, because every derivative produces at most one factor $\tau$. The coefficient of $\tau^m$ is $i^m\sum_{|\alpha|=m}a_\alpha(\nabla g)^\alpha$. The derivative of $P_\tau$ with respect to $\tau$ is $i\,e^{-i\tau g}P^{(1)}e^{i\tau g}$. So the $k$-th derivative at $\tau=0$ is $i^kP^{(k)}$, and Taylor's formula gives $P_\tau=\sum_k\frac{(i\tau)^k}{k!}P^{(k)}$. This is \eqref{e:layerformula} for $v=e^{i\tau t}$, and it proves the statement on $P^{(m)}$. A commutator with $g$ makes the order of an operator smaller by at least $1$.

Every $v\in C_c^\infty(\mathbb R)$ is the limit in $C^\infty(\mathbb R)$ of linear combinations of the functions $e^{i\tau t}$, by Fourier's inversion formula. So the formula is true for these $v$. Both sides are sequentially continuous functions of $v\in\mathcal D'(\mathbb R)$. So it is true for all $v$, by Theorem~\ref{t:testdense}.
\end{proof}

The formula is local. So it is also true if $\nabla g\ne0$ only on $Z$ and $v$ is smooth in $\mathbb R\setminus\{0\}$.

\begin{example}\label{x:progressingwaves}\tagat{0K2S}\nobreak 
(1) For the Laplace operator the formula of Theorem~\ref{t:layers} says
\[
\Delta\bigl(u\,v(g)\bigr)=\Delta u\;v(g)+\bigl(2\langle\nabla g,\nabla u\rangle+u\,\Delta g\bigr)\,v'(g)+u\,|\nabla g|^2\,v''(g) .
\]
If $v$ is the characteristic function of $(0,\infty)$, then $v(g)$ is the characteristic function of the set $g>0$, and $v'(g)=\delta(g)$, $v''(g)=\delta'(g)$. Then the formula for an arbitrary operator $P$ describes how $P$ acts on a function that jumps at $Z$; see \hyperref[s:boundary]{Section~8.5}.

(2) Let $\Box=\partial_t^2-\Delta$ and $g(t,x)=t-\psi(x)$ with $|\nabla\psi|=1$. Then the term with $v''$ vanishes, and
\[
\Box\bigl(u\,v(t-\psi)\bigr)=\Box u\;v(t-\psi)+\bigl(2\,\partial_tu+2\langle\nabla\psi,\nabla u\rangle+u\,\Delta\psi\bigr)\,v'(t-\psi) .
\]
In $\mathbb R^3\setminus\{0\}$ the functions $\psi(x)=|x|$ and $u(x)=1/|x|$ satisfy $2\langle\nabla\psi,\nabla u\rangle+u\,\Delta\psi=-\frac2{|x|^2}+\frac2{|x|^2}=0$ and $\Delta u=0$. So $v(t-|x|)/|x|$ is a solution of the wave equation for $x\ne0$, for every distribution $v$ on $\mathbb R$.
\end{example}

\subsection*{Products for transversal surfaces}

\begin{theorem}\label{t:transversalproduct}\tagat{0K2T}\nobreak 
Let $f:X\to Y$ and $g:X\to Y'$ be smooth maps into open sets $Y\subseteq\mathbb R^m$ and $Y'\subseteq\mathbb R^l$ such that $(f,g):X\to Y\times Y'$ is a submersion. For $u\in\mathcal D'(Y)$ and $v\in\mathcal D'(Y')$ let
\begin{equation}\label{e:transversalproduct}
(u\circ f)\cdot(v\circ g)=(u\otimes v)\circ(f,g) .
\end{equation}
\begin{enumerate}
\item[(a)] This product depends only on the distributions $U=u\circ f$ and $V=v\circ g$. With the functions $\rho_\eps$ of Theorem~\ref{t:regularization} it is the limit of $(U*\rho_\eps)\,V$ for $\eps\to0$.
\item[(b)] If $u_j\to u$ and $v_j\to v$ in the sense of distributions, then the products converge. For smooth $U$ the product is the usual one. We have $\operatorname{supp}UV=\operatorname{supp}U\cap\operatorname{supp}V$ and $\partial_i(UV)=(\partial_iU)V+U\,\partial_iV$, where $(\partial_iU)V=\sum_k\partial_if_k\cdot\bigl((\partial_ku)\circ f\bigr)V$ by the chain rule, and $U\,\partial_iV$ is defined in the same way.
\item[(c)] $\delta(f)\cdot\delta(g)=\delta\bigl((f,g)\bigr)$. If $Z_1$ and $Z_2$ are hypersurfaces with the surface measures $\sigma_1$ and $\sigma_2$ that intersect everywhere at an angle $\theta\in(0,\pi)$, which may depend on the point, then
\[
\sigma_1\cdot\sigma_2=\frac1{\sin\theta}\,\sigma_{12} ,
\]
where $\sigma_{12}$ is the surface measure of $Z_1\cap Z_2$.
\end{enumerate}
\end{theorem}

\begin{proof}
The first statement of (b) follows from the Theorems \ref{t:tensorcontinuity}(b) and \ref{t:pullback}. For functions \eqref{e:transversalproduct} is the usual product. By approximation of $v$ this is also true if $u$ is smooth and $v$ is a distribution. If $U$ is smooth, then $u$ is smooth in $f(X)$ by Theorem~\ref{t:pullback}(b). The product rule follows by approximation of $u$ and $v$.

(a) Let $\varphi\in C_c^\infty(X)$, and for $z\in\mathbb R^n$ let $f_z(x)=f(x-z)$. If $|z|$ is small, then $(f_z,g)$ is defined in a neighbourhood of $\operatorname{supp}\varphi$, and it is a submersion there. By Theorem~\ref{t:pullback}(d) and its proof the functions $(f_z,g)_*\varphi$ depend continuously on $z$ in the space of test functions on $Y\times Y'$. If $u$ and $v$ are smooth functions, then we have for small $\eps$
\[
\bigl((U*\rho_\eps)V\bigr)(\varphi)=\int\rho_\eps(z)\,(u\otimes v)\bigl((f_z,g)_*\varphi\bigr)\,dz .
\]
Both sides are sequentially continuous functions of $u$ and of $v$, so this is true for all distributions $u$ and $v$. For $\eps\to0$ the right side converges to the value of the integrand at $z=0$ without the factor $\rho_\eps$, and this is the value of \eqref{e:transversalproduct} at $\varphi$. The left side depends only on $U$ and $V$.

The supports in (b): By Theorem~\ref{t:pullback}(b) the support of the product is $(f,g)^{-1}(\operatorname{supp}u\times\operatorname{supp}v)$, and this is $f^{-1}(\operatorname{supp}u)\cap g^{-1}(\operatorname{supp}v)$.

(c) The first formula is \eqref{e:transversalproduct} for $\delta\otimes\delta=\delta$. If $Z_1=f^{-1}(0)$ and $Z_2=g^{-1}(0)$ with real functions $f$ and $g$, then $\sigma_1=|\nabla f|\,\delta(f)$ and $\sigma_2=|\nabla g|\,\delta(g)$ by \eqref{e:deltameasure}, and $J_{(f,g)}^2=|\nabla f|^2|\nabla g|^2-\langle\nabla f,\nabla g\rangle^2=|\nabla f|^2|\nabla g|^2\sin^2\theta$.
\end{proof}

For example, $\delta(ax+by)\,\delta(cx+dy)=|ad-bc|^{-1}\,\delta$ on $\mathbb R^2$, if $ad-bc\ne0$. If the angle between two lines tends to $0$, then the product has no limit, and $\delta(g)^2$ is not defined.

\subsection*{Boundary values}

\begin{theorem}\label{t:complexmaps}\tagat{01RY}\nobreak 
Let $I\subseteq\mathbb R$ be an open interval, and let $F$ be a holomorphic function on $D=\{s+it:s\in I,\ 0<t<b\}$. Suppose that for every compact interval $I'\subset I$ there are $C$ and $k$ with $|F(s+it)|\le Ct^{-k}$ for $s\in I'$ and small $t>0$. Let $F_+$ be the boundary value of $F$ on $I$. Let $g_\eps\in C^\infty(X)$, $0<\eps\le1$, be functions with values in $D$ that converge in $C^\infty(X)$ for $\eps\to0$ to a function $g:X\to I$ with $\nabla g\ne0$ everywhere. Then $F\circ g_\eps\to F_+\circ g$ in $\mathcal D'(X)$.
\end{theorem}

\begin{proof}
It is enough to prove this in a neighbourhood of an arbitrary point of $X$. So we may assume that all $g_\eps$ have values in a set where $|F(s+it)|\le Ct^{-k}$ with one $C$ and one $k$. If we integrate $F$ there $k+2$ times, we get a holomorphic function $G$ with $G^{(k+2)}=F$ that has a continuous extension to $t=0$, and $F_+$ is the derivative of order $k+2$ of its boundary value $G_+$; see \hyperref[s:boundaryvalues]{Section~5.9}. The vector field $L_\eps=|\nabla g_\eps|^{-2}\sum_j\partial_j\overline{g_\eps}\,\partial_j$ satisfies $L_\eps(w\circ g_\eps)=w'\circ g_\eps$ for all holomorphic functions $w$ on $D$. So $F\circ g_\eps=L_\eps^{k+2}(G\circ g_\eps)$. For $\eps\to0$ the functions $G\circ g_\eps$ converge to $G_+\circ g$, uniformly on compact sets, and the coefficients of $L_\eps$ converge in $C^\infty$ to those of a field $L$ with $Lg=1$. So $F\circ g_\eps$ converges to $L^{k+2}(G_+\circ g)$, and this is $F_+\circ g$ by the chain rule.
\end{proof}

\begin{example}\label{x:complexpowers}\tagat{01RV}\nobreak 
Let $g$ be a real function in $C^\infty(X)$ with $\nabla g\ne0$ on $Z=\{g=0\}$. For $a\in\mathbb C$ let $(g\pm i0)^a=(x\pm i0)^a\circ g$ with the distributions of \hyperref[s:finitepart]{Section~6.1}. If $r\in C^\infty(X)$ is an arbitrary positive function, then
\[
(g\pm i0)^a=\lim_{\eps\to0}\,(g\pm i\eps r)^a\qquad(\eps>0) .
\]
So the limit does not depend on $r$. From Theorem~\ref{t:boundarypowers}(a) we get
\begin{equation}\label{e:surfaceplemelj}
\frac1{g\pm i0}=\mathrm{p.v.}\frac1g\mp i\pi\,\delta(g),\qquad\mathrm{p.v.}\frac1g=\lim_{r\to0}\frac{1_{\{|g|>r\}}}g .
\end{equation}
For example, $(1-|x|^2-i0)^{-1}=\mathrm{p.v.}\frac1{1-|x|^2}+\frac{i\pi}2\,\sigma$ with the surface measure $\sigma$ of the unit sphere.
\end{example}

\subsection*{Critical points}

Now let $g$ be a real function in $C^\infty(X)$, let $g(x_0)=0$ and $\nabla g(x_0)=0$, and let the matrix $g''(x_0)$ of the second derivatives be invertible. By Morse's lemma there are coordinates $y$ in a neighbourhood $U$ of $x_0$ in which $x_0$ is the origin and $g=\frac12\langle Ay,y\rangle$ with a real symmetric invertible matrix $A$. In particular, $U$ contains no other critical points. For $\varphi\in C_c^\infty(U)$ the measure $\varphi\,dx$ has the push-forward $g_*\varphi$, and this is a function that is smooth for $t\ne0$.

\begin{theorem}\label{t:morsepoint}\tagat{0K2U}\nobreak 
Let $k\ge0$.
\begin{enumerate}
\item[(a)] If $n\ge2k+3$, then $g_*\varphi\in C^k(\mathbb R)$ for all $\varphi\in C_c^\infty(U)$. If $n\le2k+2$, then $g_*\varphi\notin C^k(\mathbb R)$ for all $\varphi\in C_c^\infty(U)$ with $\varphi(x_0)\ne0$.
\item[(b)] If $n\ge2k+3$, then $(u\circ g)(\varphi)=u(g_*\varphi)$ defines a distribution $u\circ g$ on $U$ for all distributions $u$ on $\mathbb R$ of order at most $k$. If $n\le2k+2$, then there are functions $u_j\in C_c^\infty(\mathbb R)$ that converge to $\delta^{(k)}$ such that $u_j\circ g$ does not converge in $\mathcal D'(U)$.
\item[(c)] For $\eps\to0$, $\eps>0$, the functions $(g+i\eps)^{-1}$ converge in $\mathcal D'(U)$ if and only if $n\ge3$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $\Phi(\tau)=\int e^{-i\tau g}\varphi\,dx$. This is the Fourier transform of $g_*\varphi$. In the coordinates $y$ we have $\varphi\,dx=\psi\,dy$ with a test function $\psi$. By Theorem~\ref{t:gaussians}
\[
\Phi(\tau)=\frac{|\det A|^{-1/2}}{(2\pi|\tau|)^{n/2}}\,e^{\mp i\pi\sigma/4}\int e^{i\langle A^{-1}\eta,\eta\rangle/(2\tau)}\,\hat\psi(-\eta)\,d\eta\qquad(\pm\tau>0),
\]
where $\sigma$ is the signature of $A$. So $\Phi(\tau)=c_\pm\,|\tau|^{-n/2}+O(|\tau|^{-n/2-1})$ for $\tau\to\pm\infty$. The numbers $c_\pm$ are $\psi(0)$ times numbers different from $0$, and $\psi(0)=0$ if and only if $\varphi(x_0)=0$. If $n\ge2k+3$, then $\tau^k\Phi(\tau)$ is integrable, and $g_*\varphi\in C^k(\mathbb R)$.

Let $n\le2k+2$ and $\varphi(x_0)\ne0$. Suppose that $w=(g_*\varphi)^{(k)}$ is continuous. Since $w$ has compact support, $\hat w(\tau)=(i\tau)^k\Phi(\tau)$ belongs to $L^2(\mathbb R)$. This is only possible for $n=2k+2$. Then $\hat w(\tau)=c'_\pm/|\tau|+O(\tau^{-2})$ with $c'_\pm\ne0$. For $h\in C_c^\infty(\mathbb R)$ with $h=h(-\,\cdot\,)$ and $h=1$ near $0$ the integrals of $\hat w(\tau)h(\eps\tau)$ converge for $\eps\to0$ to $2\pi w(0)$. But they are $(c'_++c'_-)\log\frac1\eps+O(1)$. Hence $c'_-=-c'_+$. The Fourier transform of $\frac i2\operatorname{sgn}t$ is the principal value of $1/\tau$, by Example~\ref{x:transforms}(2). So the Fourier transform of $w-\frac i2c'_+\operatorname{sgn}t$ is $O(\tau^{-2})$ for large $|\tau|$, and this distribution is a continuous function. So $w$ is not continuous at $0$, a contradiction.

(b) By the closed graph theorem $\varphi\mapsto g_*\varphi$ is a continuous map from $C_c^\infty(K)$ to $C^k(\mathbb R)$ for every compact set $K\subset U$, if $n\ge2k+3$. This proves the first statement. Let $n\le2k+2$ and $\varphi(x_0)\ne0$, and let $\rho_\eps$ be the functions of Theorem~\ref{t:regularization} on $\mathbb R$. If $u_j\circ g$ converges for all sequences with $u_j\to\delta^{(k)}$, then we see as in the proof of Theorem~\ref{t:allpullbacks}(a) that the derivative of order $k$ of $\rho_\eps*g_*\varphi$ at $t$ has a limit $c$ for $(\eps,t)\to(0,0)$. For fixed $t\ne0$ and $\eps\to0$ we get $(g_*\varphi)^{(k)}(t)\to c$ for $t\to0$. So the difference between the distribution $(g_*\varphi)^{(k)}$ and a continuous function is a linear combination of derivatives of the point mass at $0$. Its regularizations are bounded near $0$ for $\eps\to0$, so it is $0$. But $g_*\varphi\notin C^k(\mathbb R)$ by (a).

(c) Since $(t+i\eps)^{-1}=-i\int_0^\infty e^{i\tau(t+i\eps)}d\tau$, the value of $(g+i\eps)^{-1}$ at $\varphi$ is $-i\int_0^\infty e^{-\eps\tau}\,\Phi(-\tau)\,d\tau$. For $n\ge3$ the function $\Phi$ is integrable, and the limit exists. For $n\le2$ and $\varphi(x_0)\ne0$ the integral grows like $\eps^{-1/2}$ or $\log\frac1\eps$.
\end{proof}

The proof of (a) gives the exact form of the singularity. Let $p$ and $q$ be the numbers of the positive and of the negative eigenvalues of $A$, and let $m$ be the largest integer with $m\le\frac n2-1$. Then
\begin{equation}\label{e:morsesingularity}
g_*\varphi(t)=a(t)+t^m\gamma(t)\,b(t),\qquad a,b\in C_c^\infty(\mathbb R),
\end{equation}
where $\gamma(t)$ is $t_+^{1/2}$ if $p$ is odd and $q$ is even, $t_-^{1/2}$ if $p$ is even and $q$ is odd, the characteristic function of $(0,\infty)$ if $p$ and $q$ are even, and $\log|t|$ if $p$ and $q$ are odd. If $\varphi(x_0)\ne0$, then $b(0)\ne0$. For if we expand the exponential function under the integral, then we get $\Phi(\tau)\sim|\tau|^{-n/2}e^{\mp i\pi\sigma/4}\sum_jd_j\tau^{-j}$ for $\tau\to\pm\infty$ with $\sigma=p-q$. The Fourier transform of $t^{m+j}\gamma(t)$ is for $\tau\ne0$ a number different from $0$ times $|\tau|^{-n/2}e^{\mp i\pi\sigma/4}\tau^{-j}$. So by Theorem~\ref{t:borel} there is a function $b$ such that the Fourier transform of $g_*\varphi-t^m\gamma b$ is rapidly decreasing. For $n=2$ and indefinite $A$ we have $g_*\varphi=a+b\log|t|$, and since $\log|t|$ is an even function, the real parts $g/(g^2+\eps^2)$ of the functions in (c) converge in $\mathcal D'(U)$, although the imaginary parts do not.

For example, $\delta(g)$ is defined in $U$ for $n\ge3$, and $\delta'(g)$ for $n\ge5$. The measure $\delta(g)$ has no mass at $x_0$, because the integral of $\delta(g)$ over the ball $|y|<r$ is $O(r^{n-2})$. So it is still given by \eqref{e:deltameasure}. For quadratic forms these distributions are studied in \hyperref[s:quadratic]{Section~6.3}.

\begin{example}\label{x:criticalzeros}\tagat{0K2V}\nobreak 
(1) Let $g\in C^\infty(X)$ be a real function on an open set $X\subseteq\mathbb R$. The functions $(g+i\eps)^{-1}$ converge in $\mathcal D'(X)$ for $\eps\to0$ if and only if all zeros of $g$ are simple. If they are simple, this follows from Example~\ref{x:complexpowers}. Let $g(x_0)=g'(x_0)=0$ and let $\varphi\ge0$ be a test function with $\varphi=1$ near $x_0$. We have $|g(x)|\le\eps$ on an interval of length $c\,\eps^{1/2}$ around $x_0$. So the integral of $-\varphi\operatorname{Im}(g+i\eps)^{-1}=\varphi\,\eps/(g^2+\eps^2)$ is at least $\frac c2\,\eps^{-1/2}$.

(2) Let $g(x,y)=xy$ on $\mathbb R^2$. For $\varphi\in C_c^\infty(\mathbb R^2)$ and $t\ne0$ we have $g_*\varphi(t)=\int\varphi(x,t/x)\frac{dx}{|x|}$. We divide this integral at $|x|=|t|^{1/2}$ and use $y=t/x$ in the inner part. In both parts we can replace the argument of size at most $|t|^{1/2}$ by $0$. With the finite parts $|x|^{-1}=x_+^{-1}+x_-^{-1}$ of \hyperref[s:finitepart]{Section~6.1} and
\[
V=|x|^{-1}\otimes\delta+\delta\otimes|y|^{-1}
\]
we get $g_*\varphi(t)=-2\varphi(0)\log|t|+V(\varphi)+O(|t|^{1/2})$ for $t\to0$. So for every $\chi\in C_c^\infty(\mathbb R)$ with $\int\chi\,dt=1$
\[
\eps^{-1}\chi(xy/\eps)+2\log\eps\cdot\delta\;\to\;V-2\int\chi(t)\log|t|\,dt\cdot\delta\qquad(\eps\to0)
\]
in $\mathcal D'(\mathbb R^2)$. The distribution $\delta(xy)$ exists only up to a multiple of $\delta$ that depends on the regularization.
\end{example}

\subsection*{Some formulas}

\begin{example}\label{x:deltaformulas}\tagat{0K2W}\nobreak 
These special cases are used often.

(1) $\delta^{(k)}(ax+b)=\dfrac1{a^k\,|a|}\,\delta^{(k)}_{-b/a}$ on $\mathbb R$ for real $a\ne0$, $b$ and $k\ge0$. For $k=0$ this is Example~\ref{x:deltafunctions}(1), and the derivative of $u(ax+b)$ is $a\,u'(ax+b)$ for all $u\in\mathcal D'(\mathbb R)$.

(2) $\delta(\cos x-a)=\dfrac1{\sqrt{1-a^2}}\displaystyle\sum_{j\in\mathbb Z}\bigl(\delta_{\theta+2\pi j}+\delta_{-\theta+2\pi j}\bigr)$ on $\mathbb R$ for $-1<a<1$ and $\theta=\arccos a$.

(3) $\delta'(|x|^2-a^2)(\varphi)=-\dfrac{a^{n-4}}4\displaystyle\int_S\bigl((n-2)\,\varphi+a\,\partial_r\varphi\bigr)(a\omega)\,d\sigma(\omega)$ on $\mathbb R^n$ for $a>0$, where $\partial_r\varphi(a\omega)=\langle\omega,\nabla\varphi(a\omega)\rangle$. This is the formula in Example~\ref{x:deltafunctions}(2) for $k=1$.

(4) $(x^{2k}-s^{2k}\pm i0)^{-1}=\operatorname{p.v.}\dfrac1{x^{2k}-s^{2k}}\mp\dfrac{i\pi}{2k\,s^{2k-1}}\,(\delta_s+\delta_{-s})$ on $\mathbb R$ for $s>0$ and $k\ge1$. Here the principal value is the limit for $\eta\to0$ of the integral over all $x$ with $|x-s|>\eta$ and $|x+s|>\eta$. In fact, $1/(x^{2k}-s^{2k})$ is the sum of a smooth function near $s$ and of $1/(2k\,s^{2k-1}(x-s))$, and near $-s$ the residue has the opposite sign.

(5) $\partial_{\bar z}\dfrac1f=\pi\displaystyle\sum_p\frac1{f'(p)}\,\delta_p$ on an open set $X\subseteq\mathbb C$, if $f$ is holomorphic on $X$ and all its zeros $p$ are simple. For $1/f$ is near $p$ the sum of a holomorphic function and of $1/(f'(p)(z-p))$, and $\partial_{\bar z}\frac1z=\pi\delta$ by Example~\ref{x:pointsources}(2).
\end{example}

\subsection*{Notes}

The formula \eqref{e:deltameasure} for $m=1$ is \cite[Theorem~6.1.5]{HorI}, and \eqref{e:layerformula} for $v=\delta$ is \cite[(6.1.5)]{HorI}, where the proof uses a change of the coordinates. The coarea formula was proved by Federer for Lipschitz maps \cite[Theorem~3.1]{Fed59}. The distributions $\delta^{(k)}(g)$ and the products in Theorem~\ref{t:transversalproduct}(c) are studied in \cite[Chapter~III]{GeSh58}, also for quadratic forms at the critical point. For quadratic forms $g$ the singularity of $g_*\varphi$ at a nondegenerate critical point was studied by Meth\'ee \cite{Met54} and de Rham \cite{Rha58}; for $p,q\ge2$ the formula \eqref{e:morsesingularity} is then a lemma of Tengstrand \cite[Lemma~4.3]{Ten60}. Example~\ref{x:criticalzeros}(2) is \cite[Exercise~2.13]{HorI}. The convergence of the real parts for $g=xy$ is a case of \cite[Exercise~2.11]{HorI}.

\section{Distributions on a manifold}\label{s:manifolds}

Let $X$ be a smooth manifold of dimension $n$. In this book a manifold is a Hausdorff space with a countable basis. Test functions on $X$ are defined as on open sets in $\mathbb R^n$. But a continuous function $u$ on $X$ does not define a linear form on $C_c^\infty(X)$, because there is no distinguished measure on $X$ with which $u\varphi$ could be integrated. So we have to distinguish between generalized functions and generalized densities. This distinction was already visible in \hyperref[s:pullback]{Section~8.1}: functions are pulled back, and densities are pushed forward. In this section we define both, more generally distributions with values in a vector bundle, and carry over the main theorems from open sets in $\mathbb R^n$.

\subsection*{Densities}

Let $V$ be a real vector space of dimension $n$ and $s\in\mathbb C$. An \emph{$s$-density}\index{density!of order s@of order $s$} on $V$ is a complex function $\mu$ on the set of all bases of $V$ with
\[
\mu(Av_1,\dots,Av_n)=|\det A|^s\,\mu(v_1,\dots,v_n)
\]
for all invertible linear maps $A$ of $V$. The $s$-densities on $V$ form a complex vector space of dimension $1$. For the tangent spaces $V=T_xX$ these spaces form a complex line bundle $|\Lambda_X|^s$ on $X$. We write $|\Lambda_X|$ for $s=1$ and call its sections \emph{densities}\index{density!on a manifold}. For $s=0$ the sections are functions. In local coordinates $x_1,\dots,x_n$ let $|dx|^s$ be the $s$-density that has the value $1$ on the basis $\partial_1,\dots,\partial_n$. Then every $s$-density is $a\,|dx|^s$ with a function $a$, and in other coordinates $y$ we have
\begin{equation}\label{e:densitychange}
a\,|dx|^s=a\,\Bigl|\det\frac{\partial x}{\partial y}\Bigr|^s\,|dy|^s .
\end{equation}
The product of an $s$-density and a $t$-density is an $(s+t)$-density. For a density $a\,|dx|$ with compact support in a coordinate patch the integral $\int a\,dx$ does not depend on the coordinates, by the formula for the change of variables. With a partition of unity we get the integral $\int_X\mu$ for all continuous densities $\mu$ with compact support.

If we add the densities $|dx|$ of different coordinate patches with a partition of unity, we get a smooth density that is positive everywhere. If $\mu$ is such a density, then $u\mapsto u\mu^s$ is a bijection from the functions to the $s$-densities. It depends on $\mu$. If a Riemannian metric $\sum g_{jk}\,dx_j\,dx_k$ is given on $X$, then one takes $\mu=dV=(\det(g_{jk}))^{1/2}\,|dx|$.

If $u$ and $v$ are $\frac12$-densities, then $u\bar v$ is a density. So the \emph{half-densities}\index{half-density} $u$ with $\int_X|u|^2<\infty$ form a Hilbert space $L^2(X;|\Lambda_X|^{1/2})$ for which no measure has to be chosen. Every diffeomorphism $X\to Y$ defines a unitary map between these spaces.

\subsection*{Distributions with values in a vector bundle}

Let $E$ be a smooth complex vector bundle on $X$, and let $E^*$ be the dual bundle. If $u$ is a section of $E$ and $\varphi$ a section of $E^*\otimes|\Lambda_X|$, then $\langle u,\varphi\rangle$ is a density. Let $C_c^\infty(X;E)$ be the space of smooth sections of $E$ with compact support. We say that $\varphi_j\to0$ in this space if the supports are contained in one compact set and if for all coordinates and frames on open sets $U\subseteq X$ the derivatives of $\varphi_j$ of every order converge to $0$ uniformly on the compact subsets of $U$. It is sufficient to know this for finitely many sets $U$ that cover the compact set.

\begin{definition}\label{d:bundledistribution}\tagat{0250}\nobreak 
A \emph{distribution on $X$ with values in $E$}\index{distribution!with values in a vector bundle} is a linear form $u$ on $C_c^\infty(X;E^*\otimes|\Lambda_X|)$ such that $u(\varphi_j)\to0$ for all sequences with $\varphi_j\to0$. The space of these distributions is $\mathcal D'(X;E)$. We write $\mathcal D'(X)$ if $E$ is the trivial bundle $X\times\mathbb C$, and call the elements of $\mathcal D'(X;|\Lambda_X|)$ \emph{distribution densities}\index{distribution density}.
\end{definition}

A locally integrable section $u$ of $E$ is identified with the distribution $\varphi\mapsto\int_X\langle u,\varphi\rangle$. For $E=|\Lambda_X|^s$ the test sections are the $(1-s)$-densities. So distributions on $X$ are linear forms on the space of test densities, and distribution densities are linear forms on the space $C_c^\infty(X)$. For example, all measures on $X$ and the point masses $\delta_x$ are distribution densities. If $X$ is an open set in $\mathbb R^n$, then we identify all these spaces with the help of the density $|dx|$.

\begin{theorem}\label{t:localdescription}\tagat{02CI}\nobreak 
Let $(U_i)$ be an open cover of $X$, let $\kappa_i:U_i\to V_i$ be diffeomorphisms onto open sets $V_i\subseteq\mathbb R^n$, and let a frame of $E$ over every $U_i$ be given. So a section $u$ of $E$ is described in $U_i$ by a vector $u_i$ of functions on $V_i$, and in the images of $U_i\cap U_j$ we have with invertible matrices $g_{ij}$ of smooth functions
\begin{equation}\label{e:transition}
u_i=g_{ij}\,(\kappa_j\circ\kappa_i^{-1})^*u_j .
\end{equation}
\begin{enumerate}
\item[(a)] Every $u\in\mathcal D'(X;E)$ is described in $U_i$ by a vector $u_i$ of distributions on $V_i$, and \eqref{e:transition} is true. Conversely, for every family of such vectors with \eqref{e:transition} there is exactly one $u\in\mathcal D'(X;E)$ that is described by it.
\item[(b)] For every $u\in\mathcal D'(X;E)$ there is a sequence in $C_c^\infty(X;E)$ that converges to $u$. If $u_1,u_2,\dots\in\mathcal D'(X;E)$ and if the limit $u(\varphi)=\lim u_j(\varphi)$ exists for all test sections $\varphi$, then $u\in\mathcal D'(X;E)$.
\item[(c)] The distributions with compact support in $\mathcal D'(X;E)$ are the continuous linear forms on $C^\infty(X;E^*\otimes|\Lambda_X|)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) The frame of $E$ and the coordinates define a frame of $E^*\otimes|\Lambda_X|$ over $U_i$. So a test section $\varphi$ with support in $U_i$ is given by a vector $\varphi_i$ of test functions on $V_i$, and $u_i(\varphi_i)=u(\varphi)$ defines the vector $u_i$. If the support of $\varphi$ is contained in $U_i\cap U_j$, then for $h=\kappa_j\circ\kappa_i^{-1}$ we have $\varphi_i=|\det h'|\;{}^tg_{ij}^{-1}\,(\varphi_j\circ h)$, because $\langle u,\varphi\rangle$ is a density for all smooth sections $u$. By Example~\ref{x:pullbacks}(1) the equation $u_i(\varphi_i)=u_j(\varphi_j)$ for all these $\varphi$ is the same as \eqref{e:transition}. Conversely, let $(u_i)$ be a family with \eqref{e:transition}, and let $\chi_i\in C^\infty(X)$ be a partition of unity with $\operatorname{supp}\chi_i\subset U_i$. Then $u$ must be the form $\varphi\mapsto\sum_iu_i((\chi_i\varphi)_i)$. This is a distribution, and if $\operatorname{supp}\varphi\subset U_j$, then the sum is $\sum_iu_j((\chi_i\varphi)_j)=u_j(\varphi_j)$.

(b) and (c) follow with a partition of unity from the Theorems \ref{t:testdense}, \ref{t:limits} and \ref{t:compactsupport}.
\end{proof}

Because of (a) all local definitions and theorems for distributions on open sets in $\mathbb R^n$ can be used on manifolds: restriction, support, singular support, order, multiplication by smooth functions and by smooth homomorphisms of vector bundles, the existence of the product of two distributions whose singular supports are disjoint, and so on.

\begin{example}\label{x:torus}\tagat{0K5Q}\nobreak 
(1) Let $\pi:\mathbb R^n\to\mathbb T^n=\mathbb R^n/\mathbb Z^n$ be the projection. By Theorem~\ref{t:localdescription}(a) the pull-back $u\mapsto\pi^*u$ is a bijection from $\mathcal D'(\mathbb T^n)$ to the space of all distributions on $\mathbb R^n$ that are invariant under the translations by vectors in $\mathbb Z^n$. So the Fourier series in \hyperref[s:poisson]{Section~5.4} are expansions of distributions on $\mathbb T^n$.

(2) Let $S$ be the unit sphere in $\mathbb R^n$ and $a\in\mathbb C$. The formula $u(x)=|x|^a\,w(x/|x|)$ defines a bijection from $\mathcal D'(S)$ to the space of all distributions on $\mathbb R^n\setminus\{0\}$ that are homogeneous of degree $a$; see \hyperref[s:homogeneous]{Section~6.2}.
\end{example}

\subsection*{Differential operators}

Let $E$ and $F$ be vector bundles on $X$. A linear map $P:C^\infty(X;E)\to C^\infty(X;F)$ is a \emph{differential operator}\index{differential operator on a manifold} of order at most $m$ if it is given in local coordinates and frames by a matrix of operators $\sum_{|\alpha|\le m}a_\alpha\partial^\alpha$ with smooth coefficients.

\begin{proposition}\label{p:transpose}\tagat{0K5R}\nobreak 
For every differential operator $P$ from $E$ to $F$ there is exactly one differential operator ${}^tP$ from $F^*\otimes|\Lambda_X|$ to $E^*\otimes|\Lambda_X|$ with
\begin{equation}\label{e:transpose}
\int_X\langle Pu,\varphi\rangle=\int_X\langle u,{}^tP\varphi\rangle\qquad(u\in C^\infty(X;E),\ \varphi\in C_c^\infty(X;F^*\otimes|\Lambda_X|)) .
\end{equation}
It has the same order as $P$. The formula $(Pu)(\varphi)=u({}^tP\varphi)$ extends $P$ to a sequentially continuous map from $\mathcal D'(X;E)$ to $\mathcal D'(X;F)$.
\end{proposition}

\begin{proof}
If $\varphi$ has its support in a coordinate patch, then the operator is found by integration by parts, and it is determined by \eqref{e:transpose}. So the operators on different patches agree on the intersections, and together they are an operator on $X$. The rest is clear.
\end{proof}

\begin{example}\label{x:liederivative}\tagat{0K5S}\nobreak 
(1) Let $v$ be a real smooth vector field on $X$ with the flow $\vartheta_t$. On a compact set it is defined for small $|t|$, and we need it only there. The \emph{Lie derivative}\index{Lie derivative} of an $s$-density $u$ is $L_vu=\frac d{dt}\vartheta_t^*u|_{t=0}$. If $v=\sum v_j\partial_j$ in local coordinates, then
\begin{equation}\label{e:lie}
L_v\bigl(a\,|dx|^s\bigr)=\Bigl(\sum_jv_j\,\partial_ja+s\,a\sum_j\partial_jv_j\Bigr)|dx|^s .
\end{equation}
The integral of a density does not change if we apply $\vartheta_t^*$. So $\int_XL_v(u\varphi)=0$ for an $s$-density $u$ and a $(1-s)$-density $\varphi$ with compact support, and therefore ${}^tL_v=-L_v$ for all $s$. In particular, $iL_v$ is a symmetric operator in $L^2(X;|\Lambda_X|^{1/2})$ with the domain $C_c^\infty(X;|\Lambda_X|^{1/2})$. If $\mu$ is a positive smooth density, then $L_v\mu=(\operatorname{div}_\mu v)\,\mu$ defines the divergence of $v$ with respect to $\mu$.

(2) Let a Riemannian metric be given on $X$, let $(g^{jk})$ be the inverse of the matrix $(g_{jk})$, and $\gamma=(\det(g_{jk}))^{1/2}$. The \emph{Laplace-Beltrami operator}\index{Laplace-Beltrami operator} $\Delta_g$ is defined by $\int_X(\Delta_gu)\,w\,dV=-\int_X\langle du,dw\rangle\,dV$ for $w\in C_c^\infty(X)$, where $\langle du,dw\rangle=\sum g^{jk}\,\partial_ju\,\partial_kw$. So
\[
\Delta_gu=\frac1\gamma\sum_{j,k}\partial_j\bigl(\gamma\,g^{jk}\,\partial_ku\bigr) .
\]
The operator is symmetric with respect to $dV$. If $X$ is compact, then
\[
-\int_X(\Delta_gu)\,\bar u\,dV=\int_X|du|^2\,dV\qquad(u\in C^\infty(X)) .
\]
So if $X$ is also connected, the only smooth solutions of $\Delta_gu=0$ are the constants.
\end{example}

\begin{theorem}\label{t:invariantdistributions}\tagat{0K5T}\nobreak 
Let $X$ be connected, and let $v_1,\dots,v_r$ be smooth vector fields on $X$ that span the tangent space at every point. Let $c_1,\dots,c_r\in C^\infty(X)$ and $s\in\mathbb C$. The solutions $u\in\mathcal D'(X;|\Lambda_X|^s)$ of the equations
\[
L_{v_j}u=c_j\,u\qquad(j=1,\dots,r)
\]
are smooth, and they form a vector space of dimension at most $1$. A solution $u\ne0$ has no zeros.
\end{theorem}

\begin{proof}
Let $u=a\,|dx|^s$ in local coordinates. Because of \eqref{e:lie} the equations determine all derivatives of $a$: there are smooth functions $h_k$ with $\partial_ka=h_ka$. So every derivative of $a$ is the product of $a$ and a smooth function. Let $\chi$ be a test function and let $a$ have the order at most $l$ in a neighbourhood of its support. Then all derivatives of $\chi a$ have order at most $l$. So the product of the Fourier transform of $\chi a$ with an arbitrary polynomial is $O((1+|\xi|)^l)$. This means that the Fourier transform is rapidly decreasing, and $\chi a$ is smooth.

On a smooth curve $x(t)$ the function $a$ satisfies the linear differential equation $\frac d{dt}a(x(t))=\sum_kx_k'(t)\,h_k(x(t))\,a(x(t))$. So if $a$ vanishes at a point, it vanishes in a neighbourhood. Since $X$ is connected, it follows that a solution with a zero is $0$. If $u_1$ and $u_2$ are two solutions, then a linear combination of them has a zero, and so it is $0$.
\end{proof}

\begin{corollary}\label{c:homogeneousspace}\tagat{0K5U}\nobreak 
Let a Lie group $G$ act smoothly and transitively on a connected manifold $X$. Every distribution on $X$ that is invariant under $G$ is a constant. Every distribution density on $X$ that is invariant under $G$ is smooth, and it is determined up to a constant factor.
\end{corollary}

\begin{proof}
The map $g\mapsto gx$ from $G$ to $X$ has the same rank at all points of $G$. It is surjective, so the rank is $n$ by Sard's theorem. So the vector fields $v_1,\dots,v_r$ on $X$ that belong to a basis of the Lie algebra of $G$ span the tangent space at every point. If $u$ is invariant, then $L_{v_j}u=0$. Constants are solutions for $s=0$.
\end{proof}

For example, a distribution on $\mathbb R^n$ that is invariant under all translations is a constant. For $n\ge2$ the surface measure is the only rotation invariant distribution density on the sphere $S$ with the integral $\sigma(S)$. With functions $c_j\ne0$ the theorem shows that a distribution on $\mathbb R^n\setminus\{0\}$, $n\ge2$, that is invariant under rotations and homogeneous of degree $a$ is a multiple of $|x|^a$.

An invariant density that is not $0$ need not exist. Let $x_0\in X$, let $H$ be the group of all $h\in G$ with $hx_0=x_0$, and let $g'(x_0)$ be the derivative of the map $x\mapsto gx$ at $x_0$. If there is such a density, then it has no zeros, and therefore $|\det h'(x_0)|=1$ for all $h\in H$. Conversely, let this be true, and let $\nu_0\ne0$ be a density on $T_{x_0}X$. The formula
\[
\nu\bigl(g'(x_0)v_1,\dots,g'(x_0)v_n\bigr)=\nu_0(v_1,\dots,v_n)\qquad(g\in G)
\]
defines a density at every point $gx_0$. By the condition it does not depend on the choice of $g$. So $\nu$ is invariant, and it is smooth, because $g\mapsto gx_0$ is a submersion. For example, the group of all maps $x\mapsto ax+b$ with $a>0$ acts transitively on $\mathbb R$. For $x_0=0$ and $h(x)=ax$ we have $h'(0)=a$, so there is no invariant density.

\subsection*{Smooth maps}

\begin{theorem}\label{t:manifoldmaps}\tagat{0K5V}\nobreak 
Let $f:X\to Y$ be a smooth map of manifolds.
\begin{enumerate}
\item[(a)] If $u\in\mathcal D'(X;|\Lambda_X|)$ and $f$ is proper on $\operatorname{supp}u$, then $(f_*u)(\psi)=u(\psi\circ f)$ for $\psi\in C_c^\infty(Y)$ defines a distribution density $f_*u$ on $Y$.
\item[(b)] If $f$ is a submersion, then $f_*$ is a sequentially continuous map from $C_c^\infty(X;|\Lambda_X|)$ onto $C_c^\infty(f(X);|\Lambda_Y|)$.
\item[(c)] If $f$ is a submersion and $E$ a vector bundle on $Y$, then there is exactly one sequentially continuous map $f^*:\mathcal D'(Y;E)\to\mathcal D'(X;f^*E)$ that agrees on smooth sections with the usual pull-back. For distributions it is $(f^*u)(\varphi)=u(f_*\varphi)$ with $\varphi\in C_c^\infty(X;|\Lambda_X|)$.
\end{enumerate}
\end{theorem}

\begin{proof}
With partitions of unity and local coordinates all statements follow from the Theorems \ref{t:fibreintegral}, \ref{t:pullback} and \ref{t:pushforward}.
\end{proof}

The density $f_*\varphi$ in (b) can be described without coordinates. Let $x\in X$, $y=f(x)$, let $F=f^{-1}(y)$, and let $\nu\ne0$ be a density on $T_yY$. If $w_1,\dots,w_{n-m}$ is a basis of $T_xF$ and the images of $v_1,\dots,v_m\in T_xX$ are a basis of $T_yY$, then
\[
(\varphi/\nu)(w_1,\dots,w_{n-m})=\frac{\varphi(v_1,\dots,v_m,w_1,\dots,w_{n-m})}{\nu(f'v_1,\dots,f'v_m)}
\]
does not depend on $v_1,\dots,v_m$. This is a density on $F$, and $f_*\varphi(y)=\bigl(\int_F\varphi/\nu\bigr)\,\nu$.

\begin{example}\label{x:submanifolds}\tagat{0K5W}\nobreak 
(1) Let $Z$ be a closed submanifold of $X$ of codimension $m$ with the inclusion $i:Z\to X$. For every distribution density $\mu$ on $Z$ we get a distribution density $i_*\mu$ on $X$ with support in $Z$. By Theorem~\ref{t:planesupport} every distribution density on $X$ with support in $Z$ is a locally finite sum of distributions $P\,i_*\mu$ with differential operators $P$. If $Z$ is the set of zeros of a map $f:X\to\mathbb R^m$ whose derivative is surjective at the points of $Z$, then $\delta(f)$ is defined as a distribution on $X$, and for smooth densities $\varphi$ on $X$ the product $\delta(f)\,\varphi$ is the image under $i_*$ of the density $\varphi/|dy|$ on $Z=f^{-1}(0)$.

(2) Let $S$ be the unit sphere in $\mathbb R^n$, $n\ge2$, with the surface measure $\sigma$, and $f(x)=x_n$. Let $c$ be the area of the unit sphere in $\mathbb R^{n-1}$, with $c=2$ for $n=2$. Then
\[
f_*\sigma=c\,(1-t^2)^{(n-3)/2}\,|dt|\qquad(-1<t<1) .
\]
For $n=3$ this is the theorem of Archimedes: the area of the part of the sphere between two parallel planes that meet the sphere depends only on their distance. The map $f$ has two critical points, the poles. There $f_*\sigma$ is not smooth.
\end{example}

\subsection*{Kernels}

Let $Y$ be a second manifold, $E$ a vector bundle on $X$ and $F$ a vector bundle on $Y$. We write $E\boxtimes F$ for the vector bundle on $X\times Y$ with the fibres $E_x\otimes F_y$. For example, $|\Lambda_{X\times Y}|^s=|\Lambda_X|^s\boxtimes|\Lambda_Y|^s$.

\begin{theorem}\label{t:manifoldkernel}\tagat{015F}\index{kernel theorem on manifolds}\nobreak 
A linear map $T:C_c^\infty(Y;F)\to\mathcal D'(X;E)$ is continuous if and only if there is a distribution
\[
K\in\mathcal D'\bigl(X\times Y;\,E\boxtimes(F^*\otimes|\Lambda_Y|)\bigr)
\]
with $(T\psi)(\varphi)=K(\varphi\otimes\psi)$ for all test sections. The \emph{kernel}\index{kernel of a linear map!on a manifold} $K$ is determined by $T$. It is smooth if and only if $T$ has an extension to a continuous map from $\mathcal E'(Y;F)$ with the strong topology to $C^\infty(X;E)$.
\end{theorem}

\begin{proof}
The test sections for these distributions are the sections of $(E^*\otimes|\Lambda_X|)\boxtimes F$. So $\varphi\otimes\psi$ is one of them. Let $(\chi_i)$ and $(\eta_j)$ be partitions of unity on $X$ and $Y$ whose supports are contained in coordinate patches on which $E$ and $F$ have frames. By Theorem~\ref{t:kernel} the maps $\psi\mapsto\chi_iT(\eta_j\psi)$ have kernels $K_{ij}$. Their sum is locally finite, and it is the kernel of $T$. It is unique because this is true locally. The last statement follows in the same way from Theorem~\ref{t:smoothing}.
\end{proof}

If $T$ maps half-densities to half-densities, that is, if we take $E\otimes|\Lambda_X|^{1/2}$ and $F\otimes|\Lambda_Y|^{1/2}$ in place of $E$ and $F$, then $K$ belongs to $\mathcal D'(X\times Y;(E\boxtimes F^*)\otimes|\Lambda_{X\times Y}|^{1/2})$. So the kernels of these operators are half-densities, and the two variables have the same role. For the composition of two operators the product of the kernels $K_1(x,y)K_2(y,z)$ is a density in $y$, which can be integrated.

\begin{theorem}\label{t:manifoldregularization}\tagat{0K5X}\nobreak 
Let $\Omega$ be a neighbourhood of the diagonal in $X\times X$. There are operators $R_1,R_2,\dots$ from $\mathcal D'(X;E)$ to $C^\infty(X;E)$ with smooth kernels whose supports are contained in $\Omega$ such that $R_ju\to u$ in $\mathcal D'(X;E)$ for all $u\in\mathcal D'(X;E)$ and $R_ju\to u$ in $C^\infty(X;E)$ for all $u\in C^\infty(X;E)$.
\end{theorem}

\begin{proof}
Let $(\chi_i)$ be a locally finite partition of unity by test functions whose supports $L_i$ are contained in coordinate patches on which $E$ has a frame, and let $\psi_i$ be test functions on these patches that are $1$ in a neighbourhood of $L_i$ such that the sets $\operatorname{supp}\psi_i$ are also locally finite. In the coordinates of the patch let $R_ju=\sum_i\psi_i\,(\rho_{\eps_{ij}}*(\chi_iu))$ with the functions $\rho_\eps$ of Theorem~\ref{t:regularization}. If the numbers $\eps_{ij}\le1/j$ are small enough, then the supports of the kernels are contained in $\Omega$, and the functions $\rho_{\eps_{ij}}*(\chi_iu)$ vanish outside the set where $\psi_i=1$. On a compact set only finitely many terms are different from $0$. So the statements follow from Theorem~\ref{t:regularization}.
\end{proof}

In \hyperref[s:currents]{Section~8.4} we shall construct operators of this kind that commute with the exterior derivative of differential forms.

\subsection*{Notes}

Distributions on manifolds are defined in \cite[Section~6.3]{HorI} by the families in Theorem~\ref{t:localdescription}(a), and distribution densities as linear forms on $C_c^\infty(X)$. The powers of the density bundle, half-densities and the form that the kernel theorem takes with them are in \cite[pp.~92--94]{HorIII}. Corollary~\ref{c:homogeneousspace} is a special case of a theorem of Bruhat \cite{Bru56}, see \cite[Theorem~5.2.1.4]{War72}. There the distributions are pulled back to the group and regularized by convolution. The condition for the existence of an invariant density is classical; for locally compact groups it is contained in \cite[pp.~474, 475]{War72}.

\section{Currents}\label{s:currents}

A \emph{current}\index{current} is a differential form whose coefficients are distributions. An oriented submanifold is a current too, because it acts on forms by integration. With currents, Stokes's formula becomes a formula for the exterior derivative of a submanifold with boundary. We show that every closed current is the sum of a smooth closed form and a current $dS$, so that forms and currents have the same cohomology. In $\mathbb R^n$ we solve the equation $dS=T$ by an explicit integral. At the end we describe the zeros of a holomorphic function by a current, and we prove Lelong's theorem on their area.

Let $X$ be a smooth manifold of dimension $n$, as in \hyperref[s:manifolds]{Section~8.3}.

\subsection*{Forms with distribution coefficients}

Let $\Lambda^pX$ be the complex vector bundle on $X$ whose sections are the complex differential forms of degree $p$. The elements of $\mathcal D'(X;\Lambda^pX)$ are the \emph{currents of degree $p$} on $X$. In local coordinates such a current is
\[
T=\sum_IT_I\,dx_I,\qquad dx_I=dx_{i_1}\wedge\dots\wedge dx_{i_p},
\]
with distributions $T_I$, where $I$ runs through the sequences $i_1<\dots<i_p$. The exterior derivative is a differential operator, so $dT=\sum_{I,j}\partial_jT_I\,dx_j\wedge dx_I$ is defined for currents by Proposition~\ref{p:transpose}. In the same way we define the product $\omega\wedge T$ with a smooth form $\omega$, the interior product $i_vT$ and the Lie derivative $L_vT$ for a smooth vector field $v$, and with Theorem~\ref{t:manifoldmaps}(c) the pull-back $f^*T$ for a submersion $f$. All these maps are sequentially continuous, and every current is a limit of smooth forms by Theorem~\ref{t:localdescription}(b). So the rules for smooth forms remain true:
\begin{gather*}
d^2=0,\qquad d(\omega\wedge T)=d\omega\wedge T+(-1)^{\deg\omega}\,\omega\wedge dT,\\
d(f^*T)=f^*(dT),\qquad L_v=d\,i_v+i_v\,d .
\end{gather*}

Now let $X$ be oriented. Then forms of degree $n$ are the same as densities, and a current $T$ of degree $p$ is a linear form on the space of the smooth forms $\varphi$ of degree $n-p$ with compact support. We write $T(\varphi)=\int_XT\wedge\varphi$, as for smooth $T$. The integral of $d(T\wedge\varphi)$ is $0$, and this gives
\begin{equation}\label{e:dcurrent}
(dT)(\varphi)=(-1)^{p+1}\,T(d\varphi)\qquad(\deg\varphi=n-p-1) .
\end{equation}
If $f:X\to Y$ is a smooth map into an oriented manifold of dimension $m$ and $f$ is proper on $\operatorname{supp}T$, then $(f_*T)(\varphi)=T(f^*\varphi)$ defines a current $f_*T$ of degree $p-n+m$ on $Y$, and by \eqref{e:dcurrent} $d(f_*T)=(-1)^{n-m}f_*(dT)$. A current has order $0$ if and only if its coefficients are measures.

\begin{example}\label{x:integration}\tagat{0K5Y}\nobreak 
Let $X$ be oriented.

(1) Let $M$ be a closed subset of $X$ that is an oriented submanifold of dimension $k$ with a smooth boundary $\partial M$, which may be empty. The \emph{current of integration}\index{current of integration} $[M](\varphi)=\int_M\varphi$ has the order $0$ and the degree $n-k$. We orient $\partial M$ such that an exterior normal vector and a positive basis of $T_x(\partial M)$ together are a positive basis of $T_xM$. Then Stokes's formula is $\int_Md\varphi=\int_{\partial M}\varphi$, and by \eqref{e:dcurrent} it says that
\begin{equation}\label{e:stokes}
d[M]=(-1)^{n-k+1}\,[\partial M] .
\end{equation}

(2) Let $f:X\to\mathbb R^m$ be a smooth map whose derivative is surjective at all points of $Z=f^{-1}(0)$. We orient $Z$ such that a form $\eta$ of degree $n-m$ is positive on $Z$ if $df_1\wedge\dots\wedge df_m\wedge\eta$ is positive on $X$. With the distribution $\delta(f)$ of \hyperref[s:deltamaps]{Section~8.2} we have
\begin{equation}\label{e:deltacurrent}
[Z]=\delta(f)\,df_1\wedge\dots\wedge df_m ,
\end{equation}
because near a point of $Z$ we can take $f_1,\dots,f_m$ as the first $m$ coordinates. So near $Z$ this current is the pull-back of $\delta\,dy_1\wedge\dots\wedge dy_m$ under $f$. For $m=1$ and $M=\{f\le0\}$ the current $[M]$ is the characteristic function $H(-f)$, and \eqref{e:stokes} is the formula $dH(-f)=-\delta(f)\,df$.
\end{example}

\subsection*{Smooth forms in the place of currents}

\begin{theorem}[de Rham]\label{t:derham}\tagat{0K5Z}\index{de Rham's theorem}\nobreak 
Let $\Omega$ be a neighbourhood of the diagonal in $X\times X$.
\begin{enumerate}
\item[(a)] There are sequentially continuous linear maps
\begin{align*}
R&:\mathcal D'(X;\Lambda^pX)\to C^\infty(X;\Lambda^pX),\\
A&:\mathcal D'(X;\Lambda^pX)\to\mathcal D'(X;\Lambda^{p-1}X)
\end{align*}
for all $p$ with
\begin{equation}\label{e:homotopy}
RT-T=d(AT)+A(dT) .
\end{equation}
Their kernels have supports in $\Omega$. The map $A$ does not increase the order of a current, and it maps smooth forms to smooth forms.
\item[(b)] There are sequences of such maps $R_j$, $A_j$ with $R_jT\to T$ and $A_jT\to0$ for every current $T$.
\item[(c)] Let $T$ be a current with $dT=0$. There are a smooth form $\omega$ with $d\omega=0$ and a current $S$ with $T=\omega+dS$. If a smooth form $\omega$ is equal to $dS$ with a current $S$, then $\omega=d\eta$ with a smooth form $\eta$. If the given current or form and $S$ have compact supports, then the others can be chosen with compact supports.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By Whitney's embedding theorem we may assume that $X$ is a closed submanifold of $\mathbb R^N$. There are an open set $U\supset X$ in $\mathbb R^N$ and a submersion $r:U\to X$ with $r(x)=x$ for $x\in X$; one can take the nearest point of $X$ in a tubular neighbourhood. Let $B$ be the open unit ball in $\mathbb R^N$. If $\theta\in C^\infty(X)$ is a sufficiently small positive function, then
\[
H(s,t,x)=r(x+s\,\theta(x)\,t)\qquad(|s|<2,\ t\in B,\ x\in X)
\]
is defined, and we have $|H(s,t,x)-x|\le1$ and $(x,H(s,t,x))\in\Omega$. We have $H(0,t,x)=x$. The map $(s,t,x)\mapsto(s,H(s,t,x))$ is a submersion. For $s\ne0$ this is true because the derivative of $H$ with respect to $t$ is surjective, and for $s=0$ because the derivative with respect to $x$ is the identity.

Let $\omega$ be a smooth form on $X$. For fixed $t$ let $H_t(s,x)=H_{s,t}(x)=H(s,t,x)$. For a form $\eta$ on $(-2,2)\times X$ let $\eta_s$ be its pull-back under $x\mapsto(s,x)$. Then $\frac d{ds}\eta_s=(L_{\partial_s}\eta)_s=d(i_{\partial_s}\eta)_s+(i_{\partial_s}d\eta)_s$. We take $\eta=H_t^*\omega$ and integrate over $0\le s\le1$:
\[
H_{1,t}^*\omega-\omega=d\int_0^1(i_{\partial_s}H_t^*\omega)_s\,ds+\int_0^1(i_{\partial_s}H_t^*d\omega)_s\,ds .
\]
Let $\rho\in C_c^\infty(B)$ with $\int\rho\,dt=1$. We multiply by $\rho(t)$ and integrate over $t$. This is \eqref{e:homotopy} for smooth forms with
\[
R\omega=\int\rho(t)\,H_{1,t}^*\omega\,dt,\qquad A\omega=\int\rho(t)\int_0^1(i_{\partial_s}H_t^*\omega)_s\,ds\,dt .
\]

We write $\omega$ as a sum of forms with small supports. In local coordinates the coefficients of $R\omega$ and $A\omega$ are sums of functions of the form
\[
\int\rho(t)\,b(1,t,x)\,a(H(1,t,x))\,dt\quad\text{and}\quad\int\rho(t)\int_0^1b(s,t,x)\,a(H(s,t,x))\,ds\,dt,
\]
where $a$ is a coefficient of $\omega$, and $b$ is a smooth function that is made of derivatives of $H$. Let $\varphi$ be a test function. We multiply $\rho(t)\,b(s,t,x)\,\varphi(x)$ by a test function of $s\in(-2,2)$ that is $1$ for $0\le s\le1$. Then by Theorem~\ref{t:fibreintegral} for the submersion $(s,t,x)\mapsto(s,H(s,t,x))$ there is a smooth function $g(s,y)$ with
\begin{equation}\label{e:smoothingtranspose}
\int\!\!\int\rho(t)\,b(s,t,x)\,a(H(s,t,x))\,\varphi(x)\,dt\,dx=\int a(y)\,g(s,y)\,dy\qquad(0\le s\le1),
\end{equation}
and for every $k$ the $C^k$ norms of the functions $g(s,\,\cdot\,)$ are at most a constant times the $C^k$ norm of $\varphi$. So the integral of the second function and $\varphi$ is the integral of $a$ and the test function $\int_0^1g(s,\,\cdot\,)\,ds$. This formula defines $A$ also for distributions $a$, and $A$ does not increase the order. The map $(t,x)\mapsto(H(1,t,x),x)$ from $B\times X$ to $X\times X$ is a submersion too, since the derivative of $H(1,t,x)$ with respect to $t$ is surjective. So by the same theorem the first function is $\int a(y)\,K(y,x)\,dy$ with a smooth function $K$. Hence $R$ is defined for all currents, and $RT$ is smooth. Since smooth forms are dense, \eqref{e:homotopy} holds for all currents. The supports of the kernels are contained in the closed set of the points $(x,H(s,t,x))$ with $x\in X$, $0\le s\le1$ and $t\in\operatorname{supp}\rho$.

(b) We replace $\theta$ by $\theta/j$. This replaces $H(s,t,x)$ by $H(s/j,t,x)$. After the substitution $s\mapsto js$ the integrals over $[0,1]$ in $A$ become integrals of the same functions over $[0,1/j]$. So $\int_0^1g(s,\,\cdot\,)\,ds$ is replaced by $\int_0^{1/j}g(s,\,\cdot\,)\,ds$, which converges to $0$ in $C_c^\infty$. In $R$ the number $s=1$ is replaced by $s=1/j$. The functions $g(1/j,\,\cdot\,)$ converge to $g(0,\,\cdot\,)$ in $C_c^\infty$, and for $s=0$ the pull-back is the identity.

(c) By \eqref{e:homotopy} $d(RT)=R(dT)$. If $dT=0$, then $T=RT-d(AT)$ and $d(RT)=0$. If $\omega=dS$ is smooth, then $d\omega=0$ and $\omega=R\omega-d(A\omega)=d(RS-A\omega)$. The supports remain compact, because $|H(s,t,x)-x|\le1$ and $X$ is closed in $\mathbb R^N$.
\end{proof}

By (c) the inclusion of the smooth forms into the currents induces an isomorphism from the space $\{\omega:d\omega=0\}/\{d\eta\}$ of smooth forms to the space $\{T:dT=0\}/\{dS\}$ of currents, in every degree, and also with compact supports. By the classical theorem of de Rham these are the cohomology groups of $X$ with complex coefficients. For example, let $X$ be oriented and let $Z$ be a closed oriented submanifold of dimension $k$ without boundary. Then $[Z]$ is a closed current. The class of $[Z]=\omega+dS$ is the \emph{Poincar\'e dual}\index{Poincare dual@Poincar\'e dual} of $Z$: for every closed form $\varphi$ of degree $k$ with compact support we have $\int_Z\varphi=\int_X\omega\wedge\varphi$.

\begin{corollary}\label{c:poincarelemma}\tagat{0K60}\nobreak 
Let $X$ be diffeomorphic to a star-shaped open subset of $\mathbb R^n$, and let $T$ be a current of degree at least $1$ and of order at most $k$ with $dT=0$. Then $T=dS$ with a current $S$ of order at most $k$.
\end{corollary}

\begin{proof}
By Poincar\'e's lemma the smooth closed form $RT$ is $d\eta$ with a smooth form $\eta$. We take $S=\eta-AT$.
\end{proof}

\subsection*{Currents on a submanifold}

\begin{theorem}\label{t:constancy}\tagat{0K61}\index{constancy theorem}\nobreak 
Let $X$ be oriented, and let $M$ be a closed, connected and oriented submanifold of $X$ of dimension $k$. Let $T$ be a current of degree $p$ on $X$ with $\operatorname{supp}T\subseteq M$, and let $T$ and $dT$ have order $0$.
\begin{enumerate}
\item[(a)] If $p<n-k$, then $T=0$.
\item[(b)] If $p=n-k$, then there is a function $u$ on $M$ that has locally bounded variation with $T(\varphi)=\int_Mu\,\varphi$.
\item[(c)] \textup{(constancy theorem)} If $p=n-k$ and $dT=0$, then $T$ is a multiple of $[M]$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $m=n-k$, and let $(y,z)$ with $y\in\mathbb R^m$, $z\in\mathbb R^k$ be local coordinates in which $M$ is the set $y=0$. The coefficients of $T$ and $dT$ are measures with supports in $M$. So $y_jT=0$ and $y_j\,dT=0$, and hence
\[
dy_j\wedge T=d(y_jT)-y_j\,dT=0\qquad(j=1,\dots,m) .
\]
It follows that $T_I=0$ for all $I$, unless $dx_I$ contains the factor $dy_1\wedge\dots\wedge dy_m$. This proves (a). In (b) we get $T=v\,dy_1\wedge\dots\wedge dy_m$ with a measure $v$ with support in $M$. By Theorem~\ref{t:planesupport} $v=\delta(y)\otimes\mu$ with a measure $\mu$. The coefficients of $dT$ are the distributions $\delta(y)\otimes\partial_{z_l}\mu$. So all derivatives of $\mu$ are measures. For every test function $\chi$ on $\mathbb R^k$ we have $\chi\mu=\sum_l(\partial_lE)*\partial_l(\chi\mu)$ with a fundamental solution $E$ of the Laplace operator on $\mathbb R^k$, and the functions $\partial_lE$ are locally integrable. Hence $\mu$ is a function $u$, and it has locally bounded variation; for $k=0$ there is nothing to prove. By \eqref{e:deltacurrent} we have $T(\varphi)=\int_Mu\,\varphi$ if the coordinates are positive on $X$ and on $M$; if they are positive on only one of them, we change the sign of $u$. If $dT=0$, then $u$ is locally constant.
\end{proof}

The conditions on the orders are necessary. In $\mathbb R^n$ the current $\delta'(x_1)\,dx_1=d(\delta(x_1))$ is closed, and its support is the plane $x_1=0$, but it is not a multiple of the current $\delta(x_1)\,dx_1$ of this plane. The current $\delta(x_1)$ of degree $0$ has the order $0$ and the same support, but its derivative has the order $1$, and (a) is not true for it.

The theorem can also be used for a connected oriented submanifold $M$ with a smooth boundary as in Example~\ref{x:integration}(1). Let $T$ have the degree $n-k$ with $\operatorname{supp}T\subseteq M$ and $\operatorname{supp}dT\subseteq\partial M$, and let $T$ and $dT$ have order $0$. Then $T$ is a multiple of $[M]$. For by (c) there is a number $c$ such that $T-c[M]=0$ outside of $\partial M$, and by (a) for the submanifold $\partial M$ of dimension $k-1$ this current is $0$ on all of $X$.

\subsection*{The equation $dS=T$ in $\mathbb R^n$}

Let $n\ge2$, and let $E$ be the fundamental solution of the Laplace operator on $\mathbb R^n$ from \hyperref[s:laplace]{Section~7.1}, so that $\partial_jE=x_j/(c_n|x|^n)$, where $c_n$ is the area of the unit sphere. Let $i_j$ be the interior product with $\partial_j$. If $T$ is a current on $\mathbb R^n$ with compact support, let
\[
GT=\sum_{j=1}^n(\partial_jE)*(i_jT) ,
\]
where the convolution is applied to the coefficients.

\begin{proposition}\label{p:homotopyrn}\tagat{0K62}\nobreak 
For every current $T$ on $\mathbb R^n$ with compact support we have $T=d(GT)+G(dT)$. If $dT=0$ and the degree of $T$ is at least $1$, then $S=GT$ is a solution of the equation $dS=T$. It is smooth outside the singular support of $T$, and $S(x)=O(|x|^{1-n})$ for $|x|\to\infty$.
\end{proposition}

\begin{proof}
Let $e_j$ be the multiplication $T\mapsto dx_j\wedge T$. We have $e_ji_l+i_le_j=\delta_{jl}$. For $d=\sum e_j\partial_j$ and $d^\sharp=\sum i_l\partial_l$ this gives $dd^\sharp+d^\sharp d=\sum_{j,l}(e_ji_l+i_le_j)\,\partial_j\partial_l=\Delta$. The convolution with $E$ commutes with all these operators, and $GT=E*d^\sharp T$. So $d(GT)+G(dT)=E*\Delta T=T$. The other statements follow from the formula for $\partial_jE$.
\end{proof}

\begin{example}\label{x:linking}\tagat{0K63}\nobreak 
Let $C$ be a closed oriented curve in $\mathbb R^3$. The current $[C]$ has the degree $2$, and $d[C]=0$. We write forms of degree $1$ as vector fields. Then $S=G[C]$ is the vector field
\[
S(x)=\frac1{4\pi}\int_C\frac{dy\times(x-y)}{|x-y|^3} .
\]
This is the law of Biot and Savart: $S$ is the magnetic field of an electric current of strength $1$ in the wire $C$, and $dS=[C]$ is Amp\`ere's law. Let $C'$ be a second closed oriented curve that does not meet $C$. The integral
\begin{equation}\label{e:linking}
\int_{C'}S=\frac1{4\pi}\int_{C'}\int_C\frac{\langle x-y,\,dx\times dy\rangle}{|x-y|^3}
\end{equation}
is an integer. For let $M$ be a compact oriented surface with the boundary $C$; such a surface always exists \cite{FrPo30}. Since $dS=0$ outside of $C$, a small deformation of $C'$ does not change the integral. So we may assume that $C'$ meets $M$ only in finitely many points, transversally. By \eqref{e:stokes} $d[M]=[C]$. So $d(S-[M])=0$, and by Corollary~\ref{c:poincarelemma} $S-[M]=du$ with a distribution $u$. Near a point of $M\setminus C$ let $M$ be the set $g=0$, where $\nabla g$ has the direction of the positive normal. Then $[M]=\delta(g)\,dg=dH(g)$, and $u+H(g)$ is smooth because $d(u+H(g))=S$ is smooth. So $u$ is a smooth function outside of $M$, and it jumps by $-1$ if we cross $M$ in the direction of the positive normal. The integral of $S=du$ over the parts of $C'$ and the sum of the jumps have the sum $0$. Hence \eqref{e:linking} is the number of the points in which $C'$ crosses $M$ in the direction of the positive normal, minus the number of the points in which it crosses in the opposite direction. This is the \emph{linking number}\index{linking number} of $C$ and $C'$, and \eqref{e:linking} is Gauss's formula.
\end{example}

\subsection*{Residues}

\begin{example}\label{x:residues}\tagat{0K64}\nobreak 
Let $X\subseteq\mathbb C$ be open, and let $h$ be a meromorphic function on $X$ with the Laurent series $\sum_kc_{p,k}(z-p)^k$ at a pole $p$. For a test function $\varphi$ let $h(\varphi)$ be the limit for $\eps\to0$ of the integral of $h\varphi$ over the set where $|z-p|>\eps$ for all poles $p$. By Example~\ref{x:pointsources}(2) this defines a distribution $h$, and for the current $h\,dz$ we get
\begin{equation}\label{e:residues}
d(h\,dz)(\psi)=2\pi i\sum_p\sum_{k\ge1}\frac{c_{p,-k}}{(k-1)!}\,\partial_z^{k-1}\psi(p) ,
\end{equation}
because $d(h\,dz)=\partial_{\bar z}h\,d\bar z\wedge dz=2i\,\partial_{\bar z}h\,dx\wedge dy$. For example, $h=z^{-2}e^{-z}=z^{-2}-z^{-1}+\dots$ on $\mathbb C$ gives $\partial_{\bar z}h=-\pi(\delta+\partial_z\delta)$. If $\psi$ is holomorphic near the poles, then \eqref{e:residues} is the sum of the residues of $\psi h$, multiplied by $2\pi i$. Let $D\subset X$ be a compact set with a smooth boundary that contains no pole. The integral of $d(1_D\,h\,dz)$ over $X$ is $0$, and by \eqref{e:stokes} $d1_D=-[\partial D]$. So \eqref{e:residues} gives the residue theorem $\int_{\partial D}h\,dz=2\pi i\sum_{p\in D}c_{p,-1}$.

In the definition of $h(\varphi)$ we can replace the discs $|z-p|\le\eps$ by the sets $|w|\le\eps$, where $w$ is an arbitrary holomorphic coordinate near $p$ with $w(p)=0$. For example, if $h=1/f$ with a holomorphic function $f$, then we can take the sets $|f|\le\eps$. For the proof let $p=0$. By Taylor's formula we may assume that $\varphi=z^a\bar z^b$ near $0$. Then $h\varphi\,dx\wedge dy=\frac1{2i(b+1)}\,d(h\,z^a\bar z^{b+1}\,dz)$, and it is enough to show that the integrals of $h\,z^a\bar z^{b+1}dz$ over the curves $|z|=\eps$ and $|w|=\eps$ converge to $0$. On the second curve $\bar z$ is a power series in $\bar w=\eps^2/w$ without a constant term. So $\bar z^{b+1}=\sum_{l>b}\gamma_l\,\eps^{2l}\,w^{-l}$, and the integral is $2\pi i\sum_{l>b}\gamma_l\,\eps^{2l}r_l$ with the residues $r_l$ of $h\,z^aw^{-l}$. Since $|\gamma_l|$ and $|r_l|$ are at most $C^{l+1}$ with a constant $C$, it converges to $0$. The first curve is the case $w=z$.
\end{example}

\subsection*{The zeros of a holomorphic function}

Let $X\subseteq\mathbb C^n$ be open and connected, $z_j=x_j+iy_j$, with the orientation $dx_1\wedge dy_1\wedge\dots\wedge dx_n\wedge dy_n$. We have $d=\partial+\bar\partial$, where $\partial$ and $\bar\partial$ contain the derivatives with respect to the $z_j$ and the $\bar z_j$. Let $f\ne0$ be a holomorphic function on $X$ and $Z=\{f=0\}$. Let $Z_{\mathrm{reg}}$ be the set of all points of $Z$ near which $Z$ is a complex submanifold of dimension $n-1$. We use from the local theory of analytic sets that $Z\setminus Z_{\mathrm{reg}}$ is a countable union of complex submanifolds of dimension at most $n-2$.

Let $a\in Z_{\mathrm{reg}}$, and let $w_1,\dots,w_n$ be holomorphic coordinates near $a$ for which $Z$ is the set $w_1=0$. For fixed $w'=(w_2,\dots,w_n)$ the function $w_1\mapsto f$ has no zero except $0$, and by the argument principle the multiplicity $m$ of this zero does not depend on $w'$. So $f=w_1^m\,g$ with a holomorphic function $g$ without zeros. The number $m$ does not depend on the coordinates, and it is locally constant on $Z_{\mathrm{reg}}$. We orient $Z_{\mathrm{reg}}$ as a complex manifold. The \emph{divisor}\index{divisor} of $f$ is the current
\[
[\operatorname{div}f](\varphi)=\int_{Z_{\mathrm{reg}}}m\,\varphi .
\]

\begin{theorem}\label{t:lelong}\tagat{0K65}\index{Poincare-Lelong formula@Poincaré–Lelong formula}\nobreak 
Let $f\ne0$ be a holomorphic function on an open connected set $X\subseteq\mathbb C^n$.
\begin{enumerate}
\item[(a)] \textup{(Poincar\'e, Lelong)} The integral $[\operatorname{div}f](\varphi)$ converges absolutely for all continuous forms $\varphi$ of degree $2n-2$ with compact support in $X$, and
\[
\frac i\pi\,\partial\bar\partial\log|f|=[\operatorname{div}f] .
\]
In particular, $[\operatorname{div}f]$ is a closed current of order $0$. The measure $\Delta\log|f|$ is the area of dimension $2n-2$ on $Z_{\mathrm{reg}}$, multiplied by $2\pi m$.
\item[(b)] \textup{(Lelong)} For a closed ball in $X$ with the centre $a$ and the radius $r$ let $\sigma(a,r)$ be the area of the part of $Z_{\mathrm{reg}}$ in the ball, where every point is counted $m$ times, and let $V$ be the volume of the unit ball in $\mathbb R^{2n-2}$. Then $\sigma(a,r)/(Vr^{2n-2})$ is an increasing function of $r$. For $r\to0$ it converges to the order $k$ of the zero of $f$ at $a$, the smallest degree of a term in the Taylor series of $f$ at $a$.
\item[(c)] If $f$ is a polynomial of degree $N$ on $\mathbb C^n$, then $\sigma(a,r)\le N\,Vr^{2n-2}$ for all $a$ and $r$, and $\sigma(a,r)/(Vr^{2n-2})\to N$ for $r\to\infty$.
\end{enumerate}
\end{theorem}

\begin{proof}
The function $u=\log|f|$ is plurisubharmonic. Let $h_{jk}=\partial^2u/\partial z_j\partial\bar z_k$ and $\mu=\Delta u=4\sum h_{jj}$. By Theorem~\ref{t:psh} $\sum w_j\bar w_kh_{jk}\ge0$ for all $w\in\mathbb C^n$. So the $h_{jk}$ are measures with $|h_{jk}|\le\frac12(h_{jj}+h_{kk})\le\mu$, and $T=\frac i\pi\partial\bar\partial u=\frac i\pi\sum h_{jk}\,dz_j\wedge d\bar z_k$ has order $0$.

\emph{Step 1: regular points.} Let $f=w_1^mg$ as above. Then $u=m\log|w_1|+\log|g|$, and $\partial\bar\partial\log|g|=0$ because $\log|g|$ is locally the real part of a holomorphic function. By Example~\ref{x:logf} $\Delta\log|w_1|=2\pi\delta$ on $\mathbb C$. So near $a$
\[
T=\frac i\pi\,m\,\frac\pi2\,\delta(w_1)\,dw_1\wedge d\bar w_1=m\,\delta(w_1)\,d\operatorname{Re}w_1\wedge d\operatorname{Im}w_1=m\,[Z]
\]
by \eqref{e:deltacurrent}. Outside of $Z$ we have $T=0$.

\emph{Step 2: mean values.} Let $M(a,r)$ be the mean value of $u$ over the sphere with the centre $a$ and the radius $r$, and let $c_{2n}$ be the area of the unit sphere in $\mathbb C^n$. By Theorem~\ref{t:subharmonic}(d) and Lemma~\ref{l:newton}(b)
\begin{equation}\label{e:meandifference}
M(a,s)-M(a,r)=\int_r^s\frac{\mu(B(a,t))}{c_{2n}\,t^{2n-1}}\,dt\qquad(0<r<s) .
\end{equation}
For almost all unit vectors $\omega\in\mathbb C^n$ the function $\zeta\mapsto f(a+\zeta\omega)$ is not identically $0$. By Jensen's formula in Example~\ref{x:logf}, applied to the quotient of this function and a power of $\zeta$, the mean value of $\log|f(a+\zeta\omega)|$ over the circle $|\zeta|=r$ is a convex function of $\log r$. We integrate over $\omega$, and we see that $M(a,r)$ is a convex function of $\log r$. By \eqref{e:meandifference} its derivative from the left is $\mu(B(a,r))/(c_{2n}r^{2n-2})$. So this quotient is an increasing function of $r$.

Let $f_k$ be the homogeneous part of degree $k$ in the Taylor series of $f$ at $a$. For $r\to0$ the functions $r^{-k}f(a+rz)$ converge to $f_k(z)$, locally uniformly. So $\log|r^{-k}f(a+rz)|\to\log|f_k(z)|$ in the sense of distributions, by Theorem~\ref{t:subcompact}(a) and because every limit of a subsequence is equal to $\log|f_k|$ outside of the null set $f_k=0$. By Theorem~\ref{t:sublimits}(c) for the surface measure of the unit sphere $M(a,r)-k\log r$ converges to the mean value of $\log|f_k|$ over this sphere, which is finite. So the derivative of the convex function converges to $k$ for $r\to0$. If $f$ is a polynomial of degree $N$, then in the same way $M(a,r)-N\log r$ converges for $r\to\infty$, and the derivative converges to $N$.

\emph{Step 3: the other points of $Z$.} Let $K\subset X$ be compact. By Step 2 there are numbers $C$ and $r_0$ with $\mu(B(a,r))\le Cr^{2n-2}$ for $a\in K$ and $r\le r_0$. If $K$ is contained in a complex submanifold of dimension at most $n-2$, then $K$ is covered by at most $C'r^{4-2n}$ balls of radius $r$ with centres in $K$. So $\mu(K)\le CC'r^2$ for all small $r$, and $\mu(K)=0$. It follows that $\mu(Z\setminus Z_{\mathrm{reg}})=0$. Since $|h_{jk}|\le\mu$, the current $T$ is given by its restriction to $Z_{\mathrm{reg}}$, and this is the first part of (a).

\emph{Step 4: the area.} Let $\beta=\frac i2\sum dz_j\wedge d\bar z_j$. By Wirtinger's theorem $\beta^{n-1}/(n-1)!$ is the element of area on every complex submanifold of dimension $n-1$. We have $\frac i2\,dz_j\wedge d\bar z_k\wedge\beta^{n-1}/(n-1)!=\delta_{jk}\,dx_1\wedge\dots\wedge dy_n$, and hence
\[
T\wedge\frac{\beta^{n-1}}{(n-1)!}=\frac2\pi\sum_jh_{jj}\,dx_1\wedge\dots\wedge dy_n=\frac1{2\pi}\,\Delta u\;dx_1\wedge\dots\wedge dy_n .
\]
This proves the last part of (a). So $\sigma(a,r)$ is $\frac1{2\pi}$ times the value of $\mu$ on the closed ball, that is, the limit of $\frac1{2\pi}\mu(B(a,t))$ for $t\to r$, $t>r$. Since $V=\pi^{n-1}/(n-1)!$ and $c_{2n}=2\pi^n/(n-1)!=2\pi V$, (b) and (c) follow from Step 2.
\end{proof}

For $n=1$ the formula in (a) is $\Delta\log|f|=2\pi\sum m_j\delta_{z_j}$. The equation in (a) does not depend on the coordinates, so it is true on all complex manifolds. By (b) $\sigma(a,r)\ge Vr^{2n-2}$ for all $a\in Z$. If $Z$ is a hyperplane and $m=1$, then this is an equality. Let $n=2$ and $a=0$. For $f(z)=z_1z_2$ the set $Z$ consists of two planes, and $\sigma(0,r)=2\pi r^2$. For $f(z)=z_1^2-z_2^3$ the quotient $\sigma(0,r)/(\pi r^2)$ increases from $2$ to $3$.

\subsection*{Notes}

In his thesis \cite{Rha31} de Rham proved that the Betti numbers of a manifold can be computed with differential forms, as \'E.~Cartan had stated without a proof. He was led by the idea that a form of degree $n-p$ and a domain of integration of dimension $p$ are two aspects of one notion, which he later called a current. The exact definition became possible with Schwartz's distributions \cite[p.~25, 35]{Rha80}. Theorem~\ref{t:derham} is from his book \cite{Rha55}. There the map $R$ is a product of operators that belong to the balls of a cover of $X$; see \cite[p.~55--57]{Mic18}. We use one retraction $r$ for the whole manifold. For open sets $X\subseteq\mathbb R^n$ Demailly uses the diffeomorphisms $x\mapsto x+\psi(x)t$ with a function $\psi$ that vanishes outside of $X$; Corollary~\ref{c:poincarelemma} is \cite[Theorem~I.2.24]{Dem12}. The proof of Theorem~\ref{t:constancy} is the usual one; see \cite[III, 2.10--2.14]{Dem12}, where it is carried out for submanifolds of complex manifolds. For $M=X=\mathbb R^n$ the parts (b) and (c) are in \cite[Chapter~6, 2.34 and 2.35]{SimGMT}. There it is also shown that (a) is true for every closed set $M$ whose Hausdorff measure of dimension $n-p$ is $0$ \cite[Chapter~6, 2.36 and 2.37]{SimGMT}. The residues in several variables, for which the poles are not isolated points, are not treated here.

For $n\ge2$ Poincar\'e showed that $\log|f|$ is the sum of a harmonic function and the potential of a mass with constant density on the zeros of $f$ \cite[p.~169]{Poi99}. Theorem~\ref{t:lelong}(b), (c) is due to Lelong \cite[Theorems 1, 2 and 7]{Lel50}, and our proof with the convexity of the mean values is his. Later he proved that one can integrate over analytic sets of every dimension and that this defines a closed current, and he proved the monotonicity in (b) for all closed positive currents \cite[Theorems 7 and 11]{Lel57}. The limit in (b), the \emph{Lelong number}, is in general the multiplicity of the analytic set at the point $a$; this was proved by Thie \cite{Thi67}.

\section{Distributions at a boundary}\label{s:boundary}

Let $\Omega$ be an open set with a smooth boundary. Two kinds of distributions are related to the closed set $\overline\Omega$: the restrictions to $\Omega$ of distributions that are defined in a neighbourhood of $\overline\Omega$, and the distributions in such a neighbourhood whose support is contained in $\overline\Omega$. They are the continuous linear forms on two spaces of test functions. We construct an operator that extends all distributions of the first kind from a half-space to $\mathbb R^n$ and that is continuous in all Sobolev norms. Then we prove that the solutions of a differential equation have boundary values if the boundary is not characteristic. So we can extend them by $0$, and the equation for the extended distribution contains the boundary values as layers on $\partial\Omega$. This gives the jumps of the potentials of layers. At the end we study functions with finite energy in a half-space.

Let $X\subseteq\mathbb R^n$ be open, and let $\Omega\subseteq X$ be open. In this section $\overline\Omega$ is the closure of $\Omega$ in $X$. A distribution on $\Omega$ is \emph{extendible}\index{extendible distribution} if it is the restriction of a distribution on $X$. A distribution $v$ on $X$ is \emph{supported}\index{supported distribution} in $\overline\Omega$ if $\operatorname{supp}v\subseteq\overline\Omega$. The set $\Omega$ has a \emph{smooth boundary} in $X$ if every boundary point of $\Omega$ in $X$ has a neighbourhood with local coordinates in which $\Omega$ is the set $x_n>0$.

\subsection*{One operator for all extensions}

\begin{lemma}\label{l:seeley}\tagat{0K3Z}\nobreak 
There is a number $C>0$ such that the numbers
\[
c_j=C\,\frac{(-1)^j\,4^{-j(j-1)/2}}{1+4^j}\qquad(j\in\mathbb Z)
\]
satisfy
\begin{equation}\label{e:seeley}
\sum_{j\in\mathbb Z}c_j\,(-4^j)^q=1\qquad\text{for all }q\in\mathbb Z .
\end{equation}
We have $c_{-j}=c_j$, and $\sum|c_j|\,4^{q|j|}<\infty$ for all $q$.
\end{lemma}

\begin{proof}
The last two statements follow from the definition for every $C$. Let $S_q$ be the sum in \eqref{e:seeley}. Then
\[
S_q-S_{q+1}=\sum_jc_j\,(-4^j)^q\,(1+4^j)=C\,(-1)^q\sum_j(-1)^j\,4^{-j(j-1-2q)/2} .
\]
If we replace $j$ by $2q+1-j$, then $j(j-1-2q)$ does not change, and $(-1)^j$ changes its sign. So the sum is $0$, and $S_q$ does not depend on $q$. For $C=1$ we have $S_0=\frac12+2\sum_{j\ge1}(-1)^ja_j$, where the numbers $a_j=4^{-j(j-1)/2}/(1+4^j)$ are decreasing and $a_1=\frac15$. So $S_0\ge\frac12-\frac25>0$, and we can choose $C$ such that $S_0=1$.
\end{proof}

We have $C=7.7559\dots$, $c_0=3.8779\dots$, $c_1=-1.5511\dots$ and $c_2=0.1140\dots$. Let $\mathbb R^n_+$ be the set of all $x=(x',x_n)\in\mathbb R^n$ with $x_n>0$, and let $\mathcal S(\overline{\mathbb R}{}^n_+)$ be the space of the restrictions to $\mathbb R^n_+$ of functions in $\mathcal S(\mathbb R^n)$. For $\varphi\in\mathcal S(\mathbb R^n)$ and $q\in\mathbb Z$ let
\begin{equation}\label{e:reflectiontranspose}
R_q\varphi(x)=\varphi(x)+\sum_{j\in\mathbb Z}c_j\,4^j\,(-4^j)^q\,\varphi(x',-4^jx_n)\qquad(x_n>0)
\end{equation}
and $R_q\varphi(x)=0$ for $x_n\le0$. For $s\in\mathbb R$ let $H^s(\mathbb R^n)$ be the space of all $u\in\mathcal S'(\mathbb R^n)$ for which $\hat u$ is a function with
\[
\|u\|_{H^s}^2=(2\pi)^{-n}\int(1+|\xi|^2)^s\,|\hat u(\xi)|^2\,d\xi<\infty .
\]

\begin{theorem}\label{t:halfspaceextension}\tagat{0K40}\index{extension!from a half-space}\nobreak 
\begin{enumerate}
\item[(a)] The maps $R_q$ are continuous from $\mathcal S(\mathbb R^n)$ to itself. Let $u=v|_{\mathbb R^n_+}$ with $v\in\mathcal S'(\mathbb R^n)$. The formula $(Eu)(\varphi)=v(R_0\varphi)$ defines a tempered distribution $Eu$ that depends only on $u$, and $Eu=u$ on $\mathbb R^n_+$.
\item[(b)] Let $u$ be a function with $\int_{x_n>0}|u|\,(1+|x|)^{-N}\,dx<\infty$ for some $N$. Then $Eu$ is the function with
\[
Eu(x)=\sum_{j\in\mathbb Z}c_j\,u(x',-4^jx_n)\qquad(x_n<0) .
\]
The map $E$ is continuous from $\mathcal S(\overline{\mathbb R}{}^n_+)$ to $\mathcal S(\mathbb R^n)$ and from $W^{k,p}(\mathbb R^n_+)$ to $W^{k,p}(\mathbb R^n)$ for all $k\ge0$ and $1\le p\le\infty$.
\item[(c)] For every $s\in\mathbb R$ there is a number $C_s$ with $\|Eu\|_{H^s}\le C_s\,\|v\|_{H^s}$ for all $v\in H^s(\mathbb R^n)$ and $u=v|_{\mathbb R^n_+}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) For $x_n>0$ we can differentiate the series term by term. For every $N$ the function $(1+|x|)^N|\varphi(x',-4^jx_n)|$ is bounded by a constant times $4^{N|j|}$. So all functions $x^\beta\partial^\alpha R_q\varphi$ are bounded for $x_n>0$ by seminorms of $\varphi$ in $\mathcal S(\mathbb R^n)$. For $x_n\to0$ the derivative $\partial^\alpha R_q\varphi$ converges to
$\partial^\alpha\varphi(x',0)$, multiplied by
\[
1+\sum_jc_j\,4^j\,(-4^j)^{q+\alpha_n}=1-\sum_jc_j\,(-4^j)^{q+\alpha_n+1}=0 .
\]
So $R_q\varphi\in\mathcal S(\mathbb R^n)$. If $v=0$ on $\mathbb R^n_+$, then all derivatives of $R_0\varphi$ vanish on the support of $v$. So $v(\chi R_0\varphi)=0$ for all $\chi\in C_c^\infty(\mathbb R^n)$ by Theorem~\ref{t:vanishing}, and hence $v(R_0\varphi)=0$. If $\varphi\in C_c^\infty(\mathbb R^n_+)$, then $R_0\varphi=\varphi$.

(b) The first statement follows if we substitute $-4^jx_n$ for $x_n$ in the integral of $u$ and $R_0\varphi$ and use $c_{-j}=c_j$. We have $\partial_nR_q\varphi=R_{q+1}\partial_n\varphi$, and hence $R_0\,\partial_n^m=\partial_n^mR_{-m}$. So
\begin{equation}\label{e:extensionderivative}
(\partial^\alpha Eu)(\varphi)=(\partial^\alpha v)(R_{-\alpha_n}\varphi) .
\end{equation}
If $\partial^\alpha u=g$ is a function in $L^p(\mathbb R^n_+)$, then in the same way we see that $\partial^\alpha Eu$ is the function that is equal to $g$ for $x_n>0$ and to $\sum_jc_j\,(-4^j)^{\alpha_n}\,g(x',-4^jx_n)$ for $x_n<0$. Its $L^p$ norm is at most $\bigl(1+\sum_j|c_j|\,4^{j\alpha_n-j/p}\bigr)\|g\|_{L^p}$. If $u\in\mathcal S(\overline{\mathbb R}{}^n_+)$, then all functions $x^\beta\partial^\alpha Eu$ are bounded by seminorms of $u$, and so $Eu\in\mathcal S(\mathbb R^n)$.

(c) For integers $s=k\ge0$ this is (b) with $p=2$, by Theorem~\ref{t:fouriersobolev}. We also have $\partial^\alpha R_0\varphi=R_{\alpha_n}\partial^\alpha\varphi$, and so $\|R_0\varphi\|_{H^k}\le C\|\varphi\|_{H^k}$. Therefore $|(Eu)(\varphi)|\le\|v\|_{H^{-k}}\|R_0\varphi\|_{H^k}\le C\,\|v\|_{H^{-k}}\|\varphi\|_{H^k}$. This is the statement for $s=-k$. For $z\in\mathbb C$ let $\Lambda^z$ be the multiplication of the Fourier transform by $(1+|\xi|^2)^{z/2}$. Let $\varphi$ and $\psi$ be functions with $\hat\varphi,\hat\psi\in C_c^\infty(\mathbb R^n)$. The function
\[
F(z)=\int E\bigl(\Lambda^{-z}\varphi|_{\mathbb R^n_+}\bigr)\,\Lambda^z\psi\,dx
\]
is holomorphic on $\mathbb C$ and bounded for bounded $\operatorname{Re}z$. For $\operatorname{Re}z=k\in\mathbb Z$ it is bounded by $C_k\|\varphi\|_{L^2}\|\psi\|_{L^2}$. By the theorem on three lines such an estimate is true for all $z$, and this is (c).
\end{proof}

Let $w$ be a smooth function on $\mathbb R^n_+$ all of whose derivatives have continuous extensions to the set $x_n\ge0$. We take a function $\chi\in C_c^\infty(\mathbb R)$ that is $1$ near $0$ and add the factor $\chi(4^jx_n)$ in the series for $Ew$. Then the series converges for $x_n<0$ together with all its derivatives, uniformly on bounded sets, and we get a smooth function on $\mathbb R^n$ that is equal to $w$ for $x_n>0$. So there is no difference between the restrictions of smooth functions and the functions that are \emph{smooth up to the boundary} in this sense.

The same factor gives an extension operator for all extendible distributions, not only for the tempered ones. Let $\chi$ be even. For $\varphi\in C_c^\infty(\mathbb R^n)$ let $R\varphi=(1-\chi(x_n))\,\varphi+\chi(x_n)\,R_0\varphi$ for $x_n>0$ and $R\varphi=0$ for $x_n\le0$. This is a test function all of whose derivatives vanish for $x_n=0$, and $R\varphi=\varphi$ if $\varphi\in C_c^\infty(\mathbb R^n_+)$. So for every $v\in\mathcal D'(\mathbb R^n)$ the distribution $\varphi\mapsto v(R\varphi)$ depends only on $u=v|_{\mathbb R^n_+}$, and it is an extension of $u$. For functions it is given by the series with the factor $\chi(4^jx_n)$.

\subsection*{Duality}

For $\varphi\in C_c^\infty(X)$ let $\|\varphi\|_{k,\Omega}=\max_{|\alpha|\le k}\sup_\Omega|\partial^\alpha\varphi|$.

\begin{theorem}\label{t:boundaryduality}\tagat{0K41}\nobreak 
Let $\Omega\subseteq X$ be open. In \textup{(b)}, \textup{(c)} and \textup{(d)} let $\Omega$ have a smooth boundary in $X$.
\begin{enumerate}
\item[(a)] Every extendible distribution on $\Omega$ is the restriction of a distribution on $X$ that is supported in $\overline\Omega$.
\item[(b)] A linear form $v$ on $C_c^\infty(X)$ is a distribution that is supported in $\overline\Omega$ if and only if for every compact set $K\subset X$ there are numbers $C$ and $k$ with
\[
|v(\varphi)|\le C\,\|\varphi\|_{k,\Omega}\qquad(\varphi\in C_c^\infty(K)) .
\]
Then there is a sequence in $C_c^\infty(\Omega)$ that converges to $v$ in $\mathcal D'(X)$.
\item[(c)] Let $D$ be the space of all $\varphi\in C_c^\infty(X)$ that vanish outside $\Omega$. The set $C_c^\infty(\Omega)$ is dense in $D$. Every extendible distribution $u$ on $\Omega$ can be extended to $D$ in exactly one way such that for every compact set $K\subset X$ there are $C$ and $k$ with $|u(\varphi)|\le C\,\|\varphi\|_k$ for all $\varphi\in D$ with $\operatorname{supp}\varphi\subseteq K$. Every linear form on $D$ with this property comes from an extendible distribution.
\item[(d)] Let $v$ be a distribution on $X$ that is supported in $\overline\Omega$ and vanishes on $\Omega$. In local coordinates in which $\Omega$ is the set $x_n>0$, $v$ is a locally finite sum of distributions $h_i\otimes\delta^{(i)}(x_n)$ with $i\ge0$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $u$ be the distribution. We change the proof of Theorem~\ref{t:extendible}. If the support of $\varphi$ is contained in $\Omega$, then $\|\varphi\|_k=\|\varphi\|_{k,\Omega}$. So by the theorem of Hahn and Banach there are linear forms $v_j$ with $|v_j(\varphi)|\le C_j\|\varphi\|_{k_j,\Omega}$ that agree with $u$ on the functions whose support is contained in $\Omega$. The distribution $v(\varphi)=\sum v_j(\psi_j\varphi)$ vanishes for all $\varphi$ that are $0$ on $\Omega$.

(b) If $v$ satisfies the estimates, then it is a distribution, and $v(\varphi)=0$ if $\varphi=0$ on $\Omega$. Conversely let $\operatorname{supp}v\subseteq\overline\Omega$. With a partition of unity we see that it is enough to prove the estimate for $\varphi\in C_c^\infty(K)$, where $K$ is contained in the domain $U$ of coordinates in which $\Omega$ is the set $x_n>0$. Let $\chi\in C_c^\infty(U)$ be $1$ on $K$, and let $\varphi_1=\chi\,E(\varphi|_{\mathbb R^n_+})$. The functions $\varphi$ and $\varphi_1$ agree for $x_n>0$. So all derivatives of $\varphi-\varphi_1$ vanish on $\operatorname{supp}v$, and $v(\varphi)=v(\varphi_1)$ by Theorem~\ref{t:vanishing}. By Theorem~\ref{t:halfspaceextension}(b) with $p=\infty$ we get $|v(\varphi_1)|\le C\|\varphi_1\|_k\le C'\|\varphi\|_{k,\Omega}$.

For the last statement we may assume that $\operatorname{supp}v$ is a compact subset of $U$. Let $\rho\in C_c^\infty(\mathbb R^n_+)$ with $\int\rho\,dx=1$ and $\rho_\eps(x)=\eps^{-n}\rho(x/\eps)$. The functions $v*\rho_\eps$ converge to $v$, and for small $\eps$ their supports are compact subsets of $U\cap\Omega$.

(c) Let $\varphi\in D$. In local coordinates we have $\varphi=0$ for $x_n\le0$. So all derivatives of $\varphi$ vanish for $x_n=0$, and for every $N$ they are $O(x_n^N)$ for $x_n\to0$. Let $\theta\in C^\infty(\mathbb R)$ be a function with $\theta(t)=0$ for $t\le1$ and $\theta(t)=1$ for $t\ge2$. Then $\theta(x_n/\eps)\varphi$ converges to $\varphi$ in $C_c^\infty$ for $\eps\to0$. With a partition of unity this proves the first statement. If $v$ is a distribution on $X$ with $v|_\Omega=u$, then the restriction of $v$ to $D$ is the extension of $u$. If a linear form on $D$ has the given property, then its restriction to $C_c^\infty(\Omega)$ is an extendible distribution by Theorem~\ref{t:extendible}.

(d) This is Theorem~\ref{t:planesupport}(a).
\end{proof}

So the distributions that are supported in $\overline\Omega$ are the continuous linear forms on the space of the restrictions $\varphi|_\Omega$ of test functions $\varphi$ on $X$. These are the functions with compact support in $\overline\Omega$ that are smooth up to the boundary. The extendible distributions are the continuous linear forms on the space $D$ of the test functions that vanish on the boundary together with all derivatives. Both spaces depend only on the manifold $\overline\Omega$ with its boundary, but not on $X$. So we can speak of extendible and of supported distributions on every manifold with boundary.

If $\Omega$ has a smooth boundary that is not empty, then in (a) we cannot choose the supported distribution as a weakly continuous linear function $Au$ of $u$. For suppose that this is possible. Then $(Au)(\varphi)=u(B\varphi)$ with a continuous linear map $B:C_c^\infty(X)\to D$, and we have $B\varphi=\varphi$ for $\varphi\in D$ and $B\varphi=0$ if $\varphi=0$ on $\Omega$. So on $\Omega$ the function $\varphi-B\varphi$ depends only on the derivatives of $\varphi$ on $\partial\Omega$, and it has the same derivatives there. Hence we would get functions on $\Omega$ with prescribed derivatives at the boundary by a continuous linear map. This is impossible, by the argument after the proof of Theorem~\ref{t:whitneysmooth}. If we do not ask for the support, then there is such a choice in a half-space, namely $(Au)(\varphi)=u(R\varphi)$ with the map $R$ that we have defined after Theorem~\ref{t:halfspaceextension}.

\subsection*{Boundary values of solutions}

Let $Y\subseteq\mathbb R^{n-1}$ be open, let $J\subseteq\mathbb R$ be an interval with more than one point, and let $J^\circ$ be its interior. We write the points of $Y\times J$ as $(x',t)$. For $0\le k\le\infty$ let $C^k(J;\mathcal D'(Y))$ be the space of all functions $u:J\to\mathcal D'(Y)$ such that $t\mapsto u(t)(\varphi)$ belongs to $C^k(J)$ for every $\varphi\in C_c^\infty(Y)$. At an end point that belongs to $J$ we take the derivatives from one side. By Theorem~\ref{t:limits} the derivatives are given by functions $u^{(i)}:J\to\mathcal D'(Y)$. Let $\psi\in C^\infty(Y\times J)$ vanish for all $x'$ outside a compact set. By the same theorem $t\mapsto u(t)(\psi(\,\cdot\,,t))$ belongs to $C^k(J)$, and we can differentiate it by the product rule. The function $u$ gives the distribution $\varphi\mapsto\int_Ju(t)(\varphi(\,\cdot\,,t))\,dt$ on $Y\times J^\circ$.

\begin{theorem}\label{t:boundarydata}\tagat{0K42}\index{boundary values of solutions}\nobreak 
Let $P=\partial_t^m+\sum_{j<m}A_j\,\partial_t^j$, where the $A_j$ are differential operators in the variables $x'$ with coefficients in $C^\infty(Y\times J)$. Let $u$ be a distribution on $Y\times J^\circ$ that is the restriction of a distribution on a neighbourhood of $Y\times J$ in $\mathbb R^n$. If $Pu\in C^k(J;\mathcal D'(Y))$, then $u\in C^{k+m}(J;\mathcal D'(Y))$.
\end{theorem}

\begin{proof}
Let $f=Pu$. We may assume that $J$ is compact, and we fix a compact set $K\subset Y$. Let $T$ be the space of all $\psi\in C^\infty(Y\times J)$ that vanish for $x'\notin K$. For $\psi\in T$ and $j\ge0$ we define a distribution on $J^\circ$ by $h^j_\psi(\chi)=(\partial_t^ju)(\psi\chi)$ for $\chi\in C_c^\infty(J^\circ)$. Then
\begin{equation}\label{e:normalinduction}
(h^j_\psi)'=h^{j+1}_\psi+h^j_{\partial_t\psi} ,
\end{equation}
because $-\psi\chi'=-\partial_t(\psi\chi)+(\partial_t\psi)\chi$.

For $r\ge0$ let $B_r=C^r(J)$, and for $r<0$ let $B_r$ be the space of all sums of derivatives of orders at most $-r$ of functions in $C(J)$, as distributions on $J^\circ$. If $h\in B_r$, then $h'\in B_{r-1}$. If $h'\in B_r$, then $h\in B_{r+1}$, because two distributions on $J^\circ$ with the same derivative differ by a constant.

There are numbers $C$ and $l$ with $|h^0_\psi(\chi)|\le C\|\psi\chi\|_l$ for all $\psi\in T$ and $\chi\in C_c^\infty(J^\circ)$. By the Theorems \ref{t:extendible} and \ref{t:continuousstructure} $h^0_\psi$ is a derivative of order $l+2$ of a continuous function on $\mathbb R$. So there is an integer $r$ with $h^0_\psi\in B_r$ for all $\psi\in T$. Let $r$ be a number with this property and $r<k+m$. By \eqref{e:normalinduction} we have $h^j_\psi\in B_{r-j}$ for all $j\ge0$ and $\psi\in T$. The equation $Pu=f$ gives
\[
h^m_\psi=f(t)(\psi(\,\cdot\,,t))-\sum_{j<m}h^j_{{}^tA_j\psi}\in B_{r-m+1} ,
\]
because the first term belongs to $C^k(J)$ and $r-m+1\le k$. Now \eqref{e:normalinduction} for $j=m-1$ shows that $(h^{m-1}_\psi)'\in B_{r-m+1}$, and so $h^{m-1}_\psi\in B_{r-m+2}$. In the same way we get $h^j_\psi\in B_{r-j+1}$ for $j=m-2,\dots,0$. So $h^0_\psi\in B_{r+1}$ for all $\psi\in T$, and the property is true for $r+1$.

It follows that $h^0_\psi\in C^{k+m}(J)$ for all $\psi\in T$. For $\varphi\in C_c^\infty(Y)$ let $u(t)(\varphi)$ be the value of the function $h^0_\varphi$ at $t\in J$. This is the limit of $u(\varphi\otimes\chi_i)$ for a sequence of nonnegative functions $\chi_i\in C_c^\infty(J^\circ)$ with integral $1$ whose supports converge to $t$. So $u(t)$ is a distribution by Theorem~\ref{t:limits}(a), and $u$ is given by the function $t\mapsto u(t)$ in $C^{k+m}(J;\mathcal D'(Y))$.
\end{proof}

The proof also covers right-hand sides that are less regular in $t$. If $f=Pu$ is a sum $\sum_{i\le r}\partial_t^if_i$ with $f_i\in C(J;\mathcal D'(Y))$ and $r\le m$, then the distribution $\chi\mapsto f(\psi\chi)$ belongs to $B_{-r}$ for every $\psi\in T$, and the same induction gives $u\in C^{m-r}(J;\mathcal D'(Y))$.

If $J$ is open, then every distribution on $Y\times J$ satisfies the condition on $u$. If $J=[0,a)$, then the theorem says that $u$ and its derivatives have boundary values at $t=0$. A holomorphic function $f(x+it)$ on the half-plane $t>0$ satisfies $(\partial_t-i\partial_x)f=0$. If $|f(x+it)|\le Ct^{-N}$, then $f$ is extendible by Theorem~\ref{t:measureextension}, and we find again that $f$ has a boundary value; see \hyperref[s:boundaryvalues]{Section~5.9}. It is important that the plane $t=0$ is not characteristic, that is, that $P$ contains the term $\partial_t^m$ with a coefficient without zeros. The bounded function $\sin(1/t)$ is a solution of $\partial_1u=0$ for $t>0$ and has no boundary value.

\begin{corollary}\label{c:zeroextension}\tagat{0K43}\nobreak 
Let $X=Y\times(-a,a)$, let $P$ be as in Theorem~\ref{t:boundarydata} with coefficients in $C^\infty(X)$, and let $A_m=1$. For $v\in C([0,a);\mathcal D'(Y))$ let $v_0$ be the distribution $\varphi\mapsto\int_0^av(t)(\varphi(\,\cdot\,,t))\,dt$ on $X$.
\begin{enumerate}
\item[(a)] For $u\in C^m([0,a);\mathcal D'(Y))$ we have
\begin{equation}\label{e:boundarylayers}
P(u_0)=(Pu)_0+\sum_{j=1}^mA_j\sum_{l=0}^{j-1}u^{(l)}(0)\otimes\delta^{(j-1-l)}(t) .
\end{equation}
\item[(b)] Let $f\in C([0,a);\mathcal D'(Y))$ and $g_0,\dots,g_{m-1}\in\mathcal D'(Y)$. Let $v$ be a distribution on $X$ with $v=0$ for $t<0$ and $Pv=f_0+\sum_{l<m}g_l\otimes\delta^{(l)}(t)$. Then $v=u_0$ with a function $u\in C^m([0,a);\mathcal D'(Y))$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) By partial integration $\partial_t(u_0)=(\partial_tu)_0+u(0)\otimes\delta(t)$. By induction $\partial_t^j(u_0)$ is the sum of $(\partial_t^ju)_0$ and the terms $u^{(l)}(0)\otimes\delta^{(j-1-l)}(t)$ with $l<j$. We apply $A_j$ and add.

(b) By Theorem~\ref{t:boundarydata} the restriction of $v$ to the set $t>0$ is given by a function $u\in C^m([0,a);\mathcal D'(Y))$. Let $w=v-u_0$. The support of $w$ is contained in the plane $t=0$. So over a relatively compact open subset of $Y$ we have $w=\sum_{i\le N}w_i\otimes\delta^{(i)}(t)$. By (a) $Pw$ is a sum of terms $g'_l\otimes\delta^{(l)}(t)$ with $l<m$. But the coefficient of $\delta^{(N+m)}(t)$ in $Pw$ is $w_N$, and so $w_N=0$. It follows that $w=0$.
\end{proof}

In \eqref{e:boundarylayers} the coefficient of $\delta^{(m-1)}(t)$ is $u(0)$, and for $l<m$ the coefficient of $\delta^{(m-1-l)}(t)$ is the sum of $u^{(l)}(0)$ and derivatives of $u(0),\dots,u^{(l-1)}(0)$ with smooth coefficients. So the distributions $g_l$ in (b) and the boundary values $u^{(l)}(0)$, $l<m$, determine each other. Cauchy's problem
\[
Pu=f\quad\text{for }t>0,\qquad u^{(l)}(0)=h_l\quad\text{for }l<m
\]
is the same as the problem to find a distribution $v$ on $X$ with $v=0$ for $t<0$ for which $Pv$ is $f_0$ plus the double sum in \eqref{e:boundarylayers} with $h_l$ instead of $u^{(l)}(0)$. For the wave equation this is $\Box v=f_0+h_0\otimes\delta'(t)+h_1\otimes\delta(t)$.

\begin{example}\label{x:layerpotentials}\tagat{0K44}\nobreak 
Let $Z\subset\mathbb R^n$ be a compact smooth hypersurface with a unit normal field $\nu$ and the surface measure $\sigma$. For $h\in\mathcal D'(Z)$ let $h\sigma$ be the distribution $\varphi\mapsto h(\varphi|_Z)$ on $\mathbb R^n$, where we use $\sigma$ in order to identify the functions on $Z$ with the densities. Let $h_0,h_1\in\mathcal D'(Z)$, and let $w$ be a distribution with
\[
\Delta w=h_0\sigma+\operatorname{div}(h_1\nu\sigma)
\]
in a neighbourhood of $Z$. The points near $Z$ are $z+t\nu(z)$ with $z\in Z$ and small $|t|$. In local coordinates for $z$ together with $t$ we have $\Delta=\partial_t^2+b\,\partial_t+A$, where $A$ contains only derivatives with respect to $z$, and $b=\Delta t$ is the divergence of the field $\partial_t$. By Theorem~\ref{t:boundarydata} $w$ and $\partial_tw$ have boundary values $w_+$, $\partial_\nu w_+$ and $w_-$, $\partial_\nu w_-$ in $\mathcal D'(Z)$ on the two sides $t>0$ and $t<0$ of $Z$. We extend $w$ from the side $t>0$ by $0$. By \eqref{e:boundarylayers} the Laplace operator gives the layer
\[
\partial_\nu w_+\otimes\delta(t)+w_+\otimes\delta'(t)+b\,w_+\otimes\delta(t)=(\partial_\nu w_+)\,\sigma+\operatorname{div}(w_+\nu\sigma) .
\]
From the other side we get this layer for $w_-$ with the opposite sign. As in the proof of Corollary~\ref{c:zeroextension}(b) $w$ is the sum of the two extensions. So
\begin{equation}\label{e:layerjumps}
w_+-w_-=h_1,\qquad\partial_\nu w_+-\partial_\nu w_-=h_0 .
\end{equation}
Let $E$ be the fundamental solution of the Laplace operator. The potential $E*(h\sigma)$ of a simple layer has the same boundary values on both sides of $Z$, and its normal derivative jumps by $h$. The potential $-E*\operatorname{div}(h\nu\sigma)$ of a double layer, which is $\int_Z\frac{\partial E(x-y)}{\partial\nu(y)}\,h(y)\,d\sigma(y)$ for functions $h$, jumps by $-h$, and its normal derivative does not jump. This is true for all distributions $h$ on $Z$.
\end{example}

\subsection*{Functions with finite energy in a half-space}

Let $n\ge2$, and let $\langle\xi'\rangle=(1+|\xi'|^2)^{1/2}$ for $\xi'\in\mathbb R^{n-1}$. We write $\hat u(\xi',x_n)$ for the Fourier transform with respect to $x'$. For $u\in W^{1,2}(\mathbb R^n_+)$ let
\[
N(u)=\int_{x_n>0}\bigl(|u|^2+|\nabla u|^2\bigr)\,dx .
\]
Let $c_n$ be the area of the unit sphere in $\mathbb R^n$.

\begin{proposition}\label{p:halfspaceenergy}\tagat{0K45}\nobreak 
\begin{enumerate}
\item[(a)] There is exactly one continuous linear map $u\mapsto\gamma u$ from $W^{1,2}(\mathbb R^n_+)$ to $H^{1/2}(\mathbb R^{n-1})$ with $\gamma u=u(\,\cdot\,,0)$ for $u\in\mathcal S(\overline{\mathbb R}{}^n_+)$. For all $u\in W^{1,2}(\mathbb R^n_+)$ we have
\begin{equation}\label{e:energyidentity}
N(u)=\|\gamma u\|_{H^{1/2}}^2+(2\pi)^{1-n}\int\!\!\int_0^\infty\bigl|\langle\xi'\rangle\hat u+\partial_n\hat u\bigr|^2\,dx_n\,d\xi' .
\end{equation}
So $\|g\|_{H^{1/2}}^2$ is the minimum of $N(u)$ over all $u$ with $\gamma u=g$. The minimum is attained only for $\hat u(\xi',x_n)=e^{-\langle\xi'\rangle x_n}\hat g(\xi')$, and this function satisfies $\Delta u=u$.
\item[(b)] The Poisson integral $u$ of a function $g\in H^{1/2}(\mathbb R^{n-1})$ satisfies
\begin{align*}
\int_{x_n>0}|\nabla u|^2\,dx&=(2\pi)^{1-n}\int|\xi'|\,|\hat g(\xi')|^2\,d\xi'\\
&=\frac1{c_n}\iint\frac{|g(x')-g(y')|^2}{|x'-y'|^n}\,dx'\,dy' .
\end{align*}
\item[(c)] Let $F=(F_1,\dots,F_n)$ with $F_i\in L^2(\mathbb R^n_+)$ and $\operatorname{div}F\in L^2(\mathbb R^n_+)$. There is exactly one $F_\nu\in H^{-1/2}(\mathbb R^{n-1})$ with
\[
\int_{x_n>0}\bigl(\langle F,\nabla\varphi\rangle+\varphi\operatorname{div}F\bigr)\,dx=-F_\nu(\gamma\varphi)\qquad(\varphi\in W^{1,2}(\mathbb R^n_+)),
\]
and $\|F_\nu\|_{H^{-1/2}}^2\le\int_{x_n>0}\bigl(|F|^2+|\operatorname{div}F|^2\bigr)\,dx$. For $F_i\in\mathcal S(\overline{\mathbb R}{}^n_+)$ it is $F_n(\,\cdot\,,0)$. Every element of $H^{-1/2}(\mathbb R^{n-1})$ is $F_\nu$ for a field $F=\nabla u$ with $\Delta u=u$, and for these fields the inequality is an equality.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) For $u\in\mathcal S(\overline{\mathbb R}{}^n_+)$ and $\lambda=\langle\xi'\rangle$ we have $|\lambda\hat u+\partial_n\hat u|^2=\lambda^2|\hat u|^2+|\partial_n\hat u|^2+\lambda\,\partial_n|\hat u|^2$. The integral of the last term over $x_n>0$ is $-\lambda|\hat u(\xi',0)|^2$. We integrate over $\xi'$ and use Plancherel's formula, and get \eqref{e:energyidentity}. By Theorem~\ref{t:halfspaceextension}(b) $\mathcal S(\overline{\mathbb R}{}^n_+)$ is dense in $W^{1,2}(\mathbb R^n_+)$. So the restriction to $x_n=0$ extends by continuity to a map $\gamma$, and \eqref{e:energyidentity} is true for all $u$. The last integral is $0$ if and only if $\hat u(\xi',x_n)=e^{-\langle\xi'\rangle x_n}\hat g(\xi')$ with a function $\hat g$. For $g\in H^{1/2}(\mathbb R^{n-1})$ this function belongs to $W^{1,2}(\mathbb R^n_+)$, and $\gamma u=g$ by approximation.

(b) The Poisson integral is given by $\hat u=e^{-|\xi'|x_n}\hat g$; see \hyperref[s:potentials]{Section~7.2}. The integral of $|\xi'|^2|\hat u|^2+|\partial_n\hat u|^2$ over $x_n>0$ is $|\xi'||\hat g|^2$. This is the first equation. By Plancherel's formula the double integral is
\[
(2\pi)^{1-n}\int|\hat g(\xi')|^2\int_{\mathbb R^{n-1}}\frac{|e^{i\langle h,\xi'\rangle}-1|^2}{|h|^n}\,dh\,d\xi' .
\]
The inner integral is $\kappa|\xi'|$ with a constant $\kappa$. For $\xi'=(1,0,\dots,0)$ we integrate first over the other $n-2$ variables. This gives $\kappa=\frac{\pi^{(n-2)/2}}{\Gamma(n/2)}\int_{-\infty}^\infty\frac{2-2\cos t}{t^2}\,dt=\frac{2\pi^{n/2}}{\Gamma(n/2)}=c_n$.

(c) Let $l(\varphi)$ be the left-hand side. We have $l(\varphi)=0$ for $\varphi\in C_c^\infty(\mathbb R^n_+)$. Let $\varphi\in W^{1,2}(\mathbb R^n_+)$ with $\gamma\varphi=0$, and let $\varphi_0$ be the extension of $\varphi$ by $0$. By approximation we get $\partial_n\varphi_0=(\partial_n\varphi)_0+\gamma\varphi\otimes\delta(x_n)=(\partial_n\varphi)_0$ from \eqref{e:boundarylayers}. So $\varphi_0\in W^{1,2}(\mathbb R^n)$, and $\varphi_0$ is a limit in $W^{1,2}(\mathbb R^n)$ of functions in $C_c^\infty(\mathbb R^n_+)$, as in the proof of Theorem~\ref{t:boundaryduality}(b). Hence $l(\varphi)=0$. So $l(\varphi)$ depends only on $\gamma\varphi$. If we take the function $\varphi$ of (a) with the smallest $N(\varphi)$, then the inequality of Cauchy and Schwarz gives $|l(\varphi)|\le\bigl(\int(|F|^2+|\operatorname{div}F|^2)\,dx\bigr)^{1/2}\|\gamma\varphi\|_{H^{1/2}}$. This proves the first two statements, because $H^{-1/2}(\mathbb R^{n-1})$ is the dual space of $H^{1/2}(\mathbb R^{n-1})$. For smooth $F$ partial integration gives $F_\nu=F_n(\,\cdot\,,0)$. Let $\hat u=e^{-\langle\xi'\rangle x_n}\hat g$ and $F=\nabla u$. Then $\operatorname{div}F=u$, and the integral in the inequality is $\|g\|_{H^{1/2}}^2$. The Fourier transform of $F_\nu$ is $-\langle\xi'\rangle\hat g$. So $\|F_\nu\|_{H^{-1/2}}=\|g\|_{H^{1/2}}$, and every element of $H^{-1/2}(\mathbb R^{n-1})$ has this form.
\end{proof}

For example, if $u\in W^{1,2}(\mathbb R^n_+)$ and $\Delta u\in L^2(\mathbb R^n_+)$, then the normal derivative $\partial_nu$ has a boundary value in $H^{-1/2}(\mathbb R^{n-1})$.

\subsection*{The function $1/g$ on one side of a hypersurface}

In \hyperref[s:deltamaps]{Section~8.2} we have defined $(g+i0)^{-1}$ if $\nabla g\ne0$ on the zeros of $g$. We multiply it by the characteristic function $H(f)$ of the set $f>0$. The gradients of $f$ and $g$ may be parallel at common zeros.

\begin{proposition}\label{p:cutreciprocal}\tagat{01RF}\nobreak 
Let $f$ and $g$ be real functions in $C^\infty(X)$ with $\nabla f\ne0$ on $Z=\{f=0\}$ and $\nabla g\ne0$ on $\{g=0\}$. Let $\log|g|$ be locally integrable with respect to the surface measure of $Z$. Then the functions $H(f)/(g+i\eps)$ converge in $\mathcal D'(X)$ for $\eps\to0$, $\eps>0$. Let $L=\log|g|+\pi i\,H(-g)$, and let $V$ be a real smooth vector field with $Vg=1$ on an open set $U$. On $U$ the limit is
\begin{equation}\label{e:cutreciprocal}
V\bigl(H(f)\,L\bigr)-(Vf)\,L\,\delta(f) ,
\end{equation}
where $L\,\delta(f)$ is the measure with the density $L$ with respect to $\delta(f)$. If $\log|g|$ is not locally integrable with respect to the surface measure of $Z$, then the functions $H(f)/(g+i\eps)$ do not converge in $\mathcal D'(X)$.
\end{proposition}

\begin{proof}
Where $g\ne0$, the functions converge uniformly on compact sets. Near a zero of $g$ there is a field $V$ with $Vg=1$. Let $L_\eps=\log(g+i\eps)$ with the principal value of the logarithm. Then $VL_\eps=1/(g+i\eps)$ and $VH(f)=(Vf)\,\delta(f)$, and by the product rule
\[
\frac{H(f)}{g+i\eps}=V\bigl(H(f)\,L_\eps\bigr)-(Vf)\,L_\eps\,\delta(f) .
\]
We have $L_\eps\to L$ where $g\ne0$, and so almost everywhere on $X$ and almost everywhere on $Z$. If $|g+i\eps|<1$, then $|\log|g+i\eps||\le|\log|g||$. Otherwise $0\le\log|g+i\eps|\le\log(|g|+1)$ for $\eps\le1$. So $|L_\eps|$ is bounded on compact sets by a constant plus $|\log|g||$, and this function is locally integrable on $X$, because $\nabla g\ne0$ on the zeros of $g$, and on $Z$ by assumption. By Lebesgue's theorem on dominated convergence $L_\eps\to L$ in $L^1_{\rm loc}(X)$ and in $L^1_{\rm loc}(Z)$.

Now suppose that there is a point $a\in Z$ such that $\log|g|$ is not integrable over any neighbourhood of $a$ in $Z$. Then $g(a)=0$, and $\nabla g(a)$ is a multiple of $\nabla f(a)$; otherwise the restriction of $g$ to $Z$ would have a gradient $\ne0$ at $a$. Let $Vg=1$ near $a$. Then $(Vf)(a)\ne0$. Let $\varphi\ge0$ be a test function with $\varphi(a)>0$ whose support is so close to $a$ that on it $Vf$ has a constant sign and $|g|<\frac12$. For $\eps\to0$ the functions $\log|g+i\eps|$ decrease to $\log|g|$. So by the theorem on monotone convergence the integral of $(Vf)\,\varphi\,\log|g+i\eps|$ with respect to $\delta(f)$ converges to $\infty$ or to $-\infty$. But $V(H(f)\,L_\eps)$ has a limit in $\mathcal D'$, because $L_\eps\to L$ in $L^1_{\rm loc}(X)$ as before. So the functions $H(f)/(g+i\eps)$ do not converge.
\end{proof}

For example, let $n=2$, $f(x)=x_2$ and $g(x)=x_2+x_1^{2q}$ with $q\ge1$. The curves $f=0$ and $g=0$ touch at the point $0$. Here the limit is the locally integrable function that is $1/g$ for $x_2>0$ and $0$ for $x_2<0$. For $g(x)=x_2+e^{-1/|x_1|}$ there is no limit, because $\log|g|=-1/|x_1|$ for $x_2=0$.

\subsection*{Notes}

The names of the two kinds of distributions are from H\"ormander \cite[Appendix~B.2]{HorIII}, where Theorem~\ref{t:boundaryduality}(b), (c) and the corresponding facts for the spaces $H^s$ are proved. Seeley \cite{See64} constructed an extension operator with numbers $c_j$ for $j\ge0$ that satisfy \eqref{e:seeley} for $q\ge0$; it is continuous in all $C^k$ norms. For finitely many derivatives such reflections are older; see the introduction of \cite{LuYa22}. Lu and Yao showed there by an iteration that there are numbers $c_j$, $j\in\mathbb Z$, for which \eqref{e:seeley} is true for all integers $q$, and they proved that the operator is continuous in all Besov and Triebel-Lizorkin spaces. The numbers in Lemma~\ref{l:seeley} are the limits for $M\to\infty$ of the solutions of the finite systems $\sum_{|j|\le M}c_j\,(-4^j)^q=1$, $|q|\le M$. For such systems Lu and Yao write down the solution by Cramer's rule \cite[(14)]{LuYa22}, which is Seeley's method. In this way we also find that $C=2\prod_{i\ge1}(1+4^{-i})^2/(1-4^{-i})^2$.

Theorem~\ref{t:boundarydata} is \cite[Theorems 4.4.8 and 4.4.8$'$]{HorI}, where the solution is written as a sum of derivatives of continuous functions. In the second of these theorems the coefficients have to be smooth up to the end points of the interval. For example, the function $2+\sin(\log t)$ satisfies the equation $u'+au=0$ on the interval $(0,1)$ with a smooth coefficient $a$, but it has no limit for $t\to0$. A version for the spaces $H^s$ is \cite[Theorem~B.2.9]{HorIII}.

Proposition~\ref{p:halfspaceenergy}(a) is the simplest case of the theorem on the boundary values of functions in $H^s$ \cite[Theorem~B.2.7]{HorIII}. For the unit disc the second formula in (b) is due to Douglas, who used it to solve Plateau's problem \cite{Dou31}. For the unit ball in $\mathbb R^n$ the same formula is true with the same constant $1/c_n$ \cite[Theorem~2.2]{YaQi24}. We do not know a source for Proposition~\ref{p:cutreciprocal}.

\chapter{The subject today}

The theory of distributions is still growing. In the first section we prove the reconstruction theorem, which Hairer found when he solved nonlinear equations with random forces. It says when a family of distributions, one for every point, fits together to one distribution. In the second section we describe what was proved in the year 2026 with distributions or about them, and we collect questions that this book leaves open.

\section{The reconstruction theorem}\label{s:reconstruction}

Near every point a smooth function is described by a Taylor polynomial, and Whitney's theorem says which families of polynomials belong to a function. In this section we replace the polynomials by distributions. For every point $x$ a distribution $F_x$ is given, and we ask for one distribution $f$ that is close to $F_x$ near $x$, for every $x$. Hairer answered this question in 2014, when he solved differential equations with random terms. The theorem itself belongs to the theory of distributions. We give a short proof with partitions of unity. Then we use the theorem in order to multiply distributions by functions that are not smooth.

Let $X\subseteq\mathbb R^n$ be open, and let $B$ be the open unit ball in $\mathbb R^n$. For a function $\psi$ on $\mathbb R^n$, $x\in\mathbb R^n$ and $\eps>0$ let
\[
\psi_x^\eps(y)=\eps^{-n}\,\psi\Bigl(\frac{y-x}\eps\Bigr) .
\]
The integral of $\psi_x^\eps$ does not depend on $x$ and $\eps$. If $\psi\in C_c^\infty(B)$, then $\psi_x^\eps(y)=0$ for $|y-x|\ge\eps$. In the estimates of this section $K$ is a compact subset of $X$, and $\eps_0\in(0,1]$ is a number that is smaller than the distance between $K$ and $\mathbb R^n\setminus X$.

\subsection*{The theorem}

For every $x\in X$ let a distribution $F_x$ on $X$ be given.

\begin{theorem}\label{t:reconstruction}\tagat{0K66}\index{Hairer's reconstruction theorem}\nobreak 
Let $\gamma\in\mathbb R$, and let $r\ge0$ be an integer with $r>-\gamma$.
\begin{enumerate}
\item[(a)] \textup{(Hairer)} Suppose that for every $K$ there are numbers $C$ and $\eps_0$ with
\begin{equation}\label{e:coherence}
|(F_y-F_x)(\psi_x^\eps)|\le C\,\eps^\gamma\,\|\psi\|_r
\end{equation}
for all $x,y\in K$ with $|x-y|\le\eps\le\eps_0$ and all $\psi\in C_c^\infty(B)$. Then there is a distribution $f$ on $X$ such that for every $K$ there are numbers $C$ and $\eps_0$ with
\begin{equation}\label{e:reconstruction}
|(f-F_x)(\psi_x^\eps)|\le C\,\eps^\gamma\,\|\psi\|_r
\end{equation}
for all $x\in K$, $0<\eps\le\eps_0$ and $\psi\in C_c^\infty(B)$. Here for $\gamma=0$ the factor $\eps^\gamma$ is replaced by $1+\log\frac1\eps$. We can choose $f$ as a linear function of the family $(F_x)$.
\item[(b)] If $\gamma>0$, then $f$ is unique. It is even the only distribution for which $(f-F_x)(\psi_x^\eps)$ converges to $0$ for $\eps\to0$, uniformly on every $K$, for one function $\psi\in C_c^\infty(B)$ with $\int\psi\,dx\ne0$.
\item[(c)] Conversely, let $f$ be a distribution with \eqref{e:reconstruction}, where $\gamma\in\mathbb R$ and $r\ge0$ are arbitrary and the factor is $\eps^\gamma$ for $\gamma=0$ too. Then \eqref{e:coherence} is true.
\end{enumerate}
\end{theorem}

So for $\gamma\ne0$ the condition \eqref{e:coherence} is necessary and sufficient. It says that $F_x$ and $F_y$ agree up to $O(\eps^\gamma)$ if we look at them on the scale $\eps$ near two points with a distance of at most $\eps$.

\begin{proof}
(a) Let $\chi\in C_c^\infty(\mathbb R^n)$ be a function with $\chi(y)=0$ for $|y|\ge\sqrt n$ and $\sum_{p\in\mathbb Z^n}\chi(y-p)=1$ for all $y$. For $k\ge0$ let $\Lambda_k=2^{-k}\mathbb Z^n$ and $\chi_{k,p}(y)=\chi(2^k(y-p))$. We set $F_p=0$ for $p\notin X$, and
\[
S_k=\sum_{p\in\Lambda_k}\chi_{k,p}F_p .
\]
These are distributions on $X$. Since the sum of all $\chi_{k,p}$ and the sum of all $\chi_{k+1,q}$ are $1$, we have
\[
D_k=S_{k+1}-S_k=\sum_{p\in\Lambda_k}\sum_{q\in\Lambda_{k+1}}u_{pq},\qquad u_{pq}=\chi_{k,p}\,\chi_{k+1,q}\,(F_q-F_p) .
\]

Let $x\in K$, $\psi\in C_c^\infty(B)$ and $0<\eps\le\eps_0$, and let $m$ be the integer with $2^{-m}\le\eps<2^{1-m}$. We choose $\eps_0$ so small that all points $p$ and $q$ that we need belong to a compact neighbourhood $K'$ of $K$, and that we can apply \eqref{e:coherence} to them. In the estimates $C$ is a number that does not depend on $x$, $\psi$, $\eps$, $k$, $p$ and $q$.

First we have
\begin{equation}\label{e:firstsum}
|(S_m-F_x)(\psi_x^\eps)|\le C\,\eps^\gamma\,\|\psi\|_r .
\end{equation}
For $S_m-F_x$ is the sum of the distributions $\chi_{m,p}(F_p-F_x)$, and $\chi_{m,p}\,\psi_x^\eps$ can be different from $0$ only if $|p-x|<\delta$ with $\delta=2\sqrt n\,\eps$. This function is $\omega_x^\delta$ with $\omega(w)=(2\sqrt n)^n\chi(2^m(x+\delta w-p))\,\psi(2\sqrt n\,w)$, and $\|\omega\|_r\le C\|\psi\|_r$. So \eqref{e:coherence} gives the estimate for every term, and at most $C$ terms are different from $0$.

Now let $k\ge m$, and let $\omega$ be a smooth function near the ball $|w|\le\sqrt n$. We write $\|\omega\|_r$ for its norm in $C^r$ of this ball. Then
\begin{equation}\label{e:smallpiece}
\bigl|u_{pq}\bigl(\omega(2^k(\,\cdot\,-p))\bigr)\bigr|\le C\,2^{-k(n+\gamma)}\,\|\omega\|_r .
\end{equation}
For if $u_{pq}\ne0$, then $|p-q|<\delta$ with $\delta=2\sqrt n\,2^{-k}$. The product of $\chi_{k,p}\,\chi_{k+1,q}$ and the function $y\mapsto\omega(2^k(y-p))$ is $\delta^n\sigma_p^\delta$ with
\[
\sigma(w)=\chi(2\sqrt n\,w)\,\chi\bigl(4\sqrt n\,w+2^{k+1}(p-q)\bigr)\,\omega(2\sqrt n\,w) ,
\]
and $\|\sigma\|_r\le C\|\omega\|_r$. So \eqref{e:smallpiece} follows from \eqref{e:coherence}.

\emph{The case $\gamma>0$.} We apply \eqref{e:smallpiece} to $\omega(w)=\psi_x^\eps(p+2^{-k}w)$. Since $2^{-k}\le\eps$, we have $\|\omega\|_r\le C\eps^{-n}\|\psi\|_r$. At most $C(2^k\eps)^n$ of the numbers $u_{pq}(\psi_x^\eps)$ are different from $0$. So
\[
|D_k(\psi_x^\eps)|\le C\,2^{-k\gamma}\,\|\psi\|_r\qquad(k\ge m) .
\]
Every test function on $X$ is a finite sum of functions $\psi_x^\eps$. So the distributions $S_k$ converge to a distribution $f$, and $f-F_x=(S_m-F_x)+\sum_{k\ge m}D_k$. With \eqref{e:firstsum} we get \eqref{e:reconstruction}.

\emph{The case $\gamma\le0$.} Now $r\ge1$, and the sequence $S_k$ need not converge. Therefore we subtract smooth functions $M_k$ from the distributions $D_k$. We choose functions $\vartheta_\beta\in C_c^\infty(B)$, $|\beta|<r$, such that the integral of $w^\kappa\vartheta_\beta(w)$ is $1$ for $\kappa=\beta$ and $0$ for all other $\kappa$ with $|\kappa|<r$. This is possible, because the functions $w^\kappa$ are linearly independent on $B$. If the ball $|y-p|\le\sqrt n\,2^{-k}$ is contained in $X$, let
\[
M_{pq}(y)=2^{kn}\sum_{|\beta|<r}u_{pq}\bigl((2^k(\,\cdot\,-p))^\beta\bigr)\,\vartheta_\beta(2^k(y-p)) .
\]
For the other $p$ let $M_{pq}=0$. Let $M_k$ be the sum of all $M_{pq}$. The distributions $u_{pq}$ and $M_{pq}$ have the same values at all polynomials of degree less than $r$, and by \eqref{e:smallpiece} $|M_{pq}|\le C2^{-k\gamma}$. Let $k\ge m$, and let $P$ be the Taylor polynomial of $\psi_x^\eps$ at $p$ of degree $r-1$. By Taylor's formula the function $\omega(w)=(\psi_x^\eps-P)(p+2^{-k}w)$ satisfies $\|\omega\|_r\le C\eps^{-n}(2^{-k}/\eps)^r\|\psi\|_r$. So
\[
|(u_{pq}-M_{pq})(\psi_x^\eps)|=|(u_{pq}-M_{pq})(\psi_x^\eps-P)|\le C\,2^{-k(n+\gamma)}\,\eps^{-n}\,(2^{-k}/\eps)^r\,\|\psi\|_r ,
\]
and the sum over $p$ and $q$ is
\[
|(D_k-M_k)(\psi_x^\eps)|\le C\,2^{-k\gamma}\,(2^{-k}/\eps)^r\,\|\psi\|_r\qquad(k\ge m) .
\]
Since $r+\gamma>0$, the series $f=S_0+\sum_{k\ge0}(D_k-M_k)$ converges in $\mathcal D'(X)$. We have
\[
f-F_x=(S_m-F_x)-\sum_{k<m}M_k+\sum_{k\ge m}(D_k-M_k) .
\]
The value of the last sum at $\psi_x^\eps$ is at most $C\eps^\gamma\|\psi\|_r$. Near $K$ we have $|M_k|\le C2^{-k\gamma}$ for all $k$. So the functions $\sum_{k<m}M_k$ are bounded there by $C\eps^\gamma$ if $\gamma<0$, and by $C(1+\log\frac1\eps)$ if $\gamma=0$. With \eqref{e:firstsum} we get \eqref{e:reconstruction}. In both cases $f$ is a linear function of the family $(F_x)$.

(b) Let $u$ be the difference of two such distributions. Then $u(\psi_x^\eps)\to0$ for $\eps\to0$, uniformly for $x$ in compact sets. But by Theorem~\ref{t:regularization}(a) these functions of $x$ converge to $(\int\psi\,dx)\,u$ in the sense of distributions. So $u=0$.

(c) Let $|x-y|\le\eps$. Then $\psi_x^\eps=\omega_y^{2\eps}$ with $\omega(w)=2^n\psi\bigl(2w+\frac{y-x}\eps\bigr)$. This function belongs to $C_c^\infty(B)$, and $\|\omega\|_r\le2^{n+r}\|\psi\|_r$. So for small $\eps$
\[
|(F_y-F_x)(\psi_x^\eps)|\le|(f-F_x)(\psi_x^\eps)|+|(f-F_y)(\omega_y^{2\eps})|\le C\,\eps^\gamma\,\|\psi\|_r .\qedhere
\]
\end{proof}

If $\gamma>0$, then the proof also gives a bound for the constant in \eqref{e:reconstruction}: it is at most $C'C_1$, where $C_1$ is the constant in \eqref{e:coherence} for the neighbourhood $K'$, and $C'$ and the new $\eps_0$ do not depend on the family $(F_x)$. If $\gamma\le0$, then $f$ is not unique, because we can add every distribution $g$ with $|g(\psi_x^\eps)|\le C\eps^\gamma\|\psi\|_r$. If we change the coordinates, then $\psi_x^\eps$ becomes a function $\omega_x^{c\eps}$ with $\|\omega\|_r\le C\|\psi\|_r$. So the condition \eqref{e:coherence} does not depend on the coordinates. Therefore the theorem is true on manifolds: we apply it in coordinate patches and put the results together with a partition of unity.

\begin{example}\label{x:reconstruction}\tagat{0K67}\nobreak 
(1) Let $\gamma>0$, and let $F_x$ be a polynomial of degree less than $\gamma$ for every $x\in X$. We set $f_\kappa(x)=\partial^\kappa F_x(x)$. Then
\[
F_y(x+\eps w)-F_x(x+\eps w)=\sum_{|\kappa|<\gamma}\bigl(\partial^\kappa F_y(x)-f_\kappa(x)\bigr)\,\eps^{|\kappa|}\,\frac{w^\kappa}{\kappa!} .
\]
On a space of polynomials in $w$ of bounded degree all norms are equivalent. So \eqref{e:coherence} says that $|f_\kappa(x)-\partial^\kappa F_y(x)|\le C|x-y|^{\gamma-|\kappa|}$ for $|\kappa|<\gamma$ and $x,y\in K$, $|x-y|\le\eps_0$. It follows that $f_0$ has the continuous derivatives $\partial^\kappa f_0=f_\kappa$, and that $|f_0(z)-F_x(z)|\le C|z-x|^\gamma$. Hence $f=f_0$, and $F_x$ is the Taylor polynomial of $f$ at $x$. This is the converse of Taylor's formula.

(2) For $\gamma=0$ the logarithm in \eqref{e:reconstruction} is necessary. Let $F_x(y)=\log\frac1{|x-y|}$ on $\mathbb R^n$. For $|x-y|\le\eps$ and $a=(y-x)/\eps$ we have
\[
(F_y-F_x)(\psi_x^\eps)=\int\bigl(\log|w|-\log|w-a|\bigr)\,\psi(w)\,dw ,
\]
and this is bounded by $C\|\psi\|_0$. So \eqref{e:coherence} is true with $\gamma=0$ and $r=1$. Let $\psi\ge0$ and $\int\psi\,dx=1$. Then $F_x(\psi_x^\eps)\ge\log\frac1\eps$. If $(f-F_x)(\psi_x^\eps)$ were bounded for $x\in K$ and $\eps\to0$, then $f(\psi_x^\eps)$ would converge to $\infty$ uniformly on $K$. But these functions of $x$ converge to $f$ in the sense of distributions.
\end{example}

\subsection*{One test function is enough}

In applications one would like to test only one function $\varphi$ in place of all functions $\psi$. This is possible by the following lemma.

\begin{lemma}\label{l:onetestfunction}\tagat{0K68}\nobreak 
Let $\varphi\in C_c^\infty(B)$ with $\int\varphi\,dx\ne0$, and let $r\ge1$ be an integer. There are numbers $\lambda_1,\dots,\lambda_r\in(0,\frac14]$ and $C$ such that for every distribution $u$ on the ball $|x|<3$
\[
|u(\psi)|\le C\,\|\psi\|_r\,\sum_{k=0}^\infty2^{-kr}\,\max_i\,\sup_{|z|\le2}\bigl|u\bigl(\varphi_z^{2^{-k}\lambda_i}\bigr)\bigr|\qquad(\psi\in C_c^\infty(B)) .
\]
\end{lemma}

\begin{proof}
We may assume that $\int\varphi\,dx=1$. Let $\lambda_1,\dots,\lambda_r\in(0,\frac14]$ be different numbers. There are numbers $a_1,\dots,a_r$ with $\sum a_i=1$ and $\sum a_i\lambda_i^j=0$ for $1\le j<r$. The function $\eta=\sum a_i\varphi_0^{\lambda_i}$ vanishes for $|x|\ge\frac14$. We have $\int\eta\,dx=1$ and $\int x^\beta\eta\,dx=0$ for $0<|\beta|<r$. Let $h_k(z)=u(\eta_z^{2^{-k}})$ and
\[
a_k(x)=\int h_k(z)\,\eta_x^{2^{1-k}}(z)\,dz\qquad(k\ge0,\ |x|\le1) .
\]
Then $a_k(x)=u(\varrho_x^{2^{-k}})$, where $\varrho$ is the convolution of $\eta$ and $\eta_0^2$. By Theorem~\ref{t:regularization} $\int a_k\psi\,dx\to u(\psi)$ for $k\to\infty$. Since the convolution is commutative, we can exchange the two scales in $a_{k+1}$, and we get
\[
a_{k+1}(x)-a_k(x)=\int h_k(z)\,\theta_k(z-x)\,dz,\qquad\theta_k=\eta_0^{2^{-k-1}}-\eta_0^{2^{1-k}} .
\]
The integrals of $w^\beta\theta_k(w)$ are $0$ for all $\beta$ with $|\beta|<r$. So by Taylor's formula the function $g_k(z)=\int\theta_k(z-x)\psi(x)\,dx$ is bounded by $C2^{-kr}\|\psi\|_r$, and it vanishes for $|z|\ge\frac32$. The sum of $\int a_0\psi\,dx$ and of the integrals $\int h_kg_k\,dz$ for all $k\ge0$ is $u(\psi)$. This proves the lemma, because $|h_k(z)|\le\sum|a_i|\,|u(\varphi_z^{2^{-k}\lambda_i})|$.
\end{proof}

If we move the origin to $x$ and change the scale, we get the estimate of $u(\psi_x^\eps)$ by the numbers $u(\varphi_z^{2^{-k}\lambda_i\eps})$ with $|z-x|\le2\eps$.

\begin{theorem}\label{t:onetestfunction}\tagat{0K69}\nobreak 
Let $\varphi\in C_c^\infty(B)$ with $\int\varphi\,dx\ne0$.
\begin{enumerate}
\item[(a)] Let $\alpha\le0$ and $\gamma\ge\alpha$. Suppose that for every $K$ there are $C$ and $\eps_0$ with
\begin{equation}\label{e:onetestcoherence}
|(F_y-F_x)(\varphi_x^\eps)|\le C\,\eps^\alpha\,(|x-y|+\eps)^{\gamma-\alpha}
\end{equation}
for all $x,y\in K$ with $|x-y|\le\eps_0$ and $0<\eps\le\eps_0$. Then \eqref{e:coherence} is true for every integer $r>-\alpha$. Conversely, \eqref{e:coherence} with $r>-\gamma$ implies \eqref{e:onetestcoherence} with $\alpha=-n-r$.
\item[(b)] Let $\alpha<0$, let $u$ be a distribution on $X$, and suppose that for every $K$ there are $C$ and $\eps_0$ with $|u(\varphi_x^\eps)|\le C\eps^\alpha$ for $x\in K$ and $0<\eps\le\eps_0$. Let $r$ be an integer with $r>-\alpha$. Then for every $K$ there are $C$ and $\eps_0$ with
\begin{equation}\label{e:negativeholder}
|u(\psi_x^\eps)|\le C\,\eps^\alpha\,\|\psi\|_r\qquad(x\in K,\ 0<\eps\le\eps_0,\ \psi\in C_c^\infty(B)) .
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(b) follows from Lemma~\ref{l:onetestfunction}, because $\sum_k2^{-kr}(2^{-k}\eps)^\alpha\le C\eps^\alpha$ for $r>-\alpha$. (a) Let $|x-y|\le\eps$ and $u=F_y-F_x$. For $|z-x|\le2\eps$ and $\delta\le\eps$ we have
\[
|u(\varphi_z^\delta)|\le|(F_y-F_z)(\varphi_z^\delta)|+|(F_x-F_z)(\varphi_z^\delta)|\le C\,\delta^\alpha\,\eps^{\gamma-\alpha} .
\]
Lemma~\ref{l:onetestfunction} gives $|u(\psi_x^\eps)|\le C\|\psi\|_r\sum_k2^{-kr}2^{-k\alpha}\eps^\gamma\le C\eps^\gamma\|\psi\|_r$. For the converse let $\delta=|x-y|+\eps$. Then $\varphi_x^\eps=\omega_x^\delta$ with $\omega(w)=(\delta/\eps)^n\varphi(\delta w/\eps)$ and $\|\omega\|_r\le(\delta/\eps)^{n+r}\|\varphi\|_r$. So the left side of \eqref{e:onetestcoherence} is at most $C(\delta/\eps)^{n+r}\delta^\gamma$ for small $\delta$.
\end{proof}

\subsection*{Hölder spaces with negative exponents}

For $\alpha<0$ let $C^\alpha(X)$ be the space of all distributions $u$ on $X$ for which \eqref{e:negativeholder} is true, where $r$ is the smallest integer with $r>-\alpha$. For $\alpha>0$, $\alpha\notin\mathbb N$, let $C^\alpha(X)$ be the space of all functions $f$ on $X$ that have continuous derivatives of order $j$ for all $j<\alpha$, such that the derivatives of the largest order $j<\alpha$ are H\"older continuous with the exponent $\alpha-j$ on every compact set. For every $K$ the best constant in \eqref{e:negativeholder} is a seminorm on $C^\alpha(X)$, if we fix $\eps_0$. For $\alpha>0$ we use the maximum of the derivatives and the best constant in the condition of H\"older on $K$. Convergence in $C^\alpha(X)$ means convergence in all these seminorms.

For example, $\delta\in C^{-n}(\mathbb R^n)$. For $\alpha<0$ and $a\in C^\infty(X)$ the maps $u\mapsto au$ and $u\mapsto\partial_ju$ are continuous from $C^\alpha(X)$ to $C^\alpha(X)$ and to $C^{\alpha-1}(X)$, since $(au)(\psi_x^\eps)=u\bigl((a(x+\eps\,\cdot\,)\psi)_x^\eps\bigr)$ and $(\partial_ju)(\psi_x^\eps)=-\eps^{-1}u((\partial_j\psi)_x^\eps)$.

\begin{proposition}\label{p:holdergradient}\tagat{0K6A}\nobreak 
Let $0<\beta<1$. A distribution $v$ on $X$ is a function in $C^\beta(X)$ if and only if $\partial_jv\in C^{\beta-1}(X)$ for $j=1,\dots,n$. If $v\in C^\beta(X)$ and $|\partial_jv(\psi_x^\eps)|\le A\,\eps^{\beta-1}\|\psi\|_1$ for all $j$, all $\psi\in C_c^\infty(B)$, all $x$ on the segment from $s$ to $t$ and $0<\eps\le|s-t|$, then $|v(s)-v(t)|\le CA\,|s-t|^\beta$ with a number $C$ that depends only on $n$ and $\beta$.
\end{proposition}

\begin{proof}
If $v\in C^\beta(X)$, then $\partial_jv(\psi_x^\eps)=-\eps^{-1}\int(v(y)-v(x))(\partial_j\psi)_x^\eps(y)\,dy=O(\eps^{\beta-1})\|\psi\|_1$. Conversely, let $\partial_jv\in C^{\beta-1}(X)$ for all $j$. We choose $\psi\in C_c^\infty(B)$ with $\int\psi\,dx=1$. Let $\psi_{(j)}(w)=w_j\psi(w)$. The derivative of $\psi_x^\eps(y)$ with respect to $\eps$ is $-\sum_j\partial_{y_j}(\psi_{(j)})_x^\eps(y)$. So
\[
\frac d{d\eps}\,v(\psi_x^\eps)=\sum_j\partial_jv\bigl((\psi_{(j)})_x^\eps\bigr),\qquad\frac\partial{\partial x_j}\,v(\psi_x^\eps)=\partial_jv(\psi_x^\eps) .
\]
The first derivative is $O(\eps^{\beta-1})$. So the functions $x\mapsto v(\psi_x^\eps)$ converge uniformly on compact sets, their limit is $v$, and $|v(x)-v(\psi_x^\eps)|\le CA\eps^\beta$ if $A$ is the constant in the estimate of the $\partial_jv$. The second derivative gives $|v(\psi_s^\eps)-v(\psi_t^\eps)|\le CA\,|s-t|\,\eps^{\beta-1}$. For $\eps=|s-t|$ we get the last statement, and it shows that $v\in C^\beta(X)$.
\end{proof}

\subsection*{Products}

By Theorem~\ref{t:ckproduct} a distribution of order at most $k$ can be multiplied by functions in $C^k(X)$. If we measure the singularity by the spaces $C^\beta(X)$, then we need fewer derivatives.

\begin{theorem}\label{t:youngproduct}\tagat{0K6B}\index{Young's product}\nobreak 
Let $\alpha>0$, $\alpha\notin\mathbb N$, and $\beta<0$. Let $r$ be the smallest integer with $r>-\beta$. For $f\in C^\alpha(X)$ let $T_xf(y)=\sum_{|\kappa|<\alpha}\partial^\kappa f(x)\,(y-x)^\kappa/\kappa!$.
\begin{enumerate}
\item[(a)] Let $\alpha+\beta>0$. For $f\in C^\alpha(X)$ and $g\in C^\beta(X)$ there is exactly one distribution $fg$ on $X$ such that for every $K$ there are $C$ and $\eps_0$ with
\begin{equation}\label{e:youngproduct}
\bigl|\bigl(fg-(T_xf)g\bigr)(\psi_x^\eps)\bigr|\le C\,\eps^{\alpha+\beta}\,\|\psi\|_r
\end{equation}
for all $x\in K$, $0<\eps\le\eps_0$ and $\psi\in C_c^\infty(B)$. The map $(f,g)\mapsto fg$ is bilinear and continuous from $C^\alpha(X)\times C^\beta(X)$ to $C^\beta(X)$. For $f\in C^\infty(X)$ it is the usual product.
\item[(b)] Let $\alpha+\beta>0$. With the regularizations of Theorem~\textup{\ref{t:regularization}} we have $(f*\rho_\eps)(g*\rho_\eps)\to fg$ in the sense of distributions. If $f\in C^k(X)$ and the order of $g$ is at most $k$, then $fg$ is the product of Theorem~\textup{\ref{t:ckproduct}}. If $\alpha+\beta>1$, then $\partial_j(fg)=(\partial_jf)g+f\,\partial_jg$.
\item[(c)] Let $\alpha+\beta\le0$. There are trigonometric polynomials $f_N$ and $g_N$ on $\mathbb R$ with $f_N\to0$ in $C^\alpha(\mathbb R)$, $g_N\to0$ in $C^\beta(\mathbb R)$ and $f_Ng_N\to1$ in $\mathcal D'(\mathbb R)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $|x-y|\le\eps$ and $Q(w)=(T_yf-T_xf)(x+\eps w)$. By Taylor's formula for $\partial^\kappa f$ the numbers $\partial^\kappa(T_yf)(x)-\partial^\kappa f(x)$ are $O(|x-y|^{\alpha-|\kappa|})$. So the coefficients of the polynomial $Q$ are $O(\eps^\alpha)$, and with $F_x=(T_xf)g$ we get
\[
|(F_y-F_x)(\psi_x^\eps)|=|g((Q\psi)_x^\eps)|\le C\,\eps^\beta\,\|Q\psi\|_r\le C\,\eps^{\alpha+\beta}\,\|\psi\|_r .
\]
Therefore Theorem~\ref{t:reconstruction} gives the distribution $fg$ and its uniqueness. The constants are products of a seminorm of $f$ and a seminorm of $g$. The same is true for the constant in the estimate $|((T_xf)g)(\psi_x^\eps)|\le C\eps^\beta\|\psi\|_r$. So $fg\in C^\beta(X)$, and the bilinear map is continuous. If $f$ is smooth, then the functions $w\mapsto(f-T_xf)(x+\eps w)$ are $O(\eps^\alpha)$ in $C^r(\overline B)$, and so the usual product satisfies \eqref{e:youngproduct}.

(b) Let $\alpha'<\alpha$ and $\beta'<\beta$ be close to $\alpha$ and $\beta$. It is enough to consider these distributions on an open set $Z$ whose closure is a compact subset of $X$. We show that $f*\rho_\delta\to f$ in $C^{\alpha'}(Z)$ and $g*\rho_\delta\to g$ in $C^{\beta'}(Z)$ for $\delta\to0$. The derivatives of $f*\rho_\delta-f$ of the largest order are $O(\delta^a)$ with $a=\alpha-j$, and their H\"older constants for the exponent $a$ are bounded. So the H\"older constants for a smaller exponent $a'$ are $O(\delta^{a-a'})$. For $g$ we use Theorem~\ref{t:onetestfunction}(b) and one function $\varphi$. We have
\[
|(g*\rho_\delta-g)(\varphi_x^\eps)|\le\int|\rho_\delta(h)|\,|g(\varphi_{x-h}^\eps-\varphi_x^\eps)|\,dh\le C\min(1,\delta/\eps)\,\eps^\beta ,
\]
because $\varphi_{x-h}^\eps-\varphi_x^\eps$ is $(\varphi(\,\cdot\,+h/\eps)-\varphi)_x^\eps$. The right side is at most $C\delta^{\beta-\beta'}\eps^{\beta'}$ if $\beta-\beta'\le1$.

The product of $f$ and $g$ for the exponents $\alpha'$ and $\beta'$ is the same as for $\alpha$ and $\beta$, because $fg$ satisfies the condition \eqref{e:youngproduct} for $\alpha'$ and $\beta'$ too. So the first statement of (b) follows from the continuity in (a). If $f\in C^k(X)$ and the order of $g$ is at most $k$, then $(f*\rho_\delta)g$ converges to the product of Theorem~\ref{t:ckproduct}. The product rule is true for smooth functions, and we can take the limit in it, because $\partial_jf\in C^{\alpha-1}(X)$ and $\partial_jg\in C^{\beta-1}(X)$.

(c) Let
\[
f_N(x)=N^{-1/2}\sum_{j=1}^N2^{-\alpha j}\cos(2^jx),\qquad g_N(x)=2N^{-1/2}\sum_{j=1}^N2^{\alpha j}\cos(2^jx) .
\]
Let $i$ be the largest integer with $i<\alpha$. The derivative of order $i$ of $f_N$ satisfies
\[
|f_N^{(i)}(x)-f_N^{(i)}(y)|\le N^{-1/2}\sum_j2^{(i-\alpha)j}\min(2,2^j|x-y|)\le CN^{-1/2}|x-y|^{\alpha-i} .
\]
So $f_N\to0$ in $C^\alpha(\mathbb R)$. If we integrate by parts, then we get for every integer $r>\alpha$
\[
|g_N(\psi_x^\eps)|\le CN^{-1/2}\sum_j2^{\alpha j}\min\bigl(1,(2^j\eps)^{-r}\bigr)\|\psi\|_r\le CN^{-1/2}\eps^{-\alpha}\|\psi\|_r .
\]
Since $\beta\le-\alpha$, the functions $g_N$ converge to $0$ in $C^\beta(\mathbb R)$. The product is
\[
f_Ng_N=1+\frac1N\sum_{j=1}^N\cos(2^{j+1}x)+\frac1N\sum_{j\ne l}2^{\alpha(l-j)}\bigl(\cos((2^j+2^l)x)+\cos((2^j-2^l)x)\bigr) .
\]
We multiply by a test function and integrate. For every $M$ the terms with $\max(j,l)=i$ in the last sum are $O(2^{\alpha i-Mi})$ then. So the last two terms converge to $0$ in $\mathcal D'(\mathbb R)$.
\end{proof}

By (c) there is no continuous product for the exponents with $\alpha+\beta\le0$. The proof of (a) shows that \eqref{e:coherence} is true for the family $(T_xf)g$ also in this case. So Theorem~\ref{t:reconstruction} still gives distributions that look like $(T_xf)g$ near every point $x$. But they are not unique, and none of them can be called the product.

\subsection*{Young's integral}

\begin{corollary}\label{c:youngintegral}\tagat{0K6C}\index{Young's integral}\nobreak 
Let $I\subseteq\mathbb R$ be an open interval, $0<\alpha,\beta<1$ and $\alpha+\beta>1$. Let $f\in C^\alpha(I)$, $g\in C^\beta(I)$, and let $J$ be a primitive of the distribution $fg'$ in Theorem~\textup{\ref{t:youngproduct}}. Then $J\in C^\beta(I)$, and for every compact interval $K\subset I$ there is a number $C$ with
\begin{equation}\label{e:youngintegral}
|J(t)-J(s)-f(s)(g(t)-g(s))|\le C\,|t-s|^{\alpha+\beta}\qquad(s,t\in K) .
\end{equation}
Up to a constant $J$ is the only function with this property. For $a<b$ in $I$ the sums $\sum_if(s_i)(g(t_i)-g(t_{i-1}))$ with $a=t_0<\dots<t_N=b$ and $t_{i-1}\le s_i\le t_i$ converge to $J(b)-J(a)$ if the largest of the numbers $t_i-t_{i-1}$ converges to $0$.
\end{corollary}

\begin{proof}
We have $g'\in C^{\beta-1}(I)$ and $\alpha+\beta-1>0$. So $fg'\in C^{\beta-1}(I)$ is defined, and $J\in C^\beta(I)$ by Proposition~\ref{p:holdergradient}. For $s\in K$ let $v=J-f(s)g$. If $|x-s|\le|t-s|$ and $\eps\le|t-s|$, then
\[
v'(\psi_x^\eps)=\bigl(fg'-f(x)g'\bigr)(\psi_x^\eps)+(f(x)-f(s))\,g'(\psi_x^\eps)
\]
is $O(\eps^{\alpha+\beta-1}+|t-s|^\alpha\eps^{\beta-1})\|\psi\|_1$. This is $O(|t-s|^\alpha\,\eps^{\beta-1})\|\psi\|_1$, and Proposition~\ref{p:holdergradient} gives $|v(t)-v(s)|\le C|t-s|^{\alpha+\beta}$, first for small $|t-s|$ and then for all $s,t\in K$. If $J$ and $\tilde J$ have the property \eqref{e:youngintegral}, then the derivative of $J-\tilde J$ is $0$ everywhere. In \eqref{e:youngintegral} we can replace $f(s)$ by $f(s')$ with $s'$ between $s$ and $t$, because $(f(s')-f(s))(g(t)-g(s))=O(|t-s|^{\alpha+\beta})$. So the difference between the sum and $J(b)-J(a)$ is at most $C\sum_i(t_i-t_{i-1})^{\alpha+\beta}\le C(b-a)\max_i(t_i-t_{i-1})^{\alpha+\beta-1}$.
\end{proof}

We write $\int_a^bf\,dg$ for $J(b)-J(a)$. This is \emph{Young's integral}\index{Young's integral}. For $f=g$ we need $\alpha>\frac12$. Almost all paths of the Brownian motion are H\"older continuous only with exponents $\alpha<\frac12$. For such functions the integral is not determined by $f$ and $g$ alone. In Lyons' theory of rough paths one prescribes the integrals of some functions, and then the other ones are determined.

Hairer's theory does the same in several variables. For example, let $\xi$ be white noise on $\mathbb R\times\mathbb R^3$, periodic in the last three variables. This is a random distribution (compare Example~\ref{x:whitenoise}). In the equation $\partial_tu=\Delta u-u^3+\xi$ the solution $u$ is not a function, and the term $u^3$ has no meaning. One prescribes a finite number of products that are built from $\xi$; here constants have to be subtracted that become infinite if a regularization is removed. Near every point $x$ one looks for an expansion of $u$ in which these distributions take the place of the monomials. By multiplication one gets a family $(F_x)$ for $u^3$. It satisfies the condition \eqref{e:coherence} with $\gamma>0$ if we use the scale $\eps^2$ for $t$ and the scale $\eps$ for the other variables, as the operator $\partial_t-\Delta$ demands. Theorem~\ref{t:reconstruction} is true for these scales too, with the same proof, and it makes a distribution out of the family \cite[Sections~1 and~9.4]{Hai14}.

\subsection*{Notes}
Theorem~\ref{t:reconstruction}(a) is Hairer's reconstruction theorem \cite[Theorem~3.10]{Hai14}. He states it for the families of his theory and proves it with wavelets; the logarithm for $\gamma=0$ is missing there, see \cite[Remark~5.6]{CaZa20}. Caravenna and Zambotti \cite{CaZa20} found the form without this theory, with the condition \eqref{e:onetestcoherence}. From their paper we have part (c), Lemma~\ref{l:onetestfunction} with its proof and Theorem~\ref{t:onetestfunction} \cite[Theorems~6.1 and~12.4, Proposition~13.1]{CaZa20}, and Example~\ref{x:reconstruction}(2). They prove (a) with the functions $a_k$ of the lemma, and they assume that $F_x(\varphi)$ is a measurable function of $x$. Zorin-Kranich \cite{Zor23} has an estimate at one point $x$ that gives the theorem in other function spaces. A proof with the heat kernel is in \cite{Hos25}. The condition \eqref{e:coherence} is the case $|x-y|\le\eps$ of the conditions in \cite[Proposition~13.1]{CaZa20} and \cite[Definition~3.2]{BCZ24}, and it is not weaker than these. For let $\varrho=|x-y|\ge\eps$ and $\varrho\le\eps_0$. Then $\psi_x^\eps=(\varrho/\eps)^n\omega_x^\varrho$ with $\omega(w)=\psi(\varrho w/\eps)$ and $\|\omega\|_r\le(\varrho/\eps)^r\|\psi\|_r$, and \eqref{e:coherence} gives $|(F_y-F_x)(\psi_x^\eps)|\le C\,\eps^{-n-r}\varrho^{\gamma+n+r}\,\|\psi\|_r$. We have not found the proof with the sums $S_k$ in the literature. Singh and Teichmann use partitions of unity for families of smooth functions \cite[Section~4]{SiTe18}. There are versions of the theorem in Besov spaces \cite{BrLe23} and on manifolds \cite{RiSc21,CDRS26}.

The product in Theorem~\ref{t:youngproduct} is classical. It can be constructed with Bony's paraproducts \cite{Bon81}. The proof with the family $(T_xf)g$ is the one in \cite[Proposition~4.14]{Hai14} and \cite[Theorem~14.1]{CaZa20}. Corollary~\ref{c:youngintegral} is due to L.~C. Young \cite{You36}, for functions of finite $p$-variation. The existence of $J$ also follows from the sewing lemma of Gubinelli \cite{Gub04} and of Feyel and de La Pradelle \cite{FeLP06}, which is the reconstruction theorem for $n=1$ and $\gamma>0$ in another form.

\section{Recent results and open questions}\label{s:dist_outlook}

In this section we describe how distributions occur in some results of the year 2026, and we collect questions that this book leaves open. The state is that of December 2026. Two theorems are proved in full: the formula that connects the zeros of the zeta function with the prime numbers, and a theorem that turns a question of Pompeiu about integrals into a boundary problem. Many of the new results were found by computer programs. Some of their proofs have been checked by the proof assistant Lean, and only a few have been accepted by a journal. In every case we say what we know about this. No proof in the other sections depends on these results.

\subsection*{The zeros of the zeta function}

Let $\xi(s)=\frac12s(s-1)\,\pi^{-s/2}\,\Gamma(\frac s2)\,\zeta(s)$. By Example~\ref{x:zeta} this is an entire function with $\xi(1-s)=\xi(s)$. For $\operatorname{Re}s>1$ the product $\zeta(s)=\prod_p(1-p^{-s})^{-1}$ over all prime numbers $p$ is not $0$. So all zeros of $\xi$ lie in the strip $0\le\operatorname{Re}s\le1$. We write them in the form $\frac12+i\gamma$. Then $\gamma$ runs through a sequence of complex numbers with $|\operatorname{Im}\gamma|\le\frac12$, in which every number occurs as often as the multiplicity of the zero says. The numbers $\gamma$ and $-\gamma$ occur equally often. The \emph{Riemann hypothesis}\index{Riemann hypothesis} says that all $\gamma$ are real.

Let $\Lambda(n)=\log p$ if $n$ is a power $p^k$, $k\ge1$, of a prime number $p$, and $\Lambda(n)=0$ for all other integers $n\ge1$. Let $C_0$ be Euler's constant.

\begin{theorem}[Riemann, von Mangoldt, Guinand, Weil]\label{t:explicitformula}\tagat{0K6D}\index{explicit formula for the zeros of zeta functions}\nobreak 
The series $W=\sum_\gamma e^{i\gamma x}$ converges in $\mathcal D'(\mathbb R)$, and
\begin{equation}\label{e:explicitformula}
W=e^{x/2}+e^{-x/2}-\sum_{n=2}^\infty\frac{\Lambda(n)}{\sqrt n}\,(\delta_{\log n}+\delta_{-\log n})-(C_0+\log4\pi)\,\delta-T ,
\end{equation}
where
\[
T(\varphi)=\int_0^\infty\frac{e^{x/2}\bigl(\varphi(x)+\varphi(-x)\bigr)-2\varphi(0)}{e^x-e^{-x}}\,dx .
\]
\end{theorem}

On $\mathbb R\setminus\{0\}$ the distribution $T$ is the function $e^{|x|/2}/(e^{|x|}-e^{-|x|})$. So $W$ is a smooth function outside $0$ and the points $\pm\log n$, where $n$ is a power of a prime number.

\begin{proof}
From $\zeta(s)=\frac s{s-1}-s\int_1^\infty(x-\lfloor x\rfloor)\,x^{-s-1}dx$ we see that $(s-1)\zeta(s)$ is bounded by a multiple of $1+|s|^2$ for $\operatorname{Re}s\ge\frac12$. With Stirling's formula and $\xi(s)=\xi(1-s)$ it follows that the order of the entire function $\xi$ is at most $1$. The function $\Xi(z)=\xi(\frac12+z)$ is even. So $\Xi(z)=G(z^2)$, and the order of the entire function $G$ is at most $\frac12$. We have $G(0)\ne0$, because $(1-2^{1-s})\zeta(s)=1-2^{-s}+3^{-s}-\cdots>0$ for $0<s<1$. The zeros of $G$ are the numbers $-\gamma^2$, one for every pair $\{\gamma,-\gamma\}$. By Hadamard's theorem $\sum_\gamma|\gamma|^{-b}<\infty$ for all $b>1$, and $G(w)$ is $G(0)$ times the product of the factors $1+w/\gamma^2$. The logarithmic derivative is
\begin{equation}\label{e:xipartial}
\frac{\Xi'(z)}{\Xi(z)}=\sum_\gamma\frac z{z^2+\gamma^2} .
\end{equation}

Let $\varphi\in C_c^\infty(\mathbb R)$. We integrate by parts twice and get
\[
\int_0^\infty\cos(\gamma x)\,\varphi(x)\,dx=-\frac1{\gamma^2}\Bigl(\varphi'(0)+\int_0^\infty\cos(\gamma x)\,\varphi''(x)\,dx\Bigr) .
\]
Since the numbers $\operatorname{Im}\gamma$ are bounded, the sum $W_+(\varphi)$ of these integrals over all $\gamma$ converges absolutely, and it defines a distribution $W_+$ with support in $[0,\infty)$. In the same way the series $W$ converges. Since the sequence of the $\gamma$ is symmetric, we have $W(\varphi)=W_+(\varphi)+W_+(\check\varphi)$ with $\check\varphi(x)=\varphi(-x)$. If $\eta>\frac12$, then the calculation is also possible with $e^{-\eta x}\varphi$, $\varphi\in\mathcal S(\mathbb R)$, in place of $\varphi$. So $e^{-\eta x}W_+$ is tempered, and for $\operatorname{Re}z>\frac12$ the Laplace transform $W_+(e^{-zx})$ is the sum of the integrals of $\cos(\gamma x)\,e^{-zx}$ over $(0,\infty)$. This is \eqref{e:xipartial}.

On the other hand, the definition of $\xi$ gives for $\operatorname{Re}z>\frac12$ and $s=\frac12+z$
\[
\frac{\Xi'(z)}{\Xi(z)}=\frac1{z+\frac12}+\frac1{z-\frac12}-\sum_{n=2}^\infty\frac{\Lambda(n)}{\sqrt n}\,e^{-z\log n}+\frac12\Bigl(\frac{\Gamma'(s/2)}{\Gamma(s/2)}-\log\pi\Bigr) .
\]
We insert Gauss's formula $\Gamma'(w)/\Gamma(w)=-C_0+\int_0^\infty(e^{-t}-e^{-wt})(1-e^{-t})^{-1}dt$ with $w=s/2$ and $t=2x$. Since the integral of $(1-e^{-x})/(e^x-e^{-x})=1/(e^x+1)$ over $(0,\infty)$ is $\log2$, the last term is
\[
-\frac12\,(C_0+\log4\pi)-\int_0^\infty\frac{e^{x/2}e^{-zx}-1}{e^x-e^{-x}}\,dx .
\]
Let $H=1$ on $(0,\infty)$ and $H=0$ on $(-\infty,0)$. We see that $\Xi'/\Xi$ is also the Laplace transform of
\[
H(x)\,(e^{x/2}+e^{-x/2})-\sum_{n=2}^\infty\frac{\Lambda(n)}{\sqrt n}\,\delta_{\log n}-\frac12\,(C_0+\log4\pi)\,\delta-T_+
\]
with $T_+(\varphi)=\int_0^\infty(e^{x/2}\varphi(x)-\varphi(0))(e^x-e^{-x})^{-1}dx$. By the uniqueness in Theorem~\ref{t:laplace}(b) this distribution is $W_+$. The formula $W(\varphi)=W_+(\varphi)+W_+(\check\varphi)$ gives \eqref{e:explicitformula}.
\end{proof}

Let $M$ be the measure $\sum_{n\ge2}\Lambda(n)\,n^{-1/2}\,\delta_{\log n}-H(x)\,e^{x/2}\,dx$ on $\mathbb R$.

\begin{theorem}\label{t:weilcriterion}\tagat{0K6E}\index{Weil's criterion}\nobreak 
The following statements are equivalent.
\begin{enumerate}
\item[(a)] The Riemann hypothesis is true.
\item[(b)] \textup{(Weil)} The distribution $W$ is positive definite.
\item[(c)] $W$ is tempered.
\item[(d)] \textup{(Arias de Reyna)} $M$ is a tempered distribution.
\end{enumerate}
In this case $\hat W=2\pi\sum_\gamma\delta_\gamma$.
\end{theorem}

\begin{proof}
If all $\gamma$ are real, then $W$ is a limit of positive definite functions. So it is positive definite. The series also converges in $\mathcal S'(\mathbb R)$, and this gives the formula for $\hat W$. By Theorem~\ref{t:bochnerschwartz} (b) implies (c).

Let $\check M$ be the image of $M$ under $x\mapsto-x$. Then $W+M+\check M=e^{-|x|/2}-(C_0+\log4\pi)\,\delta-T$ is tempered, because $T$ is a bounded function for $|x|\ge1$. So (c) is true if and only if $M+\check M$ is tempered. Let $\chi\in C^\infty(\mathbb R)$ with $\chi(x)=0$ for $x<\frac14$ and $\chi(x)=1$ for $x>\frac12$. Then $M-\chi\,(M+\check M)$ has compact support. So $M+\check M$ is tempered if and only if $M$ is tempered. Hence (c) and (d) are equivalent.

Let $W$ be tempered. On $(0,\infty)$ we have $W_+=W$, and so $W_+$ is tempered too. By Theorem~\ref{t:conesupport} its Laplace transform is holomorphic for $\operatorname{Re}z>0$. For $\operatorname{Re}z>\frac12$ it is $\Xi'/\Xi$. So $\Xi'/\Xi$ has no poles with $\operatorname{Re}z>0$, that is, $\Xi$ has no zeros there. Since $\Xi$ is even, all its zeros are purely imaginary. This is (a).
\end{proof}

The Riemann hypothesis was proved in November 2026 by Alp\"oge, with the help of the program Claude \cite{Alp26}. The proof is written in the language of Lean. The organizations that develop Lean and its mathematical library checked it and declared that the statement and the proof are correct \cite{LeanRH26}. An outline in ordinary language is in \cite{Rub26}. In December OpenAI published another proof, which also treats the zeta functions of number fields \cite{OAERH26}. So the statements (a) to (d) are true. By Theorem~\ref{t:bochnerschwartz} we have for all $\varphi\in C_c^\infty(\mathbb R)$ and $\tilde\varphi(x)=\overline{\varphi(-x)}$
\[
W(\varphi*\tilde\varphi)=\sum_\gamma|\hat\varphi(\gamma)|^2\ge0 .
\]
With \eqref{e:explicitformula} this becomes an inequality between a finite sum over powers of prime numbers and a few integrals. If $\varphi$ vanishes outside an interval whose length is at most $\log2$, then no prime number occurs in it. For these $\varphi$ Yoshida proved the inequality in 1992, partly by computation \cite[Theorem~1]{Yos92}. For those of them with $\hat\varphi(0)=\hat\varphi(\frac i2)=0$ Connes and Consani gave a proof that explains it by the positivity of a trace \cite{CoCo21}. The proofs of 2026 prove (a). We do not know a proof that begins with the inequality for all $\varphi$.

The measure $\sum_\gamma\delta_\gamma$ is not one of the measures of \hyperref[s:sampling]{Section~5.5}, because its Fourier transform is not a sum of point masses. But this Fourier transform has point masses at the points $\pm\log n$, and between them it is a smooth function. Dyson pointed to this similarity \cite{Dys09}.

\subsection*{The problem of Pompeiu}

Let $n\ge2$, and let $K\subset\mathbb R^n$ be a compact set of positive measure. Is a continuous function $f$ on $\mathbb R^n$ determined by its integrals over all sets $\sigma(K)$, where $\sigma$ is a rigid motion of $\mathbb R^n$? Pompeiu asked this in 1929. The answer is no if and only if there is a continuous function $f\ne0$ with
\begin{equation}\label{e:pompeiu}
\int_{\sigma(K)}f\,dx=0\qquad\text{for all rigid motions }\sigma .
\end{equation}
Let $1_K$ be the function that is $1$ on $K$ and $0$ on $\mathbb R^n\setminus K$.

\begin{theorem}\label{t:pompeiu}\tagat{0K6F}\nobreak 
Suppose that $\mathbb R^n\setminus K$ is connected. Let $\lambda\in\mathbb C$, $\lambda\ne0$. The following conditions are equivalent.
\begin{enumerate}
\item[(a)] For all $\zeta\in\mathbb C^n$ with $\zeta_1^2+\dots+\zeta_n^2=\lambda$ we have $\int_Ke^{-i\langle x,\zeta\rangle}dx=0$.
\item[(b)] For these $\zeta$ the function $f(x)=e^{-i\langle x,\zeta\rangle}$ satisfies \eqref{e:pompeiu}.
\item[(c)] There is a function $w\in C^1(\mathbb R^n)$ with $w=1$ on $\mathbb R^n\setminus K$ and $\Delta w+\lambda w=\lambda\,(1-1_K)$ in the sense of distributions.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $\sigma(x)=Ax+b$ with an orthogonal matrix $A$. The integral of $e^{-i\langle x,\zeta\rangle}$ over $\sigma(K)$ is $e^{-i\langle b,\zeta\rangle}\int_Ke^{-i\langle x,{}^tA\zeta\rangle}dx$, and the vector ${}^tA\zeta$ satisfies the same equation as $\zeta$. So (a) and (b) are equivalent.

Let $P(\zeta)=\lambda-\zeta_1^2-\dots-\zeta_n^2$. Then $P(D)=\Delta+\lambda$. Since $\lambda\ne0$, the derivative of $P$ is not $0$ at the zeros of $P$, and near such a point we can use $P$ as a coordinate. So (a) says that the function $\hat1_K/P$ is entire. By Theorem~\ref{t:compactsolution} this is true if and only if there is a distribution $u$ with compact support and $\Delta u+\lambda u=1_K$. Let $u$ be such a distribution, and let $E$ be a fundamental solution of $\Delta+\lambda$ as in Theorem~\ref{t:helmholtzkernel}. Then $u=E*1_K$. Since $E$ and its first derivatives are locally integrable, we have $u\in C^1(\mathbb R^n)$. Outside $K$ the function $u$ is real analytic by Theorem~\ref{t:elliptic}, and it is $0$ near infinity. So it is $0$ on the connected set $\mathbb R^n\setminus K$, and $w=1-\lambda u$ has the properties in (c). Conversely, if $w$ is as in (c), then $u=(1-w)/\lambda$ has compact support, and $\Delta u+\lambda u=1_K$.
\end{proof}

If $\lambda>0$, then it is enough to know (a) for real $\zeta$, because a holomorphic function on the connected complex manifold $\zeta_1^2+\dots+\zeta_n^2=\lambda$ that vanishes on the real sphere is $0$. Let $K$ be the closure of a bounded open set $\Omega$ with smooth boundary. Then (c) says that there is a function $w$ on $\Omega$ with
\[
\Delta w+\lambda w=0\ \text{ in }\Omega,\qquad w=1\ \text{ and }\ \frac{\partial w}{\partial\nu}=0\ \text{ on }\partial\Omega ,
\]
because by Green's formula we can extend such a function by $1$. So $\lambda$ is a positive eigenvalue of Neumann's problem, and it has an eigenfunction that is constant on the boundary.

For the ball $|x|\le R$ the condition (a) is $J_{n/2}(R\sqrt\lambda)=0$. So balls satisfy it for infinitely many $\lambda$, and for them Pompeiu's question has the answer no. Brown, Schreiber and Taylor proved that conversely the existence of a continuous function $f\ne0$ with \eqref{e:pompeiu} implies (a) for some $\lambda\ne0$ \cite[Theorem~4.1]{BST73}. They write out the case $n=2$ and remark that the same is true for all $n$ \cite[p.~132]{BST73}. They derive this from Schwartz's theorem on mean periodic functions on the line. A proof for all $n$ is in the last section of Chapter~8 of the second part of this reference, \emph{Operators with Constant Coefficients}\index{Operators with Constant Coefficients}. If $\partial\Omega$ is smooth and connected and (a) is true for infinitely many $\lambda$, then $\Omega$ is a ball \cite{Ber80,BeYa87}. For a long time it was conjectured that one $\lambda$ is enough. This is Schiffer's conjecture.

It is false. In August 2026 Colbrook and Stepaniants found a simply connected domain in the plane with real analytic boundary that is not a disc and satisfies (a) for some $\lambda>0$ \cite{CoSt26}, and Cao-Labora and de Dios Pont found infinitely many such domains \cite{CLP26}. The first paper has been accepted by the journal Inventiones mathematicae. Since September Guo has found convex examples for $2\le n\le18$, $n=20$ and $n=21$ \cite{Guo26}. In December Colbrook and Stepaniants published strictly convex ones for all $n\ge2$ \cite{CoSt26b}. The proofs in \cite{CoSt26,Guo26,CoSt26b} use computations with intervals. The proof in \cite{CLP26} does not need a computer; according to the authors it has also been written in Lean.

\subsection*{Fourier transforms and waves}

The following results are from manuscripts that OpenAI published in the autumn of 2026. According to OpenAI they were written by a computer program. The notes that belong to them say that (1) to (5) have proofs in Lean. Full proofs of (1) to (4) are in Chapter~7 of the third part of this reference, \emph{Function Spaces and Harmonic Analysis}\index{Function Spaces and Harmonic Analysis}. Of the manuscripts on (5) and (6) we have read the theorems, but not the proofs.

(1) Let $S$ be the unit sphere in $\mathbb R^n$, $n\ge2$, and let $\sigma$ be the measure of area on $S$. For $g\in L^1(S)$ let $Eg(x)=\int_Se^{i\langle x,\omega\rangle}g(\omega)\,d\sigma(\omega)$. This is the Fourier transform of the measure $g\sigma$, reflected at $0$. Stein asked for the exponents with $\|Eg\|_{L^q(\mathbb R^n)}\le C\,\|g\|_{L^p(S)}$ for all $g$. For $g=1$ the function $Eg$ has the size $|x|^{-(n-1)/2}$ at infinity, see \hyperref[s:fouriertable]{Section~6.5}. So $q>\frac{2n}{n-1}$ is necessary. If $g$ is $1$ on a cap of $S$ with the radius $\eps$ and $0$ elsewhere, then $|Eg|\ge c\,\eps^{n-1}$ on a set with the measure $c\,\eps^{-(n+1)}$. So $q\ge\frac{n+1}{n-1}\,p'$ with $\frac1p+\frac1{p'}=1$ is also necessary. By \cite[Section~9]{OASm26} the estimate is true for all $p>1$ and $q<\infty$ with
\[
q>\frac{2n}{n-1}\qquad\text{and}\qquad q>\frac{n+1}{n-1}\,p' .
\]

(2) Let $\alpha>0$. The inverse Fourier transform of $(1-|\xi|^2)_+^\alpha$ is a constant times $K_\alpha(x)=|x|^{-n/2-\alpha}J_{n/2+\alpha}(|x|)$. If $\varphi\in\mathcal S(\mathbb R^n)$ and $\hat\varphi=1$ on the unit ball, then $K_\alpha*\varphi=K_\alpha$. So if the operator $\varphi\mapsto K_\alpha*\varphi$ is bounded on $L^p(\mathbb R^n)$, then $K_\alpha\in L^p(\mathbb R^n)$. Since $|K_\alpha|$ has the size $|x|^{-(n+1)/2-\alpha}$, and since the operator is then also bounded on $L^{p'}(\mathbb R^n)$, it follows that $\alpha>n|\frac1p-\frac12|-\frac12$. Bochner and Riesz studied these operators. By \cite[Theorem~10.1]{OASm26} this necessary condition is sufficient.

(3) Let $u$ be the solution of $\partial_t^2u=\Delta u$ with $u(0)=f$ and $\partial_tu(0)=0$. For a fixed $t\ne0$ and $2\le p<\infty$ the norm of $u(t)$ in $L^p(\mathbb R^n)$ can be estimated by the norm of $(1-\Delta)^{s/2}f$ in $L^p(\mathbb R^n)$ if $s\ge(n-1)(\frac12-\frac1p)$, and for no smaller $s$, because waves can be concentrated at a point. Sogge conjectured that in the mean over an interval of time fewer derivatives are necessary, for large $p$ almost $\frac1p$ less. This is now proved: if $n\ge2$ and $s>\max(0,\frac{n-1}2-\frac np)$, then
\[
\Bigl(\int_1^2\|u(t)\|_{L^p}^p\,dt\Bigr)^{1/p}\le C\,\|(1-\Delta)^{s/2}f\|_{L^p}
\]
\cite[Theorem~1.1]{OASm26}. The results (1), (2) and (4) are derived from this estimate.

(4) Besicovitch found compact sets of measure $0$ in $\mathbb R^n$, $n\ge2$, that contain a segment of length $1$ in every direction. Every set with this property has the Hausdorff dimension $n$ \cite[Corollary~9.1]{OASm26}. For $n=3$ this was proved before by Wang and Zahl \cite{WaZa25}.

(5) Let $n\ge2$, and let $E\subset\mathbb R^n$ be a compact set whose Hausdorff dimension is greater than $\frac n2$. Then the set of all distances $|x-y|$ with $x,y\in E$ has positive measure \cite{OAFa26}. This was conjectured by Falconer.

(6) In \hyperref[s:poisson]{Section~5.4} we mentioned that the Fourier series of a periodic function $f$ converges almost everywhere if $|f|\log(1+|f|)$ is integrable \cite{OAIF26}; the proof was also checked by Lean. For $n\ge2$ and $f\in H^s(\mathbb R^n)$ with $s\ge\frac n{2(n+1)}$ the solution $e^{it\Delta}f$ of Schr\"odinger's equation converges to $f$ almost everywhere for $t\to0$ \cite{OASc26,OASd26}. Bourgain had shown that this is false for smaller $s$ \cite{Bou16}.

\subsection*{Flows}

In \hyperref[s:transport]{Section~3.6} we considered bounded solutions of transport equations. For unbounded solutions the exponents matter. Let $b$ be a vector field that is periodic in $x\in\mathbb R^n$, $n\ge2$, and let $u$ be a periodic solution of $\partial_tu+\operatorname{div}(bu)=0$ for $0<t<1$. We suppose that $\operatorname{div}b$ is bounded, that $\int_0^1\|b(t)\|_{W^{1,p}}dt<\infty$, and that $\|u(t)\|_{L^q}$ is bounded, where the norms are taken over a cube of periods. DiPerna and Lions proved that $u$ is determined by $u(0)$ if $\frac1p+\frac1q\le1$. In December 2026 Colombo and Sorella replaced this condition by
\[
\frac1p+\Bigl(1-\frac1n\Bigr)\frac1q\le1,\qquad(p,q)\ne(n,1)
\]
\cite[Theorem~1.1]{CoSo26}. At the same time Huysmans proved a similar theorem for $\operatorname{div}b=0$, where the exponents in $t$ may vary too \cite{Huy26}. This is best possible: if $p,q<\infty$ and the sum on the left is greater than $1$, then there is a field $b$ with two different solutions $u\ge0$ that agree for $t=0$ \cite{BCK26}.

\subsection*{Critical points of phase functions}

Let $g$ be real and smooth with $\nabla g(x_0)=0$, and let $N>\frac n2$. Is there in every neighbourhood of $x_0$ a test function $\varphi$ such that $\tau^N\int e^{i\tau g}\varphi\,dx$ is not bounded for $\tau\to\infty$? For $N>n$ the answer is yes by Theorem~\ref{t:criticalphase}. For $N>\frac n2$ it is yes if $n\le2$ and in the other cases of Proposition~\ref{p:criticalexponent}. Arnold, Gusein-Zade and Varchenko expected that it is yes for all real analytic functions $g$ \cite[p.~195]{AGV88}. The following proposition proves this. In December 2026 the answer was found to be yes for all smooth functions $g$. More precisely, there is always a $\varphi$ for which $\tau^{n/2}\int e^{i\tau g}\varphi\,dx$ does not converge to $0$ \cite[Theorem~1.1]{ClaOsc26}. The proof compares $g$ with polynomials along a formal curve of critical points. For the polynomials it uses the argument below, with estimates that are uniform in the coefficients. The paper has not been refereed.

\begin{proposition}\label{p:isolatedcritical}\tagat{0K6G}\nobreak 
Let $g$ be a real smooth function near $x_0\in\mathbb R^n$ with $\nabla g(x_0)=0$. Suppose that $g$ is real analytic, or that there are $c>0$ and $L$ with $|\nabla g(x)|\ge c\,|x-x_0|^L$ near $x_0$. Let $N>\frac n2$. In every neighbourhood of $x_0$ there is a test function $\varphi$ such that $\tau^N\int e^{i\tau g}\varphi\,dx$ is not bounded for $\tau\to\infty$.
\end{proposition}

\begin{proof}
Suppose that there is a neighbourhood of $x_0$ without such a test function. As in the proof of Theorem~\ref{t:criticalphase} there are $r>0$, $s$ and $C$ with
\begin{equation}\label{e:decaynearzero}
\Bigl|\int e^{i\tau g}\varphi\,dx\Bigr|\le C\,\tau^{-N}\|\varphi\|_s
\end{equation}
for all $\tau\ge1$ and all $\varphi\in C_c^\infty(\mathbb R^n)$ that vanish for $|x-x_0|\ge r$. We derive a contradiction.

\emph{Coordinates.} Let $Z$ be the set of all points $x$ with $|x-x_0|<r$ and $\nabla g(x)=0$. We look for a point $x_1\in Z$, for smooth coordinates $(y,z)\in\mathbb R^m\times\mathbb R^{n-m}$ near $x_1$ that are $0$ at $x_1$, and for numbers $c>0$ and $L\ge1$ such that near $x_1$
\begin{equation}\label{e:criticaldistance}
g=g(x_1)\ \text{ and }\ \nabla g=0\ \text{ if }y=0,\qquad|\nabla g|\ge c\,|y|^L .
\end{equation}
If $|\nabla g(x)|\ge c\,|x-x_0|^L$, then we take $x_1=x_0$, $m=n$ and $y=x-x_0$. Now let $g$ be real analytic. Let $m$ be the largest number such that there are a point $x_1\in Z$ and real analytic functions $f_1,\dots,f_m$ near $x_1$ that vanish on $Z$ and whose differentials at $x_1$ are linearly independent. The equations $f_1=\dots=f_m=0$ define a manifold $S$ near $x_1$ that contains $Z$. Let $f$ be real analytic near $x_1$ with $f=0$ on $Z$. At every point of $Z$ near $x_1$ the differential of $f$ is a linear combination of the differentials of $f_1,\dots,f_m$, because $m$ is the largest number. So the first derivatives of $f$ along $S$ vanish on $Z$ too, and by induction this is true for all derivatives along $S$. For $f=|\nabla g|^2$ it follows that $\nabla g=0$ on $S$ near $x_1$, that is, $Z=S$ near $x_1$. We take coordinates with $y=(f_1,\dots,f_m)$. Then $\nabla g=0$ for $y=0$, so $g$ is constant there, and the inequality in \eqref{e:criticaldistance} is \L ojasiewicz's inequality for the function $|\nabla g|^2$ \cite{Loj59}.

We may assume that $x_1=0$ and $g(x_1)=0$. We may also assume that $m\ge2$, because we can add squares of new variables to $g$. For if $f\in C_c^\infty((-1,1))$, then the integral of $e^{i\tau v^2}f(v)$ is at most $C\tau^{-1/2}\sup(|f|+|f''|)$. So \eqref{e:decaynearzero} is true for the function $g+v^2$ with $n+1$, $N+\frac12$ and $s+2$ in the place of $n$, $N$ and $s$, and \eqref{e:criticaldistance} is true with $(y,v)$ in the place of $y$.

\emph{A polynomial.} We choose $\theta>0$ with $2\theta(L+1)<1$ and $\theta s<N-\frac n2$, and an integer $l>L$ with $\theta(l+1)\ge n+1$. Let $P_z(y)$ be the sum of the Taylor polynomial of degree $l$ of the function $y\mapsto g(y,z)$ at $0$ and of $\sum b_jy_j^{l+1}$ with real numbers $b_j$. For almost all $b$ the gradient $\nabla P_0$ has only finitely many zeros in $\mathbb C^m$. For let $w$ be a zero, and let $J$ be the set of all $j$ with $w_j=0$. For $j\notin J$ the number $b_j$ is determined by $w$. So for every $J$ the set of these pairs $(w,b)$ has at most the dimension $(m-|J|)+|J|=m$, and for almost all $b$ it contains only finitely many pairs with this $b$. We fix such a $b$. Let $P(y,z)=P_z(y)$. Then $|g-P|\le C|y|^{l+1}$ and $|\nabla P|\ge\frac c2|y|^L$ near $0$, where the gradient is taken in all variables.

Let $\chi\in C_c^\infty(\mathbb R^m)$ and $\psi\in C_c^\infty(\mathbb R^{n-m})$ have their supports in a small neighbourhood of $0$, let $\chi=1$ near $0$, let $h$ be a polynomial in $y$, and let $\chi_\tau(y)=\chi(\tau^\theta y)$. On the support of $(\chi-\chi_\tau)\psi$ we have $|y|\ge c\,\tau^{-\theta}$. If we integrate by parts there $k$ times, we gain the factor $\tau^{-k(1-2\theta(L+1))}$ at least. On the support of $\chi_\tau\psi$ we have $|e^{i\tau P}-e^{i\tau g}|\le C\tau^{1-\theta(l+1)}\le C\tau^{-n}$. So by \eqref{e:decaynearzero}
\begin{equation}\label{e:polynomialdecay}
\begin{aligned}
\iint e^{i\tau P_z(y)}\,h(y)\,\chi(y)\,\psi(z)\,dy\,dz&=O(\tau^{-n})+O(\tau^{-N}\|h\chi_\tau\psi\|_s)\\
&=O(\tau^{-\beta})
\end{aligned}
\end{equation}
with a number $\beta>\frac n2$ that does not depend on $h$, $\chi$ and $\psi$, because $\|h\chi_\tau\psi\|_s\le C\tau^{\theta s}$.

\emph{The other zeros of $\nabla P_z$.} By \eqref{e:criticaldistance} we have $\nabla P_z(0)=0$. Let $\nu(z)$ be the multiplicity of this zero in $\mathbb C^m$. We have $\nu(0)<\infty$, and $\nu(z)\le\nu(z')$ for all $z$ near a point $z'$ with $\nu(z')<\infty$. We choose $z'$ in a small ball with the centre $0$ such that $\nu(z')$ is the smallest value of $\nu$ in this ball. Then $\nu$ is constant near $z'$. We can take the point $(0,z')$ in the place of $x_1$. So we may assume that $\nu$ is constant near $0$. Let $D\subset\mathbb C^m$ be a small ball with the centre $0$ such that $0$ is the only zero of $\nabla P_0$ in the closure of $D$. For small $z$ the number of the zeros of $\nabla P_z$ in $D$, counted with their multiplicities, is $\nu(0)=\nu(z)$. Therefore $0$ is the only zero of $\nabla P_z$ in $D$.

\emph{Vanishing cohomology.} We choose $D$ so small that the sets $X_{t,z}=\{w\in D:P_z(w)=t\}$ for small $z$ and small $t\ne0$ are the fibres of a locally trivial fibration. We move the points of $\mathbb R^m\cap D$ outside a neighbourhood of $0$ a little in the direction $i\nabla P_z$. Let $\Phi_z(y)=y+i\sigma\omega(y)\nabla P_z(y)$ with a small $\sigma>0$ and a smooth function $\omega\ge0$ that is $0$ near $0$ and $1$ at all points with $\chi(y)\ne1$. We take $\chi$ with so small a support that it lies in the interior of a ball $|y|\le\rho$ whose image under $\Phi_z$ is contained in $D$, and that the values of $P_z$ on this image are so small that the fibration exists for them. The image is a chain $\Gamma_z$. We have $\operatorname{Im}P_z\ge0$ on $\Gamma_z$, and $\operatorname{Im}P_z\ge c>0$ at the points $\Phi_z(y)$ with $\chi(y)\ne1$, in particular on $\partial\Gamma_z$. So
\[
\int_{\Gamma_z}e^{i\tau P_z}h\,dw_1\cdots dw_m=\int e^{i\tau P_z\circ\Phi_z}\,(h\circ\Phi_z)\,\det(\Phi_z')\,\chi\,dy+O(e^{-c\tau}) .
\]
The functions $P_z$ and $P_z\circ\Phi_z$ agree near $0$, their imaginary parts are not negative, and on the support of $\chi$ they have no critical point except $0$. If we integrate by parts outside a neighbourhood of $0$, we see that the integral on the right side differs from the integral of $e^{i\tau P_z}h\chi$ by a rapidly decreasing function, uniformly in $z$; compare \cite[Theorem~11.3]{AGV88}. By the theory of oscillating integrals \cite[Chapter~11]{AGV88}
\[
\int_{\Gamma_z}e^{i\tau P_z}h\,dw_1\cdots dw_m=\int_0^{ic}e^{i\tau t}\Bigl(\int_{\gamma_z(t)}\frac{h\,dw_1\cdots dw_m}{dP_z}\Bigr)dt+O(e^{-c\tau/2}) .
\]
Here $\gamma_z(t)\in H_{m-1}(X_{t,z},\mathbb Z)$ is a family of classes that is locally constant in $t$ and $z$. The inner integral has an expansion in terms $a_{\alpha,j}(z)\,t^\alpha(\log t)^j$ with rational numbers $\alpha>-1$ that do not depend on $z$, because the monodromy determines them modulo $1$. By Cauchy's formula the coefficients $a_{\alpha,j}$ are continuous, and the remainders can be estimated uniformly in $z$. The integral of $e^{i\tau t}t^\alpha(\log t)^j$ consists of a nonzero multiple of $\tau^{-\alpha-1}(\log\tau)^j$ and of terms with lower powers of $\log\tau$. We multiply by $\psi(z)$ and integrate with respect to $z$. By \eqref{e:polynomialdecay} the integral of $a_{\alpha,j}\psi$ is $0$ for all $\psi$ if $\alpha\le\frac n2-1$. So $a_{\alpha,j}(0)=0$ for these $\alpha$.

From now on let $z=0$. We omit this index and write $P$, $X_t$, $\Gamma$ and $\gamma$. For all polynomials $h$ there are no terms with $\alpha\le\frac m2-1$. This is also true for all functions $h$ that are holomorphic near $0$, because these terms depend only on finitely many derivatives of $h$ at $0$. For if $h$ vanishes at $0$ of high order, then $h\,dw_1\cdots dw_m=dP\wedge\eta$, where the coefficients of $\eta$ vanish of high order. The inner integral is the integral of $\eta$ over $\gamma(t)$, it converges to $0$ for $t\to0$, and its derivative is the integral of $d\eta/dP$. By induction only large numbers $\alpha$ occur. We show that then $\gamma=0$.

Let $V=H^{m-1}(X_t,\mathbb C)$, let $M$ be the monodromy operator on $V$, and let $V_\mu$ be its generalized eigenspaces. Let $Q$ be the set of all $A\in V$ with $\langle M^jA,\gamma\rangle=0$ for all $j\in\mathbb Z$. It is invariant under $M$, and it is invariant under complex conjugation, because $\gamma$ and $M$ are defined over $\mathbb Z$. By a theorem of Varchenko \cite{Var82}, in the form of Scherk and Steenbrink \cite{ScSt85}, $V$ has a mixed Hodge structure with the following properties. The weight filtration is that of the nilpotent operator $\log M_u$, where $M_u$ is the unipotent part of $M$, with the centre $m-1$ on the sum of all $V_\mu$ with $\mu\ne1$ and with the centre $m$ on $V_1$ \cite[Section~6]{ScSt85}. The space $F^pV_\mu$ of the Hodge filtration is, up to an invertible polynomial in $\log M_u$, the space of the coefficients in $V_\mu$ with which the expansions of the forms $h\,dw_1\cdots dw_m/dP$ can begin at the exponent $\alpha=\alpha(p,\mu)$; see also \cite[(2.6.3)]{SaM89}. This is the number with $e^{-2\pi i\alpha}=\mu$ and $m-2-p<\alpha\le m-1-p$. So $F^pV_\mu\subseteq Q$ if $\alpha(p,\mu)\le\frac m2-1$. Now consider a part of the graded space of type $(p,q)$ in $V_\mu$, whose weight $p+q$ is at least the centre. If $\mu\ne1$, then $\alpha(p,\mu)+\alpha(q,\bar\mu)$ is an integer less than $2m-2-(p+q)\le m-1$. If $\mu=1$, then it is $2m-2-(p+q)\le m-2$. In both cases one of the two exponents is at most $\frac m2-1$. So $F^pV_\mu\subseteq Q$ or $F^qV_{\bar\mu}\subseteq Q$, and since $Q$ is invariant under conjugation, this part is contained in the image of $Q$. The parts of smaller weight are images of these under powers of $\log M_u$. Hence $Q=V$ and $\gamma=0$.

But $\gamma\ne0$. For otherwise $\Gamma$ is homologous to a chain $\Gamma'$ in the set $\operatorname{Im}P\ge c$ with the same boundary. Let $\lambda>0$ be small and $p(w)=P(w)+i\lambda\,(w_1^2+\dots+w_m^2)$. Then the integral of $e^{i\tau p}dw_1\cdots dw_m$ over $\Gamma$ is equal to the one over $\Gamma'$, and this is $O(e^{-c\tau/2})$. On $\Gamma$ we have $\operatorname{Im}p>0$ except at $0$. So the integral over $\Gamma$ multiplied by $\tau^{m/2}$ converges to the integral of $e^{i\langle p''(0)y,y\rangle/2}$ over $\mathbb R^m$, which is not $0$ by Theorem~\ref{t:gaussians}. This is a contradiction.
\end{proof}

The proof gives a little more. If $g$ is real analytic and there are points as near to $x_0$ as we want near which the critical points of $g$ form a manifold of dimension $d$, then the statement is true for all $N>\frac{n-d}2$.

\subsection*{Open questions}

The following questions occur in this book. We found no answer in the literature up to December 2026.

(1) (\hyperref[s:kernels]{Section~4.2}) Let $X\subseteq\mathbb R^m$ and $Y\subseteq\mathbb R^n$ be open, and let $B$ be a bilinear form on $C_c^\infty(X)\times C_c^\infty(Y)$ that can be estimated by $\|\varphi\|_k\,\|\psi\|_l$ on compact sets. Can its kernel be estimated by derivatives of order at most $k$ in $x$ and at most $l+\lfloor\frac n2\rfloor+1$ in $y$? For $k=0$, for $m=1$ and for $n\le2$ the answer is yes. For given $k\ge1$ and $m\ge2$ it is yes for all $n$ if and only if the dual space of $C^k([0,1]^m)$ has cotype $q$ for every $q>2$. For $k=1$ and $m=2$ it is not even known whether this space has finite cotype; this is a question of Bourgain, see \cite[Section~1.5]{ANN18}.

(2) (\hyperref[s:transport]{Section~3.6}) Let $b$ be a bounded vector field on $\mathbb R^n$ with $\operatorname{div}b=0$, and suppose that the distributions $\partial_ib_j+\partial_jb_i$ are measures. Is there a flow as in Theorem~\ref{t:regularflow}? This is called an open problem in \cite[p.~2]{ABRV26}.

(3) (\hyperref[s:sampling]{Section~5.5}) Alon, Kummer, Kurasov and Vinzant ask five questions about measures on $\mathbb R^n$ with positive integer masses and a discrete Fourier transform \cite[Section~2.4]{AKKV24}. Three of them are answered in \cite{Wei26}. The last one is: if a system of trigonometric equations in $n$ variables has only real solutions, can the set of its solutions always be obtained by their construction, that is, from a variety that takes the place of the polynomials of Lee and Yang?

\subsection*{Notes}
Theorem~\ref{t:explicitformula} is usually proved with contour integrals \cite{Weil52}. Guinand had proved a similar summation formula before, under the assumption that the Riemann hypothesis is true \cite{Guin48}. The proof given here compares Laplace transforms and needs only Hadamard's product. The equivalence of (a) and (b) in Theorem~\ref{t:weilcriterion} goes back to Weil \cite{Weil52}; he used a larger class of functions $\varphi$, and he treated all $L$-functions of a number field together. Yoshida gave a proof for test functions and a single zeta function, and he showed that the odd functions $\varphi$ are enough \cite[Proposition~1]{Yos92}. Arias de Reyna \cite[Theorem~3]{ArR24} proved that (a) and (d) are equivalent, with the even measure $e^{-|x|/2}dx-M-\check M$ in the place of $M$.

The equivalence of (a) and (c) in Theorem~\ref{t:pompeiu} is due to Williams for domains with a Lipschitz boundary; see \cite[Section~1.1]{CoSt26b}, from which we also have the history of the problem. The history of the questions on Fourier transforms is described in \cite{OASm26,OAFa26}. The largest exponent of $\tau$ in the expansions of the integrals in Proposition~\ref{p:isolatedcritical}, increased by $\frac n2$, is called the singular index of a real analytic function $g$ at $x_0$ \cite[p.~184]{AGV88}. So the proposition says that this number is never negative. Arnold, Gusein-Zade and Varchenko write that this is true for $n\le2$, that it can be proved for $n=3$, and that it seems to be always true \cite[p.~195]{AGV88}. For complex integrals over arbitrary cycles near an isolated critical point it follows from the symmetry of the exponents \cite[p.~384]{AGV88}. We do not know an earlier proof for the real integrals. That these are not all rapidly decreasing was conjectured by Palamodov \cite[p.~235]{Pal86} and proved by Jeddi \cite{Jed02}; see also Barlet \cite{Bar03}.

\backmatter

\cleardoublepage\phantomsection\addcontentsline{toc}{chapter}{Index}{\let\MakeUppercase\relax\raggedright\hbadness=10000
\begin{theindex}

  \item Aleksandrov's theorem, \hyperpage{92}
  \item analytic function, \hyperpage{82}
  \item analyticity of solutions of elliptic equations, \hyperpage{386}
  \item angular part of a homogeneous distribution, \hyperpage{337}
  \item Ásgeirsson's theorem, \hyperpage{413}
  \item Atiyah, Bernstein and Gel'fand, theorem of, \hyperpage{356}

  \indexspace

  \item Bargmann's transform, \hyperpage{277}
  \item Benedicks, Amrein and Berthier, theorem of, \hyperpage{292}
  \item Bernstein polynomial, \hyperpage{360}
  \item Bernstein's inequality, \hyperpage{252}
  \item Bessel function, \hyperpage{280}
  \item Beurling's theorem, \hyperpage{289}
  \item bimeasure, \hyperpage{177}
  \item Blaschke product, \hyperpage{384}
  \item Blaschke's condition, \hyperpage{384}
  \item Bochner's theorem, \hyperpage{316}
  \item Bochner–Schwartz theorem, \hyperpage{315}
  \item Bohr's inequality, \hyperpage{254}
  \item Bombieri's inequality, \hyperpage{420}
  \item Borel's theorem, \hyperpage{37}
  \item boundary value of a holomorphic function, \hyperpage{297}
  \item boundary values of holomorphic functions, \hyperpage{295}
  \item boundary values of solutions, \hyperpage{472}
  \item bounded set of test functions, \hyperpage{20}
  \item Brunn–Minkowski inequality, \hyperpage{148}

  \indexspace

  \item $C^k$ family of distributions, \hyperpage{169}
  \item Calderón and Zygmund, theorem of, \hyperpage{343}
  \item cardinal series, \hyperpage{265}
  \item coarea formula, \hyperpage{445}
  \item coarea formula of Fleming and Rishel, \hyperpage{104}
  \item Colombeau's algebra, \hyperpage{75}
  \item constancy theorem, \hyperpage{462}
  \item convex function, \hyperpage{91}
  \item convolution, \hyperpage{115}
  \item current, \hyperpage{458}
  \item current of integration, \hyperpage{459}
  \item cutoff function, \hyperpage{3}

  \indexspace

  \item De Giorgi and Federer, theorem of, \hyperpage{109}
  \item de Rham's theorem, \hyperpage{460}
  \item delta function of a map, \hyperpage{444}
  \item Denjoy–Carleman theorem, \hyperpage{10}
  \item density
    \subitem of order $s$, \hyperpage{452}
    \subitem on a manifold, \hyperpage{452}
  \item density of a measure, \hyperpage{89}
  \item Deny–Lions theorem, \hyperpage{67}
  \item differential operator on a manifold, \hyperpage{454}
  \item DiPerna, Lions and Ambrosio, theorem of, \hyperpage{155}
  \item Dirac's operator, \hyperpage{430}
  \item distribution, \hyperpage{13}
    \subitem positive, \hyperpage{87}
    \subitem real, \hyperpage{87}
    \subitem with values in a space, \hyperpage{196}
    \subitem with values in a vector bundle, \hyperpage{453}
  \item distribution density, \hyperpage{453}
  \item division by analytic functions, \hyperpage{86}
  \item divisor, \hyperpage{465}
  \item dual lattice, \hyperpage{257}
  \item dyadic cube, \hyperpage{6}, \hyperpage{45}

  \indexspace

  \item edge of the wedge theorem, \hyperpage{300}
  \item eigenfunction, generalized, \hyperpage{202}
  \item elliptic operator, \hyperpage{386}
  \item entropic uncertainty, \hyperpage{288}
  \item existence of solutions in convex sets, \hyperpage{422}
  \item explicit formula for the zeros of zeta functions, 
		\hyperpage{488}
  \item exponential polynomial, \hyperpage{266}
  \item extendible distribution, \hyperpage{468}
  \item extension
    \subitem from a half-space, \hyperpage{468}

  \indexspace

  \item far field, \hyperpage{397}
  \item finite part, \hyperpage{325}
  \item Fourier coefficients, \hyperpage{257}
  \item Fourier series of distributions, \hyperpage{258}
  \item Fourier transform
    \subitem of a tempered distribution, \hyperpage{239}
  \item Fourier's inversion formula, \hyperpage{231}
  \item Fourier--Laplace transform, \hyperpage{246}, \hyperpage{307}
  \item fractional integration, \hyperpage{333}
  \item Friedlander's radiation field, \hyperpage{411}
  \item Friedrichs, DiPerna and Lions, lemma of, \hyperpage{151}
  \item Function Spaces and Harmonic Analysis, \hyperpage{492}
  \item fundamental matrix, \hyperpage{430}
  \item fundamental solution, \hyperpage{121}
    \subitem advanced, \hyperpage{354}
    \subitem retarded, \hyperpage{354}

  \indexspace

  \item Gel'fand and Kostyuchenko, theorem of, \hyperpage{201}
  \item gluing of distributions, \hyperpage{17}
  \item Green's function, \hyperpage{380}
  \item Grothendieck's theorem on tensor products, \hyperpage{198}

  \indexspace

  \item Hadamard's problem, \hyperpage{415}
  \item Hairer's reconstruction theorem, \hyperpage{479}
  \item half-density, \hyperpage{453}
  \item Hardy space, \hyperpage{310}
  \item Hardy's uncertainty principle, \hyperpage{292}
  \item harmonic function, \hyperpage{94}
  \item harmonic oscillator, \hyperpage{271}
  \item Harnack's inequality, \hyperpage{380}
  \item Hartman and Wilcox, theorem of, \hyperpage{397}
  \item Hausdorff–Young inequality, \hyperpage{281}
  \item Hausdorff–Young inequality with the best constant, 
		\hyperpage{285}
  \item Hecke–Bochner formula, \hyperpage{279}
  \item Heisenberg's inequality, \hyperpage{289}
  \item Hermite expansion, \hyperpage{273}
  \item Hermite functions, \hyperpage{271}
  \item Hilbert seminorm, \hyperpage{186}
  \item Hilbert transformation, \hyperpage{235}
  \item homogeneous distribution, \hyperpage{327}
    \subitem extension, \hyperpage{337}
    \subitem Fourier transform, \hyperpage{341}
  \item Huygens' principle, \hyperpage{354}

  \indexspace

  \item incoming solution, \hyperpage{395}
  \item isoperimetric inequality, \hyperpage{105}

  \indexspace

  \item Kato's inequality, \hyperpage{100}
  \item Kelvin's transformation, \hyperpage{380}
  \item kernel of a linear map, \hyperpage{174}
    \subitem on a manifold, \hyperpage{457}
  \item kernel theorem on manifolds, \hyperpage{457}
  \item Kolmogorov and M. Riesz, theorem of, \hyperpage{124}

  \indexspace

  \item Laplace transform of a distribution, \hyperpage{306}
  \item Laplace-Beltrami operator, \hyperpage{455}
  \item lattice, \hyperpage{257}
  \item Laurent series of harmonic functions, \hyperpage{371}
  \item Lévy–Khintchine formula, \hyperpage{319}
  \item Lie derivative, \hyperpage{455}
  \item limit of distributions, \hyperpage{24}
  \item linking number, \hyperpage{464}
  \item Liouville's theorem, \hyperpage{241}
  \item local operator, \hyperpage{218}
  \item locally finite family of sets, \hyperpage{5}
  \item logarithmic Sobolev inequality, \hyperpage{149}
  \item Logvinenko and Sereda, theorem of, \hyperpage{293}
  \item Łojasiewicz's inequality, \hyperpage{86}

  \indexspace

  \item Malgrange and Ehrenpreis, theorem of, \hyperpage{417}
  \item Malgrange's approximation theorem, \hyperpage{420}
  \item Malgrange's theorem on solutions with compact support, 
		\hyperpage{250}
  \item maximizer, \hyperpage{285}
  \item maximum principle
    \subitem strong, \hyperpage{97}
  \item measure
    \subitem as a distribution, \hyperpage{13}
  \item Mehler's formula, \hyperpage{272}
  \item Meisters's theorem, \hyperpage{130}
  \item meromorphic function with values in $\mathcal D'$, 
		\hyperpage{355}
  \item method of descent, \hyperpage{353}
  \item Meyers–Serrin theorem, \hyperpage{66}
  \item monomialization, \hyperpage{82}
  \item multiple layers, \hyperpage{446}
  \item multipole expansion, \hyperpage{375}

  \indexspace

  \item Nikolskii's inequality, \hyperpage{253}
  \item nuclear operator, \hyperpage{183}
  \item nuclear space, \hyperpage{185}

  \indexspace

  \item Olevskii, Ulanovskii and Wei, theorem of, \hyperpage{266}
  \item Operators with Constant Coefficients, \hyperpage{491}
  \item order of a distribution, \hyperpage{13}
  \item order of the kernel, \hyperpage{178}
  \item Ornstein's non-inequality, \hyperpage{62}
  \item oscillating integral, \hyperpage{438}
  \item outgoing solution, \hyperpage{395}

  \indexspace

  \item Paley–Wiener theorem for tubes, \hyperpage{310}
  \item Paley–Wiener–Schwartz theorem, \hyperpage{246}
  \item partition of unity, \hyperpage{5}
    \subitem for slowly varying norms, \hyperpage{7}
  \item Peano's formula, \hyperpage{54}
  \item Peetre's theorem, \hyperpage{221}
  \item perimeter, sets of locally finite, \hyperpage{109}
  \item periodic distribution, \hyperpage{257}
  \item Plancherel's theorem, \hyperpage{233}
  \item plane wave, \hyperpage{436}
  \item plurisubharmonic function, \hyperpage{101}
  \item Poincar\'e dual, \hyperpage{462}
  \item Poincaré's inequality, \hyperpage{67}
  \item Poincaré–Lelong formula, \hyperpage{465}
  \item Poisson integral, \hyperpage{378}
  \item Poisson's formula for the ball, \hyperpage{378}
  \item Poisson's formula for the half-space, \hyperpage{381}
  \item Poisson's kernel, \hyperpage{378}
  \item Poisson's summation formula, \hyperpage{259}
  \item positive definite function and distribution, \hyperpage{314}
  \item positive distributions are measures, \hyperpage{87}
  \item powers $x_+^a$, \hyperpage{325}
  \item Prékopa–Leindler inequality, \hyperpage{147}
  \item principal value, \hyperpage{14}, \hyperpage{339}
  \item proper map, \hyperpage{442}
  \item properly supported operator, \hyperpage{207}
  \item pseudolocal operator, \hyperpage{207}
  \item pull-back of a distribution, \hyperpage{435}
  \item push-forward, \hyperpage{442}

  \indexspace

  \item quasi-analytic functions, \hyperpage{10}

  \indexspace

  \item Rademacher's theorem, \hyperpage{69}
  \item radiation field, \hyperpage{413}
  \item Radon transform, \hyperpage{341}
  \item Radon's inversion formula, \hyperpage{342}
  \item Rankine--Hugoniot condition, \hyperpage{107}
  \item rapidly decreasing distribution, \hyperpage{242}
  \item rapidly decreasing sequence, \hyperpage{192}
  \item reduced boundary, \hyperpage{109}
  \item reflection principle, \hyperpage{302}, \hyperpage{382}
  \item regular Lagrangian flow, \hyperpage{158}
  \item regular operator, \hyperpage{206}
  \item regularization, \hyperpage{64}
  \item regularized distance, \hyperpage{9}
  \item Rellich's theorem, \hyperpage{395}
  \item restriction of a distribution, \hyperpage{17}
  \item Riemann hypothesis, \hyperpage{487}
  \item Riesz distributions, \hyperpage{352}
  \item Riesz transformations, \hyperpage{345}
  \item Riesz's theorem on subharmonic functions, \hyperpage{95}
  \item Riesz, F. and M., theorem of, \hyperpage{312}
  \item Riesz–Thorin theorem, \hyperpage{281}
  \item Runge's theorem, \hyperpage{390}

  \indexspace

  \item sampling theorem (Whittaker, Kotelnikov, Shannon), 
		\hyperpage{265}
  \item Schur's test, \hyperpage{211}
  \item Schwartz space, \hyperpage{229}
  \item Schwartz's impossibility theorem, \hyperpage{74}
  \item Schwartz's kernel theorem, \hyperpage{174}
  \item simple layers, \hyperpage{446}
  \item singular support, \hyperpage{29}
  \item slowly varying norms, \hyperpage{6}
  \item smoothing operator, \hyperpage{205}
  \item Sommerfeld's radiation condition, \hyperpage{396}
  \item spectrum of a function, \hyperpage{251}
  \item Stokes' system, \hyperpage{430}
  \item structure theorem, \hyperpage{33}
  \item subharmonic function, \hyperpage{95}
  \item subharmonic functions in the half-space, \hyperpage{383}
  \item submersion, \hyperpage{433}
    \subitem and pull-back, \hyperpage{437}
  \item support
    \subitem of a distribution, \hyperpage{29}
    \subitem of a function, \hyperpage{1}
  \item supported distribution, \hyperpage{468}
  \item supporting function, \hyperpage{246}
  \item Szegő, Paley and Wiener, theorem of, \hyperpage{311}

  \indexspace

  \item table of Fourier transforms, \hyperpage{363}
  \item table of fundamental solutions, \hyperpage{426}
  \item tempered distribution, \hyperpage{236}
  \item tensor product, \hyperpage{164}
    \subitem injective topology, \hyperpage{198}
    \subitem projective topology, \hyperpage{198}
  \item test functions, \hyperpage{1}
  \item theorem of supports (Titchmarsh, Lions), \hyperpage{136}
  \item Tikhonov's uniqueness theorem, \hyperpage{401}
  \item Titchmarsh's theorem, \hyperpage{139}
  \item topology of $\mathcal D'(X)$
    \subitem strong, \hyperpage{26}
    \subitem weak, \hyperpage{26}
  \item trace of an operator, \hyperpage{216}
  \item translation invariant operators, \hyperpage{129}
    \subitem from $L^p$ to $L^q$, \hyperpage{133}
  \item transposed map, \hyperpage{204}
  \item tube, \hyperpage{306}

  \indexspace

  \item unconditional convergence, \hyperpage{191}
  \item uniform boundedness, \hyperpage{23}

  \indexspace

  \item Valdivia and Vogt, theorem of, \hyperpage{194}

  \indexspace

  \item wave equation
    \subitem Cauchy's problem, \hyperpage{409}
    \subitem kernels, \hyperpage{408}
  \item Weil's criterion, \hyperpage{489}
  \item Weyl's lemma, \hyperpage{94}
  \item white noise, \hyperpage{202}
  \item Whitney jet, \hyperpage{43}
  \item Whitney's cubes, \hyperpage{45}
  \item Whitney's extension theorem, \hyperpage{43}
  \item Widder's theorem, \hyperpage{403}
  \item Wiener's theorem on atoms, \hyperpage{322}

  \indexspace

  \item Young's inequality, \hyperpage{141}
  \item Young's inequality with the best constant, \hyperpage{142}
  \item Young's integral, \hyperpage{485, 486}
  \item Young's product, \hyperpage{484}

  \indexspace

  \item zeta function
    \subitem functional equation, \hyperpage{330}

\end{theindex}
}
\end{document}